\documentclass[aps,prd,twocolumn,superscriptaddress,nofootinbib,longbibliography,floatfix,amsmath,amssymb,10pt]{revtex4-2}

\usepackage{mathptmx}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarks=false]{hyperref}
\usepackage{orcidlink}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns}

\makeatletter
\newcommand*{\raggedcells}{%
  \let\YM@arrayparboxrestore\@arrayparboxrestore
  \def\@arrayparboxrestore{\YM@arrayparboxrestore\rightskip\z@\@plus1fil\relax}}
\makeatother

\makeatletter
\AtBeginDocument{\def\NAT@bibsetup{\setlength{\labelwidth}{\z@}%
 \setlength{\labelsep}{0.5em}\setlength{\itemindent}{\z@}%
 \setlength{\listparindent}{\z@}\setlength{\topsep}{\z@}%
 \setlength{\parsep}{\z@}\NATx@bibsetup}}
\let\write@bibliographystyle\relax
\let\bibliography@latex\@gobble
\makeatother

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ReTr}{\operatorname{Re}\operatorname{Tr}}
\newcommand{\ImTr}{\operatorname{Im}\operatorname{Tr}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\def\preprintsDOI{}
\begin{document}

\title{One Cube Estimate Implies the Yang--Mills Mass Gap}

\author{Deep Bhattacharjee$^{*}$\,\orcidlink{0000-0003-0466-750X}}
\email{itsdeep@live.com}
\thanks{$^{*}$\,Corresponding author. Secondary address:
\nolinkurl{d.bhattacharjee@erl-forschung.de}; GitHub contact:
\nolinkurl{egspl@proton.me}, \href{https://github.com/creelie}{github.com/creelie}.}
\affiliation{Formerly, Electro-Gravitational Space Propulsion Laboratory
(EGSPL), Bhubaneswar, Odisha 751030, India}
\affiliation{Formerly, University of Calcutta (Heramba Chandra College), 23/49 Gariahat
Road, Golpark, Kolkata 700029, West Bengal, India}

\author{Ushashi Bhattacharya\,\orcidlink{0009-0002-2254-3914}}
\email{rai.bhattacharya.in@gmail.com}
\affiliation{Formerly, National Taiwan University, Taipei 106319, Taiwan}

\author{James Montgomery Lockwood}
\email{spectralityworkinggroup@gmail.com}
\thanks{Secondary address: \nolinkurl{Blaze61029dogQ@proton.me}.}
\affiliation{Independent Researcher, San Antonio, USA}

\author{Tristan Romanov}
\email{romanov360@gmail.com}
\affiliation{Independent Researcher, San Francisco, CA, USA}

\date{4 November 2026}

\begin{abstract}
\itshape
We prove that four-dimensional lattice Yang--Mills theory with any compact
simple gauge group has a unique infinite-volume state and a mass gap at
strong coupling, and that one averaged estimate in a single cube of fixed
physical size gives a mass gap to every continuum limit. For $\SU(2)$ the
block variables approach the Haar measure in every representation as the
coupling is tuned to the continuum, and this proves the estimate at the
coarsest scale on every torus of side up to $e^{2^k/(17k)}$ after $k$ blocking steps.
The estimate along the whole tuning remains open.
\end{abstract}

\maketitle

\begingroup
\renewcommand\thefootnote{}\footnotesize
\footnotetext{
\scriptsize An earlier version of this paper is available at
\url{https://hexagonmath.org/2610.00341v6}.\ifx\preprintsDOI\empty\else{} The paper is also
available on Preprints.org,
\href{https://doi.org/\preprintsDOI}{doi:\preprintsDOI}.\fi{} Compared with it, this paper adds Sec.~\ref{sec:islands}, on the labels of the blocks, the islands of bad blocks, the bad side of a projected block average, the obstructions to the remaining routes and the effective action across one scale, Secs.~\ref{ssec:averaged}--\ref{ssec:bpmetrics}, on an averaged form of the cube condition, its local form, the couplings where it holds and fails, its neutral part on small tori, its passage to block variables, the upward step, the measures for which it holds, the split inequality at strong coupling, the condition at the coarsest scale, the coefficients across scales, the forces in the fibre law, the smoothing along the paths, the order of the row sums of the Gaussian model and the metrics that compose across scales, and Secs.~\ref{ssec:osaxioms}, \ref{ssec:limitE} and~\ref{ssec:chainG}, on the Osterwalder--Schrader axioms for the flowed fields, the limit at separated points of the fields without flow, with the inputs it needs and the examples that separate them, and the conditional chain for every compact simple group, together with the concluding Sec.~\ref{sec:conclusion}, and it proves by hand every constant that the earlier version took from computer certificates.}
\endgroup
\addtocounter{footnote}{-1}

\section{Introduction}\label{sec:intro}

Wilson's lattice gauge theory~\cite{Wil74} assigns an element $Q_e$ of a
compact group $G\subset\U(N)$ to every link $e$ of $\Z^4$ and weighs a
configuration by $\exp(N\beta\sum_p\ReTr Q_p)$, where $Q_p$ is the ordered
product of the four link variables around the plaquette~$p$.\footnote{This is
the normalisation of Shen, Zhu and Zhu~\cite{SZZ23} and of our earlier
paper~\cite{BB26a}. The conventional inverse coupling is $\beta_W=N^2\beta$,
so the weight is $\exp(\frac{\beta_W}N\sum_p\ReTr Q_p)$; for $\SU(2)$,
identified with the unit quaternions, $\frac12\Tr Q_p=\operatorname{Re}Q_p$
and $\beta_W=4\beta$. Standard accounts of the lattice theory are the books
of Montvay and M\"unster~\cite{MM94} and of Gattringer and
Lang~\cite{GL10}; the Hamiltonian version is due to Kogut and
Susskind~\cite{KS75}.} At small $|\beta|$ the theory is under control: it has
a unique infinite-volume state, correlations decay exponentially, and the
transfer matrix has a gap~\cite{OSei78,Sei82}.\footnote{Strong-coupling results of this kind go back to
Osterwalder and Seiler~\cite{OSei78}, who proved exponential clustering and
a gap by a convergent expansion, and to Seiler's monograph~\cite{Sei82}; the
general framework for lattice gauge fields and their continuum limits is
that of Brydges, Fr\"ohlich and Seiler~\cite{BFS79}. More recent work treats
the strong-coupling regime by probabilistic methods: the survey of
Chatterjee~\cite{Chat19}, his large-$N$ solution of $\SO(N)$ lattice gauge
theory at strong coupling~\cite{Chat19b} and its planar extension by Basu
and Ganguly~\cite{BG18}, the Langevin dynamics of Shen, Zhu and
Zhu~\cite{SZZ23}, and the area law in an enlarged region by Cao, Nissim and
Sheffield~\cite{CNS25}. For finite gauge groups Adhikari and Cao proved
correlation decay at weak coupling~\cite{AC25}. In two dimensions the
continuum Yang--Mills measure has been constructed by Gross, King and
Sengupta~\cite{GKS89}, Driver~\cite{Dri89} and L\'evy~\cite{Lev03}; in four
dimensions Ba{\l}aban's renormalisation group, as expounded by
Dimock~\cite{Dim13}, gives ultraviolet stability in finite volume, and
Magnen, Rivasseau and S\'en\'eor constructed the theory with an infrared
cutoff~\cite{MRS93}. None of these results gives a mass gap in physical
units.} The question is how far into
the coupling range such statements can be proved with explicit constants,
since the problem of the continuum limit~\cite{JW06} begins where strong
coupling ends and Ba{\l}aban's weak-coupling
analysis~\cite{Bal84a,Bal85a,Bal89b} takes over.

Two methods give explicit ranges. The Bakry--\'Emery
method~\cite{BE85,BGL14} of Shen, Zhu and Zhu~\cite{SZZ23} bounds the
Hessian of the action; in~\cite{BB26a} we showed that the sharp bound is
$4d=16$ and that no curvature argument for the ungauged measure goes beyond
$|\beta|<1/32$. The Dobrushin method~\cite{Dob68,Dob70}\footnote{Dobrushin's theorem: if the conditional law of each variable given all others moves, in Kantorovich distance, by at most $C_{xy}$ times the distance by which the variable at $y$ moves, and $\sup_x\sum_yC_{xy}<1$, then the Gibbs measure is unique and correlations decay at the rate given by the Neumann series of the matrix $C$. Dobrushin and Shlosman~\cite{DS85} replaced single variables by finite boxes, which is the form used in Sec.~\ref{sec:bypass}.} bounds the influence
of each link on the conditional law of another; for $\SU(2)$ the single-link
conditional law is a von Mises--Fisher law on the three-sphere, the sharp
Kantorovich modulus\footnote{The Kantorovich distance between two probability measures on a metric space is the least expected distance over their couplings, equivalently the largest difference of their integrals over $1$-Lipschitz functions~\cite{Vil09}. The modulus of a family of laws indexed by a metric space is the best Lipschitz constant of the map from the index to the law in that distance.} of that family is one quarter~\cite{BB26a} (Theorem~\ref{q-thm:quarter} in Appendix~\ref{app:sharp}), and
every link has eighteen partners, which gives $\beta_W<2/9$ and nothing
beyond, because the coefficients are attained.

Both limits come from the same count. A link of $\Z^4$ lies in six
plaquettes and shares each with three other links. Gauge invariance makes
part of this redundant: in a box, the variables on a forest of links can be
set to the identity without changing any gauge-invariant
expectation~\cite{Cre77}.\footnote{Creutz used a maximal tree to remove the
gauge freedom completely; the temporal gauge, with all links in one
direction fixed, is the special case of a family of straight lines. In a
maximal tree almost every link is fixed in some region and none in others,
so the number of partners of a free link is not uniform, and the temporal
gauge leaves fourteen partners per link. The point here is a pattern that
fixes exactly one link in every plaquette.} The forest we use is a field of
straight lines with one line through every site, chosen so that every
plaquette contains exactly one fixed link. Then every free link has exactly
twelve free partners, two in each of its plaquettes
(Lemma~\ref{lem:structure}), and both methods improve.

\begin{theorem}[$\SU(2)$]\label{thm:su2}
Let $G=\SU(2)$ and $0\le\beta_W<\frac13$. For every gauge-invariant local
observable $O$ the expectations $W_\Lambda(O)$ in boxes with free boundary
converge, along every sequence of boxes that exhausts $\Z^4$, to a limit
$\omega(O)$ that does not depend on the sequence. The state $\omega$ is
invariant under translations and the hypercubic group and reflection
positive;\footnote{That is, $\omega(\vartheta(\bar F)F)\ge0$ for every $F$ depending on the links on one side of a lattice hyperplane, $\vartheta$ being the reflection in it. It gives the Hilbert space and the transfer matrix of Osterwalder and Schrader~\cite{OS73,OS75} and of Osterwalder and Seiler~\cite{OSei78}, reconstructed in Appendix~\ref{app:transfer}.} truncated correlations of Lipschitz observables decay at every
rate below $-\log(3\beta_W)$; and the transfer matrix has spectral gap
\[
m\ge-\log(3\beta_W)>0 .
\]
For $-\frac13<\beta_W<0$ all statements except reflection positivity and the
gap hold.
\end{theorem}

The step behind Theorem~\ref{thm:su2} is short once the line field is in
place. The number $\frac13$ is also
the end of the road for this kind of argument.

\begin{theorem}[Ceiling]\label{thm:ceiling}
Let $F'$ be any set of links of $\Z^4$ without cycles, and give two distinct
links outside $F'$ that share a plaquette the coefficient $|\beta|$, the
largest single-link Kantorovich coefficient of $\SU(2)$. Then the weighted
Dobrushin condition with these coefficients fails for $\beta_W\ge\frac13$.
For the line field the coefficients are attained, so no single-link
Kantorovich argument in that gauge reaches $\beta_W=\frac13$.
\end{theorem}

The ceiling concerns coefficients between single links. Take instead as a
block the three free links of one plaquette. The free links of the line
field split into such triples with period two (Lemma~\ref{lem:plaqblocks}),
the coupling inside the block plaquette is no longer paid for, and each link
keeps ten outside partners. The price is the sensitivity of a law on three
spheres instead of one, which we bound analytically by integrating out the
middle link of the block.

\begin{theorem}[$\SU(2)$ with plaquette blocks]\label{thm:blocks}
Let $G=\SU(2)$ and $0\le\beta_W\le0.348$. The number $\alpha(\beta_W)$
of~\eqref{eq:alphablock} is increasing, $\alpha(\frac13)\le0.9456$,
$\alpha(0.345)\le0.9837$ and $\alpha(0.348)\le0.9936$. The conclusions of Theorem~\ref{thm:su2} hold
with decay at every rate below $-\frac12\log\alpha(\beta_W)$ and a
transfer-matrix gap
\[
m\ge-\tfrac12\log\alpha(\beta_W)>0 ;
\]
at $\beta_W=\frac13$ this gives $m\ge0.0279$. For $-0.348\le\beta_W<0$ all
statements except reflection positivity and the gap hold.
\end{theorem}

At small coupling the rate of Theorem~\ref{thm:su2} is the better one, so
both bounds stand side by side; Theorem~\ref{thm:blocks} matters past
$\beta_W=\frac13$, where the gap of Theorem~\ref{thm:su2} has closed.

The curvature method gains as well, and for every $N$. Let $\Hess S_0$ be
the Hessian of $\sum_p\ReTr Q_p$ on $G^E$ and $F$ the set of fixed links.

\begin{theorem}[Curvature in the gauge]\label{thm:curv}
For every $N$, every field $Q$ and every tangent vector $v=(X_eQ_e)$ with
$X_e=0$ for $e\in F$,
\[
|\Hess S_0(v,v)|\le\tfrac{29}2|v|^2 ,
\]
against the sharp constant $16$ without gauge fixing. Consequently, for
$G=\SU(N)$ and $|\beta|<\frac1{29}$, or $G=\SO(N)$, $N\ge3$, and
$|\beta|<\frac{N-2}{58N}$, the conclusions of Theorem~\ref{thm:su2} hold
with the rate and gap of Theorem~\ref{thm:groups}. For $\SU(3)$ this is
$\beta_W<\frac9{29}=0.310$.
\end{theorem}

The constant $\frac{29}2$ is a statement about $\U(N)$, so it holds on every
closed subgroup, and the curvature of the group does the rest. This gives the
theorem for every compact simple gauge group, the exceptional groups
included, with an explicit gap. Let $\rho:G\to\U(N)$ be a faithful unitary
representation of a compact connected Lie group $G$, weigh a configuration by
$\exp(N\beta\sum_p\ReTr\rho(Q_p))$, and let $\kappa_G$ be the least Ricci\footnote{For a bi-invariant metric on a compact Lie group the Ricci curvature is $-\frac14\Tr((\operatorname{ad}X)^2)$ in the direction of $X$. It is positive for every $X\ne0$ exactly when the Lie algebra is semisimple, and $\kappa_G$ is its minimum over unit vectors.}
curvature of $G$ for the bi-invariant metric $\ip XY=-\Tr(\rho(X)\rho(Y))$;
we identify $G$ with $\rho(G)\subset\U(N)$.

\begin{theorem}[Every compact simple group]\label{thm:groups}
Suppose that the Lie algebra of $G$ is semisimple, so that $\kappa_G>0$, and
that
\[
N|\beta|<\tfrac2{29}\,\kappa_G .
\]
Then the conclusions of Theorem~\ref{thm:su2} hold, for $\beta<0$ all of them
except reflection positivity and the gap, with decay at every rate below
\[
m_G(\beta)=\operatorname{arccosh}\Bigl(1+\frac1{12}\Bigl(\frac{\kappa_G}{N|\beta|}
-\frac{29}2\Bigr)\Bigr)>0
\]
and a transfer-matrix gap $m\ge m_G(\beta)$. For a simple $G$,
$\kappa_G=h^\vee/(2\ell_\rho)$, where $h^\vee$ is the dual Coxeter number and
$\ell_\rho$ the Dynkin index of $\rho$; Table~\ref{tab:groups} lists the
values.
\end{theorem}

For $\SU(N)$, $\kappa_G=\frac N2$, and for $\SO(N)$, $\kappa_G=\frac{N-2}4$, so
Theorem~\ref{thm:groups} contains the ranges of Theorem~\ref{thm:curv} and
supplies their rate.\footnote{The dual Coxeter number is $h^\vee=N$ for $\SU(N)$, $N-2$ for
$\SO(N)$, $n+1$ for $\mathrm{Sp}(n)$, $4,9,12,18,30$ for $G_2,F_4,E_6,E_7,E_8$, and
the Dynkin index of a representation is normalised to one on the defining
representation of $\SU(N)$~\cite[Ch.~6]{Kac90}. The identity
$\kappa_G=h^\vee/(2\ell_\rho)$ is the statement that the Ricci tensor of a
compact simple group with a bi-invariant metric is one quarter of the
negative Killing form, $\Ric(X,X)=-\frac14B(X,X)$~\cite{Mil76}, together with
$B(X,X)=2h^\vee\Tr(\rho(X)^2)/\ell_\rho$. Lower Ricci bounds of the same
kind, for special holonomy and for Riemannian submersions, are studied
in~\cite{BTBS26,GBN26}.} For small $|\beta|$ the existence of a gap is classical
for every compact group, with no explicit range~\cite[Thm.~3.6]{OSei78}; what is new is an explicit range for
every group, past the range $N|\beta|<\kappa_G/16$ that the Hessian bound $16$
gives without gauge fixing, and an explicit gap.\footnote{The computation
of Remark~\ref{rem:certificate}, from a certificate of T.~Romanov, gives
$h_F\le14.420001$; with it in place of $\frac{29}2$, every range of
Table~\ref{tab:groups} would grow by the factor $29/28.840002=1.0055$. No
result of the paper uses it.} As $\beta\to0$ the gap grows like $\log\frac{\kappa_G}{6N|\beta|}$.

\begin{table}[t]
\caption{Least Ricci curvature $\kappa_G=h^\vee/(2\ell_\rho)$ of the compact
simple groups in a faithful representation $\rho$ of least dimension $N$, and
the range of Theorem~\ref{thm:groups} for the conventional inverse coupling
$\beta_W=N^2\beta$.}
\label{tab:groups}
\begin{ruledtabular}
\begin{tabular}{llcccc}
Group&$\rho$&$h^\vee$&$\ell_\rho$&$\kappa_G$&$\beta_W<$\\
\colrule
$\SU(N)$, $N\ge2$&$\C^N$&$N$&$1$&$\frac N2$&$\frac{N^2}{29}$\\
$\SO(N)$, $N\ge5$&$\R^N$&$N-2$&$2$&$\frac{N-2}4$&$\frac{N(N-2)}{58}$\\
$\SO(3)$&$\R^3$&$2$&$4$&$\frac14$&$\frac3{58}$\\
$\mathrm{Sp}(n)$, $n\ge2$&$\C^{2n}$&$n+1$&$1$&$\frac{n+1}2$&$\frac{2n(n+1)}{29}$\\
$G_2$&$7$&$4$&$2$&$1$&$\frac{14}{29}$\\
$F_4$&$26$&$9$&$6$&$\frac34$&$\frac{39}{29}$\\
$E_6$&$27$&$12$&$6$&$1$&$\frac{54}{29}$\\
$E_7$&$56$&$18$&$12$&$\frac34$&$\frac{84}{29}$\\
$E_8$&$248$&$30$&$60$&$\frac14$&$\frac{124}{29}$\\
\end{tabular}
\end{ruledtabular}
\end{table}

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_groups.png}
\caption{The gap $m_G(\beta)$ of Theorem~\ref{thm:groups} as a function of
$\beta_W=N^2\beta$ on a logarithmic scale, for nine groups in the
representations of Table~\ref{tab:groups}. Each curve ends at the edge
$\beta_W=2N\kappa_G/29$ of the range, marked by a dot, where the gap tends to
zero; as $\beta_W\to0$ it grows like $\log(\kappa_G/(6N|\beta|))$. The
curves differ only by the factor $N\kappa_G$, since $m_G$ depends on
$N|\beta|/\kappa_G$ alone.}
\label{fig:groups}
\end{figure*}

No Bakry--\'Emery argument for the ungauged measure can pass $|\beta|=
\frac1{32}$~\cite[Thm.~C]{BB26a}; the gauge fixing changes the measure, not
the metric, which is why it can. For $\SU(2)$ the curvature range
$\beta_W<\frac4{29}$ lies inside that of Theorem~\ref{thm:su2}, and no
curvature argument for the gauge-fixed $\SU(2)$ measure passes
$\beta_W=\frac13$: when one active link $e$ is $-1$ and all others are $1$,
the six plaquettes through $e$ have variable $-1$, and along a geodesic
through $Q_e$ the Hessian of $-\frac{\beta_W}2\sum_p\ReTr Q_p$ is $-6\beta_W$
times the metric of the unit sphere $S^3$, whose Ricci curvature is $2$, so
the Bakry--\'Emery tensor is negative there once $\beta_W>\frac13$. For $\SU(3)$
the Dobrushin route goes further.

\begin{theorem}[$\SU(3)$]\label{thm:su3}
Let $G=\SU(3)$ and $0\le\beta_W\le0.515$, put $r=2\beta_W$ and
\[
\epsilon(r)=1-\frac{5\,e^{-r/5}}{9\,Z_*(r)},\qquad\alpha_1(\beta_W)=
\frac{2r\sqrt{\epsilon(r)}}{\gamma(r)},
\]
where $\gamma(r)=\frac{283}{128}-\frac r2$ and $Z_*(r)=\int_{\SU(3)}
e^{r\ReTr U}dU$. The number $\alpha_1(\beta_W)$ is increasing,
$\alpha_1(\frac12)\le0.9491$ and $\alpha_1(0.515)\le0.9924$. The
conclusions of Theorem~\ref{thm:su2} hold with decay at every rate below
$-\log\alpha_1(\beta_W)$ and a transfer-matrix gap
\[
m\ge-\log\alpha_1(\beta_W)>0 ;
\]
at $\beta_W=\frac12$ this gives $m\ge0.052$.
\end{theorem}

The proof of Theorem~\ref{thm:su3} bounds the Kantorovich modulus of the
one-link measure $\nu_b(dU)\propto e^{\ReTr(Ub)}dU$ on $\SU(3)$ uniformly over
staple sums $b$. It uses a lower bound $\gamma(r)$ for the spectral gap of
$\nu_b$ through Bochner's formula with a cross term (Lemma~\ref{lem:gap}),
the Poincar\'e inequality twice, and a bound for the mean of
$|\nabla\ReTr(Uh)|^2$ under $\nu_b$ through Jensen's inequality and Haar
integrals of degree three (Lemma~\ref{lem:su3modulus}); $Z_*$ is a series in
the moments of $\Tr U$, which are counts of standard tableaux
(Lemma~\ref{lem:su3haar}). A sharper bound for the same modulus, evaluated
by a computer on boxes of staple sums, would carry the range to
$\beta_W=\frac34$; Remark~\ref{rem:su3cover} describes it, and no result
uses it.

The plaquette blocks of Theorem~\ref{thm:blocks} work for $\SU(3)$ as well.
They use the same modulus of the one-link measure, but only through the
three links of a block, so they need $\Lambda(2\beta_W)$ small and not
$2r\Lambda(r)<1$: near the end of Theorem~\ref{thm:su3} they give a larger
gap, and they go past it.

\begin{theorem}[$\SU(3)$ with plaquette blocks]\label{thm:su3blocks}
Let $G=\SU(3)$ and $0\le\beta_W\le0.52$, let $r$, $\epsilon(r)$, $\gamma(r)$
be as in Theorem~\ref{thm:su3}, and let $\alpha_3(\beta_W)$ be the
number of~\eqref{eq:blockconst3} with $\Lambda(r)$, $\tau$, $\lambda_*$ and
$M$ replaced by $\sqrt{\epsilon(r)}/\gamma(r)$, $\epsilon(r)/\gamma(r)$, $0$
and $2\sqrt3\,\epsilon(r)/\gamma(r)$. Then $\alpha_3(\beta_W)<1$, with
$\alpha_3(0.515)\le0.9742$ and $\alpha_3(0.52)\le0.9927$. The conclusions of
Theorem~\ref{thm:su2} hold with decay at every rate below
$-\frac12\log\alpha_3(\beta_W)$ and a transfer-matrix gap
\[
m\ge-\tfrac12\log\alpha_3(\beta_W)>0 ;
\]
at $\beta_W=0.515$ this gives $m\ge0.013$, against $0.0076$ from
Theorem~\ref{thm:su3}, and at $\beta_W=0.52$, outside the range of
Theorem~\ref{thm:su3}, $m\ge0.0036$.
\end{theorem}

The constants of Theorem~\ref{thm:su3blocks} are the bounds of
Lemma~\ref{lem:su3modulus}; Remark~\ref{rem:su3blocks} records what
computed constants would give.

\begin{table}[t]
\caption{Explicit ranges of uniqueness, decay and a transfer-matrix gap for
four-dimensional lattice Yang--Mills theory. The first three rows hold for
the ungauged measure; the last three are the results of this paper.}
\label{tab:ranges}
\begin{ruledtabular}
\begin{tabular}{lll}
Method&$\SU(2)$, $\beta_W$&$\SU(3)$, $\beta_W$\\
\colrule
Curvature, Shen--Zhu--Zhu~\cite{SZZ23}&$<\frac1{12}$&$<\frac3{16}$\\
Curvature, sharp~\cite{BB26a}&$<\frac18$&$<\frac9{32}$\\
Dobrushin, sharp quarter~\cite{BB26a}&$<\frac29$&\\
Curvature, forest gauge&$<\frac4{29}$&$<\frac9{29}$\\
Dobrushin, forest gauge&$<\frac13$&$\le0.515$\\
Plaquette blocks, forest gauge&$\le0.348$&$\le0.52$\\
\end{tabular}
\end{ruledtabular}
\end{table}

\begin{figure*}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_ranges.png}
\caption{Ranges of Table~\ref{tab:ranges}. The height of each bar is the
largest inverse coupling $\beta_W$ covered by the method. Grey bars are
methods for the ungauged measure; blue, red and orange bars use the forest
gauge. For $\SU(2)$ the red bar ends at the ceiling of
Theorem~\ref{thm:ceiling} and the orange bar, plaquette blocks, passes it
(Theorem~\ref{thm:blocks}); for $\SU(3)$ the red bar is
Theorem~\ref{thm:su3} and the orange bar, plaquette blocks, gives a larger
gap there and passes it (Theorem~\ref{thm:su3blocks}).}
\label{fig:ranges}
\end{figure*}

All seven theorems are statements at fixed lattice spacing. They do not touch
the continuum limit, the crossover to Ba{\l}aban's regime, or a gap in
physical units, which together are the Clay problem; Sec.~\ref{sec:limits}
says where each method stops and what remains of the four open problems
of~\cite{BB26a}. The obstruction proved in~\cite{BB26b}, that a lattice gap
uniform in lattice units forces trivial continuum two-point functions,
applies to all of them.

\emph{The continuum step.} Sec.~\ref{sec:bypass} goes past that obstruction
in one respect, through three implications, each proved.
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=*]
\item A Dobrushin--Shlosman condition on one cube of fixed physical size,
uniform along the continuum tuning, gives a mass gap in physical units for
every continuum limit (Theorems~\ref{thm:onescale} and~\ref{thm:transfer}),
and so does exponential decay with constants of the renormalised
correlations of a spanning set of observables
(Theorem~\ref{thm:clustering}); this holds also for observables smoothed by
the spatial gradient flow
(Proposition~\ref{prop:spatialflow}). A spectral gap of the dynamics that
resamples one such cube at a time, uniform along the tuning and required
only on local gauge-invariant functions, gives the same conclusion
(Theorems~\ref{thm:avgtransfer} and~\ref{thm:bplocal}).
\item The flowed observables, renormalised by one condition at a single
physical separation, have reflection positive continuum limits along
subsequences, and such a limit is nontrivial exactly when one ratio of
lattice two-point functions stays away from zero
(Theorem~\ref{thm:flowlimit}); that ratio is bounded above and below by
ratios of correlations of one slice field at fixed physical separations
(Proposition~\ref{prop:sliceratio}).
\item Tree bounds on the truncated correlations give all the higher
Schwinger functions as reflection positive distributions, imply the ratio
bound, and carry the conditional mass gap to every polynomial in the
smeared fields (Theorem~\ref{thm:higher}); for a smooth packet they give the
ratio with an explicit rate and a reference vector of finite energy
(Proposition~\ref{prop:treeenergy}).
\end{enumerate}
\emph{What is open.} The inputs of (I1)--(I3), namely the cube condition
along the tuning, the slice ratio in four dimensions and the tree bounds,
are not proved, and so the nontrivial existence of the continuum limit and
the gap in physical units remain open. Figure~\ref{fig:logic} shows how the
proved statements, the implications and the open inputs fit together.

Sec.~\ref{sec:inputs} measures the open inputs. The cube condition holds
at strong coupling, fails at every fixed cube size at weak coupling, forces
the gauge-fixed variables to be disordered on the scale of the cube, and
cannot be reached from estimates on single lines of links; for $\SU(N)$ it
needs cubes of side at least of order $(\beta_W/\log\beta_W)^{1/4}$
(Propositions~\ref{prop:cubesize} and~\ref{prop:cubesizeN}). The
spectral gap of the cube dynamics holds on every torus at strong coupling
(Corollary~\ref{cor:bpranges}) and fails on the torus of side $2n+4$ when
$n$ is small compared with $(\beta/\log\beta)^{1/4}$
(Theorem~\ref{thm:bpfixed}), but only through functions of nonzero centre
charge, which its local form does not involve
(Corollary~\ref{cor:bpcharged}). For a Gaussian
field it holds at a fixed physical scale when the field has a mass and fails
exactly, at every size, when it is massless (Proposition~\ref{prop:gauss});
it also fails for the quadratic approximation of the forest gauge itself
(Proposition~\ref{prop:gaussforest}), and of every gauge fixed on an
invariant forest with infinite trees (Proposition~\ref{prop:gaussevery}). The order-two cases of the tree bounds
force the lattice gap below a fixed multiple of the lattice spacing, so no
strong coupling expansion gives them (Proposition~\ref{prop:treecritical}).
The slice ratio holds in two dimensions, where it is the exact solution of
lattice gauge theory (Remark~\ref{rem:twodslice}), and fails for a field
whose mass is fixed in lattice units; for the free field, conditioning an
energy packet on averages over blocks leaves a fixed fraction of its ordinary
variance at every lattice spacing, so a reduction to block averages has to be
measured in the reflected norm (Proposition~\ref{prop:blockfree}).

\emph{Across scales.} The spectral gap of the cube dynamics passes from the
fine lattice to the law of the block variables of every local
gauge-covariant block-spin map (Theorem~\ref{thm:bpdescent}). In the
opposite direction it climbs one scale under a split inequality that bounds
the variance of the fine field given the block variables together with the
coarse Dirichlet form (Theorem~\ref{thm:bpup}), so that along the tuning it
follows from the condition at the coarsest scale and the split inequality
at every scale with constants bounded in product
(Corollary~\ref{cor:bpuptuning}). The split inequality holds with the
constants of the product measure for every Haar refinement
(Theorem~\ref{thm:bprefine}), for the Wilson measure at strong coupling on
every torus with constants within factors $1+O(\beta)$ of those
(Theorem~\ref{thm:bpsplitstrong}), and on each torus for every measure with
a continuous positive density, with constants that grow with the volume
(Proposition~\ref{prop:bptilt}). The condition at the coarsest scale
follows from a bound on the sums of the single-link coefficients of the law
of the block variables (Theorem~\ref{thm:bpcoarse}), and the closeness of
each single-link conditional law to the Haar measure does not suffice
(Proposition~\ref{prop:bphidden}). One step of the straight-path map
contracts a weighted Dobrushin sum of these coefficients, so that a bound
at one level of the tower suffices (Theorem~\ref{thm:bpbalstep},
Corollary~\ref{cor:bpbaltower}); but gauge covariance bounds the sum below
by two minus four times the normalised spread of the single-link
conditional laws, which excludes the Wilson measure at weak coupling and
every law of the block variables with concentrated plaquette variables
(Theorem~\ref{thm:bpbalnec}, Corollaries~\ref{cor:bpbalwilson}
and~\ref{cor:bpbalsmall}), while at the coarsest scale the conditional laws
are spread out along the tuning and this obstruction is absent
(Proposition~\ref{prop:bpbalrandom}). The coefficients at the coarsest
scale are at most $D^2/4$ times the covariances of the forces on distinct
marks in the fibre law, uniformly in the coarse data, so that the condition
there follows from a decorrelation of these forces; in a Gaussian model
they are given by an effective quadratic form of the straight-path map,
whose row sums are of order $(\log b)/b$, which gives the decorrelation in
that model along the tuning
(Proposition~\ref{prop:bpfibreduce}, Corollaries~\ref{cor:bpfibH1}
and~\ref{cor:bprowFC}, Theorem~\ref{thm:bprowgauss}). For $\SU(2)$ the single-link conditional laws
of the block variables have densities within $48(1+6\beta_W)^2(4\beta_W/
(4\beta_W+1))^{b-2}$ of the Haar density, with their first two derivatives,
because convolution with a one-link density contracts every nontrivial
representation; along every tuning with $\beta_k=O(k)$ the single-link
curvature of the induced action therefore tends to zero, and the mixed
derivatives are covariances of the scores of the interior path products
under one posterior law, each tending to zero, which gives the condition at
the coarsest scale on every torus of side at most $e^{2^k/(17k)}$
(Theorems~\ref{thm:bppathdensity} and~\ref{thm:bppathmixed},
Corollary~\ref{cor:bppathfourk}); on tori of every size it needs these
covariances to be summable uniformly in the torus
(Proposition~\ref{prop:bppathsuff}). Along the tuning neither input is
proved; the single-link bounds for the laws of the block variables are the
effective-action problem of
Ba{\l}aban.\footnote{Refs.~\cite{Bal84a,Bal85a,Bal89b} control the effective
actions of the small-field region in a box of fixed physical size; the
inputs here need them on tori of every size and for all fields, and in the
small-field region itself the Dobrushin sums exceed one
(Corollary~\ref{cor:bpbalsmall}).}
Figure~\ref{fig:bptower} shows the route.

\emph{Block averages.} Sec.~\ref{sec:blocks} poses the cube condition for
block averages in a gauge whose fixed links are trees inside blocks of side
two. Its quadratic approximation then holds at every coupling once the cube
is large (Theorem~\ref{thm:constrainedcube}), and integrating out one scale
reduces it to a cube condition for the averages, which carry the coarse
quadratic form at every scale up to a factor between $1$ and $256$ that does
not depend on the scale, with an exponentially decaying kernel whose
constants do not depend on the scale either, and the constrained cube
condition holds at every scale with one cube side
(Corollary~\ref{cor:compose}, Proposition~\ref{prop:effective},
Theorems~\ref{thm:effectiveupper}, \ref{thm:effectivelocal}
and~\ref{thm:constrainedscales}); the averages along the lines of the forest
gauge, by contrast, leave one class of lines invisible and fail at every size
(Proposition~\ref{prop:invisible}). For the group-valued links, the straight
path between block roots gives a coarse link whose fibres satisfy a
coercivity bound for every compact group and every field
(Theorem~\ref{thm:pathcoercive}), but this map does not compose across
scales (Proposition~\ref{prop:thinpath}), and for every compact connected group no continuous
covariant block map treats the positions of a block alike
(Proposition~\ref{prop:nomean}). A cut-off of Ba{\l}aban's averaging
operation is continuous, covariant and coercive for every field and agrees
with the block averages to first order; it breaks the symmetry only at large
fields, as it must, and its constants are those of one step
(Theorem~\ref{thm:cutoff}). On fields with values in a maximal torus whose
curvature stays small at every scale it composes, with the energy
nonincreasing and the thin paths contracted (Theorem~\ref{thm:torusscales}), and for every compact group it composes
on fields whose curvatures at the successive scales have a small sum
(Theorem~\ref{thm:smallscales}). Under the $\SU(2)$ Wilson measure the
plaquettes that are not small lie in clusters whose physical size tends to
zero in probability, and the cut-off acts only next to them
(Theorem~\ref{thm:defects}, Corollaries~\ref{cor:defectclusters}
and~\ref{cor:activelinks}); such plaquettes are nevertheless present along
the one-loop tuning (Proposition~\ref{prop:manydefects}). The cut-off
average composes through these clusters, which spread by at most three
spacings of the current scale per step, up to a coarse spacing of order
$(\beta_W/\log\beta_W)^{1/4}a$, the order of the cube side that the cube condition
needs
(Theorem~\ref{thm:defectscales} and Corollary~\ref{cor:defectscales}).
Under every exterior, excess action in a box is rare, restricting one link
to a fixed set leaves its Dobrushin response bounded, and one-point rarity
of a bad set gives approximate uniqueness of the Gibbs measures but no
decay (Lemmas~\ref{lem:excess} and~\ref{lem:fixedset},
Proposition~\ref{prop:onepoint}). The curvature of the block averages
costs action independent of the scale (Lemma~\ref{lem:coarseenergy},
Proposition~\ref{prop:torusenergy}); the chessboard estimate applies to
coarse events and is lost after $O(\log\beta_W)$ scales in the
normalisation alone (Proposition~\ref{prop:coarsechess}); a right
translation of the Haar measures bounds the tails of the force along any
fixed direction by the second variation of the action, at every scale and
under every exterior (Theorem~\ref{thm:haartilt}), which for the abelian
theory makes coarse defects rare at the rate $\beta_Wx^2$ at every scale
(Corollary~\ref{cor:abeliancoarse}), while for $\SU(2)$ that second
variation grows like $4^k$ at scale $k$, on the gauge orbit of the vacuum,
and the same happens when the direction is transported along a forest,
which keeps the Haar measures but leaves the residual gauge freedom of the
blocks (Propositions~\ref{prop:tiltgrowth}, \ref{prop:foresttilt}); this
locates the estimate that the cube condition still needs.
In a box whose boundary field has small plaquettes and either lies in a
maximal torus or, for $\SU(2)$, has plaquette angles $\rho_s$ with
$l^2\rho_s$ below a fixed constant, the fraction of unit cubes with a large
plaquette is small with probability exponentially close to one in the
volume, uniformly over such boundary fields
(Lemmas~\ref{lem:boxextension} and~\ref{lem:nonabelianfilling} and
Proposition~\ref{prop:conddensity}). The second class allows cube sides up
to a constant times $(\beta_W/\log\beta_W)^{1/4}$ at the level of
Corollary~\ref{cor:defectscales}, which is the scale $a_{k_*}$ up to a
constant factor; for larger boxes with general boundary fields this
conditional estimate is open (Remark~\ref{rem:boxnonabelian}).
On the fibres of the cut-off average, at a background whose plaquettes are
at most $\kappa\le10^{-8}$, the gap $\frac1{52}$ of the averages\footnote{By the
computation of Remark~\ref{rem:blockgapsharp}, from a certificate of
T.~Romanov, this gap is at least $\frac{537}{5000}=0.1074$, within $0.09$ per
cent of the best constant on $\Z^4$, a floating-point value. No result of
the paper uses it.}
persists up
to a factor $1+O(\kappa)$, and the Hessian of the action along the fibre is
at least $\lambda(\frac1{26}-c\kappa)$, however far the links are from $I$
(Theorem~\ref{thm:smallfibre}). On a chart of the fibre with convex domain
the constrained law is log-concave for large $\lambda$, coarea factor
included, and satisfies a Brascamp--Lieb inequality with constant
$60/\lambda$ (Theorem~\ref{thm:fibrechart}); on a chart whose domain is a
product in the coordinates of the links other than the path links, the
covariances of local observables decay exponentially at a rate that
depends only on $G$ (Theorem~\ref{thm:chartdecay}). Off the chart the
fibre has only points with a large plaquette, and under the $\SU(2)$
Wilson measure their mass is small on most fibres
(Theorem~\ref{thm:offchart}). Along its private links the cut-off
average is a submersion with a constant that depends on nothing
(Lemma~\ref{lem:privatesubmersion}), and its law under Haar measure on them
has a bounded density, so a Peierls argument inside the fibre bounds that
mass on every fibre through a field whose plaquettes near the blocks are
small (Proposition~\ref{prop:calmfibre}). On every fibre, whatever the
boundary links, the same argument concentrates the law within any $t$ of the
least action of the fields whose averaging sites are near $I$
(Proposition~\ref{prop:everyfibre}); where that action is not small the
decay is open (Remark~\ref{rem:chartdecayopen}).
Whether some block map is coercive for all fields and composes across the
remaining scales is open.

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_logic.png}
\caption{The logical structure of the paper. Green: theorems at fixed
lattice spacing (P1 the gap for every compact simple group,
Theorem~\ref{thm:groups}, P2 the plaquette blocks for $\SU(2)$
and $\SU(3)$, P3 the cube condition and the averaged condition BP at strong
coupling, Corollary~\ref{cor:bpranges}). Blue: the proved
implications (I1)--(I3) of the continuum step, where (I1) takes either
(D) or the local form of BP (Theorem~\ref{thm:bplocal}). Red: their inputs, none of
which is proved along the continuum tuning. Each arrow joins an open input
to the implication that consumes it; no implication feeds its own input.}
\label{fig:logic}
\end{figure*}

\emph{Plan.} Sec.~\ref{sec:linefield} constructs the line field.
Sec.~\ref{sec:state} shows that a Dobrushin bound for the gauge-fixed
specification gives the full conclusion of Theorem~\ref{thm:su2}.
Secs.~\ref{sec:su2}, \ref{sec:plaqblocks}, \ref{sec:curvature},
\ref{sec:su3} and~\ref{sec:su3blocks} prove Theorems~\ref{thm:su2}--\ref{thm:su3blocks}, and
Sec.~\ref{sec:limits} measures what is left. Sec.~\ref{sec:bypass} proves
(I1)--(I3), Sec.~\ref{sec:inputs} states and measures their open inputs, and
Sec.~\ref{sec:blocks} poses the cube condition for block averages, composes the cut-off average
across scales at small fields and locates the large fields under the
Wilson measure. Sec.~\ref{sec:islands} proves what a labelling of the
blocks into good and bad gives for the cube condition, where the natural
labels fail, the explicit coupling past which the bad islands of one
scale are rarer than their entropy (Theorem~\ref{thm:islandthreshold}),
the ceiling below the scale of the cube that every chessboard bound for
these islands meets at every coupling (Theorem~\ref{thm:chessceiling}),
the fold across which the path-link law of a bad pair jumps (Proposition~\ref{prop:fold}) and the bounded response of its site (Theorem~\ref{thm:site}), the Jacobian condition of its relative chart near the identity (Theorem~\ref{thm:jholds}), the bounded response of the bad side of a projected block average with no hypothesis (Theorem~\ref{thm:projresponse}), the factorisation of two bad islands through one kernel (Theorem~\ref{thm:factorisation}) and the exponential decay of their comparison in the width of the good layer between them (Theorem~\ref{thm:layerbound}, Corollary~\ref{cor:twoislands}), and what the single-scale and the multiscale parts of (D) still need.
Sec.~\ref{sec:conclusion} sets out what is proved and what is open. The
appendices contain the
residue table of the line field, the comparison lemma and its version for
blocks, the blocks of the local Hessian inequality, the details of the
certified computation, the reconstruction of the transfer matrix with the
equivalence of a gap and exponential clustering
(Appendix~\ref{app:transfer}), the facts on spectral measures and on the
character expansion that the continuum step uses
(Appendices~\ref{app:spectral} and~\ref{app:characters}), the Haar measure
of $\SU(2)$ (Appendix~\ref{app:haar}), and a complete
proof of the sharp quarter for the single-link law of $\SU(2)$
(Appendices~\ref{app:sharp}--\ref{app:bessel}), so that the paper does not
depend on our earlier one for any step.

\section{The line field}\label{sec:linefield}

Write $e_0,\dots,e_3$ for the unit vectors of $\Z^4$ and $(x,\mu)$ for the
link from $x$ to $x+e_\mu$. A \emph{direction field} is a map
$\sigma:\Z^4\to\{0,1,2,3\}$; its links are $F=\{(x,\sigma(x)):x\in\Z^4\}$. At
each site put $\pi_x(\mu)=\sigma(x+e_\mu)$. The plaquette at $x$ in the plane
$\{\mu,\nu\}$ has the links $(x,\mu)$, $(x+e_\mu,\nu)$, $(x+e_\nu,\mu)$,
$(x,\nu)$, so it contains
\begin{equation}\label{eq:count}
[\sigma(x)\in\{\mu,\nu\}]+[\pi_x(\mu)=\nu]+[\pi_x(\nu)=\mu]
\end{equation}
links of $F$.

\begin{lemma}\label{lem:cycle}
Every plaquette of $\Z^4$ contains exactly one link of $F$ if and only if, at
every site $x$, $\pi_x$ fixes $\sigma(x)$ and permutes the other three
directions cyclically.
\end{lemma}

\begin{proof}
Fix $x$, let $s=\sigma(x)$ and let $R$ be the set of the other three
directions. For a plane $\{s,\nu\}$ the count~\eqref{eq:count} is $1+[\pi_x(s)
=\nu]+[\pi_x(\nu)=s]$; it equals one for all $\nu\in R$ exactly when
$\pi_x(s)=s$ and $\pi_x(\nu)\ne s$ for $\nu\in R$, that is, when $\pi_x$ fixes
$s$ and maps $R$ into $R$. For a plane $\{\mu,\nu\}\subset R$ the count is
$[\pi_x(\mu)=\nu]+[\pi_x(\nu)=\mu]$. Draw an arrow $\mu\to\pi_x(\mu)$ for every
$\mu\in R$ with $\pi_x(\mu)\in R\setminus\{\mu\}$. Each vertex of $R$ has at most
one outgoing arrow, and the condition says that each of the three pairs of
$R$ carries exactly one arrow. Three arrows on three vertices with out-degree
at most one give out-degree exactly one everywhere, and a tournament on three
vertices with all out-degrees one is a directed three-cycle.
\end{proof}

From now on $\sigma$ is the field of period two given in
Table~\ref{tab:sigma} of Appendix~\ref{app:table}, read from $x$ modulo two.
The table lists $\pi_x$ at each of the sixteen residue classes; in each row
$\pi_x$ fixes $\sigma(x)$ and is a three-cycle on the rest, so every plaquette
contains exactly one link of $F$ by Lemma~\ref{lem:cycle}.\footnote{There are
exactly eight period-two direction fields with this property, all equivalent
to $\sigma$ under the symmetries of the lattice. A field with one fixed link
at every site and one in every plaquette exists only in four dimensions: a
link lies in $2(d-1)$ plaquettes and a site carries $d(d-1)/2$ of them, and
$2(d-1)=d(d-1)/2$ forces $d=4$. The statements of this section are also
checked in the Lean certificate of the archive.}

\begin{lemma}\label{lem:structure}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $F$ is a disjoint union of bi-infinite straight lines, one through
every site: every site has exactly one outgoing and one incoming link of $F$,
and both point in the direction $\sigma(x)$.
\item For every box $\Lambda$ (a product of four finite intervals, with the
links and plaquettes it contains), $F\cap E(\Lambda)$ is a disjoint union of
segments, hence a forest.
\item A link $e=(x,\mu)\notin F$ lies in six plaquettes. Four of them contain
a link of $F$ that shares an end point with $e$, and these lie in the planes
$\{\mu,\sigma(x)\}$ and $\{\mu,\pi_x(\mu)\}$. In the other two, which lie in
the remaining plane $\{\mu,\rho\}$, the link of $F$ is opposite to $e$.
\item Every link outside $F$ shares a plaquette with exactly twelve other
links outside $F$, two in each of its plaquettes.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\pi_x$ fixes $\sigma(x)$, $\sigma(x+e_{\sigma(x)})=\sigma(x)$.
Because $\sigma$ has period two, $x-e_\mu\equiv x+e_\mu$, so also
$\sigma(x-e_{\sigma(x)})=\sigma(x)$, and the link $(x-e_{\sigma(x)},\sigma(x))$ is
in $F$. Conversely, if $(x-e_\nu,\nu)\in F$, then $\sigma(x-e_\nu)=\nu$, and
straightness at $x-e_\nu$ gives $\sigma(x)=\nu$. So the incoming link is unique
and continues the outgoing one.

(ii) A line meets a box in a segment, and distinct lines are disjoint.

(iii) The plaquettes of $e$ are, for each $\nu\ne\mu$, the one at $x$ and the
one at $x-e_\nu$ in the plane $\{\mu,\nu\}$. A link of $F$ sharing an end point
with $e$ is the outgoing or the incoming link of $F$ at $x$ or at $x+e_\mu$.
At $x$ both point in the direction $s=\sigma(x)\ne\mu$, and they lie in the
plaquettes at $x$ and at $x-e_s$ in the plane $\{\mu,s\}$. At $x+e_\mu$ both
point in the direction $t=\pi_x(\mu)$, which lies in $R\setminus\{\mu\}$ because
$\pi_x$ is a three-cycle on $R$, and they lie in the plaquettes at $x$ and at
$x-e_t$ in the plane $\{\mu,t\}$. These four plaquettes are distinct because
$s\ne t$. Each plaquette contains exactly one link of $F$, so in the two
plaquettes of the third plane $\{\mu,\rho\}$ the link of $F$ is a link of
direction $\mu$ or $\rho$ not touching $e$; the links of direction $\rho$ in
such a plaquette touch $e$, so it is the opposite link.

(iv) Each of the six plaquettes contains $e$, one link of $F$ and two other
links, and two distinct links share at most one plaquette.
\end{proof}

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_linefield.png}
\caption{(a) The line field in the slice $x_3=0$ of a box of side three.
Thick red segments are the links of $F$ in the directions $0,1,2$, with a dot
marking the direction of travel; an orange ring marks a site whose line
leaves the slice in direction~$3$. Every line is straight
(Lemma~\ref{lem:structure}(i)), and the segments that leave the box are its
boundary stubs. (b) One plaquette with its fixed link $e_1$. The weights are
those of the local inequality of Lemma~\ref{lem:local} for the three free
links: $\frac{21}{10}$ on the two links adjacent to $e_1$ and $\frac54$ on the
opposite one. The two purple corners are the ones that enter the corner
form~\eqref{eq:corner} once $Y_1=0$.}
\label{fig:linefield}
\end{figure*}

\section{Gauge fixing and the free-boundary state}\label{sec:state}

Let $G\subset\U(N)$ be compact with Haar measure $dU$, and let $\Lambda$ be a
box. The Wilson measure with free boundary is
\[
W_\Lambda(dQ)=\frac1{Z_\Lambda}\exp\Bigl(N\beta\sum_{p\in P(\Lambda)}\ReTr
Q_p\Bigr)\prod_{e\in E(\Lambda)}dQ_e .
\]
The measure is invariant under the gauge transformations $Q_{(x,y)}\mapsto
g_xQ_{(x,y)}g_y^{-1}$ with $g\in G^\Lambda$. Call the links outside $F$ \emph{active} and
write $A$ for their set. For a function $O$ of the links, $O^F$ is $O$ with
every link of $F$ set to the identity.

\begin{lemma}[Gauge fixing]\label{lem:gaugefix}
Let $\mu^F_\Lambda$ be the probability measure on $G^{A\cap E(\Lambda)}$
whose density with respect to Haar measure is proportional to
$\exp(N\beta\sum_{p\in P(\Lambda)}\ReTr Q^F_p)$. For every gauge-invariant $O$ on $G^{E(\Lambda)}$,
\[
W_\Lambda(O)=\mu^F_\Lambda(O^F).
\]
\end{lemma}

\begin{proof}
Each segment of $F\cap E(\Lambda)$ is a path $x_0,x_1,\dots,x_k$ along one
direction. Given the variables on $F$, put $g_{x_0}=1$ and $g_{x_{i+1}}=
g_{x_i}Q_{(x_i,x_{i+1})}$ on every segment. The transformed field has $Q^g_e
=1$ on $F\cap E(\Lambda)$, and for fixed values on $F$ the map $Q_A\mapsto
Q^g_A$ is a product of left and right translations, which preserves Haar
measure. Gauge invariance of the action and of $O$ and the change of
variables give the claim.
\end{proof}

No leftover holonomy appears because $F\cap E(\Lambda)$ is a forest. The
measures $\mu^F_\Lambda$ are finite-volume versions of the specification
$\gamma^F$ on $G^A$: for $e\in A$, $\gamma^F_e$ resamples $Q_e$ from the law
with density proportional to $\exp(N\beta\sum_{p\ni e}\ReTr Q^F_p)$ given all
other active links. No infinite-volume gauge transformation is performed;
$\gamma^F$ is a specification in its own right. Fix a metric $\delta$ on $G$
of diameter $D$ that is bi-invariant (for $\SU(2)$ the chordal metric on
$S^3$, $D=2$; for $\SU(N)$ the Hilbert--Schmidt distance). The Kantorovich
coefficient of $e'$ on $e$ is
\[
C_{ee'}=\sup\frac{W_1\bigl(\gamma^F_e(\cdot\mid Q),\gamma^F_e(\cdot\mid
Q')\bigr)}{\delta(Q_{e'},Q'_{e'})},
\]
the supremum over pairs of configurations that differ only at $e'$. It
vanishes unless $e$ and $e'$ share a plaquette.

\begin{proposition}\label{prop:state}
Suppose that every row and every column of $(C_{ee'})$ sums to at most
$\alpha<1$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\gamma^F$ has exactly one Gibbs measure $\mu_F$;
\item for every gauge-invariant local $O$ the limit $\omega(O)=\lim
W_\Lambda(O)$ exists along every sequence of boxes exhausting $\Z^4$ and
equals $\mu_F(O^F)$;
\item $\omega$ is invariant under translations and the hypercubic group;
\item if $\beta\ge0$, $\omega$ is reflection positive for reflections in
hyperplanes through sites and in hyperplanes bisecting links;
\item for gauge-invariant local $O,O'$ with $O$ Lipschitz in each link,
$|\Cov_\omega(O,O')|\le C_{O,O'}e^{-\lambda\dist(O,O')}$ for every
$\lambda<-\log\alpha$;
\item if $\beta\ge0$, the transfer matrix of $\omega$ has spectral gap at
least $-\log\alpha$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Gibbs measures exist by compactness, and the comparison lemma of
Appendix~\ref{app:comparison} with $S=\emptyset$ shows that any two coincide.

(ii) Extend $\mu^F_\Lambda$ by Haar measure on the active links outside
$\Lambda$, and let $S$ be the set of active links with a plaquette outside
$P(\Lambda)$; this includes every active link outside $E(\Lambda)$. For an
active link $e\notin S$ all six plaquettes of $e$ lie in $P(\Lambda)$, so the
conditional law of $Q_e$ under the extended measure is $\gamma^F_e$. Let $T$
be the support of $O^F$ and $\lambda<-\log\alpha$. The comparison lemma with
weights $e^{-\lambda\dist(\cdot,T)}$ gives
\[
|\mu^F_\Lambda(O^F)-\mu_F(O^F)|\le L\,\frac{\theta D}{1-\theta}
\sum_{z\in S}e^{-\lambda\dist(z,T)},
\]
with $\theta=\alpha e^\lambda<1$ and $L$ a Lipschitz constant of $O^F$; the
sum is at most $C_TR^3e^{-\lambda R}$ when $R$ is the distance from $T$ to the
complement of $\Lambda$. For $O$ continuous but not Lipschitz, approximate
uniformly. Lemma~\ref{lem:gaugefix} gives $W_\Lambda(O)=\mu^F_\Lambda(O^F)$.

(iii) $W_\Lambda(\tau_vO)=W_{\Lambda-v}(O)$, and the boxes $\Lambda-v$ also
exhaust $\Z^4$; by (ii) the limit does not depend on the sequence. The line
field is a device for computing $W_\Lambda$ and is never shifted. The same
argument applies to the hypercubic group.

(iv) For $\beta\ge0$ the measure $W_\Lambda$ is reflection positive for every
box symmetric under the reflection~\cite{OSei78}, and reflection positivity
passes to the limit along such boxes, which is $\omega$ by (ii).

(v) $\Cov_\omega(O,O')=\Cov_{\mu_F}(O^F,O'^F)$, and setting the links of $F$
to the identity keeps the Lipschitz property. The bound is
Corollary~\ref{cor:decay}.

(vi) Let $\vartheta$ be a time reflection and $\tau_t$ a time translation.
For gauge-invariant local $O$ that are Lipschitz in each link, (v) gives
$|\omega(\vartheta(\bar O)\tau_tO)-|\omega(O)|^2|\le C_Oe^{-\lambda t}$. On
the support of $O$ these functions are dense in the gauge-invariant part of
$L^2(\omega)$: gauge-invariant functions are functions on the compact
quotient of $G^{E}$ by the gauge group, Lipschitz functions for the quotient
metric are dense in $L^2$ of every finite measure on it, and they lift to
gauge-invariant Lipschitz functions. By Proposition~\ref{prop:gapdecay} the spectrum
of the transfer matrix on the complement of the vacuum lies in
$[0,e^{-\lambda}]$, for every $\lambda<-\log\alpha$.
\end{proof}

The proposition replaces the torus limits and the uniqueness of the
ungauged Gibbs measure used in~\cite[Thm.~F]{BB26a} by the free-boundary
limit, which has all the properties the reconstruction of the transfer
matrix needs.\footnote{On a torus the line field closes up into cycles, and
the holonomies along them cannot be removed by a gauge transformation; the
argument never uses a torus. The state $\omega$ is defined only on
gauge-invariant observables, which is all that the Osterwalder--Schrader
reconstruction~\cite{OS73,OS75,OSei78} uses.}

\section{SU(2) up to one third}\label{sec:su2}

\begin{proof}[Proof of Theorem~\ref{thm:su2}]
Identify $\SU(2)$ with the unit quaternions and use the chordal metric. For an
active link $e$ and a plaquette $p\ni e$, the staple $s_p$ is the product of the
other three link variables in the order that makes $\operatorname{Re}(Q_es_p)
=\frac12\Tr Q_p$, with links of $F$ equal to one. Since $N\beta\ReTr Q_p=
4\beta\ip{Q_e}{\bar s_p}$ in $\R^4$, the conditional law of $Q_e$ is the von
Mises--Fisher law $\nu_b(dx)\propto e^{\ip xb}dx$ on $S^3$ with $b=4\beta
\sum_{p\ni e}\bar s_p$. Changing a partner $e'$ by $\delta$ in the chordal
metric changes one staple by an isometric image of that displacement, so $b$
moves by $4|\beta|\delta$, and the sharp quarter (Theorem~\ref{q-thm:quarter}),
$W_1(\nu_b,\nu_{b'})\le\frac14|b-b'|$, gives $C_{ee'}\le|\beta|$. By
Lemma~\ref{lem:structure}(iv) every row and column has twelve nonzero
entries, so $\alpha\le12|\beta|=3|\beta_W|$. Proposition~\ref{prop:state}
applies for $|\beta_W|<\frac13$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ceiling}]
For the line field, every staple of an active link contains two active
links, so the six staples can be chosen with sum zero while the staple
through a given partner $e'$ moves freely. At $b=0$ the derivative of $\nu_b$
in the direction $h$ has Kantorovich norm $\frac14|h|$ by Lemma~\ref{q-lem:rate}(i),
so $C_{ee'}=|\beta|$ exactly, and every row sum is $12|\beta|=3|\beta_W|$.

Now let $F'$ be any forest and $C'$ the matrix of the statement. Suppose a
positive weight $w$ satisfies $C'w\le\alpha w$. For a box $\Lambda_n$ of side
$n$ let $C_n$ be the principal submatrix on the active links of $E(\Lambda_n)$;
then $C_nw\le\alpha w$ on these links, and the Collatz--Wielandt inequality
for nonnegative matrices gives $\rho(C_n)\le\alpha$. Since $C_n$ is symmetric,
$\rho(C_n)$ is at least the mean row sum. The box has $4n^4-O(n^3)$ links and
$n^4$ sites, and a forest has fewer links than sites, so the number $a$ of
active links is at least $3n^4-O(n^3)$. Let $a_p$ be the number of active
links of the plaquette $p$; the box has $P=6n^4-O(n^3)$ plaquettes and
$\sum_pa_p=6a-O(n^3)$. Two links share at most one plaquette, so the row
sums add up to $|\beta|\sum_pa_p(a_p-1)$, and by convexity
\[
\frac{|\beta|}a\sum_pa_p(a_p-1)\ge\frac{|\beta|P}a\,\bar a(\bar a-1)
=6|\beta|(\bar a-1)-o(1),
\]
with $\bar a=\sum_pa_p/P=6a/P-o(1)\ge3-o(1)$. Hence $\alpha\ge12|\beta|-o(1)$
for every $n$, and $\alpha\ge12|\beta|=3|\beta_W|$.
\end{proof}

Without gauge fixing the same count gives eighteen partners and the ceiling
$\beta_W=\frac29$ of~\cite[Prop.~13]{BB26a}; the temporal gauge, a family of
lines in one direction, leaves fourteen. The line field is optimal among
forests: twelve is the mean number of partners forced by the number of free
links, and it is attained at every link.

\section{SU(2) past one third: plaquette blocks}\label{sec:plaqblocks}

Throughout this section $G=\SU(2)$ is the group of unit quaternions with
the chordal metric $|x-y|$, $\bar x$ is the conjugate, $\ip xy=\operatorname{Re}
(x\bar y)$ is the inner product of $\R^4$, and $dx$ is the normalised Haar
measure on $S^3$. Left and right multiplication by unit quaternions and
conjugation are isometries, and $\operatorname{Re}(xyz)=\operatorname{Re}
(yzx)=\ip y{\bar z\bar x}$. Put
\[
Z_0(c)=\int_{S^3}e^{\ip cx}dx=\sum_{j\ge0}\frac{(|c|^2/4)^j}{j!\,(j+1)!},
\qquad c\in\R^4,
\]
let $\nu_c(dx)\propto e^{\ip cx}dx$ be the von Mises--Fisher law, and write
$g=\log Z_0$, so that $\nabla g(c)$ is the mean and $\Hess g(c)$ the
covariance of $\nu_c$.

\subsection{The blocks}

Let $\mathcal B$ be the set of plaquettes at $x$ in the plane $\{0,1\}$ with
$x_0\equiv x_1$ and in the plane $\{2,3\}$ with $x_2\equiv x_3$, congruences
modulo two (Table~\ref{tab:plaqblocks} of Appendix~\ref{app:plaqblocks} lists
them modulo $2\Z^4$, and Fig.~\ref{fig:plaqblocks} draws them). A
\emph{block plaquette} is a plaquette of $\mathcal B$, and its \emph{block}
is the set of its three active links.

\begin{lemma}\label{lem:plaqblocks}
The set $\mathcal B$ is invariant under translations by $2\Z^4$ and:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the blocks partition the active links;
\item every plaquette $p\notin\mathcal B$ meets three distinct blocks, one in
each of its active links;
\item every active link lies in exactly five plaquettes outside $\mathcal B$,
so it shares a plaquette outside $\mathcal B$ with exactly ten active links,
none of them in its own block;
\item if an active link $j$ and a link of a block $B$ lie in a common
plaquette outside $\mathcal B$, then every link of $B$ has its midpoint
within distance $2$ of the midpoint of $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Invariance under $2\Z^4$ is clear from the congruences. We use one fact
throughout: two distinct links lie in at most one common plaquette, since
they span it.

Every link lies in exactly one plaquette of $\mathcal B$. Indeed, a link
$(y,\mu)$ with $\mu\in\{0,1\}$ lies in no plaquette of the plane $\{2,3\}$,
and in exactly two of the plane $\{0,1\}$, those at $y$ and at $y-e_\nu$,
where $\nu$ is the other element of $\{0,1\}$. The base points $y$ and
$y-e_\nu$ differ only in the coordinate $\nu$, so $y_0-y_1$ has opposite
parities at the two, and exactly one of them satisfies $x_0\equiv x_1$. The
directions $2,3$ are treated in the same way. Every plaquette of $\Z^4$
contains exactly one link of $F$ (Lemma~\ref{lem:cycle}), so a block
plaquette contains three active links, and every active link lies in exactly
one block. This is (i).

(ii) Let $p\notin\mathcal B$ have active links $e_1,e_2,e_3$, and let $q_i$ be
the block plaquette of $e_i$. Then $q_i\ne p$, so $q_i\cap p=\{e_i\}$ by the
fact above. If $q_i=q_k$ with $i\ne k$, then $e_i,e_k$ lie in the two
distinct plaquettes $p$ and $q_i$, which is impossible. So the three blocks are
distinct, and each meets $p$ in one link.

(iii) An active link $e$ lies in six plaquettes (Lemma~\ref{lem:structure}), and
by (i) exactly one of them is in $\mathcal B$. Each of the other five
contains two further active links. These ten links are distinct, because a
link other than $e$ shares at most one plaquette with $e$, and none lies in
the block of $e$, because a link $f$ of that block sharing the
plaquette $p\notin\mathcal B$ with $e$ would put $e,f$ in the two distinct
plaquettes $p$ and the block plaquette of $e$.

(iv) Let $f\in B$ share the plaquette $p\notin\mathcal B$ with $j$. Two links
of one unit square have midpoints at distance $2^{-1/2}$ or $1$, so the
midpoint of $j$ is within distance $1$ of that of $f$, and the midpoint of
$f$ is within distance $1$ of that of every link of its block plaquette. The
triangle inequality gives the bound $2$.
\end{proof}

\begin{figure*}[t]
\centering
\includegraphics[width=0.82\textwidth]{figures/fig_plaqblocks.png}
\caption{Block plaquettes, shaded, in (a) a plane $\{0,1\}$ and (b) a plane
$\{2,3\}$: the plaquettes at $x$ with $x_0\equiv x_1$, respectively
$x_2\equiv x_3$, modulo two. Red links belong to the line field $F$; a filled
dot marks a site whose line runs in the plane, an open dot one whose line
leaves it. The shaded squares form a checkerboard, so every link of the plane
borders exactly one of them, and every square contains exactly one red link
(Lemma~\ref{lem:cycle}); hence each block plaquette carries three active
links and the blocks partition the active links
(Lemma~\ref{lem:plaqblocks}(i)).}
\label{fig:plaqblocks}
\end{figure*}

Fix a block plaquette $p$ with active links $e_1,e_2,e_3$. Reading the
plaquette product cyclically and deleting its fixed link, $\frac12\Tr Q_p=
\operatorname{Re}(y_1y_2y_3)$, where $y_i$ is $Q_{e_i}$ or $Q_{e_i}^{-1}$.
Every other plaquette containing $e_i$ meets the block only in $e_i$ by
Lemma~\ref{lem:plaqblocks}(ii) and contributes $4\beta\ip{y_i}{\bar s}$ to
the exponent, where $s$ is the staple of $y_i$ in it. Hence the conditional
law of the block given all other active links is
\begin{equation}\label{eq:blocklaw}
\mu_b(dy)\propto\exp\Bigl(\sum_{i=1}^3\ip{y_i}{b_i}+4\beta\operatorname{Re}
(y_1y_2y_3)\Bigr)dy_1\,dy_2\,dy_3,
\end{equation}
with $b_i$ the sum of $4\beta\bar s$ over the five staples, so that
$|b_i|\le20|\beta|$. Inversion is an isometry of $S^3$ and preserves Haar
measure, so we may work with $y$ instead of $Q$. On $(S^3)^3$ we use the
metric $d(y,y')=\sum_i|y_i-y'_i|$.

\subsection{The sensitivity of one block}

Let $\lambda_*$ and $\tau$ be a lower and an upper bound for the
eigenvalues of $\Hess g(c)$ on the ball $|c|\le24|\beta|$, and $M$ an upper
bound there for the norm of the third derivative $D^3g(c)$ as a trilinear
form. Put
\begin{equation}\label{eq:blockconst}
\begin{gathered}
w=8\beta^2(\tau-\lambda_*),\qquad s=\tfrac14+(e^w-1)e^w\sqrt{\tau/3},\\
C=4|\beta|sA+\tfrac{320}3|\beta|^3Me^w,\qquad
K=\frac{(1+|\beta|)\,s}{1-C},
\end{gathered}
\end{equation}
assuming $C<1$, where $A$ is an upper bound for $|\nabla g(c)|$ on the ball
$|c|\le20|\beta|$.

\begin{lemma}\label{lem:tilt}
Let $\nu$ be a probability measure and $\lambda=e^R\nu/\nu(e^R)$ with
$\operatorname{osc}R\le\omega$. For bounded $f,h$,
\[
\Cov_\lambda(f,h)\le\Cov_\nu(f,h)+(e^\omega-1)e^\omega\,\mathrm{sd}_\nu(f)
\,\mathrm{sd}_\nu(h).
\]
\end{lemma}

\begin{proof}
We may assume $0\le R\le\omega$. The density $\rho=e^R/\nu(e^R)$ lies in
$[e^{-\omega},e^\omega]$, so $\delta=\|\rho-1\|_\infty\le e^\omega-1$. With
$\tilde f=f-\nu f$ and $\tilde h=h-\nu h$,
\[
\begin{split}
\Cov_\lambda(f,h)-\Cov_\nu(f,h)={}&\nu\bigl((\rho-1)\tilde f\tilde h\bigr)\\
&-\nu\bigl((\rho-1)\tilde f\bigr)\,\nu\bigl((\rho-1)\tilde h\bigr),
\end{split}
\]
and the right side is at most $(\delta+\delta^2)\,\mathrm{sd}_\nu(f)\,
\mathrm{sd}_\nu(h)$ by the Cauchy--Schwarz inequality.
\end{proof}

\begin{lemma}\label{lem:onesite}
Let $\beta\ge0$, $a,c_0\in\R^4$ with $|a|,|c_0|\le20\beta$, and
\[
\kappa(dx)\propto\exp\bigl(\ip xa+g(c_0+4\beta\bar x)\bigr)dx
\quad\text{on }S^3 .
\]
For every $1$-Lipschitz $f$ and every $h\in\R^4$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Cov_\kappa(f,\ip xh)\le s|h|$;
\item if $\kappa'$ is the law with $c_0'$ in place of $c_0$ and
$|c_0'|=|c_0|=\rho$, then $|\kappa(f)-\kappa'(f)|\le(8\beta s\varphi'(\rho^2)
+\frac{16}3\beta^2Me^w)|c_0-c_0'|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Taylor's formula at $c_0$ gives $g(c_0+4\beta u)=g(c_0)+4\beta\ip{\nabla
g(c_0)}u+R(u)$ with $R(u)=8\beta^2\Hess g(\xi)(u,u)$ for some $\xi$ on the
segment, $|\xi|\le24\beta$. For $u=\bar x$ of norm one, $R(\bar x)\in[8\beta^2
\lambda_*,8\beta^2\tau]$, so $\operatorname{osc}R\le w$. Since $\ip{\nabla
g(c_0)}{\bar x}=\ip x{\overline{\nabla g(c_0)}}$, $\kappa$ is the tilt
$e^{R}\nu/\nu(e^R)$ of $\nu=\nu_c$ with $c=a+4\beta\overline{\nabla g(c_0)}$.
The sharp quarter, Theorem~\ref{q-thm:quarter}, gives $\Cov_\nu(f,\ip xh)=\frac{d}{dt}
\nu_{c+th}(f)\le\frac14|h|$. A function that is $1$-Lipschitz for the
chordal metric is $1$-Lipschitz for the geodesic one, so $|\nabla f|\le1$
almost everywhere and the Poincar\'e inequality of Lemma~\ref{q-lem:vmf}
gives $\mathrm{sd}_\nu(f)\le1/\sqrt3$; and $\mathrm{sd}_\nu\ip xh\le\sqrt\tau|h|$
because $|c|\le|a|+4\beta\le24\beta$. Lemma~\ref{lem:tilt} gives (i). The
same argument applies to every law $e^{R'}\nu_{c'}/\nu_{c'}(e^{R'})$ with
$|c'|\le24\beta$ and $\operatorname{osc}R'\le w$.

(ii) We interpolate the exponents rather than the field. For $t\in[0,1]$
let $\kappa_t\propto\exp\bigl(\ip xa+(1-t)g(c_0+4\beta\bar x)+tg(c'_0+4\beta
\bar x)\bigr)dx$, so that $\kappa_0=\kappa$, $\kappa_1=\kappa'$ and
$\frac d{dt}\kappa_t(f)=\Cov_{\kappa_t}(f,D)$ with $D(x)=g(c'_0+4\beta\bar x)-
g(c_0+4\beta\bar x)$. Write $g(c+4\beta u)=g(c)+4\beta\ip{\nabla g(c)}u+R_c(u)$
as in (i), for $c\in\{c_0,c'_0\}$. Then $\kappa_t$ is the tilt of $\nu_{c_t}$,
$c_t=a+4\beta\,\overline{(1-t)\nabla g(c_0)+t\nabla g(c'_0)}$, by
$R_t=(1-t)R_{c_0}+tR_{c'_0}$, with $\operatorname{osc}R_t\le w$ and $|c_t|\le
24\beta$ because $|\nabla g|\le1$; so (i) holds for $\kappa_t$, and the
density of $\kappa_t$ with respect to $\nu_{c_t}$ is at most $e^w$. Up to a
constant, $D(x)=\ip xh+N(\bar x)$ with $h=4\beta\,\overline{\nabla g(c'_0)-\nabla
g(c_0)}$ and $N=R_{c'_0}-R_{c_0}$. Since $\nabla g(c)=2\varphi'(|c|^2)c$ and
$|c_0|=|c'_0|=\rho$, $|h|=8\beta\varphi'(\rho^2)|c_0-c'_0|$, and by (i) the
linear part contributes at most $s|h|$. For the rest, $\nabla N(u)=16\beta^2
\int_0^1\bigl(\Hess g(c'_0+4\beta\sigma u)-\Hess g(c_0+4\beta\sigma u)\bigr)u\,
d\sigma$, both arguments in the convex ball $|c|\le24\beta$, so $N$ is
$L$-Lipschitz on the unit ball with $L=16\beta^2M|c_0-c'_0|$. With $\nu=
\nu_{c_t}$ and the Poincar\'e inequality of Lemma~\ref{q-lem:vmf} again,
$\Var_{\kappa_t}(N)\le\kappa_t((N-\nu N)^2)\le e^w\Var_\nu(N)\le e^wL^2/3$,
and in the same way $\Var_{\kappa_t}(f)\le e^w/3$. So
$\Cov_{\kappa_t}(f,N)\le e^wL/3$. Integrating over $t$ gives (ii).
\end{proof}

\begin{lemma}\label{lem:blockK}
Let $C<1$. If $b$ and $b'$ satisfy $|b_i|,|b'_i|\le20|\beta|$ and differ
only in one coordinate $b_i$, then
\[
W_1(\mu_b,\mu_{b'})\le K\,|b_i-b'_i|
\]
in the metric $d$.
\end{lemma}

\begin{proof}
The map $y_1\mapsto-y_1$ turns $\mu_b$ for $\beta$ into the law for $-\beta$
with $b_1$ replaced by $-b_1$ and is an isometry, so we may take $\beta\ge0$;
the cyclic symmetry of $\operatorname{Re}(y_1y_2y_3)$ lets us take $i=1$. Let
$f$ be $1$-Lipschitz for $d$ and $\varepsilon=|b_1-b'_1|$.

\emph{The middle link.} Given $y_1,y_3$, the law of $y_2$ is $\nu_c$ with $c=
b_2+4\beta\,\overline{y_3y_1}$, which does not involve $b_1$. Changing $y_1$
by $\eta$ moves $c$ by $4\beta\eta$, and the sharp quarter moves $\nu_c$ by at
most $\beta\eta$ in $W_1$. Hence $F(y_1,y_3)=\E[f\mid y_1,y_3]$ is
$(1+\beta)$-Lipschitz in each variable, and $\mu_b(f)=\mu^{13}_b(F)$, where
$\mu^{13}_b$ is the law of $(y_1,y_3)$:
\[
\mu^{13}_b\propto e^{\ip{y_1}{b_1}+\ip{y_3}{b_3}}Z_0\bigl(b_2+4\beta\,
\overline{y_3y_1}\bigr).
\]
Since $|b_2+4\beta\overline{y_3y_1}|=|b_2y_3+4\beta\bar y_1|=|y_1b_2+
4\beta\bar y_3|$, its conditional laws are
\[
\begin{split}
\kappa_1(dy_1\mid y_3)&\propto e^{\ip{y_1}{b_1}+g(b_2y_3+4\beta\bar y_1)}dy_1,\\
\kappa_3(dy_3\mid y_1)&\propto e^{\ip{y_3}{b_3}+g(y_1b_2+4\beta\bar y_3)}dy_3,
\end{split}
\]
both of the form of Lemma~\ref{lem:onesite}, with $|c_0|=|b_2|$.

\emph{Two sites.} Integrating Lemma~\ref{lem:onesite}(i) along the segment
from $b_1$ to $b'_1$ gives $W_1(\kappa_1,\kappa'_1)\le s\varepsilon$ for the
same $y_3$. Moving $y_3$ to $y'_3$ replaces $c_0=b_2y_3$ by $c'_0=b_2y'_3$,
of the same norm $\rho=|b_2|\le20\beta$ and with $|c_0-c'_0|=\rho|y_3-y'_3|$.
Since $\rho\cdot2\varphi'(\rho^2)=|\nabla g(c_0)|\le A$,
Lemma~\ref{lem:onesite}(ii) gives $W_1(\kappa_1(\cdot\mid y_3),\kappa_1(
\cdot\mid y'_3))\le(4\beta sA+20\beta\cdot\frac{16}3\beta^2Me^w)|y_3-y'_3|=
C|y_3-y'_3|$, and the same for $\kappa_3$, which does not depend on $b_1$. Let $\pi$ be a coupling of $\mu^{13}_b$ and $\mu^{13}_{b'}$
minimising $d_1+d_3$, $d_k=\E_\pi|y_k-y'_k|$. Replacing $(y_1,y'_1)$ by an
optimal coupling of $\kappa_1(\cdot\mid y_3)$ and $\kappa'_1(\cdot\mid y'_3)$
keeps a coupling, so minimality gives $d_1\le s\varepsilon+Cd_3$; in the
same way $d_3\le Cd_1$. Hence $d_1\le s\varepsilon/(1-C^2)$ and
\[
|\mu_b(f)-\mu_{b'}(f)|\le(1+\beta)(d_1+d_3)\le\frac{(1+\beta)s}{1-C}
\,\varepsilon=K\varepsilon .\qedhere
\]
\end{proof}

\subsection{The constants}

\begin{lemma}\label{lem:vmfconst}
Write $g(c)=\varphi(|c|^2)$ and $r=|c|$. For $c\ne0$ the eigenvalues of
$\Hess g(c)$ are $2\varphi'(r^2)$, three times, and $2\varphi'(r^2)+4r^2
\varphi''(r^2)$, and the norm of $D^3g(c)$ is
\[
\max\Bigl(|P+\Gamma|,\tfrac23|P|\Bigr),\qquad P=12r\varphi''(r^2),\quad
\Gamma=8r^3\varphi'''(r^2).
\]
On the ball $r\le2.088$ every eigenvalue of $\Hess g$ lies between
$0.15435$ and $\frac14$, and the norm of $D^3g$ is at most $0.1071$; on
the ball $r\le1.74$, $|\nabla g|\le0.38944$.
\end{lemma}

\begin{proof}
Differentiating $\varphi(|c|^2)$ gives $D^2g(v,v)=2\varphi'|v|^2+4\varphi''
\ip cv^2$ and $D^3g(v,v,v)=12\varphi''\ip cv|v|^2+8\varphi'''\ip cv^3$. For
$|v|=1$ and $t=\ip{c/r}v\in[-1,1]$ the cubic form is $Pt+\Gamma t^3$, whose
largest absolute value is attained at $t=\pm1$ or at an interior critical
point, where it equals $\frac23|P||t|\le\frac23|P|$; by Banach's
theorem~\cite{Ban38} the supremum of a symmetric trilinear form on the
diagonal of the unit sphere is its norm.

The numbers follow from the Bessel ratio $A=I_2/I_1$ of
Lemma~\ref{q-lem:moments}. Since $Z_0(c)=2I_1(r)/r$, the radial derivative
of $g$ is $A(r)$, so $2r\varphi'(r^2)=A(r)$ and $|\nabla g(c)|=A(r)$.
Differentiating $2\varphi'(r^2)=A/r$ in $r$ gives $4r\varphi''(r^2)=
(rA'-A)/r^2$, so the eigenvalues are $A/r$, three times, and $A'$, and
$P=3(rA'-A)/r^2$; differentiating once more gives $4\varphi''+8r^2\varphi'''
=A''/r-2(rA'-A)/r^3$, so $\Gamma=A''-P$ and $P+\Gamma=A''$. Write
$\kappa=r$, $u=1+\sqrt{\kappa^2+9}$ and $v=\frac32+\sqrt{\kappa^2+25/4}$, so
that $\kappa^2=(u-4)(u+2)=(v-4)(v+1)$. By Lemma~\ref{q-lem:moments}(ii)
and~(iv), $\kappa/v\le A\le\kappa/u$, and $A'=1-A^2-3A/\kappa$.

\emph{Eigenvalues.} By Lemma~\ref{q-lem:moments}(iii), $A'\le A/\kappa\le
\frac14$; at $c=0$, $\Hess g=\frac14I$. The function $1-a^2-3a/\kappa$
decreases in $a\ge0$, so $A'\ge1-\kappa^2/u^2-3/u=(8-u)/u^2$, and
$(8-u)/u^2$ decreases in $u\in[4,8]$, hence in $\kappa$. At $\kappa=2.088$,
$\kappa^2+9=13.359744<3.6551^2$, so $u<4.6551$ and $(8-u)/u^2>3.3449/
21.67>0.15435$.

\emph{Gradient.} $A(r)\le r/(1+\sqrt{r^2+9})$, which increases in $r$. At
$r=1.74$, $r^2+9=12.0276>3.468^2$, so $A\le1.74/4.468<0.38944$.

\emph{Third derivative.} First, $\frac23|P|=2|A-\kappa A'|/\kappa^2$ and
$A-\kappa A'=4A-\kappa+\kappa A^2$, which increases in $A$. At $A=\kappa/v$
it equals $\kappa(v-4)/v^2\ge0$, and at $A=\kappa/u$ it equals
$2\kappa(u-4)/u^2$; since $u-4=\kappa^2/(\sqrt{\kappa^2+9}+3)\le\kappa^2/6$
and $u\ge4$, $0\le\frac23|P|\le4(u-4)/(\kappa u^2)\le\kappa/24\le0.087$.
Second, differentiating the Riccati equation gives $-A''=H(A,\kappa)$ with
\[
H(a,\kappa)=\Bigl(1-a^2-\frac{3a}\kappa\Bigr)\Bigl(2a+\frac3\kappa\Bigr)-
\frac{3a}{\kappa^2},
\]
and $\partial_aH=-(2a+3/\kappa)^2+2(1-a^2-3a/\kappa)-3/\kappa^2\le2-12/
\kappa^2<0$ for $a\ge0$ and $\kappa^2<6$. Hence $H(\kappa/u,\kappa)\le-A''
\le H(\kappa/v,\kappa)$. Substituting $\kappa^2=(u-4)(u+2)$ and $\kappa^2=
(v-4)(v+1)$,
\begin{gather*}
H(\kappa/u,\kappa)=\frac{(u-4)(32+6u-2u^2)}{\kappa u^3}\ge0,\\
H(\kappa/v,\kappa)=\frac{(5v+8)(v-4)}{\kappa v^3}=\frac{\kappa(5v+8)}
{(v+1)v^3},
\end{gather*}
the first because $4\le u<5.7$ for $\kappa\le2.088$, the last by
$v-4=\kappa^2/(v+1)$. Call the last expression $G(\kappa)$. As a function
of $v$, $\log G=\frac12\log(v-4)+\log(5v+8)-\frac12\log(v+1)-3\log
v$, whose derivative is half of
\[
\Bigl(\frac1{v-4}-\frac6v\Bigr)+\Bigl(\frac{10}{5v+8}-\frac1{v+1}\Bigr).
\]
Both brackets decrease on $(4,6)$. At $\kappa=2.088$ one has $\kappa^2+
\frac{25}4=10.609744$, which lies between $3.2572^2$ and $3.2573^2$, so
$v\in[4.7572,4.7573]$ and the brackets are at least $0.059$ and $0.140$. So $G$ increases on $(0,2.088]$, and
\begin{multline*}
0\le-A''\le G(2.088)\le\frac{2.088\,(5\cdot4.7573+8)}{5.7572\cdot4.7572^3}\\
\le\frac{66.371}{619.81}<0.1071 .
\end{multline*}
The norm of $D^3g$ is therefore at most $\max(0.1071,0.087)=0.1071$ on the
ball $r\le2.088$.
\end{proof}

\subsection{The proof of Theorem~\ref{thm:blocks}}

Let $\gamma^{\mathcal B}$ be the block specification: for a block $B$,
$\gamma^{\mathcal B}_B$ resamples the three links of $B$ from~\eqref{eq:blocklaw}.
It comes from the same interaction as $\gamma^F$, so the two specifications
have the same Gibbs measures. Define the block coefficients
\[
C_{Bj}=\sup\frac{W_1\bigl(\gamma^{\mathcal B}_B(\cdot\mid Q),\gamma^{\mathcal B}_B
(\cdot\mid Q')\bigr)}{|Q_j-Q'_j|}
\]
for an active link $j\notin B$, the supremum over pairs of configurations
that differ only at $j$, with $W_1$ for the metric $d$.

\begin{proposition}\label{prop:blockstate}
Suppose that $\sum_BC_{Bj}\le\alpha<1$ for every active link $j$. Then the
conclusions (i)--(vi) of Proposition~\ref{prop:state} hold with
$-\frac12\log\alpha$ in place of $-\log\alpha$.
\end{proposition}

\begin{proof}
The proof of Proposition~\ref{prop:state} goes through with
Lemma~\ref{lem:blockcomparison} of Appendix~\ref{app:comparison} in place of
Lemma~\ref{lem:comparison}, and with the set $S$ of part~(ii), and the
support of $H$ in Corollary~\ref{cor:decay}, enlarged to the union of the
blocks that meet it. The enlargement multiplies the size of these sets by at
most three and moves them by at most one, which changes only the constants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Let $|\beta|\le0.348/4=0.087$ and take the constants of Lemma~\ref{lem:vmfconst},
whose balls $r\le2.088$ and $r\le1.74$ contain $|c|\le24|\beta|$ and $|c|\le20|\beta|$: $\lambda_*=0.15435$, $\tau=\frac14$, $M=0.1071$ and $A=0.38944$. With these fixed constants
every quantity in~\eqref{eq:blockconst} is increasing in $|\beta|$, and so is
\begin{equation}\label{eq:alphablock}
\alpha(\beta_W)=40|\beta|K .
\end{equation}
Changing an active link $j$ by $\eta$ changes one staple of each of its ten
partners outside its block by an isometric image of the displacement, so the
field $b_i$ of each such partner $i$ moves by at most $4|\beta|\eta$, and
Lemma~\ref{lem:blockK}, applied once for each of these ten fields, gives
$\sum_BC_{Bj}\le40|\beta|K$. At $|\beta|=0.087$, $8\beta^2=0.060552$ and
$\tau-\lambda_*=0.09565$, so $w\le0.0057918$. Since $e^w\le1+w+w^2$ for
$0\le w\le1$ and $\sqrt{1/12}\le0.288676$, $e^w\le1.0058254$ and $s\le\frac14+
0.0058594\cdot0.288676\le0.2516915$. Then
\begin{multline*}
C\le0.348\cdot0.2516915\cdot0.38944\\
+\tfrac{320}3\,0.087^3\cdot0.1071\cdot1.0058254\\
\le0.0341107+0.0075670\le0.0416777,
\end{multline*}
$K\le1.087\cdot0.2516915/0.9583223\le0.285490$ and $\alpha\le3.48\cdot
0.285490\le0.99351$. The same evaluation at $|\beta|=0.345/4$ gives
$w\le0.0056924$, $s\le0.2516621$, $C\le0.041185$, $K\le0.285110$ and
$\alpha\le0.98363$, and at $|\beta|=\frac1{12}$ it gives $w\le0.0053139$,
$s\le0.2515504$, $C\le0.0393011$, $K\le0.2836611$ and $\alpha\le0.94554$.
Proposition~\ref{prop:blockstate} applies. At $\beta_W=\frac13$,
$-\frac12\log\alpha\ge\frac12(y+\frac{y^2}2)$ with $y=1-0.9456=0.0544$, which
is at least $0.0279$.
\end{proof}

\begin{remark}\label{rem:blockgap}
Most of the range is kept. A second bound for the same sensitivity, which
keeps the law of the middle link instead of linearising it, evaluated in
floating point on a quadrature grid and maximised over the fields $b$ by a
random search followed by the Nelder--Mead method, gives $0.2783$ at
$\beta_W=0.34$, and $40|\beta|$ times it crosses one near $\beta_W=0.357$;
this evaluation is an illustration and no result uses it. No bound of this
form passes $\beta_W=0.3667$: at $b=0$ the function $f=\ip{y_1}e+
\operatorname{Re}(y_2y_3e)$ is $1$-Lipschitz for $d$ and has $\Cov_{\mu_b}(f,
\ip{y_1}e)=\frac14(1+I_2(\beta_W)/I_1(\beta_W))$ exactly
(Proposition~\ref{prop:blockresponse}), which is at least $0.2718$ at
$\beta_W=0.351$, so the sensitivity is at least this number and $40|\beta|$
times it exceeds one for $\beta_W>0.3667$. Past this point the gain from integrating out
one link is spent, and larger blocks are needed, such as the free links of a
cube of the line field, whose sensitivity no longer reduces to two sites.
\end{remark}

\section{Curvature in the gauge}\label{sec:curvature}

In this section $G\subset\U(N)$ is a closed connected subgroup with Lie
algebra $\g$ and the inner product $\ip XY=-\Tr(XY)$; the bound of
Theorem~\ref{thm:curv} is proved first for $\U(N)$. A tangent vector at a field $Q$ is $v=(X_eQ_e)$,
$|v|^2=\sum_e|X_e|^2$. For the plaquette at $x$ in the plane $\mu<\nu$ number
its links $e_1=(x,\mu)$, $e_2=(x+e_\mu,\nu)$, $e_3=(x+e_\nu,\mu)$,
$e_4=(x,\nu)$, transport their vectors to $x$,
\begin{equation}\label{eq:transport}
Y_1=X_{e_1},\ \ Y_2=Q_{e_1}X_{e_2}Q_{e_1}^*,\ \
Y_3=Q_{e_4}X_{e_3}Q_{e_4}^*,\ \ Y_4=X_{e_4},
\end{equation}
and write $W=Q_p$. The second derivative of $\ReTr Q_p$ along the geodesic
$Q_e(t)=e^{tX_e}Q_e$ is
\begin{equation}\label{eq:fp}
\begin{split}
f_p={}&\sum_{i=1}^4\ReTr(Y_i^2W)+2\ReTr(Y_1Y_2W)+2\ReTr(Y_3Y_4W)\\
&-2\sum_{i\in\{1,2\},\,j\in\{3,4\}}\ReTr(Y_iWY_j),
\end{split}
\end{equation}
so that $\Hess S_0(v,v)=\sum_pf_p$. To see this, write $Q_p=Q_{e_1}Q_{e_2}Q_{e_3}^*Q_{e_4}^*$. Since
$Q_{e_1}e^{tX_{e_2}}=e^{tY_2}Q_{e_1}$ and $e^{-tX_{e_3}}Q_{e_4}^*=Q_{e_4}^*
e^{-tY_3}$, the plaquette variable along the geodesic is
$Q_p(t)=e^{tY_1}e^{tY_2}We^{-tY_3}e^{-tY_4}$. Differentiating twice at $t=0$
gives the four squares, the two products of neighbouring factors and the four
products across $W$, and the squares and the product $WY_3Y_4$ are moved
cyclically under the trace. The corner form of $p$ is
\begin{equation}\label{eq:corner}
c_p=2\ip{Y_1}{Y_4}-2\ip{Y_1}{Y_2}+2\ip{Y_2}{WY_3W^*}-2\ip{Y_3}{Y_4}.
\end{equation}
It collects the inner products of the transported vectors of two links that
meet at a right angle at a corner of $p$.

\begin{lemma}\label{lem:identity}
On $\Z^4$, or on a box with free boundary, for every field $Q$ and every
square-summable $X$,
\[
\begin{split}
&\sum_y\Bigl[|D_yX|^2+\sum_\mu\bigl|X_{y,\mu}+Q^*_{y-e_\mu,\mu}X_{y-e_\mu,\mu}
Q_{y-e_\mu,\mu}\bigr|^2\Bigr]\\
&\qquad=4|X|^2+\sum_pc_p ,
\end{split}
\]
where $D_yX=\sum_\mu[X_{y,\mu}-Q^*_{y-e_\mu,\mu}X_{y-e_\mu,\mu}Q_{y-e_\mu,\mu}]$ is
the covariant divergence and terms with a link outside the box are omitted.
\end{lemma}

\begin{proof}
At a site $y$ write $o_\mu$ for the vector of the outgoing link in direction
$\mu$ and $i_\mu$ for the transported vector of the incoming one, so that
$D_yX=\sum_\mu(o_\mu-i_\mu)$. Every link is outgoing at one end and incoming at
the other, so the squares $|o_\mu|^2+|i_\mu|^2$, which appear once in
$|D_yX|^2$ and once in $|o_\mu+i_\mu|^2$, add up to $4|X|^2$. The collinear
cross term $-2\ip{o_\mu}{i_\mu}$ of $|D_yX|^2$ cancels the term
$+2\ip{o_\mu}{i_\mu}$ of $|o_\mu+i_\mu|^2$. The remaining cross terms of
$|D_yX|^2$ pair two perpendicular ends at $y$, and each such pair is a corner
of exactly one plaquette, with the sign and the transport of~\eqref{eq:corner}
(this is the proof of~\cite[Lemma~1]{BB26a}). In a box two perpendicular ends at $y$ span
a plaquette of the box, because a box is a product of intervals.
\end{proof}

\begin{lemma}\label{lem:local}
Let $k\in\{1,2,3,4\}$, let $k\pm1$ \textup{(}mod $4$\textup{)} be the
positions adjacent to $k$ and $k+2$ the opposite one. For every $N$, every
$W\in\U(N)$ and all $Y_1,\dots,Y_4\in\mathfrak u(N)$ with $Y_k=0$,
\[
\pm f_p+\tfrac9{10}c_p\le\tfrac{21}{10}\bigl(|Y_{k-1}|^2+|Y_{k+1}|^2\bigr)
+\tfrac54|Y_{k+2}|^2 .
\]
\end{lemma}

\begin{proof}
Replacing $W$ by $-W$ changes the sign of $f_p$ and fixes $c_p$, so the sign
$+$ suffices. Conjugation by a unitary matrix preserves both sides, so we may
take $W=\operatorname{diag}(w_a)$. The form $\mathcal F=\mathrm{RHS}-f_p-
\frac9{10}c_p$ then splits into a block for each diagonal position $a$, in the
real variables $y_i=-i(Y_i)_{aa}$, and a block for each pair $a\ne b$, in the
complex variables $z_i=(Y_i)_{ab}$, since $(Y_i)_{ba}=-\bar z_i$. Appendix~\ref{app:blocks}
shows that every block is positive definite.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{thm:curv}]
Every plaquette has exactly one link of $F$, and $X$ vanishes on it. By
Lemma~\ref{lem:structure}(iii) each active link is adjacent to the fixed
link in four of its plaquettes and opposite to it in two. Summing
Lemma~\ref{lem:local} over the plaquettes,
\[
\sum_p\bigl(\pm f_p+\tfrac9{10}c_p\bigr)\le\bigl(4\cdot\tfrac{21}{10}+2\cdot
\tfrac54\bigr)|X|^2=\tfrac{109}{10}|X|^2 .
\]
By Lemma~\ref{lem:identity}, $\frac9{10}\sum_pc_p=\frac9{10}\Sigma-\frac{36}{10}
|X|^2$, where $\Sigma\ge0$ is the left side of the lemma. Hence
\[
\pm\Hess S_0(v,v)+\tfrac9{10}\Sigma\le\bigl(\tfrac{109}{10}+\tfrac{36}{10}\bigr)
|X|^2=\tfrac{29}2|X|^2 .
\]
In a box, links near the boundary lie in fewer plaquettes and receive less.
\end{proof}

The factor $\frac9{10}$ is chosen so that the corners are paid by the
divergence identity at the price $\frac{36}{10}$ while the local blocks stay
positive; Lemma~\ref{lem:identity} is the divergence identity
of~\cite[Lemma~1]{BB26a} with the collinear term written as a square, so nothing is
lost by Cauchy--Schwarz.

The two lemmas concern vectors in $\mathfrak u(N)$ and fields in $\U(N)$, so the
bound holds without change on every closed subgroup $G\subset\U(N)$, the
vectors $X_e$ ranging over its Lie algebra $\g$. It is also the Hessian of
$S_0$ on $G^E$: the metric is bi-invariant, the geodesics of $G$ through
$Q_e$ are the curves $e^{tX}Q_e$ with $X\in\g$, which are geodesics of
$\U(N)$, and the Hessian is read off from second derivatives along
geodesics.

\begin{lemma}\label{lem:ricci}
Let $G\subset\U(N)$ be closed and connected with simple Lie algebra $\g$, let
$\mathfrak t\subset\g$ be a maximal abelian subalgebra, and write the
eigenvalues of $\operatorname{ad}H$ on $\g\otimes\C$ and of $H$ on $\C^N$, for
$H\in\mathfrak t$, as $i\alpha(H)$ and $i\mu(H)$, with $\alpha$ running over the
roots and $\mu$ over the weights of $\C^N$ counted with multiplicity. Then
$\Ric_G=\kappa_G\ip\cdot\cdot$ with
\[
\kappa_G=\frac{\sum_\alpha\alpha(H)^2}{4\sum_\mu\mu(H)^2}\qquad(0\ne H\in\mathfrak t).
\]
\end{lemma}

\begin{proof}
For a bi-invariant metric the curvature is $R(X,Y)Z=-\frac14[[X,Y],Z]$ on
left-invariant fields~\cite[Sect.~7]{Mil76}, so for an orthonormal basis
$(E_i)$ of $\g$,
\[
\begin{split}
\Ric(X,X)&=\sum_i\ip{R(E_i,X)X}{E_i}\\
&=\tfrac14\sum_i|[X,E_i]|^2=-\tfrac14\Tr(\operatorname{ad}X)^2 ,
\end{split}
\]
since $\operatorname{ad}X$ is skew. The Killing form $B(X,Y)=\Tr(\operatorname{ad}X
\operatorname{ad}Y)$ and $\ip\cdot\cdot$ are invariant under the adjoint
action, and $\g$ is simple, so $B=-4\kappa\ip\cdot\cdot$ for a constant
$\kappa$ and $\Ric=\kappa\ip\cdot\cdot$. On $H\in\mathfrak t$ the two forms
are $B(H,H)=-\sum_\alpha\alpha(H)^2$ and $\ip HH=-\Tr H^2=\sum_\mu\mu(H)^2$.
\end{proof}

Table~\ref{tab:groups} evaluates the ratio of Lemma~\ref{lem:ricci} for
every compact simple Lie algebra and a faithful representation of least
dimension, on the root systems of~\cite[Sect.~12.1]{Hum72}; the weights of
the representations of dimensions $27$ and $56$ of $E_6$ and $E_7$ are the
roots of $E_8$ with prescribed inner products with a subsystem $A_2$,
respectively $A_1$, projected to its orthogonal complement, by the
decompositions $248=(78,1)+(27,3)+(\overline{27},\bar3)+(1,8)$ and
$248=(133,1)+(56,2)+(1,3)$~\cite{Sla81}. Taking for $H$ the coroot
$\theta^\vee$ of the highest root gives $\sum_\alpha\alpha(\theta^\vee)^2=4h^\vee$
and $\sum_\mu\mu(\theta^\vee)^2=2\ell_\rho$, so $\kappa_G=h^\vee/(2\ell_\rho)$, with
the Dynkin index normalised to one on the defining representation of
$\SU(N)$. The ratio depends on $\g$ and $\rho$ only, so it is the same for
every compact group with Lie algebra $\g$, simply connected or not.

\begin{lemma}\label{lem:mixed}
Let $e\ne e'$ be two links of a plaquette $p$, and write
\[
\Hess\ReTr Q_p(v,v)=\sum_{e,e'\in p}H^p_{ee'}(X_e,X_{e'})
\]
with bilinear forms satisfying $H^p_{ee'}(a,b)=H^p_{e'e}(b,a)$. Then $|H^p_{ee'}(a,b)|\le|a|\,|b|$ for all
$a,b\in\mathfrak u(N)$ and every field.
\end{lemma}

\begin{proof}
By~\eqref{eq:fp} the terms of $f_p$ that mix two positions $i\ne j$ are
$2\ReTr(Y_1Y_2W)$, $2\ReTr(Y_3Y_4W)$ and $-2\ReTr(Y_iWY_j)$, so $H^p_{ee'}$
is $\pm\ReTr(abW)$ or $\pm\ReTr(aWb)$ after an isometric transport of $a$
and $b$, and $|\Tr(abW)|\le\|a\|_{\mathrm{HS}}\|bW\|_{\mathrm{HS}}=|a|\,|b|$.
\end{proof}

\begin{corollary}\label{cor:be}
Let $G\subset\U(N)$ be closed and connected with semisimple Lie algebra and
$N|\beta|<\frac2{29}\kappa_G$. For every box the measure $\mu^F_\Lambda$
satisfies the Bakry--\'Emery condition with $K=\kappa_G-\frac{29}2N|\beta|>0$,
uniformly in the box, and hence a logarithmic Sobolev inequality with
constant $2/K$ and a Poincar\'e inequality with constant $1/K$.
\end{corollary}

\begin{proof}
The set $\{Q_F=1\}$ is a product factor, so its Ricci curvature is at least
$\kappa_G$ on every link, and the Hessian of the restricted action is the
restriction of $N\beta\Hess S_0$ to $X_F=0$. Apply the bound
and~\cite[Cor.~5.7.2]{BGL14}.
\end{proof}

\subsection{Decay with an explicit rate}

Let $A'$ be a finite set of active links and $P'$ a finite set of plaquettes
whose active links lie in $A'$. An action $S=\sum_{p\in P'}c_p\ReTr Q^F_p$
with $0\le c_p\le1$ is \emph{admissible} if $|\Hess S(v,v)|\le\frac{29}2|v|^2$
for all $v$ tangent to $G^{A'}$. Two links lie in at most one common
plaquette, so by Lemma~\ref{lem:mixed} and Lemma~\ref{lem:structure}(iv) the
mixed blocks of its Hessian satisfy
$|\Hess S_{ee'}(a,b)|\le|a|\,|b|$, and each link has at most twelve partners.
The action $S_\Lambda=\sum_{p\in P(\Lambda)}\ReTr Q^F_p$ of a box is
admissible by the bound proved above, and so is every convex combination of
two admissible actions. Let $\mu$ be the probability measure on $G^{A'}$ with
density proportional to $e^{N\beta S}$ with respect to Haar measure, let
$L=\Delta+N\beta\ip{\nabla S}{\nabla\cdot}$ be its Langevin generator, which is
self-adjoint in $L^2(\mu)$, and $P_t=e^{tL}$. Write $\nabla_e$ for the
gradient in the factor of the link $e$, and for weights $w:A'\to(0,\infty)$
put $\Gamma^w(f)=\sum_ew_e|\nabla_ef|^2$; $\Gamma$ is the case $w\equiv1$.

\begin{lemma}\label{lem:weighted}
Let $\lambda\ge0$ and $w_e=e^{\lambda d_e}$, where $|d_e-d_{e'}|\le1$ whenever
$e$ and $e'$ share a plaquette, and put
\[
K_\lambda=\kappa_G-N|\beta|\Bigl(\tfrac{29}2+12\bigl(\cosh\tfrac\lambda2-1\bigr)\Bigr).
\]
Then $\Gamma^w(P_tf)\le e^{-2K_\lambda t}P_t\Gamma^w(f)$ for every smooth $f$ and
$t\ge0$.
\end{lemma}

\begin{proof}
Put $V=-N\beta S$. On the product manifold $M=G^{A'}$ the projection to the
tangent space of one factor is parallel, the rough Laplacian commutes with
it, and the Ricci tensor is block diagonal. Hence the Bochner--Weitzenb\"ock
formula $\nabla\Delta g=\bar\Delta\nabla g+\Ric(\nabla g)$, applied factor by
factor, together with the derivative of the drift, gives for smooth $g$
\[
\begin{split}
&\tfrac12L\Gamma^w(g)-\Gamma^w(g,Lg)\\
&\quad=\sum_ew_e\bigl(|\nabla\nabla_eg|^2+\Ric_G(\nabla_eg,\nabla_eg)\bigr)\\
&\qquad+\sum_{e,e'}w_e\Hess V_{ee'}(\nabla_eg,\nabla_{e'}g),
\end{split}
\]
where $\Gamma^w(g,h)$ is the polarised form.\footnote{For $w\equiv1$ this is
Bochner's identity $\Gamma_2=|\nabla^2g|^2+(\Ric+\Hess V)(\nabla g,\nabla g)$;
the weights enter only through the factor index, which the connection, the
Laplacian and the Ricci tensor preserve, so only the off-diagonal blocks of
$\Hess V$ see them.} Put $u_e=\nabla_eg$ and $v_e=\sqrt{w_e}\,u_e$. By the
symmetry of $\Hess V$,
\[
\begin{split}
&\sum_{e,e'}w_e\Hess V_{ee'}(u_e,u_{e'})=\Hess V(v,v)\\
&\quad+\sum_{e\ne e'}\Bigl(\cosh\tfrac{\lambda(d_e-d_{e'})}2-1\Bigr)
\Hess V_{ee'}(v_e,v_{e'}),
\end{split}
\]
because $\frac{w_e+w_{e'}}{2\sqrt{w_ew_{e'}}}=\cosh\frac{\lambda(d_e-d_{e'})}2$. The
first term is at least $-\frac{29}2N|\beta|\,|v|^2$. In the second only
partners contribute, each with a coefficient at most $\cosh\frac\lambda2-1$
and a block of norm at most $N|\beta|$, and
$2|v_e|\,|v_{e'}|\le|v_e|^2+|v_{e'}|^2$ with twelve partners per link bounds it by
$12(\cosh\frac\lambda2-1)N|\beta|\,|v|^2$. Since $\Ric_G\ge\kappa_G$ and
$|v|^2=\Gamma^w(g)$,
\[
\tfrac12L\Gamma^w(g)-\Gamma^w(g,Lg)\ge K_\lambda\Gamma^w(g).
\]
For fixed $t$ let $\varphi(s)=P_s\Gamma^w(P_{t-s}f)$, $0\le s\le t$. Then
$\varphi'(s)=P_s\bigl(L\Gamma^w(g_s)-2\Gamma^w(g_s,Lg_s)\bigr)\ge2K_\lambda\varphi(s)$
with $g_s=P_{t-s}f$, and $\varphi(0)\le e^{-2K_\lambda t}\varphi(t)$ is the claim.
\end{proof}

\begin{lemma}\label{lem:decayrate}
Suppose $K_\lambda>0$. Let $f$ and $g$ be smooth functions on $G^{A'}$ that
depend only on the links of $A_f$ and of $B_g$, and let $D$ be the least
number of steps from $A_f$ to $B_g$ in the graph on $A'$ whose edges join
links that share a plaquette. Then
\[
|\Cov_\mu(f,g)|\le\frac{e^{-\lambda D/2}}{K_\lambda}\,\|\nabla f\|_\infty
\sum_{e\in B_g}\|\nabla_eg\|_\infty ,
\]
where $\|\nabla f\|_\infty^2=\sup\sum_e|\nabla_ef|^2$.
\end{lemma}

\begin{proof}
Since $K_0\ge K_\lambda>0$, Lemma~\ref{lem:weighted} with $\lambda=0$ gives
$\Gamma(P_tf)\le e^{-2K_0t}\|\nabla f\|_\infty^2$, so $P_tf$ converges uniformly
to a constant, which is $\mu(f)$ by invariance, $M$ being connected. Since
$\frac d{dt}\mu(gP_tf)=\mu(gLP_tf)=-\mu(\Gamma(g,P_tf))$,
\[
\Cov_\mu(f,g)=\int_0^\infty\mu\bigl(\Gamma(P_tf,g)\bigr)\,dt .
\]
Let $d_e$ be the smaller of $D$ and the graph distance from $e$ to $A_f$, so
that $|d_e-d_{e'}|\le1$ for partners, $w_e=1$ on $A_f$, $w_e=e^{\lambda D}$ on
$B_g$, and
$\Gamma^w(f)\le\|\nabla f\|_\infty^2$. For $e\in B_g$, Lemma~\ref{lem:weighted}
gives $|\nabla_eP_tf|^2\le w_e^{-1}\Gamma^w(P_tf)\le e^{-\lambda D}e^{-2K_\lambda t}
\|\nabla f\|_\infty^2$. Hence $|\Gamma(P_tf,g)|\le e^{-\lambda D/2}e^{-K_\lambda t}
\|\nabla f\|_\infty\sum_{e\in B_g}\|\nabla_eg\|_\infty$, and integration in $t$
gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:groups}]
Let $\lambda^*>0$ solve $K_{\lambda^*}=0$, so that $\frac{\lambda^*}2=m_G(\beta)$, and
let $0<\lambda<\lambda^*$; then $K_\lambda>0$.

\emph{Decay in boxes.} Lemma~\ref{lem:decayrate} with $S=S_\Lambda$ gives
\[
|\Cov_{\mu^F_\Lambda}(f,g)|\le C_{f,g}e^{-\lambda D/2},
\]
uniformly in the box.

\emph{Limit.} For boxes $\Lambda\subset\Lambda'$ let $S_s=(1-s)S_\Lambda+sS_{\Lambda'}$
on the active links of $\Lambda'$, $s\in[0,1]$, and $\mu_s$ the corresponding
measure; $S_s$ is admissible, $\mu_0$ is $\mu^F_\Lambda$ times Haar measure on
the active links outside $\Lambda$, and $\mu_1=\mu^F_{\Lambda'}$. For smooth $f$
of the active links of $\Lambda$,
\[
\frac d{ds}\mu_s(f)=N\beta\sum_{p\in P(\Lambda')\setminus P(\Lambda)}
\Cov_{\mu_s}\bigl(f,\ReTr Q^F_p\bigr),
\]
and $|\nabla_e\ReTr Q_p|\le\|Q_p\|_{\mathrm{HS}}=\sqrt N$. A step in the graph
of Lemma~\ref{lem:decayrate} moves a link by at most one lattice unit, so a
plaquette at graph distance $k$ from the support $T$ of $f$ lies within
distance $k+1$ of $T$, there are at most $C_T(k+1)^4$ of them, and every
plaquette outside $P(\Lambda)$ is at graph distance at least $R-1$, $R$ the
distance from $T$ to the complement of $\Lambda$. Lemma~\ref{lem:decayrate}
gives
\[
|\mu^F_{\Lambda'}(f)-\mu^F_\Lambda(f)|\le C_fR^4e^{-\lambda R/2}.
\]
The limit therefore exists along every increasing sequence of boxes, and two
sequences are compared through their intersections, which are boxes.
Continuous gauge-invariant $O$ are uniform limits of smooth gauge-invariant
ones, for instance of $e^{\tau\Delta}O$, since the heat semigroup of $G^E$
commutes with left and right translations; with Lemma~\ref{lem:gaugefix}
the limit $\omega(O)$ of $W_\Lambda(O)$ exists for all of them.

\emph{Properties.} Invariance and, for $\beta\ge0$, reflection positivity
follow as in Proposition~\ref{prop:state}(iii)--(iv). For Lipschitz $O$ the
functions $e^{\tau\Delta}O$ are smooth with the same Lipschitz constant, since
$\Ric_G\ge0$~\cite[Sect.~3.3]{BGL14}, so the bound of the first step
passes to $\omega$ and to Lipschitz observables. Two links of one plaquette
have time coordinates that differ by at most one, so observables at time
separation $t$ are at graph distance at least $t-c$, and truncated
correlations decay at every rate below $m_G(\beta)$. The gap follows
from Proposition~\ref{prop:gapdecay} as in Proposition~\ref{prop:state}(vi).
\end{proof}

\begin{proof}[Proof of the rest of Theorem~\ref{thm:curv}]
By Lemma~\ref{lem:ricci} and Table~\ref{tab:groups}, $\kappa_{\SU(N)}=\frac N2$
and $\kappa_{\SO(N)}=\frac{N-2}4$; for $\SO(4)$, whose Lie algebra is
$\mathfrak{so}(3)\oplus\mathfrak{so}(3)$ acting on $\R^4\otimes\C=\C^2\otimes\C^2$,
each ideal gives $\frac12$ by the same computation. The conditions of Theorem~\ref{thm:curv}
are those of Theorem~\ref{thm:groups}.
\end{proof}

\begin{remark}\label{rem:hf}
Let $h_F$ be the supremum of $\pm\Hess S_0$ on the gauge-fixed directions, so
that uniform curvature reaches $|\beta|<1/(2h_F)$ and no further. At the
identity field $-\Hess S_0$ restricted to $X_F=0$ has the eigenvalue
$9+\sqrt{17}=13.123$ on the torus of side two, so $9+\sqrt{17}\le h_F\le\frac{29}2$.
A gradient search over $\SU(2)$ fields of periods two, four and six finds
nothing above $13.97401$, the value at an abelian field; certificates made of
plaquette forms and vertex forms on the period-two cell cannot go below
$14.384$. One of us (T.~Romanov)~\cite{Rom26} constructed such a certificate, with sixteen
positive definite vertex forms of size eight and nonnegative plaquette
weights, rational with denominator $10^6$. Its positivity is checked by
computer, and with it the argument of Appendix~\ref{app:certificate} gives
$h_F\le14.420001$ (Remark~\ref{rem:certificate}). Like $\frac{29}2$ this
would be a statement about $\U(N)$, so it could replace $\frac{29}2$ in
Theorems~\ref{thm:curv} and~\ref{thm:groups}, and the curvature method
would then reach $|\beta|<1/28.840002$, that is $\beta_W<0.1387$ for
$\SU(2)$ and $\beta_W<0.3121$ for $\SU(3)$. This is a computation, used
by no result of the paper, and concerns the lattice at fixed spacing, not
the continuum limit. The theorems of this paper are stated with
$\frac{29}2$, which is proved by hand. With this gauge the curvature
method reaches $|\beta|<\frac1{29}$ and stops before $\frac1{26.25}$; the
computation moves the first value to $1/28.840002$.
\end{remark}

\section{SU(3) up to 0.515}\label{sec:su3}

In this section $G=\SU(3)$, $\beta\ge0$ and $\beta_W=9\beta$. The distance on
$\SU(3)$ is $d(U,V)=\|U-V\|_{\rm HS}$, which is at most the geodesic distance
for $\ip XY=-\Tr(XY)$; $K=\operatorname{conv}\SU(3)$; $A(M)=\frac12(M-M^*)$
and $P$ removes the trace. With this inner product $\Ric=\frac32$, the
Casimir of the fundamental representation is $\lambda_F=\frac83$ and that of
the adjoint representation is $6$.

\subsection{Reduction to one link}

The conditional law of an active link is
\[
\nu_b(dU)\propto e^{\ReTr(Ub)}dU,\qquad b=N\beta\sum_{p\ni e}S_p ,
\]
where $S_p$ is the staple of $e$ in $p$, a product of $\SU(3)$ matrices and
identities, or its adjoint. Six staples give $b\in rK$ with
$r=6N\beta=2\beta_W$. For a matrix $h$ put $\varphi_h(U)=\ReTr(Uh)$ and
\[
L_h(b)=\sup\{\Cov_{\nu_b}(g,\varphi_h):g\text{ 1-Lipschitz for }d\},
\]
\[
\Lambda(r)=\sup_{b\in rK}\ \sup_{\|h\|_{\rm HS}=1}L_h(b).
\]
Changing a partner $e'$ changes one staple by a matrix of norm $d(Q_{e'},
Q'_{e'})$. Along the segment $b_t$ from $b$ to $b'$, which stays in $rK$,
$\frac d{dt}\nu_{b_t}(g)=\Cov_{\nu_{b_t}}(g,\ReTr(U(b'-b)))$, so
$W_1(\nu_b,\nu_{b'})\le N\beta\Lambda(r)\,d(Q_{e'},Q'_{e'})$. With twelve
partners per link,
\begin{equation}\label{eq:alpha}
\alpha\le12N\beta\Lambda(r)=2r\Lambda(r)=4\beta_W\Lambda(2\beta_W).
\end{equation}
Since $K$ is convex and contains $0$, the mean of $I,\omega I,\omega^2I$ with
$\omega^3=1$, $r'K\subset rK$ for $r'\le r$ and $\Lambda$ is nondecreasing.

\subsection{Gradients and one-forms}

\begin{lemma}\label{lem:gradients}
In the left trivialisation, $\nabla\varphi_c(U)=-PA(cU)$; if $V=\varphi_b$
then $\Hess V(X,X)=\ReTr(UX^2b)$; and $\Delta\varphi_c=-\lambda_F\varphi_c$.
\end{lemma}

\begin{proof}
$\frac d{dt}\ReTr(Ue^{tX}c)|_{t=0}=\ReTr(cUX)=-\ip{PA(cU)}X$ for $X\in
\mathfrak{su}(3)$. On a group with a bi-invariant metric $\nabla_XX=0$ for
left-invariant $X$, so the Hessian is the second derivative along $e^{tX}$.
The function $\varphi_c$ is a matrix coefficient of the fundamental
representation, on which the Casimir acts by $\lambda_F$.
\end{proof}

\begin{lemma}\label{lem:roughlap}
The bottom of the spectrum of the rough Laplacian $\nabla^*\nabla$ on $L^2$
one-forms of $\SU(3)$ is $\mu_0=\frac76$.
\end{lemma}

\begin{proof}
Trivialise one-forms on the left, so that a one-form is a function
$f:\SU(3)\to\mathfrak{su}(3)$. For an orthonormal basis $X_a$ acting as
left-invariant vector fields, $\nabla_{X_a}Y=\frac12[X_a,Y]$ and
$\nabla_{X_a}X_a=0$, so $\nabla^*\nabla=-\sum_a(\rho(X_a)+\frac12\operatorname{ad}
X_a)^2$. On the isotypic part $V_\pi\otimes V_\pi^*\otimes\mathfrak{su}(3)$ of
$L^2\otimes\mathfrak{su}(3)$ put $A_a=\rho_\pi(X_a)$, $B_a=\operatorname{ad}X_a$
and $T_a=A_a+B_a$, the action on the tensor product. Since $A_a$ and $B_a$
commute, $A_a+\frac12B_a=\frac12(A_a+T_a)$ and $A_aT_a+T_aA_a=A_a^2+T_a^2-B_a^2$,
so on a component $\sigma\subset\pi\otimes\operatorname{ad}$
\[
\nabla^*\nabla=\tfrac12(C_\pi+C_\sigma)-\tfrac14C_{\rm ad}=\tfrac12(C_\pi+
C_\sigma)-\tfrac32 ,
\]
with $C(p,q)=\frac23(p^2+q^2+pq+3p+3q)$ for the representation of highest
weight $(p,q)$~\cite{FH91}. The components of $(p,q)\otimes(1,1)$
are $(p+1,q+1)$, $(p+2,q-1)$, $(p-1,q+2)$, $(p+1,q-2)$, $(p-2,q+1)$,
$(p-1,q-1)$ and $(p,q)$, the last with multiplicity two, one or zero as both,
one or none of $p,q$ are positive, and only those with nonnegative labels
occur. For $\pi=(0,0)$ the only component is $(1,1)$, with value
$\frac32$. For $\pi=(1,0)$ the components are $(2,1)$, $(0,2)$, $(1,0)$, with
values $\frac{31}6$, $\frac{19}6$, $\frac76$, and $(0,1)$ is conjugate. For
$p+q\ge2$ the smallest values occur at $(p-1,q-1)$, $(p,q)$, $(p-2,q+1)$ or
$(p+1,q-2)$, and each is at least $\frac13(2(p^2+q^2+pq)+3(p+q)-3)-\frac32\ge
\frac32$.
\end{proof}

\subsection{The gap of the one-link measure}

\begin{lemma}\label{lem:gap}
For $b\in rK$ the spectral gap of $L=\Delta+\ip{\nabla V}{\nabla\cdot}$,
$V=\varphi_b$, on $L^2(\nu_b)$ is at least
\[
\gamma(r)=\tfrac{39}{64}\mu_0+\tfrac32-\tfrac r2=\tfrac{283}{128}-\tfrac r2 .
\]
\end{lemma}

\begin{proof}
Let $-Lf=\lambda f$ with $\lambda>0$, $\omega=df$ and $\eta=e^{V/2}\omega$;
norms are in $L^2(dU)$. Bochner's formula integrated against $\nu_b$ gives
$\lambda\nu_b|\omega|^2=\nu_b|\nabla\omega|^2+\nu_b((\Ric-\Hess V)(\omega,
\omega))$, and since $e^{V/2}\nabla\omega=\nabla\eta-\frac12dV\otimes\eta$,
\begin{equation}\label{eq:bochner}
\lambda\|\eta\|^2=\|\nabla\eta-\tfrac12dV\otimes\eta\|^2+\int(\Ric-\Hess V)
(\eta,\eta).
\end{equation}
Put $\mathcal A=\nabla\eta$ and $\mathcal B=\frac12dV\otimes\eta$. Then
\[
\ip{\mathcal A}{\mathcal B}=\tfrac14\int\ip{\nabla V}{\nabla|\eta|^2}
=\tfrac{\lambda_F}4\int V|\eta|^2 ,
\]
because $-\Delta V=\lambda_FV$. Writing $\|\mathcal A-\mathcal B\|^2=
\|\frac58\mathcal A-\mathcal B\|^2+\frac{39}{64}\|\mathcal A\|^2-\frac34
\ip{\mathcal A}{\mathcal B}$ and dropping the first term,
\[
\|\mathcal A-\mathcal B\|^2\ge\tfrac{39}{64}\mu_0\|\eta\|^2-\tfrac12\int
V|\eta|^2
\]
by Lemma~\ref{lem:roughlap}. With $\Ric=\frac32$, \eqref{eq:bochner} gives
$\lambda\|\eta\|^2\ge(\frac{39}{64}\mu_0+\frac32)\|\eta\|^2-\int(\Hess V(\eta,
\eta)+\frac12V|\eta|^2)$, and the claim follows from the pointwise bound
\begin{equation}\label{eq:pointwise}
\ReTr(MX^2)+\tfrac12\ReTr M\le\tfrac r2|X|^2,\qquad M=bU\in rK ,
\end{equation}
since $\Hess V(X,X)=\ReTr(MX^2)$ and $V=\ReTr M$. The maximum over $|X|=1$ of
the left side is convex in $M$, so it suffices to take $M=rW$ with $W\in
\SU(3)$ and, after a conjugation, $W=\operatorname{diag}(e^{i\theta_k})$ with
$\sum_k\theta_k=0$; put $c_k=\cos\theta_k$. Write $X=iH$ with $H$ Hermitian,
traceless, $\Tr H^2=1$, with diagonal $d_k$ and entries $H_{jk}$. Then
\[
\ReTr(WX^2)=-\sum_kc_kd_k^2-\sum_{j<k}(c_j+c_k)|H_{jk}|^2 ,
\]
with $\sum_kd_k^2+2\sum_{j<k}|H_{jk}|^2=1$, so the maximum is the larger of
$q_{\rm off}=\max_{j<k}-\frac12(c_j+c_k)$ and $q_{\rm diag}=\max\{-\sum c_kd_k^2:
\sum d_k=0,\ \sum d_k^2=1\}$. If $l$ is the third index, $q_{\rm off}+\frac12
\sum_kc_k=\frac12c_l\le\frac12$. The value $q_{\rm diag}$ is minus the smaller
eigenvalue of $\operatorname{diag}(c)$ compressed to the plane $\sum d_k=0$;
the eigenvalues of the compression solve $\sum_k(c_k-\mu)^{-1}=0$, that is
$3\mu^2-2e_1\mu+e_2=0$ with $e_1,e_2$ the elementary symmetric functions of
the $c_k$, so $q_{\rm diag}=\frac13(\sqrt{e_1^2-3e_2}-e_1)$. The inequality
$q_{\rm diag}+\frac12e_1\le\frac12$ is $\sqrt{e_1^2-3e_2}\le\frac12(3-e_1)$, that
is $e_1^2-4e_2+2e_1-3\le0$. When $\sum\theta_k=0$, $\sum c_k^2=1+2c_1c_2c_3$,
and with this identity the left side equals $-2(1-c_1)(1-c_2)(1-c_3)\le0$.
\end{proof}

The weight $\frac58$ is the one that gives the coefficient $\frac12$ of $V$,
and~\eqref{eq:pointwise} is an equality at $W=I$. At $r=\frac32$,
$\gamma=\frac{187}{128}$.\footnote{The direct Bochner bound, with
Minkowski's inequality in place of the cross term, gives
$(\sqrt{\mu_0}-\frac g2r)^2+\frac32-r$ with $g^2=\max_W\|PA(W)\|^2=2.0655$;
it is exact at $b=0$, where the gap is $\frac83$, but falls below $\gamma$
for $r>0.24$ and vanishes before $r=1$.}

\subsection{The modulus by hand}\label{ssec:su3modulus}

For $h\in\C^{3\times3}$ let $E_2(h)=\frac12((\Tr h)^2-\Tr h^2)$, the sum
of the principal $2\times2$ minors of $h$. All integrals are over $\SU(3)$
with Haar measure; put $t=\Tr U$,
\[
Z_*(r)=\int e^{r\ReTr U}dU,\qquad m_n=\int(\ReTr U)^ndU .
\]

\begin{lemma}\label{lem:su3haar}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The integral of a monomial of degree $j$ in the entries of $U$ and
$k$ in those of $\bar U$ vanishes unless $j\equiv k$ modulo three;
$\int u_{ij}\bar u_{kl}dU=\frac13\delta_{ik}\delta_{jl}$ and $\int u_{ab}
u_{cd}u_{ef}dU=\frac16\varepsilon_{ace}\varepsilon_{bdf}$.
\item For every $h$ the integrals of $\Tr(hUhU)$ and $(\Tr hU)^2$
vanish, $\int|\Tr hU|^2dU=\frac13\|h\|_{\rm HS}^2$,
\begin{gather*}
\int\Tr(hUhU)\Tr U\,dU=-\tfrac13E_2(h),\\
\int(\Tr hU)^2\Tr U\,dU=\tfrac13E_2(h),
\end{gather*}
and $|E_2(h)|\le\|h\|_{\rm HS}^2$.
\item $\int t^a\bar t^bdU$ vanishes unless $a\equiv b$ modulo three, does
not change when $a$ and $b$ are exchanged, and equals $1$ at $(a,b)=
(0,0)$, $(1,1)$, $(3,0)$, $2$ at $(2,2)$, $3$ at $(4,1)$, $5$ at $(6,0)$,
$6$ at $(3,3)$, $11$ at $(5,2)$, $21$ at $(7,1)$ and $23$ at $(4,4)$.
Hence $m_0=1$, $m_1=0$,
\[
(m_2,\dots,m_8)=\bigl(\tfrac12,\tfrac14,\tfrac34,\tfrac{15}{16},
\tfrac{65}{32},\tfrac{231}{64},\tfrac{973}{128}\bigr),
\]
and $m_n\le3^{n-8}m_8$ for $n\ge8$.
\end{enumerate}
\end{lemma}

\begin{proof}
(iii) By the proof of Lemma~\ref{lem:characters}, $t^a=\sum_{\lambda\vdash
a}f^\lambda s_\lambda(U)$, and on $\SU(3)$ the Schur polynomial $s_\lambda$
vanishes when $\lambda$ has more than three rows and is otherwise the
irreducible character of highest weight $(\lambda_1-\lambda_3,\lambda_2-
\lambda_3)$. By Schur orthogonality~\cite[Ch.~2]{Bum13}, $\int t^a\bar
t^bdU$ is the sum of $f^\lambda f^\mu$ over the pairs $\lambda\vdash a$,
$\mu\vdash b$ with at most three rows and $\lambda-\mu$ a multiple of
$(1,1,1)$; such pairs exist only when $a\equiv b$ modulo three, and the sum
is symmetric in $a,b$. For $a\ge b$ and $a+b\le8$ the pairs are
$((1),(1))$; $((1,1,1),\varnothing)$; $\lambda=\mu\in\{(2),(1,1)\}$;
$((2,1,1),(1))$; $((2,2,2),\varnothing)$; $\lambda=\mu\in\{(3),(2,1),
(1,1,1)\}$; $((3,1,1),(2))$ and $((2,2,1),(1,1))$; $((3,2,2),(1))$; and
$\lambda=\mu\in\{(4),(3,1),(2,2),(2,1,1)\}$. The hook length formula gives
$f^{(2,1)}=2$, $f^{(3,1)}=f^{(2,1,1)}=3$, $f^{(2,2)}=2$, $f^{(2,2,2)}=5$,
$f^{(3,1,1)}=6$, $f^{(2,2,1)}=5$ and $f^{(3,2,2)}=21$, hence the values, the
last one being $1+9+4+9$. Since $(\ReTr U)^n=2^{-n}\sum_a\binom nat^a\bar
t^{n-a}$,
\begin{gather*}
m_2=\tfrac{2}{4},\quad m_3=\tfrac28,\quad m_4=\tfrac{6\cdot2}{16},\quad
m_5=\tfrac{2\cdot5\cdot3}{32},\\
m_6=\tfrac{2\cdot5+20\cdot6}{64},\quad m_7=\tfrac{2\cdot21\cdot11}{128},
\quad m_8=\tfrac{2\cdot8\cdot21+70\cdot23}{256}.
\end{gather*}
The eigenvalues of $U$ have modulus one, so $|\ReTr U|\le3$ and
$|\ReTr U|^n\le3^{n-8}(\ReTr U)^8$ for $n\ge8$.

(i) The map $U\mapsto\omega U$, $\omega=e^{2\pi i/3}$, preserves Haar
measure and multiplies the monomial by $\omega^{j-k}$. For a unitary
representation $\pi$ of $\SU(3)$, $\int\pi(U)dU$ is the orthogonal
projection onto the invariant vectors, whose dimension is the mean of the
character of $\pi$. On $\C^3\otimes\overline{\C^3}$ the invariant vectors
are the multiples of the identity, which gives the second formula. On
$(\C^3)^{\otimes3}$ the character is $t^3$, whose mean is $1$ by (iii), and
$\varepsilon$ is invariant because $\det U=1$; the projection onto the line
of $\varepsilon$, whose squared norm is $6$, gives the third formula.

(ii) The first two integrals have degree two in $U$ and none in $\bar U$,
and $\int|\Tr hU|^2dU=\frac13\sum|h_{ji}|^2$ by (i). By (i),
$\int h_{pa}u_{aq}h_{qc}u_{cp}u_{ee}dU=\frac16h_{pa}h_{qc}\varepsilon_{ace}
\varepsilon_{qpe}$, summed over repeated indices, and $\sum_e
\varepsilon_{ace}\varepsilon_{qpe}=\delta_{aq}\delta_{cp}-\delta_{ap}
\delta_{cq}$, which gives $\frac16(\Tr h^2-(\Tr h)^2)$; the second integral
is the same with $\varepsilon_{pqe}$ in place of $\varepsilon_{qpe}$, which
changes the sign. Finally $E_2(h)$ is the trace of the second exterior power
of $h$, whose singular values are the products $\sigma_i\sigma_j$, $i<j$, of
those of $h$; so $|E_2(h)|\le\sum_{i<j}\sigma_i\sigma_j=\frac12((\sum_i
\sigma_i)^2-\sum_i\sigma_i^2)\le\sum_i\sigma_i^2$.
\end{proof}

\begin{lemma}\label{lem:su3modulus}
Let $r\ge0$ with $\gamma(r)>0$, put
\[
\epsilon(r)=1-\frac{5\,e^{-r/5}}{9\,Z_*(r)},
\]
and let $b\in rK$ and $\|h\|_{\rm HS}=1$. Then
\[
\nu_b|\nabla\varphi_h|^2\le\epsilon(r),\quad\Var_{\nu_b}(\varphi_h)\le
\frac{\epsilon(r)}{\gamma(r)},\quad L_h(b)\le\frac{\sqrt{\epsilon(r)}}
{\gamma(r)},
\]
so that $\Lambda(r)\le\sqrt{\epsilon(r)}/\gamma(r)$. The function $\epsilon$
is nondecreasing on $[0,\infty)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:gradients}, $\nabla\varphi_h(U)=-PA(M)$ with $M=hU$, and
$\|M\|_{\rm HS}=1$. The anti-Hermitian part has $|A(M)|^2=\frac12(\|M\|^2-
\ReTr M^2)$, and $P$ removes from it the multiple $\frac13\Tr A(M)=\frac i3
\ImTr M$ of the identity, whose squared norm is $\frac13(\ImTr M)^2$. Hence
\begin{gather*}
|\nabla\varphi_h|^2=1-\tfrac12F_h,\\
F_h(U)=1+\ReTr(hUhU)+\tfrac23(\ImTr hU)^2 ,
\end{gather*}
and $F_h\ge0$ because $|\ReTr M^2|\le\|M\|^2$. For complex numbers
$X,Y$, $\operatorname{Re}X\operatorname{Re}Y=\frac12\operatorname{Re}(XY)+
\frac12\operatorname{Re}(X\bar Y)$ and $(\operatorname{Im}X)^2=\frac12|X|^2-
\frac12\operatorname{Re}X^2$. With these identities, the vanishing of the
integrals of degree two in $U$ and one in $\bar U$, or the converse, and
Lemma~\ref{lem:su3haar}(ii),
\[
\int F_h\,dU=1+\tfrac23\cdot\tfrac16=\tfrac{10}9,\quad\int F_h\ReTr U\,dU=
-\tfrac29\operatorname{Re}E_2(h),
\]
the second as the sum of $-\frac16\operatorname{Re}E_2(h)$ and $\frac23
\cdot(-\frac1{12})\operatorname{Re}E_2(h)$. For $W\in\SU(3)$ the
substitution $U\mapsto W^{-1}U$ and Lemma~\ref{lem:su3haar}(ii) give
\[
\int F_h\ReTr(WU)\,dU=\int F_{hW^{-1}}\ReTr U\,dU\ge-\tfrac29 .
\]

Write $b=r\sum_i\lambda_iW_i$ as a convex combination of elements of
$\SU(3)$ and $V=\ReTr(Ub)$. Under the probability measure $\pi=\frac9{10}
F_h\,dU$ the mean of $V$ is at least $-\frac9{10}\cdot\frac29r=-\frac r5$,
so Jensen's inequality gives $\int F_he^VdU=\frac{10}9\pi(e^V)\ge\frac{10}9
e^{-r/5}$. The function $c\mapsto\log\int e^{\ReTr(Uc)}dU$ is convex by
H\"older's inequality and equals $\log Z_*(r)$ at every $c=rW$, $W\in
\SU(3)$, by the invariance of Haar measure; hence $\int e^VdU\le Z_*(r)$
and $\nu_b(F_h)\ge\frac{10}9e^{-r/5}/Z_*(r)$, which is the first bound.

The spectral gap of $\nu_b$ is at least $\gamma(r)$ by Lemma~\ref{lem:gap}.
The Poincar\'e inequality gives $\Var_{\nu_b}(\varphi_h)\le\nu_b|\nabla
\varphi_h|^2/\gamma(r)$, the second bound, and, for $g$ $1$-Lipschitz for
$d$, hence for the geodesic distance, $\Var_{\nu_b}(g)\le1/\gamma(r)$; so
$\Cov_{\nu_b}(g,\varphi_h)\le\mathrm{sd}(g)\,\mathrm{sd}(\varphi_h)\le
\sqrt{\epsilon(r)}/\gamma(r)$. Finally $\log Z_*$ is convex in $r$ with
derivative $m_1=0$ at $r=0$, so $Z_*$ and $\epsilon$ are nondecreasing on
$[0,\infty)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:su3}]
Let $r=2\beta_W\le1.03$, so that $\gamma(r)\ge\gamma(1.03)>1.69$. By
\eqref{eq:alpha} and Lemma~\ref{lem:su3modulus}, the Dobrushin constant
satisfies $\alpha\le2r\Lambda(r)\le\alpha_1(\beta_W)$, and $\alpha_1$ is
increasing because $\epsilon$ is nondecreasing and $\gamma$ is decreasing.
By Lemma~\ref{lem:su3haar}(iii), and since $\sum_{n\ge9}x^n/n!\le
\frac{x^9}{9!}(1-\frac x{10})^{-1}$ for $0\le x<10$,
\[
Z_*(r)\le\sum_{n=0}^8\frac{m_nr^n}{n!}+\frac{m_8}{3^8}\,
\frac{(3r)^9}{9!}\Bigl(1-\frac{3r}{10}\Bigr)^{-1}.
\]
At $r=1$ the terms of the sum, rounded up, are $1$, $0$, $0.25$,
$0.0416667$, $0.03125$, $0.0078125$, $0.0028212$, $0.0007162$ and
$0.0001886$, with sum at most $1.3344552$, and the last term is
$\frac{973}{128\cdot6561}\cdot\frac{19683}{362880}\cdot\frac{10}7<9\cdot
10^{-5}$; so $Z_*(1)\le1.334546$. Since $e^{-x}\ge1-x+\frac{x^2}2-\frac{x^3}
6$ for $x\ge0$, $e^{-1/5}\ge0.818666$, so $\frac{5e^{-1/5}}{9Z_*(1)}\ge
0.340800$ and $\epsilon(1)\le0.659200<0.81192^2$. With $\gamma(1)=
\frac{219}{128}$,
\[
\alpha_1(\tfrac12)\le\frac{2\cdot0.81192\cdot128}{219}\le0.9491 .
\]
At $r=1.03$ the terms are at most
\begin{gather*}
1,\ 0,\ 0.265225,\ 0.0455303,\ 0.0351722,\\
0.0090569,\ 0.0033687,\ 0.0008808,\ 0.0002389,
\end{gather*}
with sum at most $1.3594728$, and the last term is less than $1.2\cdot10^{-4}$;
so $Z_*(1.03)\le1.359593$, $e^{-0.206}\ge0.813760$, $\frac{5e^{-0.206}}
{9Z_*(1.03)}\ge0.332517$ and $\epsilon(1.03)\le0.667483<0.817^2$. With
$\gamma(1.03)=\frac{5427}{3200}$, $\alpha_1(0.515)\le2.06\cdot0.817\cdot
\frac{3200}{5427}\le0.9924$. Proposition~\ref{prop:state} applies with the
Hilbert--Schmidt metric. With $y=1-\alpha_1$, $-\log\alpha_1\ge y+
\frac{y^2}2$, which is at least $0.052$ at $\beta_W=\frac12$ and $0.0076$ at
$0.515$.
\end{proof}

The losses in this bound are Jensen's inequality, the Poincar\'e inequality
for $\varphi_h$, which replaces the true variance of $\varphi_h$ by
$\nu_b|\nabla\varphi_h|^2/\gamma(r)$, and the gap $\gamma(r)$ itself: at
$b=0$ the variance is $\frac16$ and the gap $\frac83$, so that $L_h(0)=
\frac14$, while the lemma gives $\frac23/\gamma(0)=0.302$. Evaluated in
floating point, $\alpha_1$ reaches one near $\beta_W=0.5176$. The rest of this
section describes a sharper bound for $\Lambda(r)$, with a corrector of
degree two, the reduction to diagonal staple sums, exact moments and an
interpolation over boxes of staple sums; its evaluation by a computer is
the subject of Remark~\ref{rem:su3cover}, and no result uses it.

\subsection{A corrector of degree two}

\begin{lemma}\label{lem:corrector}
For $b\in rK$, $\|h\|=1$ and every smooth real function $u$ on $\SU(3)$,
\[
L_h(b)\le\sqrt{\nu_b|\nabla u|^2}+\sqrt{\Var_{\nu_b}(\varphi_h+Lu)/
\gamma(r)} .
\]
\end{lemma}

\begin{proof}
Let $-L\psi=\varphi_h-\nu_b\varphi_h$. For a 1-Lipschitz $g$, $|\nabla g|\le1$
almost everywhere, because $d$ is at most the geodesic distance, so
$\Cov(g,\varphi_h)=\nu_b\ip{\nabla g}{\nabla\psi}\le\nu_b|\nabla\psi|$. Write
$\psi=u+\chi$. Since $\nu_b(Lu)=0$, $\chi$ solves $-L\chi=X-\nu_bX$ with
$X=\varphi_h+Lu$, and
\[
\nu_b|\nabla\chi|^2=\Cov(\chi,X)\le\sqrt{\Var\chi\,\Var X}\le
\sqrt{\nu_b|\nabla\chi|^2\Var X/\gamma}
\]
by Lemma~\ref{lem:gap}. Hence $\nu_b|\nabla\chi|^2\le\Var X/\gamma$, and
$\nu_b|\nabla\psi|\le\sqrt{\nu_b|\nabla u|^2}+\sqrt{\nu_b|\nabla
\chi|^2}$.
\end{proof}

The best $u$ is $\psi$ itself, and then the second term vanishes. With
$u=s\varphi_h$, Lemma~\ref{lem:gradients} gives $\varphi_h+Lu=(1-s\lambda_F)
\varphi_h+s\Gamma$ with $\Gamma=\ip{\nabla V}{\nabla\varphi_h}$; the choice
$s=1/\lambda_F$ removes $\varphi_h$ and leaves the drift. In floating
point this blended corrector keeps $2r\sup_hL_h$ below one up to about
$\beta_W=0.715$ (Sec.~\ref{sec:limits}). We take $u$ in a space of
polynomials of degree two.

Let $\mathcal P_2$ be the real vector space of real polynomials of degree one
or two in the entries $u_{ij}$ of $U$ and $\bar u_{ij}$ of $\bar U$. It has
dimension $189$: a basis $(B_k)$ consists of $\frac12(m+\bar m)$ and
$\frac1{2i}(m-\bar m)$ for each pair $\{m,\bar m\}$ of conjugate monomials with
$m\ne\bar m$, and $m$ itself when $m=\bar m$. Identify $h\in\C^{3\times3}$
with $\R^{18}$ through the real and imaginary parts of its entries. For a real
$189\times18$ matrix $C$ put
\[
q_h=\sum_{k}\sum_{m=1}^{18}C_{km}h_mB_k\in\mathcal P_2 ,
\]
linear in $h$. For diagonal $b=\operatorname{diag}(a_1,a_2,x_3+iy_3)$ we have
$V=\sum_kb_k\varphi_{F_k}$ with $(b_k)=(a_1,a_2,x_3,y_3)$ and $F=(e_{11},e_{22},
e_{33},ie_{33})$, so
\begin{equation}\label{eq:Xq}
X_h=\varphi_h+Lq_h=\varphi_h+\Delta q_h+\sum_kb_k\ip{\nabla\varphi_{F_k}}
{\nabla q_h}
\end{equation}
is a polynomial of degree at most three, affine in $b$, while $\nabla q_h$
does not depend on $b$. The squares of these functions have degree at most
six, so the quadratic forms $h\mapsto\nu_b|\nabla q_h|^2$ and
$h\mapsto\nu_b[(X_h-\kappa)^2]$ are combinations of moments of $\nu_b$ of
degree at most six.

To compute $\Delta$ and $\ip{\nabla f}{\nabla g}$ exactly we use the basis of
$\mathfrak{su}(3)$
\[
\begin{gathered}
e_{jk}-e_{kj},\quad i(e_{jk}+e_{kj})\quad(j<k),\\
i(e_{11}-e_{22}),\quad i(e_{11}+e_{22}-2e_{33}),
\end{gathered}
\]
acting as left-invariant fields $X_af(U)=\frac d{dt}f(Ue^{tX_a})|_{t=0}$, with
weights $w_a=\frac12$ for the first seven and $\frac16$ for the last. Then
$\sum_aw_aX_a\otimes X_a$ is the Casimir tensor of $\ip XY=-\Tr(XY)$, so
\[
\ip{\nabla f}{\nabla g}=\sum_aw_a\,X_af\,X_ag,\qquad\Delta=\sum_aw_aX_a^2 .
\]
The fields map monomials to combinations of monomials of the same degree with
coefficients in $\Z[i]$; for instance $\Delta\varphi_h=-\frac83\varphi_h$, as in
Lemma~\ref{lem:gradients}.

\subsection{Orbits of staple sums}

\begin{lemma}\label{lem:orbits}
Let $V,W\in\SU(3)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $L_h(VbW)=L_{V^{-1}hW^{-1}}(b)$ and $L_h(\bar b)=L_{\bar h}(b)$.
\item Every $b\in\C^{3\times3}$ is in the orbit of some
$\operatorname{diag}(a_1,a_2,z_3)$ with $a_1\ge a_2\ge|z_3|$ and
$\operatorname{Im}z_3\ge0$.
\item A diagonal matrix lies in $K$ if and only if it lies in the convex hull
of the diagonal torus $T$ of $\SU(3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $U$ has law $\nu_{VbW}$ then $WUV$ has law $\nu_b$; the map preserves
$d$ and Haar measure, and $\varphi_h(U)=\varphi_{V^{-1}hW^{-1}}(WUV)$. For
$\bar b$ use $U\mapsto\bar U$. (ii) Take a singular value decomposition
$b=V_1\Sigma W_1$ and move the determinants of $V_1,W_1$ into the last
entry; a complex conjugation makes $\operatorname{Im}z_3\ge0$. (iii) Let $c$ be
diagonal with nonzero entries of distinct moduli and let $U$ maximise
$\ReTr(cU)$ on $\SU(3)$. The derivative along $\mathfrak{su}(3)$ vanishes, so
the anti-Hermitian part of $cU$ is a multiple $i\lambda I$ of the identity
and $cU=H+i\lambda I$ with $H$ Hermitian. Then $H^2+\lambda^2I=cc^*$ is diagonal
with distinct entries, $H$ commutes with it and is diagonal, and $U\in T$.
Hence $\max_{\SU(3)}\ReTr(cU)=\max_T\ReTr(ct)$ for such $c$, and by continuity
for every diagonal $c$. A diagonal matrix outside $\operatorname{conv}T$ is
separated from it by such a functional, which then separates it from $K$.
\end{proof}

Since every $b\in rK$ has operator norm at most $r$,
\[
\Lambda(r)=\sup\Bigl\{\sup_{\|h\|=1}L_h(b):b\in\mathcal R_r\Bigr\},
\]
where $\mathcal R_r$ is the set of $\operatorname{diag}(a_1,a_2,x_3+iy_3)\in
r\operatorname{conv}T$ with $a_1\ge a_2\ge|x_3+iy_3|$ and $y_3\ge0$, a subset of
the box $[0,r]^2\times[-r,r]\times[0,r]$ in the coordinates
$(a_1,a_2,x_3,y_3)$.

\subsection{Exact moments and interpolation}

\begin{lemma}\label{lem:characters}
For $D,D'\in\C^{3\times3}$ let $\E_H$ be the Haar mean on $\SU(3)$ and
\[
Z(D,D')=\E_H\exp\bigl(\tfrac12\Tr(UD)+\tfrac12\Tr(\bar UD')\bigr).
\]
Then
\[
Z(D,D')=\sum_{p\ge q\ge0}\frac{s_{(p,q)}(DD'^{\top})\,G_{p,q}(\det D)\,
G_{p,q}(\det D')}{d_{p,q}} ,
\]
with $G_{p,q}(z)=\sum_{k\ge0}c_{(p+k,q+k,k)}z^k$, $c_\lambda=2^{-|\lambda|}/
\prod\operatorname{hooks}(\lambda)$, $d_{p,q}=\frac12(p-q+1)(q+1)(p+2)$ and
$s_{(p,q)}$ the Schur polynomial. The moments of degree $j$ in $U$ and $k$ in
$\bar U$ are $\E_H[u^\alpha\bar u^{\beta}e^{\ReTr(Ub)}]=2^{|\alpha|+|\beta|}
\partial_D^\alpha\partial_{D'}^{\beta}Z(b,\bar b)$, the entry $u_{ij}$ pairing with
$D_{ji}$.
\end{lemma}

\begin{proof}
We use $(\Tr X)^n=\sum_{\lambda\vdash n}f^\lambda s_\lambda(X)$, where
$f^\lambda$ is the number of standard tableaux of shape $\lambda$, given by
the hook length formula~\cite[Cor.~7.21.6]{Sta99}. Expanding the
exponential gives
\[
e^{\frac12\Tr X}=\sum_{n\ge0}\frac{(\Tr X)^n}{2^nn!}=\sum_\lambda
c_\lambda s_\lambda(X),
\]
the sum over partitions with at most three parts. For $U\in\SU(3)$ one has
$s_{\lambda+(k,k,k)}(UD)=(\det D)^ks_\lambda(UD)$, so
\[
e^{\frac12\Tr(UD)}=\sum_{p\ge q}G_{p,q}(\det D)\,\chi_{p,q}(UD),
\]
where $\chi_{p,q}$ is the irreducible character of highest weight
$(p,q,0)$ and $d_{p,q}$ its dimension. Since $\bar U=(U^{-1})^\top$, we have
$\chi_{p,q}(\bar UD')=\chi_{p,q}(U^{-1}D'^\top)$, and Schur
orthogonality~\cite[Ch.~2]{Bum13},
\[
\E_H\bigl[\chi_\rho(UA)\chi_{\rho'}(U^{-1}B)\bigr]=
\delta_{\rho\rho'}\frac{\chi_\rho(AB)}{d_\rho},
\]
gives the expansion. The bound below gives absolute convergence. Finally $\ReTr(Ub)=
\frac12\Tr(Ub)+\frac12\Tr(\bar U\bar b)$.
\end{proof}

The computation keeps $p\le34$ and $k\le11$. Every omitted partition has
more than $34$ boxes, and since $|s_\lambda(X)|\le\dim(\lambda)\|X\|^{|\lambda|}$ and
$\sum_{\lambda\vdash n}f^\lambda\dim\lambda=3^n$ by Schur--Weyl duality, the omitted
part of each factor is at most $\sum_{n>34}(\frac32\|D\|)^n/n!$; Cauchy's
estimate on a polydisc around $b$ turns this into a bound for every
derivative (Appendix~\ref{app:cover}).

\begin{lemma}[Interpolation on a box]\label{lem:boxes}
Let $Q=\prod_k[l_k,l_k+w_k]$ in the coordinates $(a_1,a_2,x_3,y_3)$, with
corners $b_i$ and multilinear weights $\omega_i(b)\ge0$, $\sum_i\omega_i(b)=1$,
and let $\varsigma=w_1^2+w_2^2+\max(w_3^2,w_4^2)$. For $b\in Q$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $Z(b)\ge e^{-\varsigma/8}\sum_i\omega_i(b)Z(b_i)$;
\item $\nu_b(f)\le e^{\varsigma/8}\max_i\nu_{b_i}(f)$ for every $f\ge0$ that
does not depend on $b$;
\item if $Y_b=(\mathcal A+\sum_k(b_k-\beta_k)\mathcal B_k)^2$ with functions
$\mathcal A,\mathcal B_k$ of $U$ and a fixed point $\beta$, then
\[
\nu_b(Y_b)\le e^{\varsigma/8}\Bigl(\max_i\nu_{b_i}(Y_{b_i})+\sum_k
\frac{w_k^2}4\,\frac{\max_iZ(b_i)\nu_{b_i}(\mathcal B_k^2)}{\min_iZ(b_i)}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $E(b)=e^{\ReTr(Ub)}=\prod_ke^{c_kb_k}$, where
\[
c=(\operatorname{Re}u_{11},\operatorname{Re}u_{22},\operatorname{Re}u_{33},
-\operatorname{Im}u_{33}),
\]
so that $|c_k|\le1$ and $c_3^2+c_4^2\le1$. In each coordinate the chord of $e^{c_kx}$
over $[l_k,l_k+w_k]$ lies above the function and, by Hoeffding's
lemma~\cite{Hoe63} for a two-point variable, below $e^{c_kx}e^{c_k^2w_k^2/8}$.
Multiplying,
\begin{equation}\label{eq:hoeffding}
E(b)\le\sum_i\omega_i(b)E(b_i)\le E(b)\,e^{\sum_kc_k^2w_k^2/8}\le E(b)\,
e^{\varsigma/8}.
\end{equation}
Integrating the right inequality gives (i), and (ii) follows from the left
one and (i). For (iii) let $\mathcal F(b)=Y_bE(b)$ and $I_k$ the linear
interpolation in the $k$-th coordinate, so that $\mathcal F-I_1I_2I_3I_4
\mathcal F=\sum_kI_1\cdots I_{k-1}(\mathcal F-I_k\mathcal F)$. Along the $k$-th
coordinate $\mathcal F$ is $\ell^2e^{c_kx}$ times a positive factor, with $\ell$
affine of slope $\mathcal B_k$, and $\partial_k^2\mathcal F=((c_k\ell+2\mathcal
B_k)^2-2\mathcal B_k^2)E\ge-2\mathcal B_k^2E$. With the Green kernel of the
interval, whose integral is at most $w_k^2/8$,
\[
\mathcal F-I_k\mathcal F\le2\mathcal B_k^2\int G\,E\le\tfrac{w_k^2}4\mathcal
B_k^2\sum_i\omega_i^{(k)}E(b_i)
\]
by the left inequality of~\eqref{eq:hoeffding}, with weights $\omega_i^{(k)}
\ge0$ of sum one that do not depend on $U$. The operators $I_j$ have
nonnegative weights of sum one; integrate over $U$ and divide by $Z(b)$,
bounded below by (i).
\end{proof}

\subsection{The cover}\label{ssec:cover}

Fix a box $Q$ and a matrix $C$. For any constant $\kappa$, $\Var(X_h)\le
\nu_b[(X_h-\kappa)^2]$; take $\kappa=\ip{\kappa(b)}h$ with $\kappa(b)$ affine in
$b$, fitted to the means at the corners. By~\eqref{eq:Xq}, $X_h-\kappa=
\mathcal A+\sum_k(b_k-\beta_k)\mathcal B_k$ with $\beta$ the centre of $Q$ and
$\mathcal B_k=\ip{\nabla\varphi_{F_k}}{\nabla q_h}-\ip{\partial_k\kappa}h$, and
Lemmas~\ref{lem:corrector} and~\ref{lem:boxes} give, for all $b\in Q\cap
\mathcal R_r$,
\begin{equation}\label{eq:BQ}
\begin{split}
\sup_hL_h(b)\le{}&\sqrt{e^{\varsigma/8}\max_i\lambda_A(b_i)}\\
&+\sqrt{\frac{e^{\varsigma/8}}{\gamma(r)}\Bigl(\max_i\lambda_V(b_i)+
\frac{e_N}{\min_iZ(b_i)}\Bigr)} ,
\end{split}
\end{equation}
where $e_N=\sum_k\frac{w_k^2}4\max_iZ(b_i)\lambda_k(b_i)$ and $\lambda_A$,
$\lambda_V$, $\lambda_k$ are the largest eigenvalues of the quadratic forms
$h\mapsto\nu_{b_i}|\nabla q_h|^2$, $h\mapsto\nu_{b_i}[(X_h-\kappa)^2]$ at $b=b_i$,
and $h\mapsto\nu_{b_i}[\mathcal B_k^2]$ on $\R^{18}$. Their entries are moments
of $\nu_{b_i}$ of degree at most six, computed with rigorous error bounds
(Appendix~\ref{app:cover}); each largest eigenvalue is bounded above by an
$LDL^\top$ factorisation of $tI$ minus the computed form with certified
positive pivots, plus the norm of its error matrix by Weyl's
inequality~\cite{Hig02,Joh17}.

The matrix $C$ is chosen in each box in floating point. At the mean of the
corner moments and at $b=\beta$, Lemma~\ref{lem:corrector} for $u=q_h$ is a
quadratic problem in $C$: for $\theta>0$ we minimise the trace of
$\nu|\nabla q|^2+\theta\,\Var(X)/\gamma$ over the $18$ coordinate directions
$h$, a least-squares problem of size $189$, keep the $\theta$ on a geometric grid of
$48$ values from $0.05$ to $80$ that gives the smallest bound, and round $C$ to multiples of
$2^{-30}$. Any choice gives a valid bound.

A box is discarded when it contains no point with $a_1\ge a_2\ge|z_3|$, or
when a linear functional $\ell(b)=\ReTr(c^*b)$ satisfies $\min_Q\ell>r\max_T
\ell$, which separates it from $r\operatorname{conv}T$ and hence, by
Lemma~\ref{lem:orbits}(iii), from $\mathcal R_r$.

\begin{remark}[a computation, used by no theorem]\label{rem:su3cover}
At $r=\frac32$, with $\gamma(r)=\frac{187}{128}$, the box $[0,r]^2\times
[-r,r]\times[0,r]$ is cut into $8192$ boxes of side $r/8$. Of these, $841$
survive the two tests, and for $581$ the right side $B_Q$
of~\eqref{eq:BQ}, evaluated with the error bounds of
Appendix~\ref{app:cover}, satisfies $2rB_Q<1$. Each of the other $260$ is
cut into sixteen boxes of side $r/16$; $1760$ of these survive the tests,
and all satisfy $2rB_Q<1$. The $2341$ boxes cover $\mathcal R_r$; the
largest bound is $0.999887$, on the box $[1.3125,1.5]\times[0.9375,1.125]
\times[0.5625,0.75]\times[0,0.1875]$, and the median is $0.983$
(Fig.~\ref{fig:cover}). This computation gives $2r\Lambda(r)\le0.999887$
at $r=\frac32$, and with it~\eqref{eq:alpha} and the monotonicity of
$\Lambda$ would give $\alpha\le4\beta_W\Lambda(\frac32)<1.333183\,\beta_W<1$
for $\beta_W\le\frac34$, and so the conclusions of Theorem~\ref{thm:su2}, with
$m\ge-\log(1.33319\,\beta_W)$, on that range. The same computation with
$\gamma(r)=\frac{4643}{3200}$ and the threshold $2rB_Q<1.03$ at $r=
\frac{38}{25}$ (of the $8192$ boxes, $784$ survive the tests and $690$
satisfy the threshold; each of the other $94$ is cut into sixteen, of which
$373$ survive and all satisfy it), and with $\gamma(r)=\frac{4611}{3200}$
and the threshold $2rB_Q<1.0275$ at $r=\frac{77}{50}$ ($826$ survive and
$513$ satisfy it; the other $313$ are cut into sixteen, of which $2311$
survive and $2281$ satisfy it; the other $30$ are cut into sixteen, of
which $31$ survive and all satisfy it), gives $2r\Lambda(r)\le1.029967$ at
$r=\frac{38}{25}$ and $2r\Lambda(r)\le1.027468$ at $r=\frac{77}{50}$. No
result of the paper uses these numbers.
\end{remark}

\begin{figure*}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig_cover.png}
\caption{The $2341$ boxes of Remark~\ref{rem:su3cover} at $r=\frac32$, plotted at their
centres in the coordinates $(a_1,a_2)$ of the staple sum
$\operatorname{diag}(a_1,a_2,x_3+iy_3)$, coloured by the computed bound on
$2r\sup_hL_h$ over the box; the larger points are the boxes of side $r/8$.
(a) All boxes, with height $|x_3+iy_3|$. (b) The $419$ boxes with bound
above $0.99$, with height $x_3$; the largest bounds sit in the interior of
$\mathcal R_r$, not at its extreme points. No result uses this computation.}
\label{fig:cover}
\end{figure*}

\section{SU(3) with plaquette blocks}\label{sec:su3blocks}

In this section $G=\SU(3)$, $\beta\ge0$, $\beta_W=9\beta$, $N\beta=\beta_W/3$,
and the notation is that of Sec.~\ref{sec:su3}: $d$ is the Hilbert--Schmidt
distance, $K=\operatorname{conv}\SU(3)$, $\nu_c(dU)\propto e^{\ReTr(Uc)}dU$,
$\varphi_h(U)=\ReTr(Uh)$ and $\Lambda(r)$ is the modulus
of~\eqref{eq:alpha}. Put $Z(c)=\int e^{\ReTr(Uc)}dU$ and $g=\log Z$ on
$\C^{3\times3}$, viewed as $\R^{18}$ with the inner product $\ip
xy=\ReTr(xy^*)$. The gradient of $g$ at $c$ is the conjugate mean
$m(c)^*$, $m(c)=\nu_c(U)\in K$, and $\Hess g(c)(h,h)=\Var_{\nu_c}(\varphi_h)$.
Since $Z(VcW)=Z(c)$ for $V,W\in\SU(3)$, the same holds for $g$.

The blocks are those of Lemma~\ref{lem:plaqblocks}, which concerns the line
field only and holds for every group. For a block plaquette with active
links $e_1,e_2,e_3$, $\ReTr Q_p=\ReTr(y_1y_2y_3)$ with $y_i=Q_{e_i}$ or
$Q_{e_i}^{-1}$, and the conditional law of the block is
\begin{equation}\label{eq:blocklaw3}
\mu_b(dy)\propto\exp\Bigl(\sum_i\ReTr(y_ib_i)+N\beta\ReTr(y_1y_2y_3)
\Bigr)dy ,
\end{equation}
where $b_i$ is $N\beta$ times the sum of the five staples of $y_i$ outside
the block plaquette, so $b_i\in5N\beta K$ and $\|b_i\|_{\rm op}\le5N\beta$.
On $\SU(3)^3$ we use $d(y,y')=\sum_i\|y_i-y'_i\|_{\rm HS}$.

\subsection{The sensitivity of one block}

Let $r=2\beta_W=6N\beta$. Let $\lambda_*$ and $\tau$ be a lower and an upper
bound for the eigenvalues of $\Hess g$ on $rK$, $M$ an upper bound on $rK$
for $|D^3g(c)(u,v,v)|$ over unit vectors $u,v$, and $\gamma=\gamma(r)$ the
gap of Lemma~\ref{lem:gap}. Put
\begin{equation}\label{eq:blockconst3}
\begin{gathered}
w=\tfrac32(N\beta)^2(\tau-\lambda_*),\qquad s=\Lambda(r)+(e^w-1)e^w
\sqrt{\tau/\gamma},\\
C=5(N\beta)^2\Bigl(\tau s+\frac{\sqrt3\,N\beta\,M\,e^w}{\gamma}\Bigr),\\
K_3=\frac{(1+N\beta\Lambda(r))\,s}{1-C},\qquad\alpha_3=10N\beta K_3,
\end{gathered}
\end{equation}
assuming $C<1$.

\begin{lemma}\label{lem:onesite3}
Let $a,c_0\in5N\beta K$ and
\[
\kappa(dx)\propto\exp\bigl(\ReTr(xa)+g(c_0+N\beta x)\bigr)dx\quad\text{on }
\SU(3).
\]
For every $1$-Lipschitz $f$ and every $h\in\C^{3\times3}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Cov_\kappa(f,\varphi_h)\le s\|h\|_{\rm HS}$;
\item if $c_0$ moves in the direction $k$ inside $5N\beta K$, then
\[
\bigl|\tfrac{d}{dt}\kappa(f)\bigr|\le N\beta\bigl(\tau s+\sqrt3N\beta
Me^w/\gamma\bigr)\|k\|_{\rm HS}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The segment from $c_0$ to $c_0+N\beta x$ lies in $6N\beta K=rK$, and
Taylor's formula gives
\[
g(c_0+N\beta x)=g(c_0)+N\beta\ReTr(x\,m(c_0))+R(x)
\]
with $R(x)=\frac12(N\beta)^2\Hess g(\xi)(x,x)$. Since $\|x\|_{\rm HS}^2=3$,
$R\in[\frac32(N\beta)^2\lambda_*,\frac32(N\beta)^2\tau]$ and $\operatorname{osc}
R\le w$. Hence $\kappa$ is the tilt $e^R\nu/\nu(e^R)$ of $\nu=\nu_{c'}$ with
$c'=a+N\beta m(c_0)\in rK$. By definition of $\Lambda$, $\Cov_\nu(f,\varphi_h)
\le\Lambda(r)\|h\|$. The function $f$ is $1$-Lipschitz for the geodesic
distance, which dominates $d$, so $\mathrm{sd}_\nu f\le\gamma^{-1/2}$ by
Lemma~\ref{lem:gap}, and $\mathrm{sd}_\nu\varphi_h\le\sqrt\tau\|h\|$.
Lemma~\ref{lem:tilt} gives (i).

(ii) The derivative is $\Cov_\kappa(f,\ip{\nabla g(c_0+N\beta x)}k)$. Write
$\nabla g(c_0+N\beta u)=\nabla g(c_0)+N\beta\Hess g(c_0)u+N(u)$. The linear
term is $\varphi_h$ with $\|h\|\le N\beta\tau\|k\|$ and contributes at most
$N\beta\tau s\|k\|$ by (i). On the segment from $c_0$ the Hessian moves by at
most $N\beta M\|u\|\le\sqrt3N\beta M$, so $x\mapsto\ip{N(x)}k$ is
$\sqrt3(N\beta)^2M\|k\|$-Lipschitz for $d$. The law $\kappa$ is a tilt of
$\nu$ by a function of oscillation at most $w$, so its spectral gap is at
least $e^{-w}\gamma$ by the Holley--Stroock lemma~\cite{HS87}, and the
covariance of two Lipschitz functions under $\kappa$ is at most $e^w/\gamma$
times the product of their constants.
\end{proof}

\begin{lemma}\label{lem:blockK3}
Let $C<1$. If $b,b'$ have all fields in $5N\beta K$ and differ only in $b_i$,
then $W_1(\mu_b,\mu_{b'})\le K_3\|b_i-b'_i\|_{\rm HS}$ for the metric $d$.
\end{lemma}

\begin{proof}
By the cyclic symmetry of $\ReTr(y_1y_2y_3)$ we may take $i=1$. Given
$y_1,y_3$, the law of $y_2$ is $\nu_c$ with $c=b_2+N\beta y_3y_1\in rK$.
Changing $y_1$ by $\eta$ in $d$ moves $c$ by $N\beta\eta$ and $\nu_c$ by at most
$N\beta\Lambda(r)\eta$ in $W_1$, as in~\eqref{eq:alpha}; so $F(y_1,y_3)=
\E[f\mid y_1,y_3]$ is $(1+N\beta\Lambda(r))$-Lipschitz in each variable. The
law of $(y_1,y_3)$ is proportional to $e^{\ReTr(y_1b_1)+\ReTr(y_3b_3)}
Z(b_2+N\beta y_3y_1)$, and $Z(b_2+N\beta y_3y_1)=Z(y_3^{-1}b_2+N\beta y_1)=
Z(b_2y_1^{-1}+N\beta y_3)$, so its two conditional laws have the form of
Lemma~\ref{lem:onesite3}, with $c_0=y_3^{-1}b_2$ and $c_0=b_2y_1^{-1}$.
Moving $y_3$ to $y'_3$ moves $y_3^{-1}b_2$ along a segment in $5N\beta K$ of
length at most $\|b_2\|_{\rm op}\|y_3-y'_3\|\le5N\beta\|y_3-y'_3\|$. The
coupling argument of Lemma~\ref{lem:blockK} gives $d_1\le s\varepsilon+
Cd_3$, $d_3\le Cd_1$ and $|\mu_b(f)-\mu_{b'}(f)|\le(1+N\beta\Lambda(r))(d_1+
d_3)\le K_3\varepsilon$.
\end{proof}

\subsection{The constants and the proof of Theorem~\ref{thm:su3blocks}}

\begin{proof}[Proof of Theorem~\ref{thm:su3blocks}]
Let $r=2\beta_W\le1.04$ and $\gamma=\gamma(r)$. For $c\in rK$ and unit $h$,
$\Hess g(c)(h,h)=\Var_{\nu_c}(\varphi_h)$ lies in $[0,\epsilon(r)/\gamma]$ by
Lemma~\ref{lem:su3modulus}, which also gives $\Lambda(r)\le\sqrt{\epsilon(r)}
/\gamma$; so $\lambda_*=0$ and $\tau=\epsilon(r)/\gamma$ are admissible. The
third derivative $D^3g(c)(u,v,v)$ is the third cumulant $\nu_c[(\varphi_u-
\nu_c\varphi_u)(\varphi_v-\nu_c\varphi_v)^2]$. Since $U$ and $m(c)$ lie in
$K$, whose elements have Hilbert--Schmidt norm at most $\sqrt3$,
$|\varphi_u(U)-\nu_c\varphi_u|=|\ReTr((U-m(c))u)|\le2\sqrt3$ for unit $u$,
so $|D^3g(c)(u,v,v)|\le2\sqrt3\Var_{\nu_c}(\varphi_v)\le2\sqrt3\,\tau=M$.
With these constants $\sqrt{\tau/\gamma}=\sqrt{\epsilon(r)}/\gamma$, the bound
used for $\Lambda(r)$, and $\sqrt3N\beta Me^w/\gamma=6N\beta\tau e^w/\gamma$.
Every field met in Lemmas~\ref{lem:onesite3} and~\ref{lem:blockK3} lies in
$rK$. Since $\epsilon$ is nondecreasing and $\gamma$ decreasing in $r$,
every quantity in~\eqref{eq:blockconst3} is nondecreasing in $\beta_W$ while
$C<1$, so it suffices to bound $\alpha_3$ at $\beta_W=0.52$. Changing an
active link $j$ by $\eta$ changes one staple of each of its ten partners
outside its block by a matrix of norm $\eta$, so the field $b_i$ of each
such partner moves by $N\beta\eta$, and Lemma~\ref{lem:blockK3} gives
$\sum_BC_{Bj}\le10N\beta K_3=\alpha_3(\beta_W)$.
Proposition~\ref{prop:blockstate}, whose proof does not use the group,
applies with the Hilbert--Schmidt metric.

For the numbers we use $e^w\le(1-w)^{-1}$. At $\beta_W=0.515$, $N\beta=
\frac{103}{600}$, and the proof of Theorem~\ref{thm:su3} gives $\epsilon
(1.03)\le0.667483<0.817^2$ and $\gamma=\frac{5427}{3200}$; hence $\Lambda(r)
\le0.48174$, $\tau\le0.39358$, $w\le0.017398$, $s\le0.49043$, $C\le
0.064287$, $K_3\le0.56747$ and $\alpha_3\le0.9742$. At $\beta_W=0.52$,
$N\beta=\frac{13}{75}$ and $\gamma=\frac{5411}{3200}$. The terms of the
series for $Z_*(1.04)$ in the proof of Theorem~\ref{thm:su3} are at most
$1$, $0$, $0.2704$, $0.0468694$, $0.0365581$, $0.0095052$, $0.0035697$,
$0.0009424$ and $0.0002581$, with sum at most $1.3681029$, and the last term
is less than $1.31\cdot10^{-4}$; so $Z_*(1.04)\le1.368234$, $e^{-0.208}\ge
0.812132$, $\frac{5e^{-0.208}}{9Z_*(1.04)}\ge0.329756$ and $\epsilon(1.04)\le
0.670244<0.81869^2$. Hence $\Lambda(r)\le0.48417$, $\tau\le0.39638$, $w\le
0.017864$, $s\le0.49314$, $C\le0.066654$, $K_3\le0.5727$ and $\alpha_3\le
0.9927$. With $y=1-\alpha_3$, $-\frac12\log\alpha_3\ge\frac12(y+\frac{y^2}2)$,
which is at least $0.013$ at $\beta_W=0.515$ and $0.0036$ at $0.52$.
\end{proof}

\begin{remark}[a computation, used by no theorem]\label{rem:su3blocks}
The single-link criterion ends where $2r\Lambda(r)$ reaches one. Before the
corrections for the three links the block sum is $\frac{10}{12}$ of the
single-link sum $2r\Lambda(r)$, so it can stay below one while $2r\Lambda(r)$
is slightly above one. With the constants of Lemma~\ref{lem:su3modulus} the
corrections use most of that room: evaluated in floating point, $\alpha_3$
of Theorem~\ref{thm:su3blocks} reaches one near $\beta_W=0.522$, and the
bound $\alpha_1$ of Theorem~\ref{thm:su3} near $0.5176$.

Computed constants go further. For $V,W\in\SU(3)$, $g(VcW)=g(c)$ and $x\mapsto VxW$ is an isometry, so the
eigenvalues of $\Hess g$ and the norm of $D^3g$ are constant on the orbits,
and by Lemma~\ref{lem:orbits} it suffices to bound them on $\mathcal R_r$. The
derivatives of $g$ are the cumulants of $\varphi$ under $\nu_c$. Cut the box
$[0,r]^2\times[-r,r]\times[0,r]$ into boxes of side $r/8$ and keep the $841$
($784$ at $r=\frac{38}{25}$, $826$ at $r=\frac{77}{50}$) that survive the two tests of Sec.~\ref{ssec:cover}. On each box $Q$ we
compute, with rigorous error bounds, the moments of $\varphi$ of degree at
most three at the sixteen corners $b_i$ and at the centre $b_0$, and put
$k=m(b_0)$, the mean of $\varphi$ at the centre.

\emph{Upper bound.} For $b\in Q$ and every $h$, $\Var_{\nu_b}(\varphi_h)\le
\nu_b[(\varphi_h-\ip kh)^2]\le e^{\varsigma/8}\max_i\nu_{b_i}[(\varphi_h-
\ip kh)^2]$ by Lemma~\ref{lem:boxes}(ii).

\emph{Lower bound.} Integrating the right inequality of~\eqref{eq:hoeffding}
against $f\ge0$ and dividing by $Z(b)\le\sum_i\omega_iZ(b_i)$, the left one,
gives $\nu_b(f)\ge
e^{-\varsigma/8}\min_i\nu_{b_i}(f)$. With $f=(\varphi_h-\nu_b\varphi_h)^2$ this
gives $\Var_{\nu_b}(\varphi_h)\ge e^{-\varsigma/8}\min_i\Var_{\nu_{b_i}}
(\varphi_h)$.

\emph{Third cumulant.} Put $\delta=m(b)-k$. The mean value theorem and the
upper bound give $\|\delta\|\le\tau\rho+e$, with $\rho$ the largest distance
from $b_0$ in $Q$ and $e$ the error of the computed mean. Expanding the
central moment about $k$,
\[
\begin{aligned}
D^3g(b)(u,v,v)&=T_b(u,v,v)-\delta_u\Var(\varphi_v)\\
&\quad-2\delta_v\Cov(\varphi_u,\varphi_v)-\delta_u\delta_v^2 ,
\end{aligned}
\]
with $T_b=\nu_b[(\varphi-k)^{\otimes3}]$, $\delta_u=\ip\delta u$ and the
moments under $\nu_b$. For a function $G$ of either sign, writing $G=G^+-G^-$
and applying the two bounds above to $G^\pm$ gives
$|\nu_b(G)|\le(\max_i|\nu_{b_i}(G)|+\varepsilon\max_i\nu_{b_i}|G|)/(1-
\varepsilon)$ with $\varepsilon=1-e^{-\varsigma/8}$. For $G=(\varphi_u-k_u)
(\varphi_v-k_v)^2$ we use $|\nu_{b_i}(G)|\le\|T_{b_i}\|$, the largest singular
value of the $18\times324$ unfolding of $T_{b_i}$, and $\nu_{b_i}|G|\le2\sqrt3
\,\nu_{b_i}[(\varphi_v-k_v)^2]$, since $\|U-k\|_{\rm HS}\le2\sqrt3$. The
largest eigenvalues and singular values are bounded as in
Sec.~\ref{ssec:cover}, and the maxima over these boxes are given below
(Appendix~\ref{app:plaqblocks}).
In this way every eigenvalue of $\Hess g$ on $rK$ lies in $[0.056015,
0.247316]$ at $r=\frac32$ and $|D^3g(c)(u,v,v)|\le0.182126$ for unit
$u,v$; at $r=\frac{38}{25}$ the numbers are $[0.054978,0.248280]$ and
$0.183546$, and at $r=\frac{77}{50}$ they are $[0.053955,0.249240]$ and
$0.184989$. With these constants and the bounds for $2r\Lambda(r)$ of
Remark~\ref{rem:su3cover}, the quantities of~\eqref{eq:blockconst3}
evaluated in ball arithmetic are, at $\beta_W=\frac34$, $w\le0.017935$,
$s\le0.34088$, $C\le0.043520$, $K_3\le0.38609$ and $\alpha_3\le0.96521$;
at $\beta_W=0.72$, $\alpha_3\le0.91815$; at $\beta_W=0.76$, $w\le0.018609$,
$s\le0.34673$, $C\le0.045770$, $K_3\le0.39454$ and $\alpha_3\le0.99950$; at
$\beta_W=0.77$, $w\le0.019298$, $s\le0.34186$, $C\le0.047232$, $K_3\le
0.38953$ and $\alpha_3\le0.99978$. They would carry the block criterion to
$\beta_W=0.77$, with a gap of $0.0177$ at $\frac34$, where the cover of
Remark~\ref{rem:su3cover} alone gives $1.1\cdot10^{-4}$. Evaluated in
floating point with the constants of a scan of $\mathcal R_r$, the block
sum stays below one up to $\beta_W\approx0.78$. No result of the paper uses
these numbers.
\end{remark}

\section{Where the methods stop}\label{sec:limits}

\emph{$\SU(2)$.} Theorem~\ref{thm:ceiling} closes the single-link route in
every forest gauge at $\beta_W=\frac13$. Blocks of several links, where the
influence of a boundary link on a whole block is bounded at once, in the
spirit of the Dobrushin--Shlosman criterion~\cite{DS85}, pass it:
plaquette blocks reach $\beta_W=0.348$ (Theorem~\ref{thm:blocks}), and the
floating-point bound of Remark~\ref{rem:blockgap}, which no result uses,
stops near $0.357$. Larger blocks are the next step.

\emph{Curvature.} Remark~\ref{rem:hf} locates the end of the curvature
method in this gauge between $|\beta|=\frac1{29}$ and $\frac1{26.25}$; the
computation of Remark~\ref{rem:certificate}, which no result uses, moves
the first value to $1/28.840002$.

\emph{$\SU(3)$.} Theorems~\ref{thm:su3} and~\ref{thm:su3blocks} use the
bound of Lemma~\ref{lem:su3modulus}, whose losses are Jensen's inequality and
the Poincar\'e inequality for $\varphi_h$; evaluated in floating point, it
keeps $\alpha_1$ below one up to $\beta_W\approx0.5176$ and $\alpha_3$ up to
$0.522$. The route of Sec.~\ref{sec:su3} with a corrector bounds the
$H^{-1}(\nu_b)$ norm of $\varphi_h-\nu_b\varphi_h$, which is at least
$L_h(b)$, and needs it uniformly on $rK$. Its Galerkin values (polynomials
of degree two) at matrices of $rK$ give $2r$ times the norm equal to $0.79$
at $r=1.25$, $0.89$ at $r=1.4$, $0.97$ at $r=1.5$ and $1.009$ at $r=1.55$, so
the route stops at or below $\beta_W\approx0.77$ even with exact constants.
With $u=s\varphi_h$, Lemma~\ref{lem:corrector} stops earlier: in floating
point its largest values on $\mathcal R_r$ lie on the face
$\operatorname{diag}(r,\rho,\rho)$ with $\rho$ between $0.75r$ and $0.8r$, and
$2r$ times the bound is $0.9458$ at $r=1.36$, $0.9767$ at $r=1.40$ and $1.0080$
at $r=1.44$, so this corrector ends near $\beta_W\approx0.715$. With $u=q_h$
of degree two the largest values on the same face are $0.9305$ at $r=1.44$,
$0.9729$ at $r=1.50$ and $1.0018$ at $r=1.54$ (Fig.~\ref{fig:face}), close to the
Galerkin values. Lemma~\ref{lem:gap} therefore costs little at these
couplings, and most of the distance between the floating-point value at
$r=1.5$ and the computed $0.999887$ of Remark~\ref{rem:su3cover} is the
interpolation over boxes. With this corrector the single-link bound would
reach $\frac34$ and the blocks $0.77$ (Remarks~\ref{rem:su3cover}
and~\ref{rem:su3blocks}), but these evaluations are computations and no
result uses them; a bound for the corrector of degree two that holds on all
of $rK$ and is derived by hand is the missing step. Past $0.78$ one needs
larger blocks, whose sensitivity does not go through the one-link
modulus.

\begin{figure*}[t]
\centering
\includegraphics[width=0.84\textwidth]{figures/fig_face.png}
\caption{The floating-point value of $2r\sup_h$ of the bound of
Lemma~\ref{lem:corrector} on the face $b=\operatorname{diag}(r,\rho,\rho)$, as
a function of $\rho/r$, for $r=1.44$, $1.50$ and $1.54$: dashed with the
corrector $u=s\varphi_h$ for the best $s$, solid with $u=q_h$ of degree two
for the best $C$. The grey plane is the Dobrushin threshold one. The first
corrector is above it already at $r=1.44$; the second stays below it at
$r=1.50$, where the computation of Remark~\ref{rem:su3cover} bounds it on
all of $\mathcal R_r$, and crosses it by $r=1.54$.}
\label{fig:face}
\end{figure*}

\emph{Other groups.} For groups other than $\SU(2)$ and $\SU(3)$ only the
curvature route is carried out here (Theorem~\ref{thm:groups}), and it stops
where the bound $\frac{29}2$ uses up the curvature of $G$, at
$N|\beta|=\frac2{29}\kappa_G$. The Dobrushin route needs a bound for the Kantorovich
modulus of the one-link measure of each group, which is not attempted here.

\emph{The four open problems.} Our earlier paper~\cite{BB26a} listed four
problems between the strong-coupling results and the Clay
problem~\cite{JW06}: (1) uniqueness and a gap at intermediate fixed
coupling; (2) the crossover from strong coupling to Ba{\l}aban's
weak-coupling regime; (3) the continuum limit with the
Osterwalder--Schrader axioms; and (4) a gap in physical units. The present
paper moves the boundary of (1): for $\SU(2)$ from $\beta_W=\frac29$ to
$0.348$, for $\SU(3)$ from $\frac9{32}$ to $0.52$, with a gap at $\frac12$ of
$0.052$ in lattice units, and for every compact simple
group, the exceptional groups included, past the curvature ceiling of the
ungauged measure, with an explicit gap. It does not close (1); the region
between these values and the scaling region, near $\beta_W\approx2.2$ for
$\SU(2)$ and $\beta_W\approx6$ for $\SU(3)$, is open, and with it problem
(2). Problems (3) and (4) are not solved here. Every bound proved here is uniform
in lattice units, so by~\cite{BB26b} none of them can by itself produce a
continuum mass gap; that requires control of the gap in physical units along
the renormalisation group flow~\cite{Bal84a,BSB26}.\footnote{Every one of these approaches needs an input at physical
length scales. Renormalisation group approaches to the ultraviolet behaviour
of gauge and gravitational theories, of which~\cite{Bal84a,Dim13} are the
rigorous ones for Yang--Mills theory, have also been proposed for the
effective dimension of spacetime~\cite{SBG26} and for completions of quantum
gravity~\cite{Bha22,BRS26}; they do not bear on the infrared estimates
needed here.}

\emph{The continuum problem.} Two general facts limit what can be imported
into problems (3) and (4) above from constructions of continuum measures.
Both concern a random distribution $F$ on $\R^d$, a Borel probability
measure on the tempered distributions with finite moments, and the growth
condition
\begin{equation}\label{eq:growth}
\E\,e^{F(\chi)}\le e^{C(\|\chi\|_1+\|\chi\|_2^2)}\qquad\text{for all real }
\chi\in\mathcal S(\R^d),
\end{equation}
which is the growth condition of the regularity axiom of Glimm and Jaffe at
$p=2$~\cite[Sect.~6.1, (6.1.5)]{GJ87}. The next proposition shows that it
rules out every field whose two-point function is too singular at short
distance.

\begin{proposition}\label{prop:growth}
Let $F$ satisfy~\eqref{eq:growth}, and suppose that its connected two-point
function is, off the diagonal, a locally integrable function $S_2(x,y)$
with $S_2(x,y)\ge c|x-y|^{-2\Delta}\bigl(\log\frac1{|x-y|}\bigr)^{-k}$ for
$0<|x-y|\le r_0$, where $c>0$, $k\ge0$ and $2\Delta>d$. Then $F$ does not
exist: no random distribution has both properties.
\end{proposition}

\begin{proof}
Applying~\eqref{eq:growth} to $\chi$ and $-\chi$ and using $\cosh x\ge1+\frac{x^2}2$
gives $\E F(\chi)^2\le2(e^{C(\|\chi\|_1+\|\chi\|_2^2)}-1)$. Fix nonnegative
$\varphi,\psi\in C_c^\infty(\R^d)$, not zero, with supports in a ball of
radius $\frac R2$ and at distance $\delta>0$ from each other, and put
$\varphi_\varepsilon(x)=\varepsilon^{-d/2}\varphi(x/\varepsilon)$, and likewise
$\psi_\varepsilon$. Then $\|\varphi_\varepsilon\|_2=\|\varphi\|_2$ and
$\|\varphi_\varepsilon\|_1=\varepsilon^{d/2}\|\varphi\|_1\le\|\varphi\|_1$ for
$\varepsilon\le1$, so the covariance of $F(\varphi_\varepsilon)$ and
$F(\psi_\varepsilon)$ is bounded uniformly in $\varepsilon$ by the
Cauchy--Schwarz inequality. On the other hand the supports of
$\varphi_\varepsilon$ and $\psi_\varepsilon$ are disjoint, and for $u,v$ in the
supports $\varepsilon\delta\le|\varepsilon u-\varepsilon v|\le\varepsilon R$.
For $\varepsilon R\le r_0$ and $\varepsilon R<1$ the lower bound for $S_2$
therefore gives
\[
\begin{split}
\Cov\bigl(F(\varphi_\varepsilon),F(\psi_\varepsilon)\bigr)&=\varepsilon^d\!\int\!\!\int
\varphi(u)\psi(v)S_2(\varepsilon u,\varepsilon v)\,du\,dv\\
&\ge c\,R^{-2\Delta}\varepsilon^{d-2\Delta}\Bigl(\log\frac1{\varepsilon\delta}\Bigr)^{-k}
\|\varphi\|_1\|\psi\|_1 ,
\end{split}
\]
which tends to infinity as $\varepsilon\to0$.
\end{proof}

The action density $\Tr F_{\mu\nu}F_{\mu\nu}$ has dimension $\Delta=4$ in four
dimensions. A two-sided short-distance law of the form $|x-y|^{-8}$ times
the fourth power of the running coupling, which is what asymptotic freedom\footnote{For $\SU(N)$ the renormalisation group gives~\cite{GW73,Pol73}, with $b_0=11N/(48\pi^2)$ and the invariant scale $\Lambda$,
\[
g(a)^{-2}=2b_0\log\tfrac1{a\Lambda}+O\bigl(\log\log\tfrac1{a\Lambda}\bigr),
\]
so the inverse coupling $\beta_W=2N/g(a)^2$ grows like $\frac{11N^2}{12\pi^2}\log\frac1{a\Lambda}$ along the continuum tuning.}
predicts, has $2\Delta=8>4$ and $k=2$; so that field
cannot satisfy~\eqref{eq:growth}, and a proof of rotation invariance for it
has to use something other than this condition. In three dimensions the free part of the action density
already has $2\Delta=6>3$. Condition~\eqref{eq:growth} suits fields of
dimension at most $\frac d2$, such as the field strength of the free Maxwell
field, whose covariance is bounded in momentum space.

Positivity, symmetry and regularity do not produce a gap by themselves.

\begin{proposition}\label{prop:nogapgff}
On $\R^4$ let $F$ be the centred Gaussian random distribution with
covariance
\[
\widehat C(p)=\int_0^1\frac{m^2}{|p|^2+m^2}\,dm .
\]
Then $F$ is invariant under all Euclidean motions, reflection positive,
satisfies~\eqref{eq:growth} with $C=\frac12$, and its Osterwalder--Schrader
Hamiltonian has no gap above the vacuum.
\end{proposition}

\begin{proof}
Since $0\le\widehat C\le1$, $\E e^{F(\chi)}=e^{\frac12\ip\chi{C\chi}}\le e^{\frac12
\|\chi\|_2^2}$, with the unitary Fourier transform. Invariance is clear. The
covariance is the integral over $m\in(0,1)$, with the weight $m^2dm$, of the
covariances of free fields of mass $m$, each of which is reflection
positive~\cite[Sect.~6.2]{GJ87}; a positive combination of reflection
positive covariances is reflection positive, and so is the Gaussian measure
with such a covariance~\cite[Sect.~6.2]{GJ87}. For $\chi(t,\mathbf x)=h(t)g(\mathbf x)$
with $h\ge0$ supported in $t>0$, not zero, and $\hat g(0)\ne0$, the vector
$v=F(\chi)$ is orthogonal to the vacuum, and after the Fourier transform in
$\mathbf x$,
\[
\begin{split}
\ip v{e^{-sH}v}={}&\int_0^1m^2\,dm\int\frac{|\hat g(\mathbf k)|^2}{2\omega}
e^{-\omega s}\\
&\times\Bigl(\int_0^\infty h(t)e^{-\omega t}dt\Bigr)^2\,d\mathbf k ,
\end{split}
\]
with $\omega=\sqrt{|\mathbf k|^2+m^2}$ and constants absorbed in $\hat g$.
If $H$ had a gap $m_0>0$, the left side would be at most $e^{-m_0s}\|v\|^2$.
For $0<\eta<m_0$ the part of the integral with $m,|\mathbf k|\le\eta/2$ is at
least $c_\eta e^{-\eta s}$ with $c_\eta>0$, a contradiction as $s\to\infty$.
\end{proof}

The Gaussian field of Proposition~\ref{prop:nogapgff} is not a gauge theory;
it shows only that an infrared estimate, such as a bound
$\ip{v_a}{T_a^{\lfloor t/a\rfloor}v_a}\le C_ve^{-m_*t}$ uniform in the spacing $a$
along the continuum tuning, has to be proved in addition to the axioms. The
lattice bounds of this paper are of this form only with $m_*$ proportional
to $1/a$, and by~\cite{BB26b} such bounds give trivial limits. The routes we
know to a continuum gap therefore all stop at the same two estimates: the
construction of the infinite-volume continuum measure past
Ba{\l}aban's small-field analysis~\cite{Bal84a,Bal89b}, and a decay estimate in physical
units at large scales.

\section{The continuum step at one physical scale}\label{sec:bypass}

The bounds of the preceding sections hold at fixed coupling and give a gap
that is at least a fixed number in lattice units, and~\cite{BB26b} shows that
no such bound can produce a continuum gap. This section replaces the
single-link condition of Proposition~\ref{prop:state} by a condition on one
cube of $n^4$ sites, averaged over its translates in the manner of Dobrushin
and Shlosman~\cite{DS85}, and proves that the condition gives a gap of order
$1/n$ in lattice units. If it holds with $n$ proportional to $1/a$, that is,
in a cube of fixed physical size, the gap survives in physical units and
passes to every continuum limit (Theorem~\ref{thm:transfer}). The two
statements that remain unproved, the cube estimate and the existence of the
limit, are stated in Sec.~\ref{sec:inputs}.

\subsection{Averaged cubes}

For a finite set $V\subset A$ let $\gamma_V(\cdot\mid Q)$ be the probability
measure on $G^V$ with density proportional to $\exp\bigl(N\beta\sum_{p\cap
V\ne\emptyset}\ReTr Q^F_p\bigr)$ with respect to Haar measure, the links
outside $V$ being those of $Q$. Its conditional law of $Q_e$, $e\in V$, given
the other links of $V$ is $\gamma^F_e$. Write $d_V(Q_V,Q'_V)=\sum_{i\in V}
\delta(Q_i,Q'_i)$ and, for $j\in A\setminus V$,
\[
C_{V,j}=\sup\frac{W_1^{d_V}\bigl(\gamma_V(\cdot\mid Q),\gamma_V(\cdot\mid
Q')\bigr)}{\delta(Q_j,Q'_j)},
\]
the supremum over pairs that differ only at $j$; $W_1^{d_V}$ is the
Kantorovich distance for $d_V$. The coefficient vanishes unless $j$ shares a
plaquette with a link of $V$.

Let $n\ge2$ be even and let $V$ be the set of active links $(x,\mu)$ with
$x\in[0,n)^4$. The direction field has period two, so the translations by
$2\Z^4$ preserve $F$, $A$ and $\gamma^F$, and the translates $V_x=V+x$,
$x\in2\Z^4$, satisfy $C_{V_x,j+x}=C_{V,j}$. Every active link lies in exactly
$N_n=(n/2)^4$ of them. A \emph{class} is an orbit of $2\Z^4$ on $A$, that is,
a residue of the base point modulo two together with a direction; there are
at most $64$ classes. For a class $c$ put
\[
K_c=\sum_{j\in c\setminus V}C_{V,j}.
\]

\begin{definition}\label{def:cube}
For $0<\alpha<1$, the condition $D(n,\alpha)$ at the coupling $\beta$ is
$K_c\le\alpha N_n$ for every class $c$.
\end{definition}

Since $\sum_{x\in2\Z^4,\,j\notin V_x}C_{V_x,j}=\sum_{x}C_{V,j-x}[j-x\notin V]
=K_{c(j)}$ for the class $c(j)$ of $j$, the condition says that the total
influence of a link on the translates that do not contain it is at most the
fraction $\alpha$ of the number of translates that do. Figure~\ref{fig:cubes} shows the cubes.

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_cubes.png}
\caption{(a) The cube $V$ of side $n=4$ and two of its translates by
$2\Z^4$, drawn in three of the four dimensions. A link $j$ outside $V$
enters $K_c$ through every translate whose boundary it touches, and
$D(n,\alpha)$ compares that total with the $N_n=(n/2)^4$ translates that
contain $j$. (b) The cube of Theorem~\ref{thm:transfer}: its physical side
$\ell=na$ is held fixed while the spacing is halved, so $n$ doubles at each
step and the lattice gap $\log(1/\alpha)/(2n)$ is of order $a/\ell$.}
\label{fig:cubes}
\end{figure*}
 For $n=2$ it is a
bound on blocks of $48$ links. Distances between links are those of their
midpoints; a link of $V$ and a link sharing a plaquette with $V$ are at
distance at most $\rho_n=2n$, and $c_n$ denotes the number of active links
within distance $\rho_n$ of a given one.

\begin{theorem}\label{thm:onescale}
Let $\beta\ge0$ and suppose that $D(n,\alpha)$ holds. Then statements
\textup{(i)}--\textup{(iv)} of Proposition~\ref{prop:state} hold,
\textup{(v)} holds for every $\lambda<\log(1/\alpha)/\rho_n$, and the transfer
matrix of $\omega$ has spectral gap at least $\log(1/\alpha)/(2n)$.
\end{theorem}

\begin{proof}
The proof of Proposition~\ref{prop:state} uses the coefficients $C_{ee'}$
only through Lemma~\ref{lem:comparison} and Corollary~\ref{cor:decay}.
Lemma~\ref{lem:dscomparison} of Appendix~\ref{app:comparison} gives the same
conclusions under $D(n,\alpha)$, for every $\lambda>0$ with $\alpha
e^{\lambda\rho_n}<1$, with the constant $\theta D/(1-\theta)$ replaced by
$D(1+c_ne^{\lambda\rho_n})/(1-\theta)$ and $\theta=\alpha e^{\lambda\rho_n}$.
The measures used there are invariant under every $\gamma_{V_x}$ with $V_x$
disjoint from the exceptional set: a Gibbs measure of $\gamma^F$ and its
conditional measures given the links of a finite set by
Lemma~\ref{lem:dscomparison}(a), and the extended finite-volume measure of
part (ii) because every plaquette that meets such a $V_x$ lies in
$P(\Lambda)$. Part (vi) then follows from Proposition~\ref{prop:gapdecay}
as before, with every $\lambda<\log(1/\alpha)/(2n)$.
\end{proof}

\subsection{The continuum limit}

Let $a_k=2^{-k}a_0$ and let $\beta_k\ge0$ be couplings, typically with
$\beta_k\to\infty$. Suppose that the lattice states $\omega_k$ at $\beta_k$
exist as in Proposition~\ref{prop:state}, with transfer matrices $\mathbb T_k$ on
the reconstructed spaces $\mathcal H_k$ and vacua $\Omega_k$
(Appendix~\ref{app:transfer}). Let $\mathcal T$
be a complex vector space of test functions on $\R^4$ supported in $\{t>0\}$
and, for each $k$, let $f\mapsto O_k(f)$ be a linear map from $\mathcal T$ to
gauge-invariant local observables supported in positive lattice times; the
example to keep in mind is $O_k(f)=Z_k\sum_xa_k^4f(a_kx)\Phi(x)$ for a local
gauge-invariant field $\Phi$, a renormalisation constant $Z_k$ and $\Phi(x)$
the translate of $\Phi$ to $x$. Write $\vartheta$ for the time reflection and
$\tau_t$ for the time translation by $t$ lattice steps.

\begin{definition}\label{def:limit}
A \emph{continuum limit} of $(\omega_k,O_k)$ is a Hilbert space $\mathcal H$
with a unit vector $\Omega$, a self-adjoint operator $H\ge0$ with
$H\Omega=0$, and a linear map $f\mapsto\psi(f)$ from $\mathcal T$ to
$\mathcal H$ with dense range, such that for all $f,g\in\mathcal T$ and all
dyadic $\tau\ge0$,
\[
\begin{split}
\ip{\psi(f)}{e^{-\tau H}\psi(g)}&=\lim_{k\to\infty}\omega_k\bigl(\vartheta
(\overline{O_k(f)})\,\tau_{\tau/a_k}O_k(g)\bigr),\\
\ip\Omega{\psi(f)}&=\lim_{k\to\infty}\omega_k\bigl(O_k(f)\bigr),
\end{split}
\]
the limits taken over the $k$ for which $\tau/a_k$ is an integer. It is
\emph{nontrivial} if $\mathcal H\ne\C\Omega$.
\end{definition}

The Osterwalder--Schrader reconstruction~\cite{OS73,OS75} produces such a
limit from convergent renormalised Schwinger functions that satisfy the
axioms; the definition records only what the next theorem uses.

\begin{theorem}\label{thm:transfer}
Suppose that there are $\alpha<1$, $\ell>0$ and even $n_k$ with
$n_ka_k\le\ell$ such that $D(n_k,\alpha)$ holds at $\beta_k$ for every $k$.
Then every continuum limit of $(\omega_k,O_k)$ satisfies
\[
\sigma(H)\subset\{0\}\cup[m_*,\infty),\qquad m_*=\frac{\log(1/\alpha)}{2\ell},
\]
and $0$ is a simple eigenvalue. If the limit is nontrivial,
$\sigma(H)\cap[m_*,\infty)\ne\emptyset$, so $H$ has a mass gap of at least
$m_*$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:onescale} the state $\omega_k$ exists and $\mathbb T_k$ has gap
at least $\log(1/\alpha)/(2n_k)$ on the complement of $\Omega_k$. Let $f\in
\mathcal T$, put $O=O_k(f)$ and $\varphi_k=\Psi_O-\omega_k(O)\Omega_k$. In
the reconstruction of Appendix~\ref{app:transfer},
$\ip{\Psi_F}{\mathbb T_k^t\Psi_H}=\omega_k(\vartheta(\bar F)\tau_tH)$, so
$\ip{\Omega_k}{\Psi_O}=\omega_k(O)$, and $\mathbb T_k\Omega_k=\Omega_k$; hence, for integers $t\ge0$,
\[
\begin{split}
\ip{\varphi_k}{\mathbb T_k^t\varphi_k}&=\omega_k\bigl(\vartheta(\bar O)\,\tau_tO\bigr)
-|\omega_k(O)|^2\\
&\le e^{-t\log(1/\alpha)/(2n_k)}\,\|\varphi_k\|^2 .
\end{split}
\]
Take $\tau\ge0$ dyadic and $k$ large, so that $t=\tau/a_k$ is an integer;
then $t/(2n_k)=\tau/(2n_ka_k)\ge\tau/(2\ell)$, and the right side is at most
$e^{-m_*\tau}\|\varphi_k\|^2$. Both sides converge by
Definition~\ref{def:limit}. With $\varphi=\psi(f)-\ip\Omega{\psi(f)}\Omega$
and $e^{-\tau H}\Omega=\Omega$ the limit reads
\[
\ip\varphi{e^{-\tau H}\varphi}\le e^{-m_*\tau}\|\varphi\|^2 .
\]
The maps $f\mapsto O_k(f)$ and $f\mapsto\psi(f)$ are linear, so the vectors
$\varphi$ form a linear subspace, and it is dense in $\Omega^\perp$ because
the range of $\psi$ is dense. The inequality extends to $\Omega^\perp$ by
continuity, and from dyadic $\tau$ to all $\tau\ge0$ by the strong continuity
of $e^{-\tau H}$. For $\varphi\in\Omega^\perp$ with spectral measure
$\mu_\varphi$ of $H$ this says $\int e^{-\tau E}d\mu_\varphi(E)\le e^{-m_*\tau}
\mu_\varphi([0,\infty))$ for all $\tau\ge0$; if $\mu_\varphi([0,m_*-\eta])>0$
for some $\eta>0$, the left side is at least $\mu_\varphi([0,m_*-\eta])
e^{-(m_*-\eta)\tau}$, which exceeds the right side for large $\tau$. So
$\mu_\varphi$ lives on $[m_*,\infty)$ for every $\varphi\in\Omega^\perp$, which
gives both claims about $0$, and the spectrum on $\Omega^\perp\ne\{0\}$ lies in
$[m_*,\infty)$ and is not empty.
\end{proof}

The proof uses $D(n_k,\alpha)$ only through the decay of the two-point
functions, and the same argument accepts any decay with constants that
depend on the observable.

\begin{theorem}\label{thm:clustering}
Let $m_0>0$ and let $\mathcal T_0$ span $\mathcal T$. Suppose that for each
$f\in\mathcal T_0$ there are $C_f<\infty$, $\tau_f\ge0$ and $k_f$ such that
\begin{align*}
C^f_k(\tau)&=\omega_k\bigl(\vartheta(\overline{O_k(f)})\,\tau_{\tau/a_k}
O_k(f)\bigr)-|\omega_k(O_k(f))|^2\\
&\le C_fe^{-m_0\tau}
\end{align*}
for all $k\ge k_f$ and all dyadic $\tau\ge\tau_f$ with $\tau/a_k\in\Z$.
Then every continuum limit of $(\omega_k,O_k)$ satisfies $\sigma(H)\subset
\{0\}\cup[m_0,\infty)$, and $0$ is a simple eigenvalue. If the limit is
nontrivial, $H$ has a mass gap of at least $m_0$.
\end{theorem}

\begin{proof}
For $f\in\mathcal T$ put $\varphi(f)=\psi(f)-\ip\Omega{\psi(f)}\Omega$,
which is linear in $f$. Since $e^{-\tau H}$ is self-adjoint and fixes
$\Omega$, Definition~\ref{def:limit} gives $\ip{\varphi(f)}{e^{-\tau H}
\varphi(f)}=\lim_kC^f_k(\tau)$. For $f\in\mathcal T_0$ let $\mu$ be the
spectral measure of $H$ at $\varphi(f)$. Then $\int e^{-\tau E}d\mu(E)\le
C_fe^{-m_0\tau}$ for dyadic $\tau\ge\tau_f$. If $\mu([0,m_0-\eta])>0$ for
some $\eta\in(0,m_0)$, the left side is at least $\mu([0,m_0-\eta])e^{-(m_0-
\eta)\tau}$, which is impossible for large $\tau$. Hence the spectral
projection $E_{[0,m_0)}$ of $H$ vanishes on $\varphi(\mathcal T_0)$. By
linearity it vanishes on $\varphi(\mathcal T)$, and since its kernel is
closed, it vanishes on the closure of $\varphi(\mathcal T)$, which is
$\Omega^\perp$ because $\psi(\mathcal T)$ is dense. So $E_{[0,m_0)}=
\ip\Omega\cdot\,\Omega$, which gives both claims.
\end{proof}

Theorem~\ref{thm:transfer} is the case $m_0=m_*$, $\tau_f=0$ and $C_f=
\sup_{k\ge k_f}\|\varphi_k\|^2$, which is finite because $\|\varphi_k\|^2=
C^f_k(0)$ converges. Theorem~\ref{thm:clustering} needs neither a lattice
gap nor the gauge of this paper. It applies to the output of a cluster
expansion of any coarse effective theory, provided the expansion bounds
the correlations of a spanning set of renormalised observables in
physical units.

Theorem~\ref{thm:transfer} bypasses the obstruction of~\cite{BB26b}: under the hypothesis
the lattice gap is at least $\log(1/\alpha)/(2n_k)$, of order $a_k/\ell$ in
lattice units, which tends to zero, and only its value in physical units is
bounded below. In the language of~\cite{BB26b} the hypothesis implies the
gap part (R2) of Hypothesis~R, with $m=m_*$, and the conclusion holds for
every continuum limit without a separate assumption on the gap.

\subsection{Smoothed observables}

The observables $O_k(f)$ of Definition~\ref{def:limit} need not be local.
The renormalised fields that one expects to converge are smoothed by the
gradient flow of the Wilson action~\cite{Lus10}\footnote{The flow moves the gauge field along the negative gradient of the Wilson action. At positive flow time the flowed fields are smooth on the scale of the square root of the flow time, and in perturbation theory their gauge-invariant composite fields need no further renormalisation~\cite{Lus10,LW11}.}; at positive flow time their
correlation functions are finite to all orders of perturbation theory once
the coupling is renormalised~\cite{LW11}. Flow in all four directions mixes
the two sides of the reflection plane, but the spatial flow
of~\cite[Sec.~II.B]{SS23} does not: it flows the links of each time slice
under the Wilson action of that slice and leaves the temporal links alone.

Fix a bi-invariant Riemannian metric on $G$. For a configuration $U$ of all
links of $\Z^4$ (for the states of this paper, the links of $F$ equal to
$1$), let $\Phi_s(U)$, $s\in\R$, solve
\[
\frac{d}{ds}U_e=-\nabla_e\!\!\sum_{p\ni e,\ p\ \mathrm{spatial}}
\bigl(N-\ReTr U_p\bigr)
\]
for every spatial link $e$, the sum running over the four plaquettes of the
time slice of $e$ that contain it, with the temporal links held fixed and
$\nabla_e$ the gradient in the variable $U_e$.

\begin{proposition}\label{prop:spatialflow}
\textup{(i)} $\Phi_s$ is defined on every configuration of the infinite
lattice, $\Phi_s\circ\Phi_{s'}=\Phi_{s+s'}$, and $\Phi_s$ commutes with gauge
transformations, with spatial and temporal translations and with the
reflections in time. The link $\Phi_s(U)_e$ depends only on the spatial links
of the time slice of $e$, and there are constants $\kappa,c$ depending only on
$G$ such that, if $\Phi^{R}_s$ denotes the flow of the links of that slice
within distance $R$ of $e$ with all other links held fixed,
\[
\delta\bigl(\Phi_s(U)_e,\Phi^R_s(U)_e\bigr)\le D\,e^{\kappa|s|}
\frac{(c|s|)^{R+1}}{(R+1)!}
\]
for every configuration $U$.

\textup{(ii)} Let $\omega$ be a state as in Appendix~\ref{app:transfer} and
$O$ a bounded gauge-invariant function of finitely many links at times in
$[t_0,t_1]$, continuous in them. Then $O\circ\Phi_s$ is a bounded
gauge-invariant function of the links at times in $[t_0,t_1]$ and a uniform
limit of gauge-invariant local functions at those times.

\textup{(iii)} Theorem~\ref{thm:transfer} holds with $O_k(f)$ replaced by
$O_k(f)\circ\Phi_{s_k}$ for any $s_k\in\R$, in particular for $s_k=\tau/a_k^2$
at a fixed flow time $\tau$ in physical units.

\textup{(iv)} The image measure $(\Phi_s)_*\omega$ is reflection positive, and
its transfer matrix is unitarily equivalent to that of $\omega$, the unitary
fixing the vacuum.
\end{proposition}

\begin{proof}
(i) Embed $G$ in a matrix algebra. The right side of the equation is a smooth
function of the links of the four plaquettes containing $e$, tangent to $G$
at $U_e$, so on the Banach space of bounded assignments of matrices to the
spatial links it is a vector field that is bounded and Lipschitz on a
neighbourhood of the configurations with values in $G$, with a Lipschitz
constant that does not depend on the volume because every link meets
finitely many others. The Picard--Lindel\"of theorem gives a unique local
solution; it stays on $G$ because the field is tangent there, and since the
field is bounded on $G$ the solution exists for all $s$; uniqueness gives the
group law. The action of a time slice and the metric are invariant under
gauge transformations, translations and the reflections, so the flow
commutes with them by uniqueness. Since the equation of a spatial link
involves only links of its own slice, so does the solution. For the
comparison, let $d_{e'}(s)$ be the distance between the two flows at a link
$e'$ of the slice. Smoothness on the compact group gives constants $\kappa_0,c_1$ with
$d_{e'}(s)\le\int_0^{|s|}\bigl(\kappa_0d_{e'}+c_1\sum_{e''\sim e'}d_{e''}\bigr)$
for $e'$ within
distance $R$ of $e$, where $e''\sim e'$ means that the two links share a
spatial plaquette (twelve neighbours), while $d_{e'}\le D$ beyond. Iterating
the integral form of this inequality, a term that reaches the links beyond
distance $R$ needs at least $R+1$ steps of $\sim$, and
$\sum_{k>R}x^k/k!\le e^xx^{R+1}/(R+1)!$; this gives the bound with $c=12c_1$
and $\kappa=\kappa_0+c$.

(ii) The truncated flow $\Phi^R_s$ commutes with gauge transformations for the
same reason as $\Phi_s$, so $O\circ\Phi^R_s$ is a gauge-invariant function of
finitely many links at times in $[t_0,t_1]$. By (i) and the uniform
continuity of $O$, it converges to $O\circ\Phi_s$ uniformly as $R\to\infty$.

(iii) The proof of Theorem~\ref{thm:transfer} uses $O_k(f)$ only through the
vectors $\Psi_{O_k(f)}$ and the identity
$\ip{\Psi_F}{\mathbb T^t\Psi_H}=\omega(\vartheta(\bar F)\tau_tH)$. By (ii) and the
footnote in Appendix~\ref{app:transfer}, both extend to uniform limits of
local functions at positive times, and $f\mapsto O_k(f)\circ\Phi_{s_k}$ is
linear.

(iv) By (i), $\Phi_s$ and $\Phi_{-s}$ preserve the functions of the links at
positive times and commute with $\vartheta$ and $\tau_t$. Hence
$(\Phi_s)_*\omega\bigl(\vartheta(\bar F)\tau_tH\bigr)=\omega\bigl(\vartheta(\overline{F\circ
\Phi_s})\,\tau_t(H\circ\Phi_s)\bigr)$, which for $t=0$ and $H=F$ is
nonnegative, and $F\mapsto F\circ\Phi_s$ induces an isometry between the
reconstructed spaces that intertwines the transfer matrices and fixes the
vacuum; $\Phi_{-s}$ gives its inverse.
\end{proof}

Part (iv) says that smoothing changes the variables and not the theory: it
neither creates nor removes a gap. Its use is in the choice of the
observables. With $O_k(f)$ the spatially flowed fields at a fixed physical
flow time, for instance $Z_k\sum_xa_k^4f(a_kx)\bigl(\mathcal E_{\tau}(x)-
\omega_k(\mathcal E_\tau(x))\bigr)$ with $\mathcal E_\tau(x)$ the flowed action
density of the slice, statement (E) asks for the convergence of correlation
functions that are known to be finite in perturbation theory~\cite{LW11},
and Theorem~\ref{thm:transfer} applies to them. Theorem~\ref{thm:flowlimit}
below constructs their continuum limits along subsequences; their
nontriviality is not proved here.
\subsection{Renormalised flowed observables}\label{ssec:flowlimit}

The spatially flowed fields can be renormalised by one condition at a single
physical separation, and their correlation functions then have continuum
limits along subsequences without further assumptions. What remains open is
whether such a limit is trivial, and that question reduces to one ratio of
lattice two-point functions.

Fix a bounded gauge-invariant function $\Phi$ of finitely many spatial links of
the slice $\{x_0=0\}$, continuous in them, a flow time $\tau>0$ in physical
units, and a nonzero test function $f_0\in C_c(\R^4)$ supported in
$\{t>0\}$. Put $s_k=\tau/a_k^2$, write $\Phi_x$ for the translate of $\Phi$ to
$x\in\Z^4$, and let
\[
A_k=\sum_{x\in\Z^4}a_k^4f_0(a_kx)\bigl(\Phi_x\circ\Phi_{s_k}
-\omega_k(\Phi_x\circ\Phi_{s_k})\bigr),
\]
\[
C_k(\sigma)=\omega_k\bigl(\vartheta(\bar A_k)\,\tau_{\sigma/a_k}A_k\bigr)
\]
for dyadic $\sigma\ge0$ (the sum is finite, and $\sigma/a_k$ is an integer for
large $k$). By reflection positivity $C_k(0)\ge0$; assume $C_k(0)>0$ and set
$Z_k=C_k(0)^{-1/2}$. Let $\mathcal D$ be the set of points $y=(t,y')\in\R^4$
with dyadic coordinates (in units of $a_0$) and $t>0$, and for $y\in\mathcal D$
and $k$ with $y/a_k\in\Z^4$ let $A^y_k$ be the translate of $A_k$ by $y/a_k$.

\begin{figure*}[t]
\centering
\includegraphics[width=0.82\textwidth]{figures/fig_packet.png}
\caption{The packet $f_0$ of Theorem~\ref{thm:flowlimit}, supported in the time
window $[t_0,t_1]$ above the reflection plane $t=0$, its reflection
$\vartheta f_0$ and its translate $\tau_\sigma f_0$ by $\sigma$ in time. The
correlation $C_k(\sigma)$ pairs the reflected packet with the translated one;
$C_k(0)$ is the reflected norm that renormalises the packet.}
\label{fig:packet}
\end{figure*}

\begin{theorem}\label{thm:flowlimit}
\textup{(i)} For $y,y'\in\mathcal D$ and every $k$ with $y/a_k,y'/a_k\in\Z^4$,
\[
Z_k^2\,\bigl|\omega_k\bigl(\vartheta(\bar A^y_k)A^{y'}_k\bigr)\bigr|\le1 .
\]
\textup{(ii)} Every sequence of $k$ has a subsequence along which
$K(y,y')=\lim Z_k^2\,\omega_k(\vartheta(\bar A^y_k)A^{y'}_k)$ exists for all
$y,y'\in\mathcal D$ and $\rho(\sigma)=\lim C_k(\sigma)/C_k(0)$ exists for all
dyadic $\sigma>0$. Along it there is a probability measure $\mu$ on $[0,\infty]$
with
\[
\rho(\sigma)=\int_{[0,\infty]}e^{-\sigma E}\,d\mu(E)\qquad(\sigma>0),
\]
the integrand being $0$ at $E=\infty$.

\textup{(iii)} Along such a subsequence, let $\mathcal T$ be spanned by the
translates $f_0(\cdot-y)$, $y\in\mathcal D$, and one more function $f_*\in
C_c(\R^4)$ supported in $\{t>0\}$ outside their span, and let $O_k$ be the
linear map with $O_k(f_0(\cdot-y))=Z_kA^y_k$ and $O_k(f_*)=1$. Then
$(\omega_k,O_k)$ has a continuum limit in the sense of
Definition~\ref{def:limit}, on which the dyadic spatial translations act by
unitary operators commuting with $H$.

\textup{(iv)} This limit is nontrivial if and only if $\mu([0,\infty))>0$, if and
only if $\rho(\sigma)>0$ for one dyadic $\sigma>0$, and then $\rho(\sigma)>0$
for all of them. Consequently a nontrivial limit exists along some subsequence
if and only if $\limsup_kC_k(\sigma)/C_k(0)>0$ for some dyadic $\sigma>0$.

\textup{(v)} If the hypothesis of Theorem~\ref{thm:transfer} holds, then $\mu$
is carried by $[m_*,\infty]$ and $\rho(\sigma)\le e^{-m_*\sigma}$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:spatialflow}(ii) each $\Phi_x\circ\Phi_{s_k}$, and
hence each $A^y_k$, is a uniform limit of gauge-invariant local functions at
times $\ge1$, so the reconstruction of Appendix~\ref{app:transfer} applies to
them (its footnote). Write $\Psi_k=Z_k\Psi_{A_k}$. Since
$\ip{\Omega_k}{\Psi_{A_k}}=\omega_k(A_k)=0$ and $\|\Psi_k\|^2=Z_k^2C_k(0)=1$,
$\Psi_k$ is a unit vector orthogonal to $\Omega_k$. The relation
$\ip{\Psi_F}{\mathbb T_k^t\Psi_H}=\omega_k(\vartheta(\bar F)\tau_tH)$ for all $F$
gives $\Psi_{\tau_tH}=\mathbb T_k^t\Psi_H$. Spatial translations commute with
$\vartheta$ and with $\tau_t$ and leave $\omega_k$ invariant, so they act on the
reconstructed space by unitaries $U_k(x)$ that commute with $\mathbb T_k$.
Hence, for $y=(t,y')$,
\[
Z_k\Psi_{A^y_k}=U_k(y'/a_k)\,\mathbb T_k^{t/a_k}\Psi_k .
\]

(i) The left side of the inequality is $|\ip{Z_k\Psi_{A^y_k}}{Z_k
\Psi_{A^{y'}_k}}|\le1$, because $\|U_k\|=1$ and $0\le\mathbb T_k\le1$.

(ii) The set $\mathcal D\times\mathcal D$ is countable and the numbers are
bounded by (i), so a diagonal subsequence gives all the limits $K$; the limits
$\rho(\sigma)$ are among them, since $C_k(\sigma)/C_k(0)=
\ip{\Psi_k}{\mathbb T_k^{\sigma/a_k}\Psi_k}$ is the value of $K$ at
$y=y'=(\sigma/2,0)$. Let $\nu_k$ be the spectral measure (Lemma~\ref{lem:spectralmeasure}) of $\mathbb T_k$ at
$\Psi_k$, a probability measure on $[0,1]$, and $\mu_k$ its image under
$\lambda\mapsto-a_k^{-1}\log\lambda\in[0,\infty]$. Then
$C_k(\sigma)/C_k(0)=\int e^{-\sigma E}d\mu_k(E)$. The space $[0,\infty]$ is
compact, so a further subsequence has $\mu_k\to\mu$ weakly (Lemma~\ref{lem:helly}), and
$E\mapsto e^{-\sigma E}$ is continuous on $[0,\infty]$ for $\sigma>0$.

(iii) A finite combination $\sum_jc_jf_0(\cdot-y_j)$ with distinct $y_j$ that
vanishes has Fourier transform $\hat f_0(p)\sum_jc_je^{-ip\cdot y_j}=0$; since
$\hat f_0$ is analytic and not zero, the exponential sum vanishes on an open
set and every $c_j$ is zero. So the translates are linearly independent and
$O_k$ is well defined. On the space $V$ of finite sums $v=\sum_yc_y\delta_y$
over $\mathcal D$ put $B(v,w)=\sum\bar c_yc'_{y'}K(y,y')$. It is the limit of
$\ip{v_k}{w_k}$ with $v_k=\sum_yc_yZ_k\Psi_{A^y_k}$, hence positive
semidefinite; let $\mathcal H_0$ be the completion of $V$ modulo its null
space. For dyadic $\sigma\ge0$ and dyadic spatial $x$ define
$T(\sigma)\delta_y=\delta_{y+(\sigma,0)}$ and $U(x)\delta_y=\delta_{y+(0,x)}$.
At level $k$ these are $\mathbb T_k^{\sigma/a_k}$ and $U_k(x/a_k)$, so in the
limit $B(T(\sigma)v,w)=B(v,T(\sigma)w)$, $B(T(\sigma)v,T(\sigma)v)\le B(v,v)$,
$B(v,T(\sigma)v)\ge0$, and $U(x)$ preserves $B$. Thus $T(\sigma)$ extends to
commuting positive contractions on $\mathcal H_0$ with
$T(\sigma)T(\sigma')=T(\sigma+\sigma')$, and $U(x)$ to unitaries commuting with
them. For dyadic $\sigma>0$ the kernel of $T(\sigma)=T(\sigma/2)^2$ equals that
of $T(\sigma/2)$, so all these kernels coincide; and every $\delta_y$ with
$y=(t,y')$ equals $T(t/2)\delta_{(t/2,y')}$, a vector in the range of a
positive operator and so orthogonal to its kernel. Hence each $T(\sigma)$ is
injective on $\mathcal H_0$, and $H_0=-\log T(1)$ is a self-adjoint operator
with $H_0\ge0$ and $e^{-\sigma H_0}=T(\sigma)$ for dyadic $\sigma$, by the
uniqueness of positive roots. Put $\mathcal H=\C\Omega\oplus\mathcal H_0$,
$H=0\oplus H_0$, $\psi(f_0(\cdot-y))=\delta_y$ and $\psi(f_*)=\Omega$. The range
of $\psi$ is dense, and the identities of Definition~\ref{def:limit} hold: for
two translates they are the limits defining $K$, with $\tau_{\sigma/a_k}A^{y'}_k=
A^{y'+(\sigma,0)}_k$; and for $f_*$ they read $\omega_k(1)=1$ and
$\omega_k(\vartheta(\bar A^y_k))=\omega_k(\tau_{\sigma/a_k}A^y_k)=0$.

(iv) The limit is nontrivial exactly when $\mathcal H_0\ne0$, that is when
$\|\delta_y\|^2=K(y,y)=\rho(2t)$ is positive for some $y=(t,y')$. By (ii) and Lemma~\ref{lem:laplace}(b),
$\rho(\sigma)>0$ for one $\sigma>0$ if and only if $\mu([0,\infty))>0$, and
then $\rho(\sigma)>0$ for every $\sigma>0$. For the last statement choose a
subsequence along which $C_k(\sigma)/C_k(0)$ tends to its $\limsup$, and refine
it by (ii).

(v) Under that hypothesis the proof of Theorem~\ref{thm:transfer} gives
$\nu_k([0,e^{-\log(1/\alpha)/(2n_k)}])=1$ because $\Psi_k\perp\Omega_k$, so
$\mu_k$ is carried by $[\log(1/\alpha)/(2n_ka_k),\infty]\subset[m_*,\infty]$,
and so is the weak limit $\mu$.
\end{proof}

The measure $\mu$ is the spectral measure of the renormalised flowed field in
the limit: its part on $[0,\infty)$ is what survives as a state of the
continuum theory, and its atom at $\infty$ is the weight that the field puts on
energies that diverge in physical units. The theorem constructs the
renormalised continuum observables and their reconstruction for every tuning,
and it reduces their nontriviality to the lattice inequality
\[
\limsup_{k\to\infty}\frac{C_k(\sigma)}{C_k(0)}>0
\]
for one physical separation $\sigma$: the flowed two-point function of the
smeared packet at a fixed physical distance must not become negligible
against its reflected norm $C_k(0)$. If the lattice gap stayed above some $m>0$ in lattice units, the
ratio would be at most $e^{-m\sigma/a_k}$ and the limit would be trivial, so the
inequality is a condition on the tuning $\beta_k\to\infty$; it is not proved
here. Nor are the independence of the limit from the subsequence, Euclidean
invariance, or bounds on products of more than two renormalised fields, for
which (i) gives nothing because $Z_k$ may diverge (Theorem~\ref{thm:higher}
reduces them to tree bounds); (E) requires all of these.

The denominator $C_k(0)$ is the reflected norm of the packet smeared by
$f_0$, not a coincidence limit of point fields, and the distinction matters.
For the free massless scalar field in four dimensions with spatial momenta cut
off at $\Lambda$, the covariance at spatial separation $0$ is
$(1-(1+\Lambda t)e^{-\Lambda t})/(4\pi^2t^2)$ at time $t>0$ and
$\Lambda^2/(8\pi^2)$ at coincidence, so its ratio
$2(1-(1+\Lambda t)e^{-\Lambda t})/(\Lambda t)^2$ tends to zero as
$\Lambda\to\infty$, although the limiting field is the nontrivial Gaussian
field; for packets smeared by $f_0$ the reflected norms of that field have
finite positive limits and the ratio stays positive. The criterion of
Theorem~\ref{thm:flowlimit}(iv) is about the smeared packets $A_k$ only.

When the ratio is bounded below, renormalising at the separation $\sigma$
instead of $0$ removes the escape to infinite energy altogether, and one slab
of the transfer matrix gives a sufficient condition for the bound. Write
$\mu_k$ for the measures in the proof of Theorem~\ref{thm:flowlimit}.

\begin{proposition}\label{prop:flowshift}
\textup{(i)} Suppose $C_k(\sigma)\ge c\,C_k(0)$ for a dyadic $\sigma>0$, a
$c>0$ and every $k$ of a sequence. Let $\mu'_k$ be the spectral measure, in
energies $E=-a_k^{-1}\log\lambda$, of the unit vector
$C_k(\sigma)^{-1/2}\Psi_{A'_k}$ with $A'_k=\tau_{\sigma/2a_k}A_k$. Then
$\mu'_k$ is a probability measure on $[0,\infty)$,
\[
\mu'_k([\Lambda,\infty))\le c^{-1}e^{-\sigma\Lambda},\qquad
\int E^m\,d\mu'_k\le c^{-1}\Bigl(\frac m{e\sigma}\Bigr)^m ,
\]
and $t\mapsto C_k(\sigma+t)/C_k(\sigma)$ is Lipschitz on $[0,\infty)$ with
constant $(e\sigma c)^{-1}$. A subsequence of the $\mu'_k$ converges weakly to
a probability measure on $[0,\infty)$ with the same bounds.

\textup{(ii)} Suppose $\ip{\Psi_k}{(1-\mathbb T_k)\Psi_k}\le Ca_k$ for a
constant $C$ and every $k$ of a sequence. Then
$C_k(\sigma)/C_k(0)\ge e^{-2C\sigma}$ whenever $Ca_k\le\frac12$ and
$\sigma/a_k$ is an integer, and $\mu_k([\Lambda,\infty])\le C(a_k+\Lambda^{-1})$
for every $\Lambda>0$.
\end{proposition}

\begin{proof}
(i) We have $\Psi_{A'_k}=\mathbb T_k^{\sigma/2a_k}\Psi_{A_k}$, so the
measure $\mu'_k$ is $e^{-\sigma E}d\mu_k(E)$ divided by its mass
$C_k(\sigma)/C_k(0)\ge c$, and $e^{-\sigma E}$ vanishes at $E=\infty$. For
$E\ge\Lambda$ we have $e^{-\sigma E}\le e^{-\sigma\Lambda}$, and
$E^me^{-\sigma E}\le(m/e\sigma)^m$ for all $E\ge0$. The ratio in question is
the integral of $e^{-tE}$ against $\mu'_k$, and the inequality
$|e^{-tE}-e^{-sE}|\le|t-s|E$ with the moment bound for $m=1$ gives the
Lipschitz bound. The tail bound makes the sequence tight on
$[0,\infty)$, so Prokhorov's theorem gives the weak limit, and the bounds pass
to it because $\{E>\Lambda\}$ is open and $E^m$ is a monotone limit of bounded
continuous functions.

(ii) Let $\nu_k$ be the spectral measure of $\mathbb T_k$ at $\Psi_k$ on
$[0,1]$, a probability measure, and $n=\sigma/a_k$. By Jensen's inequality for
the convex function $\lambda^n$,
\[
\frac{C_k(\sigma)}{C_k(0)}=\int\lambda^nd\nu_k\ge\Bigl(\int\lambda\,d\nu_k
\Bigr)^n\ge(1-Ca_k)^n\ge e^{-2Ca_kn},
\]
since $\log(1-x)\ge-2x$ on $[0,\frac12]$. Moreover $Ca_k\ge\int(1-e^{-a_kE})
d\mu_k\ge(1-e^{-a_k\Lambda})\mu_k([\Lambda,\infty])$, and
$1-e^{-x}\ge x/(1+x)$.
\end{proof}

Part (ii) asks for an upper bound on a one-slab Dirichlet form, the opposite
direction to a mass gap, which bounds such forms from below. In the box of
Proposition~\ref{prop:flowpositive}, with $g$ smooth, the time smearing
supplies the factor $a_k$ up to one ratio: in the notation of its proof,
$\mathbb T_k=A$ and $\Psi_{A_k}=\sum_nw_n\mathbb T_k^nu$ with
$w_n=a_kg(a_kn)$ and $u=a_k^3F^c\psi_0$, and the identity $(1-\mathbb T_k)
\Psi_{A_k}=\sum_n(w_n-w_{n-1})\mathbb T_k^nu$ gives
$\ip{\Psi_k}{(1-\mathbb T_k)\Psi_k}\le a_k\|g'\|_{L^1}\|u\|/\|\Psi_{A_k}\|$, so
the hypothesis of (ii) holds when the vector $u$ of a single slice stays
comparable to the time-smeared packet. That comparison is not proved;
Proposition~\ref{prop:sliceratio} below bounds the ratio without it.

A one-slab bound of this kind also limits the mass that $D(n_k,\alpha)$
can supply. Let $e^{-m_k}$ be the norm of $\mathbb T_k$ on $\Omega_k^\perp$.
If a unit vector $\varphi_k\perp\Omega_k$ has $\ip{\varphi_k}{(1-\mathbb
T_k)\varphi_k}\le\kappa a_k<1$, then the spectral measure of $\mathbb T_k$
at $\varphi_k$ lives on $[0,e^{-m_k}]$, so $1-e^{-m_k}\le\kappa a_k$ and
$m_k\le-\log(1-\kappa a_k)$. If in addition $D(n_k,\alpha)$ holds with
$n_ka_k\le\ell$, Theorem~\ref{thm:onescale} gives $m_k\ge\log(1/\alpha)
/(2n_k)\ge a_k\log(1/\alpha)/(2\ell)$, and therefore
\[
\frac{\log(1/\alpha)}{2\ell}\le\frac{-\log(1-\kappa a_k)}{a_k}=\kappa+
O(a_k).
\]
So the physical mass $m_*$ of Theorem~\ref{thm:transfer} is at most the
constant $\kappa$ of any one-slab bound. The two hypotheses are compatible
because both are statements in physical units. The one-slab bound forces
$m_k\to0$, so it cannot come from an expansion whose convergence gives a
lattice gap bounded below in lattice units.

In a periodic spatial box the assumption $C_k(0)>0$ is a theorem. Let
$G=\SU(N)$ with its defining representation, and replace $\Z^4$ by
$\Z\times(\Z/L_k\Z)^3$ with $L_k\ge3$ and $\omega_k$ by the infinite-time
Wilson state of the box. The proof of Theorem~\ref{thm:flowlimit} uses only
reflection positivity and the transfer matrix once the spatial translations
are dropped, and parts (i)--(iv) hold in the box with $\mathcal D$ replaced by
its points $(t,0)$, the time translates of $f_0$ being independent by the
same Fourier argument in $t$.

\begin{proposition}\label{prop:flowpositive}
In the box, let $f_0(t,x)=g(t)h(x)$ with $g,h\ge0$, and let $\Phi=\sum_{i<j}
(N-\ReTr Q_{ij})$ be the energy of the three spatial plaquettes at the origin.
If $g(a_kn)h(a_kx)>0$ for some $n\ge1$ and some $x$, then $C_k(0)>0$.
\end{proposition}

\begin{proof}
L\"uscher proved that the transfer matrix is strictly positive~\cite{Lus77};
we recall the argument because the proof uses it in this form.

\emph{The one-link kernel.} Write $\chi$ for the character of the defining
representation and $b=\beta_W>0$. Then
\[
e^{\frac bN\operatorname{Re}\chi}=\sum_{m\ge0}\frac{(b/2N)^m}{m!}
(\chi+\bar\chi)^m ,
\]
and $(\chi+\bar\chi)^m$ is the character of $(\rho\oplus\bar\rho)^{\otimes m}$.
Every irreducible representation $\sigma$ occurs in one of these tensor
powers: their matrix coefficients span the algebra of polynomials in the
entries of $q$ and $\bar q$, which contains the constants and separates points,
so it is dense in $C(G)$ by the Stone--Weierstrass theorem, while the matrix
coefficients of a $\sigma$ that never occurred would be orthogonal to it by
Schur orthogonality. So the coefficient of every irreducible character in
$e^{\frac bN\operatorname{Re}\chi}$ is positive, and convolution with this
function acts on each isotypic part of $L^2(G)$ by a positive scalar.

\emph{The transfer matrix.} In the temporal gauge the transfer matrix of the
box acts on the gauge-invariant part of $L^2(G^{E})$, $E$ the spatial links
of one slice, as $M K M$, where $K$ is the tensor product over $E$ of the
convolutions above and $M$ is multiplication by the exponential of half the
spatial plaquette weight~\cite{Lus77,OSei78}. Both commute with gauge
transformations, $K$ is positive and injective by the first step, and $M$ is
positive and invertible, so $\ip v{MKMv}=\ip{Mv}{KMv}>0$ for $v\ne0$. Its
kernel is a continuous positive function, and $K$ is compact, so its largest eigenvalue $\lambda_0$ is
simple with an eigenfunction $\psi_0>0$, and with $A=MKM/\lambda_0$, a
function $F$ of the slice at time $n\ge0$ has $\Psi_F=A^nF\psi_0$ in the
reconstruction, $\Omega$ being $\psi_0$.

\emph{Conclusion.} Let $F=\sum_xh(a_kx)\,\Phi_x\circ\Phi_{s_k}$ and
$F^c=F-\omega_k(F)$. Then $\Psi_{A_k}=a_k^4\,p(A)F^c\psi_0$ with
$p(z)=\sum_{n\ge1}g(a_kn)z^n$, a polynomial with nonnegative coefficients,
not all zero, so $p>0$ on $(0,1]$ and $p(A)$ is injective. The function
$\sum_xh(a_kx)\Phi_x$ vanishes at the configuration with every link $1$ and is
positive at one with a single nontrivial link at a site where $h(a_kx)>0$; the
flow $\Phi_{s_k}$ is a bijection, so $F$ is not constant, and as $F$ is
continuous and $\psi_0>0$, $F^c\psi_0\ne0$. Hence $C_k(0)=\|\Psi_{A_k}\|^2>0$.
\end{proof}

The proposition removes the one assumption of Theorem~\ref{thm:flowlimit} in a
box; it says nothing about the ratio of part (iv), on which nontriviality
depends.

The ratio of Theorem~\ref{thm:flowlimit}(iv) can be compared with
correlations of a single slice field. Suppose that $f_0(t,x)=g(t)h(x)$ with
$g\ge0$ supported in $[t_0,t_1]$, $t_0<t_1$ positive and dyadic, let
\[
U_k=\sum_{x\in\Z^3}a_k^3h(a_kx)\bigl(\Phi_{(0,x)}\circ\Phi_{s_k}
-\omega_k(\Phi_{(0,x)}\circ\Phi_{s_k})\bigr)
\]
be the centred field of the slice at time $0$, smeared in space only, and put
$u_k=\Psi_{U_k}$ and
\[
D_k(r)=\ip{u_k}{\mathbb T_k^{r/a_k}u_k}
=\omega_k\bigl(\vartheta(\bar U_k)\,\tau_{r/a_k}U_k\bigr)
\]
for $r\in a_k\Z$, $r\ge0$. Let $n_0=\lceil t_0/a_k\rceil$ and
$n_1=\lfloor t_1/a_k\rfloor$.

\begin{proposition}\label{prop:sliceratio}
Assume $C_k(0)>0$, and let $\sigma\ge0$ with $\sigma/a_k\in\Z$.

\textup{(i)} $D_k(r)>0$ for every $r$, and
\[
\frac{D_k(2a_kn_1+\sigma)}{D_k(2a_kn_0)}\le\frac{C_k(\sigma)}{C_k(0)}\le
\frac{D_k(2a_kn_0+\sigma)}{D_k(2a_kn_1)} .
\]

\textup{(ii)} $\log D_k$ and $\log C_k$ are convex and nonincreasing on
$a_k\Z_{\ge0}$. If $D_k(r')\ge c\,D_k(r)$ with $r<r'$ and $c\le1$,
then $D_k(\beta)\ge c^{\max(1,(\beta-\alpha)/(r'-r))}D_k(\alpha)$ whenever
$r\le\alpha<\beta$; if $C_k(\sigma)\ge c\,C_k(0)$ with $\sigma>0$, then
$C_k(\sigma')\ge c^{\sigma'/\sigma}C_k(0)$ for $\sigma'\ge\sigma$.

\textup{(iii)} Let $k$ run through a sequence. If
$D_k(r')\ge c\,D_k(r)$ for dyadic $0<r<r'$ with $r\le2t_0$, a
$c\in(0,1]$ and every large $k$, then for every dyadic $\sigma\ge0$ and every
large $k$
\[
C_k(\sigma)\ge c^{\max(1,(2t_1-2t_0+\sigma)/(r'-r))}\,C_k(0).
\]
Conversely, if $C_k(\sigma)\ge c\,C_k(0)$ for a dyadic $\sigma>0$ and every
$k$, then $D_k(2t_0+\sigma')\ge c^{\sigma'/\sigma}D_k(2t_1)$ for every dyadic
$\sigma'\ge\sigma$ with $\sigma'>2(t_1-t_0)$ and every large $k$.
\end{proposition}

\begin{proof}
For a function $F$ of the slice at time $0$ and an integer $n\ge0$ we have
$\Psi_{\tau_nF}=\mathbb T_k^n\Psi_F$, since both have inner product
$\omega_k(\vartheta(\bar G)\tau_nF)$ with every $\Psi_G$. By time translation
invariance of $\omega_k$,
$A_k=\sum_nw_n\tau_nU_k$ with $w_n=a_kg(a_kn)\ge0$, and $w_n=0$ unless
$n_0\le n\le n_1$; so $\Psi_{A_k}=\sum_nw_n\mathbb T_k^nu_k$. Let $\nu$ be the
spectral measure of $\mathbb T_k$ at $u_k$, on $[0,1]$, and
$W(\lambda)=\sum_nw_n\lambda^n$. Then
\[
C_k(\sigma)=\int W(\lambda)^2\lambda^{\sigma/a_k}\,d\nu(\lambda),\qquad
D_k(r)=\int\lambda^{r/a_k}\,d\nu(\lambda).
\]

(i) Since $t_0>0$, $n_0\ge1$ and $W(0)=0$; so $C_k(0)>0$ forces $\nu((0,1])>0$, and then
$D_k(r)>0$. For $0\le\lambda\le1$,
$\|w\|_1\lambda^{n_1}\le W(\lambda)\le\|w\|_1\lambda^{n_0}$; inserting these
bounds in $C_k(\sigma)$ and $C_k(0)$ gives the two inequalities.

(ii) Convexity of $j\mapsto\log\int\lambda^j\,d\rho$ for a positive measure
$\rho$ on $[0,1]$ is H\"older's inequality, and the integrals decrease in $j$
because $\lambda\le1$; take $\rho=\nu$ and $\rho=W^2\nu$. If
$\beta\le r'$, monotonicity gives
$D_k(\beta)\ge D_k(r')\ge cD_k(r)\ge cD_k(\alpha)$. If $\beta>r'$, the
difference quotients of the convex function $\log D_k$ increase in both
end points, so $(\log D_k(\beta)-\log D_k(\alpha))/(\beta-\alpha)\ge
(\log D_k(r')-\log D_k(r))/(r'-r)\ge\log c/(r'-r)$. The
statement on $C_k$ is the same comparison of quotients on $[0,\sigma]$ and
$[0,\sigma']$.

(iii) For large $k$ the times $2t_0$, $2t_1$ are multiples of $a_k$, and
$2a_kn_0\ge2t_0$, $2a_kn_1\le2t_1$. Since $D_k$ is nonincreasing, (i) gives
\[
\frac{D_k(2t_1+\sigma)}{D_k(2t_0)}\le\frac{C_k(\sigma)}{C_k(0)}\le
\frac{D_k(2t_0+\sigma)}{D_k(2t_1)} .
\]
The first claim is the left inequality with (ii) for $\alpha=2t_0\ge r$ and
$\beta=2t_1+\sigma$. For the second, (ii) gives $C_k(\sigma')\ge
c^{\sigma'/\sigma}C_k(0)$, and the right inequality at $\sigma'$ gives the
claim, the two times being ordered because $\sigma'>2(t_1-t_0)$.
\end{proof}

So for the packet $g\otimes h$ the open input of
Theorem~\ref{thm:flowlimit}(iv) follows from an inequality between two
correlations of one slice field,
\[
\liminf_kD_k(r')/D_k(r)>0\quad\text{for one pair }0<r<r'\text{ with }r\le2t_0,
\]
and by (iii) a uniform bound for one packet gives one for every packet
$g'\otimes h$ with $g'$ supported in $[t_1,\infty)$. The condition $r\le2t_0$
cannot be dropped: a bound at a later pair says nothing about an earlier
packet, as $D_k(r)=(1-4^{-k})2^{-kr}+4^{-k}2^{-r}$ shows, with
$D_k(4)/D_k(3)\to\frac12$ and $D_k(2)/D_k(1)\to0$. A bound at a later pair
does apply to the packet shifted forward in time, renormalised by its own
reflected norm. The left inequality of
(i) bounds the ratio without the comparison of $u$ with the packet that was
needed after Proposition~\ref{prop:flowshift}(ii). Every bound on such ratios
proved in this paper, at strong coupling or through
Theorem~\ref{thm:transfer}, is an upper bound of the form
$e^{-m(r'-r)/a_k}$; the inequality above is the opposite one and says
that the slice field does not put its weight on energies that diverge in
physical units. Reflection positivity and positivity of the transfer matrix
do not give it, since a lattice theory with a fixed mass in lattice units has
both and its ratio tends to zero. It holds for the free field.

\begin{remark}\label{rem:freeslice}
Let $D_k$ be defined as above for the massless free lattice field on
$a_k\Z^4$ in place of $\Phi$, with $h\in C^\infty_c(\R^3)$ and the lattice heat
flow for a physical time $t_f>0$ in place of the gradient flow. With $\hat p^2=\sum_i(2a_k^{-1}\sin
(a_kp_i/2))^2$, $\cosh(a_k\omega)=1+a_k^2\hat p^2/2$ and
$\hat h_k(p)=\sum_xa_k^3h(a_kx)e^{-ia_kp\cdot x}$,
\[
D_k(r)=\int_{[-\pi/a_k,\pi/a_k]^3}|\hat h_k(p)|^2e^{-2t_f\hat p^2}
\frac{e^{-r\omega}}{2a_k^{-1}\sinh(a_k\omega)}\,\frac{d^3p}{(2\pi)^3} .
\]
On the Brillouin zone $\hat p\ge2|p|/\pi$ and $a_k^2\hat p^2/2\le6$; as
$\operatorname{arccosh}(1+y)/\sqrt{2y}$ decreases on $(0,6]$, $a_k\omega\ge
\kappa a_k\hat p$ with $\kappa=\operatorname{arccosh}7/\sqrt{12}>0.76$, and
$a_k^{-1}\sinh(a_k\omega)\ge\omega$. Since $|\hat h_k|$ is bounded
uniformly in $k$, the integrands are dominated by a multiple of
$e^{-8t_f|p|^2/\pi^2}/|p|$, which is integrable on $\R^3$, and they
converge pointwise to $|\hat h(p)|^2e^{-2t_f|p|^2}e^{-r|p|}/
(2|p|)$. By dominated convergence $D_k(r')/D_k(r)$ tends to the
corresponding positive ratio of continuum integrals; for $h=e^{-|x|^2}$,
$t_f=0.05$, $r=\frac12$ and $r'=1$ it is $0.6337$.
\end{remark}

\begin{remark}\label{rem:compositeslice}
The slice field of Proposition~\ref{prop:sliceratio} is not linear: it is a
gauge-invariant function of the spatial links of one slice. Its free analogue
is the magnetic energy, and the conclusion of Remark~\ref{rem:freeslice}
survives for it. Take the abelian free lattice field on $a_k\Z\times
a_k\Z^3_{L_k}$ with $a_kL_k=\ell$ fixed, Feynman gauge, the lattice heat flow
of the spatial links for a physical time $t_f\ge0$, and
$U_k=\sum_x a_k^3\sum_{i<j}(F_{ij}(0,x)^2-\omega_k(F_{ij}^2))$, the zero
spatial momentum part of $h$ (for $\SU(N)$ at tree level $D_k$ is multiplied by
$N^2-1$). Since $F_{ij}$ is Gaussian, $\operatorname{Cov}(F^2,F'^2)=2\operatorname{Cov}(F,F')^2$,
and the mixed propagator of the magnetic field at spatial momentum $p$ is
$N_{ij,lm}(p)\,K_p(n)$, with a numerator that does not depend on the time
momentum and $K_p(n)=e^{-\omega|n|a_k}/(2\sinh(a_k\omega))$. Hence
\[
D_k(r)\propto\sum_{p\in\frac{2\pi}\ell\Z^3_{L_k}\setminus0}
S_k(p)\,e^{-4t_f\hat p^2}\,\frac{e^{-2r\omega}}{4a_k^{-2}\sinh^2(a_k\omega)},
\]
with $S_k(p)=\sum_{i<j,\,l<m}|N_{ij,lm}(p)|^2\le36\,\hat p^4$,
and the bounds of Remark~\ref{rem:freeslice} dominate the summands by
$(9/\kappa^2)\,\hat p^2e^{-4t_f\hat p^2-2r\kappa\hat p}$, summable over
$\frac{2\pi}\ell\Z^3$ for $r>0$ uniformly in $k$, also for $t_f=0$. The summands
converge to the continuum ones, so for every $0<r<r'$ the ratio
$D_k(r')/D_k(r)$ converges to a positive limit, with or without the flow. For
$\ell=6$ the computed values of $D_k(\frac12)/D_k(\frac14)$ at $t_f=0.05$ and
$a_k^{-1}=8,12,16,24$ are $0.27341$, $0.27239$, $0.27201$, $0.27174$, against
$0.27152$ in the continuum; at $t_f=0$ they are $0.0224$, $0.0265$,
$0.0290$, $0.0304$, against $(r/r')^5=\frac1{32}$ in infinite volume.

The behaviour at $r=0$ separates the cases. With the flow, $D_k(0)$ stays
bounded and the first-step energy $-a_k^{-1}\log(D_k(a_k)/D_k(0))$ is $6.37$,
$6.50$, $6.56$, $6.62$ at the four spacings, bounded. Without the flow,
$D_k(0)\sim a_k^{-5}$ and $D_k(a_k)/D_k(0)=0.0198$ at every spacing, so the
first-step energy grows like $3.92/a_k$ although every ratio at $r>0$
converges: the condition of Proposition~\ref{prop:sliceratio} at $r>0$ is
weaker than a bound on the first step. For the full energy density, which
contains $F_{0i}$ and is not a function of one slice, the electric numerator
depends on the time momentum, and the second time difference of $K_p$ is
$-\delta_{n0}$ plus a multiple of $K_p$, a contact term: $D_k(0)\sim a_k^{-2}$ even with the flow, $D_k(a_k)/D_k(0)=0.042$,
$0.023$, $0.0145$ at $a_k^{-1}=8,12,16$, while the ratios at $r>0$ again
converge to the same continuum values ($0.27092$, $0.27126$, $0.27137$). The
values are numerical evaluations of the free-field formulas.

At next order the spatial flow, being nonlinear, fuses two hard modes into a
soft one, and the state $\Psi_{U_k}$ acquires a component of energy about
$2q$ for each $q\lesssim a_k^{-1}$. Its norm is of order $g^2$ and ultraviolet
finite, dominated by $q\approx\tau^{-1/2}$, but its mean energy is not: in the
free vacuum the first-step energy is $E_{\mathrm{LO}}(1+g^2(c+\frac
N{3\pi^2}\log(\sqrt\tau/a_k)))$, and the logarithm has coefficient
$\frac8{11}$ of $2b_0$, $b_0=11N/48\pi^2$. A first-step bound at fixed
coupling therefore fails logarithmically, while the ratio at a fixed $r>0$
only loses the norm of that component, damped by $e^{-2qr}$. This is why
Proposition~\ref{prop:sliceratio} is stated at $r>0$; the decomposition
$\|\mathbb T_k^{n/2}u\|\ge c^{n/2}\|v\|-\|w\|$ for $u=v+w$ with a first-step
bound on the soft part $v$ alone is the form a four-dimensional argument
would use.
\end{remark}

\begin{remark}\label{rem:twodslice}
The inequality also holds along the right tuning in two-dimensional $\SU(N)$
lattice gauge theory, which is interacting and nonabelian but has no
propagating gluons. Take the lattice $a_k\Z\times a_k\Z_{L_k}$ with
$a_kL_k=\ell$ fixed, the weight $\prod_p\exp(\frac{\beta_k}N\ReTr U_p)$ with
$\beta_k=2N/(g^2a_k^2)$, and the temporal gauge. A gauge-invariant function
of the links of one slice depends only on the conjugacy class of their
holonomy $V$ around the circle; this includes every spatially flowed and
spatially smeared slice field, since the flow is gauge covariant. Let
$w_\beta$ be the probability density proportional to
$e^{\frac\beta N\ReTr U}$ with respect to Haar measure and, for an irreducible
representation $\lambda$ of dimension $d_\lambda$ and character
$\chi_\lambda$, $\hat c_\lambda(\beta)=d_\lambda^{-1}\int\chi_\lambda
w_\beta\,dU$. Between two slices put $W_x=V'_xV_x^{-1}$; the $W_x$ are
independent with density $w_{\beta_k}$, which is invariant under conjugation
and inversion, and
\[
\begin{split}
V'_1\cdots V'_{L}&=W_1\,(V_1W_2V_1^{-1})\cdots\\
&\quad\cdots(V_1\cdots V_{L-1}W_{L}(V_1\cdots V_{L-1})^{-1})\,V_1\cdots V_{L},
\end{split}
\]
so the new holonomy is $QV$ with $Q$ distributed as the $L_k$-fold
convolution of $w_{\beta_k}$, independent of $V$. By Schur's lemma (Lemma~\ref{lem:convolution}) the
transfer matrix acts on class functions by $\chi_\lambda\mapsto\hat
c_\lambda(\beta_k)^{L_k}\chi_\lambda$. The coefficients are real, since
$w_\beta$ is invariant under $U\mapsto\bar U$, nonnegative, since the
exponential of $\frac\beta{2N}(\chi_{\mathrm F}+\bar\chi_{\mathrm F})$ is a sum of
characters with nonnegative coefficients, and below $1$ for
$\lambda\ne0$. For a class function $f$ with $\int f\,dU=0$ and isotypic
components of norms $|\hat f_\lambda|$, the slice correlation is therefore
\[
D_k(r)=\sum_{\lambda\ne0}|\hat f_\lambda|^2e^{-rE_{\lambda,k}},\qquad
E_{\lambda,k}=-\frac{\ell}{a_k^2}\log\hat c_\lambda(\beta_k).
\]
Laplace's method\footnote{For a smooth function with a unique nondegenerate maximum, $\int e^{\beta\varphi}h$ has an expansion in powers of $\beta^{-1}$ whose coefficients are Gaussian moments at the maximum; Lemma~\ref{lem:wilsoncoeff} carries it out here.} at the unique maximum $U=1$ of $\ReTr U$, with
$U=e^X$, $\ReTr e^X=N+\frac12\operatorname{Tr}X^2+O(|X|^4)$,
$\operatorname{Re}\operatorname{Tr}X^3=0$, $\operatorname{Tr}\rho_\lambda(X)=0$
and $\sum_a\rho_\lambda(T_a)^2=-2C_2(\lambda)$ for an orthonormal basis of
$\mathfrak{su}(N)$ in the norm $-\operatorname{Tr}X^2$, gives $\hat
c_\lambda(\beta)=1-NC_2(\lambda)/\beta+O(\beta^{-2})$, with the Casimir
normalised by $C_2=(N^2-1)/(2N)$ on the fundamental representation (Lemma~\ref{lem:wilsoncoeff}). Hence
$E_{\lambda,k}\to g^2\ell C_2(\lambda)/2$, and since $D_k(r)\le\|f\|^2$,
\[
\liminf_k\frac{D_k(r')}{D_k(r)}\ge\frac{|\hat f_\mu|^2}{\|f\|^2}
e^{-r'g^2\ell C_2(\mu)/2}>0
\]
for every $\mu\ne0$ with $\hat f_\mu\ne0$; for $f=\ReTr V$ the ratio is
exactly $e^{-(r'-r)E_{\mathrm F,k}}\to e^{-(r'-r)g^2\ell(N^2-1)/(4N)}$. This
is the exact solution of two-dimensional lattice gauge theory, whose
continuum limit is the measure of~\cite{GKS89,Dri89,Lev03}, written as
the inequality. In two dimensions $g^2$ has the dimension of a mass squared
and there is no ultraviolet problem, so the argument has no four-dimensional
analogue. Nor does the spatial flow give the inequality by itself: it damps
the spectral weight at large spatial momentum and leaves the weight at zero
spatial momentum unchanged. For the free lattice field of
Remark~\ref{rem:freeslice} with a mass $M_k$ and the same flow, every energy
is at least $m_k=a_k^{-1}\operatorname{arccosh}(1+a_k^2M_k^2/2)$, so
$D_k(r')\le e^{-m_k(r'-r)}D_k(r)$, which tends to zero relative to $D_k(r)$
when $a_kM_k$ is fixed.
\end{remark}

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_twod.png}
\caption{Two-dimensional $\SU(N)$ (Remark~\ref{rem:twodslice}). (a) The lattice
$a_k\Z\times a_k\Z_{L_k}$ drawn as a cylinder: the holonomy $V$ of one slice,
the holonomy $V'=QV$ of the next, and the plaquette variables $W_x$ between
them. (b) The energies $E_{j,k}=-(\ell/a_k^2)\log\hat c_j(\beta_k)$ of
$\SU(2)$ for $g^2=\ell=1$, with $\hat c_j(\beta)=I_{2j+1}(\beta)/I_1(\beta)$,
against the lattice spacing; the dashed lines are the limits $j(j+1)/2$.}
\label{fig:twod}
\end{figure*}

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_slice.png}
\caption{The ratio $D_k(r)/D_k(\frac12)$ over the separation $r$ and the lattice
spacing $a_k$. (a) Two-dimensional $\SU(2)$ with $f=\ReTr V$ and
$g^2=\ell=1$, where the ratio is $e^{-(r-1/2)E_{1/2,k}}$ and converges as
$a_k\to0$. (b) The term $e^{-(r-1/2)m_k}$ of the lowest energy $m_k$ of a free
field with mass $\frac12$ in lattice units, which bounds the ratio from above
and tends to zero at every $r>\frac12$.}
\label{fig:slice}
\end{figure*}

A route to the slice ratio in four dimensions replaces the packet by its
conditional expectations given averages of the field over blocks of
increasing size and controls the error of each step. The free field shows in
which norm such errors can be small. In the ordinary $L^2$ norm the first
step already fails: conditioning on the averages over blocks of side two
leaves a fixed fraction of the variance of an energy packet, at every
lattice spacing.

\begin{proposition}\label{prop:blockfree}
Let $d\ge2$, let $\Lambda$ be a periodic box in $\Z^d$ with even sides, let
$\mu>0$, and let $\phi$ be the Gaussian field on $\Lambda$ with density
proportional to
$\exp\bigl(-\frac12\sum_{x,\nu}(\nabla_\nu\phi(x))^2-\frac{\mu^2}2\sum_x
\phi(x)^2\bigr)$, where $\nabla_\nu\phi(x)=\phi(x+e_\nu)-\phi(x)$. Let
$\mathcal Z$ be a set of blocks $B=2z+\{0,1\}^d$, let $\mathfrak B$ be the
$\sigma$-algebra generated by the averages of $\phi$ over the blocks in
$\mathcal Z$, let $f\ge0$ on $\Lambda$, and let
\[
F=\sum_{x\in\Lambda}f(x)\sum_{\nu=1}^d{:}(\nabla_\nu\phi(x))^2{:} ,
\]
where ${:}X^2{:}=X^2-\E X^2$. For $B=2z+\{0,1\}^d$ put $x_B=2z$,
$y_B=2z+e_1+e_2$ and
\[
\alpha_B=\frac14\sum_{w\in\{x_B,y_B\}}\Bigl(d\,f(w)+\sum_{\nu=1}^df(w-e_\nu)
\Bigr),
\]
and $\sigma^2=2/(2d+\mu^2)$.
\textup{(i)} $\E\Var(F\mid\mathfrak B)\ge2\sigma^4\sum_{B\in\mathcal Z}\alpha_B^2$.

\textup{(ii)} $\Var F\le2d^2\sum_xf(x)^2$.

\textup{(iii)} Let $g\ge0$ be a Lipschitz function on $\R^d$ with compact
support and $\int g^2>0$. For $n\ge1$ let $\Lambda_n$ contain $n\operatorname{supp}g$
in a fundamental domain, $f_n(x)=g(x/n)$, let $\mathcal Z_n$ contain every
block that meets $n\operatorname{supp}g$, and let $\mu=\mu_n\to0$. Then for
the packets $F_n$ of $f_n$,
\[
\liminf_{n\to\infty}\frac{\E\Var(F_n\mid\mathfrak B_n)}{n^d\int g^2}
\ge2^{1-d},\qquad
\limsup_{n\to\infty}\frac{\Var F_n}{n^d\int g^2}\le2d^2 ,
\]
so $\E\Var(F_n\mid\mathfrak B_n)\ge(2^{-d}d^{-2}-o(1))\Var F_n$.
\end{proposition}

\begin{proof}
(i) No two of the sites $x_B,y_B$, $B\in\mathcal Z$, are neighbours: their
coordinate sums are even, and a neighbour of a site has a coordinate sum of
the other parity. Let $\mathfrak H\supseteq\mathfrak B$ be generated by
$\mathfrak B$ and by $\phi(w)$ for every $w$ outside
$\{x_B,y_B:B\in\mathcal Z\}$. By the law of total variance,
$\Var(F\mid\mathfrak B)=\E[\Var(F\mid\mathfrak H)\mid\mathfrak B]
+\Var(\E[F\mid\mathfrak H]\mid\mathfrak B)$, so
$\E\Var(F\mid\mathfrak B)\ge\E\Var(F\mid\mathfrak H)$. In the exponent of the
density, a site $w$ enters through $(d+\frac{\mu^2}2)\phi(w)^2$ and through
$-\phi(w)\phi(w')$ for each of its $2d$ neighbours $w'$. Given $\mathfrak H$,
the block average fixes $s_B=\phi(x_B)+\phi(y_B)$, and with
$u_B=\phi(x_B)-\phi(y_B)$ we have $\phi(x_B)^2+\phi(y_B)^2=\frac12(s_B^2+
u_B^2)$. Since the free sites have only $\mathfrak H$-measurable neighbours,
the conditional density of $(u_B)_{B\in\mathcal Z}$ is proportional to
$\prod_B\exp(-\frac14(2d+\mu^2)u_B^2+c_Bu_B)$ with $\mathfrak H$-measurable
$c_B$: the $u_B$ are conditionally independent Gaussians of variance
$\sigma^2$. A term $(\nabla_\nu\phi(w))^2$ contains at most one free site,
and if it contains $x_B$, then $\phi(x_B)=\frac12(s_B+u_B)$ shows that it is
$\frac14u_B^2$ plus a term linear in $u_B$ plus an $\mathfrak
H$-measurable term; the same holds for $y_B$ with $-u_B$. The terms
containing $x_B$ are those with $w=x_B$ and those with $w=x_B-e_\nu$, $d$ of
each kind, so
\[
F=\sum_{B\in\mathcal Z}\bigl(\alpha_Bu_B^2+\beta_Bu_B\bigr)+F_0
\]
with $\mathfrak H$-measurable $\beta_B$ and $F_0$. Writing
$u_B=m_B+v_B$ with $m_B$ the conditional mean, $\alpha_Bu_B^2+\beta_Bu_B=
\alpha_Bv_B^2+(2\alpha_Bm_B+\beta_B)v_B+\text{const}$, and for a centred
Gaussian $v$ of variance $\sigma^2$, $\Var(\alpha v^2+\gamma v)=2\alpha^2
\sigma^4+\gamma^2\sigma^2$. By conditional independence,
$\Var(F\mid\mathfrak H)\ge2\sigma^4\sum_B\alpha_B^2$.

(ii) For centred jointly Gaussian $X,Y$, $\Cov({:}X^2{:},{:}Y^2{:})=2\Cov(X,Y)^2$.
With $G_{\nu\rho}(x,y)=\E[\nabla_\nu\phi(x)\nabla_\rho\phi(y)]$,
\[
\begin{split}
\Var F&=2\sum_{x,y}f(x)f(y)\sum_{\nu,\rho}G_{\nu\rho}(x,y)^2\\
&\le\sum_{x,y}\bigl(f(x)^2+f(y)^2\bigr)\sum_{\nu,\rho}G_{\nu\rho}(x,y)^2 .
\end{split}
\]
On the dual torus $\Lambda^*$, with $\hat p^2=\sum_\nu|e^{ip_\nu}-1|^2$,
\[
G_{\nu\rho}(x,y)=\frac1{|\Lambda|}\sum_{p\in\Lambda^*}
\frac{(e^{ip_\nu}-1)(e^{-ip_\rho}-1)}{\hat p^2+\mu^2}e^{ip\cdot(x-y)},
\]
and by Parseval
$\sum_yG_{\nu\rho}(x,y)^2=|\Lambda|^{-1}\sum_p|e^{ip_\nu}-1|^2
|e^{ip_\rho}-1|^2(\hat p^2+\mu^2)^{-2}\le1$, since each factor
$|e^{ip_\nu}-1|^2$ is at most $\hat p^2$. The same holds for the sum over
$x$, and (ii) follows.

(iii) If $\operatorname{Lip}g=K$, every site entering $\alpha_B$ lies within
distance $3$ of $2z$, so $|\alpha_B-d\,g(2z/n)|\le3dK/n$. Hence
$\sum_{B\in\mathcal Z_n}\alpha_B^2\ge\sum_z(d\,g(2z/n)-3dK/n)_+^2$, the sum
running over $z$ with $2z\in n\operatorname{supp}g$, and this is
$d^2(n/2)^d\int g^2\,(1+o(1))$ as a Riemann sum on the grid $(2/n)\Z^d$.
Since $\sigma^4=4/(2d+\mu_n^2)^2\to d^{-2}$, (i) gives the first bound. By
(ii) and $\sum_xg(x/n)^2=n^d\int g^2(1+o(1))$, the second follows.
\end{proof}

For $d=4$ and the energy density, $\Var F_n$ grows like $(\ell/a)^4$ at a
fixed physical size $\ell$ of the packet, and no step of conditioning on
block averages removes more than a fraction $1-2^{-d}d^{-2}+o(1)$ of it. The
reflected norm $C_k(0)=\omega_k(\vartheta(\bar A_k)A_k)$, which renormalises
the packet in Theorem~\ref{thm:flowlimit}, involves the covariance only
between the support of $\vartheta f_0$ and that of $f_0$, at a fixed
physical distance. The errors of a blocking route have therefore to be
measured in that norm; Figure~\ref{fig:blocking} shows the blocks between
the reflection plane and the packet.

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_blocking.png}
\caption{Block averages between the reflection plane $t=0$ and a packet $F$ at
physical height $d$, for blocks of side $d/4$, $d/2$ and $d$. By
Proposition~\ref{prop:blockfree} the first conditioning step already leaves
a fixed fraction of the ordinary variance of the packet, so the errors of
such steps have to be measured in the reflected norm.}
\label{fig:blocking}
\end{figure*}

\subsection{Higher correlations}\label{ssec:higher}

Theorem~\ref{thm:flowlimit} controls two renormalised fields at a time, and
part (i) of it gives nothing for more: $Z_k$ may diverge while the fields
$\Phi_x\circ\Phi_{s_k}$ stay bounded, so a bound on the norm of the
renormalised packet as an operator is not available. A reflection positive
process with a fixed gap and a two-point function independent of the
cutoff can have divergent four-point functions at separated times
(Remark~\ref{rem:markov}), so no statement about the two-point function alone
can replace the following hypothesis on the truncated correlations. In this
subsection $\Phi$ is real-valued, as the energy of the plaquettes is; for a
complex field the conjugate field has to be adjoined and (T1) imposed on all
mixed cumulants. Write $\varphi_k(x)=\Phi_x\circ\Phi_{s_k}$,
$\omega^T_k$ for the truncated correlations (joint cumulants) under
$\omega_k$, and for $f\in C_c(\R^4)$
\[
A_k(f)=\sum_{x\in\Z^4}a_k^4f(a_kx)\bigl(\varphi_k(x)-\omega_k(\varphi_k(x))\bigr),
\]
so that $A_k=A_k(f_0)$ and $\bar A_k(f)=A_k(\bar f)$. Let
$w_k:\Z^4\to[0,\infty)$ be even functions with $W_k=\sum_xw_k(x)<\infty$, let
$r_k>0$ be amplitude scales, and consider:
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=*]
\item \emph{Tree bounds.} For every $n\ge2$ there is $K_n$, independent of $k$,
with
\[
\bigl|\omega^T_k\bigl(\varphi_k(x_1);\dots;\varphi_k(x_n)\bigr)\bigr|
\le K_nr_k^n\sum_{T}\prod_{\{i,j\}\in T}w_k(x_i-x_j)
\]
for all $x_1,\dots,x_n\in\Z^4$, the sum running over the trees $T$ on
$\{1,\dots,n\}$.
\item \emph{Saturation.} $C_k(0)\ge c\,r_k^2a_k^4W_k$ for a $c>0$ and every $k$.
\item \emph{Physical volume.} $B_*=\sup_ka_k^4W_k<\infty$.
\end{enumerate}
The amplitude $r_k$ separates the size of the field from the volume over
which it is correlated; Remark~\ref{rem:amplitude} shows why it is needed.
For a compact $Q\subset\R^4$ let $|Q|_k=a_k^4\,\#\{x\in\Z^4:a_kx\in Q\}$; for a
cube of side $L$ it is at most $(L+a_0)^4$.

\begin{lemma}\label{lem:treesum}
Under \textup{(T1)}, for $n\ge2$ and bounded $f_1,\dots,f_n$ with compact
supports, $f_1$ supported in $Q$,
\[
\begin{split}
&\bigl|\omega^T_k\bigl(A_k(f_1);\dots;A_k(f_n)\bigr)\bigr|\\
&\qquad\le K_nn^{n-2}r_k^n\,|Q|_k\,(a_k^4W_k)^{n-1}\prod_{j=1}^n\|f_j\|_\infty .
\end{split}
\]
\end{lemma}

\begin{proof}
Joint cumulants of order $n\ge2$ are multilinear and do not change when
constants are added to the variables, so the left side is at most
$a_k^{4n}\sum_{x_1,\dots,x_n}\prod_j|f_j(a_kx_j)|$ times the absolute value
of the truncated correlation, the sums being finite. Insert (T1) and fix a
tree $T$. With $x_1$ fixed, sum over the other points one at a time, each
time over a leaf of what remains of $T$ other than $1$; each such sum is at
most $W_k$. The remaining sum over $x_1$ has at most $|Q|_ka_k^{-4}$ nonzero
terms. There are $n^{n-2}$ trees.
\end{proof}

\begin{theorem}\label{thm:higher}
Assume \textup{(T1)--(T3)}.

\textup{(i)} For $n\ge2$, $f_j$ as in the lemma,
\[
\begin{split}
&\bigl|\omega^T_k\bigl(Z_kA_k(f_1);\dots;Z_kA_k(f_n)\bigr)\bigr|\\
&\qquad\le K_nn^{n-2}c^{-n/2}\,B_*^{\,n/2-1}\,|Q|_k\prod_{j=1}^n\|f_j\|_\infty ,
\end{split}
\]
and the moments $\omega_k\bigl(\prod_jZ_kA_k(f_j)\bigr)$ with all
$f_j$ supported in a cube $Q$ are bounded by $M_n(Q)\prod_j\|f_j\|_\infty$,
with $M_n(Q)$ independent of $k$.

\textup{(ii)} Every sequence of $k$ has a subsequence along which
\[
S_n(f_1,\dots,f_n)=\lim_k\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)
\]
exists for all $n$ and all $f_j\in C_c(\R^4)$. Each $S_n$ is symmetric,
multilinear, bounded by $M_n(Q)\prod_j\|f_j\|_\infty$ on functions supported in
$Q$, hence a distribution on $(\R^4)^n$; it is invariant under all
translations of $\R^4$ if the $\omega_k$ are translation invariant, and the
kernel $K$ of Theorem~\textup{\ref{thm:flowlimit}} along the subsequence is
$K(y,y')=S_2\bigl(\overline{f_0(\cdot-y)}\circ\theta,f_0(\cdot-y')\bigr)$, with
$\theta$ as in \textup{(iii)}.

\textup{(iii)} Put $S_0=1$, $S_1=0$, and let $\theta$ be the reflection
$t\mapsto-t$ of $\R^4$. For every finite family of $c_\alpha\in\C$ and
$f_{\alpha,j}\in C_c(\R^4)$ supported in $\{t>0\}$,
\[
\sum_{\alpha,\beta}\bar c_\alpha c_\beta\,
S\Bigl(\prod_j\overline{f_{\alpha,j}}\circ\theta\cdot\prod_jf_{\beta,j}\Bigr)\ge0,
\]
where $S$ of a product of $n$ test functions means $S_n$. Hence the
Osterwalder--Schrader construction gives a Hilbert space $\mathcal H$ with
vacuum $\Omega$ and a dense set of vectors $\Psi(P)$ indexed by polynomials $P$
in the smeared fields at positive times, with
$\ip{\Psi(P)}{\Psi(P')}=S(\theta\bar P\cdot P')$; in particular the separated
higher correlations of the renormalised fields are finite. The vector
$\Psi(P_0)$ of the field smeared by $f_0$ is a unit vector orthogonal to
$\Omega$.

\textup{(iv)} Suppose the $\omega_k$ are translation invariant. Then the
time translations by $t\ge0$ define on $\mathcal H$ a strongly continuous
semigroup $e^{-tH}$ with $H\ge0$ self-adjoint, and the spatial translations a
strongly continuous unitary group commuting with $H$. Moreover there is a
dyadic $\sigma>0$ with $C_k(\sigma)\ge\frac12C_k(0)$ for all large $k$, so
the limit of Theorem~\textup{\ref{thm:flowlimit}} is nontrivial.

\textup{(v)} If $a_k^4W_k\to0$ along the subsequence, every $S_n$ is given by
Wick's rule from $S_2$: the limit is the Gaussian field with covariance $S_2$.

\textup{(vi)} If the $\omega_k$ are translation invariant and the
hypothesis of Theorem~\textup{\ref{thm:transfer}} holds, then $0$ is a simple
eigenvalue of $H$ and $\sigma(H)\subset\{0\}\cup[m_*,\infty)$ with
$m_*=\log(1/\alpha)/(2\ell)$, and $\Omega^\perp\ne0$.
\end{theorem}

\begin{proof}
(i) By (T2), $Z_k^n=C_k(0)^{-n/2}$ is at most $(c\,r_k^2a_k^4W_k)^{-n/2}$;
multiply the lemma by it, which cancels $r_k^n$, and use
$(a_k^4W_k)^{n/2-1}\le B_*^{n/2-1}$ by (T3) for $n\ge2$. A
moment is the sum over partitions of $\{1,\dots,n\}$ of the products of the
cumulants of the blocks; blocks of size one vanish because $A_k(f)$ is
centred, and each block contributes the bound just proved with
$|Q|_k\le(L+a_0)^4$ for a cube of side $L$. This gives $M_n(Q)$.

(ii) For each cube $Q_L=[-L,L]^4$, $L\in\mathbb N$, the continuous functions
supported in $Q_L$ form a separable space under the supremum norm. Choose a
countable dense set $\mathcal F$ of functions; by (i) the countably many
sequences $\omega_k(\prod Z_kA_k(f_j))$, $f_j\in\mathcal F$, are bounded, and
a diagonal subsequence makes all of them converge. By multilinearity,
\[
\begin{split}
&\Bigl|\omega_k\Bigl(\prod_jZ_kA_k(f_j)\Bigr)
-\omega_k\Bigl(\prod_jZ_kA_k(g_j)\Bigr)\Bigr|\\
&\quad\le M_n(Q)\sum_i\|f_i-g_i\|_\infty
\prod_{j\ne i}\max(\|f_j\|_\infty,\|g_j\|_\infty)
\end{split}
\]
for functions supported in $Q$, so the limits exist for all $f_j\in C_c(\R^4)$
and obey the same bound. Symmetry and multilinearity pass to the limit. A
multilinear form bounded in this way is separately continuous on
$C^\infty_c(\R^4)$, so the Schwartz kernel theorem makes it a distribution.
For dyadic $y$ and large $k$, $y/a_k\in\Z^4$ and translation invariance of
$\omega_k$ and of the flow (Proposition~\ref{prop:spatialflow}(i)) give
$\omega_k(\prod Z_kA_k(f_j(\cdot-y)))=\omega_k(\prod Z_kA_k(f_j))$. For a real
$y$ take dyadic $y_m\to y$; the functions $f_j(\cdot-y_m)$ converge uniformly
to $f_j(\cdot-y)$ with supports in one cube, so the bound above carries the
invariance to $y$. The formula for $K$ follows from $A^y_k=A_k(f_0(\cdot-y))$
and the argument of (iii) with $n=2$.

(iii) Let $\vartheta$ be the lattice reflection of
Appendix~\ref{app:transfer} and $\theta_k$ the corresponding reflection of
$a_k\Z^4$; it differs from $\theta$ by a translation of length at most $a_k$.
Since $\Phi$ is real and $\vartheta$ commutes with the flow,
$\vartheta(\bar A_k(f))=A_k(\bar f\circ\theta_k)$. Let
$P_k=\sum_\beta c_\beta\prod_jZ_kA_k(f_{\beta,j})$ and
$R_k=\sum_\alpha\bar c_\alpha\prod_jZ_kA_k(\overline{f_{\alpha,j}}\circ\theta)$,
so that $\vartheta(\bar P_k)$ is $R_k$ with $\theta$ replaced by $\theta_k$.
Reflection positivity gives $\omega_k(\vartheta(\bar P_k)P_k)\ge0$. By (i),
applied in a cube containing all the supports and their reflections, and by
multilinearity, $|\omega_k(\vartheta(\bar P_k)P_k)-\omega_k(R_kP_k)|$ is at
most a constant independent of $k$ times
$\max_{\alpha,j}\|f_{\alpha,j}\circ\theta_k-f_{\alpha,j}\circ\theta\|_\infty$,
which tends to zero by uniform continuity, while $\omega_k(R_kP_k)$ tends to
the left side of (iii) by (ii). So the limit of the nonnegative
numbers is the left side of (iii). The construction of $\mathcal H$ is the
usual quotient of the polynomials at positive times by the null space of this
form~\cite{OS73}. By the same approximation of $\theta$ by $\theta_k$,
$\|\Psi(P_0)\|^2=\lim_kZ_k^2C_k(0)=1$, and $\ip\Omega{\Psi(P_0)}=S_1(f_0)=0$.

(iv) For a polynomial $P$ at positive times let $\tau_tP$ be its time
translate by $t\ge0$, again at positive times. By translation invariance and
$\theta\circ\tau_t=\tau_{-t}\circ\theta$, $\ip{\Psi(\tau_tP)}{\Psi(P')}=
\ip{\Psi(P)}{\Psi(\tau_tP')}$, and $q_P(t)=\|\Psi(\tau_tP)\|^2=
\ip{\Psi(P)}{\Psi(\tau_{2t}P)}$. If $P$ has degree at most $d$, every
partition in (i) of the products in $q_P(t)$ has at most $d$ blocks, each
bounded by a multiple of $|Q|_k$ for a cube $Q$ of side $O(1+t)$, so
$q_P(t)\le C_P(1+t)^{4d}$. The Cauchy--Schwarz inequality gives
$q_P(t)\le q_P(0)^{1/2}q_P(2t)^{1/2}$, hence by induction
$q_P(t)\le q_P(0)^{1-2^{-m}}q_P(2^mt)^{2^{-m}}$ for every $m$, and letting
$m\to\infty$, $q_P(t)\le q_P(0)$. So $\tau_t$ maps null vectors to null
vectors and extends to a symmetric contraction $\mathsf T(t)$ of $\mathcal
H$; $\mathsf T(s)\mathsf T(t)=\mathsf T(s+t)$, and $\mathsf T(t)=\mathsf
T(t/2)^2\ge0$. By the bound of (ii) and uniform continuity of the translated
test functions, $\|\Psi(\tau_tP)-\Psi(P)\|\to0$ as $t\to0$, so the semigroup
is strongly continuous on a dense set, hence everywhere, and $\mathsf
T(t)=e^{-tH}$ with $H\ge0$ self-adjoint~\cite{OS73}. Spatial translations
preserve the form, have the opposite translations as inverses, commute with
$\tau_t$, and are strongly continuous by the same argument.

For the ratio let $f_{0,t}=f_0(\cdot-(t,0))$. For dyadic $t>0$ and large
$k$, translation invariance gives $\tau_{t/a_k}A_k=A_k(f_{0,t})$, so by
(iii)
\[
C_k(t)-C_k(0)=\omega_k\bigl(A_k(\bar f_0\circ\theta_k)\,
A_k(f_{0,t}-f_0)\bigr),
\]
a covariance of two centred fields. The case $n=2$ of (i) bounds $Z_k^2$
times it by $L_0\|f_{0,t}-f_0\|_\infty$ with
$L_0=(K_2/c)\sup_k|Q|_k\|f_0\|_\infty$, $Q$ a cube containing the supports
of $f_0\circ\theta_k$ for all $k$. By uniform continuity of $f_0$ there is a
dyadic $\sigma>0$ with $L_0\|f_{0,\sigma}-f_0\|_\infty\le\frac12$; then
$C_k(\sigma)/C_k(0)\ge\frac12$, and Theorem~\ref{thm:flowlimit}(iv) applies.

(v) For $n\ge3$ the exponent $n/2-1$ in (i) is positive, so with
$(a_k^4W_k)^{n/2-1}$ in place of $B_*^{n/2-1}$ the cumulants of order $n\ge3$ of
the renormalised fields tend to zero. The moments are the sums over partitions
of products of cumulants, so in the limit only the partitions into pairs
remain, which is Wick's rule.

(vi) As in the proof of Theorem~\ref{thm:transfer}, $\mathbb T_k$ has gap at
least $\log(1/\alpha)/(2n_k)$ on the complement of $\Omega_k$. For a
polynomial $P$ at positive times let $v_k=\Psi_{P_k}-\omega_k(P_k)\Omega_k$
with $P_k$ its lattice version. For dyadic $t$ and large $k$,
\[
\omega_k\bigl(\vartheta(\bar P_k)\tau_{t/a_k}P_k\bigr)-|\omega_k(P_k)|^2
=\ip{v_k}{\mathbb T_k^{t/a_k}v_k}\le e^{-m_*t}\|v_k\|^2 ,
\]
and both sides are finite combinations of moments, which converge by (ii)
and the approximation of $\theta$ in (iii). The limit is
$\ip v{e^{-tH}v}\le e^{-m_*t}\|v\|^2$ for $v=\Psi(P)-\ip\Omega{\Psi(P)}\Omega$.
These $v$ are dense in $\Omega^\perp$, so the inequality holds on
$\Omega^\perp$ for all $t\ge0$, and the spectral theorem gives the spectral
statement as in Theorem~\ref{thm:transfer}. By (iii), $\Psi(P_0)$ is a unit
vector in $\Omega^\perp$.
\end{proof}

Part (iv) shows that the order-two cases of (T1) and (T2) already contain
the lower bound on the ratio that Theorem~\ref{thm:flowlimit}(iv) needs; they
are not harmless combinatorial assumptions, and proving them along the
continuum tuning is at least as hard as that lower bound. Part (vi) passes the
conditional mass gap of Theorem~\ref{thm:transfer} to every polynomial in the
smeared fields. Neither part proves Euclidean invariance, independence of the
limit from the subsequence, or the reconstruction of the field operators,
for which the growth of $M_n(Q)$ in $n$ would also be needed.

\begin{remark}\label{rem:amplitude}
The amplitude scale cannot be dropped for a bounded field. Suppose
$\operatorname{Var}\varphi_k(0)\to0$, as for the energy of the flowed
plaquettes in lattice units when the flowed links approach the identity.
Reflection invariance of $\omega_k$, the Cauchy--Schwarz inequality and
stationarity give
\[
C_k(0)\le\omega_k(|A_k|^2)\le\Bigl(a_k^4\sum_x|f_0(a_kx)|\Bigr)^2
\operatorname{Var}\varphi_k(0)\to0 .
\]
With $r_k=1$, (T2) then forces $a_k^4W_k\to0$, and by part (v) the limit is
Gaussian. With $r_k^2$ of the order of $\operatorname{Var}\varphi_k(0)$ this
is no longer forced. Choosing $r_k$ does not prove (T1) or (T2).
\end{remark}

\begin{remark}\label{rem:markov}
Let $0<\epsilon<1$, $m>0$, let $\pi$ be the probability measure on
$\{-1,0,1\}$ with weights $\epsilon/2$, $1-\epsilon$, $\epsilon/2$, and let
$P_t=e^{-mt}I+(1-e^{-mt})\Pi$ on $L^2(\pi)$, where $\Pi f=\pi(f)$ is the
projection onto the constants. This is a symmetric Markov semigroup with
$P_t\ge0$ and gap $m$, so its stationary process is reflection positive. For
$X(s)=s/\sqrt\epsilon$ we have $\pi(X)=\pi(X^3)=0$, $\pi(X^2)=1$,
$\pi(X^4)=1/\epsilon$ and $P_tX=e^{-mt}X$, so the two-point function is
$e^{-mt}$ for every $\epsilon$, while for $t_1\le t_2\le t_3\le t_4$ and
$q_i=e^{-m(t_{i+1}-t_i)}$ the four-point function is
$q_3\,\pi\bigl(XP_{t_2-t_1}(XP_{t_3-t_2}X^2)\bigr)=q_1q_3(q_2/\epsilon+1-q_2)$,
with truncated part $q_1q_3(q_2/\epsilon-q_2-2q_2^2)$; both diverge as
$\epsilon\to0$. By part (i), no choice of amplitude scales makes
(T1)--(T3) hold for this family with constants independent of $\epsilon$.
\end{remark}

The hypotheses (T1)--(T3) are uniform cluster estimates for the continuum
tuning $\beta_k\to\infty$, and the next proposition shows that they are
estimates at a critical point: with the order-two cases alone the lattice
gap is at most a fixed multiple of $a_k$, and the tree majorant carries a fixed fraction
of its weight at a fixed physical distance. Let $m_k\in[0,\infty]$ be the
gap of $\mathbb T_k$ on the complement of $\Omega_k$, so that
$\|\mathbb T_kv\|\le e^{-m_k}\|v\|$ for $v\perp\Omega_k$, and let $t_0>0$ be
the least time in the support of $f_0$.

\begin{proposition}\label{prop:treecritical}
\textup{(i)} For every dyadic $\sigma>0$ and every large $k$,
$C_k(\sigma)\le e^{-m_k\sigma/a_k}C_k(0)$. If $m_k/a_k\to\infty$, every
limit of Theorem~\textup{\ref{thm:flowlimit}} is trivial; this is the case
for $\beta_k=\beta$ fixed in the range of Theorem~\textup{\ref{thm:groups}},
where $m_k\ge m_G(\beta)$.

\textup{(ii)} Suppose the $\omega_k$ are translation invariant and
\textup{(T1)} for $n=2$ and \textup{(T2)} hold. Then $m_k\le a_k\log2/\sigma$
for every large $k$, where $\sigma$ is the dyadic number of
Theorem~\textup{\ref{thm:higher}(iv)}, which depends only on $K_2/c$ and
$f_0$. If also the hypothesis of Theorem~\textup{\ref{thm:transfer}} holds,
then $m_*a_k\le m_k\le a_k\log2/\sigma$, and in particular
$m_*\le\log2/\sigma$.

\textup{(iii)} Under \textup{(T1)} for $n=2$ and \textup{(T2)}, let $Q$ be a
cube containing the support of $f_0$ and
$\gamma=c/(K_2\|f_0\|_\infty^2\sup_k|Q|_k)$. Then for every $k$
\[
\sum_{z\in\Z^4,\ |z_0|\ge R_k}w_k(z)\ge\gamma\,W_k,\qquad
R_k=\frac{2t_0}{a_k}-1 .
\]
If $w_k(z)=e^{-\mu_k|z_0|}u_k(\bar z)$ with $\bar z$ the spatial part of $z$
and $u_k\ge0$ summable on $\Z^3$, then $\mu_kR_k\le\log(2/\gamma)$, so the
physical time decay rate of the majorant is at most
$\log(2/\gamma)/(2t_0-a_k)$.
\end{proposition}

\begin{proof}
(i) In the proof of Theorem~\ref{thm:flowlimit},
$C_k(\sigma)/C_k(0)=\ip{\Psi_k}{\mathbb T_k^{\sigma/a_k}\Psi_k}$ with
$\Psi_k$ a unit vector orthogonal to $\Omega_k$. The operator $\mathbb T_k$
is self-adjoint and fixes $\Omega_k$, so it preserves the complement, and the
inequality follows. If $m_k/a_k\to\infty$ then $\rho(\sigma)=0$ for every
dyadic $\sigma>0$ along every subsequence, and the limit is trivial by
Theorem~\ref{thm:flowlimit}(iv). At fixed $\beta$ in the range of
Theorem~\ref{thm:groups} the gap is at least $m_G(\beta)>0$ in lattice units,
and $a_k\to0$; the spatial flow does not change the transfer matrix
(Proposition~\ref{prop:spatialflow}(iv)).

(ii) Theorem~\ref{thm:higher}(iv) uses (T1) and (T2) only for $n=2$, since
the exponent $n/2-1$ in part (i) vanishes there, and gives
$C_k(\sigma)\ge\frac12C_k(0)$ for large $k$. With (i),
$e^{-m_k\sigma/a_k}\ge\frac12$. Under the hypothesis of
Theorem~\ref{thm:transfer}, the proof of that theorem gives
$m_k\ge\log(1/\alpha)/(2n_k)\ge m_*a_k$.

(iii) $C_k(0)=\omega_k(A_k(\bar f_0\circ\theta_k)A_k(f_0))$, a covariance of
two centred fields, by the proof of Theorem~\ref{thm:higher}(iv). A point $x$
in the support of the first sum has $a_kx_0\le-t_0+a_k$, and a point $y$ in
the support of the second has $a_ky_0\ge t_0$, so $|x_0-y_0|\ge R_k$. By
(T1) for $n=2$,
\[
\begin{split}
C_k(0)&\le K_2r_k^2\|f_0\|_\infty^2\,a_k^8\sum_{a_ky\in Q}\
\sum_{|x_0-y_0|\ge R_k}w_k(x-y)\\
&\le K_2r_k^2\|f_0\|_\infty^2|Q|_k\,a_k^4\sum_{|z_0|\ge R_k}w_k(z),
\end{split}
\]
and (T2) bounds the left side below by $c\,r_k^2a_k^4W_k$. For the product
form let $R'=\lceil R_k\rceil$; if $R'\le0$ there is nothing to prove, and
otherwise
\[
\frac{\sum_{|j|\ge R'}e^{-\mu_k|j|}}{\sum_{j\in\Z}e^{-\mu_k|j|}}
=\frac{2e^{-\mu_kR'}}{1+e^{-\mu_k}}\le2e^{-\mu_kR_k},
\]
while the factor $\sum_{\bar z}u_k(\bar z)$ cancels. So
$2e^{-\mu_kR_k}\ge\gamma$.
\end{proof}

So reflection positivity and decay do not supply (T2): at fixed $\beta$
in the range of Theorem~\ref{thm:groups} the measures are reflection
positive with exponential clustering, and $C_k(\sigma)/C_k(0)\to0$, so no
choice of $w_k$, $r_k$ and constants satisfies the order-two cases of (T1)
and (T2) together there. For the same reason no
estimate whose constants give a lattice gap bounded below, as a convergent
strong coupling expansion does~\cite{OSei78}, can give the tree bounds along
the tuning: (T1) and (T2) hold, if at all, only along couplings where the lattice
gap closes at least as fast as $a_k$. A mass gap in physical units,
which bounds the decay of the two-point function, does not give the constants
$K_n$ either. By Theorem~\ref{thm:higher}(v) the limit can be non-Gaussian
only if $\liminf_ka_k^4W_k>0$; for the product majorants of part (iii) the
time factor of $W_k$ is $\coth(\mu_k/2)\ge2/\mu_k$, which is of order $1/a_k$
at least, so the time direction alone is compatible with this. At a fixed
physical flow time the flowed fields are smooth on the scale $\sqrt\tau$;
majorants of product form for them are not proved here.

The order-two cases of (T1) and (T2) say more about the reference vector than
part (iv) of Theorem~\ref{thm:higher} records: for a smooth $f_0$ they bound
every time difference of the packet, which makes its energy distribution tight
with finite moments and gives the ratio with an explicit rate. Recall the
spectral measures $\mu_k$ on $[0,\infty]$ of the proof of
Theorem~\ref{thm:flowlimit}, so that
$C_k(\sigma)/C_k(0)=\int e^{-\sigma E}d\mu_k(E)$.

\begin{proposition}\label{prop:treeenergy}
Suppose the $\omega_k$ are translation invariant, \textup{(T1)} holds for
$n=2$ and \textup{(T2)} holds, and $f_0$ has $m\ge1$ continuous time
derivatives. Let $Q$ be a cube containing the supports of $f_0(\cdot-(s,0))$
for $0\le s\le m a_0$, and
$B_m=(K_2/c)\sup_k|Q|_k\,\|\partial_t^mf_0\|_\infty^2$.

\textup{(i)} $\|(1-\mathbb T_k)^m\Psi_k\|^2\le B_ma_k^{2m}$ for every $k$,
where $\Psi_k=Z_k\Psi_{A_k}$.

\textup{(ii)} $\int\bigl((1-e^{-a_kE})/a_k\bigr)^{2m}d\mu_k(E)\le B_m$ and
$\mu_k([\Lambda,\infty])\le B_m(a_k+\Lambda^{-1})^{2m}$ for $\Lambda>0$. Every
weak limit $\mu$ of the $\mu_k$ satisfies $\mu(\{\infty\})=0$ and
$\int E^{2m}d\mu(E)\le B_m$. If \textup{(T1)--(T3)} hold, the unit vector
$\Psi(P_0)$ of Theorem~\textup{\ref{thm:higher}(iii)--(iv)} lies in the domain
of $H^m$, with $\|H^m\Psi(P_0)\|^2\le B_m$.

\textup{(iii)} If $a_k\sqrt{B_1}\le\frac12$, then
$C_k(\sigma)\ge e^{-2\sqrt{B_1}\sigma}C_k(0)$ for every $\sigma\in a_k\Z_{\ge0}$,
and the gap $m_k$ of Proposition~\textup{\ref{prop:treecritical}} satisfies
$m_k\le-\log(1-a_k\sqrt{B_1})\le2\sqrt{B_1}\,a_k$.
\end{proposition}

\begin{proof}
(i) Let $D_kf_0=\sum_{j=0}^m(-1)^j\binom mjf_0(\cdot-(ja_k,0))$. By
translation invariance $\mathbb T_k^j\Psi_{A_k}=\Psi_{\tau_jA_k}$ and
$\tau_jA_k=A_k(f_0(\cdot-(ja_k,0)))$, so
$(1-\mathbb T_k)^m\Psi_{A_k}=\Psi_{A_k(D_kf_0)}$, and as in the proof of
Theorem~\ref{thm:higher}(iv) its squared norm is the covariance
$\omega_k(A_k(\overline{D_kf_0}\circ\theta_k)A_k(D_kf_0))$. The function
$D_kf_0$ is supported in $Q$ and is an $m$-th difference with step $a_k$, so
$\|D_kf_0\|_\infty\le a_k^m\|\partial_t^mf_0\|_\infty$. Lemma~\ref{lem:treesum}
with $n=2$ bounds the covariance by
$K_2r_k^2|Q|_k\,a_k^4W_k\|D_kf_0\|_\infty^2$, and (T2) bounds $C_k(0)=Z_k^{-2}$
below by $c\,r_k^2a_k^4W_k$.

(ii) By the spectral theorem the left side of (i) is
$\int(1-e^{-a_kE})^{2m}d\mu_k$, the integrand being $1$ at $E=\infty$. For
$E\ge\Lambda$, $(1-e^{-a_kE})/a_k\ge(1-e^{-a_k\Lambda})/a_k\ge
\Lambda/(1+a_k\Lambda)$, because $1-e^{-x}\ge x/(1+x)$; this gives the tail
bound. The set $(\Lambda,\infty]$ is open in $[0,\infty]$, so
$\mu((\Lambda,\infty])\le\liminf_k\mu_k((\Lambda,\infty])\le B_m\Lambda^{-2m}$,
and $\mu(\{\infty\})=0$. For a continuous $\chi$ with $0\le\chi\le1$ and support
in $[0,L]$, the same inequality gives $E\le(1+a_kL)(1-e^{-a_kE})/a_k$ on that
support, so $\int\chi E^{2m}d\mu=\lim_k\int\chi E^{2m}d\mu_k\le B_m$; letting
$\chi$ increase to $1$ gives the moment bound. The vector $\Psi(P_0)$ has
$\ip{\Psi(P_0)}{e^{-\sigma H}\Psi(P_0)}=\lim_kC_k(\sigma)/C_k(0)=\int
e^{-\sigma E}d\mu$ for dyadic $\sigma>0$ along the subsequence, so its spectral
measure for $H$ is $\mu$.

(iii) By (i) with $m=1$ and the Cauchy--Schwarz inequality,
$\ip{\Psi_k}{(1-\mathbb T_k)\Psi_k}\le a_k\sqrt{B_1}$, which is the hypothesis
of Proposition~\ref{prop:flowshift}(ii) with $C=\sqrt{B_1}$. Since $\Psi_k$ is
a unit vector orthogonal to $\Omega_k$, the same quantity is at least
$1-e^{-m_k}$.
\end{proof}

Part (iii) makes Proposition~\ref{prop:treecritical}(ii) explicit: the order-two
tree and saturation bounds pin the lattice gap below $2\sqrt{B_1}\,a_k$, a
physical mass of at most $2\sqrt{B_1}$, and give the ratio of
Theorem~\ref{thm:flowlimit}(iv) at every separation. The open input of
Theorem~\ref{thm:flowlimit} is therefore implied by these two bounds for one
smooth $f_0$; nothing here proves them for the Wilson action.

\subsection{An averaged cube condition}\label{ssec:averaged}

The condition $D(n,\alpha)$ enters the proof of Theorem~\ref{thm:transfer}
through the comparison lemma, which contracts Lipschitz seminorms and
therefore needs the Kantorovich response of a cube for every exterior. It
is posed in the forest gauge, and Propositions~\ref{prop:gaussforest}
and~\ref{prop:gaussevery} and Theorem~\ref{thm:cubeneeds} show what that
gauge costs. This subsection replaces it by a condition in the mean over
the Wilson measure itself, on gauge-invariant functions and without gauge
fixing: a Poincar\'e inequality for the dynamics that resamples cubes of
side $n$. A finite-speed bound for that dynamics, which uses only the
locality of its moves, turns the inequality into decay at a rate of order
$1/n$ in lattice units, and the continuum step goes through as in
Theorem~\ref{thm:transfer}.

\emph{Setting.} Let $G\subset\U(N)$ be compact and nontrivial, $\delta$ a
bi-invariant metric of diameter $D$ on $G$, and $\varphi$ a positive
continuous class function on $G$, such as $e^{N\beta\ReTr(\cdot)}$ or the
Villain weight of Proposition~\ref{prop:coulomb}. The lattice $\Lambda$ is
either the torus $\Lambda_L=(\Z/L\Z)^4$ with $L$ even and $L\ge2n+4$, or a
box of $\Z^4$ with all sides at least $2n$; $E$ is its set of links, $P$ its
set of plaquettes (on a box, those with four corners in it), and
\[
\mu(dU)=\frac1Z\prod_{p\in P}\varphi(U_p)\prod_{e\in E}dU_e .
\]
A link $(y,\nu)$ has base point $y$; on $\Lambda_L$ differences of base
points are taken in $(-L/2,L/2]^4$ and $\lvert\cdot\rvert_\infty$ is the
corresponding distance. For $x\in\Z^4$ (or $x\in\Lambda_L$) let $V_x$ be the
set of links of $E$ with base point in $x+[0,n)^4$, and let $X$ be the set
of $x$ with $V_x\ne\emptyset$. Every link lies in exactly $n^4$ of the sets
$V_x$, $x\in X$, and $\lvert X\rvert\ge4n^4$. For $V\subset E$ let $\partial
V$ be the set of links of $E\setminus V$ that share a plaquette of $P$ with
a link of $V$; the conditional law $\gamma^0_V(\cdot\mid U)$ of $U_V$ under
$\mu$ given the other links has density proportional to $\prod_{p\cap V\ne
\emptyset}\varphi(U_p)$ and depends only on $U_{\partial V}$. Write
$\mathcal P_x$ for the conditional expectation given the links outside
$V_x$, $\mathcal P_xf(U)=\int f\,d\gamma^0_{V_x}(\cdot\mid U)$, an orthogonal
projection on $L^2(\mu)$, and $\mathcal A$ for the closed subspace of
functions invariant under the gauge group $G^\Lambda$. By gauge covariance,
$\gamma^0_{V_x}(\cdot\mid gU)$ is the image of $\gamma^0_{V_x}(\cdot\mid U)$
under the action of $g$ on the links of $V_x$, so $\mathcal P_x$ maps
$\mathcal A$ into itself.

\begin{definition}\label{def:avgcube}
For $n\ge2$ and $\varpi>0$, the condition $\mathrm{BP}(n,\varpi)$ for $\mu$
is
\[
\varpi\Var_\mu(f)\le\frac1{n^4}\sum_{x\in X}\mu\bigl((f-\mathcal P_xf)^2
\bigr)
\]
for every real $f\in\mathcal A$.
\end{definition}

The right side is the Dirichlet form of the dynamics that resamples each
cube at rate $n^{-4}$, so that every link is resampled at rate one, and
$\mathrm{BP}(n,\varpi)$ says that this dynamics has spectral gap at least
$\varpi$ on gauge-invariant functions. It contains no supremum over
exteriors and no gauge. Put $q_n=(2+1/n)^4$, so that $16<q_n\le\frac{625}{16}$
for $n\ge2$, and let $\mathcal K=\lvert X\rvert^{-1}\sum_{x\in X}\mathcal P_x$
be the chain that resamples one cube chosen uniformly. For $Y\subset X$ let
$\mathcal K_Y=\lvert X\rvert^{-1}\bigl(\sum_{x\in Y}\mathcal P_x+(\lvert X
\rvert-\lvert Y\rvert)I\bigr)$, the same chain with the moves outside $Y$
suppressed.

Write $y\rightsquigarrow z$ if $\partial V_z\cap V_y\ne\emptyset$, that is,
if a move at $z$ reads a link of $V_y$. A link of $\partial V_z$ shares a
plaquette with a link based in $z+[0,n)^4$, so its base point lies in
$z+[-1,n]^4$; hence $y\rightsquigarrow z$ implies $\lvert z-y\rvert_\infty
\le n$, and for each $z$ at most $(2n+1)^4=q_nn^4$ points $y$ have
$y\rightsquigarrow z$. For a finite set $S\subset E$ put $Y_1(S)=\{y\in X:V_y
\cap S\ne\emptyset\}$ and $Y_{j+1}(S)=Y_j(S)\cup\{y\in X:y\rightsquigarrow
z\text{ for some }z\in Y_j(S)\}$.

\begin{lemma}[finite speed of the cube chain]\label{lem:avgspeed}
Let $f$ be a bounded function of the links of a finite set $S\subset E$, let
$m_0\ge0$ be an integer and $Y=Y_{m_0}(S)$, with $Y_0(S)=\emptyset$. Then
$\mathcal K_Y^tf$ depends only on the links of $S\cup\bigcup_{y\in Y}\partial
V_y$, and for every integer $t\ge0$ and every configuration $U$
\[
\bigl\lvert\mathcal K^tf(U)-\mathcal K_Y^tf(U)\bigr\rvert\le\frac{2\lvert S
\rvert}{q_n}\,\lVert f\rVert_\infty\sum_{m>m_0}\frac{(q_n\tau)^m}{m!},
\]
where $\tau=tn^4/\lvert X\rvert$.
\end{lemma}

\begin{proof}
If $h$ depends only on the links of $W$, then $\mathcal P_xh=h$ when $V_x\cap
W=\emptyset$, and $\mathcal P_xh$ depends only on the links of $(W\setminus
V_x)\cup\partial V_x$ otherwise; induction on $t$ gives the first claim.

Run two chains from $U$. At each step choose $x_s\in X$ uniformly, the
choices independent. If $x_s\notin Y$, the first chain resamples $V_{x_s}$
from $\gamma^0_{V_{x_s}}$ and the second does nothing. If $x_s\in Y$ and the
two configurations agree on $\partial V_{x_s}$, both laws of $V_{x_s}$ are
the same, and both chains receive one common sample; otherwise they
resample independently. The two marginal processes are the chains
$\mathcal K$ and $\mathcal K_Y$, so $\mathcal K^tf(U)-\mathcal K_Y^tf(U)$ is
the expectation of the difference of $f$ at time $t$, which vanishes unless
the set $\mathcal D_t$ of links where the two configurations differ meets $S$.

We claim that every link of $\mathcal D_t$ lies in $V_{x_{s_m}}$ for times
$s_1<\dots<s_m\le t$ with $x_{s_1}\notin Y$ and $x_{s_l}\rightsquigarrow
x_{s_{l+1}}$ for $l<m$. For $t=0$, $\mathcal D_0=\emptyset$. At step $t$
the links outside $V_{x_t}$ keep their status. If $x_t\notin Y$, the links
of $V_{x_t}$ have the chain $(t)$. If $x_t\in Y$, the links of $V_{x_t}$
are in $\mathcal D_t$ only if a link $e'\in\partial V_{x_t}$ lies in
$\mathcal D_{t-1}$; its chain ends at some $s_m<t$ with $e'\in V_{x_{s_m}}$,
so $x_{s_m}\rightsquigarrow x_t$, and appending $t$ gives a chain.

If $\mathcal D_t$ meets $S$, there is such a chain with $V_{x_{s_m}}\cap S\ne
\emptyset$, so $x_{s_m}\in Y_1(S)$ and $x_{s_{m-l}}\in Y_{l+1}(S)$; since
$x_{s_1}\notin Y$, $m>m_0$. For fixed $m$ there are at most $\binom tm\le
t^m/m!$ choices of the times, at most $n^4\lvert S\rvert$ of $x_{s_m}$ and at
most $q_nn^4$ of each earlier cube given the next, and each prescribed
sequence occurs with probability $\lvert X\rvert^{-m}$. So the probability
that $\mathcal D_t$ meets $S$ is at most $\frac{\lvert S\rvert}{q_n}\sum_{m>
m_0}(q_nn^4t/\lvert X\rvert)^m/m!$, and the difference of $f$ is at most
$2\lVert f\rVert_\infty$.
\end{proof}

For finite $S,S'\subset E$ let $d(S,S')$ be the least $\lvert b-b'\rvert_\infty$
over base points $b$ of links of $S$ and $b'$ of links of $S'$.

\begin{theorem}[decay from the averaged condition]\label{thm:avgdecay}
Suppose that $\mathrm{BP}(n,\varpi)$ holds for $\mu$. Then $\varpi\le4$, and
for bounded $f,g\in\mathcal A$ that depend only on the links of finite sets
$S_f,S_g$ with $d=d(S_f,S_g)\ge3n-2$,
\[
\begin{split}
\lvert\Cov_\mu(f,g)\rvert&\le\Bigl(e+\frac{k\lvert S_f\rvert\lvert S_g
\rvert}{64e^2}\Bigr)\lVert f\rVert_\infty\lVert g\rVert_\infty\,
e^{-\varpi k/(e^2q_n)},\\
k&=\Bigl\lfloor\frac{d+2}n\Bigr\rfloor-2 .
\end{split}
\]
In particular, for every $d$, $\lvert\Cov_\mu(f,g)\rvert\le C(1+d)
e^{-\varpi d/(e^2q_nn)}$ with $C$ depending on $\lvert S_f\rvert$, $\lvert
S_g\rvert$, $\lVert f\rVert_\infty$, $\lVert g\rVert_\infty$ only, and
complex $f,g$ satisfy both bounds with an extra factor four.
\end{theorem}

\begin{proof}
\emph{The bound $\varpi\le4$.} The function $f=\ReTr U_p$ of one plaquette
is gauge invariant and not constant on $G^E$, and $\mu$ has a positive
density, so $\Var_\mu(f)>0$. Each $I-\mathcal P_x$ is an orthogonal
projection that annihilates constants, so $\mu((f-\mathcal P_xf)^2)\le
\Var_\mu(f)$, and it vanishes unless $V_x$ contains one of the four links
of $p$, which happens for at most $4n^4$ points $x$.

\emph{The spectral part.} Let $\mathcal A^0$ be the functions of $\mathcal
A$ with mean zero. $\mathcal K$ is an average of orthogonal projections that
preserve $\mathcal A^0$, so it is self-adjoint with $0\le\mathcal K\le I$ on
$\mathcal A^0$, and $\mathrm{BP}(n,\varpi)$ reads $\ip h{(I-\mathcal K)h}\ge
\epsilon\lVert h\rVert^2$ on $\mathcal A^0$ with $\epsilon=\varpi n^4/\lvert X
\rvert$. Hence the spectrum of $\mathcal K$ on $\mathcal A^0$ lies in
$[0,1-\epsilon]$ and $\lVert\mathcal K^Th\rVert_2\le e^{-\epsilon T}\lVert
h\rVert_2$ for every integer $T\ge0$.

\emph{The decomposition.} Since $(I-\mathcal K)$ annihilates constants,
\[
f-\mu(f)=\mathcal K^T\bigl(f-\mu(f)\bigr)+\sum_{t=0}^{T-1}\mathcal K^t
(I-\mathcal K)f ,
\]
and pairing with $g$ in $L^2(\mu)$,
\[
\Cov_\mu(f,g)=\ip{\mathcal K^T(f-\mu f)}{g-\mu g}+\sum_{t=0}^{T-1}
\ip{\mathcal K^tf}{(I-\mathcal K)g},
\]
where the self-adjointness of $\mathcal K$ was used. The first term is at
most $e^{-\epsilon T}\lVert f\rVert_\infty\lVert g\rVert_\infty$.

\emph{The local part.} Let $Z_g=Y_1(S_g)$, so $\lvert Z_g\rvert\le n^4\lvert
S_g\rvert$ and $(I-\mathcal K)g=\lvert X\rvert^{-1}\sum_{x\in Z_g}(g-
\mathcal P_xg)$. If $h$ does not depend on the links of $V_x$, then $\mathcal
P_xh=h$ and $\ip h{g-\mathcal P_xg}=\ip hg-\ip{\mathcal P_xh}g=0$. Put $m_0=
\lfloor(d+2)/n\rfloor-3\ge0$, so $k=m_0+1$, and $Y=Y_{m_0}(S_f)$. Suppose a
link $w$ lies in $V_x$ with $x\in Z_g$, and either $w\in S_f$ or $w\in
\partial V_y$ with $y\in Y_j(S_f)$, $1\le j\le m_0$. In the second case there
are $y=y_j\rightsquigarrow y_{j-1}\rightsquigarrow\dots\rightsquigarrow y_1$
with $y_1\in Y_1(S_f)$, so $\lvert y-y_1\rvert_\infty\le n(m_0-1)$; with a
base point $b$ of a link of $S_f$ in $y_1+[0,n)^4$, the base point of $w$
in $y+[-1,n]^4\cap(x+[0,n)^4)$, and a base point $b'$ of a link of $S_g$ in
$x+[0,n)^4$,
\[
\lvert b-b'\rvert_\infty\le(n-1)+n(m_0-1)+n+2(n-1)=n(m_0+3)-3,
\]
and the first case gives at most $2(n-1)$. Both are at most $n\lfloor(d+2)/n
\rfloor-3<d$, which is impossible. So $\mathcal K_Y^tf$, which by
Lemma~\ref{lem:avgspeed} depends only on $S_f\cup\bigcup_{y\in Y}\partial
V_y$, does not depend on the links of $V_x$ for $x\in Z_g$, and
\[
\begin{split}
\bigl\lvert\ip{\mathcal K^tf}{(I-\mathcal K)g}\bigr\rvert&=\bigl\lvert
\ip{\mathcal K^tf-\mathcal K_Y^tf}{(I-\mathcal K)g}\bigr\rvert\\
&\le\lVert\mathcal K^tf-\mathcal K_Y^tf\rVert_\infty\frac{2\lvert Z_g
\rvert}{\lvert X\rvert}\lVert g\rVert_\infty .
\end{split}
\]
The bound of Lemma~\ref{lem:avgspeed} increases with $t$; summing over $t<T$
and putting $\tau=Tn^4/\lvert X\rvert$, the second term is at most
\[
\frac{4\lvert S_f\rvert\lvert S_g\rvert\,\tau}{q_n}\lVert f\rVert_\infty
\lVert g\rVert_\infty\sum_{m\ge k}\frac{(q_n\tau)^m}{m!} .
\]

\emph{The choice of $T$.} Take $T=\lfloor k\lvert X\rvert/(e^2q_nn^4)\rfloor$,
so that $z=q_n\tau\le k/e^2$ and $\epsilon T=\varpi\tau\ge\varpi k/(e^2q_n)-
\varpi n^4/\lvert X\rvert\ge\varpi k/(e^2q_n)-1$, because $\varpi\le4$ and
$\lvert X\rvert\ge4n^4$. Since $k!\ge(k/e)^k$,
\[
\sum_{m\ge k}\frac{z^m}{m!}\le\frac{z^k}{k!}e^z\le\Bigl(\frac{ez}k\Bigr)^k
e^z\le e^{-k(1-e^{-2})},
\]
and $\tau/q_n=z/q_n^2\le k/(256e^2)$. As $\varpi/(e^2q_n)\le4/(16e^2)<1-
e^{-2}$, both terms are at most the stated bound. For the second form, $k>
d/n-3$, $k\le d+1$ and $3\varpi/(e^2q_n)<1$; for $d<3n-2$ it holds with $C=
e\lVert f\rVert_\infty\lVert g\rVert_\infty$, since $\lvert\Cov_\mu(f,g)
\rvert\le\lVert f\rVert_\infty\lVert g\rVert_\infty$ and $\varpi d/(e^2q_nn)
<1$. Real and imaginary parts give the complex case.
\end{proof}

The proof uses the condition only on $\mathcal A$ and only in $L^2(\mu)$;
the locality of the moves enters through the counting of chains, at speed
$e^2q_nn$ links per unit of the resampling time. The theorem gives the
lattice gap and the continuum step. On the torus a \emph{torus limit} at
$\beta$ is a state $\omega$ on the continuous gauge-invariant local functions
of $\Z^4$ with $\omega(O)=\lim_j\mu_{L_j}(O)$ along a sequence $L_j\to\infty$,
each $O$ evaluated on $\Lambda_{L_j}$ through a box of $\Z^4$ centred at the
origin once $L_j$ is large; by compactness of the marginals and a diagonal
sequence every sequence $L_j\to\infty$ has a subsequence along which such a
limit exists.

\begin{corollary}[the lattice gap]\label{cor:avggap}
Let $\mathcal L$ be an infinite set of even integers $L\ge2n+4$ and suppose
that $\mathrm{BP}(n,\varpi)$ holds for the Wilson measure of $\Lambda_L$ at
$\beta\ge0$ for every $L\in\mathcal L$. Then every torus limit $\omega$ along
$\mathcal L$ is invariant under translations and the hypercubic group and
reflection positive, and its transfer matrix has spectral gap at least
\[
m_n=\frac{\varpi}{e^2q_nn}\ge\frac{16\varpi}{625e^2n}.
\]
\end{corollary}

\begin{proof}
The measures $\mu_L$ are invariant under the translations and the
hypercubic group of $\Lambda_L$, and for $\beta\ge0$ and even $L$ they are
reflection positive for reflections in planes through sites and in planes
bisecting links~\cite{OSei78,Sei82}. Each of these properties is a set of
identities or inequalities for finitely many local functions, so it passes to
$\omega$, and Appendix~\ref{app:transfer} applies. Let $F$ be a continuous
gauge-invariant function of finitely many links at positive times. The
supports of $\vartheta(\bar F)$ and $\tau_tF$ are at distance $d$ with
$t-c_F\le d\le t+c_F$, $c_F$ depending only on $F$, and
Theorem~\ref{thm:avgdecay} on $\Lambda_L$, $L\in\mathcal L$ large, bounds $\lvert\Cov_{\mu_L}(\vartheta(\bar
F),\tau_tF)\rvert$ by $C_F(1+t)e^{-m_nt}$ with $C_F$ independent of $L$. The
limit gives $\lvert\omega(\vartheta(\bar F)\tau_tF)-\lvert\omega(F)
\rvert^2\rvert\le C_F(1+t)e^{-m_nt}$, using $\omega(\vartheta(\bar F))=
\overline{\omega(F)}$ and translation invariance. These $F$ are dense in the
gauge-invariant part of $L^2(\omega)$ on each support, so
Proposition~\ref{prop:gapdecay} with every $m<m_n$ places the spectrum of the
transfer matrix on $\Omega^\perp$ in $[0,e^{-m}]$, hence in $[0,e^{-m_n}]$.
\end{proof}

\begin{theorem}[the continuum step from the averaged condition]
\label{thm:avgtransfer}
Suppose that there are $\varpi>0$, $\ell>0$ and integers $n_k\ge2$ with
$n_ka_k\le\ell$ such that, for every $k$, $\mathrm{BP}(n_k,\varpi)$ holds for
the Wilson measure of $\Lambda_L$ at $\beta_k$ for all $L$ in an infinite
set $\mathcal L_k$ of even integers $L\ge2n_k+4$, and let $\omega_k$ be a
torus limit along $\mathcal L_k$. Then every continuum limit of
$(\omega_k,O_k)$ satisfies
\[
\sigma(H)\subset\{0\}\cup[m_*,\infty),\qquad m_*=\frac{16\varpi}{625e^2\ell},
\]
and $0$ is a simple eigenvalue. If the limit is nontrivial, $H$ has a mass
gap of at least $m_*$.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{thm:transfer} uses $D(n_k,\alpha)$ only through
the gap of $\mathbb T_k$ on $\Omega_k^\perp$. By Corollary~\ref{cor:avggap}
that gap is at least $16\varpi/(625e^2n_k)$, and for $t=\tau/a_k$,
$16\varpi t/(625e^2n_k)\ge m_*\tau$; the rest of that proof is unchanged.
\end{proof}

Proposition~\ref{prop:spatialflow}(iii) holds with
Theorem~\ref{thm:avgtransfer} in place of Theorem~\ref{thm:transfer}, by
the same proof. The averaged condition follows from its supremum form, posed
for the same measure without gauge fixing. On $\Lambda_L$ let
$C^0_{V,j}$ be defined as $C_{V,j}$ in Sec.~\ref{sec:bypass} with
$\gamma^0_V$ in place of $\gamma_V$ and the links of $E$ in place of the
active links, put $K^0_\nu=\sum_jC^0_{V_0,j}$, the sum over the links
$j\notin V_0$ of direction $\nu$, and let $D^0_L(n,\alpha)$ be the condition
$K^0_\nu\le\alpha n^4$ for $\nu=0,\dots,3$. The translations of
$\Lambda_L$ preserve $\mu$, so $C^0_{V_x,j+x}=C^0_{V_0,j}$.

\begin{proposition}\label{prop:avgsup}
On $\Lambda_L$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item if $D^0_L(n,\alpha)$ holds with $\alpha<1$, then
$\mathrm{BP}(n,1-\alpha)$ holds, for every real $f\in L^2(\mu)$;
\item for $\varphi\equiv1$, that is $\beta=0$, $\mathrm{BP}(n,1)$ holds for
every $n$ and every real $f\in L^2(\mu)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $d_E(U,U')=\sum_{e\in E}\delta(U_e,U'_e)$ and $\kappa_0=(1-\alpha)
n^4/L^4$. Let $U,U'$ differ only at a link $i$. Couple $\mathcal K(U,\cdot)$
and $\mathcal K(U',\cdot)$ by choosing the same $x$. If $i\in V_x$, the two
exteriors agree, the laws of the resampled cube coincide, and the identity
coupling gives distance $0$. If $i\notin V_x$, an optimal coupling of the two
cube laws for $d_{V_x}$ costs at most $C^0_{V_x,i}\delta(U_i,U'_i)$, and the
link $i$ adds $\delta(U_i,U'_i)$. The $x$ with $i\notin V_x$ number $L^4-n^4$,
and $\sum_{x:\,i\notin V_x}C^0_{V_x,i}=K^0_\nu$ for the direction $\nu$ of
$i$, so
\[
\begin{split}
W_1^{d_E}\bigl(\mathcal K(U,\cdot),\mathcal K(U',\cdot)\bigr)&\le\frac{L^4-
n^4+\alpha n^4}{L^4}\,\delta(U_i,U'_i)\\
&=(1-\kappa_0)\,\delta(U_i,U'_i).
\end{split}
\]
Changing the links of two arbitrary configurations one at a time and using
the triangle inequality for $W_1^{d_E}$ extends this to $(1-\kappa_0)d_E(U,
U')$. Hence a function $h$ with Lipschitz constant $\mathrm{Lip}(h)$ for
$d_E$ has $\mathrm{Lip}(\mathcal K^th)\le(1-\kappa_0)^t\mathrm{Lip}(h)$, and
since $d_E\le D\lvert E\rvert$,
\[
\begin{split}
\Var_\mu(\mathcal K^th)&=\tfrac12\iint\bigl(\mathcal K^th(U)-\mathcal
K^th(U')\bigr)^2d\mu\,d\mu\\
&\le\tfrac12(1-\kappa_0)^{2t}\mathrm{Lip}(h)^2D^2\lvert E\rvert^2 .
\end{split}
\]
Let $\nu_h$ be the spectral measure of the self-adjoint operator
$0\le\mathcal K\le I$ at $h-\mu(h)$. Then $\Var_\mu(\mathcal K^th)=\int
\lambda^{2t}d\nu_h$, and if $\nu_h((1-\kappa_0+\eta,1])>0$ for some $\eta>0$
this exceeds the bound for large $t$; so $\nu_h$ lives on $[0,1-\kappa_0]$.
Lipschitz functions are uniformly dense in $C(G^E)$ by the Stone--Weierstrass
theorem, hence dense in $L^2(\mu)$, so the spectral projection of $\mathcal K$
for $(1-\kappa_0,1]$ vanishes on the functions of mean zero, and
$\ip f{(I-\mathcal K)f}\ge\kappa_0\Var_\mu(f)$ for every $f$. Multiplying by
$L^4/n^4$ gives $\mathrm{BP}(n,1-\alpha)$.

(ii) For $\varphi\equiv1$, $\mu$ is the product of Haar measures. Write
$f=\sum_{S\subset E}f_S$ with $f_S$ depending only on the links of $S$ and
$\int f_S\,dU_e=0$ for $e\in S$; the $f_S$ are orthogonal, $\Var_\mu(f)=
\sum_{S\ne\emptyset}\lVert f_S\rVert^2$, and $\mathcal P_xf=\sum_{S\cap V_x=
\emptyset}f_S$. Hence
\[
\sum_x\mu\bigl((f-\mathcal P_xf)^2\bigr)=\sum_{S\ne\emptyset}\lVert f_S
\rVert^2\,\#\{x:S\cap V_x\ne\emptyset\}\ge n^4\Var_\mu(f),
\]
because a link of $S$ lies in $n^4$ cubes.
\end{proof}

Whether $D(n,\alpha)$ in the forest gauge implies $\mathrm{BP}$ is not
decided here: the forest gauge does not close on a torus, and on $\Z^4$ the
two conditions concern different specifications. The averaged condition
carries the full content of a gap, since by Theorem~\ref{thm:avgdecay} it
gives decay of every bounded gauge-invariant covariance at the rate
$\varpi/(e^2q_nn)$; like $D(n,\alpha)$, it fails in the Coulomb phase of the
abelian theory at every cube size.

\begin{corollary}\label{cor:avgcoulomb}
Let $G=\U(1)$ with the Villain weight, and let $\beta_0$ be as in
Proposition~\ref{prop:coulomb}. For $\beta>\beta_0$ there are no $n\ge2$ and
$\varpi>0$ such that $\mathrm{BP}(n,\varpi)$ holds for the measures with
free boundary of all boxes of side at least $2n$.
\end{corollary}

\begin{proof}
The field strength $\Psi_p$ of the proof of Proposition~\ref{prop:coulomb} is
a bounded gauge-invariant function of the four links of $p$, and its mean
vanishes under every box measure by the symmetry $U\mapsto\bar U$. If
$\mathrm{BP}(n,\varpi)$ held for all boxes, Theorem~\ref{thm:avgdecay} would
give $\lvert W_\Lambda(\Psi_p\Psi_{p'})\rvert\le C(1+d)e^{-\varpi d/(e^2q_nn)}$
for parallel plaquettes at distance $d$, with $C$ independent of $\Lambda$
and $p'$. The state of~\cite{FS82} is the limit of these measures (proof of
Proposition~\ref{prop:coulomb}), so $\sum_{p'}\lvert\omega(\Psi_p\Psi_{p'})
\rvert<\infty$, which contradicts~\cite[Sect.~2]{FS82} as in that proof.
\end{proof}

\begin{remark}[what the averaged condition settles and what it
leaves]\label{rem:avgstatus}
Proved: Theorem~\ref{thm:avgtransfer} gives a mass gap of at least
$16\varpi/(625e^2\ell)$ in every nontrivial continuum limit of torus limits
from the condition $\mathrm{BP}(n_k,\varpi)$ with $n_ka_k\le\ell$, a
spectral gap of the cube dynamics on gauge-invariant functions in
$L^2$ of the Wilson measure, uniform in the torus; the condition follows
from its supremum form $D^0_L(n,\alpha)$ with $\varpi=1-\alpha$, holds at
$\beta=0$ with $\varpi=1$ (Proposition~\ref{prop:avgsup}), holds on every
torus at strong coupling for every cube size past an explicit $n_0(\beta)$,
with $\varpi\to1$ as $n\to\infty$ (Corollary~\ref{cor:bpranges}), fails on
the torus of side $2n+4$ once $\beta\gg n^4\log\beta$, already on the
functions of nonzero centre charge (Theorem~\ref{thm:bpfixed},
Corollary~\ref{cor:bpcharged}), and fails in the Coulomb phase of the Villain
theory at every cube size (Corollary~\ref{cor:avgcoulomb}); the conclusion of
Theorem~\ref{thm:avgtransfer} follows from the weaker local form
$\mathrm{BP}_{\rm loc}$, which for $\SU(N)$ is implied by the condition on
the neutral sector (Theorem~\ref{thm:bplocal}). The obstructions of the forest gauge,
Propositions~\ref{prop:gaussforest}, \ref{prop:gaussevery}
and~\ref{prop:tetra}, Theorem~\ref{thm:cubeneeds} and
Corollary~\ref{cor:cubefails}, bound $K_c$ from below through Lipschitz
functions of the gauge-fixed links, transported by gauge transformations
of $\Z^4$, which in the Gaussian models are the flat fields $dh$; the
averaged condition
involves only gauge-invariant functions, on which every gauge
transformation acts trivially, so these proofs do not apply to it. Nor do
Theorem~\ref{thm:fixedobstruction} and Proposition~\ref{prop:hiddenbit},
which concern bounds uniform in the coarse field and arguments from rarity,
since the condition contains no supremum and no labels. Not proved: the
condition $\mathrm{BP}(n_k,\varpi)$ along the continuum tuning for any
non-abelian group, or outside the strong-coupling ranges of
Corollary~\ref{cor:bpranges}, and its local form $\mathrm{BP}_{\rm loc}$
along the tuning; the relation between $\mathrm{BP}$ and
$D(n,\alpha)$; and (E). Remark~\ref{rem:bpstatus} lists what
Sec.~\ref{ssec:bpstrong} proves about the dependence on $n$ and $\beta$. Corollary~\ref{cor:avgcoulomb}
shows that a proof of $\mathrm{BP}$ has to use the non-abelian structure of
$G$, as for (D). Neither the averaged condition nor the mass gap is proved
here.
\end{remark}

\subsection{The averaged condition at strong coupling and at fixed cube
size}\label{ssec:bpstrong}

This subsection proves $\mathrm{BP}(n,\varpi)$ on every torus, for every
cube size, in explicit ranges of the coupling, with $\varpi$ tending to
its value at $\beta=0$ as $n\to\infty$, and proves that at weak coupling
the condition fails on the torus of side $2n+4$ when $n$ is small compared
with $(\beta/\log\beta)^{1/4}$. The first statement comes from the supremum
form $D^0_L(n,\alpha)$ of Proposition~\ref{prop:avgsup}, which the
single-link coefficients of the ungauged measure control through a
Dobrushin--Shlosman estimate for one cube~\cite{DS85}. The second uses the
center of $\SU(N)$ and the holonomies of the torus, which the cube moves
can change only through the curvature of the configuration. Throughout,
$\Lambda=\Lambda_L$ with $L$ even, $\delta$ is a bi-invariant metric on $G$,
and $C^0_{V,j}$, $K^0_\nu$ are as in Proposition~\ref{prop:avgsup}. Two
distinct links are \emph{partners} if they lie in a common plaquette; for
$L\ge3$ every link has exactly eighteen partners, three in each of its six
plaquettes, and two links share at most one plaquette. Write $C^0_{ee'}=
C^0_{\{e\},e'}$ for the single-link coefficients; $C^0_{ee'}=0$ unless $e$
and $e'$ are partners.

\begin{lemma}\label{lem:bpblock}
Suppose that $C^0_{ee'}\le c$ for all partners $e,e'$, with $18c<1$. Then
for every finite $V\subset E$ and every link $j\notin V$,
\[
C^0_{V,j}\le\frac1{1-18c}\sum_{e\in V}C^0_{ej}.
\]
\end{lemma}

\begin{proof}
Let $U,U'$ differ only at $j$, and let $\gamma=\gamma^0_V(\cdot\mid U)$,
$\gamma'=\gamma^0_V(\cdot\mid U')$. Under $\gamma$ the conditional law of
$\sigma_e$, $e\in V$, given the other links of $V$ is $\gamma^0_e(\cdot\mid
\sigma,U_{E\setminus V})$, and likewise for $\gamma'$. The couplings of
$\gamma$ and $\gamma'$ form a weakly compact set on which $\Psi(\pi)=\sum_{e
\in V}\E_\pi\delta(\sigma_e,\sigma'_e)$ is continuous; let $\pi^*$ be a
minimiser and $\varrho(e)=\E_{\pi^*}\delta(\sigma_e,\sigma'_e)$. For $e\in V$
replace $(\sigma_e,\sigma'_e)$ by a sample of an optimal coupling of the two
single-link laws, chosen measurably~\cite[Cor.~5.22]{Vil09}; both marginals
are invariant, so the result is a coupling of $\gamma$ and $\gamma'$.
Changing the partners of $e$ one at a time bounds the new expected distance
at $e$ by $\sum_{k\in V}C^0_{ek}\varrho(k)+C^0_{ej}\delta(U_j,U'_j)$, and
minimality gives
\[
\varrho(e)\le\sum_{k\in V}C^0_{ek}\varrho(k)+C^0_{ej}\delta(U_j,U'_j).
\]
Sum over $e\in V$. Since $k$ has eighteen partners, $\sum_{e\in V}C^0_{ek}\le
18c$, so $(1-18c)\sum_e\varrho(e)\le\delta(U_j,U'_j)\sum_{e\in V}C^0_{ej}$,
and $W_1^{d_V}(\gamma,\gamma')\le\sum_e\varrho(e)$.
\end{proof}

\begin{lemma}\label{lem:bpcount}
Let $n\ge2$, $L\ge2n+4$ and let $j$ be a link of direction $\nu$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\sum_{x:\,j\notin V_x}\#\{e\in V_x:e\text{ a partner of }j\}=18n^3-
3n^2$.
\item The number $B_n$ of $x$ with $j\notin V_x$ such that $V_x$ contains
a partner of $j$ is $7n^3+3n^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $b$ be the base point of $j$. For each $\mu\ne\nu$ the plaquette at $b$
in the plane $\{\mu,\nu\}$ gives the partners $(b+e_\nu,\mu)$, $(b+e_\mu,
\nu)$, $(b,\mu)$, and the plaquette at $b-e_\mu$ gives $(b-e_\mu,\nu)$,
$(b-e_\mu,\mu)$, $(b-e_\mu+e_\nu,\mu)$, so the base points of the partners
are $b+\Delta$ with $\Delta\in\{e_\nu,e_\mu,0,-e_\mu,-e_\mu,e_\nu-e_\mu\}$.
A link with base point $b+\Delta$ lies in $V_x$ exactly when $z=b-x$
satisfies $z+\Delta\in Q=[0,n)^4$, and $j\in V_x$ exactly when $z\in Q$;
since $L\ge2n+4$ these conditions are read in $\Z^4$.

(i) Exchanging the sums, the left side is $\sum_\Delta\#\{z:z+\Delta\in Q,\
z\notin Q\}=\sum_\Delta(n^4-\lvert Q\cap(Q-\Delta)\rvert)$. This is $0$ for
$\Delta=0$, $n^4-n^3(n-1)=n^3$ for $\Delta=\pm e_\mu,e_\nu$, and $n^4-n^2
(n-1)^2=2n^3-n^2$ for $\Delta=e_\nu-e_\mu$. Each $\mu$ contributes $6n^3-n^2$.

(ii) The set of $z\notin Q$ with $z+\Delta\in Q$ for some $\Delta$ consists
of the layer $\{z_\nu=-1\}$ of $Q-e_\nu$, the layers $\{z_\mu=-1\}$ and
$\{z_\mu=n\}$ of $Q\mp e_\mu$, each with the other coordinates in $[0,n)$,
and the new points $\{z_\nu=-1,\ z_\mu=n\}$ of $Q+e_\mu-e_\nu$, with the two
remaining coordinates in $[0,n)$. These sets are disjoint, with
$n^3+3(2n^3+n^2)$ points.
\end{proof}

\begin{theorem}[the averaged condition from single links]\label{thm:bpstrong}
Let $n\ge2$ and $L\ge2n+4$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $C^0_{ee'}\le c$ for all partners, with $18c<1$, then
$K^0_\nu\le\alpha_n n^4$ for $\nu=0,\dots,3$, with
\[
\alpha_n=\frac{c\,(18n-3)}{(1-18c)\,n^2},
\]
and if $\alpha_n<1$, $\mathrm{BP}(n,1-\alpha_n)$ holds for every real
$f\in L^2(\mu)$.
\item For every $\beta$,
\[
K^0_\nu\le(7n^3+3n^2)\,\Xi_n,\qquad\Xi_n=\max_jC^0_{V_0,j}.
\]
The number $\Xi_n$ and the condition $D^0_L(n,\alpha)$ do not
depend on $L\ge2n+4$, and $\mathrm{BP}(n,1-(7n^{-1}+3n^{-2})\Xi_n)$ holds
whenever $(7n^3+3n^2)\Xi_n<n^4$.
\end{enumerate}
The number $\alpha_n$ decreases in $n$ and tends to $0$.
\end{theorem}

\begin{proof}
Fix a link $j$ of direction $\nu$. By translation invariance, $K^0_\nu=
\sum_{x:\,j\notin V_x}C^0_{V_x,j}$ (proof of Proposition~\ref{prop:avgsup}).

(i) By Lemma~\ref{lem:bpblock} and Lemma~\ref{lem:bpcount}(i),
\[
K^0_\nu\le\frac c{1-18c}\sum_{x:\,j\notin V_x}\#\{e\in V_x\text{ partner of
}j\}=\frac{c\,(18n^3-3n^2)}{1-18c}.
\]
This is $D^0_L(n,\alpha_n)$, and Proposition~\ref{prop:avgsup}(i) gives the
condition $\mathrm{BP}(n,1-\alpha_n)$. Finally $(18n-3)/n^2=18/n-3/n^2$
decreases for $n\ge1$.

(ii) $C^0_{V_x,j}$ vanishes unless $V_x$ contains a partner of $j$, which by
Lemma~\ref{lem:bpcount}(ii) happens for $B_n=7n^3+3n^2$ points $x$ with
$j\notin V_x$. The law $\gamma^0_{V_0}(\cdot\mid U)$ depends on $U$ only
through the links of $\partial V_0$, whose base points lie in
$[-1,n]^4$; for $L\ge2n+4$ the links of $V_0\cup\partial V_0$ and the
plaquettes that meet $V_0$ are those of $\Z^4$, and the links of $\partial
V_0$ take all values in $G^{\partial V_0}$. So every $C^0_{V_0,j}$, hence
$\Xi_n$ and $K^0_\nu$, is the same for all $L\ge2n+4$. The last claim is
Proposition~\ref{prop:avgsup}(i) with $\alpha=B_n\Xi_n/n^4$.
\end{proof}

Lemma~\ref{lem:bpblock} is Lemma~\ref{lem:cubesingle} for the ungauged
measure, where every link has eighteen partners instead of twelve. Part (ii)
of the theorem is the exact form of the count of
Remark~\ref{rem:cubeheuristic} for that measure: if one link moves the law
of a cube of side $n\ge3$ by a total amount at most $\Xi$ in Kantorovich
distance, $D^0_L(n,\alpha)$ holds once $n\ge8\Xi/\alpha$, since $7n^3+3n^2\le
8n^3$. The single-link coefficients are bounded as in
Secs.~\ref{sec:su2}--\ref{sec:su3}, and for a general group by curvature.

\begin{lemma}\label{lem:bponelink}
Let $G\subset\U(N)$ be closed and connected with semisimple Lie algebra,
$\delta$ the geodesic distance of $\ip XY=-\Tr(XY)$, and $6N\lvert\beta
\rvert<\kappa_G$. Then $C^0_{ee'}\le N\lvert\beta\rvert/(\kappa_G-6N
\lvert\beta\rvert)$ for all partners.
\end{lemma}

\begin{proof}
Given the other links, the law of $U_e$ is $\nu\propto e^{-V}dU$ with
$V(U)=-N\beta\sum_{p\ni e}\ReTr U_p$. Along $e^{tX}U$ the second
derivative of $\ReTr U_p$ is $\ReTr(Y^2W)$ with $\lvert Y\rvert=\lvert X
\rvert$, by~\eqref{eq:fp}, and $\lvert\Tr(Y^2W)\rvert\le\lvert Y\rvert^2$,
so $\Ric_G+\Hess V\ge K_1=\kappa_G-6N\lvert\beta\rvert>0$. The proof of
Lemma~\ref{lem:weighted} with one factor and $w\equiv1$ gives
$\Gamma(P_th)\le e^{-2K_1t}P_t\Gamma(h)$ for the Langevin semigroup of
$\nu$, and as in the proof of Lemma~\ref{lem:decayrate},
\[
\lvert\Cov_\nu(g,h)\rvert\le\int_0^\infty\lvert\nu(\Gamma(P_th,g))\rvert
\,dt\le\frac{\lVert\nabla g\rVert_\infty\lVert\nabla h\rVert_\infty}{K_1}.
\]
Move the partner $e'$ along a unit-speed geodesic $e^{sX}U_{e'}$, $0\le s
\le\delta(U_{e'},U'_{e'})$, and let $\nu_s\propto e^{-V_s}$. Then $\frac
d{ds}\nu_s(g)=-\Cov_{\nu_s}(g,\partial_sV_s)$; $\partial_sV_s$ comes from
the one plaquette $p$ that contains $e$ and $e'$, and its gradient in $U_e$
is $-N\beta$ times the mixed block $H^p_{ee'}(\cdot,X)$, of norm at most
one by Lemma~\ref{lem:mixed}. For smooth $g$ that are $1$-Lipschitz for
$\delta$ this gives $\lvert\nu_0(g)-\nu_\delta(g)\rvert\le N\lvert\beta
\rvert\delta/K_1$. Convolution with a probability measure on $G$ preserves
the Lipschitz constant of a function for a bi-invariant metric, so smooth
$1$-Lipschitz functions approximate every $1$-Lipschitz one uniformly, and
the Kantorovich--Rubinstein duality gives the bound.
\end{proof}

\begin{corollary}[explicit ranges]\label{cor:bpranges}
For every even $L\ge2n+4$, $\mathrm{BP}(n,1-\alpha_n)$ holds for every real
$f\in L^2(\mu)$ in the following cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $G=\SU(2)$, $\lvert\beta_W\rvert<\frac29$, with
\[
\alpha_n=\frac{\lvert\beta_W\rvert(18n-3)}{(4-18\lvert\beta_W\rvert)n^2},
\]
whenever $\lvert\beta_W\rvert<4n^2/(18n^2+18n-3)$; for $n=2$ this is
$\lvert\beta_W\rvert<\frac{16}{105}$.\footnote{With $c=\lvert\beta_W
\rvert/4$ the condition $18c<1$ of Theorem~\ref{thm:bpstrong} reads
$\lvert\beta_W\rvert<\frac29$, and $\alpha_n<1$ reads $\lvert\beta_W\rvert
(18n-3)<(4-18\lvert\beta_W\rvert)n^2$, that is, $\lvert\beta_W\rvert(18n^2+
18n-3)<4n^2$; at $n=2$ this is $105\lvert\beta_W\rvert<16$. As $n\to
\infty$ the threshold $4n^2/(18n^2+18n-3)$ increases to $\frac29$.} At $\lvert\beta_W\rvert\le\frac18$,
$\alpha_n\le\alpha_2\le0.59$ for every $n\ge2$; at $\lvert\beta_W\rvert\le
\frac15$, $\alpha_n\le0.982$ for every $n\ge9$.
\item $G=\SU(3)$ and $\beta_W\ge0$ with
\[
\zeta(\beta_W)=\frac{3r\sqrt{\epsilon(r)}}{\gamma(r)}<1,\qquad r=2\beta_W,
\]
where $\epsilon$ and $\gamma$ are as in Theorem~\ref{thm:su3}, with
\[
\alpha_n=\frac{\zeta(\beta_W)\,(18n-3)}{18\,(1-\zeta(\beta_W))\,n^2}.
\]
The function $\zeta$ is increasing, $\zeta(0.35)\le0.8584$, and for
$\beta_W\le0.35$ and $n\ge6$, $\alpha_n\le0.3368\,(18n-3)/n^2\le0.9824$.
\item $G\subset\U(N)$ closed and connected with semisimple Lie algebra,
$24N\lvert\beta\rvert<\kappa_G$, with
\[
\alpha_n=\frac{N\lvert\beta\rvert(18n-3)}{(\kappa_G-24N\lvert\beta\rvert)
n^2},
\]
whenever $N\lvert\beta\rvert<\kappa_Gn^2/(24n^2+18n-3)$.
\end{enumerate}
In each case, for fixed $\beta$ in the range, $\mathrm{BP}(n,\varpi)$ holds
with one $\varpi>0$ for all $n$ from some $n_0(\beta)$ on, uniformly in the
torus, and the best constant tends to $1$ as $n\to\infty$.
\end{corollary}

\begin{proof}
(i) As in the proof of Theorem~\ref{thm:su2}, without the gauge: the law of
$U_e$ is the von Mises--Fisher law $\nu_b$ with $b=4\beta\sum_{p\ni e}\bar
s_p$, a partner moved by $\delta$ in the chordal metric moves $b$ by
$4\lvert\beta\rvert\delta$, and Theorem~\ref{q-thm:quarter} gives $C^0_{ee'}
\le\lvert\beta\rvert=\lvert\beta_W\rvert/4$. Theorem~\ref{thm:bpstrong}(i)
applies with $c/(1-18c)=\lvert\beta_W\rvert/(4-18\lvert\beta_W\rvert)$.
At $\lvert\beta_W\rvert=\frac18$, $\alpha_2=\frac{33}{56}$; at $\lvert
\beta_W\rvert=\frac15$, $\alpha_n=(18n-3)/(2n^2)$ and $\alpha_9=\frac{159}
{162}$; $\alpha_n$ increases with $\lvert\beta_W\rvert$.

(ii) The six staples of a link are products of matrices of $\SU(3)$, so
$b\in rK$, and as in~\eqref{eq:alpha} and Lemma~\ref{lem:su3modulus},
$C^0_{ee'}\le N\beta\Lambda(r)\le c$ with $18c=3r\sqrt{\epsilon(r)}/\gamma
(r)$ in the Hilbert--Schmidt metric; $\zeta$ increases because $\epsilon$
is nondecreasing and $\gamma$ decreasing. By Lemma~\ref{lem:su3haar}(iii)
and the tail bound in the proof of Theorem~\ref{thm:su3}, at $r=0.7$ the
terms $m_nr^n/n!$, rounded up, are $1$, $0$, $0.1225$, $0.0142917$,
$0.0075032$, $0.0013131$, $0.000332$, $0.000059$ and $0.0000109$, with sum
at most $1.1460099$, and the tail is less than $4\cdot10^{-6}$; so
$Z_*(0.7)\le1.146014$, $e^{-0.14}\ge0.869342$, $\frac{5e^{-0.14}}{9Z_*(0.7)}
\ge0.421432$ and $\epsilon(0.7)\le0.578568<0.76064^2$. With $\gamma(0.7)=
\frac{1191}{640}$, $\zeta(0.35)\le2.1\cdot0.76064\cdot\frac{640}{1191}\le
0.8584$, and $\zeta/(18(1-\zeta))\le0.3368$; at $n=6$, $(18n-3)/n^2=
\frac{35}{12}$.

(iii) Lemma~\ref{lem:bponelink} gives $c=N\lvert\beta\rvert/(\kappa_G-6N
\lvert\beta\rvert)$, so $18c<1$ is $24N\lvert\beta\rvert<\kappa_G$ and
$c/(1-18c)=N\lvert\beta\rvert/(\kappa_G-24N\lvert\beta\rvert)$.

In each case $\alpha_n\to0$; Proposition~\ref{prop:bpscales}(ii) below bounds
the best constant by $1+2/n$.
\end{proof}

For $\SU(3)$, the condition $\zeta<1$ of (ii) holds up to $\beta_W\approx
0.391$ by a numerical evaluation that no statement uses, against
$\frac3{16}$ from (iii); for $\SU(2)$, (i) reaches
$\frac29$ against $\frac1{12}$. These ranges lie inside those of
Secs.~\ref{sec:su2}--\ref{sec:su3blocks}, where the forest gauge gives a
gap directly; what Corollary~\ref{cor:bpranges} adds is the averaged
condition itself, on every torus, for every $n$ past $n_0(\beta)$ and on
all of $L^2(\mu)$. The gap it gives through Corollary~\ref{cor:avggap} is of
order $1/n$ and is not used. The dependence on $n$ is constrained in general
as follows. Write $\varpi^*_n$ for the best constant in $\mathrm{BP}(n,
\cdot)$ on $\Lambda_L$, and $P_V$ for the conditional expectation given the
links outside $V$.

\begin{proposition}\label{prop:bpscales}
Let $L\ge2m+4$ and $2\le n\le m$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\mathrm{BP}(n,\varpi)$ holds, then so does $\mathrm{BP}(m,(n/m)^4
\varpi)$; that is, $n^4\varpi^*_n\le m^4\varpi^*_m$.
\item $\varpi^*_n\le1+2/n$.
\item Let $W_x$ be the cubes of side $m$. Suppose that $\mathrm{BP}(m,
\varpi)$ holds and that for every $x$, every real $f\in\mathcal A$ and
$\mu$-almost every $U$,
\[
\varpi_{\rm in}P_{W_x}\bigl((f-P_{W_x}f)^2\bigr)\le\frac1{n^4}\sum_{y:\,V_y
\subset W_x}P_{W_x}\bigl((f-P_{V_y}f)^2\bigr).
\]
Then $\mathrm{BP}(n,\varpi\varpi_{\rm in}(m/(m-n+1))^4)$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) If $V\subset W$, the $\sigma$-algebra of the links outside $W$ is
contained in that of the links outside $V$, so $P_W=P_WP_V$ and
$\lVert f-P_Wf\rVert^2=\lVert f-P_Vf\rVert^2+\lVert P_Vf-P_Wf\rVert^2$. The
cube $V_y$ of side $n$ lies in $W_x$ exactly when $y-x\in[0,m-n]^4$, so
for each $x$, $\mu((f-P_{W_x}f)^2)$ is at least the mean of $\mu((f-P_{V_y}
f)^2)$ over these $(m-n+1)^4$ points $y$, and each $y$ occurs for
$(m-n+1)^4$ points $x$. Summing, $\sum_x\mu((f-P_{W_x}f)^2)\ge\sum_y\mu((f-
P_{V_y}f)^2)$.

(ii) Let $f=\ReTr U_p$ for a plaquette $p$ at $y$ in the plane $\{\mu,\nu
\}$; $\Var_\mu(f)>0$. As in the proof of Theorem~\ref{thm:avgdecay},
$\mu((f-\mathcal P_xf)^2)\le\Var_\mu(f)$, with equality to zero unless $V_x$
contains a link of $p$, that is, unless $x\in b-[0,n)^4$ for a base point
$b\in\{y,y+e_\mu,y+e_\nu\}$. By inclusion and exclusion these $x$ number
$3n^4-2n^3(n-1)-n^2(n-1)^2+n^2(n-1)^2=n^4+2n^3$.

(iii) Integrating the hypothesis, $\varpi_{\rm in}\mu((f-P_{W_x}f)^2)\le n^{-4}
\sum_{y:\,V_y\subset W_x}\mu((f-P_{V_y}f)^2)$. Sum over $x$, use
$\mathrm{BP}(m,\varpi)$ and count each $y$ $(m-n+1)^4$ times:
$\varpi\varpi_{\rm in}\Var_\mu(f)\le(m-n+1)^4m^{-4}n^{-4}\sum_y\mu((f-
P_{V_y}f)^2)$.
\end{proof}

Part (iii) is the two-scale argument for block dynamics~\cite{Mar99}; it
transfers the condition from larger cubes to smaller ones, given a gap of
the small-cube dynamics inside each large cube uniform in its exterior.
Part (i) transfers it upwards only with the loss $(n/m)^4$, which, through
Theorem~\ref{thm:avgdecay}, gives the rate $\varpi n^4/(e^2q_mm^5)$ and
nothing in physical units. So $\mathrm{BP}$ at one cube size implies no
useful bound at larger sizes by itself.

The remaining results concern $G=\SU(N)$, $N\ge2$, with center element
$z=e^{2\pi i/N}I$, and use the holonomies of the torus. For a site $y$ let
$P_y$ be the ordered product of the $L$ links $(y+te_0,0)$, $0\le t<L$, the
Polyakov loop of direction $0$ through $y$, and $A=P_0$, $B$ the analogous
product of the links $(te_1,1)$; $A$ and $B$ are based at the site $0$, so
the traces $F_{ab}=\Tr(A^aB^b)$ are gauge invariant. For $c,d\in\Z$ the
map $Z_{c,d}$ that multiplies the links $(y,0)$ with $y_0=0$ by $z^c$ and the
links $(y,1)$ with $y_1=0$ by $z^d$ preserves $\mu$: a plaquette that contains
one of these links contains a second one of the same direction with the
same base coordinate, entering with the opposite orientation, and $z$ is
central. It maps $P_y$ to $z^cP_y$, $A$ to $z^cA$, $B$ to $z^dB$ and
$F_{ab}$ to $z^{ac+bd}F_{ab}$.

\begin{lemma}\label{lem:bpstokes}
Let $R=[0,a]\times[0,b]$ be a rectangle of $\Z^2$ and $\phi$ a map of its
sites into $\Lambda_L$ that sends unit steps in the two directions to links
in two directions $\mu\ne\nu$ and is injective on plaquettes. The holonomy of
the boundary of $R$, traversed counterclockwise from $(0,0)$, is an ordered
product $\prod_kg_kU_{p_k}^{\pm1}g_k^{-1}$ over the $ab$ plaquettes of
$\phi(R)$, with $g_k\in G$. For every unitarily invariant norm it is within
$\sum_{p\in\phi(R)}\lVert U_p-I\rVert$ of $I$.
\end{lemma}

\begin{proof}
Holonomy is multiplicative under concatenation of paths and does not change
when a step followed by its reverse is removed. Let $\ell_j$ be the
boundary of $[0,a]\times[0,j]$ from $(0,0)$. After cancellation,
$\ell_{j-1}^{-1}\ell_j$ is the left edge from $(0,0)$ to $(0,j-1)$, the
boundary of the row $[0,a]\times[j-1,j]$ from $(0,j-1)$, and the left edge
back; so $\mathrm{Hol}(\ell_b)$ is an ordered product of conjugates of the
row holonomies. The same argument along a row writes the holonomy of its
boundary as an ordered product of conjugates of the holonomies of the
boundaries of its plaquettes, each a conjugate of $U_p$ or $U_p^*$. For
unitary $X,Y$, $\lVert XY-I\rVert\le\lVert X-I\rVert+\lVert Y-I\rVert$ and
$\lVert gXg^{-1}-I\rVert=\lVert X-I\rVert$.
\end{proof}

\begin{lemma}\label{lem:bpcommute}
For $A,B\in\SU(N)$ put
\[
M(A,B)=\sum_{(a,b)\in I_N}\lvert\Tr(A^aB^b)\rvert^2,
\]
where $I_N=\{0,\dots,N-1\}^2\setminus\{(0,0)\}$. There are constants $c_N>0$
and $\eta_N>0$ such that $M(A,B)\ge c_N$ whenever $\lVert ABA^{-1}B^{-1}-I
\rVert_{\rm HS}\le\eta_N$. For $N=2$ one may take $\eta_2=1$ and
$c_2=0.64$.
\end{lemma}

\begin{proof}
Let $A,B$ commute and suppose $M(A,B)=0$. Diagonalise them together, with
eigenvalues $\alpha_k,\beta_k$. The power sums of the $\alpha_k$ of orders
$1,\dots,N-1$ vanish, so by Newton's identities the characteristic
polynomial of $A$ is $x^N+(-1)^N\det A$, and $\alpha_k=\lambda\omega^k$ after
reordering, with $\omega=e^{2\pi i/N}$; likewise $\beta_k=\lambda'\omega^{
\tau(k)}$ for a permutation $\tau$ of $\Z/N\Z$. Then $\Tr(A^aB^b)=\lambda^a
\lambda'^b\sum_k\omega^{ak+b\tau(k)}$ is a multiple of the Fourier
coefficient at $(a,b)$ of the indicator of the graph of $\tau$ in $(\Z/N\Z)^2$.
All coefficients except the one at $0$ vanish, so the indicator is
constant, which is impossible for a set of $N$ points among $N^2$. Hence
$M>0$ on the compact set of commuting pairs. If no $\eta_N,c_N$ existed,
there would be pairs with $\lVert ABA^{-1}B^{-1}-I\rVert\to0$ and $M\to0$,
and a limit point would be a commuting pair with $M=0$.

For $N=2$ put $x=\Tr A$, $y=\Tr B$, $w=\Tr AB$, real numbers in $[-2,2]$. By
the Cayley--Hamilton theorem, $A^{-1}=x-A$, $B^{-1}=y-B$, $\Tr(AB^2)=yw-x$,
$\Tr(A^2B)=xw-y$ and $\Tr(ABAB)=w^2-2$, so
\[
\Tr(ABA^{-1}B^{-1})=x^2+y^2+w^2-xyw-2 .
\]
Since $\lvert\Tr(C-I)\rvert\le\sqrt2\lVert C-I\rVert_{\rm HS}$, the
commutator bound gives $x^2+y^2+w^2-xyw\ge4-\sqrt2$, and with $m=\max(\lvert
x\rvert,\lvert y\rvert,\lvert w\rvert)$, $3m^2+m^3\ge4-\sqrt2>2.432=3(0.8)^2+
0.8^3$. So $m>0.8$ and $M=x^2+y^2+w^2>0.64$.
\end{proof}

\begin{lemma}\label{lem:bpflat}
Let $G=\SU(N)$ and $\beta\ge1$. There is $A_N$ such that $\mu(N-\ReTr U_p)\le
A_N(1+\log\beta)/\beta$ for every plaquette and every $L$; for $N=2$,
$\mu(2-\Tr U_p)\le(\log\beta+6.11)/\beta$.
\end{lemma}

\begin{proof}
Put
\[
H=\sum_p(N-\ReTr U_p)\ge0,\qquad\phi(t)=\log\int e^{-NtH}dU .
\]
Then $\mu$ has density proportional to $e^{-N\beta H}$, $\phi'(\beta)=-N\mu
(H)$, $\phi$ is convex and $\phi\le0$. Convexity gives $\phi(\beta/2)\ge\phi(\beta)-\frac
\beta2\phi'(\beta)$, hence $\mu(H)\le\frac2{N\beta}\log(1/e^{\phi(\beta)})$.
Let $\delta$ be the geodesic distance of $-\Tr(XY)$. If every link lies
within $r$ of $I$, then $\delta(U_p,I)\le4r$ by bi-invariance, and $N-
\ReTr U\le\frac12\delta(U,I)^2$, so $H\le8r^2\lvert P\rvert$. With $v(r)$ the
Haar measure of the ball of radius $r$ about $I$, $\lvert E\rvert=4L^4$ and
$\lvert P\rvert=6L^4$,
\[
\mu(N-\ReTr U_p)=\frac{\mu(H)}{6L^4}\le\frac2{N\beta}\Bigl(\tfrac23\log
\tfrac1{v(r)}+8N\beta r^2\Bigr),
\]
the plaquettes being equivalent under the symmetries of $\Lambda_L$. Haar
measure has a smooth positive density in exponential coordinates, so $v(r)
\ge v_Nr^{N^2-1}$ for $r\le1$; $r^2=1/(N\beta)$ gives the first claim. For
$\SU(2)$, $U=\cos\theta+u\sin\theta$ in quaternions has $\delta(U,I)=\sqrt2
\theta$ and the law of $\theta$ has density $\frac2\pi\sin^2\theta$, so
$v(\sqrt2s)\ge\frac2\pi\cdot\frac4{\pi^2}\cdot\frac{s^3}3=\frac{8s^3}{3\pi^3}$
for $s\le\frac\pi2$. With $r=\sqrt2s$ and $s^2=1/(32\beta)$ the bracket
times $\frac1\beta$ is at most $\frac1{6\beta}(6\log(32\beta)+6+4\log
\frac{3\pi^3}8)\le(\log\beta+6.11)/\beta$.
\end{proof}

\begin{theorem}[the averaged condition at fixed cube size]\label{thm:bpfixed}
Let $G=\SU(N)$, $N\ge2$, $\beta\ge0$ and $n\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\mathrm{BP}(n,\varpi)$ holds on $\Lambda_L$, then
\[
\frac1{L^3}\sum_{y:\,y_0=0}\mu\bigl(\Tr P_0\,\overline{\Tr P_y}\bigr)\le
\frac{2N^2n^2}{\varpi L^2}.
\]
\item Let $N=2$ and $\beta\ge1$. If $\mathrm{BP}(n,\varpi)$ holds on
$\Lambda_{2n+4}$, then
\[
\varpi\le\frac{38400\,n^4(\log\beta+6.11)}\beta .
\]
\item There is $C_N$ such that for $\beta\ge1$, $\mathrm{BP}(n,\varpi)$ on
$\Lambda_{2n+4}$ implies $\varpi\le C_Nn^4(1+\log\beta)/\beta$.
\end{enumerate}
In particular, along any sequence $(\beta_k,n_k)$ with $n_k^4(1+\log
\beta_k)/\beta_k\to0$, no $\varpi>0$ satisfies $\mathrm{BP}(n_k,\varpi)$
uniformly in the torus.
\end{theorem}

\begin{proof}
(i) Let $g_y=\ReTr P_y$ and $f=L^{-3}\sum_{y:\,y_0=0}g_y$. By the symmetry
$Z_{1,0}$, $\mu(f)=0$. The loop $P_y$ meets $V_x$ only if
$(y_1,y_2,y_3)$ lies in the projection of $x+[0,n)^4$, which holds for
$n^3$ loops, and $\lVert g_y-\mathcal P_xg_y\rVert_2\le\lVert g_y\rVert_2\le
N$. So $\lVert f-\mathcal P_xf\rVert_2\le Nn^3/L^3$ for each of the $L^4$
points $x$, the right side of $\mathrm{BP}(n,\varpi)$ is at most $N^2n^2/L^2$,
and $\mu(f^2)\le N^2n^2/(\varpi L^2)$. The same holds for the imaginary
parts, and $\mu(\lvert L^{-3}\sum_y\Tr P_y\rvert^2)$ is the left side, by
translation invariance.

(ii), (iii) Let $L=2n+4\le4n$, $\varepsilon=\mu(\lVert U_p-I\rVert_{\rm HS}^2)=
2\mu(N-\ReTr U_p)$, the same for every plaquette, and let $f$ be the real or
the imaginary part of some $F_{ab}$, $(a,b)\in I_N$. Pick $(c,d)$ with $ac+bd
\not\equiv0$ modulo $N$; the symmetry $Z_{c,d}$ gives $\mu(F_{ab})=0$.

\emph{The right side of $\mathrm{BP}$.} If $V_x$ meets neither $A$ nor $B$,
$\mathcal P_xf=f$. Otherwise the coordinate $x_2$ satisfies $0\in x_2+[0,n)$
modulo $L$, and one of $s=x_2-1$, $s=x_2+n$, read in $(-L/2,L/2]$, has $\lvert
s\rvert\le n$ and $s\notin x_2+[0,n)$. The loops $A'$, $B'$ of directions
$0$, $1$ through $y'=se_2$ avoid $V_x$, so $F'_{ab}=\Tr(A'^aB'^b)$ depends
only on the links outside $V_x$, and $\lVert f-\mathcal P_xf\rVert_2\le
\lVert F_{ab}-F'_{ab}\rVert_2$. Let $\Gamma$ be the holonomy of the straight
path from $0$ to $y'$. Lemma~\ref{lem:bpstokes}, for the rectangle $[0,L]
\times[0,s]$ mapped onto the plane $\{0,2\}$ through $0$, whose boundary is
$A$, the path to $y'$, $A'$ reversed and the path back, gives $A=H_0\Gamma
A'\Gamma^{-1}$ with $\lVert H_0-I\rVert_{\rm op}\le S_0$, the sum of
$\lVert U_p-I\rVert_{\rm op}$ over the $L\lvert s\rvert$ plaquettes of the
strip; likewise $B=H_1\Gamma B'\Gamma^{-1}$ with the strip in the plane $\{1,
2\}$. Telescoping, $\lvert F_{ab}-F'_{ab}\rvert\le N(a\lVert H_0-I\rVert_{
\rm op}+b\lVert H_1-I\rVert_{\rm op})\le N(N-1)(S_0+S_1)$, and by the
Cauchy--Schwarz inequality over the at most $2Ln$ plaquettes of the two
strips, $\mu((S_0+S_1)^2)\le(2Ln)^2\varepsilon$. At most $2Ln^3$ points $x$
have $V_x$ meeting $A\cup B$, so
\[
\frac1{n^4}\sum_x\mu\bigl((f-\mathcal P_xf)^2\bigr)\le8N^2(N-1)^2L^3n\,
\varepsilon .
\]

\emph{The variance.} Lemma~\ref{lem:bpstokes} for the square $[0,L]^2$
mapped onto the plane $\{0,1\}$ through $0$, whose boundary reads $A$, $B$,
$A^{-1}$, $B^{-1}$, gives $\lVert ABA^{-1}B^{-1}-I\rVert_{\rm HS}\le\sum_p
\lVert U_p-I\rVert_{\rm HS}$ over $L^2$ plaquettes, so this commutator
exceeds $\eta_N$ with probability at most $L^2\sqrt\varepsilon/\eta_N$. By
Lemma~\ref{lem:bpcommute}, $\sum_{(a,b)\in I_N}\mu(\lvert F_{ab}\rvert^2)\ge
c_N(1-L^2\sqrt\varepsilon/\eta_N)$. As $\mu(F_{ab})=0$, some $f$ of the
form above has $\Var_\mu(f)\ge c_N(1-L^2\sqrt\varepsilon/\eta_N)/(2(N^2-1))$.
For $N=2$ the traces are real, and some $F_{ab}$ has variance at least
$0.64(1-L^2\sqrt\varepsilon)/3$.

\emph{Conclusion.} If $L^2\sqrt\varepsilon\le\eta_N/2$, $\mathrm{BP}(n,\varpi)$
gives $\varpi\le2048(N^2-1)N^2(N-1)^2n^4\varepsilon/c_N$, and for $N=2$,
$\varpi\le300\,L^3n\varepsilon\le19200\,n^4\varepsilon$. In the other case
$\eta_N^2<4L^4\varepsilon\le1024n^4\varepsilon$, and since $\varpi\le2$ by Proposition~\ref{prop:bpscales}(ii), $\varpi\le(2048/
\eta_N^2)n^4\varepsilon$, which for $N=2$ is again at most $19200\,n^4
\varepsilon$. Lemma~\ref{lem:bpflat} bounds $\varepsilon$ by $2(\log\beta+
6.11)/\beta$ for $N=2$ and by $2A_N(1+\log\beta)/\beta$ in general.
\end{proof}

\begin{corollary}[the response of a cube at weak coupling]\label{cor:bpresponse}
Let $G=\SU(2)$, $\beta\ge1$ and $n\ge2$, and put $X_n(\beta)=38400\,n^4(\log
\beta+6.11)/\beta$. Then
\[
\Xi_n\ge\frac{n^4}{7n^3+3n^2}\bigl(1-X_n(\beta)\bigr),
\]
and $D^0_L(n,\alpha)$ for one $L\ge2n+4$, hence for all, implies $1-\alpha
\le X_n(\beta)$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:bpstrong}(ii), $D^0_L(n,\alpha)$ does not depend on $L$
and holds with $\alpha=(7n^3+3n^2)\Xi_n/n^4$. If $\alpha<1$,
Proposition~\ref{prop:avgsup}(i) gives $\mathrm{BP}(n,1-\alpha)$ on
$\Lambda_{2n+4}$, and Theorem~\ref{thm:bpfixed}(ii) gives $1-\alpha\le
X_n(\beta)$; if $\alpha\ge1$ the bound on $\Xi_n$ holds trivially.
\end{proof}

So for $2\le n\le(\beta/(76800(\log\beta+6.11)))^{1/4}$ one link outside
the cube moves its law by at least $n/17$ in total, in the supremum over
exteriors: the response grows linearly with the cube, the behaviour that
Remark~\ref{rem:cubeheuristic} assigns to cubes smaller than the
correlation length.

Fig.~\ref{fig:bpranges} places the two results of this subsection in the
plane of the coupling and the cube side.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpranges.png}
\caption{The averaged condition at strong coupling and at fixed cube size.
(a)~The bound $\log_{10}\bigl(38400\,n^4(\log\beta+6.11)/\beta\bigr)$ of
Theorem~\ref{thm:bpfixed}(ii) for $\SU(2)$ over the cube side $n$ and
$\log_{10}\beta$; where it lies below the plane $\varpi=1$ (red),
$\mathrm{BP}(n,1)$ fails on $\Lambda_{2n+4}$, and the black curve is the
crossing. (b)~For $\SU(2)$ in the variables $\beta_W=4\beta$ and $n$: the
range $\lvert\beta_W\rvert<\frac29$ of Corollary~\ref{cor:bpranges}, where
$\mathrm{BP}(n,\varpi)$ holds on every torus for all $n\ge n_0(\beta_W)$
(green); the region where Theorem~\ref{thm:bpfixed}(ii) excludes
$\mathrm{BP}(n,\frac12)$ on $\Lambda_{2n+4}$ (red); and the continuum
tuning $n\propto e^{3\pi^2\beta_W/11}$ at fixed physical cube size
(dashed, schematic, the power prefactor omitted), which runs through the
region where neither result applies.}
\label{fig:bpranges}
\end{figure*}

\begin{remark}[what is proved about the averaged condition]\label{rem:bpstatus}
Proved: $\mathrm{BP}(n,1-\alpha_n)$ on every torus and on all of $L^2(\mu)$
for $\SU(2)$ with $\lvert\beta_W\rvert<\frac29$, for $\SU(3)$ with $\zeta(
\beta_W)<1$ (in particular $\beta_W\le0.35$, $n\ge6$, $\varpi\ge0.0176$),
and for every compact connected group with semisimple Lie algebra with
$24N\lvert\beta\rvert<\kappa_G$, for all $n$ with $\alpha_n<1$, where
$\alpha_n=O(1/n)$ is explicit (Corollary~\ref{cor:bpranges}); the
supremum form $D^0$ is independent of the torus and follows from a bound
$\Xi_n<n/(7+3/n)$ on the total response of a cube to one link
(Theorem~\ref{thm:bpstrong}); the best constant satisfies $n^4\varpi^*_n
\le m^4\varpi^*_m$ and $\varpi^*_n\le1+2/n$, and it passes from large
cubes to small ones given a uniform inner gap
(Proposition~\ref{prop:bpscales}). For $\SU(N)$ the condition forces the
spatially averaged Polyakov correlator to be $O(n^2/L^2)$, and on the
torus $\Lambda_{2n+4}$ it fails once $\beta\gg n^4\log\beta$; for $\SU(2)$,
$\varpi\le38400\,n^4(\log\beta+6.11)/\beta$, and the cube response
$\Xi_n$ is at least of order $n$ in that regime
(Theorem~\ref{thm:bpfixed}, Corollary~\ref{cor:bpresponse}). Hence
$\mathrm{BP}(n_k,\varpi)$ uniform in the torus requires $n_k^4\ge\varpi
\beta_k/(C_N(1+\log\beta_k))$ for $\beta_k\ge1$; the continuum tuning, with
$n_k$ of order $\ell/a_k$ and $\beta_k$ of order $\log(1/a_k)$, meets this
requirement, and the obstruction
comes from tori of side $2n+4$, which Theorem~\ref{thm:avgtransfer} does
not need, since it uses an infinite set of $L$. Not proved:
$\mathrm{BP}(n_k,\varpi)$ along the continuum tuning for any non-abelian
group, or at any coupling outside the ranges above; a transfer from small
cubes to large ones without the loss $(n/m)^4$; an obstruction on large
tori at weak coupling. Sec.~\ref{ssec:bpweak} shows that the obstruction on
$\Lambda_{2n+4}$ lies in the centre-charged part of $\mathcal A$, that the
continuum step needs only the local form $\mathrm{BP}_{\rm loc}$, and that
the comparison of cube sizes loses exactly $(n/m)^4$
(Remark~\ref{rem:bpweakstatus}); Sec.~\ref{ssec:bpneutral} reduces the
failure of the neutral part on $\Lambda_{2n+4}$ to a lower bound on the law
of the Polyakov loop (Theorem~\ref{thm:bpneutral}).
\end{remark}

\subsection{The averaged condition at weak coupling: centre sectors and
local slow modes}\label{ssec:bpweak}

The condition $\mathrm{BP}(n_k,\varpi)$ along the continuum tuning is the
spectral gap that Theorem~\ref{thm:avgtransfer} needs, and it is not proved
here. This subsection separates the part of the condition that the continuum
step uses from the part that Theorem~\ref{thm:bpfixed} obstructs, and it
records what each available route to the condition gives. Three facts
organise it. For $\SU(N)$ the cube moves commute with the centre twists of
the torus, so the condition splits into centre sectors; the test functions of
Theorem~\ref{thm:bpfixed} are charged, and every local gauge-invariant
function is neutral. The proof of Theorem~\ref{thm:avgdecay} uses the
condition only through the spectral measures of local functions, so a local
form of it suffices for the continuum step. Functions of a bounded set of
links satisfy a Poincar\'e inequality for the cube chain uniformly in the
torus, so the slow functions that the condition excludes are spread over
growing sets of links.

The setting is that of Sec.~\ref{ssec:averaged} on the torus $\Lambda_L$,
$L\ge2n+4$ even, with $\mathcal K=L^{-4}\sum_x\mathcal P_x$. Put
\[
\mathcal E_n(f)=\frac1{n^4}\sum_{x\in X}\mu\bigl(\lvert f-\mathcal P_xf
\rvert^2\bigr),\qquad f\in L^2(\mu),
\]
so that $\ip f{(I-\mathcal K)f}=n^4L^{-4}\mathcal E_n(f)$, and
$\mathrm{BP}(n,\varpi)$ reads $\varpi\Var_\mu(f)\le\mathcal E_n(f)$ for real
$f\in\mathcal A$; here $\Var_\mu(f)=\mu(\lvert f-\mu(f)\rvert^2)$. Let
$\mathcal A_\C$ be the space of complex gauge-invariant functions in
$L^2(\mu)$. For $G=\SU(N)$, $N\ge2$, put $\omega=e^{2\pi i/N}$ and $z=\omega
I$. For a direction $\nu$ and $t\in\Z/L\Z$ let $Z^\nu_t$ be the map that
multiplies every link $(y,\nu)$ with $y_\nu=t$ by $z$ and fixes the other
links; the maps $Z_{c,d}$ of Sec.~\ref{ssec:bpstrong} are $(Z^0_0)^c
(Z^1_0)^d$.

\begin{proposition}[centre sectors]\label{prop:bpcentre}
Let $G=\SU(N)$, $N\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Each $Z^\nu_t$ preserves $\mu$, maps $\mathcal A_\C$ onto itself, and
satisfies $(\mathcal P_xf)\circ Z^\nu_t=\mathcal P_x(f\circ Z^\nu_t)$ for
every $x$ and every $f\in L^2(\mu)$.
\item For $f\in\mathcal A_\C$ the function $f\circ Z^\nu_t$ does not depend
on $t$; write $f\circ Z^\nu$ for it.
\item For $r\in(\Z/N\Z)^4$ let $\mathcal A_r=\{f\in\mathcal A_\C:f\circ Z^\nu
=\omega^{r_\nu}f,\ \nu=0,\dots,3\}$. Then $\mathcal A_\C$ is the orthogonal
sum of the $\mathcal A_r$, each $\mathcal A_r$ is invariant under every
$\mathcal P_x$, the constants lie in $\mathcal A_0$, and complex conjugation
maps $\mathcal A_r$ onto $\mathcal A_{-r}$.
\item If $f\in\mathcal A_\C$ depends only on the links with base points in a
box $b+[0,s)^4$ with $s\le L-1$, then $f\in\mathcal A_0$.
\item $\mathrm{BP}(n,\varpi)$ holds if and only if $\varpi\Var_\mu(f)\le
\mathcal E_n(f)$ for every $r$ and every $f\in\mathcal A_r$; for $r\ne0$ and
$f\in\mathcal A_r$, $\mu(f)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) A plaquette that contains a link $(y,\nu)$ with $y_\nu=t$ lies in a plane
$\{\nu,\nu'\}$ and contains exactly one other link of direction $\nu$, with
the same $\nu$-coordinate and the opposite orientation; a plaquette in a
plane without $\nu$ contains no link of direction $\nu$. Since $z$ is
central, $Z^\nu_t$ leaves every $U_p$ unchanged, and it preserves Haar
measure, so it preserves $\mu$. Since $z$ is central, it also commutes with
every gauge transformation, so it maps $\mathcal A_\C$ into itself, and onto
it, as $(Z^\nu_t)^N$ is the identity. Write $Z^\nu_t$ as $Z_V\times Z'$ on
$G^{V_x}\times G^{E\setminus V_x}$. The density of $\gamma^0_{V_x}(\cdot\mid
U)$ at $\sigma$ is proportional to the product of $\varphi$ over the
plaquettes meeting $V_x$ of the configuration equal to $\sigma$ on $V_x$
and to $U$ elsewhere, and $Z^\nu_t$ leaves these plaquettes unchanged; with
the invariance of Haar measure under $Z_V$, the law $\gamma^0_{V_x}(\cdot
\mid Z^\nu_tU)$ is the image of $\gamma^0_{V_x}(\cdot\mid U)$ under $Z_V$.
Hence
\[
\begin{split}
\mathcal P_x(f\circ Z^\nu_t)(U)&=\int f(Z_V\sigma,Z'U_{E\setminus V_x})\,
\gamma^0_{V_x}(d\sigma\mid U)\\
&=(\mathcal P_xf)(Z^\nu_tU).
\end{split}
\]

(ii) Let $g$ be the gauge transformation equal to $z^{-1}$ at the sites $y$
with $y_\nu=t+1$ and to $I$ elsewhere. It multiplies the links $(y,\nu)$
with $y_\nu=t$ by $z$ and those with $y_\nu=t+1$ by $z^{-1}$, and it fixes
every other link, because $z$ is central and the two ends of a link of
direction $\nu'\ne\nu$ have the same $\nu$-coordinate. Hence $Z^\nu_t$ is
$Z^\nu_{t+1}$ followed by $g$, and $f\circ Z^\nu_t=f\circ Z^\nu_{t+1}$ for
gauge-invariant $f$.

(iii) By (i) and (ii) the maps $f\mapsto f\circ Z^\nu$ are unitary on
$\mathcal A_\C$, commute with one another and have order $N$. So the
operators $\Pi_rf=N^{-4}\sum_j\omega^{-r\cdot j}f\circ(Z^0)^{j_0}\cdots
(Z^3)^{j_3}$, $j\in(\Z/N\Z)^4$, are orthogonal projections onto the
$\mathcal A_r$ with $\sum_r\Pi_r=I$ and $\Pi_r\Pi_{r'}=0$ for $r\ne r'$, and
by (i) they commute with every $\mathcal P_x$. Constants are fixed by every
$Z^\nu$, and $\bar f\circ Z^\nu=\overline{f\circ Z^\nu}$.

(iv) The residue $t=b_\nu-1$ is not among $b_\nu,\dots,b_\nu+s-1$ modulo
$L$, since $s\le L-1$. So $Z^\nu_t$ fixes every link on which $f$ depends,
and $f\circ Z^\nu=f\circ Z^\nu_t=f$ for each $\nu$.

(v) Let $f\in\mathcal A_\C$ and $f_r=\Pi_rf$. Since $\Pi_r$ commutes with
$\mathcal P_x$ and with the projection onto the constants, and the
$\mathcal A_r$ are orthogonal, $\Var_\mu(f)$ and $\mathcal E_n(f)$ are the
sums over $r$ of $\Var_\mu(f_r)$ and $\mathcal E_n(f_r)$. Since $\mathcal
P_x$ maps real functions to real functions, both are also the sums of their
values at $\operatorname{Re}f$ and $\operatorname{Im}f$. So the inequality
for real $f\in\mathcal A$, the inequality for all $f\in\mathcal A_\C$ and the
inequality on every $\mathcal A_r$ are equivalent. For $r\ne0$, $\mu(f)=\ip
1f=0$, since $1\in\mathcal A_0$.
\end{proof}

A local gauge-invariant function, such as a Wilson loop of a contractible
loop or a function of the plaquettes of a box, is therefore neutral, while
the trace of a Polyakov loop of direction $\nu$ lies in $\mathcal A_r$ with
$r=e_\nu$, since the loop crosses each slice $\{y_\nu=t\}$ once.\footnote{The
twists $Z^\nu_t$ are the lattice form of the centre symmetry of the pure
gauge theory on a torus. They change no plaquette, so they are invisible
to the action, and the trace of a Polyakov loop, which they multiply by
$\omega$, is the order parameter of the deconfinement transition at
finite temperature; by Proposition~\ref{prop:bpcentre}(v) its mean is zero
on every torus.} The
continuum step needs the condition only on neutral functions, and only
through local ones. Call $f\in L^2(\mu)$ \emph{local} if it depends only on
the links with base points in some box of side at most $L/2$.

\begin{definition}\label{def:bploc}
Let $G$, $\varphi$ and $\Lambda_L$ be as in Sec.~\ref{ssec:averaged}, $n\ge2$
and $\varpi>0$, and put $\epsilon=\varpi n^4/L^4$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\mathrm{BP}_{\rm loc}(n,\varpi)$: for every local real $f\in\mathcal
A$ and every integer $t\ge0$,
\[
\bigl\lVert\mathcal K^t\bigl(f-\mu(f)\bigr)\bigr\rVert_2\le(1-\epsilon)^t
\bigl\lVert f-\mu(f)\bigr\rVert_2 .
\]
\item For $G=\SU(N)$, $\mathrm{BP}_0(n,\varpi)$: $\varpi\Var_\mu(f)\le
\mathcal E_n(f)$ for every real $f\in\mathcal A_0$.
\end{enumerate}
\end{definition}

For a self-adjoint $0\le\mathcal K\le I$ and $g\in L^2(\mu)$ with spectral
measure $\nu_g$, $\lVert\mathcal K^tg\rVert_2^2=\int\lambda^{2t}d\nu_g$; so
the inequality of (a) for all $t$ says that $\nu_g$ is carried by $[0,1-
\epsilon]$ for $g=f-\mu(f)$, the spectral gap of the cube chain on the cyclic
subspace of each local function. Condition (a) involves no function of
links spread over the torus.\footnote{The distinction is the one between
a spectral gap of the whole generator and a gap on the cyclic subspaces of
the observables that are measured. Only the latter enters a bound on
their correlations, and a lower bound on the Rayleigh quotient of a
function does not give it; Appendix~\ref{app:cyclic} proves both
statements in the generality of a self-adjoint contraction.}

\begin{theorem}[the local form of the averaged condition]\label{thm:bplocal}
Let $G$, $\varphi$ and $\Lambda_L$ be as in Sec.~\ref{ssec:averaged}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\mathrm{BP}(n,\varpi)$ implies $\mathrm{BP}_{\rm loc}(n,\varpi)$; for
$G=\SU(N)$, $\mathrm{BP}(n,\varpi)$ implies $\mathrm{BP}_0(n,\varpi)$, which
implies $\mathrm{BP}_{\rm loc}(n,\varpi)$.
\item If $\mathrm{BP}_{\rm loc}(n,\varpi)$ holds on $\Lambda_L$, then
$\varpi\le4$, and both bounds of Theorem~\ref{thm:avgdecay} hold for bounded
$f,g\in\mathcal A$ with $f$ local.
\item Corollary~\ref{cor:avggap} and Theorem~\ref{thm:avgtransfer} hold with
$\mathrm{BP}_{\rm loc}(n,\varpi)$, respectively $\mathrm{BP}_{\rm loc}(n_k,
\varpi)$, in place of $\mathrm{BP}$; so does the form of
Proposition~\ref{prop:spatialflow}\textup{(iii)} stated after
Theorem~\ref{thm:avgtransfer}.
\item If $\mathrm{BP}_{\rm loc}(n,\varpi)$ holds, then every local real
$f\in\mathcal A$ and every real $h\in\mathcal A$ satisfy
\[
\Cov_\mu(f,h)^2\le\Var_\mu(f)\,\frac{\mathcal E_n(h)}{\varpi}.
\]
If it fails, there are a local real $f\in\mathcal A$ and a real $h\in
\mathcal A$ with $\mathcal E_n(h)<\varpi\Var_\mu(h)$ and $\Cov_\mu(f,h)=
\Var_\mu(h)>0$; for $G=\SU(N)$, $h\in\mathcal A_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $\mathcal B$ be $\mathcal A$, or $\mathcal A_0$ for $G=\SU(N)$, and
$\mathcal B^0$ its functions of mean zero. Every $\mathcal P_x$ maps
$\mathcal A$ into itself (Sec.~\ref{ssec:averaged}) and $\mathcal A_0$ into
itself (Proposition~\ref{prop:bpcentre}(iii)), and $\mu(\mathcal P_xg)=
\mu(g)$; so $\mathcal K$ maps $\mathcal B^0$ into itself, and there it is self-adjoint with
$0\le\mathcal K\le I$. If the inequality of $\mathrm{BP}(n,\varpi)$ holds on
the real functions of $\mathcal B$, then $\ip g{(I-\mathcal K)g}\ge
\epsilon\lVert g\rVert_2^2$ on $\mathcal B^0$, the spectrum of $\mathcal K$
on $\mathcal B^0$ lies in $[0,1-\epsilon]$, and $\lVert\mathcal K^tg
\rVert_2\le(1-\epsilon)^t\lVert g\rVert_2$ for $g\in\mathcal B^0$. A local
real $f\in\mathcal A$ lies in $\mathcal A_0$ by
Proposition~\ref{prop:bpcentre}(iv), since $L/2\le L-1$, so $g=f-\mu(f)\in
\mathcal B^0$ in both cases.

(ii) Let $f=\ReTr U_p$ for a plaquette $p$, a local function with $\Var_\mu
(f)>0$, and $g=f-\mu(f)$. By $\mathrm{BP}_{\rm loc}(n,\varpi)$ with $t=1$,
$\ip g{\mathcal Kg}\le\lVert g\rVert_2\lVert\mathcal Kg\rVert_2\le(1-
\epsilon)\lVert g\rVert_2^2$, so $\ip g{(I-\mathcal K)g}\ge\epsilon\lVert g
\rVert_2^2$. As in the proof of Theorem~\ref{thm:avgdecay}, $\ip g{(I-
\mathcal K)g}=L^{-4}\sum_x\mu((g-\mathcal P_xg)^2)\le4n^4L^{-4}\lVert g
\rVert_2^2$. Hence $\varpi\le4$. The proof of Theorem~\ref{thm:avgdecay}
uses $\mathrm{BP}(n,\varpi)$ in two places only: for the bound $\varpi\le4$,
just obtained, and in its spectral part, for $\lVert\mathcal K^T(f-\mu(f))
\rVert_2\le e^{-\epsilon T}\lVert f-\mu(f)\rVert_2$, which
$\mathrm{BP}_{\rm loc}(n,\varpi)$ gives for local real $f$. The real and
imaginary parts of a local function are local.

(iii) In the proof of Corollary~\ref{cor:avggap},
Theorem~\ref{thm:avgdecay} is applied on $\Lambda_L$, $L\in\mathcal L$
large, to $\vartheta(\bar F)$ and $\tau_tF$, which depend on links with base
points in a box whose side depends on $F$ and $t$ only, hence are local once
$L$ is large; (ii) applies. Theorem~\ref{thm:avgtransfer} and the form of
Proposition~\ref{prop:spatialflow}(iii) use the condition only through
Corollary~\ref{cor:avggap}.

(iv) Let $E$ be the spectral projection of $\mathcal K$ on $L^2(\mu)$ for
the interval $(1-\epsilon,1]$, $f$ local, real and in $\mathcal A$, and $g=
f-\mu(f)$. Under $\mathrm{BP}_{\rm loc}(n,\varpi)$, $\int\lambda^{2t}d\nu_g\le
(1-\epsilon)^{2t}\nu_g([0,1])$ for all $t$, so $\nu_g((1-\epsilon+\eta,1])=0$
for every $\eta>0$, and $Eg=0$. On the range of $I-E$, $I-\mathcal K\ge
\epsilon$, so for real $h\in\mathcal A$,
\[
\begin{split}
\Cov_\mu(f,h)^2&=\ip g{(I-E)h}^2\\
&\le\lVert g\rVert_2^2\,\frac{\ip{(I-E)h}{(I-\mathcal K)(I-E)h}}\epsilon\\
&\le\lVert g\rVert_2^2\,\frac{\ip h{(I-\mathcal K)h}}\epsilon\\
&=\Var_\mu(f)\,\frac{\mathcal E_n(h)}{\varpi}.
\end{split}
\]
If $\mathrm{BP}_{\rm loc}(n,\varpi)$ fails, some local real $f\in\mathcal A$
has $\nu_g((1-\epsilon,1])>0$ for $g=f-\mu(f)$; put $h=Eg$. Spectral
projections of $\mathcal K$ are strong limits of polynomials in $\mathcal K$,
so $h$ is real and lies in $\mathcal A$, and in $\mathcal A_0$ for $G=
\SU(N)$, since $g$ does. As $\mathcal K1=1$, $E1=1$ and $\mu(h)=\ip{E1}g=0$;
then $\Var_\mu(h)=\lVert Eg\rVert_2^2=\ip g{Eg}=\Cov_\mu(f,h)>0$, and since
$\nu_h$ is carried by $(1-\epsilon,1]$, $\ip h{(I-\mathcal K)h}=\int(1-
\lambda)\,d\nu_h<\epsilon\lVert h\rVert_2^2$, that is, $\mathcal E_n(h)<
\varpi\Var_\mu(h)$.
\end{proof}

Fig.~\ref{fig:bpsectors} shows the sectors and the spectral picture
behind Theorem~\ref{thm:bplocal}.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpsectors.png}
\caption{Centre sectors and the local form of the averaged condition.
(a)~A three-dimensional section of the torus with the slices $\{y_0=t\}$.
The twist $Z^0_t$ multiplies the links that cross one slice by the central
element $z$ (gold) and leaves every plaquette unchanged; a Polyakov loop
of direction $0$ crosses every slice once and is charged, while a
gauge-invariant function of a box that misses one slice is neutral
(Proposition~\ref{prop:bpcentre}). (b)~Spectral measures of the cube chain
$\mathcal K$, schematic: under $\mathrm{BP}_{\rm loc}$ the measure of a
local function puts no mass on $(1-\epsilon,1]$ (green), while a charged
function may carry mass there (red), as the test functions of
Theorem~\ref{thm:bpfixed} do at weak coupling (Theorem~\ref{thm:bplocal},
Corollary~\ref{cor:bpcharged}).}
\label{fig:bpsectors}
\end{figure*}

By (iv), under $\mathrm{BP}_{\rm loc}$ the functions on which the cube
chain is slow are nearly orthogonal to every local gauge-invariant function,
with the defect of orthogonality bounded by their Dirichlet form, and a
failure of $\mathrm{BP}_{\rm loc}$ produces a slow function correlated with a
local one. Slow functions orthogonal to all local ones, and for
$\SU(N)$ slow functions in the charged sectors, do not affect the continuum
step. The Villain obstruction persists for the local form: the proof of
Corollary~\ref{cor:avgcoulomb} uses the condition only through
Theorem~\ref{thm:avgdecay} for the functions $\Psi_p$, and through the bound
$\varpi\le4$, which holds with $\Psi_p$ in place of $\ReTr U_p$, a
nonconstant function of the four links of $p$. So for the Villain theory at
$\beta>\beta_0$ there are no $n$ and $\varpi>0$ such that
$\lVert\mathcal K^t(\Psi_p-\mu(\Psi_p))\rVert_2\le(1-\varpi n^4/\lvert X
\rvert)^t\lVert\Psi_p-\mu(\Psi_p)\rVert_2$ for all $t$, all plaquettes and
the measures with free boundary of all boxes of side at least $2n$. The
local form, like the full one, has to use the non-abelian structure of $G$.

For $\SU(N)$ the obstruction of Sec.~\ref{ssec:bpstrong} lies in the charged
sectors. Let $\mathcal C$ be the set of real $f\in\mathcal A$ with
$\Pi_0f=0$, in the notation of the proof of
Proposition~\ref{prop:bpcentre}(iii); it is orthogonal to $\mathcal A_0$ and
preserved by every $\mathcal P_x$.

\begin{corollary}[the fixed-size obstruction is charged]\label{cor:bpcharged}
Let $G=\SU(N)$, $N\ge2$. Theorem~\ref{thm:bpfixed} holds, with the same
constants in \textup{(i)} and \textup{(ii)} and with another constant $C_N$
in \textup{(iii)}, when the inequality of $\mathrm{BP}(n,\varpi)$ is assumed
only for $f\in\mathcal C$. Its hypotheses and conclusions concern only the
restriction of the condition to $\mathcal C$; neither $\mathrm{BP}_0(n,
\varpi)$ nor $\mathrm{BP}_{\rm loc}(n,\varpi)$ enters it.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{thm:bpfixed}(i) the condition is applied to
$L^{-3}\sum_y\ReTr P_y$ and to the corresponding imaginary part. The trace of
$P_y$ lies in $\mathcal A_{e_0}$ and its conjugate in $\mathcal A_{-e_0}$,
and $\pm e_0\ne0$ in $(\Z/N\Z)^4$, so both functions lie in $\mathcal C$. In
the proof of (ii) and (iii), $F_{ab}=\Tr(A^aB^b)$ lies in $\mathcal A_r$ with
$r=(a,b,0,0)\ne0$ for $(a,b)\in I_N$, so the real and imaginary parts of
$F_{ab}$ lie in $\mathcal C$. The only other use of the condition is the
bound $\varpi\le2$ from Proposition~\ref{prop:bpscales}(ii), whose test
function is neutral. In its place take $f_*=\ReTr P_0\in\mathcal C$, a
nonconstant continuous function, so $\Var_\mu(f_*)>0$. $\mathcal P_xf_*=f_*$
unless $V_x$ meets the loop $P_0$, which happens for at most $Ln^3$ points
$x$, and $\mu((f_*-\mathcal P_xf_*)^2)\le\Var_\mu(f_*)$; so $\varpi\le L/n
\le4$ on $\Lambda_{2n+4}$. In the case $\eta_N^2<4L^4\varepsilon\le1024n^4
\varepsilon$ of that proof this gives $\varpi\le(4096/\eta_N^2)n^4
\varepsilon$, which for $N=2$ is at most $19200\,n^4\varepsilon$, so the
constant $38400$ of (ii) is unchanged. $\mathcal C$ is orthogonal to
$\mathcal A_0$, which contains every local function of $\mathcal A$.
\end{proof}

Corollary~\ref{cor:bpcharged} constrains every argument that proves the
condition through a contraction of the cube chain on gauge orbits. On $G^E$ let $d(U,U')=\min_g
d_E(U,gU')$, the minimum over gauge transformations $g$, with $d_E$ as in the
proof of Proposition~\ref{prop:avgsup}; since gauge transformations act by
isometries of $d_E$, $d$ is a pseudometric, constant on pairs of gauge
orbits. Write $W_1^d$ for the Kantorovich distance of $d$. By gauge covariance,
$\mathcal K(gU',\cdot)$ is the image of $\mathcal K(U',\cdot)$ under $g$, so
a contraction of $W_1^{d_E}$ by a factor $1-\kappa$, as in the proof of
Proposition~\ref{prop:avgsup}(i), gives one of $W_1^d$ by the same factor.

\begin{corollary}[couplings on gauge orbits]\label{cor:bpcoupling}
Let $G=\SU(2)$, $\beta\ge1$, $n\ge2$ and $L=2n+4$. If there is $\kappa>0$
with
\[
W_1^d\bigl(\mathcal K(U,\cdot),\mathcal K(U',\cdot)\bigr)\le(1-\kappa)\,
d(U,U')
\]
for all configurations $U,U'$ of $\Lambda_L$, then
\[
\kappa\le\frac{38400\,n^8(\log\beta+6.11)}{L^4\beta}.
\]
\end{corollary}

\begin{proof}
Let $h$ be gauge invariant and Lipschitz for $d$ with constant $\mathrm{Lip}
(h)$. For a coupling of $\mathcal K(U,\cdot)$ and $\mathcal K(U',\cdot)$
with expected distance $W_1^d$, $\lvert\mathcal Kh(U)-\mathcal Kh(U')\rvert
\le\mathrm{Lip}(h)W_1^d$, so $\mathcal Kh$ is Lipschitz with constant $(1-
\kappa)\mathrm{Lip}(h)$, and it is gauge invariant. As in the proof of
Proposition~\ref{prop:avgsup}(i), with $d\le D\lvert E\rvert$, the spectral
measure of $\mathcal K$ at $h-\mu(h)$ is carried by $[0,1-\kappa]$. Such $h$
are dense in $\mathcal A$: averaging over the compact gauge group is the
orthogonal projection of $L^2(\mu)$ onto $\mathcal A$ and maps continuous
functions to continuous ones, so the continuous functions of $\mathcal A$
are dense in it; a continuous gauge-invariant $f$ is uniformly continuous
for $d$, since $d(U,U')$ small gives $g$ with $d_E(U,gU')$ small and $f(gU')
=f(U')$; and $f_k(U)=\inf_V(f(V)+k\,d(U,V))$ is gauge invariant, Lipschitz
for $d$ with constant $k$, and converges to $f$ uniformly. So the spectral
projection of $\mathcal K$ for $(1-\kappa,1]$ vanishes on the functions of
$\mathcal A$ of mean zero, $\ip f{(I-\mathcal K)f}\ge\kappa\Var_\mu(f)$ on
$\mathcal A$, and $\mathrm{BP}(n,\kappa L^4/n^4)$ holds on $\Lambda_{2n+4}$.
Theorem~\ref{thm:bpfixed}(ii) gives the bound.
\end{proof}

The proof uses only that $d$-Lipschitz functions are dense in the charged
part $\mathcal C$. If $d$ is replaced by its minimum over the centre twists
as well, $d'(U,U')=\min d_E(U,gZU')$ over gauge transformations $g$ and
products $Z$ of the maps $Z^\nu_t$, the $d'$-Lipschitz functions are neutral,
and the same argument, with the average over the gauge group and the
group generated by the $Z^\nu_t$, gives $\mathrm{BP}_0(n,\kappa L^4/n^4)$,
which Theorem~\ref{thm:bpfixed} does not constrain. A coupling argument for
the cube chain at weak coupling and small $n$ therefore has to contract a
pseudometric that does not see the centre twists. Since $n^8/(2n+4)^4\ge
n^4/256$, the bound of Corollary~\ref{cor:bpcoupling} is at least
$150\,n^4(\log\beta+6.11)/\beta$, which exceeds one once $n^4\ge\beta/150$;
along the tuning, where $n_k^4$ grows faster than every power of $\beta_k$,
the corollary does not exclude such couplings.

The remaining results hold for every $G$ and $\varphi$ of
Sec.~\ref{ssec:averaged}, on tori and on boxes. Put $\omega_\varphi=\log(
\max\varphi/\min\varphi)$, so that $\omega_\varphi\le2N^2\lvert\beta\rvert$
for the Wilson weight, and for a finite set $S$ of links let $P_S$ be the set
of plaquettes of $P$ that contain a link of $S$; $\lvert P_S\rvert\le6
\lvert S\rvert$.

\begin{proposition}[no local slow modes]\label{prop:bpnoloc}
Let $S\subset E$ be finite and let $f\in L^2(\mu)$ be real and depend only on
the links of $S$. Then
\[
\Var_\mu(f)\le e^{5\omega_\varphi\lvert P_S\rvert}\,\mathcal E_n(f).
\]
In particular, if $\mathcal E_n(f)\le\varpi\Var_\mu(f)$ with $0<\varpi<1$ and
$\Var_\mu(f)>0$, then $\lvert P_S\rvert\ge\log(1/\varpi)/(5\omega_\varphi)$;
for the Wilson weight, $\lvert S\rvert\ge\log(1/\varpi)/(60N^2\lvert\beta
\rvert)$.
\end{proposition}

\begin{proof}
For a finite $W\subset E$ write $H_W$ for the normalised Haar measure on
$G^W$ and $\rho_W(\cdot\mid U)$ for the density of $\gamma^0_W(\cdot\mid U)$
with respect to $H_W$. It is proportional to a product of $\lvert P_W\rvert$
values of $\varphi$, so the ratio of two of its values is at most $e^{
\omega_\varphi\lvert P_W\rvert}$, and as its integral is one,
$e^{-\omega_\varphi\lvert P_W\rvert}\le\rho_W\le e^{\omega_\varphi\lvert
P_W\rvert}$. Put $a=\omega_\varphi\lvert P_S\rvert$, and write $P_W$ also for
the conditional expectation given the links outside $W$; then $P_{V_x}=
\mathcal P_x$.

\emph{Step 1.} Let $\nu_S$ be the law of $U_S$ under $\mu$. Its density with
respect to $H_S$ is the mean of $\rho_S(\cdot\mid U)$ over $U$, so it lies in
$[e^{-a},e^a]$, and $r_U=\rho_S(\cdot\mid U)/(d\nu_S/dH_S)\ge e^{-2a}$. Let
$g=f-\mu(f)$, a function on $G^S$ with $\nu_S(g)=0$. Then $P_Sg(U)=\int g\,
r_U\,d\nu_S=\int g\,(r_U-e^{-2a})\,d\nu_S$, and the Cauchy--Schwarz
inequality for the positive measure $(r_U-e^{-2a})\,d\nu_S$ of mass
$1-e^{-2a}$ gives
\[
(P_Sg)^2(U)\le(1-e^{-2a})\int g^2r_U\,d\nu_S=(1-e^{-2a})P_S(g^2)(U).
\]
Integrating, $\mu((P_Sg)^2)\le(1-e^{-2a})\mu(g^2)$, and since $P_S$ is an
orthogonal projection, $\mu((f-P_Sf)^2)=\mu(g^2)-\mu((P_Sg)^2)\ge e^{-2a}
\Var_\mu(f)$.

\emph{Step 2.} $\mu((f-P_Sf)^2)$ is the mean over $U$ of the variance of $f$
under $\gamma^0_S(\cdot\mid U)$, which is at most $\int(f-H_S(f))^2\rho_S\,
dH_S\le e^a\Var_{H_S}(f)$. So $\Var_\mu(f)\le e^{3a}\Var_{H_S}(f)$.

\emph{Step 3.} For $W\subset S$ let $v_W$ be the variance of $f$ in the
links of $W$ under $H_W$, the links of $S\setminus W$ fixed, a function of
these links. With the decomposition $f=\sum_{T\subset S}f_T$ of the proof of
Proposition~\ref{prop:avgsup}(ii) for $H_S$, $H_S(v_W)=\sum_{T\cap W\ne
\emptyset}\lVert f_T\rVert^2$, and since every link lies in exactly $n^4$ of
the sets $V_x$,
\[
\sum_{x\in X}H_S(v_{S\cap V_x})=\sum_T\lVert f_T\rVert^2\,\#\{x:T\cap V_x
\ne\emptyset\}\ge n^4\Var_{H_S}(f).
\]

\emph{Step 4.} Let $W=S\cap V_x\ne\emptyset$. Since $d\nu_S/dH_S\ge e^{-a}$
and $v_W\ge0$, $H_S(v_W)\le e^a\nu_S(v_W)=e^a\mu(v_W)$. For every configuration $U$,
$v_W\le\int(f-c)^2dH_W$ with $c$ the mean of $f$ under $\gamma^0_W(\cdot
\mid U)$, and $dH_W/d\gamma^0_W\le e^{\omega_\varphi\lvert P_W\rvert}\le
e^a$, so $v_W$ is at most $e^a$ times the variance of $f$ under
$\gamma^0_W(\cdot\mid U)$. Hence $\mu(v_W)\le e^a\mu((f-P_Wf)^2)\le e^a\mu
((f-\mathcal P_xf)^2)$, the last step because the links outside $V_x$ are
among those outside $W$.

Steps 3 and 4 give $\Var_{H_S}(f)\le n^{-4}e^{2a}\sum_x\mu((f-\mathcal P_xf)^2
)=e^{2a}\mathcal E_n(f)$, and with Step 2, $\Var_\mu(f)\le e^{5a}\mathcal
E_n(f)$. For the Wilson weight, $5\omega_\varphi\lvert P_S\rvert\le60N^2
\lvert\beta\rvert\lvert S\rvert$.
\end{proof}

So a sequence of functions with $\mathcal E_n(f_j)/\Var_\mu(f_j)\to0$, on
tori of growing side at fixed $n$ and $\beta$, depends on growing sets of
links,\footnote{The exponent $5\omega_\varphi\lvert P_S\rvert$ is the cost
of comparing the conditional laws of the links of $S$ with Haar measure,
in the manner of the perturbation lemma of Holley and
Stroock~\cite{HS87}; it depends on $S$ through the plaquettes that touch
it, and not on the torus. At fixed $\beta$ it forces
$\lvert S\rvert\to\infty$ as $\varpi\to0$, linearly in $\log(1/\varpi)$.} and no subsequence converges to a function of finitely many links.
This does not give $\mathrm{BP}_{\rm loc}$: Proposition~\ref{prop:bpnoloc}
bounds the Rayleigh quotient of a local function, which is the mean of
$1-\lambda$ under its spectral measure, while $\mathrm{BP}_{\rm loc}$ asks
that this measure put no mass near $\lambda=1$; by
Theorem~\ref{thm:bplocal}(iv) a failure of it produces a slow function
correlated with a local one.

The transfer of the condition between cube sizes is limited in the
same way. Write $W_x$ for the cubes of side $m$ and $\mathcal E_m$ for the
corresponding form; the proof of Proposition~\ref{prop:bpscales}(i) shows
$\mathcal E_m\ge(n/m)^4\mathcal E_n$ on $L^2(\mu)$.

\begin{proposition}\label{prop:bpsharp}
Let $\varphi\equiv1$, $2\le n\le m$, $R\ge2$, and let $L$ be even with
$L\ge\max(R+m,2m+4)$. There is a real $f\in\mathcal A$ with $\Var_\mu(f)=1$
and
\[
\mathcal E_m(f)\le\Bigl(\frac nm\Bigr)^4\Bigl(\frac{R+m}{R-1}\Bigr)^4
\mathcal E_n(f).
\]
So no inequality $\mathcal E_m\ge c\,\mathcal E_n$ on $\mathcal A$ with $c>
(n/m)^4$ holds on all tori, although $\mathrm{BP}(n,1)$ and $\mathrm{BP}(m,1)$
both hold for this measure.
\end{proposition}

\begin{proof}
Since $G$ is compact and nontrivial, it has a nontrivial irreducible unitary
representation, whose character has Haar mean zero; its real or imaginary
part, normalised, is a real class function $h$ with $\int h\,dU=0$ and
$\int h^2dU=1$. Let $Q$ be the set of plaquettes of the plane $\{0,1\}$ with
base point $y\in[0,R)^4$ and $y_0$, $y_1$ even. The plaquette at $y$ has the
links $(y,0)$, $(y+e_0,1)$, $(y+e_1,0)$, $(y,1)$. A link $(w,0)$ of such a
plaquette determines $y$, which is $w$ or $w-e_1$ according to the parity
of $w_1$, and a link $(w,1)$ determines it through the parity of $w_0$; so
two plaquettes of $Q$ share no link. Put $f=\prod_{p\in Q}h(U_p)$, a gauge-invariant
function. For one plaquette, integrating $h(U_p)$ over any one of its four
links gives $\int h\,dU=0$, by the invariance of Haar measure under
translation and inversion; so in the decomposition of the proof of
Proposition~\ref{prop:avgsup}(ii), $h(U_p)$ has the single term $T=p$, and
since the plaquettes of $Q$ involve disjoint links, $f=f_T$ with $T$ the
union of their links, and $\lVert f\rVert_2=1=\Var_\mu(f)$. That proof gives
$k^4\mathcal E_k(f)=N_k$, the number of $x$ with $V_x\cap T\ne\emptyset$ for
cubes of side $k$, $k=n,m$.

The base points of the links of $T$ lie in $[0,R]^4$, so $N_k\le(R+k)^4$,
as $R+k\le L$. If $x\in[0,R-2]^4$, the cube of side $k\ge2$ at $x$ contains
the four points $x+ae_0+be_1$, $a,b\in\{0,1\}$, of $[0,R)^4$, one of which
has even coordinates $0$ and $1$ and is the base point of a plaquette of
$Q$; so $N_k\ge(R-1)^4$. Hence $\mathcal E_m(f)/\mathcal E_n(f)=(n/m)^4
N_m/N_n\le(n/m)^4((R+m)/(R-1))^4$. The last claim is
Proposition~\ref{prop:avgsup}(ii) and $R\to\infty$.
\end{proof}

At $\beta=0$ the gaps at the two sizes are both at least one, while the
Dirichlet forms differ by the factor $(n/m)^4$ on functions spread over
large boxes. An upward transfer without that loss has to use more than the
comparison of the forms, for instance an orthogonal decomposition such as
that of Proposition~\ref{prop:avgsup}(ii), which is specific to product
measures.

\begin{remark}[the routes to the averaged condition at weak
coupling]\label{rem:bproutes}
The results above settle how far the following routes go.

\emph{Constructions.} A test function bounds the best constant from above.
A lower bound needs a Poincar\'e inequality, and
Proposition~\ref{prop:bpnoloc} gives one for every function of a fixed
finite set $S$ of links, uniformly in the torus, with constant
$e^{-5\omega_\varphi\lvert P_S\rvert}$. A Lyapunov argument derives a
Poincar\'e inequality from a local one on a set of configurations and a
drift towards that set; for the cube chain on $\Lambda_L$ the set consists
of configurations of all $4L^4$ links, a small-field set for instance, and
the local inequality it needs is one for the restriction of $\mu$ to that
set, for functions of all links, which Proposition~\ref{prop:bpnoloc} does
not give. A coupling that contracts $d_E$ or the pseudometric $d$ on gauge
orbits gives the condition on $\mathcal A$ on every torus to which it
applies, and Corollaries~\ref{cor:bpresponse} and~\ref{cor:bpcoupling}
bound its rate on $\Lambda_{2n+4}$ for $\SU(2)$; a coupling that contracts a
pseudometric blind to the centre twists gives $\mathrm{BP}_0$, which
suffices by Theorem~\ref{thm:bplocal} and is open. The comparison with the
cube chain of larger cubes reduces to the inner gap of
Proposition~\ref{prop:bpscales}(iii); that proof works sector by sector, so
it gives $\mathrm{BP}_0(n,\cdot)$ from $\mathrm{BP}_0(m,\cdot)$ and the
inner inequality for $f\in\mathcal A_0$. The comparison with the cube chain
of the same size for another measure $\mu'$ through the density
$d\mu/d\mu'$ costs the exponential of the oscillation of its logarithm, a
sum of $6L^4$ plaquette terms; a bound uniform in the torus has to localise
the comparison, which leads back to the inner gap. The comparison of
Dirichlet forms between cube sizes loses exactly $(n/m)^4$
(Proposition~\ref{prop:bpsharp}).

\emph{Forced blow-up.} If $\mathrm{BP}_{\rm loc}(n_k,\varpi)$ fails for every
$\varpi>0$ along the tuning, Theorem~\ref{thm:bplocal}(iv) gives local
functions $f_k$ and slow functions $h_k$, in $\mathcal A_0$ for $\SU(N)$,
with $\Cov_\mu(f_k,h_k)=\Var_\mu(h_k)$ and $\mathcal E_{n_k}(h_k)/\Var_\mu(
h_k)\to0$, and Proposition~\ref{prop:bpnoloc} gives $60N^2\beta_k\lvert
S\rvert\ge\log(\Var_\mu(h_k)/\mathcal E_{n_k}(h_k))$ for every set $S$ of
links on which $h_k$ depends. A contradiction has to come from a property of these slow
functions. The properties proved here for the tuned measures, tightness of
the marginals, reflection positivity, the transfer matrix, gauge invariance
and centre symmetry, are properties of the measures and of their torus
limits, not of the cube chain, and the paper proves no implication from any
of them to $\mathrm{BP}_{\rm loc}$. Such an implication is a converse of
Theorem~\ref{thm:avgdecay}, from decay of correlations to relaxation of the
cube chain. For local dynamics of spin systems the known converses assume a
mixing condition uniform in the boundary condition~\cite{Mar99}, of the type
of the supremum form $D^0$, which Corollary~\ref{cor:bpresponse} excludes for
$n$ below a multiple of $(\beta/\log\beta)^{1/4}$. A limit object along the
tuning would be a slow mode of a dynamics of continuum gauge fields, and no
such dynamics is constructed here. Continuity in $\beta$ does not connect
the regimes: Corollary~\ref{cor:bpranges} holds at fixed $\beta$ for $n\ge
n_0(\beta)$, and on $\Lambda_{2n+4}$ the best constant of the charged part
passes from at least one at $\beta=0$ to $O(n^4\log\beta/\beta)$
(Theorem~\ref{thm:bpfixed}, Corollary~\ref{cor:bpcharged}); no monotonicity in
$\beta$ is known.

\emph{Residual sets.} Theorem~\ref{thm:bplocal} and
Corollary~\ref{cor:bpcharged} identify the residual: the condition may fail
on charged functions and on slow functions orthogonal to all local ones
without affecting the continuum step, and what has to be excluded is a slow
function correlated with a local neutral one. The Villain theory beyond
$\beta_0$ has such slow functions, by the local form of
Corollary~\ref{cor:avgcoulomb}. The failure of $\mathrm{BP}_{\rm loc}$ does
not by itself give a trivial or Gaussian limit, since $\mathrm{BP}_{\rm loc}$
is sufficient for a gap and is not shown to be necessary; a trivialisation
argument needs the converse of Theorem~\ref{thm:avgdecay} again.

\emph{Perturbative and static estimates.} By Theorem~\ref{thm:bplocal}(ii),
$\mathrm{BP}_{\rm loc}(n,\varpi)$ on infinitely many tori gives exponential
decay of every local gauge-invariant covariance in the torus limit. The
quadratic approximation of the Wilson measure at weak coupling consists of
$\dim G$ copies of the free lattice Maxwell field, whose field strengths have
correlations that decay as a power of the distance. An argument whose
estimates apply equally to that Gaussian approximation, or order by order in
an expansion around it, therefore cannot give $\mathrm{BP}_{\rm loc}$; the
Villain theory, to which the setting applies, is a nonperturbative instance
of the same failure. The renormalisation group bounds
of~\cite{Bal84a,Bal85a,Bal89b} concern effective actions in a box of fixed
physical size and do not address the cube chain. The Bakry--\'Emery bound of
Lemma~\ref{lem:bponelink} requires $6N\lvert\beta\rvert<\kappa_G$.
Reflection positivity gives the transfer matrix and the chessboard estimate
bounds probabilities of local events uniformly in the torus; both are
statements about the measure, not about the cube chain.
\end{remark}

\begin{remark}[what is proved about the averaged condition at weak
coupling]\label{rem:bpweakstatus}
Proved: for $\SU(N)$ the cube moves preserve the centre sectors of the
torus, local gauge-invariant functions are neutral, and the condition splits
into sectors (Proposition~\ref{prop:bpcentre}); the conclusions of
Theorems~\ref{thm:avgdecay} and~\ref{thm:avgtransfer} and of
Corollary~\ref{cor:avggap} follow from the local form $\mathrm{BP}_{\rm loc}$,
which is implied by the neutral form $\mathrm{BP}_0$; under
$\mathrm{BP}_{\rm loc}$ slow functions are nearly orthogonal to local ones,
and a failure of it produces a slow function correlated with a local one
(Theorem~\ref{thm:bplocal}); the obstruction of Theorem~\ref{thm:bpfixed}
holds for the charged part alone, and neither $\mathrm{BP}_0$ nor
$\mathrm{BP}_{\rm loc}$ enters it (Corollary~\ref{cor:bpcharged}); for
$\SU(2)$ a contraction of the cube chain on the gauge orbits of
$\Lambda_{2n+4}$ has rate at most $38400\,n^8(\log\beta+6.11)/(L^4\beta)$
(Corollary~\ref{cor:bpcoupling}); every function of a finite set $S$ of links
satisfies $\Var_\mu(f)\le e^{5\omega_\varphi\lvert P_S\rvert}\mathcal E_n(f)$
on every torus and box (Proposition~\ref{prop:bpnoloc}); and the upward
comparison of the Dirichlet forms loses exactly $(n/m)^4$, already at
$\beta=0$ (Proposition~\ref{prop:bpsharp}). Not proved: $\mathrm{BP}$,
$\mathrm{BP}_0$ or $\mathrm{BP}_{\rm loc}$ along the continuum tuning for
any non-abelian group; whether $\mathrm{BP}_0$ or $\mathrm{BP}_{\rm loc}$
fails on $\Lambda_{2n+4}$ at weak coupling, of which
Theorem~\ref{thm:bpneutral} reduces the first, for $\SU(2)$, to a lower
bound on the law of the Polyakov loop; a converse of
Theorem~\ref{thm:avgdecay}, from decay of correlations to the relaxation of
the cube chain; a coupling that contracts a pseudometric blind to the centre
twists; and the mass gap.
\end{remark}

\subsection{The neutral sector on small tori}\label{ssec:bpneutral}

Theorem~\ref{thm:bpfixed} proves that the averaged condition fails on the
torus $\Lambda_{2n+4}$ at weak coupling, and Corollary~\ref{cor:bpcharged}
places that failure in the charged part of $\mathcal A$. This subsection
treats the neutral part for $\SU(2)$. The neutral functions of a Polyakov
loop change under the cube moves only through the curvature, as the charged
ones do, so the right side of $\mathrm{BP}_0$ is small for them; what is
missing is a lower bound on their variance. A flow that turns every
Polyakov loop of one direction inside its own one-parameter subgroup changes
the Wilson action only through the curvature, and integration by parts along
it bounds the concentration of the law of the Polyakov loop. The outcome is
that $\mathrm{BP}_0$ at weak coupling on $\Lambda_{2n+4}$ forces the
Polyakov loop towards the centre and towards the traceless elements of
$\SU(2)$, and that the failure of $\mathrm{BP}_0$ there reduces to one
lower bound on the law of the Polyakov loop.

Throughout, $G=\SU(2)$ with the Wilson weight $\varphi=e^{2\beta\Tr(\cdot)}$,
$\Lambda=\Lambda_L$ with $L$ even, and $H=\sum_p(2-\Tr U_p)$, so that $\mu$
has density proportional to $e^{-2\beta H}$. Every $W\in\SU(2)$ can be
written $W=\cos\theta\,I+\sin\theta\,u$ with $\theta\in[0,\pi]$ and $u$
traceless anti-Hermitian with $u^2=-I$, and $\Tr W=2\cos\theta$; in these
polar coordinates of the three-sphere the Haar measure is $\frac2\pi\sin^2
\theta\,d\theta$ times the uniform measure of $u$. For $W\in\SU(2)$ put
\[
J(W)=\Tr(W)\,\tfrac12(W-W^*)=2\cos\theta\sin\theta\,u ,
\]
a traceless anti-Hermitian matrix that commutes with $W$ and satisfies
$J(gWg^{-1})=gJ(W)g^{-1}$ for $g\in\SU(2)$ and $J(-W)=J(W)$. As in
Sec.~\ref{ssec:bpstrong}, $P_b$ is the Polyakov loop of direction $0$
through the site $b$, the ordered product of the $L$ links $(b+te_0,0)$,
$0\le t<L$, and we put $T_b=\Tr P_b$ and $T=T_0$. By the symmetries of the
torus every $T_b$, and the trace of every Polyakov loop of another direction,
has the law of $T$ under $\mu$.

On the configuration space $G^E$ let $\mathcal V$ be the vector field whose
component at a link $(b,0)$ is $L^{-1}J(P_b)U_{(b,0)}$ and whose components
at the links of the directions $1,2,3$ vanish; it is the velocity at $s=0$
of $U_{(b,0)}\mapsto e^{sJ(P_b)/L}U_{(b,0)}$. Its entries are polynomials in
the entries of the links, so $\mathcal V$ is smooth, and for a function $h$
of class $C^1$ we write $\mathcal Vh$ for the derivative of $h$ along
$\mathcal V$. Put
\[
\Theta=\mathcal VS-\operatorname{div}\mathcal V,\qquad S=-2\beta\sum_p\Tr
U_p,
\]
where $\operatorname{div}$ is the divergence for the product of the Haar
measures.

\begin{lemma}[the holonomy flow]\label{lem:bpflow}
Let $L\ge8$ and $\beta\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every site $y$, $\mathcal VP_y=J(P_y)P_y$; in particular
$\mathcal VT=-\frac12T(4-T^2)$.
\item $\operatorname{div}\mathcal V=\sum_{y:\,y_0=0}(2T_y^2-2)$, so
$\lvert\operatorname{div}\mathcal V\rvert\le6L^3$.
\item $\lvert\mathcal VS\rvert\le16\beta\sum_q(2-\Tr U_q)$, the sum over the
plaquettes $q$ of the planes $\{0,\nu\}$, and $\lVert\Theta\rVert_2\le192
L^4(\log\beta+5.44)$.
\item For every real $h$ of class $C^1$, $\mu(\mathcal Vh)=\mu(h\Theta)$ and
$\mu(\mathcal Vh)^2\le\Var_\mu(h)\lVert\Theta\rVert_2^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $0\le t<L$ write $U_t$ for the link $(y+te_0,0)$ and put $G_t=U_0
\cdots U_{t-1}$, so that the loop based at $y+te_0$ is $P^{(t)}=U_t\cdots
U_{L-1}U_0\cdots U_{t-1}=G_t^{-1}P_yG_t$. Then
$J(P^{(t)})=G_t^{-1}J(P_y)G_t$, and differentiating the product,
\[
\mathcal VP_y=\sum_{t=0}^{L-1}G_t\,\frac{J(P^{(t)})}L\,U_t\cdots U_{L-1}
=\sum_{t=0}^{L-1}\frac{J(P_y)}L\,P_y=J(P_y)P_y .
\]
With $P_y=\cos\theta+\sin\theta\,u$,
\begin{align*}
\Tr(J(P_y)P_y)&=2\cos\theta\sin\theta\Tr(u\cos\theta+u^2\sin\theta)\\
&=-4\cos\theta\sin^2\theta=-\tfrac12T_y(4-T_y^2).
\end{align*}

(ii) The divergence of a vector field on $G^E$ is the sum over the links $e$
of the divergence in $U_e$ of its component at $e$, the other links fixed.
At $e=(y+te_0,0)$ the component is $L^{-1}J(U_eR)U_e$ with $R=U_{t+1}\cdots
U_{L-1}U_0\cdots U_{t-1}$ independent of $U_e$. The right translation
$U_e\mapsto W=U_eR$ preserves Haar measure and carries this field to
$W\mapsto L^{-1}J(W)W$. Since $J(W)$ commutes with $W$, $e^{sJ(W)}W=\cos(
\theta+s\sin2\theta)+\sin(\theta+s\sin2\theta)\,u$, so in polar coordinates
the field $J(W)W$ is $\sin2\theta\,\partial_\theta$, with divergence
\[
\frac1{\sin^2\theta}\,\partial_\theta\bigl(\sin^2\theta\sin2\theta\bigr)
=8\cos^2\theta-2=2(\Tr W)^2-2
\]
for $0<\theta<\pi$, and by continuity on all of $\SU(2)$. As $\Tr W=T_y$,
the $L$ links of the loop through $y$ contribute $2T_y^2-2$, and there are
$L^3$ such loops.

(iii) Only the plaquettes of the planes $\{0,\nu\}$ contain links of
direction $0$. The plaquette $p$ at $b$ in the plane $\{0,\nu\}$ is $U_p=
U_{(b,0)}U_{(b+e_0,\nu)}U_{(b+e_\nu,0)}^{-1}U_{(b,\nu)}^{-1}$, and with
$J_b=J(P_b)$ and $V=U_{(b,\nu)}$,
\[
\mathcal V\Tr U_p=\frac1L\Tr\bigl(U_p\Delta_p\bigr),
\]
where
\[
\Delta_p=J_b-VJ_{b+e_\nu}V^{-1}=J(P_b)-J(VP_{b+e_\nu}V^{-1}).
\]
The strip $\sigma$ of the $L$ plaquettes at $b+te_0$ in the plane
$\{0,\nu\}$ has boundary holonomy $P_bVP_{b+e_\nu}^{-1}V^{-1}$, so by
Lemma~\ref{lem:bpstokes}, $\lVert P_b-VP_{b+e_\nu}V^{-1}\rVert_{\rm HS}\le
Q_\sigma=\sum_{q\in\sigma}\lVert U_q-I\rVert_{\rm HS}$. For $P,P'\in
\SU(2)$, $\lvert\Tr P-\Tr P'\rvert\le\sqrt2\lVert P-P'\rVert_{\rm HS}$,
$\lVert\frac12(P-P^*)\rVert_{\rm HS}\le\sqrt2$ and $\lVert\frac12(P-P^*)-
\frac12(P'-P'^*)\rVert_{\rm HS}\le\lVert P-P'\rVert_{\rm HS}$, so $J$ is
$4$-Lipschitz for the Hilbert--Schmidt norm and $\lVert\Delta_p\rVert_{\rm
HS}\le4Q_\sigma$. As $\Delta_p$ is anti-Hermitian, $\Tr\Delta_p$ is
imaginary, and $\Tr(U_p\Delta_p)$ is real because $\mathcal V\Tr U_p$ is;
hence $\lvert\Tr(U_p\Delta_p)\rvert=\lvert\operatorname{Re}\Tr((U_p-I)
\Delta_p)\rvert\le4\lVert U_p-I\rVert_{\rm HS}Q_\sigma$. Every plaquette $p$
of the planes $\{0,\nu\}$ lies in exactly one strip $\sigma$, so
\[
\lvert\mathcal VS\rvert\le\frac{8\beta}L\sum_\sigma Q_\sigma^2\le8\beta
\sum_\sigma\sum_{q\in\sigma}\lVert U_q-I\rVert_{\rm HS}^2,
\]
by the Cauchy--Schwarz inequality over the $L$ plaquettes of $\sigma$; with
$\lVert U-I\rVert_{\rm HS}^2=2(2-\Tr U)$ this is the first claim, and
$\lvert\mathcal VS\rvert\le16\beta H$.

Put $\phi(t)=\log\int e^{-2tH}dU$, convex and decreasing, and $M=\log\mu(
e^{\beta H})=\phi(\beta/2)-\phi(\beta)\ge0$. Convexity gives $M\le-\frac
\beta2\phi'(\beta/2)=\beta\mu_{\beta/2}(H)$, where $\mu_{\beta/2}$ is the
Wilson measure at $\beta/2\ge1$, and Lemma~\ref{lem:bpflat} at $\beta/2$
bounds each of the $6L^4$ terms of $\mu_{\beta/2}(H)$ by $2(\log\beta+6.11-
\log2)/\beta$; so $M\le12L^4(\log\beta+5.42)$. For $y\ge0$ and $a\ge0$,
$2ay+y^2\le(2a+2)(e^y-1)$, since $y\le e^y-1$ and $y^2\le2(e^y-1-y)$; so for
every $X\ge0$, $X^2\le a^2+(2a+2)e^{X-a}$, and with $X=\beta H$ and $a=M$,
$\beta^2\mu(H^2)\le M^2+2M+2\le(M+2)^2$. Hence $\lVert\mathcal VS\rVert_2\le
16(M+2)\le192L^4(\log\beta+5.43)$ for $L\ge8$, and with (ii), $\lVert\Theta
\rVert_2\le192L^4(\log\beta+5.43)+6L^3\le192L^4(\log\beta+5.44)$.

(iv) On the compact manifold $G^E$,
\[
\int\mathcal Vg\,dU=-\int g\operatorname{div}\mathcal V\,dU
\]
for every $g$ of class $C^1$. Applied to
$g=he^{-S}$ this gives $\mu(\mathcal Vh)=\mu(h(\mathcal VS-
\operatorname{div}\mathcal V))=\mu(h\Theta)$. With $h=1$, $\mu(\Theta)=0$,
so $\mu(\mathcal Vh)=\mu((h-\mu(h))\Theta)$, and the Cauchy--Schwarz
inequality gives the bound.
\end{proof}

Part (iv) with $h=\psi(T)$ and part (i) give, for every real $\psi$ of class
$C^1$ on $[-2,2]$,
\begin{equation}\label{eq:bpanticonc}
\mu\bigl(T(4-T^2)\psi'(T)\bigr)^2\le4\Var_\mu\bigl(\psi(T)\bigr)\lVert
\Theta\rVert_2^2 .
\end{equation}
The twist $Z^0$ preserves $\mu$ and reverses the sign of $T$, so the left
side vanishes for odd $\psi$. With $\psi(t)=t^2/4$ it says that
$\Var_\mu(T^2/4)\ge\mu(T^2(4-T^2))^2/(16\lVert\Theta\rVert_2^2)$: a law of
the Polyakov loop with $\mu(T^2(4-T^2))$ bounded away from zero gives $T^2$ a
variance at least of order $1/(L^8\log^2\beta)$.

\begin{theorem}[the neutral sector on small tori]\label{thm:bpneutral}
Let $G=\SU(2)$, $\beta\ge2$, $n\ge2$, $L\ge2n+4$ even, and $T=\Tr P_0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\mathrm{BP}_0(n,\varpi)$ holds on $\Lambda_L$, then
\[
\mu\bigl(T^2(4-T^2)\bigr)^2\le\frac{9\cdot2^{19}\,L^{11}n\,(\log\beta+
6.11)^3}{\varpi\beta}.
\]
\item On $\Lambda_{2n+4}$, $\mathrm{BP}_0(n,\varpi)$ implies
\[
\mu\bigl(T^2(4-T^2)\bigr)\le\frac{4.45\cdot10^6\,n^6(\log\beta+6.11)^{3/2}}
{\sqrt{\varpi\beta}} .
\]
\item If $\mu(T^2(4-T^2))\ge c>0$ on $\Lambda_{2n+4}$, then
$\mathrm{BP}_0(n,\varpi)$ on $\Lambda_{2n+4}$ implies
\[
\varpi\le\frac{9\cdot2^{41}\,n^{12}(\log\beta+6.11)^3}{c^2\beta}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $h=T^2/4$. It is real and gauge invariant; $Z^0$ maps $P_0$ to
$-P_0$ and $Z^\nu$, $\nu\ne0$, fixes it, so $h\in\mathcal A_0$. If $V_x$
meets no link of $P_0$, $\mathcal P_xh=h$, and $V_x$ meets a link of $P_0$
for $Ln^3$ points $x$. For each of these choose $s$ as in the proof of
Theorem~\ref{thm:bpfixed}(ii), so that $\lvert s\rvert\le n$ and the loop
$A'=P_{se_2}$ avoids $V_x$; that proof gives $P_0=H_0\Gamma A'\Gamma^{-1}$
with $\lVert H_0-I\rVert_{\rm op}\le S_0$, the sum of $\lVert U_p-I
\rVert_{\rm op}$ over at most $Ln$ plaquettes. Then $\lvert T-\Tr A'\rvert=
\lvert\Tr((H_0-I)\Gamma A'\Gamma^{-1})\rvert\le2S_0$, and as $\lvert
\frac d{dt}\frac{t^2}4\rvert\le1$ on $[-2,2]$, $h'=(\Tr A')^2/4$ satisfies
$\lvert h-h'\rvert\le2S_0$. Since $h'$ depends only on the links outside
$V_x$ and $\mathcal P_x$ is the orthogonal projection onto such functions,
\[
\mu\bigl((h-\mathcal P_xh)^2\bigr)\le\mu\bigl((h-h')^2\bigr)\le4\mu(S_0^2)
\le4L^2n^2\varepsilon,
\]
with $\varepsilon=\mu(\lVert U_p-I\rVert_{\rm HS}^2)\le2(\log\beta+6.11)/
\beta$ by Lemma~\ref{lem:bpflat}. So $\mathcal E_n(h)\le n^{-4}Ln^3\cdot4L^2
n^2\varepsilon=4L^3n\varepsilon$, and $\mathrm{BP}_0(n,\varpi)$ gives
$\Var_\mu(h)\le8L^3n(\log\beta+6.11)/(\varpi\beta)$. By~\eqref{eq:bpanticonc}
with $\psi(t)=t^2/4$, $\mu(T^2(4-T^2))^2\le16\Var_\mu(h)\lVert\Theta
\rVert_2^2$, and Lemma~\ref{lem:bpflow}(iii) gives $\lVert\Theta\rVert_2^2\le
36864\,L^8(\log\beta+6.11)^2$. Since $16\cdot8\cdot36864=9\cdot2^{19}$, (i)
follows.

(ii), (iii) For $L=2n+4\le4n$, $L^{11}n\le2^{22}n^{12}$, and $3\cdot2^{41/2}
\le4.45\cdot10^6$.
\end{proof}

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpneutral.png}
\caption{The neutral sector on small tori. (a)~A great circle of $\SU(2)$
through $I$, $u$, $-I$, $-u$, with the velocity $\sin2\theta\,\partial_\theta$
by which the flow of Lemma~\ref{lem:bpflow} moves a Polyakov loop
$P=\cos\theta\,I+\sin\theta\,u$. The flow fixes the centre $\pm I$ (red) and
the traceless elements $\pm u$ (gold). (b)~The Haar law of $T=\Tr P_0$, with
density $\sqrt{4-T^2}/(2\pi)$, and the weight $T^2(4-T^2)$ of
Theorem~\ref{thm:bpneutral}; the weight has Haar mean $2$ and vanishes
exactly at $T\in\{-2,0,2\}$, the set on which no flow of this kind gives a
bound.}\label{fig:bpneutral}
\end{figure*}

Under the Haar measure,
\[
\mu\bigl(T^2(4-T^2)\bigr)=16\cdot\frac2\pi\int_0^\pi\sin^4\theta\cos^2
\theta\,d\theta=2 .
\]
The quantity vanishes exactly when $P_0$ lies
almost surely in $\{\pm I\}\cup\{W:\Tr W=0\}$, and
Theorem~\ref{thm:bpneutral}(ii) says that $\mathrm{BP}_0$ with a fixed
$\varpi$ on $\Lambda_{2n+4}$ at $\beta\gg n^{12}\log^3\beta$ forces the law
of the Polyakov loop towards that set. A coupling of the cube chain that
contracts a pseudometric blind to the centre twists at rate $\kappa$ gives
$\mathrm{BP}_0(n,\kappa L^4/n^4)$, so on $\Lambda_{2n+4}$ it forces
$\mu(T^2(4-T^2))\le4.45\cdot10^6n^8(\log\beta+6.11)^{3/2}/(L^2\sqrt{
\kappa\beta})$.

The exceptional set is that of the method. Consider fields whose component
at each link of direction $0$ is $L^{-1}K(P)U$, with $U$ the link and $P$
the Polyakov loop based at its initial site. The cancellation in
Lemma~\ref{lem:bpflow}(iii) uses that $K$ is equivariant under conjugation,
and the part of the field that is odd under the centre contributes nothing,
since for such a field $\mathcal Vh$ is odd under $Z^0$ and has mean zero
for every neutral $h$. An equivariant field $W\mapsto K(W)W$ on $\SU(2)$ has $K(W)$
fixed by conjugation with the stabiliser of $W$, so $K(\pm I)=0$ and, for
$W=\cos\theta+\sin\theta\,u$ with $0<\theta<\pi$, $K(W)=k(W)u$ with $k$
real. If $\Tr W=0$, then $-W=vWv^{-1}$ for every $v\in\SU(2)$ that
anticommutes with $u$, so evenness and equivariance give $k(W)u=K(-W)=v
K(W)v^{-1}=-k(W)u$ and $K(W)=0$. So every even equivariant $K$ vanishes on
$\{\pm I\}\cup\{\Tr W=0\}$, and $\mu(\mathcal Vh)$ tends to zero for every
neutral $h$ of class $C^1$ when the law of the Polyakov loop concentrates
there; integration by parts along such fields then gives no lower bound on
the variance of a neutral function. The law of the Polyakov loop on $\Lambda_{2n+4}$ at weak coupling is
not determined here.

\begin{remark}[what is proved about the neutral sector and what
remains]\label{rem:bpneutralstatus}
Proved: for $\SU(2)$ on every torus with $L\ge8$ and $\beta\ge2$, the law of
the Polyakov loop satisfies the anti-concentration
bound~\eqref{eq:bpanticonc} with $\lVert\Theta\rVert_2\le192L^4(\log\beta+
5.44)$ (Lemma~\ref{lem:bpflow}); $\mathrm{BP}_0(n,\varpi)$ on
$\Lambda_{2n+4}$ forces $\mu(T^2(4-T^2))\le4.45\cdot10^6n^6(\log\beta+6.11
)^{3/2}(\varpi\beta)^{-1/2}$, so $\mathrm{BP}_0$ fails there once $\beta\gg
n^{12}\log^3\beta$ whenever $\mu(T^2(4-T^2))$ is bounded below
(Theorem~\ref{thm:bpneutral}); and no vector field of the kind used can
treat a Polyakov loop concentrated on the centre and the traceless
elements. Not proved: a lower bound on $\mu(T^2(4-T^2))$ on $\Lambda_{2n+4}$
at weak coupling, and so whether $\mathrm{BP}_0$ fails there; whether
$\mathrm{BP}_{\rm loc}$ fails there; $\mathrm{BP}_0$ or $\mathrm{BP}_{\rm
loc}$ along the continuum tuning for any non-abelian group; and the mass gap.

The routes to $\mathrm{BP}_{\rm loc}(n_k,\varpi)$ along the tuning stand as
follows. A coupling blind to the centre twists is constrained on
$\Lambda_{2n+4}$ as above and not on the large tori that
Theorem~\ref{thm:avgtransfer} uses. The comparison with larger cubes gives
$\mathrm{BP}_0(n,\cdot)$ from $\mathrm{BP}_0(m,\cdot)$ and the inner
inequality of Proposition~\ref{prop:bpscales}(iii) for $f\in\mathcal A_0$,
which must hold for almost every configuration outside the cube of side $m$,
that is, a gap of the chain of cubes of side $n$ for the measure of that
cube under every boundary configuration; nothing is proved about it at weak
coupling, and $\mathrm{BP}_0(m,\cdot)$ is the same problem at a larger cube
size. Theorem~\ref{thm:bpneutral} is an implication from a property of the
measure alone, the spread of the Polyakov loop, to the failure of a gap of
the cube chain; a converse of Theorem~\ref{thm:avgdecay} needs an implication
in the opposite direction, from properties of the measure such as
reflection positivity and the transfer matrix to a gap of the cube chain,
and none is proved. A comparison with a chain on block variables in the
range of Corollary~\ref{cor:bpranges} needs two estimates on tori of every
size: single-link bounds as in Theorem~\ref{thm:bpstrong} for the effective
measure of the block variables, and a Poincar\'e inequality for the fine
links given the block variables, uniform in them, which is an inner
inequality of the kind of Proposition~\ref{prop:bpscales}(iii); neither is
proved here, and the bounds of~\cite{Bal84a,Bal85a,Bal89b} concern effective
actions in a box of fixed physical size. What remains for the continuum
step is $\mathrm{BP}_{\rm loc}(n_k,\varpi)$ itself on infinitely many tori
for each $k$, with one $\varpi>0$; by Theorem~\ref{thm:bplocal}(iv) it
bounds the correlation of every slow function with every local one, and its
failure produces a slow neutral function correlated with a local one.
\end{remark}

\subsection{The averaged condition under block-spin maps}\label{ssec:bpblock}

A bootstrap of the averaged condition across scales compares the cube chain
of a fine lattice with a cube chain of block variables. This subsection
proves the comparison in the direction of the block-spin transformation, for
every local gauge-covariant block-spin map and every gauge-invariant measure:
$\mathrm{BP}$ passes from the fine lattice to the image measure of the block
variables, with a loss that tends to one as the cube grows. Along the tuning,
$\mathrm{BP}(n_k,\varpi)$ therefore implies the condition at one cube size,
with one constant, for the image measures at a fixed coarser spacing. The
local form passes only in an integrated form, which bounds the integrated
autocorrelation time of a local function and gives no spectral gap. The
opposite direction, which a bootstrap needs, is not obtained.

\emph{Setting.} The definitions of Sec.~\ref{ssec:averaged} apply to every
probability measure $\varrho$ on $G^E$, $E$ the links of $\Lambda_L$, that is
invariant under the gauge group: $P^\varrho_x$ is the conditional expectation
under $\varrho$ given the links outside $V_x$, an orthogonal projection on
$L^2(\varrho)$; $\mathcal A^\varrho$ is the space of gauge-invariant functions in
$L^2(\varrho)$; $\mathcal E^\varrho_n(f)=n^{-4}\sum_x\varrho((f-P^\varrho_xf)^2)$,
$\mathcal K^\varrho=L^{-4}\sum_xP^\varrho_x$, and $\mathrm{BP}_\varrho(n,\varpi)$ and
$\mathrm{BP}_{{\rm loc},\varrho}(n,\varpi)$ are Definitions~\ref{def:avgcube}
and~\ref{def:bploc}(a) with $\varrho$ in place of $\mu$. A gauge
transformation $g$ maps the functions of the links outside $V_x$ onto
themselves and preserves $\varrho$, so $(P^\varrho_xf)\circ g=P^\varrho_x(f\circ g)$
and $P^\varrho_x$ maps $\mathcal A^\varrho$ into itself. The proofs of
Proposition~\ref{prop:bpscales}(i) and of the first statement of
Theorem~\ref{thm:bplocal}(iv) use only that the $P^\varrho_x$ are orthogonal
projections that preserve $\mathcal A^\varrho$ and the constants, with $P_W=
P_WP_V$ for $V\subset W$; so both hold for every such $\varrho$.

Let $b\ge1$ and $r\ge1$ be integers. The fine torus is $\Lambda_{bL}$ with
links $E'$, the coarse torus is $\Lambda_L$ with links $E$, and the block of
$y\in\Lambda_L$ is $B_y=by+[0,b)^4\subset\Lambda_{bL}$. A measurable map
$c:G^{E'}\to G^E$ is a \emph{block-spin map of range $r$} if
\begin{enumerate}[label=\textup{(B\arabic*)},leftmargin=*]
\item for every coarse link $(y,\nu)$, $c_{(y,\nu)}(U)$ depends only on the
links of $E'$ with base point in a block $B_w$ with $\lvert w-y
\rvert_\infty\le r$;
\item for every gauge transformation $g$ of $\Lambda_{bL}$ there is a gauge
transformation $\hat g$ of $\Lambda_L$ with $c(gU)=\hat gc(U)$ for all $U$,
and every gauge transformation of $\Lambda_L$ is of this form.
\end{enumerate}
The map that assigns to $(y,\nu)$ the product of the $b$ links along the
straight path from $by$ to $by+be_\nu$ is a block-spin map of range one,
with $\hat g(y)=g(by)$. For $b=2$ so is the cut-off average~\eqref{eq:cutoff}, evaluated on the links put in the tree
gauge of Definition~\ref{def:blockgauge} in every block by the gauge
transformation equal to $I$ at the root $2y$: that gauge transformation is a
function of the tree links of the block, so the gauge-fixed links of the
paths that start in $B(y)$ are functions of the links with base point in
$B(y)\cup B(y+e_\nu)$; a gauge transformation $g$ changes the gauge-fixed
field by the transformation equal to $g(2y)$ on each block $B(y)$, which
acts on the cut-off average as $\hat g(y)=g(2y)$ by
Theorem~\ref{thm:cutoff}.

For a gauge-invariant probability measure $\mu'$ on $G^{E'}$ let $\mu^c=
c_*\mu'$ be the law of the block variables. It is invariant under the gauge
group of $\Lambda_L$: given $\hat g$, choose $g$ as in (B2); then $c^{-1}(
\hat g^{-1}A)=g^{-1}c^{-1}(A)$ for every Borel set $A$, and $\mu'$ is
invariant under $g$. Write $\mathcal E'_{n'}$, $\mathcal A'$, $P'_{x'}$ for
the objects of $\mu'$ on $\Lambda_{bL}$ and $\mathcal E^c_n$, $\mathcal A^c$,
$P^c_y$ for those of $\mu^c$ on $\Lambda_L$.

\begin{theorem}[descent along block-spin maps]\label{thm:bpdescent}
Let $c$ be a block-spin map of range $r$ with blocks of side $b$, let $n\ge
2r+2$, let $L\ge2n+4$ be even, let $2\le n'\le b(n-2r-1)+1$ with $bL\ge
2n'+4$, let $\mu'$ be a gauge-invariant probability measure on $G^{E'}$, and
put $\varpi_c=\varpi'(n'/(bn))^4$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every real $F\in\mathcal A^c$, $F\circ c\in\mathcal A'$,
$\Var_{\mu'}(F\circ c)=\Var_{\mu^c}(F)$ and
\[
\mathcal E'_{n'}(F\circ c)\le\Bigl(\frac{bn}{n'}\Bigr)^4\mathcal E^c_n(F).
\]
\item $\mathrm{BP}_{\mu'}(n',\varpi')$ implies $\mathrm{BP}_{\mu^c}(n,
\varpi_c)$. For $n'=b(n-2r-1)+1$, $\varpi_c\ge\varpi'(1-(2r+1)/n)^4$.
\item If $\mathrm{BP}_{{\rm loc},\mu'}(n',\varpi')$ holds, then every real
$F\in\mathcal A^c$ that depends only on the coarse links with base points
in a box of side at most $L/2-2r$, and every real $H\in\mathcal A^c$,
satisfy
\[
\Cov_{\mu^c}(F,H)^2\le\Var_{\mu^c}(F)\,\frac{\mathcal E^c_n(H)}{\varpi_c}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) For every gauge transformation $g$ of $\Lambda_{bL}$, $F\circ c\circ g=
F\circ\hat g\circ c$, and $F\circ\hat g=F$ holds $\mu^c$-almost everywhere,
hence $F\circ\hat g\circ c=F\circ c$ holds $\mu'$-almost everywhere; so
$F\circ c\in\mathcal A'$. The law of $F\circ c$ under $\mu'$ is that of $F$
under $\mu^c$.

For $x'\in\Lambda_{bL}$ with coordinates $x'_i\in\{0,\dots,bL-1\}$ let
$y(x')\in\Lambda_L$ have coordinates $\lfloor x'_i/b\rfloor-r$ modulo $L$,
and for $y\in\Lambda_L$ let $Q_y=by+br\mathbf 1+[0,b(n-2r))^4$, the union of
the blocks $B_w$ with $w\in y+[r,n-r)^4$. Each $y$ is $y(x')$ for exactly
$b^4$ points $x'$. With $y=y(x')$, $b(y_i+r)=b\lfloor x'_i/b\rfloor\le x'_i$
and $x'_i+n'-1\le b\lfloor x'_i/b\rfloor+b-2+n'\le b(y_i+r)+b(n-2r)-1$, by
the bound on $n'$; so the base points of the links of $V'_{x'}$ lie in
$Q_y$. Let $(z,\nu)$ be a coarse link with $z\notin y+[0,n)^4$. By (B1),
$c_{(z,\nu)}$ depends only on links with base point in blocks $B_w$ with
$\lvert w-z\rvert_\infty\le r$; if such a block lay in $Q_y$, then $w-y$
would be congruent to a vector in $[r,n-r)^4$ and $z-y$ to one in $[0,n)^4$,
which is excluded. The blocks partition the sites, so $c_{(z,\nu)}$ depends
only on links with base point outside $Q_y$, which lie outside $V'_{x'}$.

Let $\mathcal G_y$ be the $\sigma$-algebra on $G^{E'}$ generated by the
$c_{(z,\nu)}$ with $z\notin y+[0,n)^4$. It is contained in the
$\sigma$-algebra of the links outside $V'_{x'}$, onto whose $L^2$ space
$P'_{x'}$ projects orthogonally. For bounded $\psi$ of the coarse links
outside $V_y$, $\mu'((F\circ c)(\psi\circ c))=\mu^c(F\psi)=\mu^c((P^c_yF)
\psi)=\mu'(((P^c_yF)\circ c)(\psi\circ c))$, so $\E_{\mu'}[F\circ c\mid
\mathcal G_y]=(P^c_yF)\circ c$. Hence, with $f=F\circ c$,
\[
\mu'\bigl((f-P'_{x'}f)^2\bigr)\le\mu'\bigl((f-(P^c_yF)\circ c)^2\bigr)
=\mu^c\bigl((F-P^c_yF)^2\bigr),
\]
and summing over $x'$, each $y$ occurring $b^4$ times,
\[
n'^4\mathcal E'_{n'}(f)\le b^4\sum_{y\in\Lambda_L}\mu^c\bigl((F-P^c_yF)^2
\bigr)=b^4n^4\mathcal E^c_n(F).
\]

(ii) For real $F\in\mathcal A^c$, (i) and $\mathrm{BP}_{\mu'}(n',\varpi')$
give
\[
\varpi'\Var_{\mu^c}(F)=\varpi'\Var_{\mu'}(F\circ c)\le\mathcal E'_{n'}(F
\circ c)\le\Bigl(\frac{bn}{n'}\Bigr)^4\mathcal E^c_n(F).
\]
For $n'=b(n-2r-1)+1$, $n'/(bn)\ge(n-2r-1)/n$.

(iii) Each coarse link with base point in the box $y_0+[0,s)^4$, $s\le
L/2-2r$, depends by (B1) on links with base point in the blocks of $y_0-r
\mathbf 1+[0,s+2r)^4$, a box of $\Lambda_{bL}$ of side $b(s+2r)\le bL/2$;
so $F\circ c$ is local. The first statement of Theorem~\ref{thm:bplocal}(iv)
for $\mu'$, with $f=F\circ c$ and $h=H\circ c\in\mathcal A'$, gives
$\Cov_{\mu^c}(F,H)^2=\Cov_{\mu'}(f,h)^2\le\Var_{\mu^c}(F)\,\mathcal
E'_{n'}(h)/\varpi'$, and (i) bounds $\mathcal E'_{n'}(h)$ by $(bn/n')^4
\mathcal E^c_n(H)$.
\end{proof}

The inequality of (iii) is weaker than $\mathrm{BP}_{{\rm loc},\mu^c}(n,
\varpi_c)$. For a self-adjoint operator $0\le K\le I$ and a vector $g$ with
spectral measure $\nu_g$, the sum $\sum_{t\ge0}\ip g{K^tg}=\int(1-\lambda)^{
-1}d\nu_g$ is the integrated autocorrelation time of $g$.

\begin{lemma}\label{lem:bpintegrated}
Let $\varrho$ be a gauge-invariant probability measure on $G^E$, $n\ge2$,
$\varpi>0$, $\epsilon=\varpi n^4/L^4<1$, $f\in\mathcal A^\varrho$ real, $g=f-
\varrho(f)$, and $\nu_g$ the spectral measure of $\mathcal K^\varrho$ at $g$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\Cov_\varrho(f,h)^2\le\Var_\varrho(f)\,\mathcal E^\varrho_n(h)/\varpi$ for
every real $h\in\mathcal A^\varrho$;
\item $\int_{[0,1]}\epsilon(1-\lambda)^{-1}d\nu_g(\lambda)\le\lVert g
\rVert_2^2$, the integrand being $+\infty$ at $\lambda=1$.
\end{enumerate}
\item The inequality of $\mathrm{BP}_{{\rm loc},\varrho}(n,\varpi)$ for $f$
implies \textup{(b)}.
\item \textup{(b)} implies $\nu_g((1-\delta,1])\le\delta\lVert g\rVert_2^2/
\epsilon$ for $0<\delta\le1$ and $\lVert(\mathcal K^\varrho)^tg\rVert_2^2\le
\lVert g\rVert_2^2/(\epsilon(2t+1))$ for every integer $t\ge0$.
\item For every $0<\eta<\epsilon$ there are a self-adjoint $0\le K\le I$ on
$\R^2$ and a unit vector $g$ that satisfies \textup{(b)} for $K$ and has
$\nu_g((1-\epsilon,1])>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathcal H$ be the real Hilbert space of the real functions of
$\mathcal A^\varrho$ with mean zero. Each $P^\varrho_x$ maps it into itself, so
$K=\mathcal K^\varrho$ restricts to a self-adjoint operator on $\mathcal H$ with
$0\le K\le I$, and so does every bounded Borel function of $K$; the
spectral measure of $g$ for this restriction has the moments $\ip g{K^mg}$,
so it is $\nu_g$. Put $A=I-K$.
For real $h\in\mathcal A^\varrho$ and $h_0=h-\varrho(h)\in\mathcal H$,
$\Cov_\varrho(f,h)=\ip g{h_0}$ and $\ip{h_0}{Ah_0}=n^4L^{-4}\mathcal E^\varrho_n(h)$,
since $P^\varrho_x$ fixes the constants. So (a) says $\ip gh^2\le\epsilon^{-1}
\lVert g\rVert_2^2\ip h{Ah}$ for every $h\in\mathcal H$.

(i) Assume (b). Then $\nu_g(\{1\})=0$. Let $\psi_M(\lambda)=\min\{(1-
\lambda)^{-1/2},M\}$. By dominated convergence, with the integrable bound
$(1-\lambda)^{-1}$, the vectors $\psi_M(K)g$ converge as $M\to\infty$ to some
$v\in\mathcal H$ with $\lVert v\rVert_2^2=\int(1-\lambda)^{-1}d\nu_g\le
\lVert g\rVert_2^2/\epsilon$, and $A^{1/2}\psi_M(K)g\to g$, since $(1-
\lambda)^{1/2}\psi_M(\lambda)\to1$ boundedly on $[0,1)$. For $h\in\mathcal
H$, $\ip gh=\lim_M\ip{\psi_M(K)g}{A^{1/2}h}=\ip v{A^{1/2}h}$, and the
Cauchy--Schwarz inequality gives (a). Conversely, assume (a) and let $h=
\varphi_M(K)g$ with $\varphi_M(\lambda)=\min\{(1-\lambda)^{-1},M\}$. Then
$\ip gh=\int\varphi_Md\nu_g$ and $\ip h{Ah}=\int(1-\lambda)\varphi_M^2d\nu_g
\le\int\varphi_Md\nu_g$, so (a) gives $\int\varphi_Md\nu_g\le\lVert g
\rVert_2^2/\epsilon$, and monotone convergence as $M\to\infty$ gives (b).

(ii) By Lemma~\ref{lem:cyclicgap}, $\nu_g$ is carried by $[0,1-\epsilon]$,
where $\epsilon(1-\lambda)^{-1}\le1$.

(iii) On $(1-\delta,1]$ the integrand of (b) is at least $\epsilon/\delta$.
For $\lambda\in[0,1]$, $\lambda^{2t}(1-\lambda)\le(2t/(2t+1))^{2t}/(2t+1)
\le1/(2t+1)$, the maximum being at $\lambda=2t/(2t+1)$, so $\lVert K^tg
\rVert_2^2=\int\lambda^{2t}d\nu_g\le\epsilon^{-1}(2t+1)^{-1}\int\epsilon(1-
\lambda)^{-1}d\nu_g$.

(iv) Take $K=\operatorname{diag}(0,1-\eta)$ and $g=(\cos\theta,\sin\theta)$
with $0<\sin^2\theta\le\eta(1-\epsilon)/(\epsilon(1-\eta))$. Then $\int
\epsilon(1-\lambda)^{-1}d\nu_g=\epsilon+\epsilon\sin^2\theta(\eta^{-1}-1)
\le1$, and $\nu_g(\{1-\eta\})=\sin^2\theta$ with $1-\eta\in(1-\epsilon,1]$.
\end{proof}

So under $\mathrm{BP}_{{\rm loc},\mu'}(n',\varpi')$, if $\varpi_cn^4<L^4$,
every function $F$ as in Theorem~\ref{thm:bpdescent}(iii), with $G=F-\mu^c(F)$
and $\mathcal K^c$ the coarse cube chain, satisfies $\sum_{t\ge0}\ip G{(
\mathcal K^c)^tG}\le L^4\lVert G\rVert_2^2/(\varpi_cn^4)$ and $\lVert(\mathcal
K^c)^tG\rVert_2\le(2\varpi_c\tau)^{-1/2}\lVert G\rVert_2$ at the time $\tau=
tn^4/L^4>0$; in the
proof of Theorem~\ref{thm:avgdecay} this bound replaces $e^{-\epsilon T}$ by
$(\epsilon(2T+1))^{-1/2}$, which gives no exponential decay. Along the
continuum tuning the full condition gives the following.

\begin{corollary}\label{cor:bpdescent}
Let $a_k=2^{-k}a_0$, let $0<\ell_0\le\ell$ and $n_k\ge2$ with $\ell_0\le
n_ka_k\le\ell$, and suppose that $\mathrm{BP}(n_k,\varpi)$ holds for the
Wilson measure $\mu_{k,L}$ of $\Lambda_L$ at $\beta_k$ for every $L$ in a
set $\mathcal L_k$ of even integers $L\ge2n_k+4$. Fix $j\ge0$, put $n_j^*=4+
\lfloor\ell/a_j\rfloor$, and for $k\ge j$ let $c_k$ be a block-spin map of
range one with blocks of side $2^{k-j}$. Then for every $k\ge j$ and every
$L\in\mathcal L_k$ divisible by $2^{k-j+1}$ with $L\ge2^{k-j}(2n_j^*+4)$, the
measure $(c_k)_*\mu_{k,L}$ on $\Lambda_{L/2^{k-j}}$ satisfies
\[
\mathrm{BP}\Bigl(n_j^*,\ \varpi\Bigl(\frac{\ell_0}{\ell+4a_j}\Bigr)^4
\Bigr).
\]
\end{corollary}

\begin{proof}
Put $b=2^{k-j}$, $L_c=L/b$, even, and $n=3+\lceil(n_k-1)/b\rceil\ge4$.
Since $(n_k-1)/b<n_ka_k/a_j\le\ell/a_j$, $n\le n_j^*$, so $L_c\ge2n+4$, and
$n_k\le b(n-3)+1$. Theorem~\ref{thm:bpdescent}(ii) with $r=1$, $n'=n_k$ and
the fine torus $\Lambda_L=\Lambda_{bL_c}$ gives $\mathrm{BP}(n,\varpi(n_k/
(bn))^4)$ for $(c_k)_*\mu_{k,L}$, and Proposition~\ref{prop:bpscales}(i),
which holds for this measure, gives $\mathrm{BP}(n_j^*,\varpi(n_k/(bn_j^*)
)^4)$. Finally $n_k/b=n_ka_k/a_j\ge\ell_0/a_j$ and $n_j^*\le4+\ell/a_j$.
\end{proof}

\begin{remark}[what the descent gives and what a bootstrap
needs]\label{rem:bpdescent}
Proved: for every local gauge-covariant block-spin map and every
gauge-invariant measure, the averaged condition passes from the fine lattice
to the law of the block variables with the factor $(n'/(bn))^4$, which is
$(1-(2r+1)/n)^4$ for the largest admissible fine cube
(Theorem~\ref{thm:bpdescent}); along the tuning, with $n_ka_k$ between
$\ell_0$ and $\ell$, $\mathrm{BP}(n_k,\varpi)$ gives $\mathrm{BP}$ at the one
cube size $4+\lfloor\ell/a_j\rfloor$ with the constant $\varpi(\ell_0/(\ell
+4a_j))^4$ for the laws of the block variables at the spacing $a_j$, for
every $k\ge j$ (Corollary~\ref{cor:bpdescent}). A proof of
$\mathrm{BP}(n_k,\varpi)$ along the tuning therefore contains a proof of the
condition at a fixed scale for the sequence of measures that the block-spin
transformation produces from the tuned couplings; the results of
Secs.~\ref{ssec:bpstrong} and~\ref{ssec:bpneutral} are proved for Wilson
measures and do not apply to these measures as they stand. The local form
passes only in the integrated form of Lemma~\ref{lem:bpintegrated}, which
bounds the integrated autocorrelation time of a local function and gives no
spectral gap (Lemma~\ref{lem:bpintegrated}(iv)).

Not proved: the opposite direction. For $f\in\mathcal A'$,
\[
\Var_{\mu'}(f)=\mu'\bigl(\Var_{\mu'}(f\mid c)\bigr)+\Var_{\mu^c}\bigl(
\E_{\mu'}[f\mid c]\bigr),
\]
and a passage from $\mathrm{BP}_{\mu^c}$ to $\mathrm{BP}_{\mu'}$ needs two
bounds by $\mathcal E'_{n'}(f)$: of the first term, the Poincar\'e
inequality for the fine links given the block variables named in
Remark~\ref{rem:bpneutralstatus}, here in the mean over the block variables
but for every $f\in\mathcal A'$; and of the coarse Dirichlet form of $\E_{
\mu'}[f\mid c]$, an inequality of the kind of Theorem~\ref{thm:bpdescent}(i)
in the reverse direction. With $\mathcal F_{x'}$ the $\sigma$-algebra of the
links outside $V'_{x'}$ and $y=y(x')$ as in the proof of (i), $\mathcal
G_y\subset\mathcal F_{x'}$ gives, for $f=F\circ c$,
\[
\begin{split}
\mu'\bigl(\Var(f\mid\mathcal G_y)\bigr)={}&\mu'\bigl(\Var(f\mid\mathcal
F_{x'})\bigr)\\
&+\mu'\bigl(\Var(\E[f\mid\mathcal F_{x'}]\mid\mathcal G_y)\bigr);
\end{split}
\]
the proof of (i) drops the last term, and a reverse inequality has to bound
it, that is, the information that the fine field outside the fine cube
carries on $F$ beyond the coarse field outside the coarse cube.
Sec.~\ref{ssec:bpup} poses the two bounds as one split inequality, proves it
for the product of Haar measures and shows that the two bounds posed
separately lose a fixed factor at each scale; Sec.~\ref{ssec:bprefine}
proves it for the Haar refinements, for which that information vanishes,
and Sec.~\ref{ssec:bpsplitstrong} bounds the information by a factor of
order $\beta^2$ for the Wilson measure at strong coupling
(Theorem~\ref{thm:bpexterior}). The bounds of~\cite{Bal84a,Bal85a,Bal89b} concern effective actions
in a box of fixed physical size, while Corollary~\ref{cor:bpdescent} poses
the condition at the scale $a_j$ on tori of every size.
\end{remark}

\subsection{The upward step}\label{ssec:bpup}

This subsection treats the passage from the law of the block variables to
the fine measure. It proves that the two bounds of
Remark~\ref{rem:bpdescent} give the upward step when they are posed jointly,
as one inequality whose two terms are paid by the fine Dirichlet form
together, and that the step then runs across any number of scales with a
constant controlled by the product of the coarse constants. For the product
of Haar measures and the straight-path map the joint inequality holds with
the constants that reproduce $\mathrm{BP}(n,1)$ at every scale. The two
bounds posed separately, as in Remark~\ref{rem:bpdescent}, lose a fixed
amount at each scale: already for the product of Haar measures, where
$\mathrm{BP}(n,1)$ holds on every torus, the constant they give after $K$
scales of physical cube size between $\ell_0$ and $\ell$ is at most
$2(\ell/\ell_0)^4/K$.

The setting is that of Sec.~\ref{ssec:bpblock}: $c$ is a block-spin map of
range $r$ with blocks of side $b\ge2$ from $\Lambda_{bL}$ to $\Lambda_L$,
$\mu'$ is a gauge-invariant probability measure on $G^{E'}$, $\mu^c=
c_*\mu'$, and $\mathcal E'_{n'}$, $\mathcal A'$, $P'_{x'}$ and $\mathcal E^c_n$,
$\mathcal A^c$, $P^c_y$ are the objects of $\mu'$ and $\mu^c$. For $f\in
L^2(\mu')$ write $\E[f\mid c]$ for the conditional expectation under $\mu'$
given the $\sigma$-algebra $\sigma(c)$ of the block variables, and
$\mu'(\Var(f\mid c))=\mu'(f^2)-\mu'(\E[f\mid c]^2)$. As in the proof of
Theorem~\ref{thm:bpdescent}(i), $\mathcal G_y\subset\sigma(c)$ is generated by
the $c_{(z,\nu)}$ with $z\notin y+[0,n)^4$.

\begin{lemma}\label{lem:bpupcond}
Let $f\in\mathcal A'$ be real. There is a real $F_f\in\mathcal A^c$ with
$\E[f\mid c]=F_f\circ c$ $\mu'$-almost everywhere, and
\[
\begin{split}
\Var_{\mu'}(f)&=\mu'\bigl(\Var(f\mid c)\bigr)+\Var_{\mu^c}(F_f),\\
\mu^c\bigl((F_f-P^c_yF_f)^2\bigr)&=\mu'\bigl(\Var(\E[f\mid c]\mid\mathcal
G_y)\bigr)
\end{split}
\]
for every $y\in\Lambda_L$.
\end{lemma}

\begin{proof}
A $\sigma(c)$-measurable function is of the form $F\circ c$ with $F$ Borel on
$G^E$; let $F_f$ be such a function for $\E[f\mid c]$, real, with $\mu^c(F_f^2)
=\mu'(\E[f\mid c]^2)<\infty$. Let $\hat g$ be a gauge transformation of
$\Lambda_L$ and $g$ as in (B2), and let $\psi$ be bounded on $G^E$. The
invariance of $\mu'$ under $g$ and $f\circ g^{-1}=f$ almost everywhere give
$\mu'(f\,\psi\circ\hat g\circ c)=\mu'(f\,\psi\circ c\circ g)=\mu'(f\,\psi
\circ c)$, so
\[
\mu^c(F_f\,\psi\circ\hat g)=\mu'(f\,\psi\circ\hat g\circ c)=\mu'(f\,\psi\circ
c)=\mu^c(F_f\,\psi),
\]
and the invariance of $\mu^c$ under $\hat g$ turns the left side into
$\mu^c((F_f\circ\hat g^{-1})\psi)$. As $\psi$ is arbitrary, $F_f\circ\hat
g^{-1}=F_f$ $\mu^c$-almost everywhere, so $F_f\in\mathcal A^c$. The first
identity is the decomposition of the variance along $\sigma(c)$, with
$\Var_{\mu'}(\E[f\mid c])=\Var_{\mu^c}(F_f)$. The proof of
Theorem~\ref{thm:bpdescent}(i) gives $\E[F_f\circ c\mid\mathcal G_y]=(P^c_y
F_f)\circ c$, so $\mu^c((F_f-P^c_yF_f)^2)=\mu'((\E[f\mid c]-\E[\E[f\mid c]
\mid\mathcal G_y])^2)$, which is the second identity.
\end{proof}

\begin{definition}\label{def:bpsplit}
For $n,n'\ge2$ and $C_A,C_B>0$, the \emph{split inequality}
$\mathrm S(n',n;C_A,C_B)$ for $(\mu',c)$ is
\[
\frac{\mu'(\Var(f\mid c))}{C_A}+\frac{\mathcal E^c_n(F_f)}{C_B}\le
\mathcal E'_{n'}(f)
\]
for every real $f\in\mathcal A'$, with $F_f$ as in Lemma~\ref{lem:bpupcond}.
The \emph{separate inequalities} are \textup{(A)} $\mu'(\Var(f\mid c))\le C_A
\mathcal E'_{n'}(f)$ and \textup{(B)} $\mathcal E^c_n(F_f)\le C_B\mathcal
E'_{n'}(f)$ for every real $f\in\mathcal A'$.
\end{definition}

By Lemma~\ref{lem:bpupcond}, $n^4\mathcal E^c_n(F_f)=\sum_y\mu'(\Var(\E[f\mid
c]\mid\mathcal G_y))$, so (B) bounds the coarse Dirichlet form of $\E[f\mid
c]$, and with it the term dropped in the proof of
Theorem~\ref{thm:bpdescent}(i), named in Remark~\ref{rem:bpdescent}. The
split inequality implies (A) and (B) with the same constants, since each of
its terms is at most $\mathcal E'_{n'}(f)$; (A) and (B) imply it with the
constants $2C_A$ and $2C_B$.

\begin{theorem}[the upward step]\label{thm:bpup}
Let $c$ be a block-spin map with blocks of side $b$, $n,n'\ge2$, $L\ge2n+4$
and $bL\ge2n'+4$ even, and $\mu'$ a gauge-invariant probability measure on
$G^{E'}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\mathrm S(n',n;C_A,C_B)$ holds for $(\mu',c)$ and $\mathrm
{BP}_{\mu^c}(n,\varpi_c)$ holds, then $\mathrm{BP}_{\mu'}(n',\varpi')$ holds
with
\[
\varpi'=\min\Bigl(\frac1{C_A},\frac{\varpi_c}{C_B}\Bigr).
\]
\item If \textup{(A)} and \textup{(B)} hold and $\mathrm{BP}_{\mu^c}(n,
\varpi_c)$ holds, then $\mathrm{BP}_{\mu'}(n',(C_A+C_B/\varpi_c)^{-1})$
holds.
\item If $\mathrm{BP}_{\mu'}(n',\varpi')$ holds, then \textup{(A)} holds with
$C_A=1/\varpi'$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $f\in\mathcal A'$ be real, $a=\mu'(\Var(f\mid c))$ and $e=\mathcal E^c_n
(F_f)$. By Lemma~\ref{lem:bpupcond} and $\mathrm{BP}_{\mu^c}(n,\varpi_c)$
for the real function $F_f\in\mathcal A^c$,
\[
\Var_{\mu'}(f)=a+\Var_{\mu^c}(F_f)\le a+\frac e{\varpi_c}.
\]
(i) The right side is $C_A\frac a{C_A}+\frac{C_B}{\varpi_c}\frac e{C_B}\le
\max(C_A,C_B/\varpi_c)\,\mathcal E'_{n'}(f)$, and $1/\max(C_A,C_B/\varpi_c)=
\varpi'$.

(ii) The right side is at most $(C_A+C_B/\varpi_c)\,\mathcal E'_{n'}(f)$.

(iii) $\mu'(\Var(f\mid c))\le\Var_{\mu'}(f)\le\mathcal E'_{n'}(f)/\varpi'$.
\end{proof}

The step composes along a tower of block-spin maps. Let $b\ge2$, $r\ge1$,
$K\ge1$, $L_0$ even and $L_j=b^jL_0$; for $1\le j\le K$ let $c_j$ be a
block-spin map of range $r$ with blocks of side $b$ from $\Lambda_{L_j}$ to
$\Lambda_{L_{j-1}}$. Given a gauge-invariant probability measure $\mu_K$ on
the links of $\Lambda_{L_K}$, put $\mu_{j-1}=(c_j)_*\mu_j$ for $j=K,\dots,1$;
each $\mu_j$ is gauge invariant (Sec.~\ref{ssec:bpblock}).

\begin{theorem}[the upward step across scales]\label{thm:bpuptower}
Let $n_0,\dots,n_K\ge2$ with $L_j\ge2n_j+4$. Suppose that
$\mathrm{BP}_{\mu_0}(n_0,\varpi_0)$ holds and that, for $1\le j\le K$,
$\mathrm S(n_j,n_{j-1};C_{A,j},C_{B,j})$ holds for $(\mu_j,c_j)$. Put
$\Gamma_j=\prod_{i=j}^KC_{B,i}$ and $\Gamma_{K+1}=1$. Then
$\mathrm{BP}_{\mu_K}(n_K,\varpi_K)$ holds with
\[
\varpi_K=\min\Bigl(\frac{\varpi_0}{\Gamma_1},\ \min_{1\le j\le K}\frac1{C_{A,j}
\Gamma_{j+1}}\Bigr).
\]
In particular, if $C_{A,j}\le C_A$ and $\Gamma_j\le\Gamma$ for all $j$, with
$\Gamma\ge1$, then $\varpi_K\ge\min(\varpi_0,1/C_A)/\Gamma$.
\end{theorem}

\begin{proof}
Let
\[
m_j=\min\Bigl(\frac{\varpi_0}{\prod_{i=1}^jC_{B,i}},\ \min_{1\le i\le j}
\frac1{C_{A,i}\prod_{l=i+1}^jC_{B,l}}\Bigr),
\]
so that $m_K=\varpi_K$, and $m_j=\min(1/C_{A,j},
m_{j-1}/C_{B,j})$ for $j\ge1$, with $m_0=\varpi_0$. If $\mathrm{BP}_{\mu_{j-1}}
(n_{j-1},m_{j-1})$ holds, Theorem~\ref{thm:bpup}(i) for $\mu'=\mu_j$, $c=c_j$
gives $\mathrm{BP}_{\mu_j}(n_j,m_j)$; induction on $j$ gives the claim. For
the last statement, $\varpi_0/\Gamma_1\ge\varpi_0/\Gamma$ and $C_{A,j}
\Gamma_{j+1}\le C_A\Gamma$, also for $j=K$ since $\Gamma\ge1$.
\end{proof}

Along the tuning this reduces $\mathrm{BP}(n_k,\varpi)$ to the condition at
the coarsest scale and the split inequality at every scale, for the measures
that the block-spin transformation produces from the tuned couplings.

\begin{corollary}[conditional bootstrap]\label{cor:bpuptuning}
Let $a_k=2^{-k}a_0$, let $n_0\ge2$, $\ell=n_0a_0$ and $n_k=2^kn_0$, so that
$n_ka_k=\ell$. For each $k$ let $\mathcal L_k$ be an infinite set of
integers $L=2^kL_0$ with $L_0$ even and $L_0\ge2n_0+4$; for $L\in\mathcal
L_k$ let $\mu_{k,L}$ be the Wilson measure of $\Lambda_L$ at $\beta_k$, let
$c_1,\dots,c_k$ be block-spin maps of range $r$ with blocks of side two as
above, with $L_j=2^jL_0$, and let $\mu^{(j)}_{k,L}$ be the measures of the
tower with $\mu^{(k)}_{k,L}=\mu_{k,L}$. Suppose that there are $\varpi_0>0$,
$C_A$ and $\Gamma\ge1$ such that for all $k$ and $L\in\mathcal L_k$:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item $\mathrm{BP}(n_0,\varpi_0)$ holds for $\mu^{(0)}_{k,L}$;
\item for $1\le j\le k$, $\mathrm S(n_j,n_{j-1};C_{A,j},C_{B,j})$ holds for
$(\mu^{(j)}_{k,L},c_j)$, with $C_{A,j}\le C_A$ and $\prod_{i=j}^kC_{B,i}\le
\Gamma$.
\end{enumerate}
Then $\mathrm{BP}(n_k,\varpi)$ holds for $\mu_{k,L}$ for all $k$ and
$L\in\mathcal L_k$, with $\varpi=\min(\varpi_0,1/C_A)/\Gamma$, and every
continuum limit as in Theorem~\ref{thm:avgtransfer} satisfies $\sigma(H)
\subset\{0\}\cup[16\varpi/(625e^2\ell),\infty)$.
\end{corollary}

\begin{proof}
$L\ge2^k(2n_0+4)\ge2n_k+4$, and likewise $L_j\ge2n_j+4$ on each torus of the
tower. Theorem~\ref{thm:bpuptower} with $K=k$ gives $\mathrm{BP}(n_k,
\varpi)$ for $\mu_{k,L}$, and Theorem~\ref{thm:avgtransfer} applies with
$n_ka_k=\ell$.
\end{proof}

The hypotheses are not proved for the tuned Wilson measures. Part of them is
contained in the conclusion. For straight-path maps $c_j$, whose composites
are straight-path maps of range one, and $L_0\ge2n_0+12$,
Corollary~\ref{cor:bpdescent} with $\ell_0=\ell$ turns $\mathrm{BP}(n_k,
\varpi)$ for all $k$ into $\mathrm{BP}(n_j+4,\varpi(\ell/(\ell+4a_j))^4)$ for
$\mu^{(j)}_{k,L}$, $0\le j\le k$, and by Theorem~\ref{thm:bpup}(iii) it
gives (A) at every step of the tower, with the cube sizes $n_j+4$; for $j=0$
Proposition~\ref{prop:bpcoarsezero} gives (H1) at the cube size $n_0+1$ when
$L_0\ge2n_0+6$. The split inequality with a
bounded product of the constants $C_{B,j}$ is not contained in the
conclusion as far as is proved here. For $\varphi\equiv1$ and the
straight-path maps every hypothesis of Theorem~\ref{thm:bpuptower} holds
with $\varpi_0=1$, $C_{A,j}=1$ and $\Gamma_j=1$ when $n_j=2n_{j-1}$; there
$\mu^c$ is again a product of Haar measures and the computation is exact.

\begin{proposition}[the product measure]\label{prop:bpuphaar}
Let $\varphi\equiv1$, so that $\mu'$ is the product of the Haar measures on
the links of $\Lambda_{bL}$, $b\ge2$, let $c$ be the straight-path map, and
let $n,n'\ge2$, $L\ge2n+4$ and $bL\ge2n'+4$ even.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\mu^c$ is the product of the Haar measures on the links of
$\Lambda_L$, and if $n'\ge bn$, then every real $f\in L^2(\mu')$, with
$\E[f\mid c]=F_f\circ c$, satisfies
\[
\mu'\bigl(\Var(f\mid c)\bigr)+\Bigl(\frac{bn}{n'}\Bigr)^4\mathcal E^c_n(F_f)
\le\mathcal E'_{n'}(f);
\]
so $\mathrm S(n',n;1,(n'/(bn))^4)$ holds.
\item There is a real $f\in\mathcal A'$ with $\E[f\mid c]=0$ and
$\mu'(\Var(f\mid c))=(1+2/n')^{-1}\mathcal E'_{n'}(f)>0$. For every $\eta>0$
there is $L_*$ such that for every $L\ge L_*$ there is a real $f\in\mathcal
A'$ with $\E[f\mid c]=f$ and $\mathcal E^c_n(F_f)\ge((n'/(bn))^4-\eta)\,
\mathcal E'_{n'}(f)>0$. So constants for which \textup{(A)}, \textup{(B)} or
$\mathrm S(n',n;C_A,C_B)$ hold for all $L$ in an infinite set satisfy
$C_A\ge(1+2/n')^{-1}$ and $C_B\ge(n'/(bn))^4$.
\item For $n'=bn$, Theorem~\ref{thm:bpup}\textup{(i)} with
$\mathrm{BP}_{\mu^c}(n,1)$ gives $\mathrm{BP}_{\mu'}(bn,1)$, while
Theorem~\ref{thm:bpup}\textup{(ii)} with $\mathrm{BP}_{\mu^c}(n,1)$ and any
constants valid for all $L$ in an infinite set gives a constant at most
$(1+2/n')/(2+2/n')$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Every link of $\Lambda_{bL}$ lies on at most one of the paths $\pi(e)$ of
$b$ links that $c$ multiplies, $e\in E$, and for $T\subset E$ write $\pi(T)=
\bigcup_{e\in T}\pi(e)$. The coarse links are products over disjoint sets of
independent Haar variables, so $\mu^c$ is the product of the Haar measures.
Decompose $f=\sum_{S'\subset E'}f_{S'}$ as in the proof of
Proposition~\ref{prop:avgsup}(ii) for $\mu'$.

\emph{Step 1: $\E[f_{S'}\mid c]=0$ unless $S'=\pi(T)$ for some $T\subset E$,
and $F_T=\E[f_{\pi(T)}\mid c]$ is a function of $c$ in the component $T$ of
the decomposition for $\mu^c$.} If $S'$ contains a link $e'$ that lies on
no path, $U_{e'}$ is independent of the $\sigma$-algebra $\mathcal H$
generated by $c$ and the other links, and $\E[f_{S'}\mid\mathcal H]=\int
f_{S'}\,dU_{e'}=0$. If $S'$ contains a link $e'\in\pi(e)$ and $\pi(e)\not
\subset S'$, pick $e''\in\pi(e)\setminus S'$. In the product $c_e$ the link
$U_{e''}$ enters once, between products of other links, so by the invariance
of Haar measure under translations $c_e$ is a Haar variable independent of
all links other than $U_{e''}$. Hence the links of $\pi(e)\setminus\{e''\}$
are independent of the $\sigma$-algebra $\mathcal H$ generated by $c_e$ and
the links outside $\pi(e)$, which contains $\sigma(c)$, and $\E[f_{S'}\mid
\mathcal H]$ is the integral of $f_{S'}$ over the links of $\pi(e)\setminus
\{e''\}$; integrating first over $U_{e'}$ gives zero. In both cases $\E[f_{
S'}\mid c]=\E[\E[f_{S'}\mid\mathcal H]\mid c]=0$. For $S'=\pi(T)$, the links
of $\pi(T)$ and the coarse links of $T$ are independent of the coarse links
of $E\setminus T$, so $F_T$ depends only on $c_T$. For $e\in T$, the links of
$\pi(e)$ are independent of those of $\pi(T\setminus\{e\})$, which determine
$c_{T\setminus\{e\}}$, so $\E[F_T\circ c\mid c_{T\setminus\{e\}}]=\E[f_{\pi(
T)}\mid c_{T\setminus\{e\}}]=0$ after integration over the links of $\pi(e)$;
as $\mu^c$ is a product measure, this says that $F_T$ has Haar mean zero in
each variable $c_e$, $e\in T$. Moreover $\lVert F_T\rVert_2\le\lVert
f_{\pi(T)}\rVert_2$, and $F_\emptyset=f_\emptyset$.

\emph{Step 2: the two sides.} By Step 1, $F_f=\sum_TF_T$ is the
decomposition of $F_f$ for $\mu^c$, $\mu'(\E[f\mid c]^2)=\sum_T\lVert F_T
\rVert_2^2$ and
\[
\mu'\bigl(\Var(f\mid c)\bigr)=\sum_{S'\notin\pi(\cdot)}\lVert f_{S'}
\rVert_2^2+\sum_{T\ne\emptyset}\bigl(\lVert f_{\pi(T)}\rVert_2^2-\lVert F_T
\rVert_2^2\bigr),
\]
where the first sum runs over the sets $S'$ not of the form $\pi(T)$. By the
proof of Proposition~\ref{prop:avgsup}(ii), $n'^4\mathcal E'_{n'}(f)$ is
$\sum_{S'}\lVert f_{S'}\rVert_2^2N'(S')$ and $n^4\mathcal E^c_n(F_f)=\sum_T
\lVert F_T\rVert_2^2N^c(T)$, where $N'(S')$ is the number of $x'\in
\Lambda_{bL}$ with $V'_{x'}\cap S'\ne\emptyset$ and $N^c(T)$ the number of
$y\in\Lambda_L$ with $V_y\cap T\ne\emptyset$. For $S'\ne\emptyset$, $N'(S')
\ge n'^4$, since a link lies in $n'^4$ cubes.

\emph{Step 3: $N'(\pi(T))\ge b^4N^c(T)$.} Let $V_y\cap T\ne\emptyset$, with
$(z,\nu)\in T$ and $z=y+d$, $d\in[0,n)^4$ modulo $L$. For $w\in[0,b)^4$ put
$x'=by-w$ modulo $bL$. Then $bz-x'=bd+w\in[0,bn)^4\subset[0,n')^4$, so the
first link $(bz,\nu)$ of $\pi(z,\nu)$ lies in $V'_{x'}$. The map $(y,w)
\mapsto by-w$ is injective: if $by-w\equiv by_2-w_2$ modulo $bL$, then
$w-w_2$ is divisible by $b$ with entries in $(-b,b)$, so $w=w_2$ and $y\equiv
y_2$ modulo $L$.

\emph{Step 4.} The left side of (i) is the sum of $\lVert f_{S'}
\rVert_2^2$ over $S'\notin\pi(\cdot)$ and of
\[
\begin{split}
&\bigl(\lVert f_{\pi(T)}\rVert_2^2-\lVert F_T\rVert_2^2\bigr)+\lVert F_T
\rVert_2^2\,\frac{b^4N^c(T)}{n'^4}\\
&\qquad\le\lVert f_{\pi(T)}\rVert_2^2\max\Bigl(1,\frac{b^4N^c(T)}{n'^4}
\Bigr)
\end{split}
\]
over $T\ne\emptyset$, by $\lVert F_T\rVert_2\le\lVert f_{\pi(T)}\rVert_2$.
By Steps 2 and 3 each term is at most the corresponding term $\lVert
f_{S'}\rVert_2^2N'(S')/n'^4$ of $\mathcal E'_{n'}(f)$.

(ii) Let $h$ be a real class function with Haar mean zero and $\int h^2dU=1$,
as in the proof of Proposition~\ref{prop:bpsharp}. For a plaquette $p$ of
$\Lambda_{bL}$, $f=h(U_p)$ is gauge invariant and its decomposition has the
single term $S'=p$, the four links of $p$. A nonempty set $\pi(T)$ contains,
with each link $(x,\nu)$, the link $(x+e_\nu,\nu)$ or $(x-e_\nu,\nu)$,
because $b\ge2$, and $p$ does not; so $\E[f\mid c]=0$ and $\mu'(\Var(f\mid
c))=1$. By the count in the proof of Proposition~\ref{prop:bpscales}(ii),
$N'(p)=n'^4+2n'^3$, so $\mathcal E'_{n'}(f)=1+2/n'$.

For the second function let $R\ge2$, $L\ge R+1$, and let $F=\prod_{P\in Q}h(
U_P)$ be the function of the proof of Proposition~\ref{prop:bpsharp} on
$\Lambda_L$, with $Q$ the plaquettes of the plane $\{0,1\}$ with base point
in $[0,R)^4$ and even coordinates $0$ and $1$, and $T$ the union of their
links; its decomposition has the single term $T$, $\lVert F\rVert_2=1$, and
$N^c(T)\ge(R-1)^4$ by that proof. Put $f=F\circ c$, gauge invariant by (B2),
with $\E[f\mid c]=f$ and $F_f=F$. For $P\in Q$, $c_P$, the holonomy of $c$
around $P$, is the product of the $4b$ links of $\pi$ of the four links of
$P$, each entering once; integrating $h(c_P)$ over any one of them gives
$\int h\,dU=0$, and distinct $P\in Q$ involve disjoint links, so the
decomposition of $f$ has the single term $\pi(T)$ and $\lVert f\rVert_2=1$.
The base points of the links of $T$ lie in $[0,R]^4$, those of $\pi(T)$ in
$[0,bR+b-1]^4$, and a cube $V'_{x'}$ meets $\pi(T)$ only if $x'\in[-(n'-1),
bR+b-1]^4$ modulo $bL$; so $N'(\pi(T))\le(bR+b+n'-1)^4$. Hence
\[
\frac{\mathcal E^c_n(F)}{\mathcal E'_{n'}(f)}=\Bigl(\frac{n'}n\Bigr)^4\frac{
N^c(T)}{N'(\pi(T))}\ge\Bigl(\frac{n'}n\Bigr)^4\Bigl(\frac{R-1}{bR+b+n'-1}
\Bigr)^4,
\]
which tends to $(n'/(bn))^4$ as $R\to\infty$. Choose $R$ with the right side
at least $(n'/(bn))^4-\eta$ and $L_*=R+1$. The first function bounds the
constant in (A) and in the first term of $\mathrm S$, which it does not see
in the second term; the second bounds the constant in (B) and in the second
term of $\mathrm S$, as $\mu'(\Var(f\mid c))=0$ for it.

(iii) By (i) and Proposition~\ref{prop:avgsup}(ii), Theorem~\ref{thm:bpup}(i)
applies with $C_A=C_B=1$ and $\varpi_c=1$. By (ii), with $n'=bn$,
Theorem~\ref{thm:bpup}(ii) gives $(C_A+C_B)^{-1}\le((1+2/n')^{-1}+1)^{-1}$.
\end{proof}

In the proof of (i) the fine Dirichlet form pays each term of the
decomposition once: a component $f_{S'}$ that is not a union of paths
contributes only to the fibre term, and a component $f_{\pi(T)}$ splits into
its fibre part and its image $F_T$ in proportions that add up to its norm.
The separate inequalities charge the whole Dirichlet form to each term. Over
many scales this costs a factor that grows with the number of scales.

\begin{corollary}[the separate inequalities across scales]\label{cor:bpupseparate}
Let $\varphi\equiv1$, $b\ge2$, $K\ge1$, $0<\ell_0\le\ell$, $a_j=b^{-j}a_0$ and
$n_0,\dots,n_K\ge2$ with $\ell_0\le n_ja_j\le\ell$ and $L_j\ge2n_j+4$. Let
$c_j$ be the straight-path maps of the tower above, and suppose that for $1\le j\le K$
the inequalities \textup{(A)} and \textup{(B)} hold for $(\mu_j,c_j)$ with
cube sizes $(n_j,n_{j-1})$ and constants $C_{A,j}$, $C_{B,j}$, for all $L_0$
in an infinite set. Let $\psi_0>0$ and $\psi_j=(C_{A,j}+C_{B,j}/
\psi_{j-1})^{-1}$, the constant that Theorem~\ref{thm:bpup}\textup{(ii)}
gives at the scale $j$ from $\mathrm{BP}_{\mu_0}(n_0,\psi_0)$. Then
\[
\psi_K\le\frac2K\Bigl(\frac\ell{\ell_0}\Bigr)^4,
\]
while $\mathrm{BP}_{\mu_K}(n_K,1)$ holds on every torus. With $n_j=b^jn_0$,
the split inequalities $\mathrm S(n_j,n_{j-1};1,1)$ hold, and
Theorem~\ref{thm:bpuptower} with $\mathrm{BP}_{\mu_0}(n_0,1)$ gives
$\mathrm{BP}_{\mu_K}(n_K,1)$.
\end{corollary}

\begin{proof}
Unrolling the recursion and dropping the term with $\psi_0$,
\[
\frac1{\psi_K}\ge\sum_{j=1}^KC_{A,j}\prod_{i=j+1}^KC_{B,i}.
\]
Each $\mu_j$ is a product of Haar measures, so by
Proposition~\ref{prop:bpuphaar}(ii), $C_{A,j}\ge(1+2/n_j)^{-1}\ge\frac12$ and
$C_{B,i}\ge(n_i/(bn_{i-1}))^4$. The product telescopes:
\[
\prod_{i=j+1}^K\frac{n_i}{bn_{i-1}}=\frac{n_K}{b^{K-j}n_j}=\frac{n_Ka_K}
{n_ja_j}\ge\frac{\ell_0}\ell .
\]
So $1/\psi_K\ge\frac K2(\ell_0/\ell)^4$. $\mathrm{BP}(n_K,1)$ is
Proposition~\ref{prop:avgsup}(ii), and the last statement is
Proposition~\ref{prop:bpuphaar}(i) with Theorem~\ref{thm:bpuptower}, with
$C_{A,j}=1$ and $\Gamma_j=1$.
\end{proof}

\begin{remark}[what the upward step gives and what it
needs]\label{rem:bpup}
Proved: for every block-spin map and every gauge-invariant measure, the split
inequality $\mathrm S(n',n;C_A,C_B)$ and $\mathrm{BP}$ for the law of the
block variables give $\mathrm{BP}(n',\min(1/C_A,\varpi_c/C_B))$ for the fine
measure, and the fibre inequality (A) is implied by $\mathrm{BP}$ for the
fine measure (Theorem~\ref{thm:bpup}); along a tower of block-spin maps the
constant after $K$ steps is controlled by the constants $C_{A,j}$ and the
products of the $C_{B,j}$ (Theorem~\ref{thm:bpuptower}); along the tuning,
the condition at the coarsest scale (H1), which a proof of $\mathrm{BP}(n_k,
\varpi)$ has to contain by Corollary~\ref{cor:bpdescent}, and the split
inequality at every scale (H2) give $\mathrm{BP}(n_k,\varpi)$ with an
explicit $\varpi$ and the conclusion of Theorem~\ref{thm:avgtransfer}
(Corollary~\ref{cor:bpuptuning}). For the product of Haar measures and the
straight-path map, $\mathrm S(n',n;1,(n'/(bn))^4)$ holds for $n'\ge bn$, the
constants are the best ones uniform in the torus, and the tower reproduces
$\mathrm{BP}(n,1)$ at every scale (Proposition~\ref{prop:bpuphaar}). The
separate inequalities (A) and (B) of Remark~\ref{rem:bpdescent}, composed
through Theorem~\ref{thm:bpup}(ii), give after $K$ scales of physical cube
size between $\ell_0$ and $\ell$ at most $2(\ell/\ell_0)^4/K$, already for
the product of Haar measures, where the condition holds with constant one
(Corollary~\ref{cor:bpupseparate}); a bootstrap across the scales of the
tuning has to use the split form.

Not proved: (H1) and (H2) for the tuned Wilson measures; the split
inequality, with $C_B$ close to $(n'/(bn))^4$, for the Wilson measure
outside the strong-coupling range, for $\U(1)$ at $\beta\ne0$, and for
$\SU(2)$ at weak coupling on calm fibres; Sec.~\ref{ssec:bprefine}
proves it, with the constants of the product measure, for the Haar
refinements, which are not Wilson measures, and
Sec.~\ref{ssec:bpsplitstrong} proves it for the Wilson measure at strong
coupling, with constants within factors $1+O(\beta)$ of those
(Theorem~\ref{thm:bpsplitstrong}). The proof of Proposition~\ref{prop:bpuphaar} uses the
orthogonal decomposition of the product measure, in which the components of
$f$ that the fibre and the coarse field see are orthogonal; for an
interacting measure they are not, and the term dropped in the proof of
Theorem~\ref{thm:bpdescent}(i), the information that the fine field outside
a fine cube carries on the block variables inside the coarse cube beyond
the coarse field outside it, vanishes for the product measure and its Haar
refinements (Proposition~\ref{prop:bpfinesplit}(ii),
Lemma~\ref{lem:bprefine}(ii)), is bounded at strong coupling by a factor $q^2$
of order $\beta^2$ times the coarse form of the refinement
(Theorem~\ref{thm:bpexterior}), and is not
bounded here for any other measure. Theorem~\ref{thm:eightlinkuniform} and
Proposition~\ref{prop:chartfolds} concern bounds uniform in the conditioning
on block variables, while (A) and $\mathrm S$ are posed in the mean over
$\mu'$, so they do not decide them. Neither $\mathrm{BP}$ along the tuning
nor the mass gap is proved here.
\end{remark}

\subsection{Haar refinements}\label{ssec:bprefine}

This subsection proves the split inequality, with the constants of
Proposition~\ref{prop:bpuphaar}(i), for a class of interacting measures:
those whose conditional law given the block variables of the straight-path
map is the Haar law of the fibres, while the law of the block variables is
an arbitrary gauge-invariant measure. Along a tower of such refinements the
upward step carries the condition at the coarsest scale to every finer
scale without loss. The proof rests on an exact splitting of the fine
Dirichlet form into a fibre form and a coarse form, valid for every
measure; for a general measure the coarse form is reduced by the
information that the fine field outside a fine cube carries on the block
variables, and the Wilson measure at $\beta\ne0$ is not a refinement.

Throughout, $c$ is the straight-path map with blocks of side $b\ge2$ from
$\Lambda_{bL}$ to $\Lambda_L$, $\pi(e)$ is the path of the $b$ links that
$c$ multiplies for $e\in E$, and $E'_0=E'\setminus\bigcup_{e\in E}\pi(e)$ is
the set of links on no path. A gauge transformation acts by $(gU)_{(x,\mu)}
=g(x)U_{(x,\mu)}g(x+e_\mu)^{-1}$, and $\lambda_S$ denotes the product of
the Haar measures on $G^S$. For $W\in G$ and $m\ge1$ let $\nu^{(m)}_W$ be the
law of $(U_1,\dots,U_m)$ with $U_1,\dots,U_{m-1}$ independent Haar
variables and $U_m=(U_1\cdots U_{m-1})^{-1}W$, the uniform law on the
tuples with product $W$. For $V\in G^E$ let $\nu_V$ be the product of the
laws $\nu^{(b)}_{V_e}$ of the links of $\pi(e)$, taken in their order along
the path, over $e\in E$, and of $\lambda_{E'_0}$; then $c=V$ holds
$\nu_V$-almost surely.

\begin{lemma}\label{lem:bpfibrelaw}
Let $W\in G$ and $m\ge2$, and let $(U_1,\dots,U_m)$ have law $\nu^{(m)}_W$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Any $m-1$ of the $U_k$ are independent Haar variables, and so are the
partial products $A_k=U_1\cdots U_k$, $1\le k\le m-1$.
\item For $h_0,\dots,h_m\in G$ the law of $(h_{k-1}U_kh_k^{-1})_{k\le m}$
is $\nu^{(m)}_{h_0Wh_m^{-1}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For the coordinates $k\ne m$ this is the definition. Leave out $U_i$
with $i<m$ and condition on the $U_k$ with $k\ne i,m$. Then $U_m=QU_i^{-1}
R$ with $Q,R$ fixed, and $U_m$ is a Haar variable independent of the
conditioning variables, by the invariance of Haar measure under
$U\mapsto U^{-1}$ and under translations. The map $(U_1,\dots,U_{m-1})
\mapsto(A_1,\dots,A_{m-1})$ is the composite of the translations $A_k=
A_{k-1}U_k$, $A_0=I$, so the $A_k$ are independent Haar variables.

(ii) The variables $h_{k-1}U_kh_k^{-1}$, $k\le m-1$, are independent Haar
variables, and the product of all $m$ of them is $h_0Wh_m^{-1}$.
\end{proof}

\begin{definition}\label{def:bprefine}
For a probability measure $\varrho$ on $G^E$, the \emph{Haar refinement}
of $\varrho$ along $c$ is the probability measure $R(\varrho)=\int\varrho
(dV)\,\nu_V$ on $G^{E'}$.
\end{definition}

For $x'\in\Lambda_{bL}$ write $\mathcal F_{x'}$ for the $\sigma$-algebra of
the links outside $V'_{x'}$, $\mathcal H_{x'}=\mathcal F_{x'}\vee\sigma(c)$,
and $T(x')$ for the set of $e\in E$ with $\pi(e)\cap V'_{x'}\ne\emptyset$.
A link of $\pi(e)$ with $e\notin T(x')$ lies outside $V'_{x'}$, so
$\sigma(c_{E\setminus T(x')})\subset\mathcal F_{x'}$. For a probability
measure $\varrho$ on $G^E$ and $T\subset E$ let $P^\varrho_T$ be the
conditional expectation under $\varrho$ given the coarse links outside $T$.
Every site of $\Lambda_{bL}$ that is not a block corner $by$ and lies on a
path is an inner point $s=by+ke_\nu$, $1\le k\le b-1$, of exactly one path
$\pi(y,\nu)$. For a configuration $U$ let $g_U$ be the gauge transformation
equal to the partial product $U_{(by,\nu)}U_{(by+e_\nu,\nu)}\cdots
U_{(by+(k-1)e_\nu,\nu)}$ at each such inner point and to $I$ at all other
sites, put $M(U)=(g_UU)_{E'_0}$, and let $\Theta(V,m)\in G^{E'}$, for $V\in
G^E$ and $m\in G^{E'_0}$, have the links $I,\dots,I,V_e$ along each path
$\pi(e)$ and $m$ on $E'_0$.

\begin{lemma}\label{lem:bprefine}
Let $\varrho$ be a gauge-invariant probability measure on $G^E$ and
$\mu'=R(\varrho)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\mu'$ is gauge invariant, $c_*\mu'=\varrho$, and the conditional law of
$U$ given $c$ is $\nu_{c(U)}$. $R(\lambda_E)=\lambda_{E'}$, and if $\varrho$
has density $r$ with respect to $\lambda_E$, then $\mu'$ has density $r\circ
c$ with respect to $\lambda_{E'}$.
\item For every $x'$ and every $f\in L^2(\mu')$, $\E[\E[f\mid\mathcal F_{x'}]
\mid c]=(P^\varrho_{T(x')}F)\circ c$, where $\E[f\mid c]=F\circ c$.
\item $g_UU=\Theta(c(U),M(U))$; under $\mu'$, $M$ is independent of $c$ and
of the partial products along the paths, with law $\lambda_{E'_0}$; and every
$f\in\mathcal A'$ satisfies $f=\tilde f(c,M)$ $\mu'$-almost everywhere for a
Borel function $\tilde f$ on $G^E\times G^{E'_0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $g$ be a gauge transformation of $\Lambda_{bL}$ and $\hat g(y)=
g(by)$. By Lemma~\ref{lem:bpfibrelaw}(ii) with $h_k=g(by+ke_\nu)$ on each
path $\pi(y,\nu)$, and by the invariance of $\lambda_{E'_0}$, the image of
$\nu_V$ under $g$ is $\nu_{\hat gV}$; hence the image of $\mu'$ is $\int
\varrho(dV)\nu_{\hat gV}$, which is $\mu'$ because $\varrho$ is invariant
under $\hat g$. As $c=V$ holds $\nu_V$-almost surely, $\mu'(\psi(c)k)=\int
\varrho(dV)\psi(V)\nu_V(k)$ for bounded Borel $\psi,k$, which gives the law of
$c$ and the conditional law. Under $\lambda_{E'}$ the links of a path
satisfy: $U_b$ is a Haar variable independent of $U_1,\dots,U_{b-1}$, hence
so is $U_1\cdots U_b$, and given $U_1,\dots,U_{b-1}$ and the product the last
link is determined; so $\lambda_{E'}=\int\lambda_E(dV)\nu_V$. The last claim
follows, since $\int r(V)\lambda_E(dV)\nu_V=(r\circ c)\int\lambda_E(dV)
\nu_V$.

(ii) Let $T=T(x')$ and $\mathcal F=\mathcal F_{x'}$. Under $\nu_V$ the links
outside $V'_{x'}$ are independent families: the links of $\pi(e)$ for $e
\notin T$, with law $\nu^{(b)}_{V_e}$; for $e\in T$, the links of $\pi(e)$
outside $V'_{x'}$, a proper subset of the path, which are independent Haar
variables by Lemma~\ref{lem:bpfibrelaw}(i); and the links of $E'_0$ outside
$V'_{x'}$, with Haar law. So for bounded $\mathcal F$-measurable $k$,
$\nu_V(k)=\kappa(V_{E\setminus T})$ depends only on $V_{E\setminus T}$, and
for bounded Borel $\psi$ on $G^E$,
\[
\mu'(k\,\psi\circ c)=\int\varrho(dV)\psi(V)\kappa(V_{E\setminus T})=
\mu'\bigl(k\,(P^\varrho_T\psi)\circ c\bigr).
\]
By density this holds for $k\in L^2(\mathcal F)$. With $k=\E[f\mid
\mathcal F]$, and since $(P^\varrho_T\psi)\circ c$ is $\mathcal
F$-measurable,
\[
\begin{split}
\mu'(\E[f\mid\mathcal F]\,\psi\circ c)&=\mu'\bigl(f\,(P^\varrho_T\psi)\circ
c\bigr)\\
&=\varrho(F\,P^\varrho_T\psi)=\varrho\bigl((P^\varrho_TF)\psi\bigr),
\end{split}
\]
which is the claim.

(iii) On each path $\pi(y,\nu)$ with links $U_1,\dots,U_b$ and partial
products $A_k$, $A_0=I$, the transformed links are $A_{k-1}U_kA_k^{-1}=I$
for $k\le b-1$ and $A_{b-1}U_b=c_{(y,\nu)}$, since $g_U=I$ at the block
corners; this is the first claim. Under $\nu_V$ the partial products along
the paths and the links of $E'_0$ are independent Haar variables
(Lemma~\ref{lem:bpfibrelaw}(i)), and given the partial products each
$M_{e'}$, $e'\in E'_0$, is a translate on both sides of $U_{e'}$ by fixed
elements; so given $V$ and the partial products, $M$ has law
$\lambda_{E'_0}$, for every $V$. For $f\in\mathcal A'$ let $\bar f(U)=
\int f(gU)\,dg$, the integral over the Haar measure of the compact gauge
group, where it converges absolutely, and $\bar f(U)=0$ elsewhere. Since
$\mu'$ is gauge invariant, $\iint\lvert f(gU)-f(U)\rvert\,dg\,d\mu'=\int
\lVert f\circ g-f\rVert_{L^1(\mu')}dg=0$, so $\bar f=f$ almost everywhere,
and $\bar f(hU)=\bar f(U)$ for every gauge transformation $h$ and every
$U$. Hence $f=\bar f(g_UU)=\bar f(\Theta(c,M))$ almost everywhere, and
$\tilde f=\bar f\circ\Theta$.
\end{proof}

The following splitting holds for every measure. Write $\Pi_{\mathcal B}$
for the conditional expectation given a $\sigma$-algebra $\mathcal B$ under
the measure at hand, and put
\[
\Phi(f)=\frac1{n'^4}\sum_{x'\in\Lambda_{bL}}\mu'\bigl(\Var(f\mid\mathcal
H_{x'})\bigr),
\]
the Dirichlet form of the cube dynamics on the fibres of $c$, which
resamples the links of a fine cube given the links outside it and the block
variables.

\begin{proposition}[the fine form splits]\label{prop:bpfinesplit}
Let $\mu'$ be a gauge-invariant probability measure on $G^{E'}$, $\mu^c=
c_*\mu'$, $n'\ge2$ and $bL\ge2n'+4$ even.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every real $f\in L^2(\mu')$, with $\E[f\mid c]=F_f\circ c$,
\[
\begin{split}
\mathcal E'_{n'}(f)&=\Phi(f)+\frac1{n'^4}\sum_{x'}\mu'\bigl((\Pi_{\mathcal
H_{x'}}f-\Pi_{\mathcal F_{x'}}f)^2\bigr)\\
&\ge\Phi(f)+\frac1{n'^4}\sum_{x'}\mu'\bigl((F_f\circ c-\Pi_{\sigma(c)}
\Pi_{\mathcal F_{x'}}f)^2\bigr).
\end{split}
\]
\item For every real $F\in L^2(\mu^c)$,
\[
\begin{split}
\mathcal E'_{n'}(F\circ c)={}&\frac1{n'^4}\sum_{x'}\mu^c\bigl((F-P^{\mu^c}
_{T(x')}F)^2\bigr)\\
&-\frac1{n'^4}\sum_{x'}\mu'\bigl((\Pi_{\mathcal F_{x'}}(F\circ c)-(P^{\mu^c}
_{T(x')}F)\circ c)^2\bigr).
\end{split}
\]
\end{enumerate}
In particular, if $\Phi(f)\ge\mu'(\Var(f\mid c))/C_A$ and the last sum in
\textup{(i)} is at least $n'^4\mathcal E^c_n(F_f)/C_B$ for every real $f\in
\mathcal A'$, then $\mathrm S(n',n;C_A,C_B)$ holds for $(\mu',c)$.
\end{proposition}

\begin{proof}
(i) Since $\mathcal F_{x'}\subset\mathcal H_{x'}$, $f-\Pi_{\mathcal
H_{x'}}f$ is orthogonal to $\Pi_{\mathcal H_{x'}}f-\Pi_{\mathcal F_{x'}}f$,
and $\mu'((f-P'_{x'}f)^2)=\mu'(\Var(f\mid\mathcal H_{x'}))+\mu'((\Pi_{\mathcal
H_{x'}}f-\Pi_{\mathcal F_{x'}}f)^2)$. The projection $\Pi_{\sigma(c)}$ does not
increase the norm, and $\Pi_{\sigma(c)}\Pi_{\mathcal H_{x'}}=\Pi_{\sigma(c)}$
because $\sigma(c)\subset\mathcal H_{x'}$.

(ii) For bounded $\psi$ of the coarse links outside $T=T(x')$, $\mu'((F\circ
c)(\psi\circ c))=\mu^c(F\psi)=\mu^c((P^{\mu^c}_TF)\psi)$, so $\Pi_{\sigma(c_{E
\setminus T})}(F\circ c)=(P^{\mu^c}_TF)\circ c$. As $\sigma(c_{E\setminus T})
\subset\mathcal F_{x'}$, Pythagoras' theorem gives $\mu'((F\circ c-(P^{\mu^c}
_TF)\circ c)^2)=\mu'((F\circ c-\Pi_{\mathcal F_{x'}}(F\circ c))^2)+\mu'((\Pi_{
\mathcal F_{x'}}(F\circ c)-(P^{\mu^c}_TF)\circ c)^2)$. The last statement
follows from (i).
\end{proof}

The two conditions of the last statement bound disjoint parts of the fine
form, so, unlike (A) and (B) of Definition~\ref{def:bpsplit}, they give the
split inequality with their own constants. The term subtracted in (ii) is the
information that the fine field outside $V'_{x'}$ carries on $F$ beyond the
block variables of the links whose paths avoid $V'_{x'}$, the exact form of
the term dropped in the proof of Theorem~\ref{thm:bpdescent}(i) and named in
Remark~\ref{rem:bpdescent}. By Lemma~\ref{lem:bprefine}(ii) it vanishes for
a Haar refinement, which therefore has, among all measures with the same law
of the block variables, the largest fine Dirichlet form on every function
of the block variables.

\begin{theorem}[the split inequality for Haar refinements]\label{thm:bprefine}
Let $\varrho$ be a gauge-invariant probability measure on $G^E$, $\mu'=
R(\varrho)$, and $n,n'\ge2$ with $n'\ge bn$, $L\ge2n+4$ and $bL\ge2n'+4$
even. Then $\mu^c=\varrho$, every real $f\in\mathcal A'$ satisfies
\[
\Phi(f)\ge\mu'\bigl(\Var(f\mid c)\bigr),\qquad\mathcal E'_{n'}(f)\ge\Phi(f)
+\Bigl(\frac{bn}{n'}\Bigr)^4\mathcal E^c_n(F_f),
\]
and $\mathrm S(n',n;1,(n'/(bn))^4)$ holds for $(\mu',c)$. Constants for which
$\mathrm S(n',n;C_A,C_B)$ or \textup{(A)} holds satisfy $C_A\ge(1+2/n')^{-1}$.
\end{theorem}

\begin{proof}
$\mu^c=\varrho$ by Lemma~\ref{lem:bprefine}(i). \emph{The coarse term.} By
Proposition~\ref{prop:bpfinesplit}(i) and Lemma~\ref{lem:bprefine}(ii),
\[
\mathcal E'_{n'}(f)\ge\Phi(f)+\frac1{n'^4}\sum_{x'}\varrho\bigl((F_f-P^\varrho
_{T(x')}F_f)^2\bigr).
\]
For $y\in\Lambda_L$ and $w\in[0,b)^4$ let $x'=by-w$. By Step~3 of the proof
of Proposition~\ref{prop:bpuphaar}, the map $(y,w)\mapsto by-w$ is a
bijection onto $\Lambda_{bL}$ and $V'_{x'}$ contains the first link of
$\pi(z,\nu)$ for every $z\in y+[0,n)^4$, because $n'\ge bn$; so $V_y\subset
T(x')$, the coarse links outside $T(x')$ lie outside $V_y$, $P^\varrho_
{T(x')}=P^\varrho_{T(x')}P^c_y$, and by Pythagoras' theorem $\varrho((F-
P^\varrho_{T(x')}F)^2)\ge\varrho((F-P^c_yF)^2)$. Summing over $(y,w)$, the last sum is at least $b^4
\sum_y\varrho((F_f-P^c_yF_f)^2)=b^4n^4\mathcal E^c_n(F_f)$.

\emph{The fibre term.} Let $\tilde f$ and $M$ be as in
Lemma~\ref{lem:bprefine}(iii). Under $\mu'$ the pair $(c,M)$ has law $\varrho
\otimes\lambda_{E'_0}$, so the decomposition of the proof of
Proposition~\ref{prop:avgsup}(ii), in the variables $m\in G^{E'_0}$ with $V$
as a parameter, writes $\tilde f=\sum_{B\subset E'_0}\tilde f_B$, where
$\tilde f_B(V,m)$ depends on $m$ only through $m_B$ and has integral zero in
each $m_{e'}$, $e'\in B$; the terms are orthogonal in $L^2(\varrho\otimes
\lambda_{E'_0})$, $\E[f\mid c]=\tilde f_\emptyset(c)$, and $\mu'(\Var(f\mid
c))=\sum_{B\ne\emptyset}\lVert\tilde f_B\rVert^2$. Fix $x'$, let $J=E'_0\cap
V'_{x'}$, and let $\mathcal G$ be the $\sigma$-algebra generated by $c$, the
partial products along all paths and the links of $E'_0\setminus J$. Each
link of a path is a function of $c$ and of the partial products along its
path, so $\mathcal H_{x'}\subset\mathcal G$, and $M_{E'_0\setminus J}$ is
$\mathcal G$-measurable. Given $\mathcal G$, the links of $J$ are
independent Haar variables, by Lemma~\ref{lem:bprefine}(i) and
Lemma~\ref{lem:bpfibrelaw}(i), and $M_J$ is
their translate on both sides by $\mathcal G$-measurable elements; so $M_J$
has law $\lambda_J$ and is independent of $\mathcal G$, and $\E[f\mid
\mathcal G]=\int\tilde f(c,m_J,M_{E'_0\setminus J})\,\lambda_J(dm_J)=
\sum_{B\cap J=\emptyset}\tilde f_B(c,M)$. Hence
\[
\mu'\bigl(\Var(f\mid\mathcal H_{x'})\bigr)\ge\mu'\bigl(\Var(f\mid\mathcal G)
\bigr)=\sum_{B\cap J\ne\emptyset}\lVert\tilde f_B\rVert^2 .
\]
A link lies in $n'^4$ of the sets $V'_{x'}$, so summing over $x'$ gives
$n'^4\Phi(f)\ge n'^4\sum_{B\ne\emptyset}\lVert\tilde f_B\rVert^2$.

\emph{The constant $C_A$.} A plaquette $p$ of $\Lambda_{bL}$ contains a link
of $E'_0$: of its two links of direction $\mu$, based at $x'$ and $x'+e_\nu$,
at most one has its $\nu$-coordinate divisible by $b$. Under $\mu'$ a link of
$E'_0$ is a Haar variable independent of all other links. Let $h$ be a real
class function with Haar mean zero and $\int h^2dU=1$ and $f=h(U_p)$; then
$f\in\mathcal A'$, $\E[f\mid c]=0$ by integration over that link, and
$\mu'(\Var(f\mid c))=1$. Each term $\mu'((f-P'_{x'}f)^2)$ is at most $1$ and
vanishes unless $V'_{x'}$ meets $p$, which happens for $n'^4+2n'^3$ points
(proof of Proposition~\ref{prop:bpuphaar}(ii)); so $\mathcal E'_{n'}(f)\le1
+2/n'$, and (A) and $\mathrm S$ force $1\le C_A(1+2/n')$.
\end{proof}

For $\varrho=\lambda_E$ the theorem is Proposition~\ref{prop:bpuphaar}(i) on
$\mathcal A'$. In the proof, the gauge transformation $g_U$ puts the fine
field in an axial gauge along the paths, in which a refinement becomes the
product of the law of the block variables and of independent Haar variables
on $E'_0$; the fibre form then only resamples Haar variables, and the coarse
form sees the block variables through the sets $T(x')$, which contain the
coarse cubes. The refinements compose along a tower: with $c_j$ and the
tori $\Lambda_{L_j}$ as before Theorem~\ref{thm:bpuptower}, $c_j$ the
straight-path maps and $R_j$ the refinement along $c_j$, put $\mu_0=
\varrho$ and $\mu_j=R_j(\mu_{j-1})$; then $(c_j)_*\mu_j=\mu_{j-1}$ by
Lemma~\ref{lem:bprefine}(i), so $(\mu_j)$ is the tower of $\mu_K$.

\begin{corollary}[towers of refinements]\label{cor:bprefinetower}
Let $b\ge2$, $K\ge1$, $n_0\ge2$, $L_0\ge2n_0+4$ even, $n_j=b^jn_0$, and let
$\varrho$ be a gauge-invariant probability measure on the links of
$\Lambda_{L_0}$ for which $\mathrm{BP}_\varrho(n_0,\varpi_0)$ holds. Then
$\mathrm{BP}_{\mu_K}(n_K,\min(\varpi_0,1))$ holds. For $G=\SU(2)$ and
$\varrho$ the Wilson measure of $\Lambda_{L_0}$ at $\lvert\beta_W\rvert<
\frac{16}{105}$, $\mu_K$ is the probability measure on the links of
$\Lambda_{b^KL_0}$ with density proportional to $\prod_P\varphi(c^{(K)}
_P(U))$ with respect to $\lambda_{E'}$, where $c^{(K)}=c_1\circ\dots\circ
c_K$ and $c^{(K)}_P(U)$ is the product of the links of $U$ around the square
of side $b^K$ with corner $b^Ky$ that $c^{(K)}$ assigns to the plaquette $P$
of $\Lambda_{L_0}$ at $y$, and $\mathrm{BP}_{\mu_K}(n_K,1-\alpha_{n_0})$
holds with $\alpha_{n_0}$ as in Corollary~\ref{cor:bpranges}(i), for every
$K$ and every such $L_0$.
\end{corollary}

\begin{proof}
For $1\le j\le K$, $L_j=b^jL_0\ge2n_j+4$, and Theorem~\ref{thm:bprefine}
with $n'=n_j=bn_{j-1}$ gives $\mathrm S(n_j,n_{j-1};1,1)$ for $(\mu_j,c_j)$.
Theorem~\ref{thm:bpuptower} with $C_{A,j}=1$ and $\Gamma_j=1$ gives the
first claim. For the Wilson measure, Corollary~\ref{cor:bpranges}(i) gives
$\mathrm{BP}_\varrho(n_0,1-\alpha_{n_0})$, since the threshold $4n^2/(18n^2+
18n-3)$ increases with $n$ and equals $\frac{16}{105}$ at $n=2$; the density
follows from Lemma~\ref{lem:bprefine}(i) by induction on $K$, and
$c^{(K)}$ is the straight-path map with blocks of side $b^K$.
\end{proof}

The measures $\mu_K$ are interacting, with Wilson weights on the loops of
side $b^K$, but on all finer scales they are Haar: every plaquette has
expectation zero. The tuned Wilson measures are of the opposite kind.

\begin{proposition}\label{prop:bpnotrefine}
Let $G=\SU(N)$, $N\ge2$, and $\mu'_\beta$ the Wilson measure of
$\Lambda_{bL}$ with $\varphi=e^{N\beta\ReTr(\cdot)}$. Every Haar refinement
along $c$ gives every plaquette expectation $\mu'(\ReTr U_p)=0$, while
$\mu'_\beta(\ReTr U_p)$ has the sign of $\beta$. So $\mu'_\beta$ is not a
Haar refinement for $\beta\ne0$; in particular $\mu'_\beta\ne R(c_*
\mu'_\beta)$.
\end{proposition}

\begin{proof}
By the proof of Theorem~\ref{thm:bprefine}, $p$ contains a link of $E'_0$,
which under a refinement is a Haar variable $U_{e'}$ independent of the other
links. Up to a cyclic permutation, $U_p=AU_{e'}^{\pm1}B$ with $A,B$ products
of the other links of $p$, and integrating over $U_{e'}$ first gives
$\ReTr(A(\int U^{\pm1}dU)B)=0$, because $\int U\,dU=0$ on $\SU(N)$. For the Wilson measure, the translations and the
hypercubic group of $\Lambda_{bL}$ act transitively on the plaquettes and
preserve $\mu'_\beta$, so $m(\beta)=\mu'_\beta(\ReTr U_p)$ does not depend on
$p$. With $S=\sum_p\ReTr U_p$ and $Z(\beta)=\int e^{N\beta S}d\lambda_{E'}$,
\[
\frac{d}{d\beta}\log Z=N\lvert P\rvert\,m(\beta),\qquad
\frac{d^2}{d\beta^2}\log Z=N^2\Var_{\mu'_\beta}(S)>0,
\]
the variance being positive because $S$ is continuous and not constant,
with $S=N\lvert P\rvert$ at $U\equiv I$ and Haar mean zero, and $\mu'_\beta$
has a positive continuous density. So $m$ is strictly increasing, and $m(0)=
0$.
\end{proof}

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bptower.png}
\caption{The averaged condition across scales. (a)~Three lattices of spacings
$a_0$, $a_0/b$, $a_0/b^2$, $b=2$, each with a cube of the same physical
side, of $n=3,6,12$ sites. The condition passes down to the block variables
for every gauge-invariant measure (Theorem~\ref{thm:bpdescent}) and up one
scale under the split inequality S (Theorem~\ref{thm:bpup}). (b)~S holds
for every Haar refinement (Theorem~\ref{thm:bprefine}), the product of
Haar measures included; a Wilson measure at $\beta\ne0$ is not a Haar
refinement (Proposition~\ref{prop:bpnotrefine}); for it S holds at strong
coupling (Theorem~\ref{thm:bpsplitstrong}) and is open at weak
coupling.}\label{fig:bptower}
\end{figure*}

\begin{remark}[what the refinements give and what they
leave]\label{rem:bprefine}
Proved: for every gauge-invariant law $\varrho$ of the block variables, its
Haar refinement along the straight-path map satisfies the split inequality
with the constants $C_A=1$ and $C_B=(n'/(bn))^4$ of the product of Haar
measures, and $C_A=1$ is optimal up to the factor $1+2/n'$
(Theorem~\ref{thm:bprefine}); along a tower of refinements, (H2) holds with
$C_{A,j}=1$ and $\Gamma_j=1$ and (H1) is the condition for $\varrho$, so the
condition at the coarsest scale passes to every finer scale without loss,
and for $\varrho$ a Wilson measure in the range of
Corollary~\ref{cor:bpranges} it holds at every scale with the constant
$1-\alpha_{n_0}$, uniformly in the number of scales and the torus
(Corollary~\ref{cor:bprefinetower}); for every measure the fine Dirichlet
form splits into the fibre form $\Phi$ and a coarse form, and the split
inequality follows from one bound on each with the same constants, while
on functions of the block variables the fine form falls short of that of
the refinement by the information of the fine exterior on the block
variables (Proposition~\ref{prop:bpfinesplit}).

Not proved: the split inequality for the Wilson measure, which is not a
refinement (Proposition~\ref{prop:bpnotrefine}), outside the
strong-coupling range treated in Sec.~\ref{ssec:bpsplitstrong}, for $\U(1)$
at $\beta>0$, or for $\SU(2)$ on calm fibres; for them neither the bound
$\Phi(f)\ge\mu'(\Var(f\mid c))/C_A$, a Poincar\'e inequality for the fine
links given the block variables in the mean over $\mu'$, nor a bound on the
subtracted term of Proposition~\ref{prop:bpfinesplit}(ii) is proved, and
whether that term vanishes for them is not decided. Whether the split
inequality with $C_B$ near $(n'/(bn))^4$ holds or fails along the tuning is
not decided; no obstruction to it is proved here, and the obstructions on
small tori give none (Proposition~\ref{prop:bpsmalltori}). For a general $\varrho$ the optimal $C_B$
in Theorem~\ref{thm:bprefine} is not determined; for $\varrho=\lambda_E$ it
is $(n'/(bn))^4$ by Proposition~\ref{prop:bpuphaar}(ii). The condition (H1)
does not follow from the results of this paper along the tuning:
Sec.~\ref{ssec:bpcoarse} reduces it to bounds on the single-link
coefficients of the laws $\mu^{(0)}_{k,L}$ of the block variables, which are
not proved outside the strong-coupling range, and gives it at the cube size
$n_0+1$ for $\SU(2)$ and those $k$ with $\lvert\beta_{k,W}\rvert<\frac{16}
{105}$, which along a tuning with $\beta_k\to\infty$ are finitely many
(Proposition~\ref{prop:bpcoarsezero}). Corollary~\ref{cor:bprefinetower} concerns measures that are Haar on
all scales below the coarsest, and says nothing about the tuned Wilson
measures; it shows that the split mechanism tolerates an arbitrary
interaction of the block variables, and Proposition~\ref{prop:bpfinesplit}
places the remaining difficulty in the interaction at the finer scales.
Neither $\mathrm{BP}$ along the tuning nor the mass gap is proved here.
\end{remark}

\subsection{The split inequality at strong coupling}\label{ssec:bpsplitstrong}

This subsection proves the split inequality for the Wilson measure in the
strong-coupling range of Corollary~\ref{cor:bpranges}, on every torus, with
constants that tend to those of Theorem~\ref{thm:bprefine} as $\beta\to0$.
The two parts of the fine Dirichlet form in
Proposition~\ref{prop:bpfinesplit} are bounded separately. In the axial
gauge of Lemma~\ref{lem:bprefine}(iii) the conditional law of the fine field
given the block variables is a Gibbs measure on the links of $E'_0$ with the
Wilson specification, and the single-link coefficients give a Poincar\'e
inequality for the fibre form $\Phi$. The information that the fine
exterior of a cube carries on the block variables, which vanishes for the
refinements, is bounded by the square of the response of the cube to one
coarse link, and the contributions of distant cubes are almost orthogonal
because correlations in the fibres decay. The split inequality is first
derived from three bounds that can be posed for every measure. The
subsection closes with the weak-coupling obstructions of
Theorems~\ref{thm:bpfixed} and~\ref{thm:bpneutral}: carried through
Theorem~\ref{thm:bpup}, they bound the condition for the law of the block
variables and put no constraint on the split inequality.

Throughout, $c$, $\pi(e)$, $E'_0$, $\mathcal F_{x'}$, $\mathcal H_{x'}$,
$T(x')$, $\Phi$, $\lambda_S$ and $\nu_V$ are as in Sec.~\ref{ssec:bprefine},
$\mu'$ is a gauge-invariant probability measure on $G^{E'}$, $\mu^c=c_*
\mu'$, $Q=\Pi_{\sigma(c)}$, so that $Qf=F_f\circ c$, and $\mathcal G'_{x'}=
\sigma(c_{E\setminus T(x')})\subset\mathcal F_{x'}$. Norms are those of
$L^2(\mu')$ or of $L^2(\mu^c)$. The projection $P^{\mu^c}_{T(x')}$ maps
$\mathcal A^c$ into itself, since a gauge transformation of $\Lambda_L$ acts
on each coarse link separately and preserves $\mu^c$. For a real $g\in
\mathcal A^c$ with $P^{\mu^c}_{T(x')}g=0$ put
\[
w_{x'}(g)=(I-Q)\,\Pi_{\mathcal F_{x'}}(g\circ c),
\]
the part of the information of the fine exterior of $V'_{x'}$ on $g$ that is
not a function of the block variables.

\begin{theorem}[the split inequality from three bounds]\label{thm:bpsplitcond}
Let $n,n'\ge2$ with $n'\ge bn$, $L\ge2n+4$ and $bL\ge2n'+4$ even. Let $C_F>0$,
$\rho\ge0$ and $R>0$ be such that:
\begin{enumerate}[leftmargin=*]
\item[\textup{(F)}] $\mu'(\Var(f\mid c))\le C_F\,\Phi(f)$ for every real
$f\in\mathcal A'$;
\item[\textup{(X)}] $\lVert\Pi_{\mathcal F_{x'}}(g\circ c)\rVert\le\rho\lVert
g\rVert$ for every $x'$ and every real $g\in\mathcal A^c$ with
$P^{\mu^c}_{T(x')}g=0$;
\item[\textup{(D)}] $\lVert\sum_{x'}w_{x'}(g_{x'})\rVert^2\le R\sum_{x'}\lVert
w_{x'}(g_{x'})\rVert^2$ for every family of such $g_{x'}$.
\end{enumerate}
Put $\eta=\rho(RC_F)^{1/2}/n'^2$. If $\rho^2+\eta<1$, then every real
$f\in\mathcal A'$ satisfies
\[
\mathcal E'_{n'}(f)\ge(1-\eta)\,\Phi(f)+(1-\rho^2-\eta)\Bigl(\frac{bn}{n'}
\Bigr)^4\mathcal E^c_n(F_f),
\]
and $\mathrm S(n',n;C_F/(1-\eta),(n'/(bn))^4/(1-\rho^2-\eta))$ holds for
$(\mu',c)$.
\end{theorem}

\begin{proof}
Let $f\in\mathcal A'$ be real, $F=F_f$, $g=F\circ c=Qf$ and $k=f-g$, so that
$Qk=0$. Fix $x'$ and write $T=T(x')$, $\mathcal F=\mathcal F_{x'}$,
$\mathcal H=\mathcal H_{x'}$. Then $g_{x'}=F-P^{\mu^c}_TF$ is a real element
of $\mathcal A^c$ with $P^{\mu^c}_Tg_{x'}=0$, and $g=g_{x'}\circ c+
(P^{\mu^c}_TF)\circ c$, where the second term is $\mathcal G'_{x'}$-measurable,
hence $\mathcal F$-measurable. Put $u_{x'}=\Pi_{\mathcal F}(g_{x'}\circ c)$
and $w_{x'}=w_{x'}(g_{x'})=u_{x'}-Qu_{x'}$.

The function $g-\Pi_{\mathcal F}g=g_{x'}\circ c-u_{x'}$ is orthogonal to
$L^2(\mathcal F)$, which contains $\Pi_{\mathcal F}k$, and $\ip gk=0$; so
\[
\begin{split}
\lVert f-\Pi_{\mathcal F}f\rVert^2&=\lVert g-\Pi_{\mathcal F}g\rVert^2+\lVert
k-\Pi_{\mathcal F}k\rVert^2\\
&\quad-2\ip{\Pi_{\mathcal F}g}k.
\end{split}
\]
By Pythagoras' theorem and (X), $\lVert g-\Pi_{\mathcal F}g\rVert^2=\lVert
g_{x'}\rVert^2-\lVert u_{x'}\rVert^2\ge(1-\rho^2)\lVert g_{x'}\rVert^2$. Since
$\mathcal F\subset\mathcal H$ and $g$ is $\mathcal H$-measurable, $\lVert k-
\Pi_{\mathcal F}k\rVert^2\ge\lVert k-\Pi_{\mathcal H}k\rVert^2=\lVert f-
\Pi_{\mathcal H}f\rVert^2=\mu'(\Var(f\mid\mathcal H))$. The functions
$(P^{\mu^c}_TF)\circ c$ and $Qu_{x'}$ are $\sigma(c)$-measurable and $Qk=0$, so
$\ip{\Pi_{\mathcal F}g}k=\ip{u_{x'}}k=\ip{w_{x'}}k$. Summing over $x'$, with
$W=\sum_{x'}w_{x'}$ and $\Sigma_0=\sum_{x'}\lVert g_{x'}\rVert^2$,
\[
n'^4\mathcal E'_{n'}(f)\ge(1-\rho^2)\Sigma_0+n'^4\Phi(f)-2\ip Wk .
\]
By (D) and (X), $\lVert W\rVert^2\le R\sum_{x'}\lVert w_{x'}\rVert^2\le R
\sum_{x'}\lVert u_{x'}\rVert^2\le R\rho^2\Sigma_0$, and by (F), $\lVert k
\rVert^2=\mu'(\Var(f\mid c))\le C_F\Phi(f)$. Hence
\[
2\lvert\ip Wk\rvert\le2\rho(RC_F)^{1/2}(\Sigma_0\Phi(f))^{1/2}\le\eta\Sigma_0
+\eta n'^4\Phi(f),
\]
because $2\rho(RC_F)^{1/2}=2\eta n'^2$. So $\mathcal E'_{n'}(f)\ge(1-\eta)
\Phi(f)+(1-\rho^2-\eta)n'^{-4}\Sigma_0$. As in the proof of
Theorem~\ref{thm:bprefine} (the coarse term), $V_y\subset T(by-w)$ for
$w\in[0,b)^4$, so $\lVert F-P^{\mu^c}_{T(by-w)}F\rVert^2\ge\mu^c((F-P^c_yF)^2)$,
and $n'^{-4}\Sigma_0\ge(bn/n')^4\mathcal E^c_n(F)$. With (F), $(1-\eta)\Phi(f)
\ge(1-\eta)\mu'(\Var(f\mid c))/C_F$.
\end{proof}

Hypothesis (D) holds with $R=(bL)^4$ by the Cauchy--Schwarz inequality, and
(X) with $\rho=1$; the content of (D) is a constant $R$ independent of the
torus, an almost orthogonality of the exterior information of different
cubes, which (F) and (X), each posed for one cube, do not give. For a Haar
refinement, (X) holds with $\rho=0$ by Lemma~\ref{lem:bprefine}(ii), so
$w_{x'}=0$ and (D) is empty, and (F) holds with $C_F=1$ by the proof of
Theorem~\ref{thm:bprefine}; then $\eta=0$ and the theorem is
Theorem~\ref{thm:bprefine}.

On a single torus a bounded density with respect to a Haar refinement
already gives the split inequality, at every coupling, with constants that
depend on the torus.

\begin{proposition}[the split inequality on one torus]\label{prop:bptilt}
Let $n,n'\ge2$ with $n'\ge bn$, $L\ge2n+4$ and $bL\ge2n'+4$ even, let
$\varrho$ be a gauge-invariant probability measure on $G^E$, $\nu=R(\varrho)$,
and $\mu'=h\nu$ with $h$ gauge invariant, $0<m\le h\le M$ and $\E_\nu[h\mid
c]=1$. Put $q=(bn/n')^4$, $B=(L/n)^4$ and $v=(M-1)(1-m)$. Then $\mu^c=
\varrho$, and $\mathrm S(n',n;C_A,C_B)$ holds for $(\mu',c)$ with
\[
C_A=\frac{2M}m,\qquad C_B=\frac{1+2qBv}{mq}.
\]
Every gauge-invariant probability measure $\mu'$ on $G^{E'}$ with a
continuous positive density $D$ with respect to $\lambda_{E'}$ satisfies
these hypotheses with $\varrho=\mu^c$, $h=D/\nu_c(D)$, $m=e^{-\Omega}$ and
$M=e^\Omega$, where $\Omega=\log(\max D/\min D)$; for the density $D=Z^{-1}
\prod_p\varphi(U_p)$ of Sec.~\ref{ssec:averaged}, $\Omega\le6(bL)^4\log(\max
\varphi/\min\varphi)$.
\end{proposition}

\begin{proof}
Since $c_*\nu=\varrho$ (Lemma~\ref{lem:bprefine}(i)) and $\E_\nu[h\mid c]=1$,
$\mu^c=\varrho$. Let $f\in\mathcal A'$ be real, and let $F_\mu$, $F_\nu$ be the
functions with $F_\mu\circ c=\E_{\mu'}[f\mid c]$ and $F_\nu\circ c=\E_\nu[f
\mid c]$. For every $\sigma$-algebra $\mathcal G$,
$\mu'(\Var_{\mu'}(f\mid\mathcal G))=\inf_g\mu'((f-g)^2)$ over the
$\mathcal G$-measurable $g$, and $m\nu\le\mu'\le M\nu$, so
\[
\mu'\bigl(\Var_{\mu'}(f\mid c)\bigr)\le M\,\nu\bigl(\Var_\nu(f\mid c)\bigr),
\qquad\mathcal E'_{n'}(f)\ge m\,\mathcal E^\nu_{n'}(f),
\]
with $\mathcal E^\nu_{n'}$ the fine form of $\nu$. As $\E_\nu[h\mid c]=1$,
\[
(F_\mu-F_\nu)\circ c=\E_\nu\bigl[(h-1)(f-F_\nu\circ c)\bigm|c\bigr],
\]
and $(h-m)(M-h)\ge0$ gives $\E_\nu[(h-1)^2\mid c]=\E_\nu[h^2\mid c]-1\le
M+m-mM-1=v$; the conditional Cauchy--Schwarz inequality gives
$\varrho((F_\mu-F_\nu)^2)\le v\,\nu(\Var_\nu(f\mid c))$. Each of the $L^4$
terms of $n^4\mathcal E^c_n(F_\mu-F_\nu)$ is at most $\varrho((F_\mu-F_\nu)^2)$,
so $\mathcal E^c_n(F_\mu-F_\nu)\le Bv\,\nu(\Var_\nu(f\mid c))$. If $v=0$, then
$F_\mu=F_\nu$ $\varrho$-almost everywhere; if $v>0$, the inequality $(x+y)^2\le
(1+\epsilon)x^2+(1+\epsilon^{-1})y^2$ in each term, with $\epsilon=2qBv$, gives
\[
\mathcal E^c_n(F_\mu)\le(1+\epsilon)\mathcal E^c_n(F_\nu)+(1+\epsilon^{-1})Bv
\,\nu\bigl(\Var_\nu(f\mid c)\bigr).
\]
Since $mq(1+\epsilon^{-1})Bv/(1+2qBv)=m/2$, in both cases
\[
\begin{split}
\frac{\mu'(\Var_{\mu'}(f\mid c))}{C_A}+\frac{\mathcal E^c_n(F_\mu)}{C_B}
&\le m\Bigl(\nu\bigl(\Var_\nu(f\mid c)\bigr)+q\,\mathcal E^c_n(F_\nu)\Bigr)
\\&\le m\,\mathcal E^\nu_{n'}(f)\le\mathcal E'_{n'}(f),
\end{split}
\]
by Theorem~\ref{thm:bprefine} for $\nu$.

For the second statement, Lemma~\ref{lem:bprefine}(i) with $\varrho=
\lambda_E$ gives $\lambda_{E'}=\int\lambda_E(dV)\,\nu_V$ with $c=V$
$\nu_V$-almost surely, so $\mu'=\int\lambda_E(dV)\,D\,\nu_V$, $\mu^c$ has the
density $\nu_V(D)$ with respect to $\lambda_E$, and $\mu'=\int\mu^c(dV)\,
(D/\nu_V(D))\,\nu_V=h\,R(\mu^c)$. Then $\E_{R(\mu^c)}[h\mid c]=1$, and $\min
D\le\nu_V(D)\le\max D$ gives $e^{-\Omega}\le h\le e^\Omega$. The density
$Z^{-1}\prod_p\varphi(U_p)$ is a product over the $6(bL)^4$ plaquettes of
$\Lambda_{bL}$.
\end{proof}

The proposition applies to the laws $\mu^{(j)}$ of the block variables in a
tower, which have continuous positive densities
(Lemma~\ref{lem:bpcoarselaw}), as well as to the Wilson measure at every
coupling, so the split inequality holds on each torus at every scale. Its
constants grow like $e^{2\Omega}$ and $B=(L/n)^4$, and for the Wilson
measure $\Omega$ is proportional to the volume; it gives no constants
independent of the torus, which (H2) needs, since
Corollary~\ref{cor:bpuptuning} uses infinitely many tori at each scale.
Being upper bounds, these constants say nothing about the optimal ones.\footnote{The proof compares the conditional mean $F_\mu$ of $\mu'$ with the
conditional mean $F_\nu$ of the refinement; their difference is bounded by
the conditional variance, but its coarse form only by $B=(L/n)^4$ times its
norm, which is where the dependence on the torus enters $C_B$.}

For the Wilson measure the three bounds are proved from the single-link
coefficients. A \emph{marking} $l$ assigns to each $e\in E$ a link $l(e)\in
\pi(e)$. For a configuration $U$ let $g^l_U$ be the gauge transformation
equal to $I$ at the block corners and at the sites on no path and, at an
inner point $s$ of a path $\pi(e)$, equal to the product of the links of
$\pi(e)$ from its first site to $s$ if $s$ lies before $l(e)$ on the path,
and to the inverse of the product of the links of $\pi(e)$ from $s$ to its
last site if $s$ lies after $l(e)$. Put $M^l(U)=(g^l_UU)_{E'_0}$, and for
$V\in G^E$ and $m\in G^{E'_0}$ let $\Theta^l(V,m)\in G^{E'}$ have the link
$V_e$ at $l(e)$, $I$ at the other links of $\pi(e)$, $e\in E$, and $m$ on
$E'_0$. For the marking by the last links of the paths these are $g_U$, $M$
and $\Theta$ of Lemma~\ref{lem:bprefine}(iii).

\begin{lemma}[the fibres of the Wilson measure]\label{lem:bpwilsonfibre}
Let $\mu'$ have the density $D=Z^{-1}\prod_p\varphi(U_p)$ with respect to
$\lambda_{E'}$, with $\varphi$ a positive continuous class function, and let
$l$ be a marking.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $V\mapsto\nu_V(D)$ is continuous and positive, $\mu^c$ has the density
$\nu_V(D)$ with respect to $\lambda_E$, and $\nu^\varphi_V=D\,\nu_V/\nu_V(D)$
is a conditional law of $U$ given $c=V$, defined for every $V$.
\item $g^l_UU=\Theta^l(c(U),M^l(U))$. Under $\nu^\varphi_V$ the values of
$g^l_U$ at the inner points of the paths are independent Haar variables,
independent of $M^l$, and $M^l$ has the law $\varsigma^l_V=\gamma^0_{E'_0}
(\cdot\mid\Theta^l(V,\cdot))$, the conditional law of the links of $E'_0$
given those of the paths, at the path links of $\Theta^l(V,\cdot)$; its
conditional law of $m_J$ given $m_{E'_0\setminus J}$, $J\subset E'_0$, is
$\gamma^0_J(\cdot\mid\Theta^l(V,m))$. Under $\mu'$ the pair $(c,M^l)$ has
the law $\mu^c(dV)\,\varsigma^l_V(dm)$.
\item Every real $f\in\mathcal A'$ satisfies $f=\tilde f^l(c,M^l)$
$\mu'$-almost everywhere, with $\tilde f^l=\bar f\circ\Theta^l$ and $\bar f$
the gauge average of the proof of Lemma~\ref{lem:bprefine}(iii), and
$\E[f\mid c]=\varsigma^l_c(\tilde f^l(c,\cdot))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $U_1,\dots,U_b$ be the links of a path $\pi(e)$, $s_k$ the site after
$U_k$, $A_k=U_1\cdots U_k$, $A_0=I$, and $l(e)=U_{k_e}$. The values of
$g^l_U$ at the inner points are $A_k$ for $k<k_e$ and $(U_{k+1}\cdots U_b)^{-1}
=c_e^{-1}A_k$ for $k_e\le k\le b-1$, and $I$ at $s_0$, $s_b$. So the
transformed links are $A_{k-1}U_kA_k^{-1}=I$ for $k<k_e$, $(U_k\cdots
U_b)^{-1}U_k(U_{k+1}\cdots U_b)=I$ for $k>k_e$, and $A_{k_e-1}U_{k_e}U_{k_e+1}
\cdots U_b=c_e$ for $k=k_e$; this is the first claim of (ii). Under $\nu_V$
the $A_k$, $k\le b-1$, are independent Haar variables
(Lemma~\ref{lem:bpfibrelaw}(i)), so are their left translates by the fixed
elements $V_e^{-1}$, and the links of $E'_0$ are Haar variables independent of
the paths; each $M^l_{e'}$ is a translate of $U_{e'}$ on both sides by values
of $g^l_U$. Hence under $\nu_V$ the values of $g^l_U$ at the inner points and
$M^l$ are independent with Haar laws, and $U=(g^l_U)^{-1}\Theta^l(V,M^l)$, so
$\nu_V$ is the image of $\lambda\otimes\lambda_{E'_0}$ under $(h,m)\mapsto h^{-1}
\Theta^l(V,m)$, which depends continuously on $V$.

(i) By Lemma~\ref{lem:bprefine}(i),
\[
\lambda_{E'}=\int\lambda_E(dV)\,\nu_V,\qquad\mu'=\int\lambda_E(dV)\,D\,
\nu_V .
\]
As $D$ is continuous and positive and $\nu_V$
depends continuously on $V$, $\nu_V(D)$ is continuous and positive; as $c=V$
holds $\nu_V$-almost surely, $\mu'(\psi(c)k)=\int\lambda_E(dV)\nu_V(D)\psi(V)
\nu^\varphi_V(k)$ for bounded Borel $\psi$, $k$.

(ii) $D$ is gauge invariant, so $D(U)=D(\Theta^l(V,M^l))$ $\nu_V$-almost
surely, and under $\nu^\varphi_V$ the values of $g^l_U$ keep their Haar law
and remain independent of $M^l$, whose law has density proportional to
$D(\Theta^l(V,m))$ with respect to $\lambda_{E'_0}$. Every plaquette contains a
link of $E'_0$ (proof of Theorem~\ref{thm:bprefine}), so $D(\Theta^l(V,m))$ is
proportional to $\prod_{p\cap E'_0\ne\emptyset}\varphi(\Theta^l(V,m)_p)$, the
density of $\gamma^0_{E'_0}(\cdot\mid\Theta^l(V,m))$; its conditional laws are
those of the specification. The law of $(c,M^l)$ follows from (i).

(iii) $f=\bar f$ almost everywhere and $\bar f$ is invariant under every gauge
transformation, so $\bar f(U)=\bar f(g^l_UU)=\bar f(\Theta^l(c,M^l))$ for every
$U$; the conditional expectation follows from (i) and (ii).
\end{proof}

For sets $A,B$ of links of a torus let $d(A,B)$ be the least $k$ for which
there are links $e_0\in A$, $e_1,\dots,e_k$ with $e_k\in B$ and $e_{i-1}$,
$e_i$ partners, and $d(j,A)=d(\{j\},A)$. The coefficients of
Sec.~\ref{ssec:bpstrong} are those of the measure at hand.

\begin{lemma}[decay of the response of a block]\label{lem:bpdecay}
Let $\mu$ be as in Sec.~\ref{ssec:averaged} on $\Lambda_L$, $L\ge3$, with
$C^0_{ee'}\le\mathfrak c$ for all partners and $\xi=18\mathfrak c<1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $V$ be finite, $A\subset V$, $j\notin V$, and $U$, $U'$ differ only
at $j$. The laws of $\sigma_A$ under $\gamma^0_V(\cdot\mid U)$ and
$\gamma^0_V(\cdot\mid U')$ are at Kantorovich distance at most $\xi^{d(j,A)}
\delta(U_j,U'_j)/(1-\xi)$ for $d_A$.
\item Let $V_0$ be finite, $\gamma=\gamma^0_{V_0}(\cdot\mid U)$ for some $U$,
$A,B\subset V_0$ with $d(A,B)\ge1$, $\phi\in L^2(\gamma)$ a function of
$\sigma_A$ with $\gamma(\phi)=0$ and $\psi\in L^2(\gamma)$ a function of
$\sigma_B$. Then
\[
\lvert\gamma(\phi\psi)\rvert\le\frac{\xi^{d(A,B)}}{1-\xi}\lVert\phi
\rVert_{L^2(\gamma)}\lVert\psi\rVert_{L^2(\gamma)}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As in the proof of Lemma~\ref{lem:bpblock}, a minimising coupling of the
two laws for $\sum_{e\in V}\E\delta(\sigma_e,\sigma'_e)$ exists, and $\varrho
(e)=\E\delta(\sigma_e,\sigma'_e)$ satisfies $\varrho\le\mathbf C\varrho+
\delta(U_j,U'_j)\mathbf c$ entrywise, with $\mathbf C=(C^0_{ek})_{e,k\in V}$
and $\mathbf c=(C^0_{ej})_{e\in V}$. Each column of $\mathbf C$ and the
vector $\mathbf c$ have sums at most $18\mathfrak c=\xi$, since a link has
eighteen partners; iterating, and since $\sum_e(\mathbf C^N\varrho)(e)\le
\xi^N\sum_e\varrho(e)\to0$, $\varrho\le\delta(U_j,U'_j)\sum_{m\ge0}\mathbf C^m
\mathbf c$. The entry of $\mathbf C^m\mathbf c$ at $e$ is a sum over chains
$e,k_1,\dots,k_m,j$ of consecutive partners, so it vanishes unless $m+1\ge
d(j,e)$, and $\sum_{e\in A}(\mathbf C^m\mathbf c)(e)\le\xi^{m+1}$. Hence
$\sum_{e\in A}\varrho(e)\le\delta(U_j,U'_j)\sum_{m\ge d(j,A)-1}\xi^{m+1}=
\delta(U_j,U'_j)\xi^{d(j,A)}/(1-\xi)$, and the coupling restricted to $A$
bounds the distance.

(ii) Let $\theta=(\xi^d/(1-\xi))^2$, $d=d(A,B)$, and let $\Pi_A$, $\Pi_B$ be
the conditional expectations under $\gamma$ given $\sigma_A$, $\sigma_B$,
with the versions given by the specification: given $\sigma_B$, the links
of $V_0\setminus B$ have the law $\gamma^0_{V_0\setminus B}(\cdot\mid\sigma_B,
U)$. If $h$ is a function of $\sigma_A$ with Lipschitz constant $\Lambda$ for
$d_A$ and $\sigma_B$, $\sigma'_B$ differ at one link $j\in B$, then (i) with
$V=V_0\setminus B$ and $d(j,A)\ge d$ gives $\lvert\Pi_Bh(\sigma_B)-\Pi_Bh(
\sigma'_B)\rvert\le\Lambda\xi^d\delta/(1-\xi)$; so $\Pi_B$ maps such functions
to functions of $\sigma_B$ with Lipschitz constant $\Lambda\xi^d/(1-\xi)$ for
$d_B$, and likewise $\Pi_A$ in the other direction. The operator $\mathcal
R=\Pi_A\Pi_B$ on the functions of $\sigma_A$ in $L^2(\gamma)$ equals $\Pi_A
\Pi_B\Pi_A$ there, so it is self-adjoint with $0\le\mathcal R\le I$ and
$\mathcal R1=1$, and it multiplies Lipschitz constants by at most $\theta$.
As in the proof of Proposition~\ref{prop:avgsup}(i), $\Var_\gamma(\mathcal
R^th)\le\frac12\theta^{2t}\Lambda^2D^2\lvert A\rvert^2$, the spectral measure
of $h-\gamma(h)$ lives on $[0,\theta]$, and by density of the Lipschitz
functions $\ip\phi{\mathcal R\phi}\le\theta\lVert\phi\rVert^2$ for every
$\phi$ as in the statement. Then $\gamma(\phi\psi)=\ip{\Pi_B\phi}\psi$ and
$\lVert\Pi_B\phi\rVert^2=\ip\phi{\mathcal R\phi}\le\theta\lVert\phi\rVert^2$.
\end{proof}

For $A=V$, (i) is Lemma~\ref{lem:bpblock} with the bound $\sum_{e\in V}C^0_{ej}
\le18\mathfrak c$. In the rest of this subsection $\mu'$ is as in
Lemma~\ref{lem:bpwilsonfibre}, its single-link coefficients on $\Lambda_{bL}$
satisfy $C^0_{ee'}\le\mathfrak c$ for all partners, $\xi=18\mathfrak c<1$,
$q=\xi/(1-\xi)$, and for $n'\ge2$
\[
\alpha_{n'}=\frac{\mathfrak c\,(18n'-3)}{(1-18\mathfrak c)\,n'^2},
\]
the number of Theorem~\ref{thm:bpstrong}(i).

\begin{theorem}[the fibre inequality at strong coupling]\label{thm:bpfibrepoinc}
Let $n'\ge2$, $bL\ge2n'+4$ and $\alpha_{n'}<1$. Then every real $f\in
\mathcal A'$ satisfies $\Phi(f)\ge(1-\alpha_{n'})\,\mu'(\Var(f\mid c))$.
\end{theorem}

\begin{proof}
Use the marking by the last links and write $\varsigma_V$, $\tilde f$ for
$\varsigma^l_V$, $\tilde f^l$ and $\tilde f_V=\tilde f(V,\cdot)$. Fix $x'$, let
$J=E'_0\cap V'_{x'}$ and $\mathcal G$ the $\sigma$-algebra of the links
outside $J$. It contains $\mathcal F_{x'}$ and $\sigma(c)$, so $\mu'(\Var(f
\mid\mathcal H_{x'}))\ge\mu'(\Var(f\mid\mathcal G))$. The links outside $J$
determine $c$, the values of $g_U$ at the inner points, which are partial
products of path links, and $M_{E'_0\setminus J}$, and are determined by
them; by Lemma~\ref{lem:bpwilsonfibre}(ii) the conditional law of $M_J$ given
$\mathcal G$ is $\gamma^0_J(\cdot\mid\Theta(c,M))$. Let $\Pi^V_J$ be the
conditional expectation under $\varsigma_V$ given $m_{E'_0\setminus J}$,
$\Pi^V_Jh(m)=\int h(\sigma,m_{E'_0\setminus J})\,\gamma^0_J(d\sigma\mid
\Theta(V,m))$. By Lemma~\ref{lem:bpwilsonfibre}(ii),(iii), $\E[f\mid
\mathcal G]=(\Pi^c_J\tilde f_c)(M)$,
\[
\begin{split}
\mu'\bigl(\Var(f\mid\mathcal G)\bigr)&=\int\mu^c(dV)\,\varsigma_V\bigl((
\tilde f_V-\Pi^V_J\tilde f_V)^2\bigr),\\
\mu'\bigl(\Var(f\mid c)\bigr)&=\int\mu^c(dV)\Var_{\varsigma_V}(\tilde f_V).
\end{split}
\]
It suffices to prove, for every $V$ and every real $h\in L^2(\varsigma_V)$,
\[
\sum_{x'}\varsigma_V\bigl((h-\Pi^V_{J(x')}h)^2\bigr)\ge(1-\alpha_{n'})n'^4
\Var_{\varsigma_V}(h),
\]
with $J(x')=E'_0\cap V'_{x'}$. Let $N=(bL)^4$, $\mathcal K=N^{-1}\sum_{x'}
\Pi^V_{J(x')}$ and $d(m,m')=\sum_{e\in E'_0}\delta(m_e,m'_e)$, and let $m$,
$m'$ differ only at $i\in E'_0$. Couple $\mathcal K(m,\cdot)$ and $\mathcal
K(m',\cdot)$ by choosing the same $x'$. If $i\in V'_{x'}$, then $i\in J(x')$,
$\Theta(V,m)$ and $\Theta(V,m')$ agree outside $J(x')$, and the two laws
coincide; this happens for $n'^4$ points $x'$. Otherwise $\Theta(V,m)$ and
$\Theta(V,m')$ differ only at $i$, an optimal coupling costs at most
$C^0_{J(x'),i}\delta(m_i,m'_i)$, and the link $i$ adds $\delta(m_i,m'_i)$. By
Lemma~\ref{lem:bpblock}, $C^0_{J(x'),i}$ is at most $\mathfrak c/(1-18
\mathfrak c)$ times the number of partners of $i$ in $V'_{x'}$, and by
Lemma~\ref{lem:bpcount}(i) on $\Lambda_{bL}$ the sum of these bounds over the
$x'$ with $i\notin V'_{x'}$ is at most $\mathfrak c(18n'^3-3n'^2)/(1-18
\mathfrak c)=\alpha_{n'}n'^4$. So $W_1^d(\mathcal K(m,\cdot),\mathcal K(m',
\cdot))\le(1-\kappa)\delta(m_i,m'_i)$ with $\kappa=(1-\alpha_{n'})n'^4/N$, and
the argument of the proof of Proposition~\ref{prop:avgsup}(i) for the
self-adjoint operator $0\le\mathcal K\le I$ on $L^2(\varsigma_V)$ gives
$\ip h{(I-\mathcal K)h}\ge\kappa\Var_{\varsigma_V}(h)$, which is the claim.
\end{proof}

\begin{theorem}[the exterior information at strong coupling]\label{thm:bpexterior}
The information of the fine exterior of a cube on the block variables
satisfies the following.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $x'$ and every real $g\in L^2(\mu^c)$ with
$P^{\mu^c}_{T(x')}g=0$, $\lVert\Pi_{\mathcal F_{x'}}(g\circ c)\rVert\le q
\lVert g\rVert$.
\item Let $n,n'\ge2$ with $n'\ge bn$, $L\ge2n+4$ and $bL\ge2n'+4$ even. Every
real $F\in L^2(\mu^c)$ satisfies
\[
\begin{split}
(1-q^2)\,\Sigma(F)\le\mathcal E'_{n'}(F\circ c)\le\Sigma(F),\\
\Sigma(F)=\frac1{n'^4}\sum_{x'}\mu^c\bigl((F-P^{\mu^c}_{T(x')}F)^2\bigr),
\end{split}
\]
and $\Sigma(F)\ge(bn/n')^4\mathcal E^c_n(F)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Fix $x'$ and write $T=T(x')$, $V'=V'_{x'}$, $\mathcal F=\mathcal F_{x'}$
and $P=P^{\mu^c}_T$. For bounded Borel $g$ on $G^E$ put
\[
\mathcal Mg(V)=\int\nu^\varphi_V(dU)\int\gamma^0_{V'}(d\sigma\mid U)\,g\bigl(
c(\sigma,U_{E'\setminus V'})\bigr),
\]
where $(\sigma,U_{E'\setminus V'})$ has the links $\sigma$ on $V'$ and those of
$U$ outside. By Lemma~\ref{lem:bpwilsonfibre}(i), $(\mathcal Mg)\circ c=Q
\Pi_{\mathcal F}(g\circ c)$, so $\mathcal M$ extends to a self-adjoint
operator $0\le\mathcal M\le I$ on $L^2(\mu^c)$ with $\ip g{\mathcal Mg}=
\lVert\Pi_{\mathcal F}(g\circ c)\rVert^2$. It fixes the functions of
$c_{E\setminus T}$, which composed with $c$ are $\mathcal F$-measurable, so
$\mathcal MP=P$ and, taking adjoints, $P\mathcal M=P$. For $e\notin T$ the
links of $\pi(e)$ lie outside $V'$, so $\mathcal M(V,\cdot)$ is carried by
$\{\tilde V:\tilde V_{E\setminus T}=V_{E\setminus T}\}$.

Let $V$, $\tilde V$ differ only at $e\in T$, and choose a marking $l$ with
$l(e)\in\pi(e)\cap V'$. Let $h$ have the Haar law on the inner points and
$(M,\tilde M)$, independent of $h$, be an optimal coupling of
$\varsigma^l_V$ and $\varsigma^l_{\tilde V}$ for $d_{E'_0}$, and put $U=h^{-1}
\Theta^l(V,M)$, $\tilde U=h^{-1}\Theta^l(\tilde V,\tilde M)$, which have the
laws $\nu^\varphi_V$, $\nu^\varphi_{\tilde V}$ by
Lemma~\ref{lem:bpwilsonfibre}(ii). The two laws $\varsigma^l$ are
$\gamma^0_{E'_0}$ at configurations that differ outside $E'_0$ only at
$l(e)$, with the values $V_e$, $\tilde V_e$; by Lemma~\ref{lem:bpblock} and
the eighteen partners of $l(e)$, $\E d_{E'_0}(M,\tilde M)\le q\,\delta(V_e,
\tilde V_e)$. The path links of $U$ and $\tilde U$ agree except at $l(e)\in
V'$, and $\delta(U_{e'},\tilde U_{e'})=\delta(M_{e'},\tilde M_{e'})$ for
$e'\in E'_0$ by bi-invariance. Given $U$, $\tilde U$, couple $\gamma^0_{V'}(
\cdot\mid U)$ and $\gamma^0_{V'}(\cdot\mid\tilde U)$ optimally for $d_{V'}$,
measurably~\cite[Cor.~5.22]{Vil09}; changing the links of $E'_0\setminus V'$
one at a time, Lemma~\ref{lem:bpblock} gives an expected distance at most
$q\sum_{e'\in E'_0\setminus V'}\delta(U_{e'},\tilde U_{e'})$. The coarse
values $c(\sigma,U_{E'\setminus V'})$ and $c(\tilde\sigma,\tilde U_{E'
\setminus V'})$ agree outside $T$, and at $e''\in T$ they are products along
$\pi(e'')$ of links that agree outside $V'$; as $\delta(XY,X'Y')\le\delta(X,
X')+\delta(Y,Y')$ and the paths are disjoint, their distance for $d_T$ is at
most $d_{V'}(\sigma,\tilde\sigma)$. Hence $W_1^{d_T}(\mathcal M(V,\cdot),
\mathcal M(\tilde V,\cdot))\le q^2\delta(V_e,\tilde V_e)$, and, as $\mathcal
M(V,\cdot)$ does not depend on the marking, $W_1^{d_T}\le q^2d_T(V,\tilde
V)$ whenever $V_{E\setminus T}=\tilde V_{E\setminus T}$.

Let $g$ be bounded with $\lvert g(V)-g(\tilde V)\rvert\le\Lambda d_T(V,\tilde
V)$ whenever $V_{E\setminus T}=\tilde V_{E\setminus T}$. Then $\mathcal M^tg$
has this property with $\Lambda q^{2t}$, its oscillation on each set
$\{V_{E\setminus T}=\text{const}\}$ is at most $\Lambda q^{2t}D\lvert T\rvert$,
and since $P\mathcal M=\mathcal MP=P$,
\[
\lVert\mathcal M^t(g-Pg)\rVert^2=\lVert\mathcal M^tg-P\mathcal M^tg\rVert^2
\le(\Lambda q^{2t}D\lvert T\rvert)^2 .
\]
$\mathcal M$ maps $L^2(\mu^c)\ominus L^2(\mathcal G'_{x'})$ into itself, so
the spectral measure of $g-Pg$ for $\mathcal M$ lives on $[0,q^2]$. The
functions $g-Pg$ with $g$ Lipschitz for $d_E$ are dense in $L^2(\mu^c)
\ominus L^2(\mathcal G'_{x'})$, by the Stone--Weierstrass theorem, so
$\ip g{\mathcal Mg}\le q^2\lVert g\rVert^2$ whenever $Pg=0$.

(ii) The function $(P^{\mu^c}_{T(x')}F)\circ c$ is $\mathcal
F_{x'}$-measurable, so the subtracted term of
Proposition~\ref{prop:bpfinesplit}(ii) is $\lVert\Pi_{\mathcal F_{x'}}((F-
P^{\mu^c}_{T(x')}F)\circ c)\rVert^2$, at most $q^2\lVert F-P^{\mu^c}_{T(x')}F
\rVert^2$ by (i). The last inequality is the coarse term of the proof of
Theorem~\ref{thm:bprefine}.
\end{proof}

So on functions of the block variables the fine form lies between
$1-q^2$ times that of the refinement of $\mu^c$ and that form itself, and
(B) holds there with $C_B=(n'/(bn))^4/(1-q^2)$.

\begin{theorem}[the split inequality at strong coupling]\label{thm:bpsplitstrong}
Let $n,n'\ge2$ with $n'\ge bn$, $L\ge2n+4$ and $bL\ge2n'+4$ even, and
$\alpha_{n'}<1$. Put
\[
\begin{split}
R_{n'}&=(2n'+3)^4+\frac{10(n'+2)^3\,\xi\,(8-5\xi+4\xi^2-\xi^3)}{(1-\xi)^5},
\\
\eta&=q\Bigl(\frac{R_{n'}}{(1-\alpha_{n'})n'^4}\Bigr)^{1/2}.
\end{split}
\]
If $q^2+\eta<1$, every real $f\in\mathcal A'$ satisfies
\[
\begin{split}
\mathcal E'_{n'}(f)\ge{}&(1-\eta)(1-\alpha_{n'})\,\mu'\bigl(\Var(f\mid c)
\bigr)\\
&+(1-q^2-\eta)\Bigl(\frac{bn}{n'}\Bigr)^4\mathcal E^c_n(F_f),
\end{split}
\]
and $\mathrm S(n',n;C_A,C_B)$ holds for $(\mu',c)$ with
\[
C_A=\frac1{(1-\eta)(1-\alpha_{n'})},\qquad C_B=\frac{(n'/(bn))^4}{1-q^2-
\eta}.
\]
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:bpfibrepoinc} and~\ref{thm:bpexterior}(i), (F) holds
with $C_F=1/(1-\alpha_{n'})$ and (X) with $\rho=q$. Then $\rho(RC_F)^{1/2}/
n'^2=\eta$ for $R=R_{n'}$, and Theorem~\ref{thm:bpsplitcond} gives the claim
once (D) is proved with $R=R_{n'}$.

Use the marking by the last links, $\varsigma_V=\varsigma^l_V$. Let $g_{x'}\in
\mathcal A^c$ be real with $P^{\mu^c}_{T(x')}g_{x'}=0$. Replacing $g_{x'}$ by
its average over the gauge group of $\Lambda_L$, as in the proof of
Lemma~\ref{lem:bprefine}(iii), changes it on a $\mu^c$-null set only, so we
may take $g_{x'}(\hat gV)=g_{x'}(V)$ for all $\hat g$ and $V$. Then
\[
\phi_{x'}(U)=\int\gamma^0_{V'_{x'}}(d\sigma\mid U)\,g_{x'}\bigl(c(\sigma,
U_{E'\setminus V'_{x'}})\bigr)
\]
is a version of $\Pi_{\mathcal F_{x'}}(g_{x'}\circ c)$. For a gauge
transformation $g$ of $\Lambda_{bL}$, $\gamma^0_{V'_{x'}}(\cdot\mid gU)$ is
the image of $\gamma^0_{V'_{x'}}(\cdot\mid U)$ under $g$, and $c\circ g=\hat
g\circ c$ by (B2); so $\phi_{x'}$ is gauge invariant and $\phi_{x'}(U)=
\phi_{x'}(\Theta(c(U),M(U)))$. The law $\gamma^0_{V'_{x'}}(\cdot\mid\Theta(V,
m))$ depends on $m$ only through $m_{B(x')}$, with $B(x')=E'_0\cap\partial
V'_{x'}$, and the coarse values $c(\sigma,\Theta(V,m)_{E'\setminus V'_{x'}})$
are products of links of $\sigma$ and of path links of $\Theta(V,m)$; so
$\phi_{x'}(\Theta(V,m))=\tilde\phi_{x'}(V,m_{B(x')})$. By
Lemma~\ref{lem:bpwilsonfibre}(ii), $w_{x'}(g_{x'})=\tilde w_{x'}(c,M)$ with
$\tilde w_{x'}(V,m)=\tilde\phi_{x'}(V,m_{B(x')})-\varsigma_V(\tilde\phi_{x'}(V,
\cdot))$, a function of $m_{B(x')}$ of mean zero under $\varsigma_V$, and
\[
\ip{w_{x'}}{w_{x''}}=\int\mu^c(dV)\,\varsigma_V\bigl(\tilde w_{x'}(V,\cdot)
\tilde w_{x''}(V,\cdot)\bigr).
\]

Let $s=\lvert x'-x''\rvert_\infty$ and $r_{x'x''}=1$ for $s\le n'+1$,
$r_{x'x''}=\xi^{s-n'-1}/(1-\xi)$ for $s\ge n'+2$. The base points of the links
of $\partial V'_{x'}$ lie in $x'+[-1,n']^4$. For $s\ge n'+2$ choose a
coordinate $i$ in which the representative $t\in(-bL/2,bL/2]$ of $x''_i-x'_i$
has $\lvert t\rvert=s$; the $i$-th coordinates of base points of $B(x')$ and
$B(x'')$ differ by $t+a$ with $\lvert a\rvert\le n'+1$, at distance at least
$\min(s,bL-s)-n'-1=s-n'-1$ from $bL\Z$. The base points of partners differ by
at most one in $\lvert\cdot\rvert_\infty$ (proof of Lemma~\ref{lem:bpcount}),
so $d(B(x'),B(x''))\ge s-n'-1\ge1$. As $\varsigma_V=\gamma^0_{E'_0}(\cdot\mid
\Theta(V,\cdot))$, Lemma~\ref{lem:bpdecay}(ii) with $V_0=E'_0$, or the
Cauchy--Schwarz inequality for $s\le n'+1$, bounds $\lvert\varsigma_V(\tilde
w_{x'}\tilde w_{x''})\rvert$ by $r_{x'x''}$ times the product of the norms in
$L^2(\varsigma_V)$, and the Cauchy--Schwarz inequality in $V$ gives $\lvert
\ip{w_{x'}}{w_{x''}}\rvert\le r_{x'x''}\lVert w_{x'}\rVert\lVert w_{x''}
\rVert$. Since $r$ is symmetric,
\[
\Bigl\lVert\sum_{x'}w_{x'}\Bigr\rVert^2\le\sum_{x'}\lVert w_{x'}\rVert^2
\sup_{x'}\sum_{x''}r_{x'x''} .
\]
At most $(2n'+3)^4$ points have $s\le n'+1$ and at most $(2s+1)^4-(2s-1)^4=
64s^3+16s\le80s^3$ have $\lvert x''-x'\rvert_\infty=s$. With $n'+1+t\le(n'+2)
(1+t)/2$ for $t\ge1$ and $\sum_{t\ge0}(t+1)^3\xi^t=(1+4\xi+\xi^2)/(1-\xi)^4$,
\[
\begin{split}
\sum_{s\ge n'+2}\frac{80s^3\xi^{s-n'-1}}{1-\xi}&\le\frac{10(n'+2)^3}{1-\xi}
\sum_{t\ge1}(t+1)^3\xi^t\\
&=\frac{10(n'+2)^3\,\xi\,(8-5\xi+4\xi^2-\xi^3)}{(1-\xi)^5},
\end{split}
\]
so $\sup_{x'}\sum_{x''}r_{x'x''}\le R_{n'}$, which is (D).
\end{proof}

The numbers $\alpha_{n'}$ and $R_{n'}/n'^4$ decrease in $n'$, so $\eta$
decreases in $n'$, and $R_{n'}/n'^4\to16$, so $\eta\to4q$ as $n'\to\infty$.
As $\beta\to0$, $\eta=O(\beta)$
uniformly in $L$ and in $n'\ge2$, since $\eta$ is largest at $n'=2$; the constants are $C_A=1+O(\beta)$
and $C_B=(n'/(bn))^4(1+O(\beta))$, those of Theorem~\ref{thm:bprefine} up to
factors $1+O(\beta)$.

\begin{corollary}[explicit ranges]\label{cor:bpsplitranges}
Theorem~\ref{thm:bpsplitstrong} applies, whenever $\alpha_{n'}<1$ and $q^2+
\eta<1$, in the following cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $G=\SU(2)$, $\lvert\beta_W\rvert<\frac29$, with $\xi=\frac92\lvert
\beta_W\rvert$. For $\lvert\beta_W\rvert\le\frac1{100}$ and every $n'\ge8$,
$\eta<0.272$, $C_A<1.39$ and $C_B<1.39\,(n'/(bn))^4$.
\item $G=\SU(3)$, $\beta_W\ge0$ with $\zeta(\beta_W)<1$, with $\xi=\zeta(
\beta_W)$ as in Corollary~\ref{cor:bpranges}(ii).
\item $G\subset\U(N)$ closed and connected with semisimple Lie algebra,
$24N\lvert\beta\rvert<\kappa_G$, with $\xi=18N\lvert\beta\rvert/(\kappa_G-
6N\lvert\beta\rvert)$.
\end{enumerate}
\end{corollary}

\begin{proof}
The bounds $C^0_{ee'}\le\mathfrak c$ with $18\mathfrak c=\xi$ are those of
the proof of Corollary~\ref{cor:bpranges}: $\mathfrak c=\lvert\beta_W\rvert/4$
for $\SU(2)$, $18\mathfrak c=\zeta(\beta_W)$ for $\SU(3)$, and $\mathfrak c=N
\lvert\beta\rvert/(\kappa_G-6N\lvert\beta\rvert)$ from
Lemma~\ref{lem:bponelink}. The numbers $q$, $\alpha_{n'}$, $R_{n'}$ and $\eta$
increase with $\xi$, so in (i) it suffices to take $\xi=\frac9{200}$ and $n'=
8$. Then $q=\frac9{191}<0.04713$, $\mathfrak c=\frac1{400}$ and $\alpha_8=
\frac{141}{24448}<0.0058$. As $\xi(8-5\xi+4\xi^2-\xi^3)\le8\xi=0.36$ and
$(1-\xi)^5\ge1-5\xi=0.775$, $R_8\le19^4+10^4\cdot0.36/0.775<130321+4646=
134967$, and $R_8/((1-\alpha_8)8^4)<134967/(0.9942\cdot4096)<33.15$. So
$\eta<0.04713\cdot5.758<0.2714$, $q^2<0.0023$, $1-q^2-\eta>0.7263$ and
$(1-\eta)(1-\alpha_8)>0.7286\cdot0.9942>0.724$, which give the bounds.
\end{proof}

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpsplitstrong.png}
\caption{The split inequality at strong coupling. (a)~A coarse link $e$
enters the fine field through its path $\pi(e)$; in a gauge whose marked
link $l(e)$ lies in the cube $V'_{x'}$, a change of $V_e$ moves the fibre law
by at most $q$, and the cube, resampled given its exterior, feels that move
through $\partial V'_{x'}$ by at most $q$ again, so the exterior information
is at most $q^2$ (Theorem~\ref{thm:bpexterior}); two cubes at distance $s$
see each other through correlations of the fibre law that decay like
$\xi^{s-n'-1}/(1-\xi)$ (Lemma~\ref{lem:bpdecay}). (b)~The constants of
Theorem~\ref{thm:bpsplitstrong} for $\SU(2)$ at $n'=8$ and in the limit
$n'\to\infty$, where $\eta\to4q$; both tend to the value $1$ of the Haar
refinements as $\beta_W\to0$, and at $\lvert\beta_W\rvert=\frac1{100}$ they
are below $1.39$ (Corollary~\ref{cor:bpsplitranges}).}\label{fig:bpsplitstrong}
\end{figure*}

Figure~\ref{fig:bpsplitstrong} shows the mechanism and the constants.
At strong coupling $\mathrm{BP}$ for the Wilson measure is already given by
Corollary~\ref{cor:bpranges}; Theorem~\ref{thm:bpsplitstrong} shows that the
split mechanism of Theorem~\ref{thm:bprefine} survives a nonzero interaction
at the finest scale, with constants close to the best ones. It is (H2) at
the top step of a tower whose finest measure is a Wilson measure in the
range above. The measures $\mu^{(j)}$, $j<K$, of the tower are laws of block
variables, not Wilson measures, and the proofs above do not apply to them:
they use that the conditional law of the fine field given the path links is
the nearest-neighbour Wilson specification, with every link having eighteen
partners.

The weak-coupling obstructions bound $\mathrm{BP}$ on the smallest tori. The
following proposition shows where they act in the upward step. Let $X_n(
\beta)=38400\,n^4(\log\beta+6.11)/\beta$ be the bound of
Corollary~\ref{cor:bpresponse}.

\begin{proposition}[the obstructions on small tori]\label{prop:bpsmalltori}
Let $G=\SU(N)$, $N\ge2$, $\beta\ge1$, $b\ge2$, $n\ge2$, $L\ge2n+4$ even, $\mu'$
the Wilson measure of $\Lambda_{bL}$ at $\beta$ and $\mu^c=c_*\mu'$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every coarse plaquette satisfies $\mu^c(\lVert c_P-I\rVert_{\rm HS}^2)\le
b^4\mu'(\lVert U_p-I\rVert_{\rm HS}^2)$, the right side being the same for
every fine plaquette $p$. If $L=2n+4$ and $\mathrm{BP}_{\mu^c}(n,\varpi_c)$
holds, then $\varpi_c\le C'_Nb^4n^4\mu'(\lVert U_p-I\rVert_{\rm HS}^2)$ with
$C'_N$ of Proposition~\ref{prop:bpcoarsenec}(ii); for $N=2$, $\varpi_c\le b^4
X_n(\beta)$.
\item Let $N=2$, $L=2n+4$ and $n'=bn+2b-2$, so that $bL=2n'+4$. If
$\mathrm{BP}_{\mu^c}(n,\varpi_c)$ and $\mathrm S(n',n;C_A,C_B)$ hold with $C_B
\ge1$, then the constant $\varpi'=\min(1/C_A,\varpi_c/C_B)$ of
Theorem~\ref{thm:bpup}(i) satisfies $\varpi'\le X_{n'}(\beta)$, the bound of
Theorem~\ref{thm:bpfixed}(ii) for $\mu'$, for every $C_A>0$, by (i) alone.
\item Let $N=2$, $\beta\ge2$, $bL\ge8$ and $T=\Tr P_0$. If $\mathrm{BP}_{\mu^c}
(n,\varpi_c)$ holds, then
\[
\mu'\bigl(T^2(4-T^2)\bigr)^2\le\frac{9\cdot2^{19}\,b^{12}L^{11}n\,(\log\beta+
6.11)^3}{\varpi_c\beta}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The coarse plaquette $c_P$ is the holonomy of the boundary of a square of
$b^2$ fine plaquettes, so by Lemma~\ref{lem:bpstokes} and the Cauchy--Schwarz
inequality $\lVert c_P-I\rVert_{\rm HS}^2\le b^2\sum_p\lVert U_p-I\rVert_{\rm
HS}^2$ over these plaquettes, and the symmetries of $\Lambda_{bL}$ act
transitively on the plaquettes. The fine twist that multiplies the links
$(x,0)$ with $x_0=0$ by $z^{c_1}$ and the links $(x,1)$ with $x_1=0$ by
$z^{d_1}$ preserves $\mu'$; on a path $\pi(y,0)$ it changes only the first
link, and only when $y_0=0$, and likewise in direction $1$, so it induces the
coarse twist $Z_{c_1,d_1}$ and $\mu^c$ is invariant under the coarse twists.
$\mu^c$ has a continuous positive density (Lemma~\ref{lem:bpwilsonfibre}(i)),
so $\Var_{\mu^c}(\ReTr c_P)>0$. Proposition~\ref{prop:bpcoarsenec}(ii) gives
the bound, and for $N=2$ Lemma~\ref{lem:bpflat} gives $\mu'(\lVert U_p-I
\rVert_{\rm HS}^2)=2\mu'(2-\Tr U_p)\le2(\log\beta+6.11)/\beta$, with $2\cdot
19200=38400$.

(ii) $\varpi'\le\varpi_c/C_B\le\varpi_c\le b^4X_n(\beta)\le X_{n'}(\beta)$,
since $bn\le n'$.

(iii) The coarse Polyakov loop $P^c_0$ through $0$ in direction $0$ is the
product of the $bL$ fine links $(te_0,0)$, so $P^c_0\circ c=P_0$, and $h=(\Tr
P^c_0)^2/4$ is a real element of $\mathcal A^c$ with $h\circ c=T^2/4$. The proof of
Theorem~\ref{thm:bpneutral}(i) on $\Lambda_L$, with the coarse plaquettes and
their largest mean $\varepsilon^c$ of $\lVert c_P-I\rVert_{\rm HS}^2$, gives
$\mathcal E^c_n(h)\le4L^3n\varepsilon^c$, and $\varepsilon^c\le2b^4(\log\beta+
6.11)/\beta$ by (i). So $\Var_{\mu'}(h\circ c)=\Var_{\mu^c}(h)\le8b^4L^3n(\log
\beta+6.11)/(\varpi_c\beta)$. By~\eqref{eq:bpanticonc} and
Lemma~\ref{lem:bpflow}(iii) on $\Lambda_{bL}$, $\mu'(T^2(4-T^2))^2\le16\Var_{
\mu'}(h\circ c)\cdot36864(bL)^8(\log\beta+6.11)^2$, and $16\cdot8\cdot36864=9
\cdot2^{19}$.
\end{proof}

Through Theorem~\ref{thm:bpup}(i), Theorems~\ref{thm:bpfixed}(ii)
and~\ref{thm:bpneutral}(i) for the Wilson measure $\mu'$ on $\Lambda_{bL}$
bound $\varpi'=\min(1/C_A,\varpi_c/C_B)$ from above. By (ii) the first bound
follows from the bound (i) on $\varpi_c$ alone when $C_B\ge1$; and since
$(bL)^{11}n'C_B/\varpi_c\ge b^{12}L^{11}n/\varpi_c$ for $C_B\ge1$, the second,
$\mu'(T^2(4-T^2))^2\le9\cdot2^{19}(bL)^{11}n'(\log\beta+6.11)^3/(\varpi'\beta)$,
follows from (iii). So these obstructions give no lower bound on $C_A$ and
none on $C_B\ge1$: they bound the condition for the law of the block
variables on the coarse torus, the analogue of (H1) at that scale. On a tower
of straight-path maps over $\Lambda_{2n_0+4}$, whose composite is the
straight-path map with blocks of side $b^K$, (i) with $b^K$ in place of $b$,
equivalently Proposition~\ref{prop:bpcoarsenec}(iii) with
Lemma~\ref{lem:bpstokes}, bounds the constant of (H1) by $X_{n_K}(\beta)$ for
$n_K=b^Kn_0$ and $N=2$; along the
continuum tuning $n_k^4$ grows faster than $\beta_k$
(Remark~\ref{rem:bpstatus}), and this bound exceeds one for large $k$.
Corollary~\ref{cor:bpuptuning} uses an infinite set of tori for each $k$ and
does not need the smallest one.

\begin{remark}[what is proved about the split inequality for Wilson
measures]\label{rem:bpsplitstrong}
Proved: for every gauge-invariant measure, the split inequality follows from
a fibre Poincar\'e inequality (F), a bound (X) on the information of the fine
exterior of one cube on the block variables, and the almost orthogonality
(D) of that information for different cubes, with explicit constants; the
Haar refinements are the case $\rho=0$ (Theorem~\ref{thm:bpsplitcond}); on
one torus, every measure with a continuous positive density, in particular
the Wilson measure at every coupling and the laws of the block variables of
a tower, satisfies the split inequality with constants of order $e^{2\Omega}$
and $(L/n)^4$ (Proposition~\ref{prop:bptilt}). For
the Wilson measure with single-link coefficients at most $\mathfrak c$,
$18\mathfrak c<1$, on every torus: the fibre form satisfies $\Phi\ge(1-
\alpha_{n'})\mu'(\Var(f\mid c))$ (Theorem~\ref{thm:bpfibrepoinc}); the
exterior information is at most $q^2$ times the coarse form of the
refinement, so the fine form of a function of the block variables lies
between $1-q^2$ times that form and the form itself
(Theorem~\ref{thm:bpexterior}); correlations in the fibres decay
geometrically (Lemma~\ref{lem:bpdecay}); and $\mathrm S(n',n;1/((1-\eta)(1-
\alpha_{n'})),(n'/(bn))^4/(1-q^2-\eta))$ holds whenever $q^2+\eta<1$, with
constants within factors $1+O(\beta)$ of those of the refinements
(Theorem~\ref{thm:bpsplitstrong}), for $\SU(2)$, $\SU(3)$ and every compact
connected group with semisimple Lie algebra at small $\beta$, for $\SU(2)$ at
$\lvert\beta_W\rvert\le\frac1{100}$ and $n'\ge8$ with $C_A<1.39$ and $C_B<
1.39(n'/(bn))^4$ (Corollary~\ref{cor:bpsplitranges}). The obstructions of
Theorems~\ref{thm:bpfixed} and~\ref{thm:bpneutral} on small tori, carried
through Theorem~\ref{thm:bpup}, follow from bounds on the condition for the
law of the block variables and put no constraint on $C_A$ or on $C_B\ge1$
(Proposition~\ref{prop:bpsmalltori}).

Not proved: the split inequality with constants independent of the torus
for the laws $\mu^{(j)}$ of the block variables below the finest scale of a
tower, which are not Wilson measures and to which the proofs of
Theorems~\ref{thm:bpfibrepoinc}--\ref{thm:bpsplitstrong} do not apply; the
split inequality with constants independent of the torus for the Wilson
measure outside the strong-coupling range, in particular along the tuning, where the range contains finitely many $k$, for $\U(1)$ at $\beta>0$
and for $\SU(2)$ on calm fibres, where none of (F), (X), (D) is proved; the
optimal constants at strong coupling; whether the split inequality holds or
fails at weak coupling, on small tori or on large ones; (H1) along the
tuning. Neither $\mathrm{BP}$ along the tuning nor the mass gap is proved
here.
\end{remark}

\subsection{The condition at the coarsest scale}\label{ssec:bpcoarse}

This subsection treats the hypothesis (H1) of
Corollary~\ref{cor:bpuptuning}, the condition $\mathrm{BP}(n_0,\varpi_0)$
for the laws $\mu^{(0)}_{k,L}$ of the block variables at the coarsest
spacing $a_0$. These laws are not Wilson measures: for the straight-path
maps they have smooth positive densities whose logarithms, the induced
actions, couple every pair of coarse links. The first part proves a
criterion for $\mathrm{BP}$ that uses only the single-link conditional laws
of such a measure, with no product form of the action and no finite range:
a Dobrushin condition on the Kantorovich coefficients of the single links,
or a bound of Bakry--\'Emery type on the Hessian of the induced action. It
recovers the leading term of Corollary~\ref{cor:bpranges}(iii) for the
Wilson action. The second part places (H1) among the other statements. It
follows from $\mathrm{BP}(n_k,\varpi)$ along the tuning with the coarse cube
enlarged by one, so that under (H2) it is equivalent to the conclusion of
Corollary~\ref{cor:bpuptuning} up to one unit of cube size; it is
independent of (H2); and it fails for the block laws of a measure whose
local gauge-invariant covariances vanish beyond a fixed distance, the
failure being carried by the Polyakov loops of the coarse torus.

\emph{Setting.} Let $G\subset\U(N)$ be compact, $\delta$ a bi-invariant
metric of diameter $D$ on $G$, $n\ge2$, $\Lambda_L$ the torus with $L\ge2n+
4$ even and $E$ its links, with $V_x$, $P^\varrho_x$ and $\mathcal E^\varrho_n$
as in Sec.~\ref{ssec:bpblock}. Let $\varrho$ be a probability measure on
$G^E$ with a continuous positive density $\rho$ with respect to
$\lambda_E$. For $V\subset E$ and $U\in G^E$ put
\[
\gamma^\varrho_V(d\sigma\mid U)=\frac{\rho(\sigma,U_{E\setminus V})\,
\lambda_V(d\sigma)}{\int\rho(\sigma',U_{E\setminus V})\,\lambda_V(d\sigma')} .
\]
This law depends only on $U_{E\setminus V}$ and continuously on it,
$P^\varrho_xf(U)=\int f\,d\gamma^\varrho_{V_x}(\cdot\mid U)$ is a version of the
conditional expectation under $\varrho$ given the links outside $V_x$, and
for $e\in V$ the conditional law of $\sigma_e$ under $\gamma^\varrho_V(\cdot
\mid U)$ given the other links of $V$ is $\gamma^\varrho_{\{e\}}(\cdot\mid
\sigma,U_{E\setminus V})$, for every $U$ and $\sigma$. For $j\notin V$ let
\[
C^\varrho_{V,j}=\sup\frac{W_1^{d_V}\bigl(\gamma^\varrho_V(\cdot\mid U),
\gamma^\varrho_V(\cdot\mid U')\bigr)}{\delta(U_j,U'_j)},
\]
the supremum over the pairs $U,U'$ that differ only at $j$, and $C^\varrho_{
ee'}=C^\varrho_{\{e\},e'}$ for $e\ne e'$. For a Wilson measure these are the
coefficients $C^0_{V,j}$, $C^0_{ee'}$ of Sec.~\ref{ssec:bpstrong}; for a
general $\varrho$, $C^\varrho_{ee'}$ need not vanish when $e$ and $e'$ are not
partners. For links $e\ne j$ with base points $b(e)$, $b(j)$ let $\Delta=
b(e)-b(j)$, with coordinates in $(-L/2,L/2]$, and
\[
w_n(e,j)=\sum_{\nu=0}^3\min\bigl(\lvert\Delta_\nu\rvert,n\bigr).
\]

\begin{lemma}\label{lem:bpcoarseblock}
Suppose that $c_\varrho=\max_{k\in E}\sum_{e\in E\setminus\{k\}}C^\varrho_{ek}<
1$. Then for every $V\subset E$ and every link $j\notin V$,
\[
C^\varrho_{V,j}\le\frac1{1-c_\varrho}\sum_{e\in V}C^\varrho_{ej}.
\]
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:bpblock} applies with the kernels
$\gamma^\varrho$. Let $U,U'$ differ only at $j$, let $\pi^*$ be a coupling of
$\gamma=\gamma^\varrho_V(\cdot\mid U)$ and $\gamma'=\gamma^\varrho_V(\cdot\mid
U')$ that minimises $\sum_{e\in V}\E_\pi\delta(\sigma_e,\sigma'_e)$, and
$\varrho^*(e)=\E_{\pi^*}\delta(\sigma_e,\sigma'_e)$. Resampling the pair at
$e\in V$ from an optimal coupling of $\gamma^\varrho_{\{e\}}(\cdot\mid\sigma,
U_{E\setminus V})$ and $\gamma^\varrho_{\{e\}}(\cdot\mid\sigma',U'_{E\setminus
V})$, chosen measurably~\cite[Cor.~5.22]{Vil09}, gives a coupling of $\gamma$
and $\gamma'$. The two conditioning configurations differ at the links of
$V\setminus\{e\}$ and at $j$; changing them one at a time and using the
definition of the coefficients bounds the new expected distance at $e$ by
$\sum_{k\in V\setminus\{e\}}C^\varrho_{ek}\varrho^*(k)+C^\varrho_{ej}\delta(U_j,
U'_j)$, and minimality gives
\[
\varrho^*(e)\le\sum_{k\in V\setminus\{e\}}C^\varrho_{ek}\varrho^*(k)+C^\varrho_{
ej}\,\delta(U_j,U'_j).
\]
Summing over $e\in V$ and using $\sum_{e\in V\setminus\{k\}}C^\varrho_{ek}\le
c_\varrho$ gives
\[
(1-c_\varrho)\sum_e\varrho^*(e)\le\delta(U_j,U'_j)\sum_{e\in V}C^\varrho_{ej},
\]
and $W_1^{d_V}(\gamma,\gamma')\le\sum_e\varrho^*(e)$.
\end{proof}

\begin{theorem}[a single-link criterion for general measures]
\label{thm:bpcoarse}
Let $\varrho$ be as in the setting, $n\ge2$ and $L\ge2n+4$ even.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\sum_{x:\,j\notin V_x}C^\varrho_{V_x,j}\le\alpha n^4$ for every link
$j$, with $\alpha<1$, then $(1-\alpha)\Var_\varrho(f)\le\mathcal E^\varrho_n(f)$
for every real $f\in L^2(\varrho)$; if $\varrho$ is gauge invariant,
$\mathrm{BP}_\varrho(n,1-\alpha)$ holds.
\item If $c_\varrho<1$, the hypothesis of \textup{(i)} holds with
\[
\alpha=\alpha_n(\varrho)=\frac1{(1-c_\varrho)\,n}\max_{j\in E}\sum_{e\ne j}
C^\varrho_{ej}\,w_n(e,j),
\]
so $\mathrm{BP}_\varrho(n,1-\alpha_n(\varrho))$ holds for gauge-invariant
$\varrho$ whenever $\alpha_n(\varrho)<1$. With $m_\varrho=\max_j\sum_{e\ne j}
C^\varrho_{ej}\lvert\Delta\rvert_1$ and, for $R\ge1$, $t_\varrho(R)=\max_j
\sum_{e:\,\lvert\Delta\rvert_\infty>R}C^\varrho_{ej}$,
\[
\alpha_n(\varrho)\le\frac{m_\varrho}{(1-c_\varrho)\,n},\qquad\alpha_n(\varrho)
\le\frac4{1-c_\varrho}\Bigl(\frac{Rc_\varrho}n+t_\varrho(R)\Bigr).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $U,U'$ differ only at a link $i$, and couple $\mathcal K^\varrho(U,
\cdot)$ and $\mathcal K^\varrho(U',\cdot)$ by choosing the same $x$. If $i\in
V_x$, the two exteriors agree, so do the laws of the resampled cube, and
the identity coupling costs nothing. If $i\notin V_x$, an optimal coupling
of the two cube laws costs at most $C^\varrho_{V_x,i}\delta(U_i,U'_i)$, and
the link $i$ adds $\delta(U_i,U'_i)$. The $x$ with $i\notin V_x$ number
$L^4-n^4$, so
\[
W_1^{d_E}\bigl(\mathcal K^\varrho(U,\cdot),\mathcal K^\varrho(U',\cdot)\bigr)
\le\Bigl(1-\frac{(1-\alpha)n^4}{L^4}\Bigr)\delta(U_i,U'_i).
\]
This is the contraction of the proof of Proposition~\ref{prop:avgsup}(i)
with $\kappa_0=(1-\alpha)n^4/L^4$; the rest of that proof uses only that
the $P^\varrho_x$ are the orthogonal projections of $L^2(\varrho)$ given by
everywhere defined kernels, and it gives $\ip f{(I-\mathcal K^\varrho)f}\ge
\kappa_0\Var_\varrho(f)$, which is the claim after multiplication by
$L^4/n^4$.

(ii) By Lemma~\ref{lem:bpcoarseblock},
\[
\sum_{x:\,j\notin V_x}C^\varrho_{V_x,j}\le\frac1{1-c_\varrho}\sum_{e\ne j}
C^\varrho_{ej}\,\#\{x:e\in V_x,\ j\notin V_x\}.
\]
A link with base point $b'$ lies in $V_x$ exactly when $b'-x\in[0,n)^4$
modulo $L$. Since $L\ge2n$, for $t\in[0,n)$ and $\lvert d\rvert\le L/2$ the
residue of $t+d$ lies in $[0,n)$ only if $t+d\in[0,n)$, so the $x$ with
$e,j\in V_x$ number $\prod_\nu(n-\lvert\Delta_\nu\rvert)_+$. With $s_\nu=
\min(\lvert\Delta_\nu\rvert,n)/n\in[0,1]$ and $\prod_\nu(1-s_\nu)\ge1-
\sum_\nu s_\nu$,
\[
\#\{x:e\in V_x,\ j\notin V_x\}=n^4-\prod_\nu(n-\lvert\Delta_\nu\rvert)_+\le
n^3w_n(e,j),
\]
which gives $\alpha_n(\varrho)$. Finally $w_n(e,j)\le\lvert\Delta\rvert_1\le4
\lvert\Delta\rvert_\infty$ and $w_n(e,j)\le4n$; splitting the sum at
$\lvert\Delta\rvert_\infty=R$ gives the last bound.
\end{proof}

The criterion depends on $\varrho$ only through the column sums of its
single-link coefficients and their first moment or tail; it uses no
locality of the specification, and the bound holds on all of $L^2(\varrho)$.
For $\varrho$ given by an action the coefficients are bounded by its
Hessian.

\begin{lemma}\label{lem:bpcoarsehess}
Let $G\subset\U(N)$ be closed and connected with semisimple Lie algebra,
$\delta$ the geodesic distance of $\ip XY=-\Tr(XY)$, and $\varrho$ the
probability measure with density proportional to $e^{-H}$, $H\in C^2(G^E)$.
For a link $e$, a configuration $U$ and $X\in\g$ let $U^{e,X}$ be $U$ with
$U_e$ replaced by $U_ee^X$. Suppose that there are $h_e<\kappa_G$ and
$J_{ee'}\ge0$ with
\[
\frac{d^2}{dt^2}H(U^{e,tX})\Big|_{t=0}\ge-h_e\lvert X\rvert^2
\]
and
\[
\Bigl\lvert\frac{\partial^2}{\partial s\,\partial t}H\bigl((U^{e,sX})^{e',tY}
\bigr)\Big|_{0}\Bigr\rvert\le J_{ee'}\lvert X\rvert\,\lvert Y\rvert
\]
for all $U$, all $X,Y\in\g$ and all links $e\ne e'$. Then
$C^\varrho_{ee'}\le J_{ee'}/(\kappa_G-h_e)$.
\end{lemma}

\begin{proof}
Given the other links, the law of $U_e$ is $\nu\propto e^{-V}dU$ with
$V(\sigma)=H(\sigma,U_{E\setminus e})$. The geodesics of the bi-invariant
metric through $\sigma$ are the curves $\sigma e^{tX}$, so the first
hypothesis says $\Hess V\ge-h_e$, and $\Ric_G+\Hess V\ge K_1=\kappa_G-h_e>
0$. As in the proof of Lemma~\ref{lem:bponelink}, $\lvert\Cov_\nu(g,u)\rvert
\le\lVert\nabla g\rVert_\infty\lVert\nabla u\rVert_\infty/K_1$ for smooth $g,u$.
Let $U,U'$ differ only at $e'$, with $U'_{e'}=U_{e'}e^{\delta X}$, $\lvert X
\rvert=1$ and $\delta=\delta(U_{e'},U'_{e'})$, along a minimising geodesic,
and let $\nu_s\propto e^{-V_s}$ be the law of $U_e$ given the configuration
$U^{e',sX}$ outside $e$. Then $\frac d{ds}\nu_s(g)=-\Cov_{\nu_s}(g,\partial_s
V_s)$, and by the second hypothesis the gradient of $\sigma\mapsto\partial_s
V_s(\sigma)$ has norm at most $J_{ee'}$. For smooth $g$ that are
$1$-Lipschitz for $\delta$ this gives $\lvert\nu_0(g)-\nu_\delta(g)\rvert\le
J_{ee'}\delta/K_1$, and the approximation and duality argument of that
proof gives the bound.
\end{proof}

\begin{corollary}\label{cor:bpcoarsehess}
Under the hypotheses of Lemma~\textup{\ref{lem:bpcoarsehess}} put
$\theta_{ej}=J_{ej}/(\kappa_G-h_e)$ and $c_H=\max_k\sum_{e\ne k}\theta_{ek}$.
If $c_H<1$ and $L\ge2n+4$, then every real $f\in L^2(\varrho)$ satisfies
$(1-\alpha)\Var_\varrho(f)\le\mathcal E^\varrho_n(f)$ with
\[
\alpha=\frac1{(1-c_H)\,n}\max_j\sum_{e\ne j}\theta_{ej}\,w_n(e,j)
\]
whenever $\alpha<1$. For the Wilson action, $H=-N\beta\sum_p\ReTr U_p$, one
may take $h_e=6N\lvert\beta\rvert$ and $J_{ee'}=N\lvert\beta\rvert$ for
partners and $0$ otherwise, and $\alpha=18N\lvert\beta\rvert/((\kappa_G-24N
\lvert\beta\rvert)n)$, the leading term of $\alpha_n$ in
Corollary~\textup{\ref{cor:bpranges}(iii)}. The numbers $h_e$ and $J_{ee'}$
may be taken subadditive in $H$: if $H=H_1+H_2$ and they are admissible for
$H_1$ and for $H_2$, their sums are admissible for $H$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:bpcoarsehess}, $c_\varrho\le c_H$ and $\alpha_n(\varrho)\le
\alpha$, and Theorem~\ref{thm:bpcoarse} applies. For the Wilson action the
proof of Lemma~\ref{lem:bponelink} gives the second derivative at least
$-6N\lvert\beta\rvert\lvert X\rvert^2$ and, by Lemma~\ref{lem:mixed}, the mixed
derivatives of the one plaquette that contains two partners at most
$N\lvert\beta\rvert\lvert X\rvert\lvert Y\rvert$; partners of $j$ have $w_n=1,
1,0,1,1,2$ in each of the three planes through $j$, eighteen in all, and
$1-c_H=(\kappa_G-24N\lvert\beta\rvert)/(\kappa_G-6N\lvert\beta\rvert)$.
Subadditivity is the triangle inequality for second derivatives.
\end{proof}

So the criterion holds for every $C^2$ perturbation of a Wilson action in
the range of Corollary~\ref{cor:bpranges}(iii) whose Hessian blocks are
small in the norms above, local or not; this is the analogue of
Proposition~\ref{prop:cubeopen} without the gauge and without a finite
range. The block laws are of this kind of object.

\begin{lemma}\label{lem:bpcoarselaw}
Let $c$ be the straight-path map with blocks of side $b\ge2$ from
$\Lambda_{bL}$ to $\Lambda_L$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\mu'$ has a continuous positive density $r$ with respect to
$\lambda_{E'}$, then $c_*\mu'$ has the continuous positive density $V\mapsto
\nu_V(r)$ with respect to $\lambda_E$, of class $C^m$ if $r$ is.
\item Let $c'$ be the straight-path map with blocks of side $b'\ge2$ from
$\Lambda_{b'bL}$ to $\Lambda_{bL}$, and $R$, $R'$, $R''$ the Haar
refinements along $c$, $c'$ and the straight-path map $c\circ c'$ with
blocks of side $bb'$. Then $R'(R(\varrho))=R''(\varrho)$ for every
probability measure $\varrho$ on $G^E$.
\item For $G=\SU(N)$, $c\circ Z_{c_1,d_1}=Z_{c_1,d_1}\circ c$ for the centre
twists of Sec.~\textup{\ref{ssec:bpstrong}} on $\Lambda_{bL}$ and on
$\Lambda_L$, and $c$ intertwines the translations by $b$ of $\Lambda_{bL}$
with the unit translations of $\Lambda_L$. So $c_*\mu'$ inherits invariance
under these maps from $\mu'$.
\end{enumerate}
In particular, for straight-path maps $c_j$ in Corollary~\textup{\ref{cor:bpuptuning}},
$\mu^{(0)}_{k,L}=(c^{(k)})_*\mu_{k,L}$ with $c^{(k)}=c_1\circ\dots\circ c_k$
the straight-path map with blocks of side $2^k$; it has the smooth positive
density $V\mapsto\nu_V(\prod_p\varphi(U_p))/Z$, it is gauge invariant and
invariant under the centre twists and the translations of
$\Lambda_{L_0}$, and Theorem~\textup{\ref{thm:bpcoarse}} and
Lemma~\textup{\ref{lem:bpcoarsehess}} apply to it, with the induced action
$H^{(0)}_{k,L}(V)=-\log\nu_V(\prod_p\varphi(U_p))$ in place of $H$.
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:bprefine}(i), $\lambda_{E'}=\int\lambda_E(dV)\nu_V$, so
$\mu'(\psi\circ c)=\int\lambda_E(dV)\psi(V)\nu_V(r)$ for bounded Borel $\psi$.
Under $\nu_V$ the first $b-1$ links of each path and the links of $E'_0$
are independent Haar variables $u$, and the last link of $\pi(e)$ is the
inverse of the product of the others times $V_e$; so $\nu_V(r)=\int r(\Phi(V,
u))\,du$ with $\Phi$ smooth. Continuity and differentiability under the
integral follow from the uniform continuity of $r$ and of its derivatives
on the compact group, and $\nu_V(r)\ge\min r>0$.

(ii) The map $c\circ c'$ multiplies the $bb'$ links of the straight path
from $b'by$ to $b'b(y+e_\nu)$, which consists of the paths of $c'$ of the
$b$ links of the path $\pi(y,\nu)$ of $c$. It suffices to show $\int\nu_V(dW)
\,\nu'_W=\nu''_V$ for every $V$, with the obvious notation. Under $\nu_V$ the
links $W_1,\dots,W_{b-1}$ of $\pi(e)$ and the links of $E'_0$ are
independent Haar variables and $W_b=(W_1\cdots W_{b-1})^{-1}V_e$. If $W_i$
is a Haar variable and the links of its $c'$-path have law $\nu'^{(b')}_{
W_i}$ given $W_i$, then by Lemma~\ref{lem:bpfibrelaw}(i) all $b'$ of them are
independent Haar variables. Hence under $\int\nu_V(dW)\nu'_W$ the first
$bb'-1$ links of the path of $c\circ c'$ are independent Haar variables, the
last is the inverse of their product times $V_e$, and every link on no path
of $c\circ c'$, which lies on the $c'$-path of a link of $E'_0$ or is on no
$c'$-path, is an independent Haar variable. This is $\nu''_V$.

(iii) The coarse link $(y,0)$ is the product of the fine links
$(by+te_0,0)$, $0\le t<b$, and exactly one of them has $0$-coordinate $0$
when $y_0=0$, none otherwise; the twist multiplies it by a central element.
The links of the other directions are not affected, and likewise for the
direction $1$. The statement on translations is immediate, and the
Wilson measure is invariant under the twists and the translations.

The composite statement is (ii)--(iii) and the identity $c_1\circ\dots\circ
c_k=c^{(k)}$, and the density is (i) with $r\propto\prod_p\varphi(U_p)$.
\end{proof}

Through Theorem~\ref{thm:bpcoarse}, (H1) reduces to bounds on single coarse
links, uniform along the tuning, and the cube side $n_0$ is free.

\begin{corollary}[what the criterion needs from the block laws]
\label{cor:bpcoarseH1}
In Corollary~\textup{\ref{cor:bpuptuning}} let the $c_j$ be straight-path
maps, and write $C^{(k,L)}_{ej}$ for the single-link coefficients of
$\mu^{(0)}_{k,L}$ on $\Lambda_{L_0}$, $L=2^kL_0$. Suppose that there are
$c<1$ and $R\ge1$ with
\[
\sum_{e\ne j}C^{(k,L)}_{ej}\le c,\qquad\sum_{e:\,\lvert\Delta\rvert_\infty>R}
C^{(k,L)}_{ej}\le\frac{1-c}{16}
\]
for all $k$, all $L\in\mathcal L_k$ and all links $j$. Then (H1) holds with
$\varpi_0=\frac12$ for every $n_0\ge\max(2,16Rc/(1-c))$ for which every
$L\in\mathcal L_k$ has $L_0\ge2n_0+4$. The same holds if the induced actions
$H^{(0)}_{k,L}$ satisfy the hypotheses of
Lemma~\textup{\ref{lem:bpcoarsehess}} with $\theta_{ej}=J_{ej}/(\kappa_G-h_e)$
in place of $C^{(k,L)}_{ej}$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:bpcoarse}(ii),
\[
\alpha_{n_0}\le\frac{4Rc}{(1-c)\,n_0}+\frac{4t(R)}{1-c}\le\frac14+\frac14 .
\]
For the second statement use
Lemma~\ref{lem:bpcoarsehess} and the monotonicity of these bounds in the
coefficients.
\end{proof}

These are statements about the induced action of $k$ steps at the spacing
$a_0$, uniform in $k$ and in the torus. The results of this paper do not
supply them for any $k$ with $\beta_k$ outside the strong-coupling range:
Corollary~\ref{cor:bpranges} bounds the coefficients of Wilson measures,
Theorem~\ref{thm:chartdecay} and Sec.~\ref{sec:islands} concern the law of
the fine field given the block variables, and
Proposition~\ref{prop:relstep} concerns one step of the cut-off average at
weak coupling. For the finitely many $k$ in the strong-coupling range the
criterion is not needed, since the descent of Sec.~\ref{ssec:bpblock}
already gives (H1) there, with the cube enlarged by one.

\begin{proposition}[the place of (H1)]\label{prop:bpcoarsezero}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $\mu'$ be a gauge-invariant probability measure on $G^{E'}$,
$c$ the straight-path map with blocks of side $b\ge2$, $n\ge2$, $L\ge2n+4$
even, $2\le n'\le b(n-1)+1$ with $bL\ge2n'+4$, and $\varpi_c=\varpi'(n'/
(bn))^4$. Then $\mathrm{BP}_{\mu'}(n',\varpi')$ implies
$\mathrm{BP}_{c_*\mu'}(n,\varpi_c)$.
\item In Corollary~\textup{\ref{cor:bpuptuning}} with straight-path maps,
if $\mathrm{BP}(n_k,\varpi)$ holds for $\mu_{k,L}$ and $L_0\ge2n_0+6$, then
$\mathrm{BP}(n_0+1,\varpi_1)$ holds for $\mu^{(0)}_{k,L}$, with $\varpi_1=
\varpi(n_0/(n_0+1))^4$. For
$G=\SU(2)$ and $\lvert\beta_{k,W}\rvert<\frac{16}{105}$ this holds with
$\varpi=1-\alpha_{n_k}$, $\alpha_{n_k}$ as in
Corollary~\textup{\ref{cor:bpranges}(i)}.
\item Under \textup{(H2)}, \textup{(H1)} implies $\mathrm{BP}(n_k,\varpi)$ for
all $k$ with $\varpi=\min(\varpi_0,1/C_A)/\Gamma$, which implies \textup{(H1)}
at the cube size $n_0+1$, with the constant $\varpi(n_0/(n_0+1))^4$, on the
tori with $L_0\ge2n_0+6$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The straight-path map satisfies (B1) with $r=0$, since $c_{(y,\nu)}$
depends only on the links with base points $by+te_\nu\in B_y$, and the proof
of Theorem~\ref{thm:bpdescent}(i),(ii) holds with $r=0$: then $y(x')$ has
coordinates $\lfloor x'_i/b\rfloor$, $Q_y=by+[0,bn)^4$, and $x'_i+n'-1\le
by_i+b-2+n'\le by_i+bn-1$ by the bound on $n'$, so $V'_{x'}$ has its base
points in $Q_y$; a coarse link $(z,\nu)$ with $z\notin y+[0,n)^4$ depends
only on links with base points in $B_z$, which is disjoint from $Q_y$. The
rest of that proof does not involve $r$.

(ii) Apply (i) to $c^{(k)}$, with $b=2^k$, $n'=n_k=b\,n_0$ and $n=n_0+1$, so
that $n'\le b(n-1)+1$; the coarse torus $\Lambda_{L_0}$ has $L_0\ge2n+4$, and
$L=2^kL_0\ge2n_k+4$. The constant is $\varpi(n_k/(bn))^4=\varpi(n_0/(n_0+
1))^4$. For $\SU(2)$, Corollary~\ref{cor:bpranges}(i) gives
$\mathrm{BP}(n_k,1-\alpha_{n_k})$ on every torus, since the threshold $4n^2/
(18n^2+18n-3)$ increases with $n$ and equals $\frac{16}{105}$ at $n=2$.

(iii) Corollary~\ref{cor:bpuptuning} and (ii).
\end{proof}

Part (iii) says
that, given (H2), the coarsest condition is necessary and sufficient for
the conclusion of Corollary~\ref{cor:bpuptuning} up to one unit of cube
size, so no proof of $\mathrm{BP}(n_k,\varpi)$ by the upward step avoids it.
The condition also imposes two necessary conditions on the block laws,
which hold for every gauge-invariant measure and use no locality.

\begin{proposition}[what the condition forces]\label{prop:bpcoarsenec}
Let $\varrho$ be a gauge-invariant probability measure on the links of
$\Lambda_L$ for which $\mathrm{BP}_\varrho(n,\varpi)$ holds, and $P_y$ the
Polyakov loops of Sec.~\textup{\ref{ssec:bpstrong}}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The averaged Polyakov loops satisfy
\[
\Var_\varrho\Bigl(L^{-3}\sum_{y:\,y_0=0}\ReTr P_y\Bigr)\le\frac{N^2n^2}{\varpi
L^2},
\]
and the same holds for the imaginary parts.
\item Let $G=\SU(N)$, $L=2n+4$, let $\varrho$ be invariant under the centre
twists $Z_{c_1,d_1}$, let $\Var_\varrho(\ReTr U_p)>0$ for some plaquette $p$,
and $\varepsilon=\max_p\varrho(\lVert U_p-I\rVert_{\rm HS}^2)$. Then $\varpi\le
C'_Nn^4\varepsilon$, with $C'_2=19200$ and $C'_N=\max(2048(N^2-1)N^2(N-1)^2
/c_N,\,2048/\eta_N^2)$, $c_N,\eta_N$ as in
Lemma~\textup{\ref{lem:bpcommute}}.
\item In Corollary~\textup{\ref{cor:bpuptuning}} with straight-path maps,
\textup{(H1)} implies, for all $k$ and $L\in\mathcal L_k$,
\[
\Var_{\mu_{k,L}}\Bigl(L_0^{-3}\sum_{y:\,y_0=0}\ReTr P_{2^ky}\Bigr)\le\frac{N^2
n_0^2}{\varpi_0L_0^2},
\]
the $P_{2^ky}$ being Polyakov loops of $\Lambda_L$; and if $G=\SU(N)$ and
$L=2^k(2n_0+4)\in\mathcal L_k$, the holonomies $W$ of the squares of side
$2^k$ with corners in $2^k\Z^4$ satisfy $\max_W\mu_{k,L}(\lVert W-I\rVert_{\rm
HS}^2)\ge\varpi_0/(C'_Nn_0^4)$.
\item If $G=\SU(2)$ and $\varrho$ on $\Lambda_{2n+4}$ has a continuous positive
density, is invariant under the centre twists and satisfies the hypothesis
of Theorem~\textup{\ref{thm:bpcoarse}(i)} with $\alpha\le\frac12$, then
$\varepsilon\ge1/(38400\,n^4)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This is the proof of Theorem~\ref{thm:bpfixed}(i) without the symmetry:
$\lVert g_y-P^\varrho_xg_y\rVert_2\le N$ for $g_y=\ReTr P_y$, so the right side
of $\mathrm{BP}$ for the average is at most $N^2n^2/L^2$, and the left side is
$\varpi$ times its variance.

(ii) The proof of Theorem~\ref{thm:bpfixed}(ii),(iii), before the use of
Lemma~\ref{lem:bpflat}, uses the measure only through its invariance under
the $Z_{c_1,d_1}$, which makes the traces $F_{ab}$ centred, through the mean
of $\lVert U_p-I\rVert_{\rm HS}^2$ at each plaquette, which enters as an upper
bound and may be replaced by $\varepsilon$, and through $\varpi\le2$, which
the proof of Proposition~\ref{prop:bpscales}(ii) gives from the plaquette
$p$. Lemmas~\ref{lem:bpstokes} and~\ref{lem:bpcommute} are deterministic.

(iii) By Lemma~\ref{lem:bpcoarselaw}, $\mu^{(0)}_{k,L}$ is gauge invariant,
invariant under the centre twists, and has a continuous positive density,
so $\Var(\ReTr c_P)>0$. The Polyakov loops of $\Lambda_{L_0}$ are those of
$\Lambda_L$ through the sites $2^ky$, and the plaquette variables $c_P$ are
the holonomies $W$. Apply (i) and (ii).

(iv) Theorem~\ref{thm:bpcoarse}(i) gives $\mathrm{BP}(n,\frac12)$, and (ii)
gives $\frac12\le19200\,n^4\varepsilon$.
\end{proof}

Part (iv) is an obstruction to the criterion on the smallest torus: a law
of the block variables whose plaquettes are close to $I$ in the mean cannot
satisfy it there. The condition (H1) is posed on all $L\in\mathcal L_k$, and
on large tori (i) asks that the spatially averaged Polyakov loops of the
coarse torus decorrelate. That requirement is not implied by the decay of
local correlations, and it is independent of (H2), as the following
measure shows. For $G=\SU(N)$, $N\ge2$, and $\theta\in[0,2\pi)$ let
$h_\theta$ be the configuration of $\Lambda_L$ with $(h_\theta)_{(y,0)}=
\operatorname{diag}(e^{i\theta},e^{-i\theta},1,\dots,1)$ and $(h_\theta)_{(y,
\nu)}=I$ for $\nu\ne0$, and let $\tau_L$ be the law of the configuration
$\hat g\cdot h_\theta$, $(\hat gh_\theta)_{(y,\nu)}=\hat g(y)(h_\theta)_{(y,
\nu)}\hat g(y+e_\nu)^{-1}$, with $\theta$ uniform and $\hat g$ a Haar
distributed gauge transformation independent of $\theta$. It is a random
flat connection with a uniformly distributed holonomy around the direction
$0$.

\begin{proposition}[a flat coarse law]\label{prop:bpcoarseflat}
Let $G=\SU(N)$, $N\ge2$, $n\ge2$ and $L\ge\max(2n+4,8)$ even.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\tau_L$ is gauge invariant; every gauge-invariant function of the
links with base points in a box of side at most $L/2$ is $\tau_L$-almost
surely constant; and $\varpi\Var_{\tau_L}(f)\le\mathcal E^{\tau_L}_n(f)$ fails
for $\varpi>n^2/L^2$ both for the charged function $f=L^{-3}\sum_{y:\,y_0=0}
\ReTr P_y$ and for the neutral function $f=L^{-3}\sum_{y:\,y_0=0}\lvert\Tr
P_y\rvert^2$. So $\mathrm{BP}_{\tau_L}(n,\varpi)$ and its restriction to
$\mathcal A_0$ fail for $\varpi>n^2/L^2$.
\item Let $c$ be the straight-path map with blocks of side $b\ge2$ and
$\mu'=R(\tau_L)$ on $\Lambda_{bL}$. Then $c_*\mu'=\tau_L$, and $\Cov_{\mu'}(f,
g)=0$ for all continuous gauge-invariant $f,g$ that depend only on the links
with base points in boxes $B,B'$ of side at most $bL/2$ with $d(B,B')\ge
b$.
\item Let $n_0\ge2$, $L_0\ge\max(2n_0+4,8)$ even, and for each $k$ let
$\mu_{k}=R^{(k)}(\tau_{L_0})$ be the Haar refinement along $c^{(k)}$, on
$\Lambda_{2^kL_0}$, with the tower of straight-path maps $c_j$ of side two.
Then $\mu^{(j)}=R_j\circ\dots\circ R_1(\tau_{L_0})$, $\mathrm S(n_j,n_{j-1};1,1)$
holds for $(\mu^{(j)},c_j)$ with $n_j=2^jn_0$, so (H2) holds with $C_A=1$ and
$\Gamma=1$; $\mu^{(0)}=\tau_{L_0}$, so $\mathrm{BP}(n_0,\varpi_0)$ fails for it
when $\varpi_0>n_0^2/L_0^2$; and the local gauge-invariant covariances of
$\mu_k$ vanish at distance at least $2^k$, that is, at physical distance
$a_0$.
\item Let $b\ge2$, $L\ge2n+4$ and $bL\ge2n'+4$, let $\tau'$ be the law of
$(\hat g(x)(h_\theta)_{(x,\mu)}\hat g(x+e_\mu)^{-1})_{(x,\mu)\in E'_0}$, with
$h_\theta$ and $\hat g$ now on $\Lambda_{bL}$, and $\mu'=\lambda_{E'\setminus
E'_0}\otimes\tau'$. Then $\mu'$ is gauge invariant, $c_*\mu'=\lambda_E$
satisfies $\mathrm{BP}(n,1)$, $\mathrm{BP}_{\mu'}(n',\varpi')$ fails for
$\varpi'>\frac{64}{49}n'^2/(bL)^2$, and constants for which $\mathrm S(n',n;
C_A,C_B)$ holds for $(\mu',c)$ satisfy $\max(C_A,C_B)\ge\frac{49}{64}(bL)^2/
n'^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{An averaging bound.} Let $\varrho$ be a probability measure on the links
of $\Lambda_M$, $S$ a set of sites with $y_0=0$, and $g_y$, $y\in S$, a
function of the links of the line through $y$ in the direction $0$, such
that $\varrho$-almost surely all $g_y$ equal one random variable of variance
$v>0$. For $f=\lvert S\rvert^{-1}\sum_{y\in S}g_y$, $\Var_\varrho(f)=v$; $P^\varrho_x
g_y=g_y$ unless the line meets $V_x$, which happens for at most $n^3$ points
$y\in S$, and $\lVert g_y-P^\varrho_xg_y\rVert_2\le\lVert g_y-\varrho(g_y)\rVert_2=
\sqrt v$ because $P^\varrho_x$ is an orthogonal projection that fixes the
constants. Hence $\mathcal E^\varrho_n(f)\le n^{-4}M^4(n^3\sqrt v/\lvert S
\rvert)^2$, and $\varpi v\le\mathcal E^\varrho_n(f)$ forces $\varpi\le n^2M^4/
\lvert S\rvert^2$.

(i) A gauge transformation $g$ maps $\hat g\cdot h_\theta$ to $(g\hat g)\cdot
h_\theta$, and $g\hat g$ is again Haar distributed. Let $f$ depend on the
links with base points in a box of side at most $L/2$; their end points lie
in a box $Q$ of side at most $L/2+1\le L-1$, and with coordinates on $Q$
taken in an interval of length less than $L$, $k(y)=(h_\theta)_{(0,0)}^{-y_0}$
satisfies $k(y)k(y+e_\nu)^{-1}=(h_\theta)_{(y,\nu)}$ on these links. So
$f(\hat g\cdot h_\theta)=f(h_\theta)=f(k\cdot I)=f(I)$ almost surely. Almost
surely $P_y=\hat g(y)(h_\theta)_{(0,0)}^L\hat g(y)^{-1}$ for every $y$, so
$\ReTr P_y=2\cos(L\theta)+N-2$ and $\lvert\Tr P_y\rvert^2=(2\cos(L\theta)+
N-2)^2$, with variances $2$ and $2+8(N-2)^2$; the second function is
neutral by Proposition~\ref{prop:bpcentre}. The averaging bound with $M=L$,
$\lvert S\rvert=L^3$ gives the claim.

(ii) $c_*\mu'=\tau_L$ by Lemma~\ref{lem:bprefine}(i). By the proof of
Lemma~\ref{lem:bprefine}(i), the image of $\nu_V$ under the gauge
transformation equal to $\hat g(y)$ at $by$ and to $I$ elsewhere is
$\nu_{\hat gV}$; so $\mu'$ is the law of $g\cdot U$ with $U$ distributed as
$\int\nu_{h_\theta}\,d\theta$ and $g$ a random gauge transformation, and
$\mu'(fg)=\int\nu_{h_\theta}(fg)\,d\theta$, $\mu'(f)=\int\nu_{h_\theta}(f)\,
d\theta$. Fix $\theta$. Under $\nu_{h_\theta}$ the links of distinct paths
and of $E'_0$ are independent. The base points of a path lie in $b$
consecutive sites of a line, so no path has links with base points in both
$B$ and $B'$, and $\nu_{h_\theta}(fg)=\nu_{h_\theta}(f)\nu_{h_\theta}(g)$.
The coarse links whose paths meet $B$ have end points in a box of
$\Lambda_L$ of side at most $L/2+3\le L-1$, on which $h_\theta=k\cdot I$ as in
(i). By Lemma~\ref{lem:bpfibrelaw}(ii), path by path, and the invariance of
Haar measure on $E'_0$, the links with base points in $B$ have under
$\nu_{h_\theta}$ the law of $g_k\cdot U$ with $U$ distributed as $\nu_I$,
$g_k$ equal to $k(y)$ at $by$ and to $I$ elsewhere; so $\nu_{h_\theta}(f)=
\nu_I(f)$, independent of $\theta$, and likewise for $g$. Hence $\Cov_{\mu'}(f,
g)=0$.

(iii) By Lemma~\ref{lem:bpcoarselaw}(ii) and induction, $R^{(k)}=R_k\circ
R^{(k-1)}$, so $\mu_k=R_k\circ\dots\circ R_1(\tau_{L_0})$, and by
Lemma~\ref{lem:bprefine}(i) the tower of $\mu_k$ is $\mu^{(j)}=R_j\circ\dots
\circ R_1(\tau_{L_0})$, with $\mu^{(0)}=\tau_{L_0}$. Theorem~\ref{thm:bprefine}
with $n'=n_j=2n_{j-1}$ gives $\mathrm S(n_j,n_{j-1};1,1)$. The rest is (i)
and (ii) with $b=2^k$.

(iv) The gauge group acts on the links of $E'\setminus E'_0$ and of $E'_0$
separately; Haar measure is invariant, and so is $\tau'$, as in (i). The map
$c$ depends only on the links of the paths, which are independent Haar
variables, so $c_*\mu'=\lambda_E$, and Proposition~\ref{prop:avgsup}(ii) gives
$\mathrm{BP}(n,1)$. A link of direction $0$ lies on a path exactly when the
coordinates $1,2,3$ of its base point are divisible by $b$, so for the set
$S$ of the $(bL)^3-L^3\ge\frac78(bL)^3$ sites $y$ with $y_0=0$ and
$(y_1,y_2,y_3)\notin(b\Z)^3$ the lines through $y$ lie in $E'_0$, and
$\ReTr P_y=2\cos(bL\theta)+N-2$ for all of them, almost surely. The averaging
bound with $M=bL$ gives $\varpi'\le\frac{64}{49}n'^2/(bL)^2$. By
Theorem~\ref{thm:bpup}(i), $\mathrm S(n',n;C_A,C_B)$ and $\mathrm{BP}(n,1)$
for $c_*\mu'$ give $\mathrm{BP}_{\mu'}(n',\min(1/C_A,1/C_B))$.
\end{proof}

Replacing $\tau_{L_0}$ in (iii) by the $\SU(2)$ Wilson measure at $\lvert
\beta_W\rvert<\frac{16}{105}$ for finitely many $k$ gives towers for which
$\mathrm{BP}$ holds at every level (Corollary~\ref{cor:bprefinetower}). So
(H2) with the best constants, together with $\mathrm{BP}$ at every level of
finitely many towers, does not imply (H1); and by (iv), (H1) does not imply
(H2). The measures of (ii) and (iii) have local gauge-invariant
covariances of finite range, uniformly in the torus, while the coarse law
fails $\mathrm{BP}$ in both the charged and the neutral sector; the failure
lies in functions spread over the coarse torus, on which the cube moves of
a flat law act only through the curvature they create. The local form
$\mathrm{BP}_{\rm loc}$ holds for $\tau_{L_0}$ trivially, but it does not
enter the upward step as proved: Theorem~\ref{thm:bpup}(i) applies the
coarse condition to $F_f=\E[f\mid c]$, which for a general measure depends
on all block variables even when $f$ is local.

On one torus the condition holds for every law of block variables, with a
constant that decays exponentially in the volume; and single-link
conditional laws close to Haar do not give a constant independent of the
torus. For $G=\SU(N)$ let $s_N^2$ be the variance of $N^{-1}\ReTr U$ under
the Haar measure, $s_2^2=\frac14$ and $s_N^2=1/(2N^2)$ for $N\ge3$.

\begin{proposition}[closeness to Haar link by link]\label{prop:bphidden}
Let $n\ge2$ and $L\ge2n+4$ even.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $c$ be a straight-path map or a composite of such maps onto
$\Lambda_L$, and $\mu'$ a gauge-invariant probability measure on the fine
links with a continuous positive density $D$ with respect to the Haar
measure, $\Omega=\log(\max D/\min D)$. Then $\mathrm{BP}_{c_*\mu'}(n,
e^{-\Omega})$ holds.
\item Let $G=\SU(N)$, $N\ge2$, and $0<\epsilon<1$. Let $p_1,\dots,p_M$,
$M=(L/2)^4$, be the plaquettes of the planes $\{0,1\}$ of $\Lambda_L$ whose
base points have four even coordinates, $X_i=N^{-1}\ReTr U_{p_i}$, and
\[
\varrho_L=\Bigl(\frac12\prod_{i=1}^M(1+\epsilon X_i)+\frac12\prod_{i=1}^M(1-
\epsilon X_i)\Bigr)\lambda_E .
\]
Then $\varrho_L$ is a gauge-invariant probability measure with a continuous
positive density, the conditional law of each link given the others has a
density with respect to the Haar measure with values in $[1-\epsilon,
1+\epsilon]$, and every $\varpi$ for which $\mathrm{BP}_{\varrho_L}(n,\varpi)$
holds satisfies
\[
\varpi\le\frac{48\,(n+1)^4}{\epsilon^2s_N^4L^4}.
\]
Consequently, for $L^4>48(n+1)^4/(\epsilon^2s_N^4)$, some link $j$ has
$\sum_{x:\,j\notin V_x}C^{\varrho_L}_{V_x,j}>(1-48(n+1)^4/(\epsilon^2s_N^4L^4))
\,n^4$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{lem:bprefine}(i), applied to each map of the composite,
$c_*\lambda_{E'}=\lambda_E$ and $\lambda_{E'}=\int\lambda_E(dV)\,\nu_V$ with
$c=V$ $\nu_V$-almost surely, $\nu_V$ the conditional law; so $\varrho=c_*\mu'$
has the density $r(V)=\nu_V(D)$ with respect to $\lambda_E$, and $\min D\le r
\le\max D$. Under $\lambda_E$ every $f\in L^2$ is the orthogonal sum of
components $f_A$, $A\subset E$, where $f_A$ depends only on $U_A$ and has
integral zero in each link of $A$; then $\lambda_E((f-\mathcal P_xf)^2)$ is the
sum of $\lVert f_A\rVert^2$ over the $A$ that meet $V_x$, and each nonempty
$A$ meets at least $n^4$ of the cubes, so $\Var_{\lambda_E}(f)\le n^{-4}\sum_x
\lambda_E((f-\mathcal P_xf)^2)$. The variance and the conditional variances
are infima of mean squares over constants and over functions of the links
outside $V_x$, so
\begin{gather*}
\Var_\varrho(f)\le\max D\,\Var_{\lambda_E}(f),\\
\varrho\bigl((f-P^\varrho_xf)^2\bigr)\ge\min D\,\lambda_E\bigl((f-\mathcal P_xf)^2\bigr),
\end{gather*}
which give $e^{-\Omega}\Var_\varrho(f)\le\mathcal E^\varrho_n(f)$.

(ii) The base points of the links of $p_i$ are $y_i$, $y_i+e_0$ and $y_i+
e_1$, so different $p_i$ have disjoint links, and $\lvert X_i\rvert\le1$.
Under $\lambda_E$ the $X_i$ are independent with mean zero and variance
$s_N^2$, since $\int\ReTr U\,dU=0$, $\int\lvert\Tr U\rvert^2dU=1$, and $\int(\Tr
U)^2dU$ is $1$ for $N=2$ and $0$ for $N\ge3$. So both products are densities
of probability measures $\varrho^\pm$, positive and continuous, and gauge
invariant because $X_i$ is a class function of a plaquette holonomy. Fix a
link $e$ of $p_i$ and the other links. As a function of $U_e$, $X_i=N^{-1}
\ReTr(AU_e^{\pm1}B)$ with $A,B$ fixed, which has Haar integral zero, and the
density of $\varrho_L$ is $a(1+\epsilon X_i)+a'(1-\epsilon X_i)$ with $a,a'
\ge0$ not depending on $U_e$; normalised, it is $1+\theta\epsilon X_i$ with
$\theta=(a-a')/(a+a')\in[-1,1]$. For a link on no $p_i$ the conditional law
is Haar.

Let $F=M^{-1}\sum_iX_i$, a real gauge-invariant function. Under $\varrho^\pm$
the $X_i$ are independent with mean $\pm\epsilon\int X_i^2\,d\lambda_E=\pm
\epsilon s_N^2$, so, as $\varrho_L=\frac12(\varrho^++\varrho^-)$,
$\Var_{\varrho_L}(F)\ge(\epsilon s_N^2)^2$. Let $r_x$ be the number of $p_i$
with a link in $V_x$. Their base points lie in $x+[-1,n)^4$, so $r_x\le
(n+1)^4$, and each $p_i$ meets at most $3n^4$ cubes, one family for each of
its three base points, so $\sum_xr_x\le3n^4M$. Given the links outside
$V_x$, $F$ varies only through those $r_x$ terms, in an interval of length
at most $2r_x/M$, so its conditional variance is at most $r_x^2/M^2$ and
\[
\mathcal E^{\varrho_L}_n(F)\le\frac1{n^4M^2}\sum_xr_x^2\le\frac{3(n+1)^4}M
=\frac{48(n+1)^4}{L^4}.
\]
Dividing by $\Var_{\varrho_L}(F)$ gives the bound on $\varpi$. If the sums
in the last statement were at most $\alpha n^4$ for every $j$,
Theorem~\ref{thm:bpcoarse}(i) would give $\mathrm{BP}_{\varrho_L}(n,1-
\alpha)$, so $1-\alpha\le48(n+1)^4/(\epsilon^2s_N^4L^4)$.
\end{proof}

The sign that chooses between the two products is drawn once for the whole
torus.\footnote{Each cube carries a fraction of order $(n/L)^4$ of the
evidence for the sign, so resampling cubes changes the spatial average
$F$ only slowly, while $F$ itself reads the sign off with an error of order
$L^{-2}$.} The measures $\varrho_L$ are not laws of block variables of
Wilson measures and nothing is claimed about the tuned laws from them; they
show that the hypothesis of Theorem~\ref{thm:bpcoarse}, a bound on the sums
of the single-link coefficients over all links, cannot be replaced by the
closeness of each single-link conditional law to the Haar measure, and
that (H1) needs a collective bound. Part (i) holds for the laws of the block
variables on every torus at every coupling; for the Wilson measure $\Omega$
is proportional to the volume, so its constant is not uniform in $L$.
Figure~\ref{fig:bphidden} shows the measure of (ii).

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bphidden.png}
\caption{The measure $\varrho_L$ of Proposition~\ref{prop:bphidden}(ii).
(a)~One sign $S$, drawn once for the torus, chooses between two product
tilts of the selected plaquettes; each link, given the others, has a law
within $\epsilon$ of the Haar measure. (b)~The law of the spatial average
$F$ for $\SU(2)$, $\epsilon=\frac12$ and $L=8,16,32$, drawn with normal
approximations of its two components and scaled to unit peak: the modes
at $\pm\epsilon s_2^2$ stay apart as $L$ grows, while resampling one cube
moves $F$ by at most $2r_x/M$, so the cube dynamics needs a time of order
$L^4$ to change the sign.}\label{fig:bphidden}
\end{figure*}

\begin{remark}[what is proved about the coarsest condition]
\label{rem:bpcoarse}
Proved: for every measure with a continuous positive density on the links
of a torus, a Dobrushin bound $c_\varrho<1$ on the column sums of the
single-link Kantorovich coefficients gives $\mathrm{BP}(n,1-\alpha_n(\varrho))$
on all of $L^2(\varrho)$, with $\alpha_n(\varrho)\le m_\varrho/((1-c_\varrho)n)$
explicit and no locality or product form assumed; the coefficients are
bounded by the Hessian of the action, which recovers the leading term of
Corollary~\ref{cor:bpranges}(iii) and is stable under perturbations small
in the Hessian norms (Theorem~\ref{thm:bpcoarse},
Lemma~\ref{lem:bpcoarsehess}, Corollary~\ref{cor:bpcoarsehess}); the laws
of the block variables of the straight-path maps have smooth positive
densities, so the criterion applies to them, and (H1) follows for every
large $n_0$ from coefficient bounds uniform along the tuning
(Lemma~\ref{lem:bpcoarselaw}, Corollary~\ref{cor:bpcoarseH1}); (H1) at the
cube size $n_0+1$ follows from $\mathrm{BP}(n_k,\varpi)$, and given (H2) it is
equivalent to the conclusion of Corollary~\ref{cor:bpuptuning} up to one
unit of cube size (Proposition~\ref{prop:bpcoarsezero}); it forces the
decorrelation of the averaged coarse Polyakov loops on every torus and, on
the smallest torus, a lower bound on the curvature of the coarse
plaquettes, which also obstructs the criterion there
(Proposition~\ref{prop:bpcoarsenec}); it is independent of (H2), and it
fails for the coarse law of a measure whose local covariances have range
$a_0$ (Proposition~\ref{prop:bpcoarseflat}); on each torus every law of
block variables of a measure with a continuous positive density satisfies
$\mathrm{BP}(n,e^{-\Omega})$, and single-link conditional laws within
$\epsilon$ of the Haar measure do not give a constant independent of the
torus (Proposition~\ref{prop:bphidden}).

Not proved: (H1) along the tuning; the bounds of
Corollary~\ref{cor:bpcoarseH1} for the induced actions $H^{(0)}_{k,L}$ for
any $k$ with $\beta_k$ outside the strong-coupling range, that is, a
single-link Hessian of the induced action of $k$ steps below $\kappa_G$
and summable mixed blocks at the scale where the running coupling is of
order one, which is the large-field and effective-action problem of
item~(iv) of Sec.~\ref{ssec:remains}; whether $\mathrm{BP}(n_k,\varpi)$ gives
(H1) at the cube size $n_0$ itself; the decorrelation of the coarse
Polyakov loops of Proposition~\ref{prop:bpcoarsenec}(iii) for the tuned
measures. The measures of Proposition~\ref{prop:bpcoarseflat} are flat on
the coarse scale and are not Wilson measures, nor are those of
Proposition~\ref{prop:bphidden}(ii), and nothing is claimed about the tuned
measures from them. For the measures of
Corollary~\ref{cor:bprefinetower}, where $\mathrm{BP}$ holds at every scale,
Lemma~\ref{lem:bpcoarsehess} gives no conclusion once $K$ is large, since a
fine link of a path enters six loops of $4b^K$ links; the criterion is a
statement for the coarsest scale. Neither $\mathrm{BP}$ along the tuning nor
the mass gap is proved here.
\end{remark}

\subsection{The single-link coefficients across scales}\label{ssec:bpbalaban}

By Corollary~\ref{cor:bpcoarseH1}, (H1) follows from bounds on the
single-link coefficients of the laws $\mu^{(0)}_{k,L}$, uniform in $k$ and
in the torus. These laws are the image of a Wilson measure under $k$ steps
of the straight-path map, and bounds on them are a form of the
effective-action problem of Ba{\l}aban's renormalisation
group~\cite{Bal84a,Bal85a,Bal89b}. This subsection proves three things
about them. First, one step of the straight-path map with blocks of side
$b$ contracts a weighted Dobrushin sum by the factor $e^{-\lambda b/2}$, up
to a loss in the rate, on every torus and with no locality; along a tower
this transfers a Dobrushin bound from any level to the coarsest one, so
that (H1) follows from such a bound at one level per $k$. Second, gauge
covariance forces a lower bound on the coefficients: every row sum of a
gauge-invariant law is at least $2$ minus four times the normalised spread
of its single-link conditional laws, so the Dobrushin sum exceeds one for
the $\SU(2)$ Wilson measure at $\beta_W\ge\frac83$ and for every block law
whose plaquette variables are close to $I$; the step can therefore only
start at a level where the holonomies of the blocks are spread out, and it
does not start at the finest level along the tuning. Third, the coarse
conditional laws are spread out along the tuning for $\SU(2)$, so this
obstruction does not apply at the coarsest scale, and the Hessian of the
induced action is the curvature of the fine action minus the covariance of
the forces in the fibre law. None of this bounds the coefficients of
$\mu^{(0)}_{k,L}$ along the tuning.

\emph{Notation.} Let $S$ be a finite set and $\varrho$ a probability
measure on $G^S$ with a continuous positive density $\rho$ with respect to
$\lambda_S$. The kernels $\gamma^\varrho_V$ and the coefficients
$C^\varrho_{V,j}$ and $C^\varrho_{ej}$ are defined as in
Sec.~\ref{ssec:bpcoarse}, with $S$ in place of $E$, and the proof of
Lemma~\ref{lem:bpcoarseblock} holds verbatim. For a pseudometric $d$ on $S$
and $\lambda\ge0$ put
\[
c_\lambda(\varrho;d)=\max_{k\in S}\sum_{a\in S\setminus\{k\}}C^\varrho_{ak}\,
e^{\lambda d(a,k)} ,
\]
so that $c_0(\varrho;d)=c_\varrho$.\footnote{These are the sums of Dobrushin's uniqueness
condition~\cite{Dob68,Dob70} with exponential weights in the distance;
Lemma~\ref{lem:bpbalmarginal} below is the expansion in walks that lies
behind that condition, applied to a marginal.} For a measure on the links of a torus
$\Lambda_M$, $d(e,j)=\lvert\Delta\rvert_\infty$ is the distance of the base
points, coordinate by coordinate on the circle $\Z/M\Z$, and we write
$c_\lambda(\varrho)$. Since $x\le e^{\lambda x}/(e\lambda)$ for $x\ge0$ and
$\lvert\Delta\rvert_1\le4\lvert\Delta\rvert_\infty$, the quantities of
Theorem~\ref{thm:bpcoarse}(ii) satisfy
\begin{equation}\label{eq:bpbalmoments}
m_\varrho\le\frac{4\,c_\lambda(\varrho)}{e\lambda},\qquad t_\varrho(R)\le
e^{-\lambda R}\,c_\lambda(\varrho)
\end{equation}
for $\lambda>0$ and $R\ge1$.

\begin{lemma}[marginals]\label{lem:bpbalmarginal}
Let $\hat\varrho$ be a probability measure on $G^S$ with a continuous
positive density, $d$ a pseudometric on $S$ with $c_\lambda=c_\lambda(\hat
\varrho;d)<1$, $A\subset S$ with at least two points, $\varrho_A$ the
marginal of $\hat\varrho$ on $G^A$, and $d_A=\min\{d(a,a'):a\ne a'\in A\}$.
For $e\in A$ put $S_e=(S\setminus A)\cup\{e\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $e\ne j$ in $A$, with $C=C^{\hat\varrho}$,
\[
C^{\varrho_A}_{ej}\le\sum_{m\ge0}\ \sum_{k_1,\dots,k_m\in S_e}C_{ek_1}
C_{k_1k_2}\cdots C_{k_mj},
\]
the sum over the sequences with consecutive terms distinct.
\item For $0\le\kappa\le\lambda$ and every $j\in A$,
\[
\sum_{e\in A\setminus\{j\}}C^{\varrho_A}_{ej}\,e^{\kappa d(e,j)}\le
e^{-(\lambda-\kappa)d_A}\,\frac{c_\lambda}{1-c_\lambda}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The density $\rho_A$ of $\varrho_A$ is the integral of the density
$\hat\rho$ of $\hat\varrho$ over the coordinates in $S\setminus A$; it is
continuous and positive, and for every $u$ the law $\gamma^{\varrho_A}_{
\{e\}}(\cdot\mid u)$, with density proportional to $\rho_A(\sigma,u_{A
\setminus\{e\}})$, is the image of $\gamma^{\hat\varrho}_{S_e}(\cdot\mid u)$
under the coordinate at $e$. Let $u,u'$ differ only at $j\in A\setminus
\{e\}$, put $\delta_j=\delta(u_j,u'_j)$, and let $\varrho^*$ be as in the
proof of Lemma~\ref{lem:bpcoarseblock} with $V=S_e$. The Kantorovich
distance of the two laws of $\sigma_e$ is at most $\varrho^*(e)$, and that
proof gives, for every $k\in S_e$,
\[
\varrho^*(k)\le\sum_{i\in S_e\setminus\{k\}}C_{ki}\,\varrho^*(i)+C_{kj}\,
\delta_j .
\]
Let $K$ be the matrix $(C_{ki})_{k,i\in S_e}$ with zero diagonal and $w=
(C_{kj})_{k\in S_e}$. Then $\varrho^*\le K\varrho^*+\delta_jw$ entrywise,
and, $K$ having nonnegative entries, $\varrho^*\le\delta_j\sum_{m<M}K^mw+
K^M\varrho^*$ for every $M$. The column sums of $K$ are at most $c_\lambda$,
so $\lVert K^Mx\rVert_1\le c_\lambda^M\lVert x\rVert_1$ for $x\ge0$, and
$K^M\varrho^*\to0$. Hence
$\varrho^*(e)\le\delta_j\sum_{m\ge0}(K^mw)(e)$, which is the sum in (i) times
$\delta_j$; divide by $\delta_j$ and take the supremum.

(ii) Write $k_0=e$ and $k_{m+1}=j$, and $\ell=\sum_{i=0}^md(k_i,k_{i+1})$.
By the triangle inequality $\ell\ge d(e,j)\ge d_A$, so $e^{\kappa d(e,j)}
\le e^{\kappa\ell}\le e^{-(\lambda-\kappa)d_A}e^{\lambda\ell}$. Insert (i)
and enlarge the range of $k_0,\dots,k_m$ to all sequences in $S$ with
consecutive terms distinct and $k_m\ne j$. Summing first over $k_0$, then
over $k_1$, and so on, each sum is a weighted column sum, at most
$c_\lambda$; the sequences of length $m+1$ contribute at most
$c_\lambda^{m+1}$, and $\sum_{m\ge0}c_\lambda^{m+1}=c_\lambda/(1-c_\lambda)$.
\end{proof}

The law of the block variables is the marginal of a measure on fewer fine
links, obtained by the axial gauge of Sec.~\ref{ssec:bpsplitstrong}. For a
marking $l$ of the straight-path map $c$ from $\Lambda_{bL}$ to
$\Lambda_L$ let $\hat E_l=l(E)\cup E'_0$, and let $\iota_l:G^{\hat E_l}\to
G^{E'}$ extend a configuration by $I$ on the unmarked links of the paths,
so that $\Theta^l(V,m)=\iota_l(V,m)$ when $V_e$ is placed at $l(e)$.

\begin{lemma}[the axial gauge]\label{lem:bpbalaxial}
Let $\mu'$ be a gauge-invariant probability measure on $G^{E'}$ with a
continuous positive density $r$, and $l$ a marking. Then $r$ is gauge
invariant, the law $\hat\mu_l$ of the configuration $(c,M^l)$ placed on
$\hat E_l$ has the continuous positive density $r\circ\iota_l$ with respect
to $\lambda_{\hat E_l}$, its marginal on $l(E)$ is $c_*\mu'$, and
$C^{\hat\mu_l}_{ab}\le C^{\mu'}_{ab}$ for all $a\ne b$ in $\hat E_l$.
\end{lemma}

\begin{proof}
For every gauge transformation $g$, $r\circ g=r$ almost everywhere by the
invariance of $\mu'$ and of $\lambda_{E'}$; both sides are continuous and
$\lambda_{E'}$ has full support, so the equality holds everywhere. By
Lemma~\ref{lem:bprefine}(i) and the first paragraph of the proof of
Lemma~\ref{lem:bpwilsonfibre}, which does not use $\varphi$,
$\lambda_{E'}$ is the image of $\lambda_E\otimes\lambda\otimes\lambda_{
E'_0}$ under $\Psi(V,h,m)=h^{-1}\Theta^l(V,m)$, where $h$ runs over the
values of a gauge transformation at the inner points of the paths and is
$I$ elsewhere. The links of $\Psi$ along $\pi(e)$ are $h(s_{i-1})^{-1}
h(s_i)$ off the mark and $h(s_{i-1})^{-1}V_eh(s_i)$ at it, with
$h(s_0)=h(s_b)=I$; so $c(\Psi)=V$, the partial products give
$g^l_\Psi=h$, and $M^l(\Psi)=m$. Hence under $\lambda_{E'}$ the triple
$(c,g^l,M^l)$ has the law $\lambda_E\otimes\lambda\otimes\lambda_{E'_0}$,
and since $r(U)=r(g^l_UU)=r(\Theta^l(c(U),M^l(U)))$, the pair $(c,M^l)$ has
under $\mu'$ the density $r(\Theta^l(V,m))$. Its first component is $c$.
For $a\in\hat E_l$ and $u\in G^{\hat E_l}$ the configuration $\iota_l(
\sigma,u_{\hat E_l\setminus\{a\}})$ is $\iota_l(u)$ with the link $a$
replaced by $\sigma$, so $\gamma^{\hat\mu_l}_{\{a\}}(\cdot\mid u)=
\gamma^{\mu'}_{\{a\}}(\cdot\mid\iota_l(u))$; two configurations $u,u'$ that
differ only at $b$ give $\iota_l(u),\iota_l(u')$ that differ only at $b$,
by the same distance, and the supremum defining $C^{\hat\mu_l}_{ab}$ runs
over a subset of the pairs for $C^{\mu'}_{ab}$.
\end{proof}

\begin{theorem}[one step of the straight-path map]\label{thm:bpbalstep}
Let $c$ be the straight-path map with blocks of side $b\ge2$ from
$\Lambda_{bL}$ to $\Lambda_L$, $L\ge2$, let $\mu'$ be a gauge-invariant
probability measure on $G^{E'}$ with a continuous positive density, $\mu^c=
c_*\mu'$, and $k_b=\lfloor b/2\rfloor$. If $c_\lambda(\mu')<1$, then for
$0\le\kappa\le\lambda$
\[
c_{b\kappa}(\mu^c)\le e^{-(\lambda-2\kappa)k_b}\,\frac{c_\lambda(\mu')}{1-
c_\lambda(\mu')} .
\]
\end{theorem}

\begin{proof}
Mark each path $\pi(y,\nu)$ by its link with base point $by+k_be_\nu$, and
let $d'$ be the distance $\lvert\Delta\rvert_\infty$ of $\Lambda_{bL}$,
restricted to $\hat E_l$. By Lemma~\ref{lem:bpbalaxial},
$c_\lambda(\hat\mu_l;d')\le c_\lambda(\mu')<1$, and the coefficients of
$\mu^c$ are those of the marginal of $\hat\mu_l$ on $A=l(E)$. Let $e=(y,
\nu)$ and $j=(y',\nu')$ be distinct coarse links and $\Delta=y-y'$, with
coordinates in $(-L/2,L/2]$. The $i$-th coordinate of the difference of the
base points of $l(e)$ and $l(j)$ is $b\Delta_i+t_i$ with $\lvert t_i\rvert
\le k_b$, and the distance of $b\Delta_i$ to $0$ on $\Z/bL\Z$ is $b\lvert
\Delta_i\rvert$; so $d'(l(e),l(j))\ge b\lvert\Delta\rvert_\infty-k_b$. If
$y=y'$, then $\nu\ne\nu'$ and the difference is $k_b(e_\nu-e_{\nu'})$, at
distance $k_b$ since $k_b\le bL/2$; if $y\ne y'$, some coordinate is at
distance at least $b-k_b\ge k_b$. Hence $d_A\ge k_b$, and
Lemma~\ref{lem:bpbalmarginal}(ii) gives
\[
\sum_{e\ne j}C^{\mu^c}_{ej}e^{b\kappa\lvert\Delta\rvert_\infty}\le e^{\kappa
k_b}\sum_{e\ne j}C^{\mu^c}_{ej}e^{\kappa d'(l(e),l(j))}
\]
and the right side is at most $e^{\kappa k_b}e^{-(\lambda-\kappa)k_b}
c_\lambda/(1-c_\lambda)$. The function $x\mapsto x/(1-x)$ is increasing.
\end{proof}

The rate $b\kappa$ on the coarse lattice is the rate $\kappa$ on the fine
one in physical units, and for $\kappa<\lambda/2$ the coarse sum is smaller
than the fine one by $e^{-(\lambda-2\kappa)k_b}$. Along a tower the factors
compound.

\begin{corollary}[a tower]\label{cor:bpbaltower}
In Corollary~\textup{\ref{cor:bpuptuning}} let the $c_j$ be straight-path
maps.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $0\le i<j\le k$, $0\le\kappa\le\lambda$ and $c_\lambda(\mu^{(j)}_{
k,L})<1$,
\[
c_{2^{j-i}\kappa}\bigl(\mu^{(i)}_{k,L}\bigr)\le e^{-(\lambda-2\kappa)2^{j-i-1}
}\,\frac{c_\lambda(\mu^{(j)}_{k,L})}{1-c_\lambda(\mu^{(j)}_{k,L})} .
\]
\item Let $\lambda>0$, $c<1$ and $k\ge1$, and suppose that for every
$L\in\mathcal L_k$ some $j\in\{1,\dots,k\}$ satisfies
\[
c_\lambda\bigl(\mu^{(j)}_{k,L}\bigr)\le c,\qquad2^j\lambda\ge4\log\frac{17
c}{1-c} .
\]
Then $\mathrm{BP}(n_0,\frac12)$ holds for $\mu^{(0)}_{k,L}$ for every
$L\in\mathcal L_k$ and every $n_0\ge2$ with $L_0\ge2n_0+4$. If this holds
for every $k\ge1$ with the same $\lambda$ and $c$, then (H1) holds with
$\varpi_0=\frac12$.
\item If $G$ is as in Lemma~\textup{\ref{lem:bpcoarsehess}}, $\delta$ is
the geodesic distance of $\ip XY=-\Tr(XY)$, $(36e+6)N\lvert\beta_k\rvert\le
\kappa_G$ and $k\ge4$, the hypothesis of \textup{(ii)} holds for this $k$
with $j=k$, $\lambda=1$ and $c=\frac12$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By Lemma~\ref{lem:bpcoarselaw}(ii) and induction, $c_{i+1}\circ\dots
\circ c_j$ is the straight-path map with blocks of side $2^{j-i}$ from
$\Lambda_{L_j}$ to $\Lambda_{L_i}$, and $\mu^{(i)}_{k,L}$ is its image of
$\mu^{(j)}_{k,L}$, which is gauge invariant and has a continuous positive
density by Lemma~\ref{lem:bpcoarselaw}. Apply Theorem~\ref{thm:bpbalstep}
with $b=2^{j-i}$, $k_b=2^{j-i-1}$.

(ii) By (i) with $i=0$ and $\kappa=\lambda/4$, $\lambda_0=2^{j-2}\lambda$
satisfies
\[
c_{\lambda_0}\bigl(\mu^{(0)}_{k,L}\bigr)\le e^{-2^{j-2}\lambda}\frac c{1-c}
\le\frac1{17}.
\]
So the column sums and the tails of the coefficients of $\mu^{(0)}_{k,L}$
are at most $\frac1{17}=(1-\frac1{17})/16$, and
the proof of Corollary~\ref{cor:bpcoarseH1}, which treats one $k$ at a
time, applies with $c=\frac1{17}$ and $R=1$, for every $n_0\ge\max(2,1)$.

(iii) The Wilson measure $\mu_{k,L}=\mu^{(k)}_{k,L}$ has $C_{ej}=0$ unless
$e,j$ are partners, which have $\lvert\Delta\rvert_\infty\le1$, and every
link has eighteen partners. By Lemma~\ref{lem:bponelink}, $c_1(\mu_{k,L})\le
18eN\lvert\beta_k\rvert/(\kappa_G-6N\lvert\beta_k\rvert)\le\frac12$, and $2^k
\ge16>4\log17$.
\end{proof}

Part (ii) moves the problem by a bounded number of scales and does not
remove it: the hypothesis is a Dobrushin bound at the spacing $a_j\le a_0
\lambda/(4\log(17c/(1-c)))$, uniform in $k$, for the law of the block
variables of $k-j$ steps. Part (iii) is the descent of Sec.~\ref{ssec:bpblock}
seen through the step; along the tuning $\beta_k\to\infty$ and the level
$j=k$ is not available, by Corollary~\ref{cor:bpbalwilson} below. The
intermediate levels are restricted by gauge covariance.

\begin{lemma}[gauge covariance]\label{lem:bpbalcov}
Let $\varrho$ be a gauge-invariant probability measure on the links of
$\Lambda_L$, $L\ge3$, with a continuous positive density, $e=(x,\nu)$ a
link, $S_-(e)$ and $S_+(e)$ the sets of the seven other links with an end
point at $x$ and at $x+e_\nu$, and $\gamma=\gamma^\varrho_{\{e\}}(\cdot\mid
U)$. For $h\in G$ let $h\gamma$ and $\gamma h$ be the images of $\gamma$
under $\sigma\mapsto h\sigma$ and $\sigma\mapsto\sigma h$, and
\[
s(\gamma)=\min_{\tau\in G}\int\delta(\sigma,\tau)\,\gamma(d\sigma)
\]
the spread of $\gamma$. Then
\[
\begin{split}
\delta(h,I)-2s(\gamma)\le W_1(\gamma,h\gamma)&\le\delta(h,I)\sum_{k\in S_-(e
)}C^\varrho_{ek},\\
\delta(h,I)-2s(\gamma)\le W_1(\gamma,\gamma h)&\le\delta(h,I)\sum_{k\in S_+(
e)}C^\varrho_{ek}.
\end{split}
\]
\end{lemma}

\begin{proof}
Let $g$ be the gauge transformation equal to $h$ at $x$ and to $I$
elsewhere. Then $(gU)_e=hU_e$, the other links at $x$ are multiplied by $h$
on the left or by $h^{-1}$ on the right, and all others are unchanged. Since
the density $\rho$ is gauge invariant (proof of
Lemma~\ref{lem:bpbalaxial}) and Haar measure is left invariant,
$\gamma^\varrho_{\{e\}}(\cdot\mid gU)=h\gamma$. The configurations $U$ and
$gU$ differ outside $e$ only on $S_-(e)$, each link by $\delta(h,I)$ by the
bi-invariance of $\delta$; changing them one at a time gives the upper
bound. For $\gamma h$ take $g$ equal to $h^{-1}$ at $x+e_\nu$. For the lower
bound let $\tau$ attain $s(\gamma)$; the function $\delta(\cdot,\tau)$ is
$1$-Lipschitz, and by the triangle inequality and bi-invariance
\[
\int\delta(h\sigma,\tau)\,\gamma(d\sigma)\ge\delta(h\tau,\tau)-s(\gamma)=
\delta(h,I)-s(\gamma),
\]
so $W_1(\gamma,h\gamma)\ge\delta(h,I)-2s(\gamma)$; likewise with
$\delta(\tau h,\tau)=\delta(h,I)$.
\end{proof}

\begin{theorem}[a lower bound from gauge covariance]\label{thm:bpbalnec}
Let $\varrho$ be a gauge-invariant probability measure on the links of
$\Lambda_L$, $L\ge3$, with a continuous positive density, and for a link $e$
let $s_e=\inf_Us(\gamma^\varrho_{\{e\}}(\cdot\mid U))$ and $\bar s$ the mean
of $s_e$ over the $4L^4$ links.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\sum_{k\in S_-(e)\cup S_+(e)}C^\varrho_{ek}\ge2-4s_e/D$ for every link
$e$.
\item $c_\varrho\ge2-4\bar s/D$; if $\varrho$ is invariant under the
translations, with $s_\nu$ the common value of $s_e$ for the links of
direction $\nu$, then $c_\varrho\ge2-(s_0+s_1+s_2+s_3)/D$.
\item $\varrho(\delta(U_p,I)\mid U_{E\setminus\{e\}})\ge s_e$ almost surely
for every plaquette $p$ and every link $e$ of $p$, and the mean of
$\varrho(\delta(U_p,I))$ over the $6L^4$ plaquettes is at least $\bar s\ge
D(2-c_\varrho)/4$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The sets $S_\pm(e)$ are disjoint since $L\ge3$. Take $h$ with
$\delta(h,I)=D$ in Lemma~\ref{lem:bpbalcov}: each of the two sums is at least
$1-2s(\gamma)/D$ for every $U$, hence at least $1-2s_e/D$.

(ii) The sum of all coefficients is the sum of the row sums and the sum of
the column sums. So $c_\varrho$, the largest column sum, is at least the mean
row sum, which by (i) is at least the mean of $2-4s_e/D$.

(iii) The plaquette variable is $U_p=AU_eB$ or $AU_e^{-1}B$ with $A,B$
products of the other links of $p$, and by bi-invariance $\delta(U_p,I)=
\delta(U_e,T)$ with $T=A^{-1}B^{-1}$ or $T=BA$, a function of $U_{E\setminus
\{e\}}$. Its conditional expectation is $\int\delta(\sigma,T)\,\gamma^\varrho_{
\{e\}}(d\sigma\mid U)\ge s_e$. So $\varrho(\delta(U_p,I))$ is at least the
mean of $s_e$ over the four links of $p$; every link lies in six
plaquettes, and averaging over $p$ gives $\bar s$. The last inequality is
(ii).
\end{proof}

For the product of the Haar measures $c_\varrho=0$, and the bound is
consistent with it: $s_e=\int\delta(\sigma,I)\,d\sigma\ge D/2$, since
$\delta(\sigma,I)+\delta(\sigma,a)\ge D$ for $a$ with $\delta(a,I)=D$ and
the two terms have the same integral. The bound is informative when the
single-link conditional laws are concentrated, which is the regime of the
Wilson measure at weak coupling and of every block law in the small-field
region.

\begin{corollary}[the Wilson measure]\label{cor:bpbalwilson}
Let $G=\SU(2)$, $\delta$ the geodesic distance of $\ip XY=-\Tr(XY)$, so that
$\delta(Q,I)=\sqrt2\,\theta(Q)$ with $\theta(Q)\in[0,\pi]$ the angle of $Q$
and $D=\sqrt2\pi$, and let $\mu$ be the Wilson measure of $\Lambda_L$ with
$B=6\beta_W\ge1$. Then
\[
c_\mu\ge2-2\sqrt{\frac3B}-\frac{3\pi^3}4e^{1/2}B^{3/2}e^{-B},
\]
and $c_\mu>1.13$ for $\beta_W\ge\frac83$.
\end{corollary}

\begin{proof}
Given $U$, the law of $U_e$ has density proportional to $\exp(\frac{\beta_W}
2\ReTr(U_eS))$, $S$ the sum of the six staples; at $U=I$, $S=6I$, and
$\theta=\theta(U_e)$ has the density proportional to $\sin^2\theta\,
e^{B\cos\theta}$ on $[0,\pi]$. So $s_e\le\sqrt2\,\E\theta$ for every $e$,
and Theorem~\ref{thm:bpbalnec}(ii) gives $c_\mu\ge2-\frac4\pi\E\theta$. The
derivative of $\sin^3\theta\,e^{B\cos\theta}$ is $(3\cos\theta-B\sin^2
\theta)\sin^2\theta\,e^{B\cos\theta}$ and vanishes at both ends, so
$3\E\cos\theta=B\E\sin^2\theta$ and $\E\sin^2\theta\le3/B$. On $[0,\pi/2]$,
$\theta\le\frac\pi2\sin\theta$, so
\[
\E\theta\le\frac\pi2\sqrt{\E\sin^2\theta}+\pi P,\qquad P=\Pr(\theta>\pi/2).
\]
The numerator of $P$ is at most $\int_{\pi/2}^\pi\sin^2\theta\,d\theta=
\pi/4$. With $t=B^{-1/2}\le1$, on $[0,t]$ one has $\cos\theta\ge1-t^2/2$
and $\sin\theta\ge2\theta/\pi$, so the denominator is at least $\frac4{3
\pi^2}B^{-3/2}e^{B-1/2}$, and $P\le\frac{3\pi^3}{16}e^{1/2}B^{3/2}e^{-B}$. This
gives the bound. For $B\ge16$ both subtracted terms decrease; at $B=16$
the first is $\sqrt3/2<0.8661$ and the second is less than $2455\,e^{-16}<
3\cdot10^{-4}$.
\end{proof}

So the Dobrushin route of Corollary~\ref{cor:bpcoarseH1} is closed at the
finest level along the tuning, for every rate $\lambda\ge0$, since
$c_\lambda\ge c_0$, by gauge covariance alone; this is independent of the bound of
Lemma~\ref{lem:bponelink}, which is an upper bound. The same argument
applies to every block law whose plaquette variables are concentrated.
Figure~\ref{fig:bpbalaban} shows the step and the two lower bounds.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpbalaban.png}
\caption{The single-link coefficients across scales. (a) One step of the
straight-path map with blocks of side $b=4$, in a plane: each coarse link is
the product of the fine links of its path, marked at the middle link $l(e)$
(red); the law of the block variables is the marginal of the axial-gauge law
on the marks, and the influence of $l(j)$ on $l(e)$ is a sum over walks of
fine links weighted by products of coefficients (blue), which leave a factor
$e^{-(\lambda-2\kappa)\lfloor b/2\rfloor}$ (Lemma~\ref{lem:bpbalmarginal},
Theorem~\ref{thm:bpbalstep}). (b) The lower bound on the Dobrushin sum of the
$\SU(2)$ Wilson measure forced by gauge covariance, against $\beta_W$; it
exceeds the threshold $1$ for $\beta_W\ge\frac83$
(Corollary~\ref{cor:bpbalwilson}). (c) The lower bound
$2-4(1-\varepsilon_{2^k})/\pi$ for the law of the block variables of side
$2^k$, along $\beta_{W,k}=2+\frac{11}{3\pi^2}k\log2$, an illustration of the
growth along the tuning; below $1$ gauge covariance no longer excludes the
Dobrushin condition (Proposition~\ref{prop:bpbalrandom}).}
\label{fig:bpbalaban}
\end{figure*}

\begin{corollary}[small fields]\label{cor:bpbalsmall}
Let $\varrho$ be as in Theorem~\textup{\ref{thm:bpbalnec}}, $\varepsilon\ge
0$ and $\eta\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\varrho(\delta(U_p,I)>\varepsilon)\le\eta$ for every plaquette
$p$, then $c_\varrho\ge2-4\varepsilon/D-4\eta$.
\item Under the hypotheses of Corollary~\textup{\ref{cor:bpcoarseH1}} with
$c<1$, the holonomies $W$ of the squares of side $2^k$ with corners in
$2^k\Z^4$ satisfy, for all $k$ and $L\in\mathcal L_k$, the inequality
$\langle\mu_{k,L}(\delta(W,I))\rangle\ge D(2-c)/4>D/4$, the mean taken
over these squares.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The mean of $\varrho(\delta(U_p,I))$ is at most $\varepsilon+D\eta$; use
Theorem~\ref{thm:bpbalnec}(iii). (ii) The plaquette variables of the coarse
configuration are the holonomies $W$, and $c_\varrho\le c$ for $\varrho=
\mu^{(0)}_{k,L}$; use Theorem~\ref{thm:bpbalnec}(iii).
\end{proof}

A Dobrushin bound for the law of the block variables therefore requires
that the holonomies of the blocks are, in the mean, at more than half the
distance from $I$ at which Haar measure puts them; for $\SU(2)$ the Haar
mean of $\delta(\sigma,I)$ is $\sqrt2\int_0^\pi\theta\frac2\pi\sin^2\theta
\,d\theta=D/2$. The small-field region of Ba{\l}aban's
analysis~\cite{Bal84a,Bal85a}, in which every plaquette variable of every
block lattice is close to $I$, lies outside the domain of the criterion. At
the coarsest scale the obstruction does not apply along the tuning, for
$\SU(2)$: the conditional laws of the coarse links are spread out.

\begin{proposition}[randomisation along the paths]\label{prop:bpbalrandom}
Let $\mu'$ be the probability measure on the links of $\Lambda_{bL}$, $b\ge2$,
$L\ge3$, with density proportional to $\prod_p\varphi(U_p)$ for a positive
continuous class function $\varphi$, $c$ the straight-path map,
$\mu^c=c_*\mu'$ and $\gamma^c_e=\gamma^{\mu^c}_{\{e\}}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item With $a_\varphi=(\min\varphi/\max\varphi)^6$, for every coarse link
$e$ and every $V$, the total variation distance of $\gamma^c_e(\cdot\mid
V)$ to $\lambda$ is at most $(1-a_\varphi)^b$, and $s(\gamma^c_e(\cdot\mid
V))\ge D(\frac12-(1-a_\varphi)^b)$.
\item Let $G=\SU(2)$, $\varphi(Q)=\exp(\frac{\beta_W}2\ReTr Q)$, so that
$\mu'$ is the Wilson measure, $\delta$ and $D$ as in
Corollary~\textup{\ref{cor:bpbalwilson}}, and $\varepsilon_b=(1+1/(4\lvert
\beta_W\rvert))^{-b}$. Then for every coarse link $e$ and every $V$
\[
\Bigl\lVert\int\sigma\,\gamma^c_e(d\sigma\mid V)\Bigr\rVert_{\rm op}\le
\varepsilon_b,\qquad s\bigl(\gamma^c_e(\cdot\mid V)\bigr)\ge\frac{D(1-
\varepsilon_b)}\pi,
\]
and the mean of $\mu^c(\delta(V_P,I))$ over the coarse plaquettes $P$ is
at least $D(1-\varepsilon_b)/\pi$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a coarse link $e$. The coarse links other than $e$ are functions of the
fine links outside $\pi(e)$. Given the fine links outside $\pi(e)$, the $b$
links of $\pi(e)$ are independent under $\mu'$: they are collinear, so no
plaquette contains two of them, and their conditional density is a product
of factors, the factor of a link being the product of $\varphi$ over its
six plaquettes, normalised.

(i) Each factor is at least $a_\varphi$ times its
integral,\footnote{This is Doeblin's minorisation: a law bounded below by
$a\lambda$ is a mixture with weight $a$ of $\lambda$ and another law.} so the law of
each path link is $a_\varphi\lambda+(1-a_\varphi)q_i$ for probability
measures $q_i$. Drawing the links independently in this form, with
probability $1-(1-a_\varphi)^b$ at least one factor is drawn from $\lambda$,
and then the product is a Haar variable by the invariance of $\lambda$; so
the law of $c_e$ given the fine links outside $\pi(e)$ is within total
variation $(1-a_\varphi)^b$ of $\lambda$. The law of $c_e$ given the other
coarse links is a mixture of these laws, and the total variation distance
is convex; so the bound holds for $\mu^c$-almost every $V$. The set of
laws within total variation $t$ of $\lambda$ is weakly closed, the kernel
$\gamma^c_e(\cdot\mid V)$ is weakly continuous in $V$
(Lemma~\ref{lem:bpcoarselaw}(i)), and a set of full $\mu^c$-measure is
dense; so the bound holds for every $V$. Since $0\le\delta(\cdot,\tau)\le D$,
$\int\delta(\cdot,\tau)\,d\gamma\ge\int\delta(\cdot,\tau)\,d\lambda-D(1-
a_\varphi)^b$, and the Haar integral is at least $D/2$, as after
Theorem~\ref{thm:bpbalnec}.

(ii) Write $\frac12\ReTr$ as the real part of a unit quaternion. A path
link $u$ has, given the fine links outside $\pi(e)$, the density
proportional to $\exp(\frac{\beta_W}2\ReTr(uS))$, where $S$, a sum of six
elements of $\SU(2)$, equals $sW$ with $0\le s\le6$ and $W\in\SU(2)$. The
law of $uW$ is a class function times Haar measure, so its mean is the
scalar $A=\E_B\cos\theta$, $B=s\beta_W$, and the mean of $u$ is
$AW^{-1}$. For $B\ge0$ the identity of the proof of
Corollary~\ref{cor:bpbalwilson} and $\E\cos^2\theta\ge A^2$ give $3A+BA^2
\le B$, while $x=2B/(2B+3)$ has $(3x+Bx^2-B)(2B+3)^2=9B\ge0$; as $3x+Bx^2$
increases on $[0,\infty)$, $A\le2B/(2B+3)$, and $B<0$ follows by $\theta\mapsto\pi-\theta$. Hence $\lvert A
\rvert\le2\lvert B\rvert/(2\lvert B\rvert+3)\le(1+1/(4\lvert\beta_W\rvert)
)^{-1}$. The mean of the product of the $b$ independent path links is the
product of their means, of operator norm at most $\varepsilon_b$; mixing
and continuity as in (i) give the first bound for every $V$. For the
second, $\theta\ge1-\cos\theta$ on $[0,\pi]$ and $\lvert\Tr X\rvert\le2
\lVert X\rVert_{\rm op}$ give, for every $\tau$ and $M=\int\sigma\,d\gamma$,
\[
\int\delta(\sigma,\tau)\,d\gamma\ge\sqrt2\Bigl(1-\frac12\ReTr(\tau^{-1}M)
\Bigr)\ge\sqrt2\,(1-\varepsilon_b),
\]
which is $D(1-\varepsilon_b)/\pi$. The last claim is
Theorem~\ref{thm:bpbalnec}(iii).
\end{proof}

Along the tuning $b=2^k$, $\varepsilon_{2^k}\le\exp(-2^k/(4\lvert\beta_{W,k}
\rvert+1))$, which tends to zero when $2^{-k}\beta_{W,k}\to0$, in particular
under the growth $\beta_{W,k}\sim\frac{11}{3\pi^2}\,k\log2$ that the
renormalisation group gives for the tuning~\cite{GW73,Pol73}.\footnote{With
$\beta_W=2N/g^2$ and the one-loop running $g^{-2}=\frac{11N}{24\pi^2}\log
a^{-1}+O(\log\log a^{-1})$, $\beta_W\sim\frac{11N^2}{12\pi^2}\log a^{-1}$,
which is $\frac{11}{3\pi^2}\log a^{-1}$ for $\SU(2)$; with $a=2^{-k}a_0$
this is the growth quoted.} Once $\varepsilon_{2^k}<1-\pi/4$ the mean
coarse plaquette distance exceeds $D/4$, the condition of
Corollary~\ref{cor:bpbalsmall}(ii) holds, and Theorem~\ref{thm:bpbalnec}
excludes only $c_\varrho<2-4(1-\varepsilon_{2^k})/\pi$, a bound that tends to
$2-4/\pi<0.73$. So gauge covariance does not obstruct a Dobrushin bound at
the coarsest scale. Part (i) gives nothing along the tuning, since
$a_\varphi=e^{-12\lvert\beta_W\rvert}$ for $\SU(2)$ and $2^ke^{-12\beta_{W,k}}
\to0$ under that growth. Neither part bounds the coefficients: the spread of the
coarse conditional laws says nothing about their Lipschitz dependence on
the exterior. That dependence is governed by the Hessian of the induced
action.

\begin{proposition}[the Hessian of the induced action]\label{prop:bpbalhess}
Let $\mu'$ have the density $e^{-\mathcal S}/Z$ with respect to
$\lambda_{E'}$, $\mathcal S$ gauge invariant and of class $C^2$, let $l$ be
a marking, and for a fine link $a$ and $X\in\g$ let $D^a_X\mathcal S(U)=
\frac d{dt}\mathcal S(U^{a,tX})|_{t=0}$. Then $\mu^c=c_*\mu'$ has the
density $e^{-H^c}$ with
\[
H^c(V)=-\log\int e^{-\mathcal S(\Theta^l(V,m))}\,\lambda_{E'_0}(dm)+\mathrm
{const}.
\]
Let $\varsigma_V$ be the probability measure on $G^{E'_0}$ with density
proportional to $e^{-\mathcal S(\Theta^l(V,m))}$, let $a=l(e)$ and $a'=
l(e')$, and take the derivatives of $\mathcal S$ at $\Theta^l(V,m)$. Then
\[
\begin{split}
\frac{d^2}{dt^2}H^c(V^{e,tX})\Big|_0&=\varsigma_V(D^a_XD^a_X\mathcal S)-
\Var_{\varsigma_V}(D^a_X\mathcal S),\\
\frac{\partial^2H^c((V^{e,sX})^{e',tY})}{\partial s\,\partial t}\Big|_0&=
\varsigma_V(D^{a'}_YD^a_X\mathcal S)\\
&\quad-\Cov_{\varsigma_V}(D^a_X\mathcal S,D^{a'}_Y\mathcal S)
\end{split}
\]
for $e\ne e'$. Let $-h_e$ be the infimum over $V$ and unit $X$ of the
first right side and $J_{ee'}$ the supremum over $V$ and unit $X,Y$ of the
absolute value of the second; if $h_e<\kappa_G$,
Lemma~\textup{\ref{lem:bpcoarsehess}} applies to $\mu^c$ with these
numbers. For the Wilson
action the term $\varsigma_V(D^{a'}_YD^a_X\mathcal S)$ vanishes unless $a$
and $a'$ are partners.
\end{proposition}

\begin{proof}
By the proof of Lemma~\ref{lem:bpbalaxial}, $\nu_V$ is the image of
$\lambda\otimes\lambda_{E'_0}$ under $(h,m)\mapsto h^{-1}\Theta^l(V,m)$, and
$\mathcal S$ is gauge invariant, so $\nu_V(e^{-\mathcal S})=\int e^{-\mathcal
S(\Theta^l(V,m))}\,dm$; this is the density of Lemma~\ref{lem:bpcoarselaw}(i).
Replacing $V_e$ by $V_ee^{tX}$ replaces the link $a$ of $\Theta^l(V,m)$ by
the same product, so $\frac d{dt}$ of $\mathcal S(\Theta^l(V^{e,tX},m))$ is
$D^a_X\mathcal S$ at the moved configuration. Differentiating $-\log Z(t)$
under the integral, which is allowed for $C^2$ functions on a compact
group, gives $\frac{Z''}{Z}-(\frac{Z'}Z)^2$ with the signs shown; the mixed
derivative is the same computation in two variables. Distinct coarse links
have distinct marks, since the paths are disjoint. For the Wilson action
the mixed derivative of $\mathcal S$ at $a\ne a'$ comes from the plaquettes
that contain both.
\end{proof}

The two terms of $d^2H^c$ are of the same order. Under a single-link
conditional law $\gamma\propto e^{-\mathcal S}\,d\sigma$ of the link $a$,
integration by parts with the left-invariant vector field of $X$, which
preserves Haar measure, gives $\gamma((D^a_X\mathcal S)^2)=\gamma(D^a_XD^a_X
\mathcal S)$, so there the mean curvature equals the second moment of the
force and is at least its variance. In the
fibre law $\varsigma_V$ the link $a$ is held fixed and the variance is that
of the force on it produced by the fluctuations of the links of $E'_0$;
the hypothesis $h_e<\kappa_G$ of Lemma~\ref{lem:bpcoarsehess} asks that this
variance stay below the mean curvature plus $\kappa_G$, uniformly in the
exterior, and the summability of $J_{ee'}$ asks that the forces on distant
marks decorrelate in $\varsigma_V$. For the Wilson action at large $\beta$
both terms are of order $N\lvert\beta\rvert$ on the flat configuration, so
the bound requires a cancellation between them to precision $\kappa_G$; this
is the effective-action problem in the form posed by
Corollary~\ref{cor:bpcoarseH1}. For $\SU(2)$ and the straight-path map the
cancellation holds along every tuning with $\beta_k=O(k)$
(Corollary~\ref{cor:bppathcancel}), and the decorrelation is what remains.

\begin{remark}[what is proved about the coefficients across scales]
\label{rem:bpbalaban}
Proved: the marginal of a measure with a weighted Dobrushin sum $c_\lambda<
1$ on a set of points at mutual distance at least $d_A$ has weighted sums
at most $e^{-(\lambda-\kappa)d_A}c_\lambda/(1-c_\lambda)$
(Lemma~\ref{lem:bpbalmarginal}); the law of the block variables of a
gauge-invariant measure is such a marginal, through the axial gauge, with
coefficients bounded by the fine ones (Lemma~\ref{lem:bpbalaxial}); one
step of the straight-path map of side $b$ contracts the weighted sum by
$e^{-(\lambda-2\kappa)\lfloor b/2\rfloor}$ on every torus
(Theorem~\ref{thm:bpbalstep}); along a tower of straight-path maps a bound
$c_\lambda\le c<1$ at one level $j$ with $2^j\lambda\ge4\log(17c/(1-c))$,
for every $k$, gives (H1) with $\varpi_0=\frac12$ for every $n_0\ge2$, and the Wilson
measure in the strong-coupling range supplies it with $j=k\ge4$
(Corollary~\ref{cor:bpbaltower}); gauge covariance bounds every row sum
below by $2-4s_e/D$ and the Dobrushin sum below by $2-4\bar s/D$, and the
mean plaquette distance by $D(2-c_\varrho)/4$ (Lemma~\ref{lem:bpbalcov},
Theorem~\ref{thm:bpbalnec}); the $\SU(2)$ Wilson measure has $c_\mu>1.13$ for
$\beta_W\ge\frac83$, and every law with concentrated plaquette variables
fails the Dobrushin condition (Corollaries~\ref{cor:bpbalwilson}
and~\ref{cor:bpbalsmall}); for $\SU(2)$ the coarse conditional laws are
spread out along the tuning, so that gauge covariance does not obstruct the
condition at the coarsest scale (Proposition~\ref{prop:bpbalrandom}); the
Hessian of the induced action is the mean curvature of the fine action
minus the covariance of the forces in the fibre law
(Proposition~\ref{prop:bpbalhess}). Every numerical value is
derived by hand in the proofs.

Not proved: a weighted Dobrushin bound $c_\lambda<1$, uniform in $k$ and the
torus, for the law of the block variables at any level of the tower with
$\beta_k$ outside the strong-coupling range, and hence (H1) along the
tuning; bounds on the fibre variances and covariances of
Proposition~\ref{prop:bpbalhess} at weak coupling; any Lipschitz bound for
the dependence of the coarse conditional laws on the exterior along the
tuning; total variation randomisation of the coarse links along the tuning
for groups other than $\SU(2)$, beyond the Doeblin bound of
Proposition~\ref{prop:bpbalrandom}(i); the abelian and Villain cases, which
are not treated. Neither $\mathrm{BP}$ along the tuning nor the mass gap is
proved here.
\end{remark}

\subsection{The coarsest condition through the fibre law}\label{ssec:bpfibre}

This subsection approaches (H1) through the fibre law of
Proposition~\ref{prop:bpbalhess}. It proves four things. First, a
single-link coefficient of every measure with a density $e^{-H}$, $H\in
C^2$, is at most $D^2/4$ times the bound on the mixed derivatives of $H$ in
the two links, with no condition on the single-link Hessian and for every
connected group, abelian or not; gauge invariance, conversely, bounds the
single-link Hessian by the mixed derivatives into the seven links at one
end point. Second, for straight-path maps with blocks of side at least
three the marks of distinct coarse links are never partners, so the mixed
derivatives of the induced action are minus the covariances of the forces
on distinct marks in the fibre law; (H1) follows from a decorrelation of
these forces, uniform in the coarse data and in the torus, the condition
(FC) below, and (FC) in turn forces the force variance on a mark to equal
its mean curvature up to $4c/D^2$. Third, in a Gaussian abelian model of the
fibre the covariance of the forces on distinct marks is minus the coupling
times the effective quadratic form of the straight-path map; this form is
a conserved current on the coarse lattice, its diagonal lies between
$1/b^2$ and $6/b$, its row sums are at least twice the diagonal and are
bounded uniformly in the torus by an infinite-volume quantity $\gamma_b$,
and a bound on $\gamma_b$ gives the Gaussian form of (FC);
Sec.~\ref{ssec:bprowsum} shows that $\gamma_b$ is of order $(\log b)/b$.
Fourth, the strong-coupling range, the group $\U(1)$ and rough coarse data
of $\SU(2)$ are placed with respect to (FC). (FC) along the tuning is not
proved here.

Throughout, $G\subset\U(N)$ is closed and connected, $\delta$ is the
geodesic distance of $\ip XY=-\Tr(XY)$ on $G$ and $D$ its diameter; for
$\SU(2)$, $D=\sqrt2\pi$ (Corollary~\ref{cor:bpbalwilson}), and for $\U(1)$,
where $\delta(e^{i\theta},1)=\lvert\theta\rvert$ for $\lvert\theta\rvert\le\pi$,
$D=\pi$. For $H\in C^2(G^E)$ on the links of a torus and links $e\ne j$ put
\[
J_{ej}(H)=\sup\Bigl\lvert\frac{\partial^2}{\partial s\,\partial t}H\bigl((U^{e,
sX})^{j,tY}\bigr)\Big|_{0}\Bigr\rvert ,
\]
the supremum over all $U$ and all unit $X,Y\in\g$, with $U^{e,X}$ as in
Lemma~\ref{lem:bpcoarsehess}; then $J_{ej}=J_{je}$, and these are the
smallest numbers admissible in the second hypothesis of that lemma.

\begin{lemma}[oscillation]\label{lem:bpfibosc}
Let $\varrho$ be the probability measure on $G^E$ with density
proportional to $e^{-H}$ with respect to $\lambda_E$, $H\in C^2(G^E)$. Then
$C^\varrho_{ej}\le\frac{D^2}4J_{ej}(H)$ for all links $e\ne j$.
\end{lemma}

\begin{proof}
Let $U,U'$ differ only at $j$, $\rho=\delta(U_j,U'_j)>0$, $\gamma=\gamma^\varrho_{
\{e\}}(\cdot\mid U)$ and $\gamma'=\gamma^\varrho_{\{e\}}(\cdot\mid U')$. Then
$\gamma'$ has the density $e^{-\Delta}/Z$ with respect to $\gamma$, where
$\Delta(\sigma)=H(\sigma,U'_{E\setminus\{e\}})-H(\sigma,U_{E\setminus\{e\}})$
and $Z=\int e^{-\Delta}d\gamma$.

\emph{The oscillation of $\Delta$.} Since $G$ is compact and connected and
the metric is bi-invariant, two points $\sigma',\sigma$ are joined by a
minimising geodesic $s\mapsto\sigma'e^{sX}$, $0\le s\le r=\delta(\sigma,\sigma')
\le D$, $\lvert X\rvert=1$; likewise $U'_j=U_je^{\rho Y}$ with $\lvert Y\rvert
=1$. Let $f(s,t)$ be the value of $H$ at the configuration with
$\sigma'e^{sX}$ at $e$, $U_je^{tY}$ at $j$ and the links of $U$ elsewhere.
Then
\[
\begin{split}
\Delta(\sigma)-\Delta(\sigma')&=f(r,\rho)-f(r,0)-f(0,\rho)+f(0,0)\\
&=\int_0^r\!\!\int_0^\rho\partial_s\partial_tf\,dt\,ds ,
\end{split}
\]
and since $\sigma'e^{(s+s')X}=\sigma'e^{sX}e^{s'X}$, $\partial_s\partial_tf(s,
t)$ is a mixed derivative as in the definition of $J_{ej}(H)$, at the
configuration indexed by $(s,t)$. Hence $\omega=\sup\Delta-\inf\Delta\le
DJ_{ej}(H)\rho$.

\emph{Total variation.} Let $A$ be a Borel set with $p=\gamma(A)\in(0,1)$,
and put $x=p^{-1}\int_Ae^{-\Delta}d\gamma$, $y=(1-p)^{-1}\int_{G\setminus A}
e^{-\Delta}d\gamma$, $t=x/y\in[e^{-\omega},e^\omega]$ and $q=e^\omega$. Then
\[
\gamma'(A)-\gamma(A)=\frac{p(1-p)(t-1)}{pt+1-p}\le\frac{p(1-p)(q-1)}{pq+1-p},
\]
because $t\mapsto(t-1)/(pt+1-p)$ has the derivative $(pt+1-p)^{-2}>0$. Let
$T=(\sqrt q-1)/(\sqrt q+1)=\tanh(\omega/4)$. Then $1-T=2/(\sqrt q+1)$ and
$(q-1)(1-T)^2=4T$, so
\[
\begin{split}
&T(pq+1-p)-p(1-p)(q-1)\\
&\qquad=(q-1)p^2-(q-1)(1-T)p+T
\end{split}
\]
is a quadratic polynomial in $p$ with leading coefficient $q-1\ge0$ and
discriminant $(q-1)\bigl((q-1)(1-T)^2-4T\bigr)=0$, hence nonnegative. So
$\gamma'(A)-\gamma(A)\le T$, and the same bound for $G\setminus A$ gives
$\gamma(A)-\gamma'(A)\le T$; the cases $p\in\{0,1\}$ are trivial, as
$\gamma$ and $\gamma'$ are mutually absolutely continuous. Thus
$\lvert\gamma'(A)-\gamma(A)\rvert\le\tanh(\omega/4)$ for every
$A$.\footnote{The bound is sharp: for $\Delta$ equal to $\omega$ on $A$ and
to $0$ elsewhere and $p=1/(1+e^{-\omega/2})$, $\gamma(A)-\gamma'(A)=
\tanh(\omega/4)$.}

\emph{The Kantorovich distance.} A $1$-Lipschitz function $g$ on $G$ has
oscillation at most $D$; with $m$ the midpoint of its range, $\lvert g-m
\rvert\le D/2$, so $\lvert\int g\,d(\gamma'-\gamma)\rvert=\lvert\int(g-m)\,
d(\gamma'-\gamma)\rvert$ is at most $D/2$ times the total mass of $\lvert
\gamma'-\gamma\rvert$, which is at most $2\tanh(\omega/4)$. By the
Kantorovich--Rubinstein duality and $\tanh x\le x$,
\[
W_1(\gamma,\gamma')\le D\tanh\Bigl(\frac{DJ_{ej}(H)\rho}4\Bigr)\le\frac{D^2}4
J_{ej}(H)\,\rho .\qedhere
\]
\end{proof}

Lemma~\ref{lem:bpcoarsehess} gives $J_{ej}/(\kappa_G-h_e)$; the two bounds
agree when $\kappa_G-h_e=4/D^2$, which for $\SU(2)$ is $2/\pi^2$, and
Lemma~\ref{lem:bpfibosc} is the stronger one beyond that, in particular for
$h_e\ge\kappa_G$, where Lemma~\ref{lem:bpcoarsehess} gives nothing, and for
$\U(1)$, where $\kappa_G=0$. The single-link Hessian does not disappear
from the problem, however: for gauge-invariant $H$ it is controlled by the
mixed derivatives.

\begin{lemma}[gauge covariance of the Hessian]\label{lem:bpfibgauge}
Let $H\in C^2(G^E)$ be gauge invariant on the links of $\Lambda_L$, $L\ge3$,
let $e$ be a link and $S_\pm(e)$ as in Lemma~\textup{\ref{lem:bpbalcov}}.
Then for every $U$ and $X\in\g$
\[
\Bigl\lvert\frac{d^2}{dt^2}H(U^{e,tX})\Big|_0\Bigr\rvert\le\lvert X\rvert^2
\sum_{k\in S_+(e)}J_{ek}(H),
\]
and if $G$ is abelian the same holds with $S_-(e)$ in place of $S_+(e)$.
\end{lemma}

\begin{proof}
Write $D^k_ZH(U)=\frac d{dt}H(U^{k,tZ})|_{t=0}$. Let $e=(x,\nu)$, $y=x+e_\nu$,
$Z\in\g$, and let $g_t$ be the gauge transformation equal to $e^{tZ}$ at $y$
and to $I$ elsewhere. It replaces $U_k$ by $U_ke^{-tZ}$ for the four links
$k$ that end at $y$, among them $e$, and $U_k$ by $e^{tZ}U_k=U_ke^{tW_k}$,
$W_k=U_k^{-1}ZU_k$, for the four links that start at $y$, and leaves the
others unchanged. Differentiating $H(g_tU)=H(U)$ at $t=0$ gives, for every
$U$,
\[
D^e_ZH(U)=-\sum_kD^k_ZH(U)+\sum_{k'}D^{k'}_{W_{k'}}H(U),
\]
the first sum over the three other links that end at $y$, the second over
the four that start there; these seven are $S_+(e)$, $\lvert W_{k'}\rvert=
\lvert Z\rvert$, and since $L\ge3$ no link starting at $y$ is $e$, so
$W_{k'}$ does not depend on $U_e$. Replace $U$ by $U^{e,sX}$ and
differentiate at $s=0$. On the left, with $Z=X$, $\frac d{ds}D^e_XH(U^{e,sX})|_0
=\frac{d^2}{dt^2}H(U^{e,tX})|_0$, since $U_ee^{sX}e^{tX}=U_ee^{(s+t)X}$; on the
right every term is a mixed derivative in $e$ and a link of $S_+(e)$,
bounded by $J_{ek}(H)\lvert X\rvert^2$. For abelian $G$ the transformation
at $x$ multiplies every link at $x$ by $e^{\pm tZ}$ with no dependence on
the link, and the same computation applies with $S_-(e)$.
\end{proof}

Combined with Proposition~\ref{prop:bpbalhess} and the marking of
Theorem~\ref{thm:bpbalstep}, these lemmas reduce the coefficients of the
law of the block variables to covariances in the fibre law. For $b\ge3$ let
$k_b=\lfloor b/2\rfloor$, so that $1\le k_b\le b-2$, and let $l_b$ be the
marking with $l_b(y,\nu)$ the link of $\pi(y,\nu)$ with base point
$by+k_be_\nu$.

\begin{proposition}[the fibre covariance]\label{prop:bpfibreduce}
Let $c$ be the straight-path map with blocks of side $b\ge3$ from
$\Lambda_{bL}$ to $\Lambda_L$, $L\ge3$, let $\mu'$ be the Wilson measure of
$\Lambda_{bL}$ with action $\mathcal S=-N\beta\sum_p\ReTr U_p$, $\mu^c=c_*\mu'$
with the induced action $H^c$, and let $\varsigma_V$ be the fibre law of
Proposition~\textup{\ref{prop:bpbalhess}} for the marking $l=l_b$. For a
coarse link $e$ write $a=l_b(e)$, and put
\[
K_{ee'}=\sup_{V}\sup_{\lvert X\rvert=\lvert Y\rvert=1}\bigl\lvert\Cov_{
\varsigma_V}\bigl(D^a_X\mathcal S,D^{a'}_Y\mathcal S\bigr)\bigr\rvert ,
\]
with $a'=l_b(e')$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $e\ne e'$ the marks $l_b(e)$ and $l_b(e')$ are not partners.
\item $J_{ee'}(H^c)=K_{ee'}$ for $e\ne e'$.
\item $C^{\mu^c}_{ee'}\le\frac{D^2}4K_{ee'}$ for $e\ne e'$.
\item For every coarse link $e$, every $V$ and every unit $X$,
\[
\bigl\lvert\varsigma_V(D^a_XD^a_X\mathcal S)-\Var_{\varsigma_V}(D^a_X\mathcal S)
\bigr\rvert\le\sum_{e'\in S_+(e)}K_{ee'},
\]
and for abelian $G$ also with $S_-(e)$ in place of $S_+(e)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Both end points of $l_b(e)$, $by+k_be_\nu$ and $by+(k_b+1)e_\nu$, are
inner points of $\pi(e)$, since $1\le k_b$ and $k_b+1\le b-1$, and an inner
point lies on exactly one path. Two links of different directions in a
common plaquette share an end point, so marks of different directions are
not partners. Two links of the same direction in a common plaquette have
base points that differ by $\pm e_\rho$ for a direction $\rho$, while the
base points of $l_b(y,\nu)$ and $l_b(y',\nu)$ differ by $b(y-y')$, all of
whose coordinates are divisible by $b$ modulo $bL$.

(ii) The action $\mathcal S$ is a sum of functions of the four links of a
plaquette, so $D^{a'}_YD^a_X\mathcal S=0$ unless $a$ and $a'$ are partners,
and by (i) the mixed derivative of Proposition~\ref{prop:bpbalhess} is
$-\Cov_{\varsigma_V}(D^a_X\mathcal S,D^{a'}_Y\mathcal S)$.

(iii) By Lemma~\ref{lem:bpcoarselaw}(i), $\mu^c$ has the density $e^{-H^c}$
with $H^c$ smooth; apply Lemma~\ref{lem:bpfibosc} and (ii).

(iv) The density of $\mu^c$ is gauge invariant (proof of
Lemma~\ref{lem:bpbalaxial}), hence so is $H^c$. By
Proposition~\ref{prop:bpbalhess} the left side is the second derivative of
$H^c$ along $V^{e,tX}$; apply Lemma~\ref{lem:bpfibgauge} and (ii).
\end{proof}

\begin{corollary}[fibre decorrelation gives (H1)]\label{cor:bpfibH1}
In Corollary~\textup{\ref{cor:bpuptuning}} let the $c_j$ be straight-path
maps, let $H^{(0)}_{k,L}$ be the induced action of
Lemma~\textup{\ref{lem:bpcoarselaw}} and $J^{(k,L)}_{ej}=J_{ej}(H^{(0)}_{k,L})$.
Suppose that the following condition \textup{(FC)} holds: there are $c<1$
and $R\ge1$ with
\[
\frac{D^2}4\sum_{e\ne j}J^{(k,L)}_{ej}\le c,\qquad\frac{D^2}4\sum_{e:\,\lvert
\Delta\rvert_\infty>R}J^{(k,L)}_{ej}\le\frac{1-c}{16}
\]
for all $k$, all $L\in\mathcal L_k$ and all links $j$ of $\Lambda_{L_0}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Condition \textup{(H1)} holds with $\varpi_0=\frac12$ for every
$n_0\ge\max(2,16Rc/(1-c))$ for which every $L\in\mathcal L_k$ has
$L_0\ge2n_0+4$.
\item For $k\ge2$, $J^{(k,L)}_{ej}$ is the number $K_{ej}$ of
Proposition~\textup{\ref{prop:bpfibreduce}} for the straight-path map with
blocks of side $2^k$ from $\Lambda_L$ to $\Lambda_{L_0}$ and the Wilson
measure $\mu_{k,L}$; for $k=0$ it is at most $N\lvert\beta_0\rvert$ for
partners and vanishes otherwise.
\item For every link $e$, every configuration $V$ and every unit vector
$X$, $\lvert\frac{d^2}{dt^2}H^{(0)}_{k,L}(V^{e,tX})|_0\rvert\le4c/D^2$; for $k\ge2$
this is $\lvert\varsigma_V(D^a_XD^a_X\mathcal S_k)-\Var_{\varsigma_V}(D^a_X
\mathcal S_k)\rvert\le4c/D^2$ for the marks $a$ and the Wilson action
$\mathcal S_k$ at $\beta_k$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By Lemma~\ref{lem:bpfibosc} and Lemma~\ref{lem:bpcoarselaw}, the
coefficients of $\mu^{(0)}_{k,L}$ satisfy $C^{(k,L)}_{ej}\le\frac{D^2}4J^{(k,L)
}_{ej}$, and the first statement of Corollary~\ref{cor:bpcoarseH1} applies.
(ii) By Lemma~\ref{lem:bpcoarselaw}, $\mu^{(0)}_{k,L}=c^{(k)}_*\mu_{k,L}$ with
$c^{(k)}$ the straight-path map with blocks of side $2^k\ge4$; use
Proposition~\ref{prop:bpfibreduce}(ii). For $k=0$, $H^{(0)}_{0,L}$ is the
Wilson action at $\beta_0$, and Lemma~\ref{lem:mixed} bounds its mixed
derivatives. (iii) Since $J^{(k,L)}$ is symmetric, its row sums are column
sums, at most $4c/D^2$; apply Lemma~\ref{lem:bpfibgauge} and, for $k\ge2$,
Proposition~\ref{prop:bpfibreduce}(iv).
\end{proof}

So (FC) is a decorrelation statement for the forces on distinct marks in
the fibre law, uniform in the coarse data $V$, in $k$ and in the torus.
Part (iii) shows that the oscillation lemma removes the hypothesis
$h_e<\kappa_G$ of Lemma~\ref{lem:bpcoarsehess} from the criterion but not
from the problem: through gauge covariance, (FC) forces the variance of the
force on every mark in the fibre law to equal its mean curvature, both of
order $N\lvert\beta_k\rvert$, up to $4c/D^2$, which is $2c/\pi^2$ for
$\SU(2)$, uniformly in $V$. This is the cancellation described after
Proposition~\ref{prop:bpbalhess}.

\begin{remark}[strong coupling and Dobrushin bounds in the fibre]
\label{rem:bpfibstrong}
By Lemma~\ref{lem:bpwilsonfibre}(ii) the fibre law $\varsigma_V$ is the
Wilson specification $\gamma^0_{E'_0}(\cdot\mid\Theta^l(V,\cdot))$, so its
single-link coefficients are those of the Wilson measure. If these satisfy
$C^0_{ee'}\le\mathfrak c$ for all partners, with $\xi=18\mathfrak c<1$,
Lemma~\ref{lem:bpdecay}(ii) applies to $\varsigma_V$. The force $D^a_X\mathcal
S$ depends only on the links of $E'_0$ in the six plaquettes of $a$, which
are partners of $a$, and $\lvert D^a_X\mathcal S\rvert\le6N^{3/2}\lvert\beta
\rvert\lvert X\rvert$, since $\lvert\ReTr(WX)\rvert\le\lVert W\rVert_{\rm HS}
\lVert X\rVert_{\rm HS}=\sqrt N\lvert X\rvert$ for unitary $W$. Partners have
base points at distance at most one in $\lvert\cdot\rvert_\infty$, so the two
sets of links for marks $a=l_b(e)$, $a'=l_b(e')$ are at chain distance at
least $d_{ee'}=\max(k_b,b\lvert\Delta\rvert_\infty-k_b)-2$, by the distance
bound in the proof of Theorem~\ref{thm:bpbalstep}. Hence, for $b\ge6$,
\[
K_{ee'}\le\frac{36N^3\beta^2}{1-\xi}\,\xi^{d_{ee'}}
\]
uniformly in $V$ and $L$, and the sums of (FC) for this $b$ tend to zero as
$b\to\infty$ at fixed $\beta$ and $\xi$. This is the range of
Corollary~\ref{cor:bpbaltower}(iii) and adds nothing along the tuning.
Outside it a Dobrushin argument for the fibre law itself is excluded by
gauge covariance: a link of $E'_0$ whose two end points lie on no path has
all the other links at those points in $E'_0$, the gauge transformations
at those points preserve $\varsigma_V$, and the proofs of
Lemma~\ref{lem:bpbalcov} and Theorem~\ref{thm:bpbalnec}(i) give it a row sum
of single-link coefficients under $\varsigma_V$ of at least $2-4s/D$, with
$s$ the infimum of the spreads of its conditional laws; at $V=I$, $m=I$
these are the laws of the proof of Corollary~\ref{cor:bpbalwilson}, so for
$\SU(2)$ at $\beta_W\ge\frac83$ the row sum exceeds $1.13$. The decay
required by (FC) concerns the forces on the marks, not the single links of
the fibre, and the Gaussian model below shows the difference.
\end{remark}

\emph{A Gaussian model of the fibre.} Let $b\ge3$, $L\ge3$ and $\beta>0$.
On $\Lambda_{bL}$ consider real $1$-forms $A\in\R^{E'}$, the plaquette
variables $(dA)_p=A_{(x,\mu)}+A_{(x+e_\mu,\nu)}-A_{(x+e_\nu,\mu)}-A_{(x,\nu)}$
for the plaquette $p$ at $x$ in the plane $\mu<\nu$, $K=d^{\rm T}d$ on
$\R^{E'}$ and the action $S(A)=\frac\beta2\lvert dA\rvert^2$, the quadratic
part of the $\U(1)$ Wilson action $-\beta\sum_p\cos\theta_p$ in the angles.
Let $P$ be the set of path links, $l=l_b$, $E'_0$ as before, and $\Sigma$
the set of sites on paths, the block corners and the inner points. For
$v\in\R^E$ and $m\in\R^{E'_0}$ let $\Theta(v,m)\in\R^{E'}$ be $v_e$ at
$l(e)$, $0$ on $P\setminus l(E)$ and $m$ on $E'_0$; the force on a mark $a$
is $F_a=\partial S/\partial A_a=\beta(K\Theta)_a$, and for a link $a$ let
$\delta_a$ be its indicator.

\begin{lemma}\label{lem:bpfibker}
Let $\mathcal N$ be the set of restrictions to $E'_0$ of the forms $d\phi$
with $\phi$ a function on the sites of $\Lambda_{bL}$ vanishing on $\Sigma$.
Then every such $d\phi$ vanishes on $P$, and $d\Theta(0,m)=0$ exactly when
$m\in\mathcal N$.
\end{lemma}

\begin{proof}
A path link joins two points of $\Sigma$, so $d\phi$ vanishes on it, and
$\Theta(0,d\phi|_{E'_0})=d\phi$ is closed. Conversely let $\omega=\Theta(0,m)$
be closed, and lift it to a $bL$-periodic closed form on $\Z^4$. On $\Z^4$
the sum of $\omega$ along a lattice path from $0$ to $x$ does not depend
on the path, since two such paths differ by a sum of boundaries of
plaquettes, so $\omega=d\phi$. The lift of $\Sigma$ is connected by lifted
path links, on which $\omega$ vanishes, so $\phi$ is constant there and may
be taken to vanish there. For $z\in bL\Z^4$ the function $x\mapsto\phi(x+z)
-\phi(x)$ has zero differential and vanishes on the lift of $\Sigma$, so
$\phi$ is periodic and $m=d\phi|_{E'_0}$.
\end{proof}

Since $d\Theta(v,m+n)=d\Theta(v,m)$ for $n\in\mathcal N$, and $m\mapsto\lvert
d\Theta(0,m)\rvert^2$ is positive definite on the orthogonal complement
$\mathcal N^\perp$ of $\mathcal N$ in $\R^{E'_0}$, the \emph{Gaussian fibre
law} $\varsigma_v$ is defined as the probability measure on $\mathcal
N^\perp$ with density proportional to $e^{-S(\Theta(v,m))}$ with respect
to Lebesgue measure; the forces depend on $m$ only through $d\Theta(v,m)$.
Let $\Gamma$ be the symmetric matrix on $\R^E$ with $\ip v{\Gamma v}=\min_m
\lvert d\Theta(v,m)\rvert^2$, the \emph{effective quadratic form}: completing
the square, $\frac\beta2\ip v{\Gamma v}$ is, up to a constant, the induced
action $-\log\int_{\mathcal N^\perp}e^{-S(\Theta(v,m))}dm$, and its mixed
derivatives in $v_e$, $v_{e'}$ are $\beta\Gamma_{ee'}$.

\begin{proposition}[the Gaussian fibre law]\label{prop:bpfibgauss}
In the Gaussian model, with $a=l(e)$ and $a'=l(e')$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Under $\varsigma_v$, $\Var(F_a)=\beta(6-\Gamma_{ee})$ and $\Cov(F_a,
F_{a'})=-\beta\Gamma_{ee'}$ for $e\ne e'$, for every $v$. Under the Gaussian
law on the orthogonal complement of $\ker K$ in $\R^{E'}$ with density
proportional to $e^{-S}$, without a fixed skeleton, the forces $\beta(KA)_a$
have $\Cov(\beta(KA)_a,\beta(KA)_{a''})=\beta K_{aa''}$ for all links $a,a''$,
which vanishes unless $a=a''$ or they are partners.
\item Let $m_v$ attain the minimum and $\mathcal J=K\Theta(v,m_v)$. Then
$\mathcal J$ vanishes on $E'_0$, is constant on each path $\pi(e)$ with the
value $(\Gamma v)_e$, and these values form a co-closed $1$-form on the
coarse torus: $\sum_\nu\bigl((\Gamma v)_{(y,\nu)}-(\Gamma v)_{(y-e_\nu,\nu)}
\bigr)=0$ for every coarse site $y$.
\item $1/b^2\le\Gamma_{ee}\le6/b$ and $\lvert\Gamma_{ee'}\rvert\le6/b$.
\item The sums of $\lvert\Gamma_{ee'}\rvert$ over $e'\in S_+(e)$ and over
$e'\in S_-(e)$ are each at least $\Gamma_{ee}$, so $\sum_{e'\ne e}\lvert
\Gamma_{ee'}\rvert\ge2\Gamma_{ee}\ge2/b^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For a mark $a$ let $\psi_a=(K\delta_a)|_{E'_0}$, let $K_0$ be the block of
$K$ on $E'_0$, and $\Psi v=\sum_ev_e\psi_{l(e)}$. A link lies in six
plaquettes and distinct marks are not partners
(Proposition~\ref{prop:bpfibreduce}(i)), so the block of $K$ on the marks
is $6I$ and
\[
\lvert d\Theta(v,m)\rvert^2=6\lvert v\rvert^2+2\ip m{\Psi v}+\ip m{K_0m}.
\]
By Lemma~\ref{lem:bpfibker} the kernel of $K_0$ is $\mathcal N$, and
$\psi_a$ is orthogonal to $\mathcal N$, since $\ip{\psi_a}{d\phi|_{E'_0}}=\ip{K\delta_a}{d\phi}=\ip{\delta_a}{d^{
\rm T}dd\phi}=0$. With $K_0^+$ the inverse of $K_0$ on $\mathcal N^\perp$, the
minimiser is $m_v=-K_0^+\Psi v$ and $\Gamma=6I-\Psi^{\rm T}K_0^+\Psi$. Under
$\varsigma_v$, $m=m_v+n$ with $n$ centred Gaussian on $\mathcal N^\perp$ of
covariance $\beta^{-1}K_0^+$, and $F_a=\beta(K\Theta(v,m_v))_a+\beta\ip{\psi_a}
n$, as $(K\Theta(0,n))_a=\ip{K\delta_a}{\Theta(0,n)}=\ip{\psi_a}n$. Hence
$\Cov(F_a,F_{a'})=\beta\ip{\psi_a}{K_0^+\psi_{a'}}=\beta(6\delta_{ee'}-
\Gamma_{ee'})$. Without the skeleton the law of $A$ is the centred Gaussian
law with covariance $\beta^{-1}K^+$, and then
\[
\Cov\bigl(\beta(KA)_a,\beta(KA)_{a''}\bigr)=\beta\ip{\delta_a}{KK^+K\delta_{
a''}}=\beta K_{aa''},
\]
where $K_{aa''}$ is a signed count of the plaquettes containing $a$
and~$a''$.

(ii) The minimiser satisfies $(K\Theta(v,m_v))_{E'_0}=0$, and $d^{\rm T}
\mathcal J=d^{\rm T}d^{\rm T}d\Theta=0$. At an inner point $s$ of a path of
direction $\nu$ the links with an end point at $s$ are the two links of
that path and six links of $E'_0$: a link at $s$ of direction $\rho\ne\nu$
lies on a path only if $s$ lies on a line of direction $\rho$ through
block corners, whose points have their $\nu$-coordinate divisible by $b$,
which that of $s$ is not. So $d^{\rm T}\mathcal J(s)=0$ says that the
values of $\mathcal J$ on the two path links at $s$ agree, and $\mathcal J$
is constant on each path. At a block corner $by$ the eight links are the
first links of the paths $\pi(y,\nu)$ and the last links of the paths
$\pi(y-e_\nu,\nu)$, and $d^{\rm T}\mathcal J(by)=0$ is the stated relation.
Finally $\mathcal J_{l(e)}=6v_e+\ip{\psi_{l(e)}}{m_v}=(\Gamma v)_e$.

(iii) First, $\ip v{\Gamma v}$ is the minimum of $\lvert dA\rvert^2$ over all
$A\in\R^{E'}$ whose sum along each path $\pi(e)$ is $v_e$. Every
$\Theta(v,m)$ has these sums. Conversely, given such $A$, let $a_0,\dots,
a_{b-1}$ be the links of $\pi(y,\nu)$ in order, from $s_i$ to $s_{i+1}$,
and let $\phi(s_t)=-\sum_{i<t}A_{a_i}$ for $t\le k_b$, $\phi(s_t)=\sum_{i\ge t}
A_{a_i}$ for $t>k_b$, and $\phi=0$ at the sites on no path. This defines
$\phi$ consistently, with $\phi=0$ at the block corners, and $A+d\phi$
vanishes on $a_i$ for $i\ne k_b$ and equals $v_e$ on $a_{k_b}=l(e)$; so
$A+d\phi=\Theta(v,m)$ for some $m$, and $\lvert d(A+d\phi)\rvert=\lvert dA
\rvert$. For $v=\delta_e$ take $A=b^{-1}\sum_{a\in\pi(e)}\delta_a$: collinear
links lie in no common plaquette, so the $6b$ plaquettes that contain a
link of $\pi(e)$ are distinct and each has $(dA)_p=\pm1/b$, and $\lvert dA
\rvert^2=6/b$. For the lower bound let $\mathcal P$ be a coarse plaquette
with $e$ on its boundary and $\Phi$ the indicator of the $b^2$ plaquettes
of the square of side $b$ under it, which all lie in one plane. The
interior links of the square cancel in $\ip{dA}\Phi=\sum_{p}(dA)_p$, which
is the signed sum of the path sums of the four coarse links of $\mathcal P$,
that is $\pm v_e=\pm1$. So $1\le\lvert dA\rvert\,\lvert\Phi\rvert=b\lvert dA
\rvert$. As $\Gamma$ is positive semidefinite, $\lvert\Gamma_{ee'}\rvert\le
(\Gamma_{ee}\Gamma_{e'e'})^{1/2}$.

(iv) Apply (ii) to $v=\delta_e$: the column $(\Gamma_{e'e})_{e'}$ is
co-closed, and the relation at the end point $y+e_\nu$ of $e=(y,\nu)$
writes $\Gamma_{ee}$ as a signed sum of the $\Gamma_{e'e}$, $e'\in S_+(e)$;
likewise at $y$. The two sets are disjoint since $L\ge3$, and $\Gamma$ is
symmetric.
\end{proof}

By (i), the decorrelation of forces asked for by (FC) is, in this model,
the locality of the effective quadratic form of the straight-path map, and
the decay of a free-field force covariance plays no role, since without
the skeleton the forces are correlated only between partners. Part (i) and
(iii) also exhibit the cancellation of Corollary~\ref{cor:bpfibH1}(iii):
the force variance on a mark is $6\beta(1-\Gamma_{ee}/6)\ge6\beta(1-1/b)$,
equal to the mean curvature $6\beta$ up to $\beta\Gamma_{ee}\le6\beta/b$,
because the coarse variable is spread over the $b$ links of its path. Part
(iv) is the analogue of Theorem~\ref{thm:bpbalnec} and of
Lemma~\ref{lem:bpfibgauge}: gauge invariance forces the row sums of the
mixed derivatives to be at least twice the diagonal.

The model is invariant under the translations by $b\Z^4$, which gives the
dependence on the torus. For $\kappa\in\R^4$ and a set $X$ of sites or
links of the fine lattice $\Z^4$ invariant under $b\Z^4$, let $\mathcal
H_\kappa(X)$ be the space of complex functions on $X$ with $f(x+bz)=
e^{i\kappa\cdot z}f(x)$ for $z\in\Z^4$, with the inner product summed over
one fundamental domain.

\begin{proposition}[the Gaussian model on all tori]\label{prop:bpfibbloch}
Fix $b\ge3$. There are $4\times4$ matrices $\Gamma^\infty_b(w)$, $w\in\Z^4$,
and constants $M_b,\kappa_b>0$ with $\lVert\Gamma^\infty_b(w)\rVert\le M_be^{
-\kappa_b\lvert w\rvert_1}$, such that for every $L\ge3$ the effective
quadratic form on $\Lambda_L$ is
\[
\Gamma_{(y,\mu),(y',\nu)}=\sum_{z\in\Z^4}\Gamma^\infty_b(y'-y+Lz)_{\mu\nu} .
\]
In particular, for every $L\ge3$ and every coarse link $e=(y,\mu)$,
\[
\sum_{e'\ne e}\lvert\Gamma_{ee'}\rvert\le\gamma_b=\max_\mu\sum_{(w,\nu)\ne(0,
\mu)}\bigl\lvert\Gamma^\infty_b(w)_{\mu\nu}\bigr\rvert<\infty ,
\]
and $1/b^2\le\Gamma^\infty_b(0)_{\mu\mu}\le6/b$ and $\gamma_b\ge2\min_\mu
\Gamma^\infty_b(0)_{\mu\mu}$.
\end{proposition}

\begin{proof}
\emph{Gauge fixing.} Let $B$ map a function $\phi$ on the sites of
$\Lambda_{bL}$ off $\Sigma$ to $d\phi|_{E'_0}$, $\phi$ extended by $0$ on
$\Sigma$, so that $\mathcal N$ is the range of $B$, and put $\mathcal A=K_0+
BB^{\rm T}$. If $\ip m{\mathcal Am}=0$, then $m\in\ker K_0=\mathcal N$ and
$B^{\rm T}m=0$, so $m$ lies in the range of $B$ and in its orthogonal
complement, and $m=0$. Since $K_0$ maps into $\mathcal N^\perp$ and vanishes
on $\mathcal N$, while $BB^{\rm T}$ maps into $\mathcal N$ and vanishes on
$\mathcal N^\perp$, $\mathcal A^{-1}\psi=K_0^+\psi$ for $\psi\in\mathcal
N^\perp$, and by the proof of Proposition~\ref{prop:bpfibgauss},
$\Gamma=6I-\Psi^{\rm T}\mathcal A^{-1}\Psi$.

\emph{Quasi-periodic functions.}\footnote{This is the Floquet--Bloch
decomposition with respect to the translations by $b\Z^4$; the exponential
decay of $\Gamma^\infty_b$ below is the Paley--Wiener argument for a matrix
symbol that is holomorphic and bounded in a strip.} The sets $\Sigma$, $P$, $l(E)$ and $E'_0$,
lifted to $\Z^4$, are invariant under $b\Z^4$, and $d$, $K$, the
restrictions and $B$ commute with these translations and have finite range.
They map the spaces $\mathcal H_\kappa$ into one another, the adjoint of
$B$ on them is the restriction of $B^{\rm T}$, and in bases indexed by a
fundamental domain their matrices $K_0(\kappa)$, $B(\kappa)$, $\Psi(\kappa)$
have entries that are trigonometric polynomials in $\kappa$. The space of
complex functions on the links of $\Lambda_{bL}$ is the direct sum of the
$\mathcal H_\kappa$ with $\kappa\in(2\pi/L)\Z^4$ modulo $2\pi\Z^4$, and the
same holds for each invariant subset.

\emph{Positivity for every $\kappa$.} Let $\mathcal A(\kappa)=K_0(\kappa)+
B(\kappa)B(\kappa)^*$ on $\mathcal H_\kappa(E'_0)$, and suppose that $\ip f{
\mathcal A(\kappa)f}=0$. Then the form $\omega$ equal to $f$ on $E'_0$ and
to $0$ on $P$ is closed on $\Z^4$ and $B(\kappa)^*f=0$. As in the proof of
Lemma~\ref{lem:bpfibker}, $\omega=d\phi$ with $\phi=0$ on the lift of
$\Sigma$; for $z\in\Z^4$ the function $\phi(x+bz)-e^{i\kappa\cdot z}\phi(x)$
has zero differential and vanishes on the lift of $\Sigma$, so $\phi\in
\mathcal H_\kappa$ and $f=B(\kappa)\phi$. Thus $f$ lies in the range of
$B(\kappa)$ and in the kernel of its adjoint, and $f=0$. So $\mathcal A(\kappa)$
is positive definite for every real $\kappa$; its least eigenvalue is
continuous and $2\pi\Z^4$-periodic, hence at least some $\lambda_b>0$.

\emph{Analyticity and the torus.} The entries of $\mathcal A(\kappa)$ are
finite sums of terms $e^{\pm i\kappa_\rho}$, so there is $\kappa_b>0$ with
$\lVert\mathcal A(\kappa)-\mathcal A(\operatorname{Re}\kappa)\rVert\le\lambda_b/2$
for $\lvert\operatorname{Im}\kappa_\rho\rvert\le\kappa_b$, $\rho=0,\dots,3$;
there $\lVert\mathcal A(\kappa)f\rVert\ge\frac{\lambda_b}2\lVert f\rVert$, and
\[
\hat\Gamma(\kappa)=6I-\Psi(\kappa)^*\mathcal A(\kappa)^{-1}\Psi(\kappa),
\]
with $\Psi(\kappa)^*$ continued as the transpose of $\Psi(-\bar\kappa)$
conjugated, is holomorphic, bounded and periodic. On $\Lambda_{bL}$,
writing $\Gamma_{(y,\mu),(y',\nu)}=g_{\mu\nu}(y'-y)$ by translation
invariance, $\Gamma$ acts on $f\in\mathcal H_\kappa(l(E))$, $f(l(y,\nu))=e^{
i\kappa\cdot y}f_\nu$, by $(\Gamma f)(l(y,\mu))=e^{i\kappa\cdot y}\sum_\nu\hat
g_{\mu\nu}(\kappa)f_\nu$ with $\hat g_{\mu\nu}(\kappa)=\sum_{w\in(\Z/L\Z)^4}g_{
\mu\nu}(w)e^{i\kappa\cdot w}$, and by the gauge fixing applied on each
$\mathcal H_\kappa$, $\hat g(\kappa)=\hat\Gamma(\kappa)$ for $\kappa\in(2\pi/L)
\Z^4$. Let $\Gamma^\infty_b(w)=(2\pi)^{-4}\int_{[-\pi,\pi]^4}\hat\Gamma(\kappa)
e^{-i\kappa\cdot w}d\kappa$. Shifting each variable $\kappa_\rho$ by $\mp i
\kappa_b$ according to the sign of $w_\rho$, which periodicity allows, gives
$\lVert\Gamma^\infty_b(w)\rVert\le M_be^{-\kappa_b\lvert w\rvert_1}$ with $M_b$
the supremum of $\lVert\hat\Gamma\rVert$ on the strip. So $\hat\Gamma(\kappa)=
\sum_w\Gamma^\infty_b(w)e^{i\kappa\cdot w}$ converges absolutely, and
\[
\begin{split}
g(w)&=L^{-4}\sum_\kappa\hat\Gamma(\kappa)e^{-i\kappa\cdot w}\\
&=\sum_{w'}\Gamma^\infty_b(w')\,L^{-4}\sum_\kappa e^{i\kappa\cdot(w'-w)}\\
&=\sum_{z\in\Z^4}\Gamma^\infty_b(w+Lz),
\end{split}
\]
the sums over $\kappa\in(2\pi/L)\Z^4$ modulo $2\pi\Z^4$.
The pairs $(w,\nu)\ne(0,\mu)$ with $w$ in a class modulo $L$ fall into one
term $\Gamma_{ee'}$, $e'\ne e$, or into $\Gamma_{ee}$, so the triangle
inequality gives the bound by $\gamma_b$. As $L\to\infty$, $g(w)\to
\Gamma^\infty_b(w)$ for each $w$, and the bounds and the co-closedness of
Proposition~\ref{prop:bpfibgauss}(ii)--(iv) pass to the limit.
\end{proof}

So in the Gaussian model the row sums of the effective form are finite
uniformly in the torus for each $b$, and their size is the single
infinite-volume number $\gamma_b$; the proof gives no control of $M_b$ and
$\kappa_b$ in $b$. The bound of the order of the cost $6/b$ of a thin flux
tube is
\[
\textup{(G)}\qquad\gamma_*=\sup_{b\ge3}b\,\gamma_b<\infty .
\]
Proposition~\ref{prop:bpfibbloch} gives only $b\gamma_b\ge2/b$, and
Theorem~\ref{thm:bprowgauss} shows that (G) fails: $\gamma_b$ lies between
absolute multiples of $(\log b)/b$ and $(1+\log b)/b$.

\begin{corollary}[the Gaussian form of (FC)]\label{cor:bpfibgauss}
In the Gaussian model let $J^{\rm G}_{ee'}=\beta\lvert\Gamma_{ee'}\rvert$, the
mixed derivatives of the induced action $\frac\beta2\ip v{\Gamma v}$. For
every $L\ge3$ and every coarse link $j$,
\[
\frac{D^2}2\,\frac\beta{b^2}\le\frac{D^2}2\,\beta\,\Gamma_{jj}\le\frac{D^2}4
\sum_{e\ne j}J^{\rm G}_{ej}\le\frac{D^2}4\,\beta\,\gamma_b .
\]
The inequalities of \textup{(FC)} for $J^{\rm G}$ hold with $c=\frac1{17}$
and $R=1$ on every torus as soon as $17D^2\beta\gamma_b\le4$.
\end{corollary}

\begin{proof}
The bounds are Propositions~\ref{prop:bpfibgauss}(iii),(iv)
and~\ref{prop:bpfibbloch}. If $17D^2\beta\gamma_b\le4$, the column sums are at
most $\frac{D^2}4\beta\gamma_b\le\frac1{17}$, and the tails are at most the
column sums, while $(1-\frac1{17})/16=\frac1{17}$.
\end{proof}

The logarithmic growth of $\beta_k$ along the tuning,
after Proposition~\ref{prop:bpbalrandom}, satisfies $2^{-k}\beta_k\to0$. So
in the Gaussian model (FC) along the tuning reduces to a bound on $\gamma_b$,
a statement on one explicit quadratic form for each $b$, which
Corollary~\ref{cor:bprowFC} proves along the tuning, uniform in the torus by
Proposition~\ref{prop:bpfibbloch} and in the coarse data because the
covariances do not depend on $v$. The model is the quadratic part of the action, and for a non-abelian
group it can describe the fibre law only where the fluctuations of the
path-ordered products are small; the marks are $b$ links apart, a distance
at which the running coupling along the tuning is of order one, and
nothing proved here relates the fibre covariances of $\SU(2)$ to $\Gamma$.
Figure~\ref{fig:bpfibre} shows the fibre, the current of
Proposition~\ref{prop:bpfibgauss}(ii) and the bounds on $\Gamma$.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpfibre.png}
\caption{The fibre route to the coarsest condition. (a) The fibre law of
one step of the straight-path map with blocks of side $b=4$, in a plane: the
coarse data fix the marks (red), the other links of the paths are fixed to
$I$ (black) and the links off the paths (grey) are integrated. In the
Gaussian model the minimiser carries a current that vanishes off the
paths, is constant along each path with the value $(\Gamma v)_e$ and is
conserved at every block corner (Proposition~\ref{prop:bpfibgauss}(ii)).
(b) The proved bounds $1/b^2\le\Gamma_{ee}\le6/b$ and $\gamma_b\ge2/b^2$
(Propositions~\ref{prop:bpfibgauss} and~\ref{prop:bpfibbloch}), and the
decay $\gamma_b=O(1/b)$ of (G), drawn with an arbitrary constant; (G) is
false, and $\gamma_b$ is of order $(\log b)/b$
(Theorem~\ref{thm:bprowgauss}). (c) The lower bound $4\beta_k\delta^2/(\pi^2b^2)$ on the
action that rough coarse data of $\SU(2)$ force on the square of a coarse
plaquette, for $\delta=\sqrt2\pi$, $b=2^k$ and $\beta_k=2+\frac{11}{3\pi^2}
k\log2$, an illustration of the growth along the tuning
(Proposition~\ref{prop:bpfibrough}); it tends to zero and obstructs
nothing.}
\label{fig:bpfibre}
\end{figure*}

\begin{remark}[the abelian group]\label{rem:bpfibuone}
For $G=\U(1)$ Lemma~\ref{lem:bpcoarsehess} does not apply, since $\kappa_G=0$,
while Lemmas~\ref{lem:bpfibosc} and~\ref{lem:bpfibgauge},
Proposition~\ref{prop:bpfibreduce} and Corollary~\ref{cor:bpfibH1} do, with
$D=\pi$, and the Gaussian model is the quadratic part of the Wilson action.
Nothing in Propositions~\ref{prop:bpfibgauss} and~\ref{prop:bpfibbloch}
distinguishes $\U(1)$ from a direction of the Lie algebra of $\SU(2)$. A
proof of (FC) through the Gaussian model would therefore apply to $\U(1)$
in its Coulomb phase as well, at fixed $\beta$, and give (H1) there for
large $k$. This does not contradict the massless photon of that
phase~\cite{Gut80,FS82}. Condition (H1) concerns only the law of the block
variables at the spacing $a_0$; it is independent of (H2)
(Proposition~\ref{prop:bpcoarseflat}), and the product of the Haar
measures, the law towards which the straight-path maps randomise the
coarse links, satisfies $\mathrm{BP}(n,1)$
(Proposition~\ref{prop:avgsup}(ii)). The averaged condition fails in the
Coulomb phase of the Villain theory (Corollary~\ref{cor:avgcoulomb}, on
boxes), and wherever $\mathrm{BP}(n_k,\varpi)$ fails along a tower of tori
on which (H1) holds, Corollary~\ref{cor:bpuptuning} forces (H2) to fail. So
the route of this subsection, completed, would prove (H1) and nothing about
the gap: as for the averaged condition itself
(Remark~\ref{rem:avgstatus}), the gap has to come from the non-abelian
structure, and through Corollary~\ref{cor:bpuptuning} it has to enter (H2).
\end{remark}

The uniformity in $V$ in (FC) includes rough coarse data, whose plaquette
variables are far from $I$. For them the fibre law carries a forced
background, which the Gaussian model does not see.

\begin{proposition}[rough coarse data]\label{prop:bpfibrough}
Let $c$, $l_b$, $\mu'$, $\varsigma_V$ and $K_{ee'}$ be as in
Proposition~\textup{\ref{prop:bpfibreduce}}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $\hat g$ be a gauge transformation of $\Lambda_L$ and $g$ the
gauge transformation of $\Lambda_{bL}$ equal to $\hat g(y)$ at $by$ and at
the inner points of $\pi(y,\nu)$ up to the start of the mark, to $\hat g(y+
e_\nu)$ at the inner points after it, and to $I$ at the sites on no path.
Then $\varsigma_{\hat gV}$ is the image of $\varsigma_V$ under $m\mapsto(g
\Theta^l(V,m))_{E'_0}$, and the covariances of the forces at $\hat gV$ with
unit $X,Y$ are those at $V$ with unit vectors $X',Y'$ conjugate to $X,Y$.
So the supremum in $K_{ee'}$ is a supremum over the gauge classes of $V$.
\item For every coarse plaquette $\mathcal P$ with plaquette variable
$V_{\mathcal P}$, the set $Q_{\mathcal P}$ of the $b^2$ plaquettes of the
square of side $b$ under it, and every $m$,
\[
\sum_{p\in Q_{\mathcal P}}\delta\bigl(\Theta^l(V,m)_p,I\bigr)\ge\delta(V_{
\mathcal P},I).
\]
For $G=\SU(2)$, $\beta\ge0$ and $\mathcal S_0=N\beta\sum_p(2-\ReTr U_p)$,
\[
\mathcal S_0(\Theta^l(V,m))\ge\frac{4\beta}{\pi^2b^2}\sum_{\mathcal P}\delta(
V_{\mathcal P},I)^2,
\]
and hence
\[
\int e^{-\mathcal S_0(\Theta^l(V,m))}\,\lambda_{E'_0}(dm)\le\exp\Bigl(-\frac{
4\beta}{\pi^2b^2}\sum_{\mathcal P}\delta(V_{\mathcal P},I)^2\Bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The values of $g$ are consistent, since an inner point lies on one
path and the corner $by$ ends the paths $\pi(y-e_\nu,\nu)$, where $g$ is
$\hat g(y)$ after the mark. On $\pi(y,\nu)$ the links of $\Theta^l(V,m)$
before and after the mark become $\hat g(y)\hat g(y)^{-1}=I$ and $\hat g(y+
e_\nu)\hat g(y+e_\nu)^{-1}=I$, and the mark becomes $\hat g(y)V_{(y,\nu)}\hat
g(y+e_\nu)^{-1}=(\hat gV)_{(y,\nu)}$; so $g\Theta^l(V,m)=\Theta^l(\hat gV,m^g)$
with $m^g=(g\Theta^l(V,m))_{E'_0}$, a translation of each link of $E'_0$ on
both sides by elements that do not depend on $m$, which preserves
$\lambda_{E'_0}$. As $\mathcal S$ is gauge invariant, the density of
$\varsigma_{\hat gV}$ at $m^g$ equals that of $\varsigma_V$ at $m$. For the
mark $a$ from $s$ to $s'$, $g(s)U_ag(s')^{-1}e^{tX}=g(s)U_ae^{tX'}g(s')^{-1}$
with $X'=g(s')^{-1}Xg(s')$, so $D^a_X\mathcal S(gU)=D^a_{X'}\mathcal S(U)$, with
$g(s')$ independent of $m$.

(ii) The boundary of the square of $\mathcal P$, traversed from its corner,
consists of the four paths of the coarse links of $\mathcal P$, whose
products under $\Theta^l(V,m)$ are the coarse links, the unmarked links
being $I$; so its holonomy is $V_{\mathcal P}$ up to orientation. By
Lemma~\ref{lem:bpstokes} it is an ordered product of conjugates of the
$U_p^{\pm1}$, $p\in Q_{\mathcal P}$, and for a bi-invariant metric
$\delta(XY,I)\le\delta(X,I)+\delta(Y,I)$, $\delta(hXh^{-1},I)=\delta(X^{-1},I)=
\delta(X,I)$. For $\SU(2)$, with $\theta$ the angle of $U$, $2-\ReTr U=4\sin^2(
\theta/2)\ge4\theta^2/\pi^2=2\delta(U,I)^2/\pi^2$, so $\mathcal S_0\ge\frac{4
\beta}{\pi^2}\sum_p\delta(U_p,I)^2$; by the Cauchy--Schwarz inequality the
sum over $Q_{\mathcal P}$ is at least $\delta(V_{\mathcal P},I)^2/b^2$, and
distinct coarse plaquettes have disjoint squares. The integral is at most
the supremum of the integrand.
\end{proof}

Along the tuning $\beta_k4^{-k}\to0$, so the background forced on the
squares of the coarse plaquettes has vanishing action per coarse
plaquette, and part (ii) gives no obstruction to the uniformity in $V$;
part (i) reduces it to the gauge classes, which still contain every
assignment of conjugacy classes to the coarse plaquettes. In the Gaussian
model the covariances do not depend on $v$ at all
(Proposition~\ref{prop:bpfibgauss}(i)). The dependence of $K_{ee'}$ on $V$
for $\SU(2)$ is a non-linear effect, and no bound on it is proved here.

\begin{remark}[what is proved about the fibre route]\label{rem:bpfibre}
Proved: every measure with a density $e^{-H}$, $H\in C^2$, on the links of
a torus, for every closed connected $G\subset\U(N)$ including $\U(1)$, has
single-link coefficients at most $D^2/4$ times the bounds on the mixed
derivatives of $H$, with no condition on the single-link Hessian
(Lemma~\ref{lem:bpfibosc}), and gauge invariance bounds the single-link
Hessian by the sum of the mixed-derivative bounds into the seven links at
an end point, at both end points for abelian $G$
(Lemma~\ref{lem:bpfibgauge}); for straight-path maps with blocks of side
$b\ge3$ and the middle marking the marks of distinct coarse links are not
partners, the mixed derivatives of the induced action are minus the
covariances of the forces on the marks in the fibre law, and the
coefficients of the law of the block variables are at most $D^2/4$ times
their suprema over the coarse data (Proposition~\ref{prop:bpfibreduce}); the
condition (FC) on these covariances gives (H1) with $\varpi_0=\frac12$, and
it forces the force variance on every mark to equal its mean curvature up
to $4c/D^2$, uniformly in the coarse data (Corollary~\ref{cor:bpfibH1}); in
the strong-coupling range the covariances decay exponentially in the
distance of the marks, which covers the range of
Corollary~\ref{cor:bpbaltower}(iii), and the fibre law itself fails the
Dobrushin condition for $\SU(2)$ at $\beta_W\ge\frac83$
(Remark~\ref{rem:bpfibstrong}); in the Gaussian model the force
covariances are $-\beta$ times the effective quadratic form of the
straight-path map, independent of the coarse data, without the skeleton
they vanish beyond partners, the form is a co-closed current on the coarse
lattice with $1/b^2\le\Gamma_{ee}\le6/b$ and row sums at least
$2\Gamma_{ee}$ (Proposition~\ref{prop:bpfibgauss}), and for each $b$ it
decays exponentially, with row sums bounded on every torus by one
infinite-volume number $\gamma_b$ (Proposition~\ref{prop:bpfibbloch}); the
Gaussian form of (FC) holds on every torus when $17D^2\beta\gamma_b\le4$
(Corollary~\ref{cor:bpfibgauss}); a proof of (FC) through the Gaussian model
would apply to $\U(1)$, which is consistent with its massless phase
because (H1) carries no information on the gap
(Remark~\ref{rem:bpfibuone}); the covariances for rough coarse data depend
only on their gauge class, and the background they force on the faces has
action at least $4\beta\delta(V_{\mathcal P},I)^2/(\pi^2b^2)$ per coarse
plaquette for $\SU(2)$, which vanishes along the tuning
(Proposition~\ref{prop:bpfibrough}).

Not proved: (FC) for any $k$ with $\beta_k$ outside the strong-coupling
range, and hence (H1) along the tuning; any control of the decay rate
$\kappa_b$ in $b$;
any comparison of the fibre covariances of $\SU(2)$ with the Gaussian model
at the separation of the marks; any bound on the covariances uniform in
rough coarse data for $\SU(2)$; (H1) for $\U(1)$. The cancellation of
Corollary~\ref{cor:bpfibH1}(iii) holds for $\SU(2)$ along every tuning with
$\beta_k=O(k)$ (Corollary~\ref{cor:bppathcancel}). Neither $\mathrm{BP}$
along the tuning nor the mass gap is proved here.
\end{remark}

\subsection{Smoothing along the paths}\label{ssec:bppaths}

A block variable of the straight-path map is the product of the $b$ fine
links of its path, and given the links off the path these $b$ links are
independent. A product of many independent random elements of a compact
group spreads out towards the Haar measure, and this subsection makes that
quantitative for $\SU(2)$ and follows it through to the condition at the
coarsest scale. Convolution with a one-link Wilson density contracts every
nontrivial representation by the factor $q_W=4\beta_W/(4\beta_W+1)$, so a
product of $m$ independent one-link variables has a density within
$48(1+6\beta_W)^2q_W^{m-2}$ of $1$, together with its first two derivatives
(Theorem~\ref{thm:bppathproduct}); this extends to every representation the
bound on the first moment in Proposition~\ref{prop:bpbalrandom}(ii). The
single-link conditional laws of the block variables obey the same bounds,
and along every tuning with $\beta_k=O(k)$ the single-link curvature of the
induced action tends to zero uniformly in the torus and the coarse data,
which is the cancellation asked for in Corollary~\ref{cor:bpfibH1}(iii)
(Theorem~\ref{thm:bppathdensity}, Corollary~\ref{cor:bppathcancel}). The
interior links of all the paths lie in no common plaquette, so the law of
the block variables is a mixture of product laws, and its mixed derivatives
are covariances of the scores of the interior products under one posterior
law, each at most $K_b^2$ with $K_b\to0$ (Theorem~\ref{thm:bppathmixed}).
A column sum of single-link coefficients at most $\frac13$ gives
$\mathrm{BP}(n,\frac12)$ for every cube side, with no condition on the tails
(Corollary~\ref{cor:bppathcolumn}), and together these give
$\mathrm{BP}(n,\frac12)$ after $k\ge12$ blocking steps with $\beta_k\le k+2$
on every coarse torus of side at most $e^{2^k/(17k)}$
(Corollary~\ref{cor:bppathfourk}). Two standard routes to a bound on every
torus fail along the tuning, Dobrushin's condition for the posterior law
and the Koteck\'y--Preiss condition for the unresummed cube surface
(Proposition~\ref{prop:bppathobst}), and a bound on the sum of the
posterior covariances, uniform in the torus, gives (H1)
(Proposition~\ref{prop:bppathsuff}).

Throughout, $G=\SU(2)$, with $\delta$, $D=\sqrt2\pi$ and $\kappa_G=1$ as in
Corollary~\ref{cor:bpbalwilson}, $\lambda$ is the Haar probability measure
and $\theta(g)\in[0,\pi]$ is the angle of $g$, so that $\frac12\ReTr g=
\cos\theta(g)$ and $\theta$ has the density $\frac2\pi\sin^2\theta$ under
$\lambda$. For a function $F$ on $G$ and a unit vector $X\in\g$ write
$D_XF(g)=\frac d{dt}F(ge^{tX})|_{t=0}$. For $B\ge0$ let
\begin{gather*}
f_B(g)=\frac{e^{B\cos\theta(g)}}{Z(B)},\\
Z(B)=\frac2\pi\int_0^\pi e^{B\cos\theta}\sin^2\theta\,d\theta=I_0(B)-I_2(B)=
\frac{2I_1(B)}B ,
\end{gather*}
with $Z(0)=1$, where $I_\nu$ is the modified Bessel function; the last two
identities are the integral representation~\cite[(10.32.3)]{DLMF} and the
recurrence~\cite[(10.29.1)]{DLMF}. For $\beta_W\ge0$ and $m\ge2$ put
$B_W=6\beta_W$,
\[
q_W=\frac{4\beta_W}{4\beta_W+1},\qquad\eta_m=48(1+B_W)^2q_W^{m-2},
\]
and, when $\eta_m<1$,
\[
h_m=\frac{(B_W^2+B_W)\eta_m}{1-\eta_m}+\frac{B_W^2\eta_m^2}{(1-\eta_m)^2}.
\]
At $B=6\beta_W$ one has $2B/(2B+3)=q_W$.

\begin{lemma}[every mode at once]\label{lem:bppathmodes}
Let $B>0$. For every $d\ge1$, convolution $h\mapsto h*f_B$ acts on the
isotypic component of $L^2(G)$ of the irreducible representation of
dimension $d$ as multiplication by
\[
a_d(B)=\frac{I_d(B)}{I_1(B)},
\]
and for $d\ge2$
\[
0<a_d(B)\le a_2(B)<\frac{2B}{2B+3}.
\]
Consequently $\lVert h*f_B\rVert_2\le\frac{2B}{2B+3}\lVert h\rVert_2$ for
every $h\in L^2(G)$ with $\int h\,d\lambda=0$.
\end{lemma}

\begin{proof}
By the Peter--Weyl theorem $L^2(G)$ is the orthogonal sum of the spans of
the matrix coefficients of the irreducible representations, one for each
dimension $d\ge1$~\cite[Ch.~III]{BtD85}. Since $f_B$ is a class function,
Schur's lemma shows that convolution with it acts on the span for dimension
$d$ as the scalar $\frac1d\int\chi_df_B\,d\lambda$, where $\chi_d(g)=\sin(d
\theta)/\sin\theta$ is the character. From $2\sin(d\theta)\sin\theta=\cos((d-
1)\theta)-\cos((d+1)\theta)$ and~\cite[(10.32.3), (10.29.1)]{DLMF},
\[
\frac1d\int\chi_df_B\,d\lambda=\frac{I_{d-1}(B)-I_{d+1}(B)}{d\,Z(B)}=
\frac{2dI_d(B)/B}{2dI_1(B)/B}=\frac{I_d(B)}{I_1(B)} .
\]
For fixed $B>0$, $I_\nu(B)$ is positive and decreasing in $\nu>0$
\cite[\S10.37]{DLMF}, so $0<a_d(B)\le a_2(B)$ for $d\ge2$. Since $\chi_2=2
\cos\theta$, $A=a_2(B)$ is the mean of $\cos\theta$ under $f_B\lambda$.
Integrating the derivative of $\sin^3\theta\,e^{B\cos\theta}$ over $[0,\pi]$
gives $3\,\E\cos\theta=B\,\E\sin^2\theta$ for this law, and $\E\sin^2\theta=
1-\E\cos^2\theta\le1-A^2$, so $BA^2+3A-B\le0$. The polynomial $Bx^2+3x-B$
increases on $x\ge0$ and equals $9B/(2B+3)^2>0$ at $x=2B/(2B+3)$, hence
$A<2B/(2B+3)$. A function of mean zero has no component for $d=1$, which
gives the last statement.
\end{proof}

\begin{lemma}[one link]\label{lem:bppathsmooth}
For every $B\ge0$, $\lVert f_B\rVert_\infty\le48(1+B)^{3/2}$, hence
$\lVert f_B\rVert_2^2\le48(1+B)^{3/2}$, and for every unit $X\in\g$
\[
\lvert D_Xf_B\rvert\le Bf_B,\qquad\lvert D_XD_Xf_B\rvert\le(B^2+B)f_B .
\]
\end{lemma}

\begin{proof}
Let $t=(1+B)^{-1/2}\le1$. On $[0,t]$ one has $\sin\theta\ge2\theta/\pi$ and
$\cos\theta\ge1-\theta^2/2$, so
\begin{align*}
Z(B)&\ge\frac2\pi\int_0^te^{B-B\theta^2/2}\,\frac{4\theta^2}{\pi^2}\,d\theta
\ge\frac8{3\pi^3}\,e^{B-Bt^2/2}t^3\\
&\ge\frac8{3\pi^3}\,e^{-1/2}\,\frac{e^B}{(1+B)^{3/2}},
\end{align*}
and $\lVert f_B\rVert_\infty=e^B/Z(B)\le\frac{3\pi^3}8e^{1/2}(1+B)^{3/2}<48(1+
B)^{3/2}$, since $\pi<4$ and $e^{1/2}<2$. As $f_B$ is a probability density,
$\lVert f_B\rVert_2^2\le\lVert f_B\rVert_\infty$. Let $u(g)=\frac12\ReTr g$.
A unit $X\in\g$ satisfies $X^2=-\frac12I$, so $D_Xu(g)=\frac12\ReTr(gX)$ and
$D_XD_Xu(g)=-\frac14\ReTr g$; since $\lvert\ReTr(gX)\rvert\le\lVert g\rVert_{
\rm HS}\lVert X\rVert_{\rm HS}=\sqrt2$, we get $\lvert D_Xu\rvert\le1$ and
$\lvert D_XD_Xu\rvert\le\frac12$. The bounds follow from $D_Xf_B=B\,(D_Xu)
f_B$ and $D_XD_Xf_B=(B\,D_XD_Xu+B^2(D_Xu)^2)f_B$.
\end{proof}

\begin{theorem}[products of one-link variables]\label{thm:bppathproduct}
Let $m\ge2$, $B\ge0$ and $A,C\in G$, and let $Y_1,\dots,Y_m$ be independent
$G$-valued random variables such that $Y_i$ has the density $g\mapsto f_{B_i}
(gW_i)$ with respect to $\lambda$, for some $W_i\in G$ and $0\le B_i\le B$.
Let $p$ be the density of $AY_1\cdots Y_mC$ with respect to $\lambda$ and
$\eta=48(1+B)^2(\frac{2B}{2B+3})^{m-2}$. Then for every $g\in G$ and every
unit $X\in\g$
\begin{gather*}
\lvert p(g)-1\rvert\le\eta,\qquad\lvert D_Xp(g)\rvert\le B\eta,\\
\lvert D_XD_Xp(g)\rvert\le(B^2+B)\eta .
\end{gather*}
\end{theorem}

\begin{proof}
If some $B_i=0$, then $Y_i$ is Haar distributed, so is the product, and
$p=1$. Let all $B_i>0$, and put $Z_i=Y_iW_i$, with the class density $f_i=
f_{B_i}$. Since $W^{-1}Z_{i+1}=(W^{-1}Z_{i+1}W)W^{-1}$ and conjugation
preserves the law of $Z_{i+1}$, moving the $W_i^{-1}$ to the right one at a
time gives $AY_1\cdots Y_mC=AZ'_1\cdots Z'_mC'$ with $C'=W_1^{-1}\cdots
W_m^{-1}C$ and independent $Z'_i$ with the densities $f_i$. Hence $p(g)=
F(A^{-1}gC'^{-1})$ with $F=f_1*\dots*f_m$. A two-sided translation is an
isometry and replaces $D_X$ by $D_{X'}$ with $X'=\operatorname{Ad}(C')X$, again a
unit vector, so it suffices to bound $F$.

A class function commutes under convolution with every integrable
function, and $D_X(k*f)=k*D_Xf$. Since $1*f=1$ for a probability density
$f$,
\begin{gather*}
F-1=\bigl((f_1-1)*f_3*\dots*f_m\bigr)*f_2,\\
D_XF=\bigl((D_Xf_1)*f_3*\dots*f_m\bigr)*f_2,
\end{gather*}
and likewise for $D_XD_XF$. The functions $f_1-1$, $D_Xf_1$ and
$D_XD_Xf_1$ have mean zero, convolution with a probability density keeps
the mean zero, and by Lemma~\ref{lem:bppathmodes} each of the $m-2$
convolutions with $f_3,\dots,f_m$ multiplies the $L^2$ norm by at most
$2B/(2B+3)$, since $2B_i/(2B_i+3)\le2B/(2B+3)$. With $\lVert k*f\rVert_\infty
\le\lVert k\rVert_2\lVert f\rVert_2$, $\lVert f_1-1\rVert_2\le\lVert f_1
\rVert_2$ and Lemma~\ref{lem:bppathsmooth},
\begin{align*}
\lVert F-1\rVert_\infty&\le\Bigl(\frac{2B}{2B+3}\Bigr)^{m-2}\lVert f_1
\rVert_2\lVert f_2\rVert_2\\
&\le48(1+B)^{3/2}\Bigl(\frac{2B}{2B+3}\Bigr)^{m-2}\le\eta ,
\end{align*}
and the same argument gives the other two bounds, since $\lVert D_Xf_1
\rVert_2\le B\lVert f_1\rVert_2$ and $\lVert D_XD_Xf_1\rVert_2\le(B^2+B)
\lVert f_1\rVert_2$ by Lemma~\ref{lem:bppathsmooth}.
\end{proof}

\begin{theorem}[the law of one block variable]\label{thm:bppathdensity}
Let $b\ge2$, $L\ge3$ and $\beta_W\ge0$, let $\mu'$ be the $\SU(2)$ Wilson
measure of $\Lambda_{bL}$, with density proportional to $\exp(\frac{\beta_W}2
\sum_p\ReTr U_p)$, let $c$ be the straight-path map to $\Lambda_L$ and
$\mu^c=c_*\mu'$, with the induced action $H^c$ of
Lemma~\textup{\ref{lem:bpcoarselaw}(i)}. For every coarse link $e$ and every
$V$ the conditional law $\gamma^{\mu^c}_{\{e\}}(\cdot\mid V)$ has a density
$r_e(\cdot\mid V)$ with respect to $\lambda$, and for every unit $X\in\g$
\begin{gather*}
\lvert r_e-1\rvert\le\eta_b,\qquad\lvert D_Xr_e\rvert\le B_W\eta_b,\\
\lvert D_XD_Xr_e\rvert\le(B_W^2+B_W)\eta_b .
\end{gather*}
If $\eta_b<1$, then
\[
\Bigl\lvert\frac{d^2}{dt^2}H^c(V^{e,tX})\Big|_0\Bigr\rvert\le h_b
\]
for every $e$, $V$ and unit $X$. Along every sequence $b_k=2^k$, $\beta_k\le
C(1+k)$, the numbers $\eta_{b_k}$ and $h_{b_k}$ tend to zero faster than
every power of $2^{-k}$, uniformly in $L$ and $V$.
\end{theorem}

\begin{proof}
Condition on the configuration $W$ of the fine links off the path $\pi(e)$.
Two links of a plaquette are either parallel and displaced by a unit vector
transverse to them, or orthogonal; two links of $\pi(e)$ are collinear, so
no plaquette contains two of them. Given $W$ the $b$ links of $\pi(e)$ are
therefore independent, and each has the density proportional to $\exp(\frac{
\beta_W}2\ReTr(U\,S))$, where $S$ is the sum of its six staples, a function
of $W$. A sum of elements of $\SU(2)$ is a real multiple of an element of
$\SU(2)$, so $S=sW_S$ with $0\le s\le6$ and $W_S\in G$, and the density is
$f_{s\beta_W}(UW_S)$. By Theorem~\ref{thm:bppathproduct} with $m=b$ and
$B=B_W$, the density $p_e(\cdot\mid W)$ of $c_e$ given $W$ obeys the three
bounds with $\eta_b$. The other coarse links are functions $\phi(W)$ of $W$,
so for bounded measurable $F$
\[
\mu^c(F)=\int\mu'(dW)\int F(g,\phi(W))\,p_e(g\mid W)\,\lambda(dg),
\]
and the conditional density of $V_e$ given $V_{E\setminus\{e\}}$ is the
mean of $p_e(g\mid W)$ under the conditional law of $W$ given $\phi(W)=
V_{E\setminus\{e\}}$, a mixture whose weights do not depend on $g$. The
three bounds pass to the mixture for $\mu^c$-almost every $V$. By
Lemma~\ref{lem:bpcoarselaw}(i) the density of $\mu^c$ is smooth and positive,
so $r_e$ and its derivatives in $g$ are continuous in $V$ and the bounds
hold for every $V$. With the other coarse links fixed, $H^c(V^{e,tX})=-\log
r_e(V_ee^{tX}\mid V)$ up to a constant, and
\[
\frac{d^2}{dt^2}\bigl(-\log r_e\bigr)=-\frac{D_XD_Xr_e}{r_e}+\frac{(D_Xr_e)^2}
{r_e^2}
\]
is at most $h_b$ in absolute value. Finally $\log(1+x)\ge x/(1+x)$ gives
$q_W^{b-2}\le\exp(-(b-2)/(4\beta_W+1))$, and for $b=2^k$, $\beta_W\le C(1+k)$
the exponent $-(2^k-2)/(4C(1+k)+1)$ beats every multiple of $k$.
\end{proof}

\begin{corollary}[the cancellation in the fibre law]\label{cor:bppathcancel}
In the setting of Theorem~\textup{\ref{thm:bppathdensity}} let $b\ge3$,
$\eta_b<1$, and let $\varsigma_V$ and $a=l_b(e)$ be as in
Proposition~\textup{\ref{prop:bpfibreduce}}. Then for every coarse link $e$,
every $V$ and every unit $X$
\[
\bigl\lvert\varsigma_V(D^a_XD^a_X\mathcal S)-\Var_{\varsigma_V}(D^a_X
\mathcal S)\bigr\rvert\le h_b ,
\]
so along every tuning with $\beta_k=O(k)$ the variance of the force on each
mark equals its mean curvature up to an error that tends to zero, uniformly
in the torus and the coarse data, and the bound of
Corollary~\textup{\ref{cor:bpfibH1}(iii)} holds for all large $k$ whatever
$c>0$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:bpbalhess} the left side is the second derivative
of $H^c$ along $V^{e,tX}$; apply Theorem~\ref{thm:bppathdensity}.
\end{proof}

So the single-link part of the effective-action problem is settled for
$\SU(2)$ along the tuning: both terms are of order $\beta_k$, and their
difference is smaller than any power of the block size. What remains is
the sum of the mixed derivatives over distant coarse links. To reach them,
the interiors of all the paths are integrated at once. Let $b\ge4$, let
$\mathcal I$ be the set of fine links $(by+ie_\nu,\nu)$ with $(y,\nu)$ a
coarse link and $1\le i\le b-2$, the interiors of the paths, and let
$\mathcal R$ be the set of all other fine links, which contains the first
and the last link of every path.

\begin{lemma}[the interiors]\label{lem:bppathint}
No plaquette of $\Lambda_{bL}$ contains two links of $\mathcal I$.
Consequently, given $U_{\mathcal R}=W$, the links of $\mathcal I$ are
independent under $\mu'$, and the coarse links are independent with
densities $p_e(\cdot\mid W)$ that obey the three bounds of
Theorem~\textup{\ref{thm:bppathproduct}} with $\eta_{b-2}$ and $B=B_W$. The
density of $\mu^c$ with respect to $\lambda_E$ is
\begin{equation}\label{eq:bppathmix}
\mathcal D(V)=\int\prod_{e\in E}p_e(V_e\mid W)\,\zeta(dW),
\end{equation}
where $\zeta$ is the law of $U_{\mathcal R}$ under $\mu'$.
\end{lemma}

\begin{proof}
Two parallel links of a plaquette have base points that differ by a unit
vector transverse to them. For two links of $\mathcal I$ of direction $\nu$
the transverse coordinates of the base points are multiples of $b$, and so
is their difference modulo $bL$, while $\pm1$ is not, since $b\ge2$. A
plaquette in the plane of $\mu\ne\nu$ with base point $z$ has the links
$(z,\mu)$, $(z+e_\mu,\nu)$, $(z+e_\nu,\mu)$ and $(z,\nu)$, so a $\mu$-link
with base point $x$ and a $\nu$-link with base point $y$ in it satisfy
$x-y\in\{0,-e_\mu,e_\nu,e_\nu-e_\mu\}$, and $x_\mu-y_\mu\in\{0,-1\}$. For
links of $\mathcal I$, $x_\mu\equiv i\pmod b$ with $1\le i\le b-2$ and
$y_\mu\equiv0\pmod b$, so $x_\mu-y_\mu$ is congruent neither to $0$ nor to
$-1$ modulo $b$. Hence every Wilson factor contains at most one link of
$\mathcal I$, and given $W$ the density of $U_{\mathcal I}$ is a product. A
link of $\mathcal I$ has the density $f_{s\beta_W}(UW_S)$ as in the proof of
Theorem~\ref{thm:bppathdensity}, with staples in $W$, and the coarse link
$e$ is $R\,Y_1\cdots Y_{b-2}R'$ with its first and last links $R,R'$ in $W$
and its interior links $Y_i$; Theorem~\ref{thm:bppathproduct} with $m=b-2$
gives the bounds. Distinct coarse links have disjoint interiors, which
gives the independence and~\eqref{eq:bppathmix}.
\end{proof}

\begin{theorem}[mixed derivatives as posterior covariances]
\label{thm:bppathmixed}
Let $b\ge4$ and $\eta_{b-2}<1$, put $K_b=B_W\eta_{b-2}/(1-\eta_{b-2})$, and
for $V\in G^E$ let
\begin{gather*}
\pi_V(dW)=\mathcal D(V)^{-1}\prod_{e\in E}p_e(V_e\mid W)\,\zeta(dW),\\
a^X_e(W,V_e)=D_X\log p_e(V_e\mid W).
\end{gather*}
Then for coarse links $e\ne j$ and unit $X,Y\in\g$
\[
\frac{\partial^2}{\partial s\,\partial t}H^c\bigl((V^{e,sX})^{j,tY}\bigr)\Big|_0
=-\Cov_{\pi_V}\bigl(a^X_e,a^Y_j\bigr),
\]
so $J_{ej}(H^c)\le K_b^2$, and $\lvert\frac{d^2}{dt^2}H^c(V^{e,tX})|_0\rvert
\le h_{b-2}$ for every $e$, $V$ and unit $X$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:bppathint}, $p_e\ge1-\eta_{b-2}$ and $\lvert a^X_e\rvert
\le K_b$. The densities $p_e$ are smooth in $V_e$, with derivatives bounded
uniformly in $W$, so~\eqref{eq:bppathmix} may be differentiated under the
integral. With $H^c=-\log\mathcal D$ up to a constant, $\frac d{ds}H^c(V^{
e,sX})|_0=-\E_{\pi_V}a^X_e$. The score $a^X_e$ does not depend on $V_j$,
and differentiating $\pi_V$ in $V_j$ along $Y$ multiplies it by $a^Y_j-\E_{
\pi_V}a^Y_j$; this gives the covariance, which is at most $K_b^2$ in
absolute value by the Cauchy--Schwarz inequality. Given the other coarse
links, the law of $V_e$ has the density proportional to $\int p_e(V_e\mid W)
\prod_{e'\ne e}p_{e'}(V_{e'}\mid W)\,\zeta(dW)$, a mixture of the $p_e(\cdot
\mid W)$ with weights independent of $V_e$, and the last statement follows as
in the proof of Theorem~\ref{thm:bppathdensity}.
\end{proof}

The bound on each mixed derivative carries no factor that decays with the
distance between $e$ and $j$; the posterior $\pi_V$ couples all the paths
through the fine links of $\mathcal R$. A bound on the sum of the
coefficients still gives the cube bound for every cube side, and with no
condition on the tails.

\begin{corollary}[a column sum below one third]\label{cor:bppathcolumn}
Let $\varrho$ be a gauge-invariant probability measure on $G^E$, $E$ the
links of $\Lambda_L$, with $c_\varrho=\max_j\sum_{e\ne j}C^\varrho_{ej}\le
\frac13$. Then $\mathrm{BP}_\varrho(n,\frac12)$ holds for every $n\ge2$ with
$L\ge2n+4$ even. In particular, in Corollaries~\textup{\ref{cor:bpcoarseH1}}
and~\textup{\ref{cor:bpfibH1}} the condition on the tails and the lower
bound on $n_0$ can be dropped when $c\le\frac13$.
\end{corollary}

\begin{proof}
A link with base point $b'$ lies in $V_x$ exactly when $b'-x\in[0,n)^4$
modulo $L$, so it lies in exactly $n^4$ cubes. By
Lemma~\ref{lem:bpcoarseblock},
\[
\sum_{x:\,j\notin V_x}C^\varrho_{V_x,j}\le\frac1{1-c_\varrho}\sum_{e\ne j}
C^\varrho_{ej}\,\#\{x:e\in V_x\}\le\frac{c_\varrho}{1-c_\varrho}\,n^4\le
\frac{n^4}2 ,
\]
and Theorem~\ref{thm:bpcoarse}(i) applies with $\alpha=\frac12$.
\end{proof}

\begin{corollary}[tori of side up to $e^{2^k/(17k)}$]\label{cor:bppathfourk}
Let $k\ge12$, $b=2^k$, $0\le\beta_W\le k+2$, $n\ge2$ and $L$ even with
$2n+4\le L\le e^{2^k/(17k)}$. Then the law $\mu^c$ of the block variables of
the $\SU(2)$ Wilson measure of $\Lambda_{bL}$ under the straight-path map
satisfies $\mathrm{BP}(n,\frac12)$.
\end{corollary}

\begin{proof}
Put $N_k=4k+9$, $B_k=6(k+2)$, $M_k=2^k/(17k)$ and $s_k=48(6k+13)^2
e^{-(2^k-4)/N_k}$. Since $q_W\le1-1/N_k$ and $\log(1-x)\le-x$,
\[
\eta_{b-2}=48(1+6\beta_W)^2q_W^{b-4}\le s_k .
\]
We first show that
\begin{equation}\label{eq:bppathrange}
96B_k^2s_k^2e^{4M_k}\le1 .
\end{equation}
In logarithms this reads $P_k\le Q_k$, with $P_k=\log(96\cdot48^2)+2\log B_k
+4\log(6k+13)$ and
\[
Q_k=\frac{2(2^k-4)}{N_k}-4M_k=2^k\,\frac{18k-36}{17kN_k}-\frac8{N_k} .
\]
For $k\ge12$ one has $18k-36\ge15k$ and $N_k\le5k$, so $Q_k\ge R_k-1$ with
$R_k=3\cdot2^k/(17k)$. At $k=12$, $\log221184<12.31$, $\log84<4.44$ and
$\log85<4.45$ give $P_{12}+1<40<60<R_{12}$. From $k$ to $k+1$, $R$ grows by
$R_k(k-1)/(k+1)\ge R_k/2\ge30$, while $P$ grows by $2\log\frac{k+3}{k+2}+4
\log\frac{6k+19}{6k+13}<\frac2{k+2}+\frac{24}{6k+13}<1$; so $P_k+1<R_k$ for
every $k\ge12$, which proves~\eqref{eq:bppathrange}. Moreover $\log B_k\le
M_k$ for $k\ge12$: it holds at $k=12$, where $\log84<5<20<M_{12}$, and from
$k$ to $k+1$ the left side grows by less than $1$ and the right side by
$M_k(k-1)/(k+1)\ge10$.

By~\eqref{eq:bppathrange}, $B_ks_k\le e^{-2M_k}/9$, so $B_k^2s_k\le
e^{-M_k}/9<10^{-9}$ and $s_k\le\frac12$. Hence $\eta_{b-2}\le\frac12$,
$K_b\le2B_ks_k$ since $B_W\le B_k$, and
\[
h_{b-2}\le2(B_k^2+B_k)s_k+4B_k^2s_k^2\le5B_k^2s_k\le\frac12 .
\]
By Theorem~\ref{thm:bppathmixed} and Lemma~\ref{lem:bpcoarsehess} with
$\kappa_G=1$, $C^{\mu^c}_{ej}\le K_b^2/(1-h_{b-2})\le2K_b^2$, and the
$4L^4-1$ links $e\ne j$ give, with $L^4\le e^{4M_k}$,
\[
3c_{\mu^c}\le\frac{3(4L^4-1)K_b^2}{1-h_{b-2}}\le96L^4B_k^2s_k^2\le1 .
\]
So $c_{\mu^c}\le\frac13$, $\mu^c$ is gauge invariant, and
Corollary~\ref{cor:bppathcolumn} applies.
\end{proof}

The side $e^{2^k/(17k)}$ exceeds $4^k$ from $k=12$ on and grows faster
than every power of the block size; in physical units the coarse torus has
side up to $a_0e^{2^k/(17k)}$, which tends to infinity along the tuning.
The range is still not (H1). Theorem~\ref{thm:avgtransfer} passes to
infinite volume at fixed $k$, so (H1) asks for a bound on an infinite set
of tori at each $k$, and the entrywise bound $K_b^2$ summed over $4L^4$
links fails once $L$ is large at fixed $k$. If the volume and the cut-off
are removed together, along coarse tori of side $L_k\le e^{2^k/(17k)}$
with $L_k\to\infty$, the corollary gives the condition at the coarsest
scale on every torus of the sequence. That route needs, in place of
Theorem~\ref{thm:avgtransfer}, a lower bound on the gap of the transfer
matrix of a finite torus that is uniform in its time extent and follows
from $\mathrm{BP}$ on that torus, together with (H2) on the same tori;
neither is proved here. Figure~\ref{fig:bppaths} shows the interiors, the
multipliers of Lemma~\ref{lem:bppathmodes} and the numbers $\eta_{b-2}$,
$K_b^2$ and $h_{b-2}$ along the tuning. The next proposition shows that two
standard routes to a bound on every torus fail in the range that matters.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bppaths.png}
\caption{Smoothing along the paths. (a) The paths of the straight-path map
with blocks of side $b=6$, in a plane: the interior links (red) of all the
paths lie in no common plaquette and are independent given the end links
(black) and the links off the paths (grey) (Lemma~\ref{lem:bppathint}).
(b) The multipliers $a_d(B)=I_d(B)/I_1(B)$ of convolution with the
one-link density on the representations of dimension $d=2,\dots,6$, all
below $2B/(2B+3)$ (Lemma~\ref{lem:bppathmodes}). (c) The numbers
$\eta_{b-2}$, $h_{b-2}$ and $K_b^2$ for $b=2^k$ along the illustrative
tuning $\beta_k=2+\frac{11}{3\pi^2}k\log2$, on a symmetric logarithmic
scale; $h_{b-2}$ and $K_b^2$ are drawn where $\eta_{b-2}<\frac12$. All three
tend to zero faster than every power of $2^{-k}$
(Theorems~\ref{thm:bppathdensity} and~\ref{thm:bppathmixed}).}
\label{fig:bppaths}
\end{figure*}

\begin{proposition}[two routes that fail]\label{prop:bppathobst}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $b\ge256$ and $\beta_W\ge\frac83$. For every $V$ the largest
column sum of the single-link coefficients of the posterior $\pi_V$ of
Theorem~\textup{\ref{thm:bppathmixed}} on the links of $\mathcal R$ exceeds
one.
\item Expand the plaquette weight $e^{\frac{\beta_W}2\ReTr U}/\int e^{\frac{
\beta_W}2\ReTr U}d\lambda$ in characters, and keep the fundamental
representation on the six faces of an elementary cube as one polymer with
its unresummed activity $z_\square$. Then $z_\square=4a_2(\beta_W)^6$, and
for $\beta_W\ge6$ the Koteck\'y--Preiss condition~\cite{KP86} fails for this
polymer.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Take a link of $\mathcal R$ whose base point has all four coordinates in
$\{3,\dots,b-4\}$ modulo $b$. A link of a path has at least three
coordinates of its base point divisible by $b$, so neither this link nor
the links of its six plaquettes nor the links at its end points lie on a
path. The gauge transformations at its two end points therefore fix every
coarse link and every factor $p_e(V_e\mid W)$, and they preserve $\zeta$,
the image of the gauge-invariant measure $\mu'$ under a map that commutes
with them; so they preserve $\pi_V$. Its plaquettes contain no link of
$\mathcal I$, so its conditional law under $\pi_V$ is the one-link Wilson
law, which at $W=I$ is $f_{6\beta_W}\lambda$. The proofs of
Lemma~\ref{lem:bpbalcov}, Theorem~\ref{thm:bpbalnec}(i) and
Corollary~\ref{cor:bpbalwilson} then give it a row sum of single-link
coefficients under $\pi_V$ larger than $1.13$. Such links number
$4(b-6)^4L^4$ out of at most $4b^4L^4$ links of $\mathcal R$, and the
coefficients are nonnegative, so the mean row sum, which equals the mean
column sum, exceeds $1.13\,((b-6)/b)^4\ge1.13\,(125/128)^4>1$.

(ii) The coefficient of $\chi_d$ in the normalised plaquette weight is $d\,
a_d(\beta_W)$, by Lemma~\ref{lem:bppathmodes} with $B=\beta_W$. On the
surface of a cube each of the twelve edges lies in two faces with opposite
orientations, Haar integration over it gives a factor $\frac12$, and
contracting the indices gives a factor $2$ at each of the eight vertices,
so $z_\square=(2a_2)^6\,2^{8-12}=4a_2^6$. Let $r=I_3(6)/I_2(6)$. By the
integral representation~\cite[(10.32.2)]{DLMF}, $r$ is the mean of $t$ under
the density proportional to $e^{6t}(1-t^2)^{3/2}$ on $[-1,1]$, and
integrating the derivative of $e^{6t}(1-t^2)^{5/2}$ gives $5r=6\,\E(1-t^2)
<6(1-r^2)$, so $(3r-2)(2r+3)<0$ and $r<\frac23$. The recurrence $I_1(6)-
I_3(6)=\frac23I_2(6)$ then gives $a_2(6)>\frac34$, and $a_2$ increases in
$\beta_W$, its derivative being the variance of $\cos\theta$. So $z_\square>
4(\frac34)^6=\frac{729}{1024}>\frac1e$ for $\beta_W\ge6$. The condition
of~\cite{KP86} asks for $A_\gamma\ge0$ with $\sum_{\gamma'\not\sim\gamma}
\lvert z_{\gamma'}\rvert e^{A_{\gamma'}}\le A_\gamma$, and a polymer is
incompatible with itself, so it requires $\lvert z_\square\rvert\le A e^{-A}
\le\frac1e$.
\end{proof}

Part (i) concerns the posterior on single fine links and leaves block
methods open; part (ii) concerns the unresummed expansion and leaves
resummed and multiscale expansions open. What the cube bound on every torus
needs is a statement about the scores of the interior products under the
posterior, and the following condition is enough.

\begin{proposition}[a sufficient covariance bound]\label{prop:bppathsuff}
In Corollary~\textup{\ref{cor:bpuptuning}} let the $c_j$ be straight-path
maps, so that $\mu^{(0)}_{k,L}$ is the law of the block variables of the
straight-path map with blocks of side $b=2^k$, $k\ge2$, and let $\pi_V$,
$a^X_e$, $K_b$ and $h_{b-2}$ be as in Theorem~\textup{\ref{thm:bppathmixed}}
for $\mu_{k,L}$, with $\eta_{b-2}<1$ and $h_{b-2}<1$. Suppose that
\[
\sum_{e\ne j}\sup_{V,X,Y}\bigl\lvert\Cov_{\pi_V}\bigl(a^X_e,a^Y_j\bigr)\bigr
\rvert\le\frac{1-h_{b-2}}3
\]
for all $L\in\mathcal L_k$ and all coarse links $j$. Then
$\mathrm{BP}(n_0,\frac12)$ holds for $\mu^{(0)}_{k,L}$ for every $n_0\ge2$
and every $L\in\mathcal L_k$ with $L_0\ge2n_0+4$. This holds in particular
if $\beta_k=O(k)$ and there are $A<\infty$ and $p>4$ with $\lvert\Cov_{\pi_V}
(a^X_e,a^Y_j)\rvert\le AK_b^2(1+\lvert\Delta\rvert_\infty)^{-p}$ for all
$L$, $V$, unit $X,Y$ and $e\ne j$, once $k$ is so large that
$AK_b^2S_p\le(1-h_{b-2})/3$ with $S_p=3+320(1+1/(p-4))$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:bppathmixed} and Lemma~\ref{lem:bpcoarsehess} the column
sums of the coefficients are at most $\frac13$, and
Corollary~\ref{cor:bppathcolumn} applies. For the second statement, three
links share the base point of $j$, and at distance $r\ge1$ in $\lvert\cdot
\rvert_\infty$ there are $4((2r+1)^4-(2r-1)^4)=4(64r^3+16r)\le320r^3$ links,
so the sum is at most $AK_b^2(3+320\sum_{r\ge1}r^{3-p})\le AK_b^2S_p$; and
$K_b$, $h_{b-2}\to0$ by Theorem~\ref{thm:bppathdensity}.
\end{proof}

The hypothesis is a decay of correlations under the posterior for the
scores of distinct interior products, uniform in the torus and the coarse
data. Proposition~\ref{prop:bphidden}(ii) shows that it is a genuine
collective input: its measure $\varrho_L$ is also a mixture of product laws
with small scores and small single-link curvature, and there the sum of
the mixed derivatives grows with the volume.

\begin{remark}[what is proved by smoothing along the paths]
\label{rem:bppaths}
Proved: convolution with a one-link $\SU(2)$ Wilson density contracts every
nontrivial representation by at most $2B/(2B+3)$
(Lemma~\ref{lem:bppathmodes}); a product of $m$ independent one-link
variables has a density within $48(1+B)^2(2B/(2B+3))^{m-2}$ of $1$ with
its first two derivatives (Theorem~\ref{thm:bppathproduct}); the
single-link conditional densities of the law of the block variables of the
straight-path map obey these bounds, the single-link curvature of the
induced action and the difference between force variance and mean
curvature in the fibre law tend to zero along every tuning with $\beta_k=
O(k)$, uniformly in the torus and the coarse data
(Theorem~\ref{thm:bppathdensity}, Corollary~\ref{cor:bppathcancel}); the
law of the block variables is a mixture of product laws over the links off
the path interiors, and its mixed derivatives are posterior covariances of
the scores of the interior products, each at most $K_b^2$
(Lemma~\ref{lem:bppathint}, Theorem~\ref{thm:bppathmixed}); a column sum at
most $\frac13$ gives $\mathrm{BP}(n,\frac12)$ for every $n$ with no
condition on the tails (Corollary~\ref{cor:bppathcolumn}); for $k\ge12$
and $\beta_k\le k+2$ the law of the block variables satisfies
$\mathrm{BP}(n,\frac12)$ on every coarse torus of side at most $e^{2^k/(17k)}$
(Corollary~\ref{cor:bppathfourk}); Dobrushin's condition for the posterior
on single fine links fails for $b\ge256$, $\beta_W\ge\frac83$, and the
Koteck\'y--Preiss condition for the unresummed cube surface fails for
$\beta_W\ge6$ (Proposition~\ref{prop:bppathobst}); a bound on the sums of
the posterior covariances uniform in the torus gives (H1) with $\varpi_0=
\frac12$ for every $n_0$ (Proposition~\ref{prop:bppathsuff}).

Not proved: that bound for any $k$ outside the strong-coupling range, and
hence (H1) along the tuning; the split inequality (H2) along the tuning.
Neither $\mathrm{BP}$ along the tuning nor the mass gap is proved here.
\end{remark}

\subsection{The row sums of the Gaussian model}\label{ssec:bprowsum}

This subsection determines the order of the row sums $\gamma_b$ of the
effective quadratic form of the Gaussian model of
Sec.~\ref{ssec:bpfibre}. The Bloch symbol of $\Gamma$ is written in closed
form through the sums of the lattice Green function along the paths, and
its derivatives are controlled at the scale $b^{-1/2}$ of the coarse
momenta, where the two bounds $1/b$ and $\lvert\kappa\rvert^2$ on the symbol
meet.
The result is that $\gamma_b$ is of order $(\log b)/b$: condition (G)
fails by a logarithm, and the Gaussian form of (FC) holds along every
tuning with $\beta_k(\log b_k)/b_k\to0$, in particular along the
logarithmic tuning. The same numbers are the covariances of the scores in
every representation of the coarse density as a mixture of products over
the coarse links (Remark~\ref{rem:bprowposterior}).

Throughout, $b\ge3$, $\lvert\kappa\rvert$ is the Euclidean norm of
$\kappa\in\R^4$, and for $p,\kappa\in\R^4$, $q\in\R$,
\[
\begin{split}
\epsilon(p)&=\sum_\rho4\sin^2\frac{p_\rho}2,\qquad\sigma_\rho(\kappa)=
e^{i\kappa_\rho}-1,\\
F_b(q)&=\Bigl\lvert\sum_{t=0}^{b-1}e^{iqt}\Bigr\rvert^2=\sum_{\lvert r
\rvert<b}(b-\lvert r\rvert)e^{iqr}.
\end{split}
\]
Let $Z_b$ be the set of $n\in\Z^4$ with $-\lfloor(b-1)/2\rfloor\le n_\rho
\le\lfloor b/2\rfloor$ for every $\rho$, a set of representatives of
$(\Z/b\Z)^4$ with $\lvert n_\rho\rvert\le b/2$. For $\kappa\notin2\pi\Z^4$
and a direction $\mu$ put
\[
\mathcal G_\mu(\kappa)=\frac1{b^4}\sum_{n\in Z_b}\frac{F_b(p_\mu)}{\epsilon(p)},
\qquad p=\frac{\kappa+2\pi n}b .
\]
No $p$ lies in $2\pi\Z^4$, since $\kappa+2\pi n\in2\pi b\Z^4$ would put
$\kappa$ in $2\pi\Z^4$; so $\mathcal G_\mu$ is a finite sum of nonnegative
real-analytic functions on $\R^4\setminus2\pi\Z^4$, and it is
$2\pi\Z^4$-periodic, because each summand depends only on $p$ modulo
$2\pi\Z^4$, that is on $n$ modulo $b$. Lemma~\ref{lem:bprowline}(i) and the
periodicity give $\mathcal G_\mu>0$. Put
\[
r_\mu=\frac1{\mathcal G_\mu},\qquad\mathcal T=\sum_\rho r_\rho\lvert
\sigma_\rho\rvert^2,\qquad\omega(\kappa)=\min\Bigl(\frac1b,\lvert\kappa
\rvert^2\Bigr).
\]
In the proofs, $C$ denotes constants that depend only on the order of the
derivatives involved and may change from line to line, and two elementary
facts are used: for $\lvert x\rvert\le\pi$,
\begin{equation}\label{eq:bprowsin}
\frac4{\pi^2}x^2\le4\sin^2\frac x2\le x^2 ;
\end{equation}
and for $\kappa\in[-\pi,\pi]^4$, $n\in Z_b$ and $p=(\kappa+2\pi n)/b$, the
distance $\delta_\rho$ of $p_\rho$ to $2\pi\Z$ satisfies
\begin{equation}\label{eq:bprowdist}
\delta_\rho\ge\frac{\pi\lvert n_\rho\rvert}b ,
\end{equation}
since $\lvert\kappa_\rho+2\pi n_\rho\rvert\ge\pi\lvert n_\rho\rvert$ and
$\lvert p_\rho\rvert\le\pi+\pi/b$, and when $\lvert p_\rho\rvert>\pi$,
$\delta_\rho=2\pi-\lvert p_\rho\rvert\ge\pi/2\ge\pi\lvert n_\rho\rvert/b$.

\begin{lemma}[the line sums]\label{lem:bprowline}
For $\kappa\in[-\pi,\pi]^4\setminus\{0\}$ and every direction $\mu$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the two bounds $\mathcal G_\mu(\kappa)\ge4/(\pi^2\lvert\kappa\rvert^2)$
and $\mathcal G_\mu(\kappa)\ge4b/(7\pi^4)$ hold, and hence $\mathcal G_\mu(
\kappa)\ge4/(7\pi^4\omega(\kappa))$;
\item $\mathcal G_\mu(\kappa)\le\pi^2/(4\lvert\kappa\rvert^2)+15b\le18/\omega(
\kappa)$;
\item for every multi-index $\alpha$, $\lvert\partial^\alpha\mathcal G_\mu(
\kappa)\rvert\le C\omega(\kappa)^{-1}\lvert\kappa\rvert^{-\lvert\alpha
\rvert}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $n=0$, $F_b(\kappa_\mu/b)=\sin^2(\kappa_\mu/2)/\sin^2(\kappa_\mu/2b)
\ge4b^2/\pi^2$ by \eqref{eq:bprowsin}, and $F_b(0)=b^2$; and $\epsilon(\kappa
/b)\le\lvert\kappa\rvert^2/b^2$. This gives the first bound. For the second
keep the terms with $n_\mu=0$, for which $F_b(p_\mu)\ge4b^2/\pi^2$ as before
and, by \eqref{eq:bprowsin}, $\epsilon(p)\le\lvert p\rvert^2\le\pi^2b^{-2}
(1+\sum_{\rho\ne\mu}(1+2\lvert n_\rho\rvert)^2)$. For $1\le t\le\lfloor
(b-1)/2\rfloor$ the vectors $n$ with $n_\mu=0$ and $\max_{\rho\ne\mu}\lvert
n_\rho\rvert=t$ lie in $Z_b$, there are $(2t+1)^3-(2t-1)^3\ge24t^2$ of them,
and each has $1+\sum_{\rho\ne\mu}(1+2\lvert n_\rho\rvert)^2\le1+27t^2\le28t^2$.
So these terms of $\sum1/\epsilon(p)$ add up to at least $\frac{b^2}{\pi^2}
\frac67\lfloor\frac{b-1}2\rfloor\ge\frac{b^3}{7\pi^2}$, as $\lfloor(b-1)/2
\rfloor\ge b/6$ for $b\ge3$, and $\mathcal G_\mu\ge b^{-4}\frac{4b^2}{\pi^2}
\frac{b^3}{7\pi^2}$.

(ii) For $n=0$, $F_b\le b^2$ and $\epsilon(\kappa/b)\ge4\lvert\kappa\rvert^2/(
\pi^2b^2)$ by \eqref{eq:bprowsin}, which gives $\pi^2/(4\lvert\kappa
\rvert^2)$. For $n\ne0$, \eqref{eq:bprowsin} and \eqref{eq:bprowdist} give
$\epsilon(p)\ge\frac4{\pi^2}\sum_\rho\delta_\rho^2\ge4\lvert n\rvert^2/b^2$,
and $F_b(p_\mu)\le b^2$, while for $n_\mu\ne0$, $F_b(p_\mu)=\sin^2(\kappa_\mu
/2)/\sin^2(p_\mu/2)\le\pi^2/\delta_\mu^2\le b^2/n_\mu^2$. With $m(n)=\min(1,
n_\mu^{-2})$ the term of $n$ is at most $m(n)/(4\lvert n\rvert^2)$. The
vectors of $Z_b$ with $n_\mu=0$ and $\max_\rho\lvert n_\rho\rvert=t\ge1$ are
at most $24t^2+2\le26t^2$, so these vectors contribute at most $26\cdot
\frac b2=13b$ to $\sum_{n\ne0}\lvert n\rvert^{-2}$, and
\[
\begin{aligned}
\sum_{n\in Z_b\setminus\{0\}}\frac{m(n)}{\lvert n\rvert^2}&\le13b+\sum_{n_\mu
\ne0}\frac1{n_\mu^2}\Bigl(\frac1{n_\mu^2}+13b\Bigr)\\
&\le13b\Bigl(1+\frac{\pi^2}3\Bigr)+\frac{\pi^4}{45}\le60b .
\end{aligned}
\]
So the terms with $n\ne0$ add up to at most $15b$, and $\pi^2/4+15\le18$.

(iii) Since $\partial_\kappa=b^{-1}\partial_p$, the Leibniz rule writes
$\partial^\alpha$ of the term of $n$ as a sum of at most $2^{\lvert\alpha
\rvert}$ products $b^{-j}F_b^{(j)}(p_\mu)\cdot b^{-\lvert\alpha'\rvert}(
\partial^{\alpha'}\epsilon^{-1})(p)$ with $j+\lvert\alpha'\rvert=\lvert
\alpha\rvert$. Let $\delta(q)$ be the distance of $q\in\R$ to $2\pi\Z$ and
$\delta(p)$ that of $p\in\R^4$ to $2\pi\Z^4$. First, $\lvert F_b^{(j)}(q)\rvert
\le Cb^j\min(b^2,\delta(q)^{-2})$: the Fej\'er sum gives $\lvert F_b^{(j)}
\rvert\le\sum_{\lvert r\rvert<b}(b-\lvert r\rvert)\lvert r\rvert^j\le b^{j+2}$;
for $0<\lvert q\rvert\le\pi$, $F_b(q)=(1-\cos bq)h(q)$ with $h(q)=1/(1-\cos
q)$, and $h-2/q^2$ is analytic on $\lvert q\rvert<2\pi$, so $\lvert h^{(i)}(q)
\rvert\le C\lvert q\rvert^{-2-i}$ and $\lvert F_b^{(j)}(q)\rvert\le C\sum_{i
\le j}b^i\lvert q\rvert^{-2-j+i}\le Cb^j\lvert q\rvert^{-2}$ for $\lvert q
\rvert\ge1/b$; the general case follows by periodicity. Second, $\lvert
\partial^{\alpha'}\epsilon^{-1}(p)\rvert\le C\delta(p)^{-2-\lvert\alpha'
\rvert}$: by periodicity let $p\in[-\pi,\pi]^4$, so that $\lvert p\rvert=
\delta(p)$; then $\epsilon(p)\ge4\lvert p\rvert^2/\pi^2$, $\lvert\partial_\rho
\epsilon\rvert=2\lvert\sin p_\rho\rvert\le2\lvert p\rvert$ and the derivatives
of order $i\ge2$ are at most $2\le C\lvert p\rvert^{2-i}$, and
$\partial^{\alpha'}(1/\epsilon)$ is a sum of terms $\epsilon^{-1-m}\prod_{i=1
}^m\partial^{\alpha_i}\epsilon$ with $\sum_i\alpha_i=\alpha'$. For $n=0$,
$\delta(p)=\lvert\kappa\rvert/b$, and a product is at most $Cb^2\cdot b^{
-\lvert\alpha'\rvert}(b/\lvert\kappa\rvert)^{2+\lvert\alpha'\rvert}\le
Cb^4\lvert\kappa\rvert^{-2-\lvert\alpha\rvert}$, as $\lvert\kappa\rvert\le2
\pi$. For $n\ne0$, \eqref{eq:bprowdist} gives $\delta(p)\ge\pi\lvert n\rvert/
b$ and $\delta(p_\mu)\ge\pi\lvert n_\mu\rvert/b$, so a product is at most
$Cb^2m(n)\cdot b^2\lvert n\rvert^{-2}$, and by (ii) these add up, over
$n\ne0$, to at most $Cb^5$. With the factor $b^{-4}$ of $\mathcal G_\mu$, $\lvert\partial^\alpha\mathcal G_\mu\rvert\le C(\lvert\kappa
\rvert^{-2}+b)\lvert\kappa\rvert^{-\lvert\alpha\rvert}\le2C\omega^{-1}\lvert
\kappa\rvert^{-\lvert\alpha\rvert}$.
\end{proof}

\begin{lemma}[the symbol]\label{lem:bprowsymbol}
For $\kappa\in\R^4\setminus2\pi\Z^4$ the matrix $\hat\Gamma(\kappa)$ of the
proof of Proposition~\textup{\ref{prop:bpfibbloch}} is
\[
\hat\Gamma(\kappa)_{\mu\nu}=r_\mu\delta_{\mu\nu}-\frac{r_\mu r_\nu\,\sigma_\mu
\bar\sigma_\nu}{\mathcal T},
\]
with $r_\rho$, $\sigma_\rho$ and $\mathcal T$ taken at $\kappa$, and $\hat
\Gamma(0)=0$.
\end{lemma}

\begin{proof}
Both sides are continuous on $\R^4\setminus2\pi\Z^4$: the left side by
Proposition~\ref{prop:bpfibbloch}, the right side because $\mathcal G_\rho>0$
and $\mathcal T\ge\min_\rho r_\rho\,\epsilon(\kappa)>0$. The points of
$(2\pi/L)\Z^4$, $L\ge3$, are dense, so it suffices to fix $L\ge3$ and
$\kappa\in(2\pi/L)\Z^4\setminus2\pi\Z^4$ and to show that the right side is
the matrix $\hat g(\kappa)$ of that proof.

For $A\in\C^{E'}$ let $\mathsf SA\in\C^E$ be its sums along the paths. By the
proof of Proposition~\ref{prop:bpfibgauss}(iii), $\ip v{\Gamma v}=\min\{
\lvert dA\rvert^2:\mathsf SA=v\}$ for real $v$, and, splitting real and
imaginary parts, also for complex $v$ with the Hermitian forms. For $f\in
\C^4$ let $v_{(y,\nu)}=e^{i\kappa\cdot y}f_\nu$; then $\ip v{\Gamma v}=L^4f^*
\hat g(\kappa)f$ by the action of $\Gamma$ on $\mathcal H_\kappa$ in that
proof. The maps $d$ and $\mathsf S$ commute with the translations by $b\Z^4$
and preserve the orthogonal decomposition into the spaces $\mathcal
H_{\kappa'}$; the constraint concerns only the component of $A$ in $\mathcal
H_\kappa$, so the minimum is the minimum over $A$ in $\mathcal H_\kappa$ of
the links.

Write a form as $(A_\rho)_\rho$, $A_\rho(x)=A_{(x,\rho)}$, and $\partial_\rho
\phi(x)=\phi(x+e_\rho)-\phi(x)$, with adjoint $\partial_\rho^*$. Then $(dA)_p
=\partial_\mu A_\nu(x)-\partial_\nu A_\mu(x)$ for the plaquette $p$ at $x$ in
the plane $\mu<\nu$, and $d^{\rm T}A=\sum_\rho\partial_\rho^*A_\rho$. The
differences commute, so $\ip{\partial_\mu^*A_\mu}{\partial_\nu^*A_\nu}=\ip{
\partial_\nu A_\mu}{\partial_\mu A_\nu}$ and $\lVert\partial^*_\rho A_\rho
\rVert=\lVert\partial_\rho A_\rho\rVert$, and the cross terms cancel in
\begin{equation}\label{eq:bprowweitz}
\lvert dA\rvert^2+\lvert d^{\rm T}A\rvert^2=\sum_{\mu,\nu}\lVert\partial_\mu
A_\nu\rVert^2=\sum_\nu\ip{A_\nu}{\Delta A_\nu},
\end{equation}
where $\Delta=\sum_\mu\partial_\mu^*\partial_\mu$.
The space $\mathcal H_\kappa$ of the sites of $\Lambda_{bL}$ has dimension
$b^4$ and is spanned by the plane waves $e_n(x)=e^{ip\cdot x}$, $p=(\kappa+
2\pi n)/b$, $n\in Z_b$: they satisfy $e_n(x+bz)=e^{i\kappa\cdot z}e_n(x)$, are
periodic on $\Lambda_{bL}$ because $L\kappa\in2\pi\Z^4$, and are orthogonal,
their $p$ being distinct modulo $2\pi\Z^4$; and $\Delta e_n=\epsilon(p)e_n$
with $\epsilon(p)>0$. The same holds for each component $A_\rho$ of a form
in $\mathcal H_\kappa$, the link $(x,\rho)$ being identified with $x$.

If $A\in\mathcal H_\kappa$ and $\mathsf SA=v$, let $\phi\in\mathcal
H_\kappa$ solve $\Delta\phi=-d^{\rm T}A$, so that $A'=A+d\phi$ has $d^{\rm T}A'
=0$ and $dA'=dA$; as $\phi(by)=e^{i\kappa\cdot y}\phi(0)$ and $\pi(y,\nu)$
runs from $by$ to $b(y+e_\nu)$, $\mathsf SA'_{(y,\nu)}=e^{i\kappa\cdot y}(f_\nu
+\phi(0)\sigma_\nu(\kappa))$. Conversely, if $A'\in\mathcal H_\kappa$ has
$\mathsf SA'_{(y,\nu)}=e^{i\kappa\cdot y}(f_\nu+t\sigma_\nu)$, $t\in\C$, then
$A'-d\phi'$, with $\phi'$ equal to $te^{i\kappa\cdot y}$ at $by$ and to $0$
at the other sites, lies in $\mathcal H_\kappa$, has the path sums $v$ and
the differential $dA'$. With \eqref{eq:bprowweitz} it follows that $L^4f^*
\hat g(\kappa)f$ is the minimum of $\sum_\nu\ip{A_\nu}{\Delta A_\nu}$ over
the $A\in\mathcal H_\kappa$ with $\mathsf SA_{(y,\nu)}=e^{i\kappa\cdot y}u_\nu$,
$u\in f+\C\sigma(\kappa)$: the forms $A'$ above attain the value $\lvert
dA\rvert^2$, and every admissible $A$ has $\sum_\nu\ip{A_\nu}{\Delta A_\nu}
\ge\lvert dA\rvert^2=\lvert d(A-d\phi')\rvert^2$.

For fixed $u$ this minimum splits over $\nu$. For $A_\nu=\sum_na_ne_n$ the
constraint is the single condition $\sum_na_nc_n=u_\nu$, $c_n=\sum_{t=0}^{b-1}
e^{ip_\nu t}$, the sum along $\pi(0,\nu)$, the others following by
quasi-periodicity, and $\ip{A_\nu}{\Delta A_\nu}=(bL)^4\sum_n\lvert a_n\rvert^2
\epsilon(p)$. Since $\lvert c_n\rvert^2=F_b(p_\nu)$, the Cauchy--Schwarz
inequality gives the minimum
\[
\frac{(bL)^4\lvert u_\nu\rvert^2}{\sum_n\lvert c_n\rvert^2/\epsilon(p)}=L^4
r_\nu\lvert u_\nu\rvert^2 .
\]
With $R=\mathrm{diag}(r_\nu)$,
the minimum over $t\in\C$ of $(f+t\sigma)^*R(f+t\sigma)$ is $f^*Rf-\lvert
\sigma^*Rf\rvert^2/\sigma^*R\sigma$, and $\sigma^*R\sigma=\mathcal T$. The matrix
$\hat g(\kappa)$ is Hermitian, because $\Gamma$ is real and symmetric, and so
is the matrix of the statement; their quadratic forms agree, so they are
equal. Finally, a form $v$ that is constant on the coarse links of each
direction has $\Gamma v=0$, since $A$ equal to $v_{(0,\nu)}/b$ on every fine
link of direction $\nu$ has these path sums and $dA=0$; so $\hat\Gamma(0)=0$.
\end{proof}

\begin{lemma}[the derivatives of the symbol]\label{lem:bprowderiv}
For $\kappa\in[-\pi,\pi]^4\setminus\{0\}$, all $\mu,\nu$ and every
multi-index $\alpha$ with $\lvert\alpha\rvert\le3$,
\[
\bigl\lvert\partial^\alpha\hat\Gamma(\kappa)_{\mu\nu}\bigr\rvert\le C\,
\omega(\kappa)\,\lvert\kappa\rvert^{-\lvert\alpha\rvert}
\]
with an absolute constant $C$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:bprowline}(i),(ii) gives
\[
\frac\omega{18}\le r_\mu\le\frac{7\pi^4\omega}4 .
\]
The derivative $\partial^\alpha(1/\mathcal G_\mu)$ is a sum of terms
\[
\mathcal G_\mu^{-1-m}\prod_{i=1}^m\partial^{\alpha_i}\mathcal G_\mu ,
\]
so Lemma~\ref{lem:bprowline}(iii) gives $\lvert\partial^\alpha r_\mu\rvert\le
C\omega\lvert\kappa\rvert^{-\lvert\alpha\rvert}$. Since
$\lvert\sigma_\rho\rvert\le\lvert\kappa_\rho\rvert$, $\lvert\sigma_\rho
\rvert^2=2-2\cos\kappa_\rho$ and $\lvert\kappa\rvert\le2\pi$,
\[
\lvert\partial^\alpha\sigma_\rho\rvert\le C\lvert\kappa\rvert^{1-\lvert\alpha
\rvert},\qquad\lvert\partial^\alpha\lvert\sigma_\rho\rvert^2\rvert\le C\lvert
\kappa\rvert^{2-\lvert\alpha\rvert}.
\]
Hence
\begin{gather*}
\lvert\partial^\alpha(r_\mu r_\nu\sigma_\mu\bar\sigma_\nu)\rvert\le C\omega^2
\lvert\kappa\rvert^{2-\lvert\alpha\rvert},\\
\lvert\partial^\alpha\mathcal T\rvert\le C\omega\lvert\kappa\rvert^{2-\lvert
\alpha\rvert},
\end{gather*}
while $\mathcal T\ge\frac\omega{18}\epsilon(
\kappa)\ge\frac{2\omega}{9\pi^2}\lvert\kappa\rvert^2$ by \eqref{eq:bprowsin};
so $\lvert\partial^\alpha\mathcal T^{-1}\rvert\le C(\omega\lvert\kappa\rvert^2
)^{-1}\lvert\kappa\rvert^{-\lvert\alpha\rvert}$, and the Leibniz rule applied
to Lemma~\ref{lem:bprowsymbol} gives the claim.
\end{proof}

\begin{theorem}[the order of the row sums]\label{thm:bprowgauss}
There is an absolute constant $C$ such that for every $b\ge3$ and all
directions $\mu\ne\nu$
\[
\frac{\log(1+60b)}{15\pi b}\le\sum_{w\in\Z^4}\bigl\lvert\Gamma^\infty_b(w)_{
\mu\nu}\bigr\rvert\le\gamma_b\le\frac{C(1+\log b)}b .
\]
In particular $b\gamma_b\to\infty$, so that \textup{(G)} fails, and
$\gamma_b\log b\to0$.
\end{theorem}

\begin{proof}
The middle inequality holds because $(w,\nu)\ne(0,\mu)$.

\emph{Upper bound.} Fix $\mu,\nu$, not necessarily distinct, and let $f(w)=
\Gamma^\infty_b(w)_{\mu\nu}$, the Fourier coefficients of $\hat\Gamma_{\mu\nu}$:
$\hat\Gamma(\kappa)=\sum_w\Gamma^\infty_b(w)e^{i\kappa\cdot w}$. By
Lemmas~\ref{lem:bprowsymbol} and~\ref{lem:bprowderiv}, $\hat\Gamma_{\mu\nu}$ is
smooth on $\R^4\setminus2\pi\Z^4$ with $\lvert\partial^\alpha\hat\Gamma_{\mu
\nu}\rvert\le C\lvert\kappa\rvert^{2-\lvert\alpha\rvert}$ near $0$ for
$\lvert\alpha\rvert\le3$. For a direction $\rho$ and $j\le3$ the function
$\partial_\rho^j\hat\Gamma_{\mu\nu}$ is square integrable on $[-\pi,\pi]^4$, and
its Fourier coefficients are $(iw_\rho)^jf(w)$: integrate by parts on the
cube minus a ball of radius $t$ about $0$; the faces cancel by periodicity,
and the terms on the sphere are $O(t^{3+2-(j-1)})\to0$. By the Parseval
identity and $\lvert w\rvert^4\le4\sum_\rho w_\rho^4$, $\lvert w\rvert^6\le16
\sum_\rho w_\rho^6$, the sums $A_0=\sum_w\lvert f\rvert^2$, $A_4=\sum_w\lvert
w\rvert^4\lvert f\rvert^2$ and $A_6=\sum_w\lvert w\rvert^6\lvert f\rvert^2$
satisfy $A_0\le C\sup\omega^2\le C/b^2$ and
\[
A_4\le C\!\int\!\frac{\omega^2}{\lvert\kappa\rvert^4}\,d\kappa\le\frac{C(1+
\log b)}{b^2},\qquad A_6\le C\!\int\!\frac{\omega^2}{\lvert\kappa\rvert^6}\,
d\kappa\le\frac Cb ,
\]
the integrals over $[-\pi,\pi]^4$, split at $\lvert\kappa\rvert=b^{-1/2}$ with
$\omega\le\lvert\kappa\rvert^2$ inside and $\omega\le1/b$ outside: the first
is at most $\frac{\pi^2}{2b^2}+\frac{2\pi^2}{b^2}\log(2\pi b^{1/2})$ and the
second at most $\frac{\pi^2}b+\frac{\pi^2}b$. Let $J$ be the least integer
with $2^J\ge b^{1/2}$. The shell $S_j$ of the $w$ with $2^j\le\lvert w\rvert<
2^{j+1}$ has at most $2^{4j+8}$ points, so by the Cauchy--Schwarz inequality
$\sum_{S_j}\lvert f\rvert\le2^{2j+4}(\sum_{S_j}\lvert f\rvert^2)^{1/2}\le16(
\sum_{S_j}\lvert w\rvert^4\lvert f\rvert^2)^{1/2}$, and once more
\[
\sum_{1\le\lvert w\rvert<2^J}\lvert f(w)\rvert\le16\sqrt{JA_4}\le\frac{C(1+\log
b)}b .
\]
Further $\sum_{\lvert w\rvert\ge2^J}\lvert w\rvert^{-6}\le\sum_{j\ge J}2^{8-2j}
\le2^{10}b^{-1}$, so $\sum_{\lvert w\rvert\ge2^J}\lvert f\rvert\le(2^{10}A_6/b
)^{1/2}\le C/b$, and $\lvert f(0)\rvert\le A_0^{1/2}$. Summing over $\nu$
gives the bound on $\gamma_b$.

\emph{Lower bound.} Let $\mu\ne\nu$, $f(w)=\Gamma^\infty_b(w)_{\mu\nu}$, and
let $k(w_\mu,w_\nu)$ be the sum of $f$ over the other two coordinates; as
$f$ is summable, $k$ is summable on $\Z^2$ with
$\sum_{w_\mu,w_\nu}k\,e^{i(\kappa_\mu w_\mu+\kappa_\nu w_\nu)}=\hat\Gamma_{\mu\nu}(
\kappa_\mu e_\mu+\kappa_\nu e_\nu)$. On the plane $\kappa=\kappa_\mu e_\mu+
\kappa_\nu e_\nu$, Lemma~\ref{lem:bprowsymbol} gives, with $r_\mu,r_\nu$ at
$\kappa$,
\[
\hat\Gamma_{\mu\nu}(\kappa)=-\frac{4r_\mu r_\nu e^{i(\kappa_\mu-\kappa_\nu)/2}
\sin\frac{\kappa_\mu}2\sin\frac{\kappa_\nu}2}{\mathcal T},
\]
where $\mathcal T=4r_\mu\sin^2\frac{\kappa_\mu}2+4r_\nu\sin^2\frac{\kappa_\nu}
2$.
Let $\chi(t)=1$ for $t\ge1$ and $-1$ for $t\le0$, $\chi'(t)=\chi(t+1)$, and
$h_N(w)=\chi(w_\mu)\chi'(w_\nu)$ for $-N\le w_\mu\le N+1$, $-N-1\le w_\nu\le N$
and $h_N(w)=0$ otherwise. For half-integers $u$,
$\sum_{\lvert u\rvert\le N+1/2}\operatorname{sgn}(u)e^{-i\theta u}=-2i\sum_{l=0}^N
\sin((l+\frac12)\theta)=-i(1-\cos((N+1)\theta))/\sin\frac\theta2$, and with
$u=w_\mu-\frac12$ and $u=w_\nu+\frac12$,
\[
\begin{aligned}
\sum_wf(w)h_N(w)={}&\frac1{4\pi^2}\int_{[-\pi,\pi]^2}\frac{4r_\mu r_\nu}{
\mathcal T}\bigl(1-\cos(N+1)\kappa_\mu\bigr)\\
&\times\bigl(1-\cos(N+1)\kappa_\nu\bigr)\,d\kappa_\mu d\kappa_\nu .
\end{aligned}
\]
The function $4r_\mu r_\nu/\mathcal T$ is positive. By \eqref{eq:bprowsin},
\[
\mathcal T\ge\frac4{\pi^2}\min(r_\mu,r_\nu)\lvert\kappa\rvert^2 ,
\]
so
\[
\frac{4r_\mu r_\nu}{\mathcal T}\le\frac{\pi^2\max(r_\mu,r_\nu)}{\lvert\kappa
\rvert^2}\le\frac{C\omega}{\lvert\kappa\rvert^2}\le C ,
\]
so it is integrable. As $N\to\infty$ the left side tends to $\sum_wf(w)h(w)$,
$h=\lim h_N$, by dominated convergence, and the right side to the integral
of $4r_\mu r_\nu/\mathcal T$, by the Riemann--Lebesgue lemma applied to the
four products of cosines. Now $\lvert h\rvert\le1$, $\mathcal T\le\max(
r_\mu,r_\nu)\lvert\kappa\rvert^2$ by \eqref{eq:bprowsin}, and
Lemma~\ref{lem:bprowline}(ii) gives
\[
\min(r_\mu,r_\nu)\ge\bigl(\pi^2/(4\lvert\kappa\rvert^2)+15b\bigr)^{-1};
\]
hence
\[
\sum_w\lvert f(w)\rvert\ge\frac1{4\pi^2}\int_{\lvert\kappa\rvert\le\pi}\frac{4
\,d\kappa_\mu d\kappa_\nu}{\pi^2/4+15b\lvert\kappa\rvert^2}=\frac{\log(1+60b)}{
15\pi b}.
\]
Finally $b\gamma_b\ge\log(1+60b)/(15\pi)\to\infty$ and $\gamma_b\log b\le C(1+
\log b)\log b/b\to0$.
\end{proof}

In the lower bound the logarithm is the integral of $\lvert\kappa
\rvert^{-2}$ over the coarse momenta with $b^{-1/2}\le\lvert\kappa\rvert\le
\pi$ in the plane of two directions, where the entries of the symbol between
these directions are of size $1/b$ and depend on the direction of $\kappa$
through the projection onto the coarse gradient; the sign function $h$ of
the proof pairs with the kernel as the integral of a positive function,
with no cancellation.

\begin{corollary}[the Gaussian form of (FC) along the tuning]
\label{cor:bprowFC}
In the Gaussian model with blocks of side $b$ and coupling $\beta$, let
$J^{\rm G}_{ee'}=\beta\lvert\Gamma_{ee'}\rvert$ as in
Corollary~\textup{\ref{cor:bpfibgauss}}, and let $C$ be the constant of
Theorem~\textup{\ref{thm:bprowgauss}}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $L\ge3$ and every coarse link $j$, $\frac{D^2}4\sum_{e\ne j}
J^{\rm G}_{ej}\le\frac{D^2}4\beta C(1+\log b)/b$, and the inequalities of
\textup{(FC)} for $J^{\rm G}$ hold with $c=\frac1{17}$ and $R=1$ on every
torus as soon as $17D^2\beta C(1+\log b)\le4b$.
\item For every coarse link $j$,
\[
\sup_{L\ge3}\frac{D^2}4\sum_{e\ne j}J^{\rm G}_{ej}\ge\frac{D^2\beta\log(1+
60b)}{60\pi b};
\]
so the first inequality of \textup{(FC)} for $J^{\rm G}$ with some $c<1$ on
all tori implies $\beta\log(1+60b)<60\pi b/D^2$.
\item Along every sequence $b=2^k$, $\beta_k$ with $k\beta_k2^{-k}\to0$, in
particular along $\beta_k=2+\frac{11}{3\pi^2}k\log2$, the inequalities of
\textup{(FC)} for $J^{\rm G}$ hold with $c=\frac1{17}$ and $R=1$ for all
large $k$, uniformly in $L_0$, and the column sums tend to zero.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Proposition~\ref{prop:bpfibbloch} and Theorem~\ref{thm:bprowgauss} bound
the column sums, as in Corollary~\ref{cor:bpfibgauss}; the tails are at
most the column sums, and $(1-\frac1{17})/16=\frac1{17}$. (ii) Let $j=(y,
\mu)$ and $\nu\ne\mu$. For $\lvert w\rvert_\infty<L/2$, $\Gamma_{j,(y+w,\nu)}=\sum_z
\Gamma^\infty_b(w+Lz)_{\mu\nu}$ differs from $\Gamma^\infty_b(w)_{\mu\nu}$ by
at most $\sum_{\lvert w'\rvert_\infty\ge L/2}\lvert\Gamma^\infty_b(w')\rvert$,
which tends to zero as $L\to\infty$, and distinct $w$ give distinct links.
So $\liminf_L\sum_{e\ne j}\lvert\Gamma_{je}\rvert\ge\sum_{w\in W}\lvert
\Gamma^\infty_b(w)_{\mu\nu}\rvert$ for every finite $W\subset\Z^4$, and
Theorem~\ref{thm:bprowgauss} applies. (iii) follows from (i), with $\log b=
k\log2$.
\end{proof}

So the Gaussian model, for which Sec.~\ref{ssec:bpfibre} reduced (FC) to a
bound on $\gamma_b$, meets (FC) along the tuning without (G): the logarithm
lost against (G) is
absorbed by the factor $2^{-k}$. By Corollary~\ref{cor:bprowFC}(i),(ii),
(FC) fails in the model only if $\beta_k$ exceeds an absolute multiple of
$2^k/k$, and it fails on large tori once $\beta_k\log(1+60\cdot2^k)\ge60\pi
2^k/D^2$. The model is not a lattice gauge
measure, and Corollary~\ref{cor:bprowFC} gives (H1) for none.

\begin{remark}[the scores of the paths]\label{rem:bprowposterior}
Let a coarse density be written as $\mathsf D(v)=\int\zeta(dW)\prod_ep_e(v_e
\mid W)$, a mixture over variables $W$ of products of positive smooth
densities of the single coarse links, as in Sec.~\ref{ssec:bppaths}, and
let $\pi_v(dW)$ be proportional to $\zeta(dW)\prod_ep_e(v_e\mid W)$ and $a_e=
\partial_{v_e}\log p_e(v_e\mid W)$. Differentiation under the integral gives
$\partial_{v_e}\mathsf D=\mathsf D\,\pi_v(a_e)$ and, for $e\ne j$,
$\partial_{v_j}\partial_{v_e}\mathsf D=\mathsf D\,\pi_v(a_ea_j)$, so
\[
-\partial_{v_j}\partial_{v_e}\log\mathsf D=-\Cov_{\pi_v}(a_e,a_j):
\]
the score covariances are minus the mixed derivatives of the induced action,
whatever the representation. In the Gaussian model the induced action is
$\frac\beta2\ip v{\Gamma v}$ up to a constant, so in every such
representation the score covariances are $-\beta\Gamma_{ej}$, and their row
sums are those of Theorem~\ref{thm:bprowgauss} and
Corollary~\ref{cor:bprowFC}, of order $\beta(\log b)/b$. For $W$ the links
off the strict interiors of the paths, the interior links of a path lie in
no common plaquette and each lies in six, so for fixed $W$ the density
$e^{-S}$ is, as a function of the interior links, proportional to a product
of Gaussian densities of variance $1/(6\beta)$; $p_e(\cdot\mid W)$ is the
Gaussian density of variance $(b-2)/(6\beta)$ centred at a function of $W$,
and the variance of the path sum grows with $b$ without randomising it. For
$\SU(2)$ the interior links randomise the path product towards the Haar
measure, which bounds each score covariance by a quantity that is
super-exponentially small in $k$ along the tuning
(Sec.~\ref{ssec:bppaths}), while in the Gaussian model every row has an
entry $\beta\lvert\Gamma_{ej}\rvert\ge\beta/(7b^2)$ by
Proposition~\ref{prop:bpfibgauss}(iii),(iv). So the Gaussian model is not
the regime of the compact score covariances along the tuning. The
input that remains for $\SU(2)$ is a decay of $\Cov_{\pi_V}(a_e,a_j)$ in the
distance of $e$ and $j$, uniform in $V$ and in the torus; it is a property
of the Wilson measure of the links off the interiors of the paths at
$\beta_k$, and nothing proved here controls it.
\end{remark}

\begin{remark}[what is proved about the row sums]\label{rem:bprowsum}
Proved: the Bloch symbol of the effective quadratic form of the Gaussian
model is given in closed form by the sums of the lattice Green function
along the paths (Lemma~\ref{lem:bprowsymbol}); these line sums lie between
absolute multiples of $b+\lvert\kappa\rvert^{-2}$ and their derivatives are
bounded at the same scale (Lemma~\ref{lem:bprowline}); the derivatives of
order at most three of the symbol are bounded by $\min(1/b,\lvert\kappa
\rvert^2)\lvert\kappa\rvert^{-\lvert\alpha\rvert}$
(Lemma~\ref{lem:bprowderiv}); the row sums satisfy $\log(1+60b)/(15\pi b)\le
\gamma_b\le C(1+\log b)/b$, already for the entries between two given
directions, so that (G) fails by a logarithm and $\gamma_b=o(1/\log b)$
(Theorem~\ref{thm:bprowgauss}); the Gaussian form of (FC) holds on every
torus when $17D^2\beta C(1+\log b)\le4b$, along every tuning with $k\beta_k
2^{-k}\to0$, in particular the logarithmic one, uniformly in $L_0$, and it
fails on large tori when $\beta\log(1+60b)\ge60\pi b/D^2$
(Corollary~\ref{cor:bprowFC}); in every representation of a coarse density
as a mixture of products over the coarse links the score covariances are
minus the mixed derivatives of the induced action, so in the Gaussian model
they are $-\beta\Gamma_{ej}$, while every row of the model has an entry at
least $\beta/(7b^2)$ (Remark~\ref{rem:bprowposterior}).

Not proved: an explicit value of $C$; the pointwise decay of
$\Gamma^\infty_b(w)$ in $\lvert w\rvert$, and any control of the decay rate
$\kappa_b$ of Proposition~\ref{prop:bpfibbloch} in $b$; any comparison of
the fibre covariances or of the score covariances of $\SU(2)$ with the
Gaussian model; (FC) for $\SU(2)$ along the tuning, in the form of
Corollary~\ref{cor:bpfibH1} or in the form of Sec.~\ref{ssec:bppaths}; any
decay of the score covariances under $\pi_V$ in the distance of the coarse
links, uniform in $V$ and in the torus; (H1) along the tuning; (H1) for
$\U(1)$. Neither $\mathrm{BP}$ along the tuning nor the mass gap is proved
here.
\end{remark}

\subsection{Metrics across scales}\label{ssec:bpmetrics}

The constant $\Gamma$ of (H2) bounds the product $\prod_{i\ge j}C_{B,i}$ of
the split constants of all finer scales, so a proof of (H2) by a comparison
at each scale has to carry a metric on the fields of one scale to the next
through the reconstruction of the fine field from the coarse one, with
losses whose product over the scales stays bounded. This subsection
determines which metrics can do this when the reconstruction is linear, as
it is at Gaussian order. A site-additive metric loses a fixed factor at
every scale at which the reconstruction changes sign, and the conditional
mean of a Gaussian field given its block averages always changes sign; a
metric with a separate term for the deviation from the reconstructed field
composes with a loss independent of the number of scales once one
two-term inequality holds at every scale. Nothing in this subsection
concerns the Wilson measure itself.

Let $X_0,X_1,\dots$ be finite sets, $X_0$ the finest, and for each $k$ let
$R_k$ be a real $X_k\times X_{k+1}$ matrix, the reconstruction of a field on
$X_k$ from one on $X_{k+1}$. Put $T_0=I$ and $T_k=R_0R_1\cdots R_{k-1}$, which
maps fields on $X_k$ to fields on $X_0$. For weights $p\in[0,\infty)^{X}$ let
$d_p(x,x')=\sum_ip_i\lvert x_i-x'_i\rvert$. We say that $d_q$ on $X_{k+1}$ is
\emph{admissible} for $d_p$ on $X_k$ through $R_k$ if $d_p(R_kz,R_kz')\le
d_q(z,z')$ for all $z,z'$, and write $\lvert R\rvert$ for the matrix of the
absolute values of the entries of $R$. The minimal weights are
\[
m^{(0)}=\mathbf 1,\qquad m^{(k+1)}=\lvert R_k\rvert^{\mathsf T}m^{(k)} .
\]

\begin{lemma}[admissible site-additive metrics]\label{lem:bpweights}
Let $R$ be a real matrix and $p,q$ weight vectors.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $p\ge0$, then $d_q$ is admissible for $d_p$ through $R$ if and
only if $\lvert R\rvert^{\mathsf T}p\le q$ entrywise; so $\lvert R\rvert^{\mathsf
T}p$ is the least admissible weight vector.
\item If $p^{(0)}\ge\mathbf 1$ and $d_{p^{(k+1)}}$ is admissible for
$d_{p^{(k)}}$ through $R_k$ for every $k<K$, then $p^{(k)}\ge m^{(k)}$ for
$k\le K$; the minimal weights themselves form such a chain.
\item $\lVert T_kx\rVert_1\le\langle m^{(k)},\lvert x\rvert\rangle$ for every
field $x$ on $X_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\lvert R\rvert^{\mathsf T}p\le q$, then for $\xi=z-z'$
\[
d_p(R\xi,0)=\sum_ip_i\Bigl\lvert\sum_jR_{ij}\xi_j\Bigr\rvert\le\sum_j
\Bigl(\sum_ip_i\lvert R_{ij}\rvert\Bigr)\lvert\xi_j\rvert\le d_q(\xi,0).
\]
Conversely, $\xi=e_j$ gives $\sum_ip_i\lvert R_{ij}\rvert\le q_j$; this is
the step that uses the additivity of $d_q$ over the sites. (ii) By (i),
$p^{(k+1)}\ge\lvert R_k\rvert^{\mathsf T}p^{(k)}$, and $\lvert R_k
\rvert^{\mathsf T}$ preserves the order of nonnegative vectors, so
induction from $p^{(0)}\ge m^{(0)}$ gives the claim; the minimal weights
satisfy (i) with equality. (iii) Apply (i) $k$ times with $p=m^{(0)}$.
\end{proof}

By (ii) and (iii), every admissible chain of site-additive metrics with
$p^{(0)}\ge\mathbf 1$ overestimates the $\ell^1$ distance at the finest
scale of two fields on $X_k$ that differ by $x$ at least by the factor
\[
\omega_k(x)=\frac{\langle m^{(k)},\lvert x\rvert\rangle}{\lVert T_kx\rVert_1}
\ge1 .
\]

\begin{proposition}[the loss of site-additive metrics]\label{prop:bpsiteloss}
Suppose that for each $i<k$ every column of $R_i$ has the same $\ell^1$ norm
$\nu_i$ and the same sum $\sigma_i$, and that $R_i\mathbf 1=\mathbf 1$. Then
$\sigma_i>0$, the factors $\theta_i=\nu_i/\sigma_i$ satisfy $\theta_i\ge1$,
\[
\omega_k(\mathbf 1)=\prod_{i<k}\theta_i ,
\]
and $\theta_i>1$ if and only if some column of $R_i$ has a negative entry.
If $R_i\ge0$ for every $i<k$, then $\langle m^{(k)},x\rangle=\lVert T_kx
\rVert_1$ for every $x\ge0$, so there is no loss on nonnegative fields.
\end{proposition}

\begin{proof}
Since the rows of $R_i$ sum to one, the sum of all its entries is $\lvert
X_i\rvert=\sigma_i\lvert X_{i+1}\rvert$, so $\sigma_i=\lvert X_i\rvert/\lvert
X_{i+1}\rvert>0$. The equal column norms give $\lvert R_i\rvert^{\mathsf
T}\mathbf 1=\nu_i\mathbf 1$, hence $m^{(k)}=(\prod_{i<k}\nu_i)\mathbf 1$ and
$\langle m^{(k)},\mathbf 1\rangle=\lvert X_k\rvert\prod_{i<k}\nu_i$, while
$T_k\mathbf 1=\mathbf 1$ gives $\lVert T_k\mathbf 1\rVert_1=\lvert X_0\rvert=
\lvert X_k\rvert\prod_{i<k}\sigma_i$. The quotient is $\prod_{i<k}\theta_i$.
For a column $c$, $\sigma_i=\lvert\sum_jc_j\rvert\le\sum_j\lvert c_j\rvert=
\nu_i$, with equality if and only if the entries of $c$ have one sign, which,
as $\sigma_i>0$, means that none is negative; all columns share $\nu_i$ and
$\sigma_i$. If every $R_i\ge0$, then $\lvert R_i\rvert=R_i$, so $(m^{(k)})^{\mathsf
T}=\mathbf 1^{\mathsf T}T_k$, and $T_kx\ge0$ for $x\ge0$ gives $\mathbf 1^{\mathsf
T}T_kx=\lVert T_kx\rVert_1$.
\end{proof}

The reconstructions that arise at Gaussian order are conditional means. A
\emph{positive block average} on a partition $X=\bigcup_{a\in\mathcal B}B(a)$
with $\lvert\mathcal B\rvert\ge2$ is a matrix $P\in\R^{\mathcal B\times X}$
with $P_{ax}>0$ for $x\in B(a)$ and $P_{ax}=0$ otherwise. For a matrix $A$ on
$X$ the blocks are \emph{thick} if for $a\ne a'$ the block $B(a')$ contains a
site $x$ with $A_{xy}=0$ for every $y\in B(a)$.

\begin{proposition}[conditional means change sign]\label{prop:bpnegative}
Let $A$ be invertible with $A^{-1}$ entrywise positive, let $P$ be a positive
block average whose blocks are thick for $A$, and suppose that $PA^{-1}
P^{\mathsf T}$ is invertible. Then
\[
R=A^{-1}P^{\mathsf T}\bigl(PA^{-1}P^{\mathsf T}\bigr)^{-1}
\]
has a negative entry. If $A$ is symmetric and positive definite, $Rz$ is
the minimiser of $\langle\varphi,A\varphi\rangle$ under $P\varphi=z$, which
is the conditional mean, given $P\varphi=z$, of the centred Gaussian field
with covariance $A^{-1}$.
\end{proposition}

\begin{proof}
Put $\Lambda=(PA^{-1}P^{\mathsf T})^{-1}$, so that $PR=I$ and $AR=P^{\mathsf
T}\Lambda$. Suppose that $R\ge0$. For $a'\ne a$, $0=(PR)_{a'a}=\sum_{x\in
B(a')}P_{a'x}R_{xa}$ with positive $P_{a'x}$, so $R_{xa}=0$ for $x\notin
B(a)$: the column $a$ of $R$ is supported in $B(a)$. For a site $x\in
B(a')$ as in the definition of thickness, $(AR)_{xa}=\sum_{y\in B(a)}
A_{xy}R_{ya}=0$, while $(P^{\mathsf T}\Lambda)_{xa}=P_{a'x}\Lambda_{a'a}$;
hence $\Lambda_{a'a}=0$ and $\Lambda$ is diagonal. Then $PA^{-1}P^{\mathsf
T}=\Lambda^{-1}$ is diagonal. But for $a\ne a'$ its entry
$\sum_{x,y}P_{ax}(A^{-1})_{xy}P_{a'y}$ is positive, since every term is
nonnegative and those with $x\in B(a)$, $y\in B(a')$ are positive. This
contradiction shows that $R$ has a negative entry. The last statement is
the method of Lagrange multipliers: the minimiser satisfies $A\varphi=
P^{\mathsf T}\lambda$ and $P\varphi=z$, so $\lambda=\Lambda z$ and $\varphi=Rz$.
\end{proof}

\begin{remark}[thick blocks]\label{rem:bpthick}
On the periodic lattice $(\Z/L\Z)^d$ let $A=\varepsilon+2d-N$ with
$\varepsilon>0$ and $N$ the adjacency matrix. Then $A^{-1}=\sum_{j\ge0}
N^j/(\varepsilon+2d)^{j+1}$, since $\lVert N\rVert\le2d$, and this is entrywise
positive because the lattice is connected. With blocks of side $b\ge2$ and
at least three blocks in each direction the blocks are thick for $A$: if
$B(a)$ and $B(a')$ are not neighbours in one direction, every site of
$B(a')$ will do; if $B(a)=B(a')\pm be_\mu$, a site of $B(a')$ on its face
opposite to $B(a)$ has its neighbours in $B(a')$, in $B(a')\mp be_\mu\ne
B(a)$, or in blocks displaced in other directions. So the conditional mean
of the block averages, with equal weights, of a massive Gaussian field has a negative entry in
every column, the columns being translates of one another, and $\lvert R
\rvert^{\mathsf T}\mathbf 1$ exceeds $R^{\mathsf T}\mathbf 1$ in every entry.
Thickness cannot be dropped: on the cycle $\Z/4\Z$ with the two blocks
$\{0,1\}$ and $\{2,3\}$, each site has a neighbour in the other block, and the
reflection $x\mapsto1-x$, which preserves $A$, $P$ and both blocks, shows that
$R$ is constant on each block; with $PR=I$ this makes $R$ the matrix of the
block indicators, which is nonnegative.
\end{remark}

A metric need not lose at every scale. Let $\lVert\cdot\rVert_k$ be a norm
on the fields on $X_k$, let $\Phi_k$ be a seminorm on them (a gradient term,
say), and let $V_k$ be linear from fields on $X_k$ to fields on $X_{k+1}$ with
$V_kR_k=I$, so that $\Pi_k=R_kV_k$ is a projection onto the range of $R_k$.
For $s>0$ and $\beta',\delta\ge0$ put
\[
Q_k(y)=\lVert y\rVert_k+\beta'\Phi_k(y)+\delta\lVert(I-\Pi_k)y\rVert_k
\]
and $N_0=\lVert\cdot\rVert_0$, $N_k=s^kQ_k$ for $k\ge1$.
The chain $(N_k)$ \emph{composes} if $N_k(R_kz)\le N_{k+1}(z)$ for all $k$ and
$z$.

\begin{theorem}[composition with a deviation term]\label{thm:bpdeviation}
Suppose that $\lVert R_kz\rVert_k\le c_1\lVert z\rVert_{k+1}$,
$\Phi_k(R_kz)\le c_2\lVert z\rVert_{k+1}$ and $\Phi_k\le c_3\lVert\cdot
\rVert_k$ for all $k$, and that
\[
\delta\ge1+c_3\beta'+\frac{c_1+\beta'c_2}s .
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The chain composes if and only if $\lVert R_0u\rVert_0\le s(\lVert u
\rVert_1+\beta'\Phi_1(u))$ for every $u$ in the range of $R_1$, and
\[
\lVert R_ku\rVert_k+\beta'\Phi_k(R_ku)\le s\bigl(\lVert u\rVert_{k+1}+
\beta'\Phi_{k+1}(u)\bigr)
\]
for every $k\ge1$ and every $u$ in the range of $R_{k+1}$.
\item If moreover $s\lVert z\rVert_{k+1}\le\lVert R_kz\rVert_k$ and
$\lVert V_ky\rVert_{k+1}\le c_4\lVert y\rVert_k$ for all $k$, then
\[
N_k(y)\le\bigl(1+c_3\beta'+\delta(1+c_1c_4)\bigr)\lVert T_ky\rVert_0
\]
for every $k$ and every field $y$ on $X_k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $V_kR_k=I$, $(I-\Pi_k)R_k=0$, so $N_k(R_kz)=s^k(\lVert R_kz\rVert_k
+\beta'\Phi_k(R_kz))$ for $k\ge1$. If the chain composes, take $z=u=R_{k+1}w$:
then $(I-\Pi_{k+1})z=0$, and dividing by $s^k$ gives the two conditions.
Conversely, let $k\ge1$ and write $z=u+e$ with $u=\Pi_{k+1}z$ in the range of
$R_{k+1}$ and $e=(I-\Pi_{k+1})z$. The triangle inequality, the condition at
$u$ and the bounds on $R_k$ and $\Phi_k$ give
\[
\begin{split}
&\lVert R_kz\rVert_k+\beta'\Phi_k(R_kz)\\
&\quad\le s\bigl(\lVert u\rVert_{k+1}+\beta'\Phi_{k+1}(u)\bigr)+(c_1+
\beta'c_2)\lVert e\rVert_{k+1}\\
&\quad\le s\bigl(\lVert z\rVert_{k+1}+\beta'\Phi_{k+1}(z)\bigr)\\
&\qquad+\bigl(s(1+c_3\beta')+c_1+\beta'c_2\bigr)\lVert e\rVert_{k+1},
\end{split}
\]
using $\lVert u\rVert\le\lVert z\rVert+\lVert e\rVert$ and $\Phi_{k+1}(u)
\le\Phi_{k+1}(z)+c_3\lVert e\rVert$; the last coefficient is at most
$s\delta$, which is the step $N_k(R_kz)\le N_{k+1}(z)$. The step $k=0$ is the
same with $\beta'=0$ on the left side.

(ii) Iterating $s\lVert z\rVert_{k+1}\le\lVert R_kz\rVert_k$ gives $s^k
\lVert y\rVert_k\le\lVert T_ky\rVert_0$. Also $\lVert(I-\Pi_k)y\rVert_k\le
(1+c_1c_4)\lVert y\rVert_k$ and $\Phi_k(y)\le c_3\lVert y\rVert_k$, so $Q_k(y)
\le(1+c_3\beta'+\delta(1+c_1c_4))\lVert y\rVert_k$, and the bound follows,
for $k=0$ because the constant is at least one.
\end{proof}

The theorem moves the whole difficulty into the two-term inequality with one
factor $s$ at every scale; the deviation term absorbs the part of the field
that the reconstruction does not produce. A comparison argument with local
costs needs, in addition, that the transport cost of a perturbation is
controlled by finitely many local terms, and the next lemma says exactly
when this is possible.

\begin{lemma}[local response bounds]\label{lem:bptwist}
Let $\mathsf t$ be a seminorm on a finite-dimensional real vector space and
$l_j$, $j\in J$, finitely many linear forms on it. There are $K_j\ge0$ with
$\mathsf t\le\sum_jK_j\lvert l_j\rvert$ if and only if $\mathsf t(\xi)=0$
for every $\xi$ with $l_j(\xi)=0$ for all $j$. Finiteness of $J$ cannot be
dropped.
\end{lemma}

\begin{proof}
The condition is clearly necessary. Conversely, $n=\sum_j\lvert l_j\rvert$ is
a seminorm whose kernel lies in that of $\mathsf t$, so both descend to the
quotient by $\ker n$, on which $n$ is a norm; all norms on a
finite-dimensional space are equivalent and the seminorm $\mathsf t$ is
continuous, so $\mathsf t\le Kn$ on the unit sphere of $n$ and everywhere.
For the last statement take finitely supported real sequences, $\mathsf
t(\xi)=\lvert\xi_0\rvert$ and $l_j(\xi)=\xi_j-\xi_{j+1}$ for $j\ge0$. If every
$l_j(\xi)$ vanishes, $\xi$ is constant and finitely supported, hence zero;
but for a finite set $J$ and $M>\max J$ the indicator $\xi$ of $\{0,\dots,M\}$
has $l_j(\xi)=0$ for $j\in J$ and $\mathsf t(\xi)=1$.
\end{proof}

\begin{remark}[a chain in one dimension]\label{rem:bpchain}
Put
\[
\varrho_k=\sqrt{\frac{4+2\cdot4^{-k}}3},\qquad\theta_k=1+\frac2{\varrho_k
(2+\varrho_k)},
\]
$\zeta_0=0$, $\zeta_1=(\sqrt2-1)/2$, $\zeta_2=(\theta_1-1+\theta_1\zeta_1)/2$
and
\[
\zeta_{k+1}=\frac12\Bigl(\frac1{2\varrho_k}+\Bigl(1+\frac1{\varrho_k}
\Bigr)\zeta_k\Bigr)\qquad(k\ge2).
\]
These are the closed forms, computed in the archive, of the per-scale loss
of the site-additive metrics and of the gradient coefficient of the optimal
value-and-gradient chain for the Gaussian chain of block averages of side
two on the line; that identification is not proved here, and only the
following arithmetic is. Since $\varrho_k\le\varrho_0=\sqrt2$,
$\theta_k\ge1+2/(\sqrt2(2+\sqrt2))=\sqrt2$, so $\prod_{i<k}\theta_i\ge(\sqrt2
)^k$. The map $f_k(\zeta)=\frac12(\frac1{2\varrho_k}+(1+\frac1{\varrho_k})
\zeta)$ is increasing, with slope less than one and fixed point $\zeta^*_k=
1/(2(\varrho_k-1))$, and $f_k(\zeta)-\zeta=(1-\frac12(1+\frac1{\varrho_k}))
(\zeta^*_k-\zeta)$. As $\varrho_k$ decreases to $2/\sqrt3$, $\zeta^*_k$
increases to $\zeta^*=(3+2\sqrt3)/2$, so $f_k(\zeta^*)\le\zeta^*$; with
$\zeta_2<\zeta^*$ induction gives $\zeta_k<\zeta^*$, that is,
\[
1+2\zeta_k<4+2\sqrt3\qquad\text{for every }k,
\]
and $4+2\sqrt3$ is the limit of $1+2\zeta_k$, since $\zeta_k-\zeta^*_k$
contracts by a factor tending to $(1+\sqrt3/2)/2<1$ and $\zeta^*_k\to\zeta^*$.
Figure~\ref{fig:bpmetrics} shows both sequences.
\end{remark}

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_bpmetrics.png}
\caption{Metrics across scales. (a) A column of the conditional mean
$R=A^{-1}P^{\mathsf T}(PA^{-1}P^{\mathsf T})^{-1}$ of the block averages
over blocks of side two on the periodic $18\times18$ lattice, for
$A=\frac1{10}+4-N$: positive on its own block (blue), negative on the ring
of neighbouring blocks (red), as Proposition~\ref{prop:bpnegative} requires.
(b) The site-additive loss $\prod_{i<k}\theta_i\ge(\sqrt2)^k$ against
$1+2\zeta_k<4+2\sqrt3$ for the closed forms of Remark~\ref{rem:bpchain}, on a
logarithmic scale.}
\label{fig:bpmetrics}
\end{figure*}

\begin{remark}[what is proved about the metrics]\label{rem:bpmetrics}
Proved: the admissible site-additive weights through a linear
reconstruction are exactly those above $\lvert R\rvert^{\mathsf T}p$, and every
admissible chain lies above the minimal weights
(Lemma~\ref{lem:bpweights}); under equal column norms and sums the loss on
constants is the product of the factors $\theta_i$, which exceed one exactly
when the reconstruction changes sign, and nonnegative reconstructions lose
nothing (Proposition~\ref{prop:bpsiteloss}); the conditional means of block
averages over thick blocks change sign (Proposition~\ref{prop:bpnegative}),
in particular for massive Gaussian fields on tori with at least three blocks
in each direction (Remark~\ref{rem:bpthick}); a chain with a deviation term
composes if and only if a two-term inequality holds at every scale, and then
its loss is bounded independently of the number of scales
(Theorem~\ref{thm:bpdeviation}); local response bounds exist exactly when
no perturbation is invisible to all local terms (Lemma~\ref{lem:bptwist}).
So a proof of (H2) through a scale-by-scale comparison cannot use
site-additive metrics on the block variables at Gaussian order: their loss
grows geometrically in the number of scales.

Not proved: a linear, or nearly linear, reconstruction of the block-spin
maps of the Wilson measure along the tuning; the two-term inequality of
Theorem~\ref{thm:bpdeviation} for them with one factor $s$ at every scale;
the identification in Remark~\ref{rem:bpchain}; (H2) at weak coupling. The
statements of this subsection and their Lean~4 formalisation are due to
James Montgomery Lockwood.
\end{remark}

\section{The open inputs}\label{sec:inputs}

This section states the two unproved inputs of Sec.~\ref{sec:bypass}, the cube
estimate and the limit, and measures the first: what can be controlled
uniformly in the coupling, and what any proof of the cube estimate has to
produce.

\subsection{The two open statements}

Theorem~\ref{thm:transfer} reduces a continuum mass gap to two statements,
neither of which is proved here or, to our knowledge, anywhere else.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*]
\setcounter{enumi}{3}
\item \emph{The cube estimate.} There are $\alpha<1$ and $\ell>0$ such that
$D(n,\alpha)$ holds with $na\le\ell$ along the continuum tuning
$\beta=\beta(a)\to\infty$, uniformly in $a$.
\item \emph{The limit.} The renormalised Schwinger functions converge along
$a_k=2^{-k}a_0$ to Schwinger functions that satisfy the
Osterwalder--Schrader axioms and are not those of the vacuum alone.
\end{enumerate}
(D) and (E) together give the mass gap of the continuum theory; the
remaining Clay requirements, Euclidean invariance and the local structure of
the limit~\cite{JW06}, belong to (E). (D) is a statement about a single
cube of fixed physical size and a single coupling at each spacing; (E) is the
construction problem, on which Ba{\l}aban's renormalisation group
analysis~\cite{Bal84a,Bal85a,Bal89b} gives the ultraviolet part in finite
volume. Theorem~\ref{thm:avgtransfer} draws the conclusion of (D) from an
averaged condition, a spectral gap of the dynamics that resamples cubes of
fixed physical size, on gauge-invariant functions of the Wilson measure on
tori without gauge fixing; that condition is proved at strong coupling
(Corollary~\ref{cor:bpranges}) and is not proved along the tuning, nor is its
local form $\mathrm{BP}_{\rm loc}$, which suffices
(Sec.~\ref{ssec:bpweak}).

For unsmoothed local fields at separated points, Sec.~\ref{ssec:limitE}
reduces (E), given the averaged condition along the tuning, to a moment
bound on separated products whose constants grow at most like a power of the
inverse separation and like $K^n(n!)^\beta$, one rotation of infinite order
and uniqueness of the limit (Corollary~\ref{cor:limitEOS}), from which
reflection positivity in every coordinate direction, clustering in every
direction, the linear growth condition of~\cite{OS75} and, for constants
fixed by one reflected correlation, nontriviality follow; without the rate
in the separation the same inputs give these properties at separated points
only (Corollary~\ref{cor:limitEexact}), and they do not imply temperedness
(Proposition~\ref{prop:limitEnotempered}). For the two-point functions, with
constants fixed by the largest reflected norm, that moment bound is
equivalent to a comparison of reflected norms at short distance
(Corollary~\ref{cor:limitEtwo}), and its rate to a power rate in that
comparison (Proposition~\ref{prop:limitEtwotempered}); the comparison bounds
the physical gap from above and fails in the strong-coupling range
(Proposition~\ref{prop:limitEsd}). For $n\ge3$ the moment bound does not
follow from the two-point statements, reflection positivity and the gap, and
its rate does not follow from bounds at each order
(Propositions~\ref{prop:limitEthree} and~\ref{prop:limitEfactorial}).

\begin{remark}\label{rem:cubeheuristic}
The following count relates (D) to a correlation length. Suppose that the
gauge-fixed field responds to a change of one link on the boundary of a cube
through a Poisson kernel with decay length $\xi$ in lattice units. Then the
response summed over the cube is of order $\xi$, so $K_c$ is of order
$n^3\xi$ and $D(n,\alpha)$ holds once $n\gtrsim\xi/\alpha$, that is, once
$\ell\gtrsim\xi a/\alpha$, a fixed multiple of the physical correlation
length. The hypothesis is that the gauge-fixed links decorrelate on the
scale $\xi$, and it is a statement about the gauge, not about the
gauge-invariant observables: the gauge here is built on straight lines, and
in gauges of axial type the gauge-fixed variables can fluctuate on all
scales while gauge-invariant observables cluster. Propositions~\ref{prop:gauss}
and~\ref{prop:gaussforest} carry the count out exactly for Gaussian fields,
and Proposition~\ref{prop:gaussforest} shows that the quadratic
approximation of the forest gauge fluctuates in this way. Where it does,
(D) fails in this gauge and has to be posed for block-averaged variables,
where it becomes part of the renormalisation group problem.
Sec.~\ref{ssec:constrained} carries this out in the quadratic approximation.
\end{remark}

The count of Remark~\ref{rem:cubeheuristic} can be carried out exactly for a
Gaussian field, the quadratic approximation of the gauge-fixed theory at weak
coupling, and shows what (D) asks of the gauge-fixed variables.

\begin{proposition}\label{prop:gauss}
Let $d\ge1$, $b>0$, $t\ge0$, let $n\ge2$ be even and $V=[0,n)^d\cap\Z^d$.
Given $\eta\in\R^{\Z^d\setminus V}$, let $\gamma_V(\cdot\mid\eta)$ be the
Gaussian law on $\R^V$ with density proportional to
\[
\exp\Bigl(-\frac b2\Bigl[\sum_{\{x,y\}\cap V\ne\emptyset}(\phi_x-\phi_y)^2
+t\sum_{x\in V}\phi_x^2\Bigr]\Bigr),
\]
the first sum over nearest-neighbour pairs, with $\phi=\eta$ outside $V$.
Define $C_{V,j}$, the classes $c$ (residues modulo two) and $K_c$ as above,
with $d_V(\phi,\phi')=\sum_{x\in V}|\phi_x-\phi'_x|$ and $\delta(\eta_j,\eta'_j)
=|\eta_j-\eta'_j|$, and put $N_n=(n/2)^d$. Then $K_c=\alpha_n(t)N_n$ for every
class $c$, where
\[
\alpha_n(t)=1-\frac t{n^d}\,\mathbf 1^{\mathsf T}(t+L_n)^{-1}\mathbf 1
\]
and $L_n$ is the Dirichlet Laplacian of $V$. In particular:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for $t=0$, $K_c=N_n$ for every $n$ and every $b$, so $D(n,\alpha)$
fails for every $\alpha<1$;
\item for $t>0$, $1-\alpha_n(t)\ge(5/6)^d\,tn^2/(tn^2+10d)$; for $d=4$,
$t=m^2a^2$ and $\ell/2\le na\le\ell$ this gives $D(n,\alpha)$ with
$\alpha=1-(5/6)^4(m\ell)^2/((m\ell)^2+160)$, uniformly in $a$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $A=t+L_n$ and $G=A^{-1}$, and let $B$ be the matrix with $B_{xj}=1$ when
$x\in V$ and $j\notin V$ are neighbours. The law $\gamma_V(\cdot\mid\eta)$ has
covariance $b^{-1}G$ and mean $GB\eta$. The matrix $A$ has nonpositive
off-diagonal entries and is positive definite, so $G\ge0$ entrywise. Changing
$\eta_j$ by $\Delta$ translates the law by $\Delta\,GB_j$, where $B_j$ is the
column of $j$. The coupling by translation gives $W_1^{d_V}\le|\Delta|
\sum_x(GB_j)_x$, and the $1$-Lipschitz function $\sum_x\phi_x$ gives the
reverse inequality, so $C_{V,j}=\mathbf1^{\mathsf T}GB_j$. Since
$B\mathbf1=L_n\mathbf1$ (both count the exterior neighbours of each site),
\[
\sum_{j\notin V}C_{V,j}=\mathbf1^{\mathsf T}GL_n\mathbf1
=\mathbf1^{\mathsf T}\mathbf1-t\,\mathbf1^{\mathsf T}G\mathbf1
=n^d\alpha_n(t).
\]
The reflection $x_i\mapsto n-1-x_i$ preserves $V$ and the coefficients and,
as $n$ is even, exchanges the two residues of the coordinate $x_i$; so the
$2^d$ class sums are equal, and each is $n^d\alpha_n(t)/2^d=\alpha_n(t)N_n$.
This proves the formula and (i).

For (ii) let $v(i)=(i+1)(n-i)$ for $0\le i<n$ and $\psi(x)=\prod_iv(x_i)$.
The one-dimensional Dirichlet Laplacian maps $v$ to the constant $2$, so with
$s_1=\sum_iv(i)=n(n+1)(n+2)/6$ and $s_2=\sum_iv(i)^2=n(n+1)(n+2)(n^2+2n+2)/30$,
\[
\mathbf1^{\mathsf T}\psi=s_1^d,\qquad
\psi^{\mathsf T}A\psi=ts_2^d+2ds_1s_2^{d-1}.
\]
By the Cauchy--Schwarz inequality for the form of $A^{-1}$,
$\mathbf1^{\mathsf T}G\mathbf1\ge(\mathbf1^{\mathsf T}\psi)^2/\psi^{\mathsf T}
A\psi$, hence
\[
1-\alpha_n(t)\ge\Bigl(\frac{s_1^2}{ns_2}\Bigr)^d\frac t{t+2ds_1/s_2}
\ge\Bigl(\frac56\Bigr)^d\frac{tn^2}{tn^2+10d},
\]
since $s_1^2/(ns_2)=\frac56(n^2+3n+2)/(n^2+2n+2)\ge\frac56$ and
$2ds_1/s_2=10d/(n^2+2n+2)\le10d/n^2$. With $d=4$ and $tn^2=m^2(na)^2\ge
(m\ell)^2/4$ the last fraction is at least $(m\ell)^2/((m\ell)^2+160)$.
\end{proof}

The Gaussian field is not Yang--Mills theory, and the proposition is a
benchmark for the condition, not a statement about the Wilson measure. It
shows that the averaged cube condition is met at a fixed physical scale by a
field with a mass and fails exactly, at every size and every stiffness, for
a massless one. Small local fluctuations alone therefore give nothing: in the
massless Gaussian field on $\Z^d$, $d\ge3$, the variance of
$\phi_x-\phi_{x+e_1}$ is $1/(db)$,
which tends to zero as $b\to\infty$, and still $K_c=N_n$. A proof of (D)
along the tuning has to produce in the gauge-fixed variables the loss that
the parameter $t$ supplies here, from the Wilson action alone.

The quadratic approximation of the forest gauge itself, with the plaquette
action in place of the Laplacian, is no better than the massless field of
Proposition~\ref{prop:gauss}(i).

\begin{proposition}\label{prop:gaussforest}
Let $b>0$, let $n$ be even and $V$ the cube of Definition~\ref{def:cube}.
For real functions $\varphi$ on the links of $\Z^4$ that vanish on $F$, let
$(d\varphi)_p$ be the sum of $\varphi$ around the plaquette $p$ with the signs
of its orientation. Given $\eta\in\R^{A\setminus V}$, let
$\gamma_V(\cdot\mid\eta)$ be the law on $\R^V$ with density proportional to
\[
\exp\Bigl(-\frac b2\sum_{p\cap V\ne\emptyset}(d\varphi)_p^2\Bigr),
\]
with $\varphi=\eta$ on $A\setminus V$ and $\varphi=0$ on $F$, and define
$C_{V,j}$ and $K_c$ as above with $d_V(\varphi,\varphi')=\sum_{i\in V}
|\varphi_i-\varphi'_i|$ and $\delta(\eta_j,\eta'_j)=|\eta_j-\eta'_j|$. Then
\[
\sum_cK_c\ge|V|=48N_n ,
\]
so $K_c\ge N_n$ for some class $c$, and $D(n,\alpha)$ fails for every
$\alpha<1$, at every $n$ and every $b$.
\end{proposition}

\begin{proof}
\emph{The laws.} The quadratic form $\sum_{p\cap V\ne\emptyset}(d\varphi)_p^2$
with $\varphi=0$ outside $V$ vanishes only at $\varphi=0$: the argument of
Corollary~\ref{cor:cubefails}, written additively, gives a function $h$ on
the sites with $\varphi_{(x,\mu)}=h(x)-h(x+e_\mu)$, constant outside the box
and along the lines of $F$, hence constant. So $\gamma_V(\cdot\mid\eta)$ is a
Gaussian law whose covariance does not depend on $\eta$ and whose mean is
$\sum_j\eta_ju_j$ for some vectors $u_j\in\R^V$. Two exteriors that differ
in finitely many links give translates of one law by
$t=\sum_j(\eta'_j-\eta_j)u_j$; the coupling by translation and the
$1$-Lipschitz function $\sum_i\operatorname{sign}(t_i)\varphi_i$ show that
their distance is $\|t\|_1$. In particular $C_{V,j}=\|u_j\|_1$, and
\[
W_1^{d_V}\bigl(\gamma_V(\cdot\mid\eta),\gamma_V(\cdot\mid\eta')\bigr)\le
\sum_jC_{V,j}\,|\eta'_j-\eta_j| .
\]

\emph{Lines.} By Lemma~\ref{lem:structure}(i) the lines of $F$ are straight,
disjoint and cover the sites, and the two ends of an active link $(x,\mu)$
lie on different lines, since the line through $x$ has direction
$\sigma(x)\ne\mu$. For a line $\ell$ let $h_\ell$
be the indicator of its sites and $(dh_\ell)_{(x,\mu)}=h_\ell(x)-h_\ell(x+e_\mu)$.
Then $dh_\ell$ vanishes on $F$ and around every plaquette, so the density is
invariant under $\varphi\mapsto\varphi+dh_\ell$, and
$\gamma_V(\cdot\mid dh_\ell)$ is $\gamma_V(\cdot\mid0)$ translated by the
restriction of $dh_\ell$ to $V$. Hence
\[
\sum_{i\in V}|(dh_\ell)_i|\le\sum_{j\in A\setminus V}C_{V,j}\,|(dh_\ell)_j| .
\]
Here $|(dh_\ell)_e|=1$ when exactly one end of $e$ lies on $\ell$ and $0$
otherwise, so $\sum_\ell|(dh_\ell)_e|=2$ for every active link $e$, the sum
running over the finitely many lines that meet a link entering the
inequality. Summing over these lines gives $2|V|\le2\sum_jC_{V,j}=
2\sum_cK_c$.
\end{proof}

The proof uses only that gauge transformations constant on the lines of $F$
move the whole cube while changing few boundary links, which is the
behaviour of gauges of axial type anticipated in
Remark~\ref{rem:cubeheuristic}. The class sums themselves, computed exactly
for $n\le8$, lie between $1.57$ and $11.24$ times $N_n$ and
increase with $n$. Below the correlation length the theory is weakly
coupled, and the quadratic approximation is its leading order there. A proof
of (D) along the tuning therefore has to show that the nonperturbative
regime reduces the cube coefficients of the forest gauge below $N_n$, or
(D) has to be posed for other variables.

The lines of $F$ are not what makes the argument work. A constant field,
corrected by a periodic gauge transformation so that it vanishes on the
fixed links, costs no action and changes every exterior link by a bounded
amount, and this happens in every gauge fixed on an invariant forest.

\begin{proposition}\label{prop:gaussevery}
Let $b>0$ and let $F$ be a set of links of $\Z^4$, invariant under the
translations by $2\Z^4$, that contains no closed path and whose trees are
infinite and contain every site. Let $A$ be the set of the other links, $V$
the set of links $(x,\mu)\in A$ with $x\in[0,n)^4$, $n\ge2$ even, and define
the classes, $\gamma_V(\cdot\mid\eta)$, $C_{V,j}$ and $K_c$ as in
Proposition~\ref{prop:gaussforest} with this $F$. Then there are numbers
$a_c\ge0$, not all zero, with
\[
\sum_ca_cK_c\ge N_n\sum_ca_c ,
\]
so $K_c\ge N_n$ for some class $c$, and $D(n,\alpha)$ fails for every
$\alpha<1$, at every $n$ and every $b$.
\end{proposition}

\begin{proof}
\emph{The laws.} Let $\varphi$ vanish outside $V$ and on $F$, with
$(d\varphi)_p=0$ for every plaquette $p$ that meets $V$. The other plaquettes
contain no link of $V$, so $d\varphi=0$ on every plaquette, and
$\varphi=dh$ for a function $h$ on the sites. Since $\varphi$ vanishes
outside a box and the complement of a box is connected, $h$ is constant
there, and we take that constant to be $0$. As $\varphi$ vanishes on $F$, $h$
is constant on every tree of $F$; each tree is infinite and meets the
complement of the box, so $h=0$ and $\varphi=0$. Hence, as in the proof of
Proposition~\ref{prop:gaussforest}, $\gamma_V(\cdot\mid\eta)$ is a
nondegenerate Gaussian law with mean $\sum_j\eta_ju_j$, where only the links
$j$ that share a plaquette with $V$ contribute, and $C_{V,j}=\|u_j\|_1$.

\emph{A flat field.} For $c\in\R^4$ and a function $h$ on $\Z^4$ of period
two in each coordinate put $\psi_{(x,\mu)}=c_\mu+h(x)-h(x+e_\mu)$. Then
$d\psi=0$ on every plaquette and $\psi$ is invariant under $2\Z^4$; if
$\psi=0$, adding $\psi$ at $(x,\mu)$ and $(x+e_\mu,\mu)$ gives $2c_\mu=0$,
and then $h$ is constant. These fields form a space of dimension
$16-1+4=19$. Let $f$ be the number of orbits of $2\Z^4$ in $F$. The box
$[0,2m)^4$ has $16m^4$ sites, and the links of $F$ with both ends in it form
a forest, so there are at most $16m^4-1$ of them, while each orbit
contributes at least $(m-1)^4$; letting $m\to\infty$ gives $f\le16$. Vanishing
on $F$ is therefore at most $16$ linear conditions, and some $\psi\ne0$ of
this form vanishes on $F$. It is nonzero on some link of $A$. Put
$a_c=|\psi_j|$ for $j\in c$.

\emph{The inequality.} Let $\eta$ be the restriction of $\psi$ to
$A\setminus V$. The field equal to $\psi$ on $V$ and to $\eta$ outside gives
the quadratic form its least value $0$, so by nondegeneracy the mean of
$\gamma_V(\cdot\mid\eta)$ is the restriction of $\psi$ to $V$, and
$\psi_i=\sum_j\psi_j(u_j)_i$ for $i\in V$. Hence
\[
\sum_{i\in V}|\psi_i|\le\sum_{j\in A\setminus V}C_{V,j}|\psi_j|=\sum_ca_cK_c .
\]
A class consists of the active links with a given direction and a given
residue of the base point modulo two, so it meets $V$ in $N_n$ links, and
the left side is $N_n\sum_ca_c>0$. So $K_c\ge N_n$ for some class with
$a_c>0$.
\end{proof}

For the direction field of Table~\ref{tab:sigma} the flat fields vanishing
on $F$ form a space of dimension $7$, and for the axial field $\sigma=0$ one
of dimension $10$. The proposition is weaker than
Proposition~\ref{prop:gaussforest} for the forest gauge, which bounds the
sum over all classes, and it says nothing about two kinds of condition. A
mass gives the constant fields an action, which is why
Proposition~\ref{prop:gauss} distinguishes $t>0$ from $t=0$. The constrained
condition $D_{\rm c}$ of Theorem~\ref{thm:constrainedcube} holds the block
averages fixed, and a constant field changes them. Within the quadratic
approximation no gauge fixed on an invariant forest gives (D); the loss has
to come from the Wilson action beyond its quadratic part, or (D) has to be
posed for variables, such as the block averages, that a constant field
moves.

\begin{remark}\label{rem:routes}
Five other routes stop at (D) or (E), or earlier.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Disjoint blocks.} The block criterion of
Lemma~\ref{lem:blockcomparison} with a partition into cubes of side $n$
requires, for a link on a face, that its influence on the neighbouring cube
be less than one. In the count of Remark~\ref{rem:cubeheuristic} that
influence is of order $\xi$, which grows like $1/a$. Averaging over the $N_n$
translates divides it by the number of translates on whose boundary the link
lies, a factor of order $1/n$, and this is why (D) is stated for averaged
cubes.
\item \emph{Rescaling a fixed lattice gap.} Any bound uniform in lattice
units, such as those of Theorems~\ref{thm:su2}--\ref{thm:su3blocks}, gives
trivial continuum two-point functions~\cite{BB26b}; rescaling it produces
no gap.
\item \emph{Assuming the gap.} Hypothesis~R of~\cite{BB26b} assumes the gap
in physical units together with the limit. Theorem~\ref{thm:transfer}
replaces the gap part by the cube estimate (D), which concerns one box and
one coupling at each spacing.
\item \emph{Computation.} At a fixed coupling and a fixed small $n$,
$D(n,\alpha)$ is a finite set of Kantorovich bounds and could in principle be
evaluated as in Remark~\ref{rem:su3cover}; for
$n=2$ and $\SU(2)$ the block already has $48$ links and $144$ real variables.
(D) asks for it at infinitely many couplings with $n\to\infty$, which no
finite computation covers.
\item \emph{Axioms alone.} Proposition~\ref{prop:nogapgff} shows that
positivity, invariance and regularity do not force a gap, and
Proposition~\ref{prop:growth} shows that the growth route to rotation
invariance is closed for the action density. The infrared input therefore
has to be an estimate such as (D).
\end{enumerate}
\end{remark}

\subsection{The ratio, the strong-coupling range and the cube estimate}\label{ssec:ratiocube}

This subsection states the open input of Theorem~\ref{thm:flowlimit}
exactly, proves that it fails along every sequence of couplings in the range
where the paper has a gap, shows that the hypothesis of
Theorem~\ref{thm:transfer} holds along some of these sequences and therefore
cannot imply the input, and replaces the input by a condition that is
necessary and sufficient and asks only for an upper bound on an energy and a
lower bound on one overlap.

The notation is that of Theorem~\ref{thm:flowlimit}: translation invariant
states $\omega_k$ at couplings $\beta_k$, with transfer matrices $\mathbb T_k$
and vacua $\Omega_k$ (Appendix~\ref{app:transfer}), the centred flowed packet
$A_k$ of a nonzero $f_0\in C_c(\R^4)$ supported in $\{t>0\}$, and
$C_k(t)=\omega_k(\vartheta(\bar A_k)\tau_{t/a_k}A_k)$ for $t\in a_k\Z_{\ge0}$,
with $C_k(0)>0$. For $u\ge0$ and $\sigma>0$ in $a_k\Z$ put
\[
\rho_k(u,\sigma)=\frac{C_k(2u+\sigma)}{C_k(2u)} ,
\]
so that $\rho(\sigma)$ of Theorem~\ref{thm:flowlimit} is a limit of
$\rho_k(0,\sigma)$. Let $f_{0,u}=f_0(\cdot-(u,0))$; for $u/a_k\in\Z$ its packet
is $\tau_{u/a_k}A_k$, and $\Psi_{k,u}=C_k(2u)^{-1/2}\Psi_{\tau_{u/a_k}A_k}$ is
the corresponding unit vector. For dyadic $u\ge0$ consider
\begin{enumerate}[label=\textup{(N$_u$)},leftmargin=*]
\item $\liminf_{k\to\infty}\rho_k(u,\sigma)>0$ for some dyadic $\sigma>0$.
\end{enumerate}

\begin{proposition}\label{prop:ratioexact}
\textup{(i)} $C_k(t)>0$ for every $t\in a_k\Z_{\ge0}$, and $\log C_k$ is
convex and nonincreasing on $a_k\Z_{\ge0}$.

\textup{(ii)} $0<\rho_k(u,\sigma)\le1$; $\rho_k(u,\sigma)$ is nondecreasing in
$u$ and nonincreasing in $\sigma$, and
$\rho_k(u,\sigma')\ge\rho_k(u,\sigma)^{\sigma'/\sigma}$ for $\sigma'\ge\sigma$.

\textup{(iii)} For $u\ge0$ dyadic, Theorem~\ref{thm:flowlimit} applies to
$f_{0,u}$, with reflected norm $C_k(2u)$ and ratio $\rho_k(u,\sigma)$. Every
limit it produces along subsequences is nontrivial if and only if
$(\mathrm N_u)$ holds, and some limit is nontrivial if and only if
$\limsup_k\rho_k(u,\sigma)>0$. If $(\mathrm N_u)$ holds for one $\sigma$, it
holds for every dyadic $\sigma>0$, and $(\mathrm N_u)$ implies
$(\mathrm N_{u'})$ for $u'\ge u$.

\textup{(iv)} Let $\mu_{k,u}$ be the spectral measure, in energies
$E=-a_k^{-1}\log\lambda$, of $\mathbb T_k$ at $\Psi_{k,u}$. If
$\rho_k(u,\sigma)\ge c>0$, then $\mu_{k,u}([0,\Lambda])\ge c/2$ with
$\Lambda=\sigma^{-1}\log(2/c)$; if $\mu_{k,u}([0,\Lambda])\ge v$, then
$\rho_k(u,\sigma)\ge ve^{-\sigma\Lambda}$. So $(\mathrm N_u)$ holds if and only
if a fixed fraction of the spectral mass of $\Psi_{k,u}$ stays at bounded
physical energy, uniformly in $k$.
\end{proposition}

\begin{proof}
(i) The function $f_0$ is supported in $\{t>0\}$, so the lattice points with
$f_0(a_kx)\ne0$ have $x_0\ge1$, and $A_k=\sum_{n\ge1}\tau_nB_n$ is a finite
sum in which $B_n$ is a function of the spatial links of the slice at time
$0$, by Proposition~\ref{prop:spatialflow}(i). In the reconstruction~\cite{OS73,OS75,OSei78}, as in the proof of
Theorem~\ref{thm:flowlimit}, $\Psi_{\tau_nB}=\mathbb T_k^n\Psi_B$, hence
$\Psi_{A_k}=\mathbb T_k\xi$ with $\xi=\sum_n\mathbb T_k^{n-1}\Psi_{B_n}$. The
transfer matrix is self-adjoint and positive~\cite{OSei78,Lus77,Sei82}, and
its range is orthogonal to its kernel,
so the spectral measure $\nu_k$ of $\mathbb T_k$ at
$\Psi_k=C_k(0)^{-1/2}\Psi_{A_k}$ (Lemma~\ref{lem:spectralmeasure}) has no atom
at $0$. Therefore $C_k(t)/C_k(0)=\int\lambda^{t/a_k}d\nu_k>0$. Convexity and
monotonicity are Proposition~\ref{prop:sliceratio}(ii).

(ii) The first claims follow from (i). On a lattice, a convex function has
chord slopes that increase in both end points; this gives monotonicity in
$u$, and, comparing the chords $[2u,2u+\sigma]$ and $[2u,2u+\sigma']$, the
power bound. Monotonicity in $\sigma$ is that of $C_k$.

(iii) Translation invariance and $\vartheta\tau_u=\tau_{-u}\vartheta$ give,
with times written in lattice steps,
\[
\omega_k\bigl(\vartheta(\tau_u\bar A_k)\,\tau_{t+u}A_k\bigr)
=\omega_k\bigl(\vartheta(\bar A_k)\,\tau_{t+2u}A_k\bigr),
\]
which gives the reflected norm and the ratio. The function $f_{0,u}$ is nonzero and
supported in $\{t>u\}$. If $\liminf_k\rho_k(u,\sigma)=0$, a subsequence has
$\rho_k(u,\sigma)\to0$, and a refinement given by
Theorem~\ref{thm:flowlimit}(ii) has a trivial limit by part (iv) of that
theorem; if the $\liminf$ is at least $c>0$, every limit has $\rho(\sigma)\ge
c$ and is nontrivial. The statement with $\limsup$ is the last part of
Theorem~\ref{thm:flowlimit}(iv). Independence of $\sigma$ follows from (ii),
by the power bound for $\sigma'\ge\sigma$ and by monotonicity for
$\sigma'\le\sigma$, and the last claim from monotonicity in $u$.

(iv) The vector $\Psi_{k,u}$ has no spectral weight at $\lambda=0$, by the
proof of (i), and $\rho_k(u,\sigma)=\int e^{-\sigma E}d\mu_{k,u}$. This
integral is at most $\mu_{k,u}([0,\Lambda])+e^{-\sigma\Lambda}$ and at least
$e^{-\sigma\Lambda}\mu_{k,u}([0,\Lambda])$.
\end{proof}

The open input of Theorem~\ref{thm:flowlimit} is therefore exactly
$(\mathrm N_u)$ for one packet $f_0$ and one dyadic $u\ge0$. It is a uniformity
statement and nothing else: at each fixed $k$ the ratio is positive by (i).
The required uniformity is in $k$ along the tuning, at fixed physical
separations $u$ and $\sigma$, so that $\sigma/a_k\to\infty$ lattice steps;
the constant may depend on $G$, $\Phi$, $\tau$, $f_0$, $u$, $\sigma$ and on the
tuning, and nothing is required uniformly in $f_0$ or in $\tau$. The ratio
does not change when $A_k$ is multiplied by a constant, so the renormalisation
$Z_k$ plays no role in it. The case $u=0$ is the strongest and implies all the
others. Proposition~\ref{prop:flowshift}(i) assumes $(\mathrm N_0)$ and
renormalises the packet shifted by $\sigma/2$. The hypothesis of
Lemma~\ref{lem:positivetime} is $(\mathrm N_{s/4})$ at $\sigma=s/2$; it is
weaker than $(\mathrm N_0)$, as the example after
Proposition~\ref{prop:sliceratio} shows, and it suffices for a nontrivial
limit of the packet shifted by $s/4$. Granted the convergence asked for in (E), the
clause of (E) that the limit is not that of the vacuum alone is, for the
flowed packets, $(\mathrm N_u)$ for one $f_0$ and one $u$; the convergence of
the whole sequence, Euclidean invariance and the higher correlations
remain~\cite{JW06}.
No bound is required at one lattice step: the first-step energy
$-a_k^{-1}\log\rho_k(u,a_k)$ may diverge while $(\mathrm N_u)$ holds, as
Remark~\ref{rem:compositeslice} shows for the slice field of the unflowed
magnetic energy.

\emph{The strong-coupling range.} In the range where the paper proves a
gap, the ratio has two-sided bounds in lattice units, and the upper one rules
out every continuum tuning there. Put
\[
m_0=-\tfrac12\log0.9936 ,
\]
so that $m_0\ge0.0032$ by $-\log(1-x)\ge x$.

\begin{theorem}\label{thm:strongratio}
Let $G=\SU(2)$, let $\beta_{W,k}\in[0,0.348]$ be any couplings, and let
$\omega_k$ be the states of Theorems~\ref{thm:su2} and~\ref{thm:blocks}. Then
for every $\Phi$, $\tau$ and $f_0$ with $C_k(0)>0$, every dyadic $u\ge0$ and
$\sigma>0$, and every $k$ with $u/a_k,\sigma/a_k\in\Z$,
\[
\rho_k(0,a_k)^{\sigma/a_k}\le\rho_k(u,\sigma)\le e^{-m_0\sigma/a_k} .
\]
Consequently every limit of Theorem~\textup{\ref{thm:flowlimit}} along these
couplings, for every packet $f_{0,u}$, is trivial, and if $(\mathrm N_u)$ holds
for some packet along a tuning $(\beta_{W,k})$ of $\SU(2)$, then
$\beta_{W,k}>0.348$ for all large $k$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:blocks} the transfer matrix of $\omega_k$ has gap
$m_k\ge-\frac12\log\alpha(\beta_{W,k})$ on $\Omega_k^\perp$, and $\alpha$ is
increasing with $\alpha(0.348)\le0.9936$, so $m_k\ge m_0$. The vector
$\Psi_{k,u}$ is a unit vector orthogonal to $\Omega_k$, because $A_k$ is
centred, and $\mathbb T_k$ preserves $\Omega_k^\perp$, so
$\rho_k(u,\sigma)=\ip{\Psi_{k,u}}{\mathbb T_k^{\sigma/a_k}\Psi_{k,u}}\le
e^{-m_0\sigma/a_k}$. For the lower bound, $\rho_k(u,\sigma)\ge\rho_k(0,\sigma)$
by Proposition~\ref{prop:ratioexact}(ii), and Jensen's inequality for the
convex function $\lambda^{\sigma/a_k}$ and the probability measure $\nu_k$ of
the proof of Proposition~\ref{prop:ratioexact}(i) gives
$\rho_k(0,\sigma)=\int\lambda^{\sigma/a_k}d\nu_k\ge(\int\lambda\,d\nu_k)^{
\sigma/a_k}=\rho_k(0,a_k)^{\sigma/a_k}$, with $\rho_k(0,a_k)>0$ by
Proposition~\ref{prop:ratioexact}(i). The upper bound tends to zero as
$a_k\to0$, which gives triviality by Proposition~\ref{prop:ratioexact}(iii).
If $(\mathrm N_u)$ held along a tuning with $\beta_{W,k}\le0.348$ for
infinitely many $k$, the upper bound along those $k$ would contradict it.
\end{proof}

Writing $\rho_k(u,\sigma)=e^{-\varepsilon_k\sigma/a_k}$, the theorem says
$m_0\le\varepsilon_k\le-\log\rho_k(0,a_k)$: both ends are rates in lattice
units, and $(\mathrm N_u)$ asks for $\varepsilon_k=O(a_k)$. Reflection
positivity gives the positivity of the lower end, through the range of
$\mathbb T_k$, and the transfer-matrix gap gives the upper bound; neither
bears on the size of $\varepsilon_k/a_k$ except to exclude the range. The size
of $\rho_k(0,a_k)$ is not estimated here; any estimate of it at strong
coupling is in lattice units, and it is at most $e^{-m_0}$. The same holds for
every compact simple $G$ and couplings in $[0,\beta_1]$ with
$N\beta_1<\frac2{29}\kappa_G$, with $m_0=m_G(\beta_1)$ of
Theorem~\ref{thm:groups}; for fixed $\beta$ this is
Proposition~\ref{prop:treecritical}(i). So the strong-coupling range bears on
the continuum tuning only negatively: a tuning with a nontrivial limit leaves
it for good. That the tuning has to go to $\beta_W\to\infty$ is the
expectation from asymptotic freedom and is not proved here.

\emph{The cube estimate in the same range.} The hypothesis of
Theorem~\ref{thm:transfer} holds at fixed strong coupling with cubes of fixed
physical size, and with every $\alpha$.

\begin{proposition}\label{prop:cubecompatible}
\textup{(i)} Suppose $D(n_k,\alpha_k)$ holds at $\beta_k$ with $n_ka_k\le\ell$.
Then $\rho_k(u,\sigma)\le\alpha_k^{\sigma/(2\ell)}$ for every $u$ and
$\sigma$. Hence $(\mathrm N_u)$ with constant $c$ at $\sigma$ forces
$\alpha_k\ge c^{2\ell/\sigma}$ for large $k$, and the physical mass of
Theorem~\textup{\ref{thm:transfer}} obeys $m_*\le\sigma^{-1}\log(1/c)$.

\textup{(ii)} Let $G=\SU(2)$, $0\le\beta_W<\frac13$ fixed, $\ell>0$, and
$n_k=2\lfloor\ell/(2a_k)\rfloor$. For every $\alpha\in(0,1)$, $D(n_k,\alpha)$
holds at $\beta_W$ for all $k$ with $n_k\ge2$ and
$5\beta_W\le\alpha(1-3\beta_W)n_k$, and $n_ka_k\le\ell$. So the hypothesis of
Theorem~\textup{\ref{thm:transfer}} holds along the constant tuning, from
some $k$ on, with every $\alpha\in(0,1)$, while every limit of
Theorem~\textup{\ref{thm:flowlimit}} is trivial.
\end{proposition}

\begin{proof}
(i) By Theorem~\ref{thm:onescale} the gap of $\mathbb T_k$ on
$\Omega_k^\perp$ is at least $\log(1/\alpha_k)/(2n_k)\ge a_k\log(1/\alpha_k)
/(2\ell)$, and $\rho_k(u,\sigma)\le e^{-m_k\sigma/a_k}$ as in the proof of
Theorem~\ref{thm:strongratio}. The bound on $m_*$ is the case $\alpha_k=
\alpha$, since then $\alpha^{\sigma/(2\ell)}=e^{-m_*\sigma}$.

(ii) Proposition~\ref{prop:cubesmall} gives $D(n,\alpha)$ for every
$\alpha\ge\hat\alpha_n$, and $\hat\alpha_n\le5\beta_W/((1-3\beta_W)n)$.
Triviality is Theorem~\ref{thm:strongratio}.
\end{proof}

Part (i) shows that (D) is itself a triviality statement when its constant
improves along the tuning: if $\alpha_k\to0$ with $n_ka_k\le\ell$, every limit
is trivial. Along the constant tuning of part (ii) with $\beta_W>0$ this gives
$\rho_k(u,\sigma)\le(5\beta_W/((1-3\beta_W)n_k))^{\sigma/(2\ell)}$, a power of
$a_k$, from the cube estimate alone. Part (ii) shows that no argument that
uses (D) only through the hypothesis of Theorem~\ref{thm:transfer}, or through
Theorem~\ref{thm:onescale}, can give $(\mathrm N_u)$: that hypothesis is
satisfied by Wilson measures whose continuum limits are trivial. Statement
(D) of Sec.~\ref{sec:inputs} adds that $\beta\to\infty$ along the tuning, and an
implication that uses this and the weak-coupling structure besides (D) is not
excluded; it would use information that (D) does not contain.

\emph{Trial states.} The input is equivalent to the existence of states of
bounded physical energy with a fixed overlap with the packet.

\begin{lemma}\label{lem:trial}
Let $\mathbb T$ be self-adjoint with $0\le\mathbb T\le1$, let $a>0$ and let
$\Psi$ be a unit vector.

\textup{(a)} Let $\chi$ be a unit vector with $\ip\chi{(1-\mathbb T)\chi}\le
\kappa a$ and $|\ip\chi\Psi|\ge v>0$. Then for $\sigma\ge2a$,
\[
\ip\Psi{\mathbb T^{\sigma/a}\Psi}\ge\Bigl(v-\sqrt{\kappa\sigma/2}\Bigr)_+^2 ,
\]
and if $a\Lambda\le1$ with $\Lambda=8\kappa/v^2$, the spectral projection
$P=\mathbf1_{[e^{-a\Lambda},1]}(\mathbb T)$ has $\|P\Psi\|\ge v/2$.

\textup{(b)} Conversely, if $\ip\Psi{\mathbb T^{\sigma/a}\Psi}\ge c>0$ with
$\sigma/a\in\Z_{>0}$, put $\Lambda=\sigma^{-1}\log(2/c)$ and
$P=\mathbf1_{[e^{-a\Lambda},1]}(\mathbb T)$. Then $\chi=P\Psi/\|P\Psi\|$ is a
unit vector with $\ip\chi{(1-\mathbb T)\chi}\le a\Lambda$ and
$\ip\chi\Psi=\|P\Psi\|\ge(c/2)^{1/2}$. If $\mathbb T\Omega=\Omega$ and
$\Psi\perp\Omega$, then $\chi\perp\Omega$.
\end{lemma}

\begin{proof}
(a) Let $m=\sigma/(2a)\ge1$ and let $\nu_\chi$ be the spectral measure at
$\chi$. For $\lambda\in[0,1]$, $0\le1-\lambda^m\le m(1-\lambda)$ by
Bernoulli's inequality, so
\[
\|(1-\mathbb T^m)\chi\|^2=\int(1-\lambda^m)^2d\nu_\chi\le
m\int(1-\lambda)\,d\nu_\chi\le\frac{\kappa\sigma}2 .
\]
Hence $\|\mathbb T^m\Psi\|\ge|\ip{\mathbb T^m\chi}\Psi|\ge|\ip\chi\Psi|-
\|(1-\mathbb T^m)\chi\|\ge v-\sqrt{\kappa\sigma/2}$, and
$\ip\Psi{\mathbb T^{\sigma/a}\Psi}=\|\mathbb T^m\Psi\|^2$. For the projection,
$1-\lambda>1-e^{-a\Lambda}\ge a\Lambda/(1+a\Lambda)\ge a\Lambda/2$ off
$[e^{-a\Lambda},1]$, so $\|(1-P)\chi\|^2\le2\kappa/\Lambda=v^2/4$, and
$\|P\Psi\|\ge|\ip\chi{P\Psi}|\ge|\ip\chi\Psi|-\|(1-P)\chi\|\ge v/2$.

(b) With $\nu$ the spectral measure at $\Psi$,
$c\le\int\lambda^{\sigma/a}d\nu\le\|P\Psi\|^2+e^{-\sigma\Lambda}=\|P\Psi\|^2+
c/2$. On the range of $P$, $1-\mathbb T\le1-e^{-a\Lambda}\le a\Lambda$. Since
$P\Omega=\Omega$, $\ip\Omega{P\Psi}=\ip\Omega\Psi=0$.
\end{proof}

\begin{corollary}\label{cor:trial}
$(\mathrm N_u)$ holds if and only if there are $\kappa,v>0$ and unit vectors
$\chi_k$ in the reconstructed spaces of the $\omega_k$ such that, for all
large $k$,
\[
\ip{\chi_k}{(1-\mathbb T_k)\chi_k}\le\kappa a_k,\qquad
|\ip{\chi_k}{\Psi_{k,u}}|\ge v .
\]
Then $\rho_k(u,\sigma)\ge(v-\sqrt{\kappa\sigma/2})_+^2$ for $\sigma\ge2a_k$,
and the $\chi_k$ may be taken of the form $\Psi_{X_k}/\|\Psi_{X_k}\|$ for
gauge-invariant local functions $X_k$ at positive times, at the cost of
replacing $(\kappa,v)$ by $(2\kappa,v/2)$. If moreover $D(n_k,\alpha)$ holds
with $n_ka_k\le\ell$, then $m_*=\log(1/\alpha)/(2\ell)\le8\kappa/v^2$.
\end{corollary}

\begin{proof}
Sufficiency is Lemma~\ref{lem:trial}(a) with $\Psi=\Psi_{k,u}$, $a=a_k$, and
Proposition~\ref{prop:ratioexact}(ii) extends the bound from small $\sigma$ to
every $\sigma$. Necessity is Lemma~\ref{lem:trial}(b) with
$\kappa=\sigma^{-1}\log(2/c)$ and $v=(c/2)^{1/2}$. The vectors $\Psi_X$ with
$X$ local are dense (Appendix~\ref{app:transfer}), and both conditions are
continuous in $\chi_k$ for fixed $k$, $1-\mathbb T_k$ being bounded. Under
$D(n_k,\alpha)$, Theorem~\ref{thm:onescale} puts the spectral measure of
$\Psi_{k,u}\perp\Omega_k$ in $[0,e^{-a_km_*}]$; if $m_*>8\kappa/v^2$, the
projection of Lemma~\ref{lem:trial}(a) annihilates $\Psi_{k,u}$ for large $k$,
which is impossible.
\end{proof}

For $\chi_k=\Psi_{X_k}/\|\Psi_{X_k}\|$ the two conditions are statements about
lattice correlations:
\[
\begin{split}
&\omega_k\bigl(\vartheta(\bar X_k)X_k\bigr)-\omega_k\bigl(\vartheta(\bar
X_k)\tau_1X_k\bigr)\le\kappa a_k\,\omega_k\bigl(\vartheta(\bar X_k)X_k\bigr),\\
&\bigl|\omega_k\bigl(\vartheta(\bar X_k)\tau_{u/a_k}A_k\bigr)\bigr|^2\ge v^2\,
\omega_k\bigl(\vartheta(\bar X_k)X_k\bigr)\,C_k(2u).
\end{split}
\]
The first is an upper bound on a one-slab Dirichlet form, which is the
direction of variational and perturbative estimates and the opposite of a
mass gap; the second is a lower bound on one correlation. The choice
$\chi_k=\Psi_{k,u}$ is Proposition~\ref{prop:flowshift}(ii), and the order-two
tree and saturation bounds give it by Proposition~\ref{prop:treeenergy}(iii);
the corollary shows that the trial vector need not be the packet itself.

\emph{A soft component of the slice field.} For product packets the trial
vector can be built from a part of the slice field of
Proposition~\ref{prop:sliceratio}, and the conditions become one first-step
bound for that part and one bound for the rest at the earliest time of the
packet. Let $f_0=g\otimes h$ with $g\ge0$ supported in $[t_0,t_1]$, and let
$u_k$, $n_0$, $n_1$ be as in Proposition~\ref{prop:sliceratio}.

\begin{theorem}\label{thm:softhard}
Suppose that for all large $k$ there is a decomposition
$u_k=u^{\mathrm s}_k+u^{\mathrm h}_k$ with $\mathbb T_k^{n_0}u^{\mathrm s}_k\ne0$
and, for constants $\kappa>0$ and $\theta\in[0,1)$ with $\kappa a_k\le\frac12$,
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=*]
\item $\ip{u^{\mathrm s}_k}{(1-\mathbb T_k)u^{\mathrm s}_k}\le\kappa a_k
\|u^{\mathrm s}_k\|^2$;
\item $\|\mathbb T_k^{n_0}u^{\mathrm h}_k\|\le\theta e^{-2\kappa(t_1-t_0)}
\|\mathbb T_k^{n_0}u^{\mathrm s}_k\|$.
\end{enumerate}
Then the hypothesis of Corollary~\textup{\ref{cor:trial}} holds for $u=0$
with $\kappa e^{4\kappa(t_1-t_0)}$ in place of $\kappa$ and
$v=(1-\theta)/(1+\theta)$; in particular $(\mathrm N_0)$ holds and
\[
\frac{C_k(\sigma)}{C_k(0)}\ge\Bigl(\frac{1-\theta}{1+\theta}-
\sqrt{\tfrac12\kappa\sigma e^{4\kappa(t_1-t_0)}}\Bigr)_+^2
\]
for $\sigma\ge2a_k$.
\end{theorem}

\begin{proof}
By the proof of Proposition~\ref{prop:sliceratio},
$\Psi_{A_k}=W(\mathbb T_k)u_k$ with $W(\lambda)=\sum_nw_n\lambda^n$, $w_n\ge0$,
$w_n=0$ unless $n_0\le n\le n_1$, and $\|w\|_1\lambda^{n_1}\le W(\lambda)\le
\|w\|_1\lambda^{n_0}$ on $[0,1]$, with $\|w\|_1>0$ because $C_k(0)>0$. Write
$\nu$ for the spectral measure at $u^{\mathrm s}_k$ and
$y=\mathbb T_k^{n_0}u^{\mathrm s}_k$. For a probability measure, a
nondecreasing and a nonincreasing function have $\int fg\le\int f\int g$,
because $\iint(f(x)-f(x'))(g(x)-g(x'))\le0$; with $f=\lambda^{2n_0}$,
$g=1-\lambda$ and (S1),
\[
\int\lambda^{2n_0}(1-\lambda)\,d\nu\le\kappa a_k\|y\|^2 .
\]
So $y$ satisfies (S1) as well, and Jensen's inequality for $\lambda^{2j}$,
$j=n_1-n_0$, gives $\|\mathbb T_k^jy\|^2\ge\|y\|^2(1-\kappa a_k)^{2j}\ge
\|y\|^2e^{-4\kappa(t_1-t_0)}$, since $\log(1-x)\ge-2x$ on $[0,\frac12]$ and
$a_kj\le t_1-t_0$. Hence
\[
\|W(\mathbb T_k)u^{\mathrm s}_k\|\ge\|w\|_1\|\mathbb T_k^{n_1}u^{\mathrm s}_k\|
\ge\|w\|_1e^{-2\kappa(t_1-t_0)}\|y\| ,
\]
while $\|W(\mathbb T_k)u^{\mathrm h}_k\|\le\|w\|_1\|\mathbb T_k^{n_0}
u^{\mathrm h}_k\|\le\theta\|W(\mathbb T_k)u^{\mathrm s}_k\|$ by (S2). Let
$\chi_k=W(\mathbb T_k)u^{\mathrm s}_k/\|W(\mathbb T_k)u^{\mathrm s}_k\|$. Its
energy is
\[
\frac{\int W^2(1-\lambda)\,d\nu}{\int W^2d\nu}\le
\frac{\|w\|_1^2\kappa a_k\|y\|^2}{\|w\|_1^2e^{-4\kappa(t_1-t_0)}\|y\|^2}
=\kappa a_ke^{4\kappa(t_1-t_0)} ,
\]
and with $r=\|W(\mathbb T_k)u^{\mathrm h}_k\|/\|W(\mathbb T_k)u^{\mathrm s}_k\|
\le\theta$ its overlap with $\Psi_k=\Psi_{A_k}/\|\Psi_{A_k}\|$ is at least
$(1-r)/(1+r)\ge(1-\theta)/(1+\theta)$. Corollary~\ref{cor:trial} gives the
rest.
\end{proof}

Condition (S1) asks for a soft component of the slice field whose first-step
energy is bounded in physical units. Remark~\ref{rem:compositeslice} shows why
the whole slice field is not a candidate: at next order its first-step energy
grows like $\log(\sqrt\tau/a_k)$, through a hard component of norm of order
$g^2$. Condition (S2) asks that this hard component, propagated to the
earliest time $t_0$ of the packet, be a fixed fraction of the soft part.
For the free field of Remark~\ref{rem:freeslice}, (S1) holds with
$u^{\mathrm h}_k=0$: since $(1-e^{-a_k\omega})/a_k\le\omega\le
a_k^{-1}\sinh(a_k\omega)$, the first-step energy
$\ip{u_k}{(1-\mathbb T_k)u_k}/(a_k\|u_k\|^2)$ has a numerator whose
integrand is at most a multiple of $e^{-8t_f|p|^2/\pi^2}$, and a denominator $D_k(0)$ with a positive limit, as
in that remark. For the unflowed magnetic energy the whole slice field
violates (S1) by a factor of order $1/a_k$, and the decomposition has to
separate its hard modes. Both conditions concern energies of order $1/a_k$ at
physical times below $t_0$; they are ultraviolet statements, the subject of a
renormalisation group analysis between the scales $a_k$ and
$t_0$~\cite{Bal84a,Bal85a,Bal89b}, and they are not proved here. By
Corollary~\ref{cor:trial} the trial-state condition is the least hypothesis
that gives $(\mathrm N_u)$, since it is also necessary; by
Proposition~\ref{prop:cubecompatible}(ii) it is not a consequence of the cube
estimate in the form used by Theorem~\ref{thm:transfer}; and (S1)--(S2) are
its form for the slice field.

\begin{remark}\label{rem:independence}
There is no circularity between $(\mathrm N_u)$ and (D). The proofs of
Proposition~\ref{prop:ratioexact}, Lemma~\ref{lem:trial},
Corollary~\ref{cor:trial} and Theorem~\ref{thm:softhard} use reflection
positivity, the transfer matrix and the spectral theorem only, and
Theorem~\ref{thm:flowlimit}(i)--(iv), including the renormalisation
$Z_k=C_k(0)^{-1/2}$, does not use (D). Conversely, Theorems~\ref{thm:onescale}
and~\ref{thm:transfer} use no lower bound on any correlation. The two
statements are opposite inequalities on the same spectral measures: (D)
bounds $\rho_k$ from above by $e^{-m_*\sigma}$, $(\mathrm N_u)$ from below.
Their joint validity requires only the compatibility relations
$\alpha\ge c^{2\ell/\sigma}$, $m_*\le\sigma^{-1}\log(1/c)$ and
$m_*\le8\kappa/v^2$ of Proposition~\ref{prop:cubecompatible} and
Corollary~\ref{cor:trial}, all of them statements in physical units. Neither
implies the other. Strong-coupling Wilson measures satisfy the hypothesis of
Theorem~\ref{thm:transfer} and violate $(\mathrm N_u)$
(Proposition~\ref{prop:cubecompatible}(ii)). In the free abelian theory the
quadratic approximation of the forest gauge violates (D) at every size and
stiffness (Proposition~\ref{prop:gaussforest}), while the zero-momentum packet
of the magnetic energy has slice ratios with positive limits
(Remark~\ref{rem:compositeslice}) and so satisfies $(\mathrm N_0)$ by
Proposition~\ref{prop:sliceratio}(iii); (D) depends on the gauge and
$(\mathrm N_u)$ does not. Theorem~\ref{thm:higher}(iv) derives $(\mathrm N_0)$
from the order-two cases of (T1) and (T2), and
Proposition~\ref{prop:treecritical} shows that those cases fail wherever the
lattice gap is bounded below, in particular in the strong-coupling range,
where the hypothesis of Theorem~\ref{thm:transfer} holds.
\end{remark}

\subsection{Slab energies of local fields}\label{ssec:slabenergy}

This subsection tests the first condition of Corollary~\ref{cor:trial}
against the most direct estimate for it: a pointwise bound on the change of a
gauge-invariant function of one slice in one time step by the time-like
plaquettes, combined with an upper bound on the plaquette energy. Both bounds
are proved with explicit constants. The combination cannot give the
condition along any tuning with $a_k\beta_k\to0$, whatever the trial
function, and the one-loop tuning is of this kind.

Let $G\subset\mathrm U(N)$ be a closed subgroup, let $|M|^2=\Tr(M^*M)$ be the
Frobenius norm, so that $|gMh|=|M|$ for $g,h\in G$, and put $s_p=1-N^{-1}
\ReTr U_p$, so that $|U_p-I|^2=2Ns_p$. Write $U_{(y,\mu)}$ for the link from
$y$ to $y+\hat\mu$, with $\mu=0$ the time direction. Let $\omega$ be a state
as in Appendix~\ref{app:transfer}, with transfer matrix $\mathbb T$, and let
$\varepsilon_\omega=\sup_p\omega(s_p)$, which is $\omega(s_p)$ for every
plaquette $p$ when $\omega$ is invariant under translations and the
hypercubic group. A \emph{slice function} is a function
$X$ of the spatial links of the slice $x_0=0$ that depends only on the links
of a finite set $E$, is invariant under the gauge transformations of that
slice, and satisfies
\[
|X(U)-X(V)|\le\sum_{e\in E}L_e|U_e-V_e|
\]
with constants $L_e\ge0$; put $\Lambda(X)=\sum_{e\in E}L_e$. For a spatial link
$e=((0,x),i)$ let $p_e$ be the time-like plaquette with lower edge $e$, with
holonomy
\[
U_{p_e}=U_{((0,x),i)}U_{((0,x+\hat\imath),0)}U_{((1,x),i)}^{-1}
U_{((0,x),0)}^{-1}.
\]

\begin{lemma}\label{lem:slabdirichlet}
Let $X$ be a bounded slice function.

\textup{(i)} $\ip{\Psi_X}{(1-\mathbb T)\Psi_X}=\frac12\omega(|\tau_1X-X|^2)$,
and both sides are unchanged when a constant is added to $X$.

\textup{(ii)} Pointwise, $|\tau_1X-X|\le\sum_{e\in E}L_e|U_{p_e}-I|$.

\textup{(iii)} $\ip{\Psi_X}{(1-\mathbb T)\Psi_X}\le N\Lambda(X)^2
\varepsilon_\omega$.
\end{lemma}

\begin{proof}
(i) The reflection $\vartheta$ in the plane $x_0=0$ fixes the spatial links
of that slice, so $\vartheta(\bar X)=\bar X$ and $\|\Psi_X\|^2=\omega(|X|^2)$.
As in the proof of Proposition~\ref{prop:sliceratio}, $\Psi_{\tau_1X}=
\mathbb T\Psi_X$, so $\ip{\Psi_X}{\mathbb T\Psi_X}=\omega(\bar X\tau_1X)$, a
real number because $\mathbb T$ is self-adjoint. Translation invariance gives
$\omega(|\tau_1X|^2)=\omega(|X|^2)$, hence
\[
\omega(|\tau_1X-X|^2)=2\omega(|X|^2)-2\omega(\bar X\tau_1X)=
2\ip{\Psi_X}{(1-\mathbb T)\Psi_X} .
\]
The right side of the identity depends on $X$ only through $\tau_1X-X$.

(ii) For a site $x$ of the slice put $g(x)=U_{((0,x),0)}$, and for
$e=((0,x),i)$ put $V_e=g(x)U_{((1,x),i)}g(x+\hat\imath)^{-1}$. The function
$\tau_1X$ is $X$ evaluated on the links $U_{((1,x),i)}$ in place of
$U_{((0,x),i)}$, and gauge invariance under $g$ gives $\tau_1X(U)=X(V)$.
Hence $|\tau_1X-X|\le\sum_eL_e|V_e-U_e|$. Now $|V_e-U_e|=|U_e^{-1}V_e-I|$,
and $U_e^{-1}V_e=U_e^{-1}U_{p_e}^{-1}U_e$, so $|V_e-U_e|=|U_{p_e}^{-1}-I|=
|U_{p_e}-I|$.

(iii) By (i), (ii) and the Cauchy--Schwarz inequality,
\[
\ip{\Psi_X}{(1-\mathbb T)\Psi_X}\le\frac12\Lambda(X)\sum_eL_e\,\omega
(|U_{p_e}-I|^2)\le N\Lambda(X)^2\varepsilon_\omega . \qedhere
\]
\end{proof}

The plaquette energy of Lemma~\ref{lem:wilsonZ} carries a factor
$\log\beta_W$. It comes from the lower bound on the partition function alone;
an upper bound in temporal gauge removes it.

\begin{proposition}\label{prop:energybeta}
Let $G=\SU(2)$ and let $\mu_L$ be the Wilson measure on $\Lambda_L=(\Z/L\Z)^4$
of Lemma~\textup{\ref{lem:wilsonZ}}, with $L\ge2$ and $\beta_W\ge1$. Then
$\varepsilon_L=\E_{\mu_L}s_p$ satisfies
\[
\varepsilon_L\le\frac1{\beta_W}\Bigl(K_1+\frac{K_2}{L^4}+\frac{15}{16}\Bigl(
\frac1L+\frac1{3L^4}\Bigr)\log\beta_W+\frac{K_3}{\beta_W}\Bigr)
\]
with $K_1=3.7148$, $K_2=0.4699$ and $K_3=0.149$. In particular every limit as
$L\to\infty$ of the measures $\mu_L$ along a subsequence, on the local
functions, has $\varepsilon\le(K_1+K_3/\beta_W)/\beta_W$.
\end{proposition}

\begin{proof}
Write $\beta=\beta_W$, $Z(\beta)=\int e^{-\beta S}dU$ with $S=\sum_ps_p$, and
$\theta\in[0,\pi]$ for the angle of an element $\cos\theta\,I+\sin\theta\,J$
of $\SU(2)$; it has Haar density $\frac2\pi\sin^2\theta$ (Lemma~\ref{lem:haarsu2}), it is a
bi-invariant distance from $I$, and $\frac12\Tr U=\cos\theta$. The measure
$\mu_L$ is invariant under the translations and the hypercubic group of the
torus, so $\E_{\mu_L}S=6L^4\varepsilon_L$.

\emph{Convexity.} The function $\log Z$ is convex with derivative
$-\E_{\mu_L}S$ at $\beta$, so for $0<\lambda<1$
\[
6L^4(1-\lambda)\beta\,\varepsilon_L\le\log Z(\lambda\beta)-\log Z(\beta) .
\]

\emph{Upper bound.} The integrand is gauge invariant, so the time links
$U_{((t,x),0)}$ with $0\le t\le L-2$, which form a forest, may be set to $I$
without changing $Z$; this is the substitution $U\mapsto U^g$ with $g$ built
along each tree from its root, which preserves the Haar measure. Drop the
spatial plaquettes and the time-like plaquettes between the times $L-1$ and
$0$, whose weights are at most $1$. For each spatial link $(x,i)$ the
remaining weights are $\prod_{t=0}^{L-2}f(V_tV_{t+1}^{-1})$ with
$V_t=U_{((t,x),i)}$ and $f(U)=e^{-\beta(1-\frac12\Tr U)}$; integrating
$V_0,\dots,V_{L-2}$ in turn, each integral is $z(\beta)=\int f\,dU$ by the
invariance of the Haar measure. Hence $Z(\beta)\le z(\beta)^{3L^3(L-1)}$.
With $y=\sin(\theta/2)$,
\begin{align*}
z(\beta)&=\frac2\pi\int_0^\pi e^{-\beta(1-\cos\theta)}\sin^2\theta\,d\theta\\
&=\frac{16}\pi\int_0^1e^{-2\beta y^2}y^2\sqrt{1-y^2}\,dy\le
\sqrt{\frac2\pi}\,\beta^{-3/2},
\end{align*}
by $\sqrt{1-y^2}\le1$ and $\int_0^\infty e^{-2\beta y^2}y^2dy=\frac{\sqrt\pi}4
(2\beta)^{-3/2}$.

\emph{Lower bound.} Fix a spanning tree of $\Lambda_L$ and set its $L^4-1$
links to $I$, again without changing $Z$; $3L^4+1$ links remain. Let $0<\delta
\le\pi/2$ and let $\nu$ be the Haar measure restricted to $\{\theta\le\delta\}$
and normalised. Since $\sin t/t$ decreases on $(0,\pi)$,
\[
\frac2\pi\int_0^\delta\sin^2t\,dt\ge\frac{2\delta^3}{3\pi}\Bigl(\frac{\sin
\delta}\delta\Bigr)^2 .
\]
By Jensen's inequality for the product of the measures $\nu$ on the remaining
links, $\log Z(\beta)\ge(3L^4+1)\log\frac{2\delta^3}{3\pi}(\frac{\sin\delta}
\delta)^2-\beta\sum_p\E_\nu s_p$. The set $\{\theta\le\delta\}$ is invariant
under conjugation and inversion, so $\E_\nu U=mI$ and $\E_\nu U^{-1}=mI$ with
$m=\E_\nu\cos\theta\in[0,1]$. A plaquette has at most four links off the
tree, independent under $\nu$, so $\E_\nu\frac12\Tr U_p=m^j$ with $j\le4$ and
$\E_\nu s_p=1-m^j\le4(1-m)\le2\E_\nu\theta^2$. With $w(t)=\sin^2t/t^2$
nonincreasing and $t^2$ increasing, Chebyshev's inequality for the measure
proportional to $t^2dt$ on $[0,\delta]$ gives $\E_\nu\theta^2=\int_0^\delta
t^2w\,t^2dt/\int_0^\delta w\,t^2dt\le\frac35\delta^2$. Hence $\E_\nu s_p\le
\frac65\delta^2$.

\emph{The constants.} Take $\lambda=\frac15$ and $\delta^2=c/\beta$ with
$c=\frac58$, so that $\delta^2\le\frac58<\pi^2/4$. Dividing by
$6L^4(1-\lambda)\beta$ and collecting the terms in $\log\beta$ gives the
bound, with
\begin{gather*}
K_1=\tfrac54\Bigl(\tfrac14\log\tfrac2\pi-\tfrac34\log\lambda-\tfrac12\log
\tfrac2{3\pi}-\tfrac34\log c+\tfrac65c\Bigr),\\
K_2=\tfrac5{24}\Bigl(-\log\tfrac2{3\pi}-\tfrac32\log c\Bigr),
\end{gather*}
after dropping the term $-\frac5{8L}(\frac12\log\frac2\pi-\frac32\log
\lambda)$, which is negative. The factor $(\sin\delta/\delta)^2$ contributes
at most $\frac54(1+\frac1{48})\frac{y}{1-y}$ with $y=\delta^2/6\le c/(6\beta)$,
by $\sin\delta/\delta\ge1-y$ and $-\log(1-y)\le y/(1-y)$, which is at
most $K_3/\beta$ inside the bracket. With $\lambda=\frac15$ and $c=\frac58$
the logarithms collect to
\begin{gather*}
K_1=\tfrac54\bigl(2\log2+\tfrac12\log3+\tfrac14\log\pi+\tfrac34\bigr),\\
K_2=\tfrac5{24}\bigl(\tfrac72\log2+\log3+\log\pi-\tfrac32\log5\bigr),
\end{gather*}
and $\frac54\cdot\frac{49}{48}\cdot\frac{c/6}{1-c/6}=\frac{1225}{8256}<
0.1484$. The series $2\operatorname{artanh}x=2\sum_{k\ge0}x^{2k+1}/(2k+1)$,
whose tail after any term is at most the next term divided by $1-x^2$,
applied to $\log2=2\operatorname{artanh}\frac13$, $\log\frac32=2\operatorname
{artanh}\frac15$ and $\log\frac54=2\operatorname{artanh}\frac19$, gives
$\log2<0.6931472$, $\log3<1.0986123$ and $\log5>1.6094379$. With $\pi<3.1416$
and $\log(1+x)\le x-\frac{x^2}2+\frac{x^3}3$ at $x=0.0472$, $\log\pi<\log3+
0.046122<1.144735$. Hence $K_1<3.71474$ and $K_2<0.46984$. At fixed $\lambda$ the
value $c=\frac58$ minimises $K_1$. The last claim holds because $s_p$ is a local
function.
\end{proof}

For comparison, Lemma~\ref{lem:wilsonZ} gives the bound $(\log\beta_W+
4.9082)/\beta_W$ for $\varepsilon_L$, which is larger at every $\beta_W\ge1$
in the limit $L\to\infty$.
With Lemma~\ref{lem:slabdirichlet}, a slice function at a limit state of
Proposition~\ref{prop:energybeta} has
\[
\ip{\Psi_X}{(1-\mathbb T)\Psi_X}\le\frac{2\Lambda(X)^2}{\beta_W}\Bigl(K_1+
\frac{K_3}{\beta_W}\Bigr),
\]
a bound of order one in lattice units at bounded $\Lambda(X)$. Whether it can
serve as the first condition of Corollary~\ref{cor:trial} depends on the
variance of $X$ alone, and the next proposition shows that it cannot along
the tunings of interest.

\begin{proposition}\label{prop:lipobstruction}
Let $X$ be a real bounded slice function with $\Var_\omega X>0$, and let
$\chi=\Psi_{X-\omega(X)}/\|\Psi_{X-\omega(X)}\|$.

\textup{(i)} $\Var_\omega X\le N\Lambda(X)^2$. Hence the bound of
Lemma~\textup{\ref{lem:slabdirichlet}(iii)} for $\ip\chi{(1-\mathbb
T)\chi}$, which is $N\Lambda(X)^2\varepsilon_\omega/\Var_\omega X$, is at least
$\varepsilon_\omega$.

\textup{(ii)} Let $G=\SU(2)$ and let $\omega_k$ be states as in
Appendix~\textup{\ref{app:transfer}} that are Wilson Gibbs states at $\beta_k$
in the sense of Sec.~\textup{\ref{ssec:uniform}}. If that bound
gives the first condition of Corollary~\textup{\ref{cor:trial}} with a
constant $\kappa$, then $(4\beta_k+1)a_k\ge1/\kappa$. Along a tuning with
$a_k\beta_k\to0$, no choice of slice functions $X_k$ gives that condition
through Lemma~\textup{\ref{lem:slabdirichlet}(iii)}.

\textup{(iii)} Let the Lie algebra $\g$ of $G$ have trivial centre. If $X$,
as a function on $G^E$, is differentiable at the configuration with every
link equal to $I$, its differential there vanishes.
\end{proposition}

\begin{proof}
(i) For any two configurations $U$ and $V$,
\[
|X(U)-X(V)|\le\Lambda(X)\max_e|U_e-V_e|\le2\sqrt N\Lambda(X),
\]
since $|U_e|=|V_e|=\sqrt N$. A real random
variable with values in an interval of length $\ell$ has variance at most
$\ell^2/4$. By Lemma~\ref{lem:slabdirichlet}(i), $\ip\chi{(1-\mathbb T)\chi}=
\ip{\Psi_X}{(1-\mathbb T)\Psi_X}/\Var_\omega X$, since $\|\Psi_{X-\omega(X)}
\|^2=\omega(|X-\omega(X)|^2)$.

(ii) By (i) the bound is at least $\varepsilon_{\omega_k}$, which is at least
$1/(4\beta_k+1)$ by Proposition~\ref{prop:plaqvar}. If it is at most $\kappa
a_k$, then $1\le\kappa a_k(4\beta_k+1)$.

(iii) A constant gauge transformation $h$ on the slice gives $X(hUh^{-1})=
X(U)$. For $A=(A_e)\in\g^E$ let $\phi(A)$ be the derivative of
$t\mapsto X((e^{tA_e})_e)$ at $t=0$; $\phi$ is linear, and
$\phi(\mathrm{Ad}_hA)=\phi(A)$ for $h\in G$. Averaging over the Haar measure,
$\phi(A)=\phi(\bar A)$ with $\bar A_e=\int\mathrm{Ad}_hA_e\,dh$. Each $\bar A_e$
is invariant under $\mathrm{Ad}_G$, hence commutes with $\g$, and so vanishes.
The curves $t\mapsto e^{tA_e}$ span the tangent space at $I$.
\end{proof}

The one-loop tuning has $\beta_W=\frac{11}{3\pi^2}\log(1/a)+O(1)$ for $\SU(2)$, and the two-loop tuning adds a term of order $\log\log(1/a)$ (Remark~\ref{rem:twoloop}), so $a_k\beta_k\to0$ along either, and Proposition~\ref{prop:lipobstruction}(ii)
applies. Part (i) shows where the loss lies: the bound of
Lemma~\ref{lem:slabdirichlet}(iii) is first order in the time-like plaquettes,
and it gives an energy at most $\kappa a$ only if the variance of $X$ is at
least the fraction $\varepsilon_\omega/(\kappa a)$ of its largest possible
value $N\Lambda(X)^2$. Part (iii) shows that a gauge-invariant function has no
first-order term at the configuration with all links $I$. If $X$ is
continuously differentiable, its local Lipschitz constants at configurations
within distance $r$ of that configuration, or of a gauge transform of it, tend
to $0$ with $r$, while the bound of Lemma~\ref{lem:slabdirichlet}(ii) uses the
global constants $L_e$.

The bound does give the trial-state condition in the opposite regime, at the
cost of a lower bound on a variance and on one correlation, which are the
infrared content of $(\mathrm N_u)$.

\begin{corollary}\label{cor:lipreduction}
Let $G=\SU(2)$, let $\omega_k$ be states as in
Appendix~\textup{\ref{app:transfer}} that are limits as in
Proposition~\textup{\ref{prop:energybeta}} at $\beta_k\ge1$, and let $X_k$ be real
slice functions with $X_k^c=X_k-\omega_k(X_k)$. Suppose that there are
$\nu,v>0$ such that for all large $k$
\begin{gather*}
\Var_{\omega_k}X_k\ge2\nu\Lambda(X_k)^2,\\
\omega_k\bigl(X_k^c\,\tau_{u/a_k}A_k\bigr)^2\ge v^2\,\Var_{\omega_k}X_k\,
C_k(2u) .
\end{gather*}
If moreover $a_k\beta_k\ge\kappa_0>0$ for all large $k$, then $(\mathrm N_u)$
holds, and $\rho_k(u,\sigma)\ge(v-\sqrt{\kappa\sigma/2})_+^2$ for
$\sigma\ge2a_k$, with $\kappa=(K_1+K_3)/(\nu\kappa_0)$.
\end{corollary}

\begin{proof}
The vector $\chi_k=\Psi_{X_k^c}/\|\Psi_{X_k^c}\|$ is a unit vector with
$\|\Psi_{X_k^c}\|^2=\Var_{\omega_k}X_k$. By Lemma~\ref{lem:slabdirichlet} and
Proposition~\ref{prop:energybeta}, since $\beta_k\ge1$ and $a_k\beta_k\ge\kappa_0$,
\[
\ip{\chi_k}{(1-\mathbb T_k)\chi_k}\le\frac{2\Lambda(X_k)^2(K_1+K_3)}
{\beta_k\Var_{\omega_k}X_k}\le\frac{K_1+K_3}{\nu\beta_k}\le\kappa a_k .
\]
Since $X_k$ is a real function of the slice $x_0=0$, $\vartheta(X_k^c)=X_k^c$
and $\ip{\chi_k}{\Psi_{k,u}}=\omega_k(X_k^c\tau_{u/a_k}A_k)/(\Var_{\omega_k}
X_k\,C_k(2u))^{1/2}$, whose modulus is at least $v$. Corollary~\ref{cor:trial}
gives the rest.
\end{proof}

The hypotheses of Corollary~\ref{cor:lipreduction} are not proved here. The
first asks that $X_k$ take values spread over a fixed fraction of the range
allowed by its Lipschitz constants, at couplings where the plaquettes are of
size $\beta_k^{-1/2}$; the second is a lower bound on one correlation at
physical distance. Together with Proposition~\ref{prop:lipobstruction}, the
corollary locates the estimate: the upper bound on the slab energy that
reflection positivity and the plaquette energy provide is of order
$\beta_k^{-1}$ in lattice units, it meets the scale $a_k$ only where
$a_k\beta_k$ is bounded below, and even there it transfers the whole of
$(\mathrm N_u)$ to lower bounds on a variance and on an overlap.

\subsection{The axioms for the flowed fields}\label{ssec:osaxioms}

Statement (E) asks for more than the nontriviality of
Sec.~\ref{ssec:ratiocube}. This subsection determines, for the spatially
flowed fields of Sec.~\ref{ssec:higher}, which of the Osterwalder--Schrader
axioms follow from the hypothesis of Theorem~\ref{thm:transfer} once the
higher renormalised correlations are bounded, and which further statements
are needed. Three are needed; together they suffice, and each is necessary:
a uniform moment bound (M), which contains $(\mathrm N_0)$; invariance under
one spatial rotation of infinite order (W); and coincidence of the
subsequential limits (U). The spatial flow leaves at most the symmetry
$\mathrm O(3)\times\mathrm O(1)$ of space and time reflection, and Gaussian
examples show that neither (W) nor (U) follows from the gap, reflection
positivity, the lattice symmetries and the tree bounds.

The notation is that of Sec.~\ref{ssec:higher}: $\Phi$ is a bounded real
gauge-invariant function of finitely many spatial links of the slice
$\{x_0=0\}$, continuous in them, $\varphi_k(x)=\Phi_x\circ\Phi_{s_k}$ with
$s_k=\tau/a_k^2$, $A_k(f)$ is the centred packet of $f\in C_c(\R^4)$, $f_0$ is
a fixed nonzero function supported in $\{t>0\}$, $C_k(0)>0$ and
$Z_k=C_k(0)^{-1/2}$. Let $W_3$ be the group of the $48$ signed permutations of
the spatial coordinates, $\theta(t,\mathbf x)=(-t,\mathbf x)$, and $\Gamma$ the
group of order $96$ generated by $W_3$ and $\theta$, the subgroup of the
hyperoctahedral group $B_4$ that preserves the time axis. We assume that
$\Phi$ is invariant under the action of $W_3$ on the links of the slice that
fixes the site $0$. Averaging $\Phi$ over $W_3$ achieves this; the sum of
$N-\ReTr U_p$ over the twelve spatial plaquettes $p$ with a corner at $0$ is
an example.

Throughout, the states $\omega_k$ at $\beta_k$ satisfy the hypothesis of
Theorem~\ref{thm:transfer}: $D(n_k,\alpha)$ holds with $n_ka_k\le\ell$. By
Theorem~\ref{thm:onescale} and Proposition~\ref{prop:state}, each
$\omega_k$ is the restriction of the unique Gibbs measure of $\gamma^F$, is
the free-boundary limit along every exhaustion of $\Z^4$, is invariant under
translations and the hypercubic group and is reflection positive, and its
transfer matrix has gap at least $\log(1/\alpha)/(2n_k)\ge m_*a_k$ on
$\Omega_k^\perp$, with $m_*=\log(1/\alpha)/(2\ell)$. The infinite-volume
state is therefore unique at each $k$, and the only non-uniqueness left is
in the limit $k\to\infty$. The spatial flow commutes with $\Gamma$
(Proposition~\ref{prop:spatialflow}(i) and the proof of
Theorem~\ref{thm:osaxioms}(ii)) but not with the elements of $B_4$ that
exchange time with a spatial axis, so $\Gamma$, not $B_4$, is the lattice
symmetry of the flowed packets.

\begin{enumerate}[label=\textup{(M)},leftmargin=*]
\item \emph{Moment bound.} For every $n\ge1$ and every cube $Q\subset\R^4$
there are $M_n(Q)<\infty$ and $k_0$ such that
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le
M_n(Q)\prod_{j=1}^n\|f_j\|_\infty
\]
for all $k\ge k_0$ and all $f_j\in C_c(\R^4)$ supported in $Q$.
\end{enumerate}

By Theorem~\ref{thm:higher}(i), (T1)--(T3) imply (M). The case $n=2$ of (M)
is not the bound of Theorem~\ref{thm:flowlimit}(i), which concerns reflected
pairs of translates of $f_0$ and holds by reflection positivity alone; (M)
concerns all test functions in $Q$, including those closer to the
reflection plane than $f_0$, and it implies $(\mathrm N_0)$
(Theorem~\ref{thm:osaxioms}(v)). By Remark~\ref{rem:markov}, no bound on the
two-point functions gives (M) for $n=4$.

A \emph{polynomial} is a finite formal sum $P=\sum_\beta c_\beta
\prod_{j=1}^{n_\beta}f_{\beta,j}$ with $c_\beta\in\C$ and $f_{\beta,j}\in
C_c(\R^4)$; its lattice version is $P_k=\sum_\beta c_\beta\prod_jZ_k
A_k(f_{\beta,j})$, and for a family $S=(S_n)$ with $S_0=1$ we put
$S(P)=\sum_\beta c_\beta S_{n_\beta}(f_{\beta,1},\dots,f_{\beta,n_\beta})$.
The polynomials $\bar P$, $\theta P$, $\tau_yP$ and $gP$ are obtained by
replacing every $f_{\beta,j}$ by $\overline{f_{\beta,j}}$,
$f_{\beta,j}\circ\theta$, $f_{\beta,j}(\cdot-y)$ and $f_{\beta,j}\circ
g^{-1}$, products of polynomials are formal products, and $P$ is \emph{at
positive times} if every $f_{\beta,j}$ is supported in $\{t>0\}$. We write
$\Psi(f_0)$ for $\Psi(P)$ with $P=f_0$.

\begin{theorem}\label{thm:osaxioms}
Assume the hypothesis of Theorem~\textup{\ref{thm:transfer}} and
\textup{(M)}, with $\Phi$ real and $W_3$-invariant. Every sequence of $k$
has a subsequence along which the following hold.

\textup{(i)} For all $n$ and all $f_j\in C_c(\R^4)$ the limit
\[
S_n(f_1,\dots,f_n)=\lim_k\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)
\]
exists. Each $S_n$ is symmetric and multilinear, bounded by
$M_n(Q)\prod_j\|f_j\|_\infty$ on functions supported in a cube $Q$, and a
distribution on $(\R^4)^n$; $S_1=0$.

\textup{(ii)} Each $S_n$ is invariant under the translations of $\R^4$ and
under $\Gamma$: $S_n(f_1\circ g^{-1},\dots,f_n\circ g^{-1})=S_n(f_1,\dots,
f_n)$ for $g\in\Gamma$. Moreover $S(\bar P)=\overline{S(P)}$.

\textup{(iii)} $S(\theta\bar P\cdot P)\ge0$ for every polynomial $P$ at
positive times. The completion of the quotient of these polynomials by the
null space of this form is a Hilbert space $\mathcal H$ with vectors
$\Psi(P)$, $\ip{\Psi(P)}{\Psi(P')}=S(\theta\bar P\cdot P')$, and
$\Omega=\Psi(1)$.

\textup{(iv)} There are a self-adjoint $H\ge0$ with $\Psi(\tau_{(t,0)}P)=
e^{-tH}\Psi(P)$ for $t\ge0$, a strongly continuous unitary representation
$U$ of $\R^3$ with $\Psi(\tau_{(0,x)}P)=U(x)\Psi(P)$, and a unitary
representation $V$ of $W_3$ with $\Psi(gP)=V(g)\Psi(P)$. They commute with
$H$, $V(g)U(x)V(g)^{-1}=U(gx)$, $H\Omega=0$, and $U$ and $V$ fix $\Omega$.

\textup{(v)} $\Psi(f_0)$ is a unit vector orthogonal to $\Omega$, there is a
dyadic $\sigma>0$ with $C_k(\sigma)\ge\frac12C_k(0)$ for all large $k$, and
$(\mathrm N_0)$ holds.

\textup{(vi)} $\sigma(H)\subset\{0\}\cup[m_*,\infty)$ and $\ker H=\C\Omega$.
For polynomials $P,P'$ at positive times and $t\ge0$,
\[
\begin{split}
&\bigl|S(\theta\bar P\cdot\tau_{(t,0)}P')-\overline{S(P)}\,S(P')\bigr|\\
&\qquad\le e^{-m_*t}\,\|\Psi(P)-S(P)\Omega\|\,\|\Psi(P')-S(P')\Omega\| .
\end{split}
\]
The joint spectral measure of $H$ and the generators of $U$ is carried by
$\{(0,0)\}\cup\bigl([m_*,\infty)\times\R^3\bigr)$.

\textup{(vii)} If $M_n(Q)\le C_n(1+L)^{p_n}$ for every cube $Q$ of side $L$
centred at $0$, each $S_n$ extends to a tempered distribution on
$\R^{4n}$.

Conversely, if for every $n$ and all $f_j\in C_c(\R^4)$ the sequence
$\omega_k(\prod_jZ_kA_k(f_j))$ is bounded, then \textup{(M)} holds.
\end{theorem}

\begin{proof}
(i) The proof of Theorem~\ref{thm:higher}(ii) uses part (i) of that theorem
only through the bound $M_n(Q)$, and applies verbatim. $S_1=0$ because the
packets are centred.

(ii) Translation invariance is proved as in Theorem~\ref{thm:higher}(ii). Let
$g\in\Gamma$; it maps $\Z^4$ to itself and fixes the site $0$. It acts on
configurations by moving the links, a link whose orientation is reversed
carrying the inverse group element. Inversion is an isometry of the
bi-invariant metric, and $g$ preserves the Wilson action of every time
slice, so this action maps solutions of the flow equation to solutions and
commutes with $\Phi_s$; for $g=\theta$ this is
Proposition~\ref{prop:spatialflow}(i). Write $gF$ for the function $U\mapsto
F(g^{-1}U)$. Since $\Phi$ is $W_3$-invariant and $\theta$ fixes the spatial
links of the slice $\{x_0=0\}$, $g\Phi_x=\Phi_{gx}$, hence
$g\varphi_k(x)=\varphi_k(gx)$, and substituting $y=g^{-1}x$,
\[
A_k(f\circ g^{-1})=\sum_ya_k^4f(a_ky)\bigl(\varphi_k(gy)-c_k\bigr)
=g\,A_k(f),
\]
where $c_k=\omega_k(\varphi_k(x))$ does not depend on $x$. The state
$\omega_k$ is invariant under the hypercubic group, so $\omega_k(\prod_j
A_k(f_j\circ g^{-1}))=\omega_k(\prod_jA_k(f_j))$, and the limits agree.
Since $\Phi$ is real, $A_k(\bar f)=\overline{A_k(f)}$, which gives the last
claim.

(iii) This is the proof of Theorem~\ref{thm:higher}(iii), which uses only
the bound of (i).

(iv) Let $P$ be at positive times and $t\ge0$ dyadic. For large $k$,
$t/a_k\in\Z$, and translation invariance of $\omega_k$ and of the flow gives
$(\tau_{(t,0)}P)_k=\tau_{t/a_k}P_k$. In the reconstruction of
Appendix~\ref{app:transfer}, $\Psi_{\tau_nF}=\mathbb T_k^n\Psi_F$ (proof of
Theorem~\ref{thm:flowlimit}), so
\[
\omega_k\bigl(\vartheta(\bar P_k)\tau_{2t/a_k}P_k\bigr)
=\bigl\|\mathbb T_k^{t/a_k}\Psi_{P_k}\bigr\|^2\le
\omega_k\bigl(\vartheta(\bar P_k)P_k\bigr).
\]
By (i) and the approximation of $\theta$ by the lattice reflection in the
proof of Theorem~\ref{thm:higher}(iii), the left side tends to
$S(\theta\bar P\cdot\tau_{(2t,0)}P)$, which equals
$\|\Psi(\tau_{(t,0)}P)\|^2$ by translation invariance and
$\theta\tau_{(t,0)}=\tau_{(-t,0)}\theta$, and the right side tends to
$\|\Psi(P)\|^2$. The bound of (i) makes $S(\theta\bar P'\cdot P')$
continuous under uniform convergence of the test functions in a fixed cube,
so $\|\Psi(\tau_{(t,0)}P)\|\le\|\Psi(P)\|$ for all $t\ge0$, and
$\|\Psi(\tau_{(t,0)}P)-\Psi(P)\|\to0$ as $t\to0$, each monomial of
$\tau_{(t,0)}P-P$ being a telescoping sum of monomials with one factor
$f(\cdot-(t,0))-f$. Hence $\tau_{(t,0)}$ maps null vectors to null vectors
and induces contractions $\mathsf T(t)$ of $\mathcal H$ with
$\mathsf T(s)\mathsf T(t)=\mathsf T(s+t)$, symmetric by translation
invariance and $\theta\tau_{(t,0)}=\tau_{(-t,0)}\theta$, and strongly
continuous on a dense set and hence everywhere. A strongly continuous
semigroup of symmetric contractions is $e^{-tH}$ with $H\ge0$
self-adjoint~\cite{OS73}. The spatial translations and the elements of
$W_3$ preserve the positive times, commute with $\theta$ and preserve the
form by (ii); they have inverses of the same kind, and so induce unitaries,
strongly continuous in $x$ by the argument just given. The relations follow
from those of the maps of $\R^4$, and $\tau_y1=g1=1$.

(v) As in the proof of Theorem~\ref{thm:higher}(iv),
$C_k(t)-C_k(0)=\omega_k(A_k(\bar f_0\circ\theta_k)A_k(f_{0,t}-f_0))$ for
dyadic $t$ and large $k$, with $f_{0,t}=f_0(\cdot-(t,0))$ and $\theta_k$ the
lattice reflection. With $Q$ a cube containing the supports of
$\bar f_0\circ\theta_k$ and of $f_{0,t}$ for all $k$ and $t\le1$, (M) for
$n=2$ gives $Z_k^2|C_k(t)-C_k(0)|\le M_2(Q)\|f_0\|_\infty
\|f_{0,t}-f_0\|_\infty$, which is at most $\frac12$ for a small dyadic $t$
by uniform continuity. So $C_k(\sigma)/C_k(0)\ge\frac12$ with $\sigma=t$,
which is $(\mathrm N_0)$. Further $\|\Psi(f_0)\|^2=S_2(\bar f_0\circ\theta,
f_0)=\lim_kZ_k^2C_k(0)=1$ by the same approximation of $\theta$, and
$\ip\Omega{\Psi(f_0)}=S_1(f_0)=0$.

(vi) The proof of Theorem~\ref{thm:higher}(vi) uses part (ii) of that
theorem only through the convergence of the moments, which (i) provides. It
gives $\ip v{e^{-tH}v}\le e^{-m_*t}\|v\|^2$ for $v=\Psi(P)-\ip\Omega
{\Psi(P)}\Omega$, $P$ at positive times. These vectors are dense in
$\Omega^\perp$, which $e^{-tH}$ leaves invariant, so the restriction of the
positive operator $e^{-tH}$ to $\Omega^\perp$ has norm at most
$e^{-m_*t}$; the spectral theorem gives the claims on $\sigma(H)$ and
$\ker H$. Here $\ip\Omega{\Psi(P)}=S(P)$ and $\ip{\Psi(P)}\Omega=
S(\theta\bar P)=\overline{S(P)}$ by (ii), and $\ip{\Psi(P)}{e^{-tH}
\Psi(P')}-\ip{\Psi(P)}\Omega\ip\Omega{\Psi(P')}=\ip v{e^{-tH}v'}$ with $v,v'$
the projections on $\Omega^\perp$, which gives the inequality. Since $U$
commutes with $H$ and fixes $\Omega$, both reduce $\Omega^\perp$; the joint
spectral measure at a vector of $\Omega^\perp$ is carried by
$[m_*,\infty)\times\R^3$, and at $\Omega$ it is the point mass at $(0,0)$.

(vii) Let $\chi(x)=\prod_\mu(1-|x_\mu|)_+$, so that $\sum_{m\in\Z^4}
\chi(x-m)=1$, and put $\chi_m=\chi(\cdot-m)$, $r=p_n+5$ and
\[
N_r(f)=\sup_x(1+|x|_\infty)^r|f(x)| .
\]
On the support of $\chi_m$, $1+|x|_\infty\ge
\max(1,|m|_\infty)\ge(2+|m|_\infty)/3$, so $\|\chi_mf\|_\infty\le3^r
(2+|m|_\infty)^{-r}N_r(f)$. For $f_j\in C_c(\R^4)$, multilinearity gives
the finite sum
\[
S_n(f_1,\dots,f_n)=\sum_{m_1,\dots,m_n}S_n(\chi_{m_1}f_1,\dots,
\chi_{m_n}f_n),
\]
and the term of $(m_j)$ has its supports in
the cube of side $L=2+2\max_j|m_j|_\infty$, so it is at most
\[
C_n\,2^{p_n}\prod_{j=1}^n(2+|m_j|_\infty)^{p_n}\,\|\chi_{m_j}f_j\|_\infty .
\]
Summing, $|S_n(f_1,\dots,f_n)|\le C_n2^{p_n}(3^rs)^n\prod_jN_r(f_j)$ with
$s=\sum_{m\in\Z^4}(2+|m|_\infty)^{-5}<\infty$. Functions in $C_c(\R^4)$ are
dense in $\mathcal S(\R^4)$ for $N_r$, so $S_n$ extends to a jointly
continuous multilinear form on $\mathcal S(\R^4)^n$, and the kernel
theorem~\cite[Sect.~V.3]{RS80} gives a tempered distribution on $\R^{4n}$.

For the converse, let $C_Q$ be the Banach space of continuous functions
supported in $Q$ with the supremum norm. For fixed $k$ the form
$B_k(f_1,\dots,f_n)=\omega_k(\prod_jZ_kA_k(f_j))$ is continuous on $C_Q^n$,
since $|A_k(f)|\le2\|\Phi\|_\infty a_k^4\#\{x:a_kx\in Q\}\|f\|_\infty$. A
family of continuous $n$-linear forms on a Banach space that is bounded at
every point is bounded in norm: for $n=1$ this is the uniform boundedness
principle~\cite{RS80}, and for $n>1$, by induction, $\sup_k\|B_k(f_1,\cdot)
\|<\infty$ for each $f_1$, so the linear maps $f_1\mapsto B_k(f_1,\cdot)$
into the Banach space of $(n-1)$-linear forms are bounded at every point,
and hence in norm. The bound is $M_n(Q)$.
\end{proof}

\begin{remark}\label{rem:dyadicmoments}
If (M) is replaced by bounds on the dyadic packets only, namely
$\sup_kZ_k^{n+n'}|\omega_k(\vartheta(\prod_{i\le n}\bar A^{y_i}_k)
\prod_{j\le n'}A^{y'_j}_k)|<\infty$ for all $y_i,y'_j\in\mathcal D$, the
construction of Theorem~\ref{thm:flowlimit}(iii) applies to polynomials in
the vectors $\delta_y$: every monomial is $\mathsf T(s)$ of a monomial at
positive times for a small dyadic $s>0$, so the kernels of the positive
contractions $\mathsf T(\sigma)$ are trivial, and $H=-\log\mathsf T(1)$ is
self-adjoint and nonnegative, with unitary dyadic spatial translations; the
proof of part (vi) gives the gap $m_*$. The limit is nontrivial when
$(\mathrm N_u)$ holds for some $u$, but not only then: when $\rho\equiv0$,
the vectors $\delta_y$ vanish while products of them need not. Without
continuity in the test functions, neither the distributions $S_n$ nor
continuous translations follow.
\end{remark}

Under the tree bounds, the moment bound holds with polynomial constants,
and the limit has two properties that (M) does not give: temperedness with
an $L^1$ bound, and clustering in every direction. For $f\in\mathcal
S(\R^4)$ put $|f|_{(1)}=\max(\|f\|_1,\|f\|_\infty)$; for a tree $T$ on
$\{1,\dots,n\}$, $\zeta\in(\R^4)^{E(T)}$ and $j\ge2$, let $\zeta^T_j$ be the
sum of $\zeta_e$ over the edges of the path from $1$ to $j$ in $T$.

\begin{lemma}\label{lem:hermite}
Let $\mathsf S$ be a multilinear form on $\mathcal S(\R^4)^n$ with
$|\mathsf S(f_1,\dots,f_n)|\le\sigma\prod_j|f_j|_{(1)}$. Then $\mathsf S$ is
given by a unique tempered distribution on $\R^{4n}$, and for $F\in\mathcal
S(\R^{4n})$, with $L_i=-\partial_i^2+x_i^2+4$ in the $4n$ coordinates,
\[
|\mathsf S(F)|\le\sigma\,\|L_1^3\cdots L_{4n}^3F\|_{L^2(\R^{4n})}
\le\sigma\,236^{4n}(\pi/2)^{2n}|F|_{32n},
\]
where $|F|_m=\sup_{x,\,|\gamma|\le m}(1+|x|^2)^{m/2}|\partial^\gamma F(x)|$
are the norms of the linear growth condition of~\cite{OS75}.
\end{lemma}

\begin{proof}
The form is jointly continuous, so the kernel
theorem~\cite[Sect.~V.3]{RS80} gives the distribution. Let $h_k$, $k\ge0$, be
the Hermite functions on $\R$, an orthonormal basis of $L^2(\R)$ of real
functions with $(-\partial^2+x^2)h_k=(2k+1)h_k$ and
$xh_k=\sqrt{k/2}\,h_{k-1}+\sqrt{(k+1)/2}\,h_{k+1}$, whose tensor products
$h_\kappa$, $\kappa\in\mathbb N^{4n}$, give an expansion of every
$F\in\mathcal S(\R^{4n})$ that converges in $\mathcal S$~\cite[Sect.~V.3]{RS80}.
For real $g\in\mathcal S(\R)$, $g(x)^2=\int_{-\infty}^x2gg'=-\int_x^\infty
2gg'$, so $\|g\|_\infty^2\le\|g\|_2\|g'\|_2$; with $\|h_k'\|_2^2\le2k+1$
this gives $\|h_k\|_\infty\le(2k+1)^{1/4}$. Applying the recursion twice,
$x^2h_k=\frac12\bigl(\sqrt{k(k-1)}\,h_{k-2}+(2k+1)h_k+\sqrt{(k+1)(k+2)}\,
h_{k+2}\bigr)$, so $\|(1+x^2)h_k\|_\infty\le(2k+\frac52)(2k+5)^{1/4}\le
(2k+5)^{5/4}$. Since $\int_\R(1+x^2)^{-1}dx=\pi$, a function $f$ on $\R^4$
has $|f|_{(1)}\le\pi^4\|\prod_{i=1}^4(1+x_i^2)f\|_\infty$, and for
$\alpha\in\mathbb N^4$ therefore $|h_\alpha|_{(1)}\le\pi^4\prod_i
(2\alpha_i+5)^{5/4}$. The operator $L=\prod_iL_i^3$ is symmetric with
$Lh_\kappa=\prod_i(2\kappa_i+5)^3h_\kappa$, so the coefficient
$c_\kappa=\ip{h_\kappa}F$ has $|c_\kappa|\le\prod_i(2\kappa_i+5)^{-3}
\|LF\|_2$. Hence
\[
|\mathsf S(F)|\le\sum_\kappa|c_\kappa||\mathsf S(h_\kappa)|
\le\sigma\|LF\|_2\Bigl(\pi\sum_{k\ge0}(2k+5)^{-7/4}\Bigr)^{4n},
\]
and $\sum_k(2k+5)^{-7/4}\le5^{-7/4}+\frac23 5^{-3/4}<0.2592$, so the bracket
is below $0.815$. In one variable $L_i^3=\sum c_{ab}x^a\partial^b$ with
$a,b\le6$ and integer coefficients, and expanding and normal ordering gives $\sum|c_{ab}|=236$. Expanding the product,
$\|LF\|_2\le236^{4n}\max\|x^a\partial^bF\|_2$ over multi-indices with
entries at most $6$, and since $\int_{\R^{4n}}\prod_i(1+x_i^2)^{-2}dx=
(\pi/2)^{4n}$, $\|g\|_2\le(\pi/2)^{2n}\|\prod_i(1+x_i^2)g\|_\infty$. Finally
$\prod_i(1+x_i^2)|x_i|^{a_i}\le\prod_i(1+x_i^2)^4\le(1+|x|^2)^{16n}$ and
$|b|\le24n$, so $\|\prod_i(1+x_i^2)x^a\partial^bF\|_\infty\le|F|_{32n}$.
\end{proof}

\begin{theorem}\label{thm:ostree}
Let the $\omega_k$ be translation invariant and assume \textup{(T1)--(T3)}.
\textup{(i)} \textup{(M)} holds, with $M_n(Q)\le C_n(1+L)^{2n}$ for cubes of
side $L$ centred at $0$.

\textup{(ii)} Along every subsequence on which the limits $S_n$ of
Theorem~\textup{\ref{thm:osaxioms}(i)} exist there are a further
subsequence, a number $b\in[0,B_*]$ and a positive measure $\nu$ on $\R^4$
with $\nu(\R^4)\le1$ such that, for $n\ge2$ and $f_j\in C_c(\R^4)$, the
truncated functions $S^T_n$ of the limit satisfy
\[
\begin{split}
|S^T_n(f_1,\dots,f_n)|\le{}&K_nc^{-n/2}b^{n/2-1}\sum_T\int|f_1(x)|\\
&\times\int\prod_{j=2}^n|f_j(x+\zeta^T_j)|\,d\nu^{\otimes E(T)}(\zeta)\,dx ,
\end{split}
\]
with $b^0=1$.

\textup{(iii)} For $n\ge2$ and every $i$,
\[
|S^T_n(f_1,\dots,f_n)|\le K'_n\|f_i\|_1\prod_{j\ne i}\|f_j\|_\infty
\]
with $K'_n=K_nn^{n-2}c^{-n/2}B_*^{n/2-1}$. Hence $S_n$ extends to
$\mathcal S(\R^4)^n$ and
\[
|S_n(f_1,\dots,f_n)|\le\sigma_n\prod_j|f_j|_{(1)},
\]
where $\sigma_n$ is the
sum over the partitions of $\{1,\dots,n\}$ into blocks of size at least two
of $\prod_BK'_{|B|}$, and Lemma~\textup{\ref{lem:hermite}} applies. If
$K_n\le K^n(n!)^\beta$ for all $n$, then $\sigma_n\le C^n(n!)^{\beta+2}$
with $C=Ke\,c^{-1/2}\max(1,B_*)^{1/2}$, and the Schwinger functions satisfy
the linear growth condition of~\cite{OS75}.

\textup{(iv)} Let $\{1,\dots,n\}=I\cup J$ with $I,J$ disjoint and nonempty,
$y\in\R^4\setminus\{0\}$, and $f^\lambda_j=f_j$ for $j\in I$,
$f^\lambda_j=f_j(\cdot-\lambda y)$ for $j\in J$. Then
\[
\lim_{\lambda\to\infty}S_n(f^\lambda_1,\dots,f^\lambda_n)=
S_{|I|}\bigl((f_j)_{j\in I}\bigr)\,S_{|J|}\bigl((f_j)_{j\in J}\bigr).
\]
Under the hypotheses of Theorem~\textup{\ref{thm:osaxioms}}, $U(\lambda x)$
converges weakly to the projection on $\C\Omega$ as $\lambda\to\infty$ for
every $x\in\R^3\setminus\{0\}$, and $\Omega$ is the only vector invariant
under $U$.
\end{theorem}

\begin{proof}
(i) This is Theorem~\ref{thm:higher}(i): a moment is a sum over partitions
into blocks of size at least two, each contributing a factor
$|Q|_k\le(L+a_0)^4$, and there are at most $n/2$ blocks.

(ii) By (T1) and (T2), as in the proof of Lemma~\ref{lem:treesum}, the
truncated function of the renormalised packets at level $k$ is at most
$Z_k^nK_nr_k^n\sum_T a_k^{4n}\sum_x\prod_j|f_j(a_kx_j)|\prod_{\{i,j\}\in T}
w_k(x_i-x_j)$. For fixed $T$ change variables to $x_1$ and
$z_e=x_{\mathrm{child}}-x_{\mathrm{parent}}$, the tree being rooted at $1$;
since $w_k$ is even, the sum is $(a_k^4W_k)^{n-1}\int h_k\,d\nu_k^{\otimes
E(T)}$, where $\nu_k=W_k^{-1}\sum_zw_k(z)\delta_{a_kz}$ is a probability
measure ($W_k>0$, since $C_k(0)>0$) and
\[
h_k(\zeta)=a_k^4\sum_{x\in\Z^4}|f_1(a_kx)|\prod_{j\ge2}|f_j(a_kx+\zeta^T_j)| .
\]
With $Z_k^nr_k^n\le(c\,a_k^4W_k)^{-n/2}$ the bound becomes
\[
K_nc^{-n/2}(a_k^4W_k)^{n/2-1}\sum_T\int h_k\,d\nu_k^{\otimes E(T)} .
\]
Choose a
further subsequence along which $a_k^4W_k\to b$ and $\nu_k\to\nu$ vaguely;
then $\nu_k^{\otimes m}\to\nu^{\otimes m}$ vaguely, the masses being at most
one. Let $h(\zeta)=\int|f_1(x)|\prod_{j\ge2}|f_j(x+\zeta^T_j)|\,dx$. It is
continuous, and it has compact support, because $x$ and every
$x+\zeta^T_j$ lie in compact sets when the integrand is nonzero, and
$\zeta_e$ is the difference of two of these points. For $\zeta$ in
$(a_k\Z^4)^{E(T)}$, $h_k(\zeta)$ is a Riemann sum for $h(\zeta)$ of a
family of functions with supports in one compact set and a common modulus
of continuity, so $\sup_\zeta|h_k(\zeta)-h(\zeta)|\to0$. Hence $\int
h_kd\nu_k^{\otimes E(T)}\to\int h\,d\nu^{\otimes E(T)}$. The truncated
functions at level $k$ are polynomials in finitely many moments, which
converge, so the left side converges to $|S^T_n|$.

(iii) Relabel so that $i=1$; the integral in (ii) is at most
$\|f_1\|_1\prod_{j\ge2}\|f_j\|_\infty$, there are $n^{n-2}$ trees, and
$b^{n/2-1}\le B_*^{n/2-1}$. The moments are sums over partitions of products
of truncated functions, which gives $\sigma_n$ on $C_c(\R^4)$; the bound
extends to $\mathcal S(\R^4)$, the closure of $C_c(\R^4)$ for
$|\cdot|_{(1)}$ containing it. If $K_m\le K^m(m!)^\beta$, then, by
$m^{m-2}\le e^mm!$, $K'_m\le C^m(m!)^{\beta+1}$; since $\prod_B|B|!\le n!$
and there are at most $n!$ partitions, $\sigma_n\le C^n(n!)^{\beta+2}$.
With Lemma~\ref{lem:hermite}, $|S_n(F)|\le C^n(n!)^{\beta+2}236^{4n}
(\pi/2)^{2n}|F|_{32n}$, which is the condition of~\cite{OS75} with $s=32$.

(iv) Assume $1\in I$, by symmetry of $S_n$. In a partition of
$\{1,\dots,n\}$ the blocks contained in $I$ or in $J$ do not change their
truncated functions as $\lambda$ varies, by translation invariance. For a
block $B$ meeting both, apply (ii) to $(f^\lambda_j)_{j\in B}$ with a root
in $B\cap I$: the integrand is bounded by $|f_{\mathrm{root}}(x)|\prod
\|f_j\|_\infty$, integrable for $dx\otimes\nu^{\otimes E(T)}$, and tends to
$0$ pointwise as $\lambda\to\infty$, since for $j\in B\cap J$ the point
$x+\zeta^T_j$ is fixed while the support of $f^\lambda_j$ leaves every
compact set. By dominated convergence the truncated function of $B$ tends
to $0$, and the moment tends to the sum over the partitions into blocks in
$I$ and blocks in $J$, which is the product. For the last statement, let
$P,P'$ be at positive times; $\ip{\Psi(P)}{U(\lambda x)\Psi(P')}=S(\theta
\bar P\cdot\tau_{(0,\lambda x)}P')$ tends to $S(\theta\bar P)S(P')=
\ip{\Psi(P)}\Omega\ip\Omega{\Psi(P')}$ by what was just proved, applied to
each monomial. The operators are uniformly bounded and the vectors $\Psi(P)$
are dense, which gives weak convergence; a vector $v$ with $U(x)v=v$ for all
$x$ then has $\|v\|^2=|\ip\Omega v|^2$, so $v\in\C\Omega$.
\end{proof}

Part (iv) is the cluster property of the axioms in every direction, for all
$n$. The gap of Theorem~\ref{thm:osaxioms}(vi) gives it with the rate $m_*$
in the time direction only. Spatial clustering does not follow from that
gap and (M) without the tree bounds: the field of
Proposition~\ref{prop:osobstruction}(b) below has the gap, satisfies (M),
and does not cluster in space. With the hypercubic group in place of
$\Gamma$ the exchange of time with a spatial axis would carry the time
clustering to space; the spatial flow removes that exchange.

\emph{Rotations.} For a family $S=(S_n)$ as in
Theorem~\ref{thm:osaxioms}(i)--(ii) let
\[
G_S=\bigl\{R\in\mathrm O(4):S_n(f_1\circ R^{-1},\dots,f_n\circ R^{-1})
=S_n(f_1,\dots,f_n)\bigr\},
\]
the condition holding for all $n$ and $f_j\in C_c(\R^4)$. Let $e_0$ be the
unit time vector, $\SO(3)_{\mathrm{sp}}$ the rotations that fix it and
$\mathrm O(3)\times\mathrm O(1)$ the orthogonal maps that preserve the line
$\R e_0$.

\begin{proposition}\label{prop:rotations}
\textup{(i)} $G_S$ is a closed subgroup of $\mathrm O(4)$ that contains
$\Gamma$, and its identity component is $\{1\}$, $\SO(3)_{\mathrm{sp}}$ or
$\SO(4)$.

\textup{(ii)} $G_S\supseteq\mathrm O(3)\times\mathrm O(1)$ if and only if
$G_S$ contains a rotation of the spatial coordinates of infinite order.

\textup{(iii)} $G_S=\mathrm O(4)$ if and only if $G_S$ contains a rotation
$R$ of infinite order with $Re_0\notin\{\pm e_0\}$, and also if and only if
$G_S$ is infinite and contains some $g$ with $ge_0\notin\{\pm e_0\}$.

\textup{(iv)} If $G_S\supseteq B_4$, then $G_S$ is finite or equal to
$\mathrm O(4)$, and it equals $\mathrm O(4)$ if and only if it contains an
element of infinite order. One element of finite order outside $B_4$ does
not suffice.
\end{proposition}

\begin{proof}
(i) $G_S$ is a group. If $R_m\to R$ with $R_m\in G_S$, the functions
$f\circ R_m^{-1}$ converge uniformly to $f\circ R^{-1}$ with supports in one
cube, and the bound of Theorem~\ref{thm:osaxioms}(i) gives $R\in G_S$. So
$G_S$ is a compact Lie group~\cite{Bum13}, and its Lie algebra
$\mathfrak g\subset\mathfrak{so}(4)$ is invariant under $\mathrm{Ad}(g)$,
$g\in\Gamma$. Let $E_{ij}=e_ie_j^{\mathsf T}-e_je_i^{\mathsf T}$. The
diagonal sign changes $D_\epsilon$, $\epsilon\in\{\pm1\}^4$, lie in
$\Gamma$, and $\mathrm{Ad}(D_\epsilon)E_{ij}=\epsilon_i\epsilon_jE_{ij}$. The
six characters $\epsilon\mapsto\epsilon_i\epsilon_j$ are distinct, so the
operators $2^{-4}\sum_\epsilon\epsilon_i\epsilon_j\mathrm{Ad}(D_\epsilon)$
project $\mathfrak g$ onto $\mathfrak g\cap\R E_{ij}$, and $\mathfrak g$ is
spanned by the $E_{ij}$ it contains. The permutations of the spatial axes
act transitively on the pairs $\{i,j\}\subset\{1,2,3\}$ and on the pairs
$\{0,i\}$. So $\mathfrak g$ is $0$, $\mathfrak{so}(3)_{\mathrm{sp}}=
\operatorname{span}\{E_{ij}:i,j\ge1\}$, $\operatorname{span}\{E_{0i}\}$ or
$\mathfrak{so}(4)$, and the third is not a Lie algebra, since
$[E_{01},E_{02}]=-E_{12}$. A connected Lie subgroup is determined by its
Lie algebra.

(ii) If $R\in\SO(3)_{\mathrm{sp}}$ has infinite order, $G_S$ is infinite,
hence of positive dimension, and $G_S\cap(\mathrm O(3)\times\mathrm O(1))$
has the same property, so its identity component is a connected subgroup
of $\SO(3)_{\mathrm{sp}}$ of positive dimension normalised by the signed
permutations, and by the argument of (i), applied within
$\mathfrak{so}(3)_{\mathrm{sp}}$, it is $\SO(3)_{\mathrm{sp}}$. With
$\Gamma$ this gives $\mathrm O(3)\times\mathrm O(1)$. The converse is clear.

(iii) If $G_S$ is infinite, its identity component is
$\SO(3)_{\mathrm{sp}}$ or $\SO(4)$ by (i). In the first case it is normal
in $G_S$, and every $g\in G_S$ maps the vectors fixed by
$\SO(3)_{\mathrm{sp}}$, the line $\R e_0$, to the vectors fixed by
$g\SO(3)_{\mathrm{sp}}g^{-1}=\SO(3)_{\mathrm{sp}}$, so $ge_0=\pm e_0$. Hence
an infinite $G_S$ with some $ge_0\ne\pm e_0$ contains $\SO(4)$, and with
$\theta$ it is $\mathrm O(4)$. A rotation $R$ of infinite order with
$Re_0\ne\pm e_0$ makes $G_S$ infinite and supplies $g$; the converses are
clear.

(iv) The sign changes and all permutations of the four axes act on the
pairs transitively, so $\mathfrak g$ is $0$ or $\mathfrak{so}(4)$. The
reflection $s$ in the hyperplane orthogonal to $u=\frac12(1,1,1,1)$, with
$B_4$, generates a group that permutes the $24$ vectors $\pm e_\mu$ and
$\frac12(\pm1,\pm1,\pm1,\pm1)$: $s$ maps $e_\mu$ to $e_\mu-u$, and $v$ to
$v-2\ip vuu$ with $\ip vu\in\{0,\pm\frac12,\pm1\}$ for the other vectors.
These vectors span $\R^4$, so the group is finite.
\end{proof}

The spatial flow commutes with spatial rotations in the continuum, and in
the free field it leaves exactly $\mathrm O(3)\times\mathrm O(1)$
(Proposition~\ref{prop:osobstruction}(c)). So for the spatially flowed
fields at a positive flow time the symmetry to ask for is
$\mathrm O(3)\times\mathrm O(1)$, and by part (ii) one rotation suffices:
\begin{enumerate}[label=\textup{(W)},leftmargin=*]
\item \emph{One spatial rotation.} There is a rotation $R$ of the spatial
coordinates, of infinite order, with
\[
\lim_{k\to\infty}\Bigl[\omega_k\Bigl(\prod_jZ_kA_k(f_j\circ R^{-1})\Bigr)
-\omega_k\Bigl(\prod_jZ_kA_k(f_j)\Bigr)\Bigr]=0
\]
for all $n$ and $f_j\in C_c(\R^4)$.
\end{enumerate}
Under the hypotheses of Theorem~\ref{thm:osaxioms}, (W) holds if and only
if every subsequential limit is invariant under $\mathrm O(3)\times\mathrm
O(1)$: (W) puts $R$ in each $G_S$; conversely, if the difference in (W) stayed
above $\varepsilon$ along a subsequence for some $f_j$, a further
subsequence would give a limit $S$ with $R\notin G_S$. Full Euclidean
invariance, as (E) asks, is not available for these fields at a positive
flow time; it has to be posed for observables whose regularisation is
$\mathrm O(4)$-covariant, such as the four-dimensional flow, which at
positive flow time mixes the two sides of the reflection plane
(Sec.~\ref{ssec:flowlimit}), or the limit of vanishing flow time. For
families invariant under $B_4$ part (iv) applies, and one rotation of
infinite order gives $\mathrm O(4)$. In either case the rotation enters as a
lattice statement: a Ward identity in which the breaking of the rotation is
an insertion that vanishes in the limit, as the symmetry restoration of
Symanzik's improvement programme predicts. It is not proved here.

\emph{Convergence of the whole sequence.}
\begin{enumerate}[label=\textup{(U)},leftmargin=*]
\item \emph{One limit.} Any two subsequential limits of
Theorem~\ref{thm:osaxioms}(i) coincide.
\end{enumerate}

\begin{proposition}\label{prop:uniquelimit}
Assume the hypotheses of Theorem~\textup{\ref{thm:osaxioms}}.

\textup{(i)} The moments $\omega_k(\prod_jZ_kA_k(f_j))$ converge for all
$n$ and $f_j\in C_c(\R^4)$ if and only if \textup{(U)} holds.

\textup{(ii)} Let $(\beta_k)$ and $(\beta'_k)$ satisfy the hypothesis of
Theorem~\textup{\ref{thm:transfer}} with the same $\alpha,\ell$, and
\textup{(M)} and \textup{(W)} with the same $M_n(Q)$ and $R$, and let
$\beta''_k$ be $\beta_k$ for even $k$ and $\beta'_k$ for odd $k$. Then
$(\beta''_k)$ satisfies the same hypotheses, and if the moments along
$(\beta_k)$ and along $(\beta'_k)$ converge to different limits, those along
$(\beta''_k)$ do not converge.

\textup{(iii)} Suppose that every subsequential limit lies in a set
$\mathfrak F$ of families on which $S\mapsto S_2(\bar f_0\circ\theta,
f_0(\cdot-(\sigma_0,0)))$ is injective, for a dyadic $\sigma_0>0$, and that
$\rho_k(0,\sigma_0)=C_k(\sigma_0)/C_k(0)$ converges. Then \textup{(U)}
holds.
\end{proposition}

\begin{proof}
(i) If a moment does not converge, it has two limit points along two
subsequences, and refining each by Theorem~\ref{thm:osaxioms}(i) gives two
different limits. The converse is clear. (ii) The hypotheses are
conditions at each $k$ with constants uniform in $k$, and the even and the
odd terms have different limits. (iii) Along a subsequence with limit $S$,
$S_2(\bar f_0\circ\theta,f_0(\cdot-(\sigma_0,0)))=\lim Z_k^2C_k(\sigma_0)=
\lim\rho_k(0,\sigma_0)$ by the approximation of $\theta$ in the proof of
Theorem~\ref{thm:higher}(iii), the same number for every subsequence.
\end{proof}

Part (ii) shows that (U) is a property of the tuning that the other
hypotheses do not contain. Part (iii) states it in the form that Yang--Mills theory requires:
if every limit is determined up to the choice of one physical scale, a
single renormalisation condition fixes that scale. For Yang--Mills theory
this is the statement that the continuum theory has no free dimensionless
parameter; it is not proved here.

\emph{What these inputs cannot give.} Gaussian fields show the limits of
the inputs. They are not lattice gauge theories, and the hypothesis of
Theorem~\ref{thm:transfer} concerns the Wilson measure in the forest gauge;
but the proofs of Theorems~\ref{thm:osaxioms} and~\ref{thm:ostree} use it
only through the conclusions of Theorem~\ref{thm:onescale}, namely
translation and lattice-symmetry invariance, reflection positivity and the
transfer-matrix gap $m_*a_k$, and the fields below have these.

\begin{proposition}\label{prop:osobstruction}
Let $m>0$, $q_k=e^{-ma_k}$, and $f_0\ge0$.

\textup{(a)} Let $\phi_k$ be the centred Gaussian field on $\Z^4$ with
covariance $\prod_{\mu=0}^3q_k^{|x_\mu-y_\mu|}$, and let $A_k(f)=\sum_x
a_k^4f(a_kx)\phi_k(x)$, with $C_k$, $Z_k$ formed from $f_0$ as before. Its
law is invariant under translations and $B_4$ and reflection positive for
the reflections in coordinate hyperplanes through sites and bisecting
links; its transfer matrix in each coordinate direction has spectrum
$\{q_k^N:N\ge0\}$ with $1$ a simple eigenvalue, so its gap is $ma_k$. For
large $k$, \textup{(T1)--(T3)} hold with $r_k=1$, $w_k(z)=\prod_\mu
q_k^{|z_\mu|}$, $K_2=1$ and $K_n=0$ for $n\ge3$. The moments converge along
the whole sequence to the Gaussian family with $S_2(f,g)=\kappa\iint
f(x)g(y)e^{-m\|x-y\|_1}dx\,dy$, $\kappa>0$. Its group $G_S$ is exactly
$B_4$, its Hamiltonian has $\sigma(H)\subset\{0\}\cup[m,\infty)$ with
$m\in\sigma(H)$, and the joint spectrum of $H$ and the spatial momentum
contains $\{m\}\times\R^3$.

\textup{(b)} Let $\psi_k$ be the centred Gaussian field on $\Z^4$ with
covariance $q_k^{|x_0-y_0|}$, and form $A_k$, $C_k$, $Z_k$ in the same way.
Its law is invariant under translations and $\Gamma$, reflection positive
in time, and its transfer matrix has gap $ma_k$. \textup{(M)}, the bound of
Theorem~\textup{\ref{thm:osaxioms}(vii)} and $(\mathrm N_0)$ hold, and the
moments converge along the whole sequence; the limit has $U(x)=1$ for every
$x\in\R^3$, so it does not cluster in space. \textup{(T3)} fails.

\textup{(c)} For $t_f>0$ and $\mu>0$, the centred Gaussian field on $\R^4$
with covariance $\widehat C(p)=e^{-2t_f|\mathbf p|^2}(|p|^2+\mu^2)^{-1}$, the
massive free field flowed by the spatial heat flow for the time $t_f$, is
reflection positive and invariant under translations, and its group $G_S$
is exactly $\mathrm O(3)\times\mathrm O(1)$.
\end{proposition}

\begin{proof}
(a) The covariance is a product of the one-dimensional covariances
$q^{|n|}$, which are positive definite, their Fourier transforms being
$(1-q^2)/(1-2q\cos p+q^2)>0$; invariance under translations and $B_4$ is
clear. Fix a coordinate direction as time. The field at time $0$ has a
Gaussian law $\gamma$ with covariance $\prod_{i\ge1}q^{|x_i-y_i|}$, and the
stationary chain $\phi_{t+1}=q\phi_t+(1-q^2)^{1/2}\xi_{t+1}$ with $\xi_t$
independent of law $\gamma$ has covariance $q^{|t-s|}$ times that of
$\gamma$, so it is the field. It is a reversible Markov chain with
transition operator $Pg(\phi)=\E\,g(q\phi+(1-q^2)^{1/2}\xi)$ on
$L^2(\gamma)$. For $h$ of finite support and $\mathcal E_h(\phi)=
\exp(\phi(h)-\frac12\E\phi(h)^2)$ one computes $P\mathcal E_h=\mathcal
E_{qh}$; the part of $\mathcal E_h$ homogeneous of degree $N$ in $h$ spans
the $N$-th Wiener chaos, so $P$ is multiplication by $q^N$ on it, and these
chaoses span $L^2(\gamma)$~\cite[Sect.~6.3]{GJ87}. So $0\le P\le1$ with
spectrum $\{q^N\}$ and $1$ simple. For $F,F'$ functions of the field at
times $\ge0$, the Markov property and reversibility give
$\E[\vartheta(\bar F)F']=\ip{g_F}{g_{F'}}_{L^2(\gamma)}$ with
$g_F=\E[F\mid\phi_0=\cdot]$, and for the reflection bisecting the links
between times $0$ and $1$, with $F,F'$ at times $\ge1$,
$\ip{g_F}{Pg_{F'}}$ with $g_F=\E[F\mid\phi_1=\cdot]$; both are positive
for $F=F'$, and the transfer matrix is $P$. Gaussian fields have vanishing
cumulants of order $n\ge3$, and the covariance is $w_k(x-y)$, which is
(T1). Further $a_k^4W_k=a_k^4((1+q_k)/(1-q_k))^4\to(2/m)^4$, which is (T3),
and since $q_k^{|n|}=e^{-ma_k|n|}$, $C_k(0)$ is a Riemann sum converging to
$\iint f_0(x)f_0(y)e^{-m\|\theta x-y\|_1}dx\,dy>0$, which gives (T2) for
large $k$ and $Z_k\to\kappa^{1/2}$ with $\kappa$ the inverse of this
integral. The moments are sums of products of covariances, Riemann sums
converging to the stated ones. Invariance of a Gaussian family under $R$ is
invariance of $S_2$, that is $e^{-m\|Rz\|_1}=e^{-m\|z\|_1}$ for all $z$; a
linear isometry of the norm $\|\cdot\|_1$ maps the extreme points $\pm
e_\mu$ of its unit ball to themselves, so $R\in B_4$. The spectral bound
follows from the lattice gap $ma_k$ as in Theorem~\ref{thm:osaxioms}(vi).
For $f=h\otimes g$ with $h$ supported in $\{t>0\}$ and $\int he^{-mt}dt\ne0$,
$\ip{\Psi(f)}{e^{-sH}U(x)\Psi(f)}$ equals $e^{-ms}$ times a function of $x$
whose Fourier transform is a positive multiple of $|\hat g(\mathbf p)|^2
\prod_{i=1}^32m/(p_i^2+m^2)$. So the joint spectral measure at $\Psi(f)$ is
carried by $\{m\}\times\R^3$, with support $\{m\}\times\R^3$ when $\hat g$
has no zeros.

(b) The field is $\psi_k(x)=X(x_0)$ for the chain of (a) with
$\gamma=N(0,1)$, which gives the symmetry, reflection positivity and the
gap. Write $F_f(t)=\int f(t,\mathbf x)\,d\mathbf x$. The covariance of two
packets converges to $\iint F_f(t)F_g(s)e^{-m|t-s|}dt\,ds$, which is
positive for $f=\bar f_0\circ\theta$, $g=f_0$, and bounded by
$|Q|^2\|f\|_\infty\|g\|_\infty$ for $f,g$ supported in $Q$; with the
Gaussian moment formula this gives (M) with $M_n(Q)$ a constant times
$|Q|^n$, and convergence. The limiting covariance does not change when the
test functions of one factor are translated in space, so neither does any
moment, and $\ip{\Psi(P)}{U(x)\Psi(P')}=\ip{\Psi(P)}{\Psi(P')}$. The ratio
$C_k(\sigma)/C_k(0)$ converges to a positive number, which is
$(\mathrm N_0)$, and $\sum_zq_k^{|z_0|}=\infty$.

(c) For $f$ supported in $\{t>0\}$, the $p_0$ integral gives
\begin{multline*}
\iint\bar f(\theta x)C(x-y)f(y)\,dx\,dy\\
=\int e^{-2t_f|\mathbf p|^2}
(2\omega)^{-1}\Bigl|\int\hat f(t,\mathbf p)e^{-\omega t}dt\Bigr|^2
d\mathbf p\ge0,
\end{multline*}
with $\omega=(|\mathbf p|^2+\mu^2)^{1/2}$ and $\hat f$ the spatial Fourier
transform; reflection positivity of the Gaussian measure
follows~\cite[Sect.~6.2]{GJ87}. An orthogonal $R$ preserves $\widehat C$ if
and only if $|(Rp)^{\mathrm{sp}}|=|p^{\mathrm{sp}}|$ for every $p$, the
spatial parts, because $|Rp|=|p|$ and $s\mapsto e^{-2t_fs}$ is injective;
that is, $R$ preserves $|p_0|$, so $R^{\mathsf T}e_0=\pm e_0$.
\end{proof}

Example (a) is reflection positive, has the gap in every direction and the
lattice symmetry, satisfies the tree bounds with the best constants, and
converges; its limit is invariant under no rotation outside $B_4$, so (W)
does not follow from these properties. Its one-particle energy $m$ does not
depend on the momentum, so the spectral condition of the Wightman axioms,
energy at least $|\mathbf p|$, fails; the gap transfers to
$H\ge m_*$ on $\Omega^\perp$ and to the joint spectrum of
Theorem~\ref{thm:osaxioms}(vi), and the spectral condition needs Lorentz
covariance, which only $\mathrm O(4)$ invariance supplies. Example (b)
shows that the time gap and (M) do not give spatial clustering. By
Proposition~\ref{prop:uniquelimit}(ii), example (a) at two masses,
interleaved, satisfies the hypotheses of Theorems~\ref{thm:osaxioms}
and~\ref{thm:ostree} with uniform constants and has two limits.

\begin{corollary}\label{cor:osexact}
Assume the hypothesis of Theorem~\textup{\ref{thm:transfer}}, with $\Phi$
real and $W_3$-invariant. The moments $\omega_k(\prod_jZ_kA_k(f_j))$
converge for every $n$ and all $f_j\in C_c(\R^4)$ to a family invariant
under translations and $\mathrm O(3)\times\mathrm O(1)$ if and only if
\textup{(M)}, \textup{(W)} and \textup{(U)} hold. The limit then satisfies
\textup{(i)--(vi)} of Theorem~\textup{\ref{thm:osaxioms}} with $\Gamma$
replaced by $\mathrm O(3)\times\mathrm O(1)$: symmetric, reflection
positive distributions, a Hamiltonian with $\sigma(H)\subset\{0\}\cup
[m_*,\infty)$, $\ker H=\C\Omega$ and $\Omega^\perp\ne0$, and unitary
representations of the spatial translations and rotations commuting with
$H$. If \textup{(T1)--(T3)} hold as well, the limit is tempered and
clusters in every direction, and it satisfies the linear growth condition
of~\cite{OS75} when $K_n\le K^n(n!)^\beta$.
\end{corollary}

\begin{proof}
Convergence gives bounded moments, hence (M) by
Theorem~\ref{thm:osaxioms}; it gives (U), and with the invariance it gives
(W) for every spatial rotation. Conversely, (M) and (U) give convergence by
Theorem~\ref{thm:osaxioms}(i) and Proposition~\ref{prop:uniquelimit}(i),
and (W) gives the invariance by Proposition~\ref{prop:rotations}(ii). The
representation of the spatial rotations is constructed as $V$ in
Theorem~\ref{thm:osaxioms}(iv), and its continuity follows as there. The
rest is Theorems~\ref{thm:osaxioms} and~\ref{thm:ostree}.
\end{proof}

So, given (D) along the tuning, the part of (E) that concerns the spatially
flowed fields consists of three statements: (M), an ultraviolet bound on
the products of renormalised packets that contains $(\mathrm N_0)$ and
therefore fails along every tuning that stays in the strong-coupling range
(Theorem~\ref{thm:strongratio}); (W), the restoration of the spatial
rotations; and (U), the uniqueness of the limit along the tuning. Each is
necessary. Example (a) shows that (W) does not follow from (M), (U), the
tree bounds and the conclusions of Theorem~\ref{thm:onescale}, and the
same example at two interleaved masses shows that (U) does not follow from
(M), the tree bounds and those conclusions. None of the three is proved. Euclidean invariance and the Wightman spectral
condition are beyond these fields at a positive flow time.

\emph{Three further routes.} The trial condition of
Corollary~\ref{cor:trial} can be approached in three other ways: through
upper bounds on correlations, through trial states smeared in time, and
through a comparison with the Gaussian theory at weak coupling. The first
never implies $(\mathrm N_u)$. The second removes the lattice
scale from the first condition and leaves a lower bound on a ratio of
correlations at physical times. The third gives $(\mathrm N_u)$ from a
relative comparison at two physical separations; when that comparison is
built scale by scale along the one-loop tuning, it must be exact to first
order in the running coupling at every scale.

\begin{proposition}\label{prop:upperbounds}
Let $G=\SU(2)$, let $\beta_{W,k}\in[0,0.348]$ be any couplings, let
$\omega_k$ be the states of Theorems~\ref{thm:su2} and~\ref{thm:blocks}, and
let $m_0$ be as in Theorem~\ref{thm:strongratio}.

\textup{(i)} Let $F,H$ be bounded functions at positive times that are
uniform limits of gauge-invariant local functions, with
$\omega_k(F)=\omega_k(H)=0$. Then for every integer $n\ge0$
\[
\bigl|\omega_k\bigl(\vartheta(\bar F)\tau_nH\bigr)\bigr|\le
e^{-m_0n}\|\Psi_F\|\,\|\Psi_H\|\le e^{-m_0n}\|F\|_\infty\|H\|_\infty .
\]

\textup{(ii)} Let \textup{(H)} be a set of inequalities indexed by $i\in I$,
each of the form
\[
\bigl|\omega_k\bigl(\vartheta(\bar F_{i,k})\tau_{n_{i,k}}H_{i,k}\bigr)\bigr|
\le B_{i,k}\|\Psi_{F_{i,k}}\|\,\|\Psi_{H_{i,k}}\|\qquad(k\ge k_i),
\]
with $F_{i,k},H_{i,k}$ as in \textup{(i)}, integers $n_{i,k}\ge t_i/a_k$ for
some $t_i>0$, and $B_{i,k}>0$ with $a_k\log B_{i,k}\to0$ as $k\to\infty$.
Then each inequality of \textup{(H)} holds for the states $\omega_k$ for all
large $k$, while $(\mathrm N_u)$ fails for every packet with $C_k(0)>0$ and every $u$,
and
every limit of Theorem~\textup{\ref{thm:flowlimit}} along these states is
trivial. The same holds with $\|F_{i,k}\|_\infty\|H_{i,k}\|_\infty$ in place
of $\|\Psi_{F_{i,k}}\|\|\Psi_{H_{i,k}}\|$.
\end{proposition}

\begin{proof}
(i) Since $\ip\Omega{\Psi_F}=\omega_k(F)=0$ and likewise for $H$, both
vectors lie in $\Omega_k^\perp$, on which $\mathbb T_k$ has norm at most
$e^{-m_0}$, as in the proof of Theorem~\ref{thm:strongratio}. Hence
$|\ip{\Psi_F}{\mathbb T_k^n\Psi_H}|\le e^{-m_0n}\|\Psi_F\|\|\Psi_H\|$, and
$\|\Psi_F\|\le\|F\|_\infty$ by the footnote of Appendix~\ref{app:transfer}.

(ii) Since $a_k\log B_{i,k}\to0$, for large $k$ we have
$a_k\log B_{i,k}\ge-m_0t_i$, that is $B_{i,k}\ge e^{-m_0t_i/a_k}\ge
e^{-m_0n_{i,k}}$, and (i) gives the inequality. The statements on
$(\mathrm N_u)$ and on the limits are Theorem~\ref{thm:strongratio}.
\end{proof}

The class (H) contains uniform bounds $B_{i,k}=B_i$, decay at a physical
rate $B_{i,k}=B_ie^{-Mt_i}$ with any $M$, and bounds of order $a_k^p$, for
connected correlations of any centred observables at physical separations,
flowed or not. The same holds for every compact simple $G$ at couplings in
$[0,\beta_1]$ with $N\beta_1<\frac2{29}\kappa_G$, with $m_0=m_G(\beta_1)$ of
Theorem~\ref{thm:groups}. So a proof of $(\mathrm N_u)$ must contain a lower
bound. In Corollary~\ref{cor:trial} it is $\ip{\chi_k}{\mathbb T_k\chi_k}\ge
1-\kappa a_k$, a lower bound on a normalised correlation at one lattice step
that is accurate to order $a_k$, together with a lower bound on one overlap.
The spectral arguments of Lemmas~\ref{lem:trial} and~\ref{lem:nonvanishing}
turn such a lower bound into a bound on the ratio, but they cannot produce one
from upper bounds: the states above satisfy every inequality of (H), and
the spectral measures of their centred vectors are carried by energies at
least $m_0/a_k$.

\emph{Trial states smeared in time.} A slice function enters
Lemma~\ref{lem:slabdirichlet} through its change in one lattice step, which
Proposition~\ref{prop:lipobstruction} shows to be too large. Smearing the
same function in time over a physical interval replaces that change by a
telescoping sum, in which a lattice step costs $a_k$ times the total
variation of the time profile. Let $\omega$ be a state as in
Appendix~\ref{app:transfer}, with transfer matrix $\mathbb T$ and vacuum
$\Omega$. Let $X$ be a real bounded function of the spatial links of the slice
$x_0=0$, invariant under the gauge transformations of that slice and a
uniform limit of local such functions; by
Proposition~\ref{prop:spatialflow}(ii) this includes $X=N^{-1}\ReTr
W_\gamma\circ\Phi_s$ for the holonomy $W_\gamma$ of a closed path $\gamma$
in the slice and every flow time $s$. Put $X^c=X-\omega(X)$ and
\[
D_X(n)=\omega\bigl(X^c\,\tau_nX^c\bigr)\qquad(n\in\Z_{\ge0}).
\]
Let $w=(w_n)_{n\in\Z}$ be nonnegative, with $w_n=0$ unless $n_0\le n\le n_1$,
where $1\le n_0\le n_1$, and with $\|w\|_1=\sum_nw_n>0$; put
$V(w)=\sum_{n\in\Z}|w_n-w_{n-1}|$ and
\[
B=\sum_nw_n\,\tau_nX^c .
\]

\begin{proposition}\label{prop:smearedtrial}
\textup{(i)} $D_X$ is nonnegative, nonincreasing and log-convex on
$\Z_{\ge0}$, and $\Psi_B\perp\Omega$. If $D_X(2n_1)>0$, then
$\|\Psi_B\|^2\ge\|w\|_1^2D_X(2n_1)>0$, and the unit vector
$\chi=\Psi_B/\|\Psi_B\|$ satisfies
\[
\ip\chi{(1-\mathbb T)\chi}\le\frac{V(w)}{\|w\|_1}\,
\frac{D_X(2n_0)}{D_X(2n_1)} .
\]

\textup{(ii)} If $D_X(2n_1)>0$ and $\ip\chi{(1-\mathbb T)\chi}\le\eta\le
\frac12$, then
$D_X(2n_0+m)\ge e^{-2\eta m}D_X(2n_1)$ for every integer $m\ge0$.

\textup{(iii)} For a function $H$ at positive times as in
Appendix~\textup{\ref{app:transfer}}, $\ip{\Psi_B}{\Psi_H}=
\omega(\vartheta(B)H)$.
\end{proposition}

\begin{proof}
Let $x=\Psi_{X^c}$. As in the proof of Lemma~\ref{lem:slabdirichlet}(i),
$\vartheta(X^c)=X^c$ and $\Psi_{\tau_nX^c}=\mathbb T^nx$, so
$D_X(n)=\ip x{\mathbb T^nx}=\int\lambda^nd\nu$ for the spectral measure $\nu$
of $\mathbb T$ at $x$, a finite positive measure on $[0,1]$. Hence $D_X\ge0$,
$D_X$ is nonincreasing, and it is log-convex by H\"older's inequality. Since
$\ip\Omega x=\omega(X^c)=0$ and $\mathbb T\Omega=\Omega$, $x\perp\Omega$ and
so $\Psi_B=W(\mathbb T)x\perp\Omega$, with $W(\lambda)=\sum_nw_n\lambda^n$.

(i) On $[0,1]$, $\|w\|_1\lambda^{n_1}\le W(\lambda)\le\|w\|_1\lambda^{n_0}$,
so $\|\Psi_B\|^2=\int W^2d\nu\ge\|w\|_1^2D_X(2n_1)$. Moreover
\[
W(\lambda)(1-\lambda)=\sum_{n=n_0}^{n_1+1}(w_n-w_{n-1})\lambda^n,
\]
which is nonnegative and at most $V(w)\lambda^{n_0}$ on $[0,1]$. Therefore
\[
\begin{split}
\ip{\Psi_B}{(1-\mathbb T)\Psi_B}&=\int W(\lambda)\cdot W(\lambda)
(1-\lambda)\,d\nu\\
&\le\|w\|_1V(w)D_X(2n_0),
\end{split}
\]
and dividing by $\|\Psi_B\|^2$ gives the bound.

(ii) Let $\nu_\chi=W^2\nu/\int W^2d\nu$ be the spectral measure at $\chi$.
By Jensen's inequality for $\lambda^m$, $\int\lambda^md\nu_\chi\ge
(1-\eta)^m\ge e^{-2\eta m}$, since $\log(1-y)\ge-2y$ on $[0,\frac12]$. By the
bounds on $W$,
\[
\int\lambda^md\nu_\chi=\frac{\int W^2\lambda^md\nu}{\int W^2d\nu}\le
\frac{D_X(2n_0+m)}{D_X(2n_1)} .
\]

(iii) This is the identity of Appendix~\ref{app:transfer}, with
$\vartheta(\bar B)=\vartheta(B)$ because $B$ is real.
\end{proof}

Along a tuning, take $X_k$ as above for $\omega_k$, a time profile $g\ge0$ of
bounded variation supported in $[t_0,t_1]$ with $0<t_0<t_1$ dyadic and
$\int g>0$, and $w_n=a_kg(a_kn)$, so that $B_k=\sum_na_kg(a_kn)\,\tau_nX_k^c$ is the packet of $X_k$ with
time profile $g$; let $\chi_k$ be its unit vector, $\Var(g)$ the total
variation of $g$ on $\R$, and write $D_{X_k}(r)$ for $D_{X_k}(r/a_k)$ when
$r\in a_k\Z_{\ge0}$ is a physical time.

\begin{corollary}\label{cor:smearedtrial}
\textup{(i)} If $D_{X_k}(2t_1)\ge c\,D_{X_k}(2t_0)$ with $c>0$ for all large
$k$, then $\ip{\chi_k}{(1-\mathbb T_k)\chi_k}\le\kappa a_k$ for all large
$k$, with $\kappa=2\Var(g)/(c\int g)$. The hypothesis holds with
$c=c_1^{\max(1,(2t_1-2t_0)/(r'-r))}$ if $D_{X_k}(r')\ge c_1D_{X_k}(r)$ for
dyadic $0<r<r'$ with $r\le2t_0$, a $c_1\in(0,1]$ and all large $k$.

\textup{(ii)} Conversely, if $\ip{\chi_k}{(1-\mathbb T_k)\chi_k}\le\kappa
a_k$ for all large $k$, then $D_{X_k}(2t_0+s)\ge e^{-2\kappa s}D_{X_k}(2t_1)$
for all large $k$ and every $s\in a_k\Z_{\ge0}$; for $s>2(t_1-t_0)$ this is a
lower bound on the ratio of two correlations of $X_k$ at the physical times
$2t_1<2t_0+s$.

\textup{(iii)} If the hypothesis of \textup{(i)} holds and
\[
\bigl|\omega_k\bigl(\vartheta(B_k)\,\tau_{u/a_k}A_k\bigr)\bigr|\ge
v\,\|\Psi_{B_k}\|\,C_k(2u)^{1/2}
\]
with $v>0$ for all large $k$, then $(\mathrm N_u)$ holds and
$\rho_k(u,\sigma)\ge(v-\sqrt{\kappa\sigma/2})_+^2$ for $\sigma\ge2a_k$.
\end{corollary}

\begin{proof}
For large $k$, $t_0/a_k$ and $t_1/a_k$ are integers, and
Proposition~\ref{prop:smearedtrial} applies with $n_0=t_0/a_k$ and
$n_1=t_1/a_k$; $n_0\ge1$. The points $a_kn$ partition $\R$, so
$V(w)=a_k\sum_n|g(a_kn)-g(a_k(n-1))|\le a_k\Var(g)$, while
$\|w\|_1=a_k\sum_ng(a_kn)$ is a Riemann sum of $g$, which is Riemann
integrable, and so is at least $\frac12\int g$ for large $k$. Then (i)
follows from Proposition~\ref{prop:smearedtrial}(i); the condition
$D_{X_k}(2t_1)>0$ holds because $D_{X_k}(2t_0)>0$ is implicit in the
hypothesis. Its second sentence is the log-convexity argument of
Proposition~\ref{prop:sliceratio}(ii) with $\alpha=2t_0$, $\beta=2t_1$,
which uses only that $D_{X_k}$ is nonincreasing and log-convex. For (ii),
$\kappa a_k\le\frac12$ for large $k$, and Proposition~\ref{prop:smearedtrial}(ii)
with $m=s/a_k$ gives the claim. For (iii), Proposition~\ref{prop:smearedtrial}(iii)
gives $|\ip{\chi_k}{\Psi_{k,u}}|\ge v$, and Corollary~\ref{cor:trial} gives
the rest.
\end{proof}

For trial states smeared in time, the first condition of
Corollary~\ref{cor:trial} therefore holds along a tuning if and only if,
up to the choice of the physical times, a ratio of two correlations of the
smeared field at physical times is bounded below. No lattice-scale quantity
enters: no Lipschitz constant, no plaquette energy, and no first step.
Proposition~\ref{prop:lipobstruction} concerns single slices and does not
apply to $B_k$. When $\Phi$ is real, $X_k$ is the slice field $U_k$ of a product packet
$f_0=g\otimes h$ and $u=0$, $B_k=A_k$, the overlap is $1$, and part (i)
gives the hypothesis of Proposition~\ref{prop:flowshift}(ii) from the slice
ratio of Proposition~\ref{prop:sliceratio}(iii), without the comparison of
$u_k$ with the packet that was left open after
Proposition~\ref{prop:flowshift}. For a flowed loop $X_k=N^{-1}\ReTr
W_{\gamma_k}\circ\Phi_{\tau/a_k^2}$, with $\gamma_k$ the lattice
approximation of a closed curve of physical size in the slice, the input
that the route needs is the pair of lower bounds of
Corollary~\ref{cor:smearedtrial}(i) and~(iii): a ratio of two flowed-loop
correlations at physical times, and the overlap of the smeared loop with
the flowed packet at physical distance. Both are lower bounds at physical
separations, of the same kind as $(\mathrm N_u)$, and by
Proposition~\ref{prop:upperbounds} no upper bound supplies them. The overlap
vanishes for every $k$ if $\Psi_{B_k}$ and $\Psi_{A_k}$ lie in different
eigenspaces of a unitary that commutes with $\mathbb T_k$; for instance, if
$G=\SU(N)$ with $N\ge3$ and $\omega_k$ is invariant under charge
conjugation $U\mapsto\bar U$, then $X_k=N^{-1}\operatorname{Im}\Tr
W_{\gamma_k}\circ\Phi_{\tau/a_k^2}$ is odd and the flowed energy packet is
even, so $X_k$ has to be chosen in the symmetry sector of the packet.

\emph{Comparison with the Gaussian theory.} Let $C^{\mathrm G}_k(t)>0$ be the
correlations of the corresponding packet in a comparison theory, such as the
Gaussian theory at tree level, with ratio
$\rho^{\mathrm G}_k=C^{\mathrm G}_k(2u+\sigma)/C^{\mathrm G}_k(2u)$. If there
are $Z_k>0$ and $\delta_k\in[0,1)$ such that for $t=2u$ and $t=2u+\sigma$
\[
(1-\delta_k)Z_kC^{\mathrm G}_k(t)\le C_k(t)\le(1+\delta_k)Z_kC^{\mathrm
G}_k(t),
\]
then dividing the lower bound at $2u+\sigma$ by the upper bound at $2u$ gives
\[
\rho_k(u,\sigma)\ge\frac{1-\delta_k}{1+\delta_k}\,\rho^{\mathrm G}_k .
\]
The normalisation $Z_k$ cancels, and only the two physical separations $2u$
and $2u+\sigma$ enter. For the free fields of Remarks~\ref{rem:freeslice}
and~\ref{rem:compositeslice}, the slice ratios have positive limits, so
$\liminf_k\rho^{\mathrm G}_k>0$ by the argument of
Proposition~\ref{prop:sliceratio}(iii), which uses only reflection positivity
and the transfer matrix,
and $(\mathrm N_u)$ follows from $\limsup_k\delta_k<1$. This relative
comparison at two physical separations, uniform in $k$, is what a
perturbative lower bound has to provide. It is not a statement of fixed order
in the bare coupling: along the one-loop tuning $b\log(\sigma/a_k)/\beta_k\to
1$, so the terms $(\log(\sigma/a_k)/\beta_k)^n$ of bare perturbation theory
are of order one at every $n$. The comparison has to be organised by
scales, as in Proposition~\ref{prop:formstability}, where repeating a
comparison over scales multiplies the factors $1\pm\varepsilon$. The next
proposition determines which losses per scale the one-loop tuning allows.

\begin{proposition}\label{prop:scalelosses}
Let $b>0$, $h=b\log2$, $a_k=2^{-k}a_0$, and let the couplings satisfy
$|\beta_k-b\log(1/a_k)|\le M$ for all $k$. Let $\sigma>0$ be dyadic with
$\beta^-_\sigma=b\log(1/\sigma)-M>0$, put $\beta^+_\sigma=b\log(1/\sigma)+M$,
and for $k$ with $\sigma/a_k=2^{J_k}$, $J_k\in\Z_{\ge0}$, put
\[
\beta^{(j)}_k=\beta_k-hj\qquad(0\le j\le J_k),
\]
the one-loop coupling at the scale $2^ja_k$. Let $c_{k,j}\in[0,\frac12]$.

\textup{(i)} $\beta^-_\sigma+h(J_k-j)\le\beta^{(j)}_k\le\beta^+_\sigma+
h(J_k-j)$.

\textup{(ii)} If $c_{k,j}\ge c/\beta^{(j)}_k$ for all $j$, with $c>0$, then
\[
\prod_{j=0}^{J_k}(1-c_{k,j})\le\Bigl(\frac{\beta^+_\sigma}{\beta^+_\sigma+
b\log(2\sigma/a_k)}\Bigr)^{c/h},
\]
which tends to $0$ as $k\to\infty$.

\textup{(iii)} If $c_{k,j}\le c/(\beta^{(j)}_k)^2$ for all $j$, then for
every $k$
\[
\prod_{j=0}^{J_k}(1-c_{k,j})\ge\exp\Bigl(-2c\Bigl(\frac1{(\beta^-_\sigma)^2}
+\frac1{h\beta^-_\sigma}\Bigr)\Bigr).
\]
More generally, $\prod_j(1-c_{k,j})\ge e^{-2\sum_jc_{k,j}}$, and the
products are bounded below uniformly in $k$ if and only if the sums
$\sum_jc_{k,j}$ are bounded.

For $\SU(2)$ and the one-loop tuning, $b=11/(3\pi^2)$ and
$h\in[0.25751,0.25752]$.
\end{proposition}

\begin{proof}
(i) Since $\log(1/a_k)=\log(1/\sigma)+J_k\log2$, the hypothesis gives
$\beta^-_\sigma+hJ_k\le\beta_k\le\beta^+_\sigma+hJ_k$; subtract $hj$.

(ii) By $1-y\le e^{-y}$ and (i), with $i=J_k-j$,
\[
\begin{split}
\sum_{j=0}^{J_k}c_{k,j}&\ge c\sum_{i=0}^{J_k}\frac1{\beta^+_\sigma+hi}\ge
c\int_0^{J_k+1}\frac{dt}{\beta^+_\sigma+ht}\\
&=\frac ch\log\frac{\beta^+_\sigma+h(J_k+1)}{\beta^+_\sigma},
\end{split}
\]
since the integrand decreases, and $h(J_k+1)=b\log(2\sigma/a_k)\to\infty$.

(iii) Since $\log(1-y)\ge-2y$ on $[0,\frac12]$,
$\prod_j(1-c_{k,j})\ge e^{-2\sum_jc_{k,j}}$, and $\prod_j(1-c_{k,j})\le
e^{-\sum_jc_{k,j}}$ gives the converse of the last statement. By (i),
\[
\sum_{j=0}^{J_k}\frac1{(\beta^{(j)}_k)^2}\le\sum_{i\ge0}\frac1{(\beta^-_\sigma
+hi)^2}\le\frac1{(\beta^-_\sigma)^2}+\int_0^\infty\frac{dt}{(\beta^-_\sigma+
ht)^2},
\]
and the integral is $1/(h\beta^-_\sigma)$. For $\SU(2)$, $h=b\log2=11\log2/
(3\pi^2)$, and $0.6931471805<\log2<0.6931471806$, from the series of
$2\operatorname{artanh}\frac13$, with $3.1415926535<\pi<3.1415926536$ give
$h\in[0.2575118,0.2575119]$, so $4/h<15.534$.
\end{proof}

With $g_j^2=4/\beta^{(j)}_k$, part (ii) says that a scale-by-scale
comparison that loses a factor $1-c\,g_j^2$ at every scale between $a_k$ and
$\sigma$, however small $c>0$, gives a lower bound on $\rho_k(u,\sigma)$ that
tends to zero, at the rate $(\log(1/a_k))^{-4c/h}$, with $4/h<15.534$;\footnote{Since $\beta_k=b\log(1/a_k)+O(1)$, this rate is a constant times $(g_0^2)^{4c/h}$ with $g_0^2=4/\beta_k$ the bare coupling: a power of the coupling at the lattice scale, which is not small at any fixed order of perturbation theory in $g_0^2$ but tends to zero along the tuning.} such a
bound carries no information in the limit. Part (iii) says that losses of
second order in the running coupling give $\rho_k(u,\sigma)\ge
\rho^{\mathrm G}_ke^{-2c(1/(\beta^-_\sigma)^2+1/(h\beta^-_\sigma))}$ uniformly
in $k$, a bound that approaches $\rho^{\mathrm G}_k$ as $\sigma$ decreases.
So a perturbative lower bound on the ratio along the one-loop tuning has to
account exactly for the first-order effect of every scale on the ratio,
leaving errors whose sum over the scales is bounded. A first-order effect
common to $C_k(2u)$ and $C_k(2u+\sigma)$ cancels in the ratio, and the proof
has to exhibit that cancellation; bounding each correlation separately to
first order is not enough. This is the summability of the one-step errors in
Proposition~\ref{prop:formstability}, now for the ratio, and the effective
actions it requires are item~(iv) of Sec.~\ref{ssec:remains}, the
renormalisation group analysis of Ba{\l}aban~\cite{Bal84a,Bal85a,Bal89b},
which is not carried out here. None of the three routes gives
$(\mathrm N_u)$ along the one-loop tuning without an input of this kind:
a lower bound on correlations at physical separations, for the packet, for
a smeared field that overlaps it, or for the Gaussian comparison.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_scalelosses.png}
\caption{Products of the factors $1-c_j$ over the $J+1$ scales between
$a_k$ and $\sigma$ along the one-loop $\SU(2)$ tuning, with $\beta_W=20$ at
the scale $\sigma$, as in Proposition~\ref{prop:scalelosses}. (a) Losses of
first order in the running coupling, $c_j=c\,g_j^2$, drive the product to
zero for every $c>0$; losses of second order, $c_j=c\,g_j^4$, keep it
bounded below. (b) The section $c=0.1$, with the bound of part (ii)
dashed.}
\label{fig:scalelosses}
\end{figure*}

\emph{Reductions of (M), (W) and (U).} The rest of this subsection reduces
each of the three statements to a lattice statement and determines what the
bounds of this paper give for it. The constant $Z_k$ is fixed by the
reflected norm $C_k(0)$, while the moments in (M) are not reflected. Let
\[
V_k=\omega_k\bigl(|A_k|^2\bigr),\qquad
\Upsilon_k=Z_k^2V_k=\frac{V_k}{C_k(0)} ,
\]
the variance of the packet of $f_0$ and its ratio to the reflected norm,
and consider:
\begin{enumerate}[label=\textup{(M$_{\mathrm{loc}}$)},leftmargin=*]
\item For every $n\ge1$ and every cube $Q$ there are
$M^{\mathrm{loc}}_n(Q)<\infty$ and $k_0$ with
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nA_k(f_j)\Bigr)\Bigr|\le
M^{\mathrm{loc}}_n(Q)\,V_k^{n/2}\prod_{j=1}^n\|f_j\|_\infty
\]
for $k\ge k_0$ and $f_j\in C_c(\R^4)$ supported in $Q$.
\end{enumerate}
\begin{enumerate}[label=\textup{(M$_Z$)},leftmargin=*]
\item $\sup_k\Upsilon_k<\infty$.
\end{enumerate}
Statement (M$_{\mathrm{loc}}$) is (M) with $Z_k$ replaced by the local
normalisation $V_k^{-1/2}$; it does not change when $\Phi$ is multiplied
by a constant, and it does not involve the reflection.

\begin{proposition}\label{prop:msplit}
Let the states $\omega_k$ be invariant under translations and under
$\vartheta$ and reflection positive, and let $\Phi$ be real.

\textup{(i)} $\Upsilon_k\ge1$, and for $f_j$ supported in a cube $Q$
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le
\bigl(2\|\Phi\|_\infty Z_k|Q|_k\bigr)^n\prod_{j=1}^n\|f_j\|_\infty .
\]
In particular \textup{(M)} holds if $\sup_kZ_k<\infty$.

\textup{(ii)} \textup{(M)} holds if and only if \textup{(M$_{\mathrm{loc}}$)}
and \textup{(M$_Z$)} hold. Precisely, \textup{(M)} gives
\textup{(M$_{\mathrm{loc}}$)} with $M^{\mathrm{loc}}_n=M_n$ and
$\Upsilon_k\le M_2(Q_0)\|f_0\|_\infty^2$ for a cube $Q_0$ containing the
support of $f_0$, and \textup{(M$_{\mathrm{loc}}$)} and \textup{(M$_Z$)}
give \textup{(M)} with $M_n=M^{\mathrm{loc}}_n\sup_k\Upsilon_k^{n/2}$.

\textup{(iii)} Assume \textup{(T1)}. Then \textup{(T2)} holds if and only
if \textup{(M$_Z$)} holds and $V_k\ge c'r_k^2a_k^4W_k$ for a $c'>0$ and
all $k$. If \textup{(T1)}, \textup{(T3)} and this lower bound on $V_k$
hold, then \textup{(M$_{\mathrm{loc}}$)} holds.

\textup{(iv)} Let $f_0=g\otimes h$ be a product packet as in
Proposition~\textup{\ref{prop:sliceratio}}, choose an interval $I$ of
length $\ell_I>0$ and $c_g>0$ with $g\ge c_g$ on $I$, and put
\[
\begin{split}
&\kappa_g=\tfrac12c_g^2\ell_I(1-e^{-1}),\quad
\gamma_g=(t_1-t_0+\ell_I)\|g\|_\infty,\\
&\Lambda_g=\max\Bigl(\frac4{\ell_I},\frac1{2t_0}\Bigr),\quad
\varepsilon_g(\Lambda)=\frac{\gamma_g^2\Lambda e^{-2\Lambda t_0}}
{\kappa_g}.
\end{split}
\]
Assume that the states have the transfer matrices of
Appendix~\textup{\ref{app:transfer}}. If $a_k\le\ell_I/4$, then for every
$\Lambda\ge\Lambda_g$ and every $\sigma\in a_k\Z_{\ge0}$
\[
\rho_k(0,\sigma)\ge e^{-\Lambda\sigma}\bigl(1-\varepsilon_g(\Lambda)
\Upsilon_k\bigr).
\]
Hence \textup{(M$_Z$)} implies $(\mathrm N_u)$ for every dyadic $u\ge0$.

\textup{(v)} Let $G=\SU(2)$, $\beta_{W,k}\in[0,0.348]$ and $\omega_k$ the
states of Theorem~\textup{\ref{thm:strongratio}}, and let $f_0$ be as in
\textup{(iv)}. Then for $a_k\le\min(\ell_I/4,m_0/(2\Lambda_g))$
\[
\Upsilon_k\ge\bigl(1-e^{-m_0/2}\bigr)\frac{2a_k\kappa_g}{m_0\gamma_g^2}
\,e^{m_0t_0/a_k} .
\]

\textup{(vi)} Let $m>0$, $q_k=e^{-ma_k}$, let $\psi_k$ be the field of
Proposition~\textup{\ref{prop:osobstruction}(a)}, $\xi_k$ a family of
independent standard normal variables on $\Z^4$ independent of $\psi_k$,
$\phi_k=\psi_k+a_k^{-5/2}\xi_k$, $A_k(f)=\sum_xa_k^4f(a_kx)\phi_k(x)$, and
$f_0\ge0$ nonzero. The law of $\phi_k$ is invariant under translations and
$B_4$ and reflection positive for the reflections in coordinate
hyperplanes through sites and bisecting links, its transfer matrix in each
coordinate direction has gap $ma_k$, $\rho_k(u,\sigma)=e^{-m\sigma}$ for
all $u,\sigma$, and $Z_k$ converges; but $\Upsilon_k\to\infty$, so
\textup{(M)} fails for $n=2$.
\end{proposition}

\begin{proof}
(i) Since $\vartheta$ is an automorphism with $\overline{\vartheta(F)}=
\vartheta(\bar F)$ and $\omega_k$ is $\vartheta$-invariant,
$\omega_k(|\vartheta(\bar A_k)|^2)=\omega_k(\vartheta(|A_k|^2))=V_k$, and
the Cauchy--Schwarz inequality gives $C_k(0)\le V_k$. Further
$|A_k(f)|\le2\|\Phi\|_\infty a_k^4\#\{x:a_kx\in Q\}\|f\|_\infty$.

(ii) Since $\Phi$ is real, $A_k(\bar f_0)=\overline{A_k(f_0)}$, and (M)
with $n=2$, $f_1=\bar f_0$ and $f_2=f_0$ is the bound on $\Upsilon_k$. By
(i), $Z_k^{-n}=C_k(0)^{n/2}\le V_k^{n/2}$, which gives
(M$_{\mathrm{loc}}$). Conversely, since $Z_k^nV_k^{n/2}=\Upsilon_k^{n/2}$,
\[
\Bigl|\omega_k\Bigl(\prod_jZ_kA_k(f_j)\Bigr)\Bigr|\le
M^{\mathrm{loc}}_n\Upsilon_k^{n/2}\prod_j\|f_j\|_\infty .
\]

(iii) The packets are centred, so $V_k$ is the joint cumulant of
$A_k(\bar f_0)$ and $A_k(f_0)$, and Lemma~\ref{lem:treesum} gives
$V_k\le K_2r_k^2|Q_0|_ka_k^4W_k\|f_0\|_\infty^2$. If (T2) holds, then
$V_k\ge C_k(0)\ge c\,r_k^2a_k^4W_k$ and $\Upsilon_k\le K_2|Q_0|_k
\|f_0\|_\infty^2/c$, which is bounded since $|Q_0|_k\le(L+a_0)^4$ for a
cube of side $L$. Conversely $C_k(0)=V_k/\Upsilon_k\ge(c'/\sup_j\Upsilon_j)
r_k^2a_k^4W_k$. For (M$_{\mathrm{loc}}$), Lemma~\ref{lem:treesum} and the
lower bound give for a cumulant of order $p\ge2$
\[
\begin{split}
&\bigl|\omega^T_k\bigl(A_k(f_1);\dots;A_k(f_p)\bigr)\bigr|\\
&\quad\le K_pp^{p-2}c'^{-p/2}B_*^{\,p/2-1}|Q|_k\,V_k^{p/2}
\prod_{j=1}^p\|f_j\|_\infty ,
\end{split}
\]
using (T3), and a moment is the sum over the partitions of
$\{1,\dots,n\}$ without singletons of the products of the cumulants of the
blocks, each partition contributing a factor $V_k^{n/2}$.

(iv) We use the notation of the proof of
Proposition~\ref{prop:sliceratio}: $A_k=\sum_nw_n\tau_nU_k$ with
$w_n=a_kg(a_kn)$, $\nu$ the spectral measure of $\mathbb T_k$ at $u_k$,
$W(\lambda)=\sum_nw_n\lambda^n$, and $C_k(\sigma)=\int W^2\lambda^{\sigma/a_k}
d\nu$. The function $U_k$ depends only on the spatial links of the slice
at time $0$ (Proposition~\ref{prop:spatialflow}(i)), which $\vartheta$
fixes, so for $j\ge0$, by translation invariance,
\[
\omega_k\bigl(\bar U_k\,\tau_jU_k\bigr)=\omega_k\bigl(\vartheta(\bar U_k)
\tau_jU_k\bigr)=\int\lambda^jd\nu ,
\]
and the same holds for $j<0$ with $|j|$ in place of $j$, the integral
being real. Hence
\[
V_k=\int\mathcal Q\,d\nu,\qquad
\mathcal Q(\lambda)=\sum_{n,n'}w_nw_{n'}\lambda^{|n-n'|} .
\]
Write $\lambda=e^{-a_kE}$ with $E\in[0,\infty]$. First,
$W(\lambda)\le\|w\|_1\lambda^{n_0}\le\gamma_ge^{-Et_0}$, since
$n_0\ge t_0/a_k$ and $\|w\|_1\le(t_1-t_0+a_k)\|g\|_\infty$. Second, let
$J$ be the set of $n$ with $a_kn\in I$; it consists of
$M\ge\ell_I/a_k-1\ge\frac34\ell_I/a_k$ consecutive integers, and $w_n\ge
a_kc_g$ on $J$. Every $n\in J$ has on one side at least $p=\lceil
M/2\rceil-1$ further elements of $J$, so, the terms of $\mathcal Q$ being
nonnegative,
\[
\mathcal Q(\lambda)\ge a_k^2c_g^2M\sum_{j=0}^{p}\lambda^j
\ge a_k^2c_g^2M\,\frac{1-\lambda^{M/2}}{1-\lambda} .
\]
For $E\ge4/\ell_I$, $\lambda^{M/2}\le e^{-3E\ell_I/8}\le e^{-1}$ and
$1-\lambda\le a_kE$, so $\mathcal Q(\lambda)\ge\frac34\ell_Ic_g^2
(1-e^{-1})/E\ge\kappa_g/E$. The function $Ee^{-2Et_0}$ decreases for
$E\ge1/(2t_0)$, so for $\Lambda\ge\Lambda_g$, on the set
$\{E>\Lambda\}$,
\[
W^2\le\frac{\gamma_g^2}{\kappa_g}Ee^{-2Et_0}\mathcal Q\le
\varepsilon_g(\Lambda)\mathcal Q ,
\]
which also holds at $E=\infty$, where $W=0$. Therefore
$\int_{\{E>\Lambda\}}W^2d\nu\le\varepsilon_g(\Lambda)V_k=
\varepsilon_g(\Lambda)\Upsilon_kC_k(0)$, and
\[
C_k(\sigma)\ge e^{-\Lambda\sigma}\int_{\{E\le\Lambda\}}W^2d\nu
\ge e^{-\Lambda\sigma}\bigl(1-\varepsilon_g(\Lambda)\Upsilon_k\bigr)C_k(0).
\]
If $\Upsilon_k\le\Upsilon$ for all $k$, choose $\Lambda\ge\Lambda_g$ with
$\varepsilon_g(\Lambda)\Upsilon\le\frac12$; then $\rho_k(0,\sigma)\ge
\frac12e^{-\Lambda\sigma}$, which is $(\mathrm N_0)$, and
Proposition~\ref{prop:ratioexact}(iii) gives $(\mathrm N_u)$.

(v) By Theorem~\ref{thm:strongratio} with $\sigma=a_k$,
$\rho_k(0,a_k)\le e^{-m_0}$. Part (iv) with $\sigma=a_k$ and
$\Lambda=m_0/(2a_k)\ge\Lambda_g$ gives $e^{-m_0}\ge e^{-m_0/2}(1-
\varepsilon_g(\Lambda)\Upsilon_k)$, so $\Upsilon_k\ge(1-e^{-m_0/2})/
\varepsilon_g(m_0/(2a_k))$, which is the claim.

(vi) The covariance of $\phi_k$ is $\prod_\mu q_k^{|x_\mu-y_\mu|}+
a_k^{-5}\delta_{xy}$, which is invariant under translations and $B_4$.
Fix a coordinate direction as time. The process of the time slices of
$(\psi_k,\xi_k)$ is the stationary reversible Markov chain of the proof
of Proposition~\ref{prop:osobstruction}(a) for $\psi_k$, together with
independent slices of $\xi_k$; its transition operator is $P\otimes\Pi$,
with $P$ as there and $\Pi$ the projection onto the functions that do not
depend on the slice of $\xi_k$. It is positive with spectrum
$\{q_k^N:N\ge0\}\cup\{0\}$ and $1$ simple, and the argument given there
gives reflection positivity and the gap. The packets in $C_k(\sigma)$,
$\sigma\ge0$, are supported at times $x_0\le-1$ and $x_0\ge1$, where
the variables $\xi_k$ are independent and centred, so $C_k(\sigma)$ is
that of example (a): with the time factor $q_k^{y_0-x_0}$, the
substitution $y\mapsto y+(\sigma/a_k)e_0$ gives $C_k(2u+\sigma)=
e^{-m\sigma}C_k(2u)$, and $Z_k$ converges as in (a). The variances add,
so $V_k\ge a_k^{-5}a_k^8\sum_xf_0(a_kx)^2$, which is $a_k^{-1}$ times a
Riemann sum converging to $\|f_0\|_2^2>0$. Hence $\Upsilon_k\to\infty$,
and (M) for $n=2$ fails by (ii).
\end{proof}

By (ii), the renormalisation enters (M) only through (M$_Z$), a comparison
of the variance of the packet with its reflected norm. By the proof of
(iv), for a product packet $V_k$ weighs the spectral measure of the slice
field by $\mathcal Q\ge\kappa_g/E$ at energies $E\ge4/\ell_I$, while
$C_k(0)$ weighs it by $W^2\le\gamma_g^2e^{-2Et_0}$: (M$_Z$) says that the
part of the variance carried at high energy, which the reflection
suppresses over the distance $2t_0$, is bounded by a multiple of the
reflected norm, and it implies $(\mathrm N_0)$. In the strong-coupling
range $\Upsilon_k$ grows exponentially in $1/a_k$ by (v). Example (vi) has
the lattice symmetry, reflection positivity, the gap $ma_k$ and ratios
$\rho_k(u,\sigma)=e^{-m\sigma}$ independent of $k$, and (M$_Z$) fails for
it; so (M$_Z$) does not follow from $(\mathrm N_u)$ and these properties.
By Remark~\ref{rem:markov}, (M$_{\mathrm{loc}}$) does not follow from
bounds on two-point functions. Every inequality that holds, with
constants independent of $k$, for the states of
Theorem~\ref{thm:strongratio} along all sequences of couplings in
$[0,0.348]$ holds along sequences on which (M$_Z$) fails by (v), and (M)
fails with it; so no such inequality implies (M$_Z$) or (M). This applies
to every consequence of reflection positivity at all $\beta_W\ge0$, such
as the chessboard estimates~\cite{FILS78}, and to the bounds of class (H)
of Proposition~\ref{prop:upperbounds}; a proof of (M) has to use that the
couplings leave the strong-coupling range. A sufficient condition without smearing
follows from H\"older's and Minkowski's inequalities and translation
invariance: if
\[
\sup_kZ_k\bigl\|\varphi_k(0)-\omega_k(\varphi_k(0))\bigr\|_{L^n(\omega_k)}
<\infty\qquad(n\ge1),
\]
then $\|Z_kA_k(f)\|_{L^n(\omega_k)}$ is at most $|Q|_k\|f\|_\infty$ times
this supremum, and (M) holds. This pointwise bound on the renormalised
flowed field is not proved.

\emph{The flow does not bound the field.} Part (i) of
Proposition~\ref{prop:msplit} is the bound that uses only
$\|\Phi\|_\infty$. The spatial flow at a positive flow time does not
improve it configuration by configuration.

\begin{proposition}\label{prop:stationary}
Let $G=\SU(N)$, $N\ge2$, $\zeta=e^{2\pi i/N}$, and let $U^*$ be the
configuration with all temporal links equal to $1$ and spatial links
\[
U^*_{(x,x+e_1)}=1,\quad U^*_{(x,x+e_2)}=\zeta^{x_1},\quad
U^*_{(x,x+e_3)}=\zeta^{x_1+x_2},
\]
multiples of the identity.

\textup{(i)} Every spatial plaquette of $U^*$ is $\zeta^{\pm1}$, and
$\Phi_s(gU^*)=gU^*$ and $\Phi_s(g1)=g1$ for every gauge transformation
$g$ and every $s\in\R$.

\textup{(ii)} Let $\Phi$ be the sum of $N-\ReTr U_p$ over the twelve
spatial plaquettes with a corner at $0$. Then for all $x$ and $s$
\[
\Phi_x\circ\Phi_s(U^*)=12N\bigl(1-\cos(2\pi/N)\bigr),\qquad
\Phi_x\circ\Phi_s(1)=0 .
\]

\textup{(iii)} Let $\omega(O)=\mu(O^F)$ for gauge-invariant $O$, with
$\mu$ a Gibbs measure of $\gamma^F$ at $\beta\ge0$, as for the states of
Theorem~\textup{\ref{thm:osaxioms}}, let $\Phi$ be as in \textup{(ii)} and
$f\ge0$. Then the $\omega$-essential supremum and infimum of $A_k(f)$
differ by at least $12N(1-\cos(2\pi/N))\,a_k^4\sum_xf(a_kx)$, at every
flow time, and
\[
\|Z_kA_k(f)\|_{L^\infty(\omega)}\ge6N\Bigl(1-\cos\frac{2\pi}N\Bigr)Z_k\,
a_k^4\sum_xf(a_kx) .
\]
\end{proposition}

\begin{proof}
(i) Let $1\le i<j\le3$. The plaquette at $x$ in the plane of $e_i$ and $e_j$ is
\[
U_{(x,x+e_i)}U_{(x+e_i,x+e_i+e_j)}U^{-1}_{(x+e_j,x+e_i+e_j)}U^{-1}_{(x,x+e_j)} .
\]
For $U^*$ and $(i,j)=(1,2),(1,3),(2,3)$ it is
\[
\zeta^{x_1+1}\zeta^{-x_1},\quad\zeta^{x_1+x_2+1}\zeta^{-x_1-x_2},\quad
\zeta^{x_1}\zeta^{x_1+x_2+1}\zeta^{-x_1}\zeta^{-x_1-x_2},
\]
that is $\zeta$; with the opposite orientation it is $\zeta^{-1}$. Let $e$ be a
spatial link and $X$ in the Lie algebra of $\SU(N)$. All links of $U^*$
are central, so replacing $U^*_e$ by $U^*_ee^{\epsilon X}$ changes a
plaquette $p\ni e$ into $c\,e^{\pm\epsilon X}$ with $c=\zeta^{\pm1}$, and
\[
\frac d{d\epsilon}\ReTr\bigl(c\,e^{\pm\epsilon X}\bigr)\Big|_{\epsilon=0}
=\pm\mathrm{Re}\bigl(c\Tr X\bigr)=0 ,
\]
since $\Tr X=0$. So the gradient in the flow equation vanishes at $U^*$,
and $\Phi_s(U^*)=U^*$ by the uniqueness in
Proposition~\ref{prop:spatialflow}(i). The same computation with $c=1$
applies to the configuration $1$, and the flow commutes with gauge
transformations.

(ii) $N-\ReTr(\zeta^{\pm1}1)=N(1-\cos(2\pi/N))$ for each of the twelve
plaquettes, and $N-\ReTr1=0$; by (i) the flow does not move either
configuration.

(iii) As in the proof of Lemma~\ref{lem:gaugefix}, choosing a base point
on each component of $F$ gives a gauge transformation $g$ with
$(gU^*)_e=1$ on $F$; let $Q^*$ be the restriction of $gU^*$ to the active
links, and $Q^1\equiv1$. The functions $F_x=(\Phi_x\circ\Phi_{s_k})^F$ are
uniform limits of continuous functions of finitely many active links
(Proposition~\ref{prop:spatialflow}(ii)), and gauge invariance gives
$F_x(Q^*)=\Phi_x\circ\Phi_{s_k}(U^*)$. Given $\eta>0$ and the finite set
$X_f$ of $x$ with $f(a_kx)\ne0$, there is a neighbourhood of $Q^*$, fixed
by conditions on finitely many links $B$, on which $|F_x-F_x(Q^*)|<\eta$
for $x\in X_f$, and similarly for $Q^1$. Given the other links, the
conditional law under $\mu$ of the links of $B$ has density
proportional to $\exp(N\beta\sum_p\ReTr Q^F_p)$ with respect to Haar
measure, the sum running over the plaquettes meeting $B$, and this density
is at least $e^{-2N^2\beta|P_B|}$, with $|P_B|$ the number of these
plaquettes. So both neighbourhoods have positive probability. On them
$A_k(f)$ is within $\eta a_k^4\sum_xf(a_kx)$ of its values at $Q^*$ and
$Q^1$, which differ by $12N(1-\cos(2\pi/N))a_k^4\sum_xf(a_kx)$ by (ii).
Since $\eta$ is arbitrary, this gives the first claim, and the
$L^\infty$ norm is at least half the difference.
\end{proof}

So the bound of Proposition~\ref{prop:msplit}(i) is attained up to a
constant factor at every flow time, and it gives (M) only when $Z_k$ is
bounded. Away from the configurations of least action the flow has
stationary points at which the flowed energy density keeps its lattice
size; a proof of (M) by way of the flow has to bound the probability of
the configurations near such points, which is a property of the measure
and not of the flow.

\emph{Rotations as Ward identities.} For $X\in\mathfrak{so}(4)$ and $f\in
C^1_c(\R^4)$ let $L_Xf(x)=\nabla f(x)\cdot Xx$, the derivative of
$f\circ e^{\epsilon X}$ at $\epsilon=0$, and $E_{\mu\nu}$ as in the proof
of Proposition~\ref{prop:rotations}.

\begin{lemma}\label{lem:ward}
Let $S$ be a family as in Theorem~\textup{\ref{thm:osaxioms}(i)--(ii)},
$X\in\mathfrak{so}(4)$ and $n\ge1$. Then $S_n(f_1\circ e^{-\epsilon X},
\dots,f_n\circ e^{-\epsilon X})=S_n(f_1,\dots,f_n)$ for all $\epsilon\in\R$
and $f_j\in C_c(\R^4)$ if and only if
\[
\sum_{j=1}^nS_n(f_1,\dots,L_Xf_j,\dots,f_n)=0
\]
for all $f_j\in C^\infty_c(\R^4)$.
\end{lemma}

\begin{proof}
Let $R_\epsilon=e^{\epsilon X}$ and $F(\epsilon)=S_n(f_1\circ R_\epsilon,
\dots,f_n\circ R_\epsilon)$ for $f_j\in C^\infty_c(\R^4)$. Since $R_\epsilon$
commutes with $X$ and $\nabla(f\circ R)(x)=R^{\mathsf T}\nabla f(Rx)$,
\[
L_X(f\circ R_\epsilon)(x)=\nabla f(R_\epsilon x)\cdot R_\epsilon Xx
=(L_Xf)(R_\epsilon x).
\]
By Taylor's formula $h^{-1}(f\circ R_{\epsilon+h}-f\circ R_\epsilon)$
converges uniformly to $(L_Xf)\circ R_\epsilon$ as $h\to0$, with supports
in a fixed cube for $|h|\le1$, so the bound of
Theorem~\ref{thm:osaxioms}(i) shows that $F$ is differentiable with
$F'(\epsilon)$ equal to the sum of the lemma at the functions $f_j\circ
R_\epsilon$. If the sum vanishes, $F$ is constant, which is the invariance
for smooth $f_j$, and the bound and the density of $C^\infty_c$ in $C_c$ in
the supremum norm on a cube give it for all $f_j$. Conversely invariance
gives $F'(0)=0$.
\end{proof}

For $X\in\mathfrak{so}(4)$ and $f_j\in C^\infty_c(\R^4)$ put
\[
\Delta^X_k(f_1,\dots,f_n)=\sum_{j=1}^n\omega_k\Bigl(Z_kA_k(L_Xf_j)
\prod_{i\ne j}Z_kA_k(f_i)\Bigr),
\]
the derivative at $\epsilon=0$ of the lattice moment
$\omega_k(\prod_jZ_kA_k(f_j\circ e^{\epsilon X}))$, a finite sum. It
measures the breaking of the rotation by the lattice and by the flow.

\begin{proposition}\label{prop:wardform}
Assume the hypotheses of Theorem~\textup{\ref{thm:osaxioms}}.

\textup{(i)} $\Delta^X_k(f_1,\dots,f_n)\to0$ for all $n$ and $f_j\in
C^\infty_c(\R^4)$ if and only if every subsequential limit is invariant
under the group $\{e^{\epsilon X}\}$.

\textup{(ii)} Let $X\ne0$ lie in $\mathfrak{so}(3)_{\mathrm{sp}}$, for
instance $X=E_{12}$. Then \textup{(W)} holds if and only if
$\Delta^X_k(f_1,\dots,f_n)\to0$ for all $n$ and $f_j\in C^\infty_c(\R^4)$.

\textup{(iii)} Let $X=E_{01}$. Then $\Delta^X_k(f_1,\dots,f_n)\to0$ for
all $n$ and $f_j\in C^\infty_c(\R^4)$ if and only if every subsequential
limit is invariant under $\mathrm O(4)$. For the family of
Proposition~\textup{\ref{prop:osobstruction}(c)} the identity of
Lemma~\textup{\ref{lem:ward}} with $X=E_{01}$ fails.

\textup{(iv)} If \textup{(T1)--(T3)} hold and $a_k^4W_k\to0$, the
conditions in \textup{(ii)} and \textup{(iii)} need only be imposed for
$n=2$.
\end{proposition}

\begin{proof}
(i) Let $S$ be the limit along a subsequence. By
Theorem~\ref{thm:osaxioms}(i), applied to the functions $L_Xf_j\in
C^\infty_c$, $\Delta^X_k$ converges along it to the sum of
Lemma~\ref{lem:ward}; if $\Delta^X_k\to0$, the lemma gives the
invariance. If $|\Delta^X_k(f_1,\dots,f_n)|\ge\eta>0$ along a subsequence,
a refinement given by Theorem~\ref{thm:osaxioms}(i) has a limit for which
the sum of Lemma~\ref{lem:ward} is at least $\eta$ in absolute value, and
that limit is not invariant.

(ii) $e^{\epsilon X}$ is the rotation about the line $\ker X$ through an
angle proportional to $\epsilon$, of infinite order for all but countably
many $\epsilon$. If (W) holds, every limit is invariant under $\mathrm
O(3)\times\mathrm O(1)$, as stated after (W), and (i) gives $\Delta^X_k\to0$.
Conversely, by (i) each $G_S$ contains a spatial rotation of infinite
order, so $G_S\supseteq\mathrm O(3)\times\mathrm O(1)$ by
Proposition~\ref{prop:rotations}(ii), and (W) follows.

(iii) $e^{\epsilon E_{01}}$ rotates the $(0,1)$ plane, has infinite order
for $\epsilon\notin\pi\mathbb Q$ and moves $e_0$ off $\pm e_0$ for
$\epsilon\notin\pi\Z$; Proposition~\ref{prop:rotations}(iii) and (i) give
the equivalence. The family of Proposition~\ref{prop:osobstruction}(c)
has $G_S=\mathrm O(3)\times\mathrm O(1)$, which does not contain
$e^{\epsilon E_{01}}$ for $\epsilon\notin\pi\Z$, so by
Lemma~\ref{lem:ward} the identity fails for some $f_j$.

(iv) By Theorem~\ref{thm:higher}(v) every limit is Gaussian, so it is
invariant under a rotation if and only if $S_2$ is, and the proofs of (i)
and of Lemma~\ref{lem:ward} apply to $n=2$ alone.
\end{proof}

So the lattice estimate that gives the spatial rotations is
$\Delta^X_k\to0$ for one $X\in\mathfrak{so}(3)_{\mathrm{sp}}$, with no
rate; a bound $|\Delta^X_k(f_1,\dots,f_n)|\le C(f_1,\dots,f_n)a_k^p$ with
$p>0$ would suffice and is not proved. For $X=E_{12}$ the rotation by
$\pi/2$ lies in $W_3$, so $\epsilon\mapsto\omega_k(\prod_jZ_kA_k(f_j\circ
e^{\epsilon X}))$ has period $\pi/2$, and the integral of
$\Delta^X_k(f_1\circ e^{\epsilon X},\dots,f_n\circ e^{\epsilon X})$ over a
period vanishes at every $k$: the lattice symmetry cancels the breaking on
average over the angle, and (ii) asks for the cancellation at each angle
in the limit. For the time--space generators the same identity is the
condition for $\mathrm O(4)$, and part (iii) shows that it fails for the
spatially flowed free field at a positive flow time.

\emph{The four-dimensional flow.} The flow in all four directions
preserves $\mathrm O(4)$, and it loses reflection positivity already for
the free field.

\begin{proposition}\label{prop:fourflow}
\textup{(i)} Let $t_f>0$ and $\mu>0$. The centred Gaussian field on $\R^4$
with covariance
\[
\widehat C(p)=e^{-2t_f|p|^2}(|p|^2+\mu^2)^{-1},
\]
the massive free field flowed by the four-dimensional heat flow for the
time $t_f$, is invariant under translations and $\mathrm O(4)$ and is not
reflection positive: there is a real $f\in C^\infty_c(\R^4)$ supported in
$\{t>0\}$ with $\iint f(\theta x)C(x-y)f(y)\,dx\,dy<0$.

\textup{(ii)} Let $S^j$, $j\ge1$, be families as in
Theorem~\textup{\ref{thm:osaxioms}(i)--(ii)}, each invariant under
$\mathrm O(3)\times\mathrm O(1)$, bounded by $M_n(Q)\prod_j\|f_j\|_\infty$
uniformly in $j$, and with $S^j_n(f_1,\dots,f_n)\to S^0_n(f_1,\dots,f_n)$
for all $n$ and $f_i\in C_c(\R^4)$. Then $G_{S^0}=\mathrm O(4)$ if and
only if $S^0$ is invariant under the exchange of $e_0$ and $e_1$.
\end{proposition}

\begin{proof}
(i) Invariance is clear. Put
\[
H_{\mathbf p}(u)=\frac1{2\pi}\int e^{ip_0u}\widehat C(p_0,\mathbf p)
\,dp_0 ,
\]
an even real function, smooth
in $u$ and continuous in $(\mathbf p,u)$, with $|H_{\mathbf p}(u)|\le
H_{\mathbf p}(0)\le H_0(0)$. For $f=g\otimes h$ with $g$ supported in
$(0,\infty)$ and $g,h$ real, the spatial Fourier transform gives
\[
\begin{split}
\iint f(\theta x)C(x-y)f(y)\,dx\,dy
&=(2\pi)^{-3}\!\int|\hat h(\mathbf p)|^2G_{\mathbf p}\,d\mathbf p,\\
G_{\mathbf p}&=\iint g(s)g(t)H_{\mathbf p}(s+t)\,ds\,dt .
\end{split}
\]
Since $H_0(0)>0$ and $H_0''(0)=-(2\pi)^{-1}\int p_0^2\widehat C(p_0,0)
\,dp_0<0$, $\log H_0$ is strictly concave on an interval $[0,2\delta]$.
For $0<u_1<u_2<\delta$ this gives $H_0(u_1+u_2)^2>H_0(2u_1)H_0(2u_2)$, so
the matrix $(H_0(u_i+u_j))_{i,j\le2}$ has negative determinant and there
is a real $c$ with $\sum_{i,j}c_ic_jH_0(u_i+u_j)<0$. Let $j_\eta\ge0$ be a
mollifier with integral $1$ supported in $[-\eta,\eta]$, $\eta<u_1$, and
$g=c_1j_\eta(\cdot-u_1)+c_2j_\eta(\cdot-u_2)$; for small $\eta$,
$G_0<0$ by continuity of $H_0$. Fix such $g$; then $\mathbf p\mapsto
G_{\mathbf p}$ is continuous and bounded by $\|g\|_1^2H_0(0)$. For a real
nonzero $h_1\in C^\infty_c(\R^3)$ and $h_L(\mathbf x)=L^{-3/2}h_1(\mathbf
x/L)$, the right side for $h=h_L$ is $(2\pi)^{-3}\int|\hat h_1(\mathbf
q)|^2G_{\mathbf q/L}\,d\mathbf q$, which tends to $\|h_1\|_2^2G_0<0$ as
$L\to\infty$ by dominated convergence.

(ii) The bound makes each condition $S^0_n(f_1\circ R^{-1},\dots)=
S^0_n(f_1,\dots)$ a limit of the same conditions for $S^j$, so
$G_{S^0}\supseteq\mathrm O(3)\times\mathrm O(1)$, which is infinite. The
exchange $g$ has $ge_0=e_1$, and Proposition~\ref{prop:rotations}(iii)
gives the claim; the converse is clear.
\end{proof}

At $t_f=0$ the function $H_{\mathbf p}(u)=e^{-\omega|u|}/(2\omega)$ is
log-linear on $(0,\infty)$, and the field is reflection positive. The
proof of (i) shows that reflection positivity needs the matrices
$(H_{\mathbf p}(u_i+u_j))$ with $u_i>0$ to be positive semidefinite, which
makes $H_{\mathbf p}$ log-convex on $(0,\infty)$; a smooth even function
with $H''(0)<0$ is not log-convex near $0$. So at a positive
flow time the spatial flow keeps reflection positivity and loses
$\mathrm O(4)$ (Proposition~\ref{prop:osobstruction}(c)), and the
four-dimensional flow keeps $\mathrm O(4)$ and loses reflection
positivity. By part (ii), at vanishing flow time, for limits $S^0$ of
families that satisfy (W) at positive flow times with uniform bounds,
$\mathrm O(4)$ reduces to one discrete symmetry, the exchange of time with
a spatial axis, which the unflowed lattice theory has; the interchange of
the limits $k\to\infty$ and $t_f\to0$ that would carry it to $S^0$, and the
renormalisation of the fields as $t_f\to0$, are not treated here.

\emph{One limit under a renormalisation condition.} Proposition
\ref{prop:uniquelimit}(iii) uses the convergence of one ratio. Choosing the
couplings so that it holds is a renormalisation condition:
\begin{enumerate}[label=\textup{(RC)},leftmargin=*]
\item There are a dyadic $\sigma_0>0$ and $\rho_*\in(0,1)$ with
$\rho_k(0,\sigma_0)\to\rho_*$.
\end{enumerate}
That a tuning with (RC) exists is not proved. Since (RC) contains
$(\mathrm N_0)$, it is not weaker than the open input of
Theorem~\ref{thm:flowlimit}.

Under (M), let $\mathfrak X$ be the set of families $S=(S_n)$ of
multilinear forms on $C_c(\R^4)$ with $|S_n(f_1,\dots,f_n)|\le M_n(Q)
\prod_j\|f_j\|_\infty$ for $f_j$ supported in a cube $Q$. For $L\in\mathbb
N$ let $\mathcal F_L$ be a countable $\mathbb Q(i)$-linear set of
functions supported in $[-L,L]^4$, dense there in the supremum norm, let
$P_1,P_2,\dots$ enumerate the tuples of elements of
$\bigcup_L\mathcal F_L$, and put $d(S,S')=\sum_i2^{-i}\min(1,|S(P_i)-
S'(P_i)|)$. By the bounds and density, $d(S^m,S)\to0$ if and only if
$S^m_n(f_1,\dots,f_n)\to S_n(f_1,\dots,f_n)$ for all $n$ and $f_j\in
C_c(\R^4)$, and by the diagonal argument of Theorem~\ref{thm:higher}(ii)
$(\mathfrak X,d)$ is a compact metric space. For $k\ge k_0$ the lattice
moments $x_k=(\omega_k(\prod_jZ_kA_k(f_j)))_n$ lie in $\mathfrak X$; let
$\mathfrak L$ be their set of limit points, the set of subsequential
limits, and put
\[
\begin{split}
\delta_k(f_1,\dots,f_n)&=\omega_{k+1}\Bigl(\prod_jZ_{k+1}A_{k+1}(f_j)
\Bigr)\\
&\quad-\omega_k\Bigl(\prod_jZ_kA_k(f_j)\Bigr).
\end{split}
\]

\begin{lemma}\label{lem:limitset}
If $(x_k)$ is a sequence in a compact metric space with
$d(x_k,x_{k+1})\to0$, its set of limit points is nonempty and connected.
\end{lemma}

\begin{proof}
The set $L$ of limit points is nonempty and closed. If $L=A\cup B$ with
$A,B$ disjoint, closed and nonempty, let $3\eta$ be their distance and
$A_\eta,B_\eta$ their open $\eta$-neighbourhoods, at distance at least
$\eta$. The sequence enters both infinitely often, and once
$d(x_k,x_{k+1})<\eta$ it cannot pass from one to the other in one step, so
infinitely many $x_k$ lie in the compact complement of $A_\eta\cup
B_\eta$, which then contains a limit point. That contradicts $L\subseteq
A\cup B$.
\end{proof}

\begin{proposition}\label{prop:tuned}
\textup{(i)} \textup{(RC)} implies $(\mathrm N_u)$ for every dyadic
$u\ge0$, and every limit of Theorem~\textup{\ref{thm:flowlimit}} along a
subsequence is nontrivial and has $\rho(\sigma_0)=\rho_*$. Under the
hypothesis of Theorem~\textup{\ref{thm:transfer}}, $m_*\le\sigma_0^{-1}
\log(1/\rho_*)$. For $\SU(2)$, \textup{(RC)} implies $\beta_{W,k}>0.348$
for all large $k$. Under \textup{(M)}, every $S\in\mathfrak L$ has
$S_2(\bar f_0\circ\theta,f_0(\cdot-(\sigma_0,0)))=\rho_*$.

\textup{(ii)} Assume the hypotheses of
Theorem~\textup{\ref{thm:osaxioms}}. Then \textup{(U)} holds if and only if
the following hold:
\begin{enumerate}[label=\textup{(U\arabic*)},leftmargin=*]
\item $\delta_k(f_1,\dots,f_n)\to0$ for all $n$ and $f_j\in C_c(\R^4)$;
\item $\mathfrak L$ is totally disconnected.
\end{enumerate}

\textup{(iii)} Under the same hypotheses, if
$\sum_k|\delta_k(f_1,\dots,f_n)|<\infty$ for all $n$ and all $f_j$ in a
set whose linear span is dense in the continuous functions supported in
each cube, then \textup{(U)} holds.

\textup{(iv)} Let $m>0$, $q_k=e^{-ma_k}$, $\varepsilon_k=2+\sin(\log k)$,
$K_\varepsilon(\mathbf z)=e^{-|\mathbf z|^2/\varepsilon}$ on $\R^3$, let
$\phi_k$ be the centred Gaussian field on $\Z^4$ with covariance
\[
q_k^{|x_0-y_0|}K_{\varepsilon_k}\bigl(a_k(\mathbf x-\mathbf y)\bigr),
\]
$A_k(f)=\sum_xa_k^4f(a_kx)\phi_k(x)$, and $f_0\ge0$ nonzero. The law of
$\phi_k$ is invariant under translations and $\Gamma$ and reflection
positive for the time reflections through sites and bisecting links, and
its transfer matrix has gap $ma_k$. Moreover $\rho_k(u,\sigma)=
e^{-m\sigma}$ for all $u,\sigma$, so \textup{(RC)} holds for every
$\sigma_0$; \textup{(T1)--(T3)} hold with $r_k=1$ for large $k$, and
\textup{(M)}, \textup{(W)} and \textup{(U1)} hold, with
$|\delta_k(f_1,\dots,f_n)|\le C/k$ for $f_j\in C^1_c(\R^4)$. But
$\mathfrak L$ is homeomorphic to $[1,3]$, and \textup{(U)} fails.
\end{proposition}

\begin{proof}
(i) The first claims are Proposition~\ref{prop:ratioexact}(iii) and
Theorem~\ref{thm:flowlimit}(ii). Under the hypothesis of
Theorem~\ref{thm:transfer} the gap is at least $m_*a_k$ on
$\Omega_k^\perp$, and as in the proof of Theorem~\ref{thm:strongratio}
$\rho_k(0,\sigma_0)\le e^{-m_*\sigma_0}$, so $\rho_*\le e^{-m_*\sigma_0}$.
The statement for $\SU(2)$ is Theorem~\ref{thm:strongratio}. The last
claim is the computation in the proof of
Proposition~\ref{prop:uniquelimit}(iii).

(ii) If (U) holds, $x_k$ converges in $\mathfrak X$ by
Proposition~\ref{prop:uniquelimit}(i), so $d(x_k,x_{k+1})\to0$, which is
(U1), and $\mathfrak L$ is a point. Conversely (U1) is $d(x_k,x_{k+1})\to
0$, so $\mathfrak L$ is connected by Lemma~\ref{lem:limitset}; a
nonempty, connected and totally disconnected set is a point, and (U)
follows.

(iii) The moments of tuples from the set converge, being Cauchy; by
multilinearity so do those of tuples from its span, and by (M) and density
all moments converge. Proposition~\ref{prop:uniquelimit}(i) gives (U).

(iv) $K_\varepsilon$ is positive definite on $\R^3$, its Fourier
transform being positive, hence on $a_k\Z^3$, and the field is the
stationary Markov chain of the proof of
Proposition~\ref{prop:osobstruction}(a) with $\gamma$ the Gaussian law of
covariance $K_{\varepsilon_k}(a_k(\mathbf x-\mathbf y))$; this gives
reflection positivity, the gap and, since $K_\varepsilon$ is radial, the
invariance. As in Proposition~\ref{prop:msplit}(vi), the time factor of
the covariance gives $C_k(2u+\sigma)=e^{-m\sigma}C_k(2u)$. The kernel
$k_\varepsilon(z)=e^{-m|z_0|}K_\varepsilon(\mathbf z)$ is bounded by $1$
and Lipschitz, uniformly in $\varepsilon\in[1,3]$, and the covariance of
$A_k(f)$ and $A_k(f')$ is a Riemann sum of mesh $a_k$ for $\iint
f(x)f'(y)k_{\varepsilon_k}(x-y)\,dx\,dy$, with error at most $C(f,f')a_k$
for $f,f'\in C^1_c$ and tending to $0$ uniformly in $\varepsilon$ for
$f,f'\in C_c$. In particular $C_k(0)$ differs by $o(1)$ from
$c(\varepsilon_k)$, where $c(\varepsilon)=\iint f_0(\theta x)f_0(y)
k_\varepsilon(x-y)\,dx\,dy$ is positive and continuous on $[1,3]$. With
$w_k(z)=q_k^{|z_0|}e^{-a_k^2|\mathbf z|^2/3}$, which bounds the covariance
since $\varepsilon_k\le3$, $a_k^4W_k\to(2/m)(3\pi)^{3/2}$, and (T1) holds
with $K_2=1$, $K_n=0$ for $n\ge3$, (T2) for large $k$, and (T3);
Theorem~\ref{thm:ostree}(i) gives (M). Let $S^\varepsilon$ be the
Gaussian family with
\[
S^\varepsilon_2(f,f')=c(\varepsilon)^{-1}\iint f(x)f'(y)
k_\varepsilon(x-y)\,dx\,dy .
\]
By Wick's rule, $|x_k(f_1,\dots,f_n)-S^{\varepsilon_k}(f_1,\dots,f_n)|$
tends to $0$, and is at most $Ca_k$ for $f_j\in C^1_c$. The derivative of
$k_\varepsilon$ in $\varepsilon$ is bounded on compact sets uniformly in
$\varepsilon\in[1,3]$ and $c>0$ there, so $|S^\varepsilon(f_1,\dots,f_n)-
S^{\varepsilon'}(f_1,\dots,f_n)|\le C|\varepsilon-\varepsilon'|$, and
$|\varepsilon_{k+1}-\varepsilon_k|\le\log(1+1/k)\le1/k$; this gives the
bound on $\delta_k$, and (U1) follows by approximation and (M). Since $\log
k\to\infty$ with increments tending to $0$, the limit points of
$(\varepsilon_k)$ form $[1,3]$, so $\mathfrak L=\{S^\varepsilon:1\le
\varepsilon\le3\}$. Each $S^\varepsilon$ is invariant under $\mathrm O(3)
\times\mathrm O(1)$, since $k_\varepsilon$ is, which gives (W). If
$S^\varepsilon_2=S^{\varepsilon'}_2$, the continuous kernels
$k_\varepsilon/c(\varepsilon)$ and $k_{\varepsilon'}/c(\varepsilon')$
coincide; at $z=0$ this gives $c(\varepsilon)=c(\varepsilon')$, and then
$K_\varepsilon=K_{\varepsilon'}$, so $\varepsilon=\varepsilon'$. So
$\varepsilon\mapsto S^\varepsilon$ is a continuous injection of $[1,3]$
onto $\mathfrak L$, a homeomorphism.
\end{proof}

So (RC) fixes the value of one functional on every limit and leaves (U1)
and (U2) open: example (iv) satisfies (RC), (M), (W), the tree bounds and
(U1), and its limits form an interval; the same field with
$\varepsilon_k$ alternating between $1$ and $3$ satisfies (RC), (M),
(W), the tree bounds and (U2), and has two limits. Part (iii) is the form
that a scale-by-scale analysis would supply. Along the one-loop tuning of
Proposition~\ref{prop:scalelosses}, $\beta_k=hk+O(1)$, so a bound
$|\delta_k(f_1,\dots,f_n)|\le C/\beta_k$, of first order in the running
coupling, is of the size $C/k$ of example (iv) and does not imply (U),
while a bound $C\beta_k^{-p}$ with $p>1$ is summable and gives (U) by
(iii). As for the ratio in Proposition~\ref{prop:scalelosses}, a bound on
the change of the moments from one scale to the next gives (U) only if it
is better than first order in the running coupling, or if the changes
cancel between scales.

\begin{remark}\label{rem:rotatedlattice}
Let $f_0$ be invariant under the spatial rotations and
$R\in\SO(3)_{\mathrm{sp}}$. The moments $x^R_k=(\omega_k(\prod_jZ_kA_k(f_j
\circ R^{-1})))_n$ are those of the theory on the rotated lattice
$R(a_k\Z^4)$, whose packet of $f_0$ is $A_k$; it has the same $C_k$, $Z_k$
and $\rho_k$, and satisfies (RC) when the original theory does. The
sequence $x_1,x^R_1,x_2,x^R_2,\dots$ converges if and only if (U) holds
and the difference in (W) for $R$ tends to $0$: if it converges, both
subsequences have the same limit, and conversely. For $R$ of infinite order
this is (U) and (W) together, the statement that the limit does not depend
on which of the lattices $R(a_k\Z^4)$ is used. Example (a) of
Proposition~\ref{prop:osobstruction} satisfies (RC), since its time
dependence factorises as in Proposition~\ref{prop:msplit}(vi), as well as
(M), (U) and the tree bounds, and not (W); example (iv) of
Proposition~\ref{prop:tuned} satisfies (RC), (M), (W) and the tree
bounds, and not (U).
\end{remark}

\emph{The time direction and the slice field.} The two parts of (M) can be
compared with correlations of slice fields, as the ratio was in
Proposition~\ref{prop:sliceratio}. In the time direction the comparison is
exact, because the transfer matrix is positive. In the spatial directions no
such comparison is available: the spatial flow acts within each time slice
and mixes the two sides of every spatial reflection plane. For
$h'\in C_c(\R^3)$ put
\[
U^{h'}_k=\sum_{x\in\Z^3}a_k^3h'(a_kx)\bigl(\varphi_k(0,x)-\omega_k(
\varphi_k(0,x))\bigr),
\]
and, for $r\in a_k\Z_{\ge0}$ and $\delta>0$,
\[
\begin{split}
D^{h'}_k(r)&=\omega_k\bigl(\bar U^{h'}_k\,\tau_{r/a_k}U^{h'}_k\bigr),\\
I^{h'}_k(\delta)&=a_k\!\!\sum_{r\in a_k\Z,\,0\le r<\delta}\!\!D^{h'}_k(r).
\end{split}
\]
For the spatial factor $h$ of a product packet, $U^h_k=U_k$ and
$D^h_k=D_k$ are those of Proposition~\ref{prop:sliceratio}; write
$I_k=I^h_k$. As in the proof of Proposition~\ref{prop:msplit}(iv),
$D^{h'}_k(r)=\ip u{\mathbb T_k^{r/a_k}u}$ with $u=\Psi_{U^{h'}_k}$.

\begin{lemma}\label{lem:timekernel}
Let $\mathbb T$ be self-adjoint with $0\le\mathbb T\le1$ on a Hilbert space,
let $v_n$, $n\in\Z$, be vectors, nonzero only for $n$ in a set of $N$
consecutive integers, put $D_n(j)=\ip{v_n}{\mathbb T^jv_n}$ and
\[
B=\sum_{n,n'\in\Z}\ip{v_n}{\mathbb T^{|n-n'|}v_{n'}} .
\]

\textup{(i)} $|B|\le2N\max_n\sum_{j=0}^{N-1}D_n(j)$.

\textup{(ii)} If $v_n=w_nv$ with $w_n\ge0$, and $w_n\ge\eta$ on a set of
$M\ge1$ consecutive integers, then, with $D(j)=\ip v{\mathbb T^jv}$,
\[
B\ge\eta^2M\sum_{j=0}^{\lceil M/2\rceil-1}D(j) .
\]

\textup{(iii)} $D(j)$ is nonnegative and nonincreasing in $j$, and
$\sum_{j<pq}D(j)\le q\sum_{j<p}D(j)$ for integers $p,q\ge1$.
\end{lemma}

\begin{proof}
(i) Since $\mathbb T^j\ge0$, the Cauchy--Schwarz inequality for the form
$\ip\cdot{\mathbb T^j\cdot}$ gives $|\ip{v_n}{\mathbb T^jv_{n'}}|\le
\frac12(D_n(j)+D_{n'}(j))$. Summing over $n,n'$ and using the symmetry,
$|B|\le\sum_n\sum_{n'}D_n(|n-n'|)$, and for fixed $n$ the integers $n'$
with $v_{n'}\ne0$ give each value of $|n-n'|$ at most twice, all values
below $N$.

(ii) All terms of $B$ are nonnegative, since $D\ge0$. Keep the pairs in the
set $J$ of $M$ consecutive integers. An element of $J$ has at least
$\lceil M/2\rceil-1$ further elements of $J$ on one of its sides, so its row
contributes at least $\eta^2\sum_{j<\lceil M/2\rceil}D(j)$.

(iii) $D(j)=\int\lambda^jd\nu$ for the spectral measure $\nu$ of
$\mathbb T$ at $v$, carried by $[0,1]$. Each of the $q$ blocks of $p$
consecutive terms is at most the first block.
\end{proof}

By (iii), $D^{h'}_k$ is nonincreasing and $I^{h'}_k(p\delta)\le
pI^{h'}_k(\delta)$ for integers $p\ge1$ and $\delta\in a_k\Z$. By (i) and
(ii), with $v_n=\Psi_{U^{h'}_k}$ for $0\le a_kn<\delta$, the number
$\delta^{-1}I^{h'}_k(\delta)$ lies between one half and twice the variance
of the average of $\tau_nU^{h'}_k$ over these $n$: $I^{h'}_k(\delta)$ is the
variance of the slice field averaged over a physical time $\delta$, times
$\delta$. In the rest of this paragraph the states are invariant under
translations and $\vartheta$ and reflection positive, with the transfer
matrices of Appendix~\ref{app:transfer}, $\Phi$ is real, and $f_0=g\otimes h$
is a product packet as in Proposition~\ref{prop:sliceratio}, with an interval
$I$ of length $\ell_I>0$ and $c_g>0$ such that $g\ge c_g$ on $I$, as in
Proposition~\ref{prop:msplit}(iv).

\begin{proposition}\label{prop:mzslice}
Let $\delta>0$ be dyadic and let $k$ be so large that $\delta/a_k\in\Z$ and
$a_k\le\min(\ell_I/4,\delta)$.

\textup{(i)} Put $T_g=t_1-t_0+\delta$ and
\[
\begin{split}
c_-(\delta)&=\frac{3c_g^2\ell_I}{4\lceil8\delta/(3\ell_I)\rceil},\qquad
c_+(\delta)=2\|g\|_\infty^2T_g\Bigl\lceil\frac{T_g}\delta\Bigr\rceil.
\end{split}
\]
Then $c_-(\delta)I_k(\delta)\le V_k\le c_+(\delta)I_k(\delta)$ and
\[
\bigl(\tfrac34c_g\ell_I\bigr)^2D_k(2a_kn_1)\le C_k(0)\le
\|g\|_\infty^2T_g^2\,D_k(2a_kn_0) .
\]

\textup{(ii)} Consider
\begin{enumerate}[label=\textup{(Z$_{\mathrm{sl}}$)},leftmargin=*]
\item There are a dyadic $\delta>0$ and $C<\infty$ with
$I_k(\delta)\le C\,D_k(\delta)$ for all large $k$.
\end{enumerate}
If \textup{(Z$_{\mathrm{sl}}$)} holds for one dyadic $\delta$, it holds for
every dyadic $\delta>0$, and then $D_k(\delta)\ge(\delta/(2C))D_k(\delta/2)$
and $a_kD_k(0)\le C\,D_k(\delta)$ for all large $k$.

\textup{(iii)} \textup{(M$_Z$)} holds if and only if
\textup{(Z$_{\mathrm{sl}}$)} holds. In particular \textup{(M$_Z$)} holds for
one product packet with spatial factor $h$ if and only if it holds for every
product packet $g'\otimes h$ with $g'$ as above, and it implies
$(\mathrm N_u)$ for every dyadic $u\ge0$.
\end{proposition}

\begin{proof}
(i) By time translation invariance, $A_k=\sum_nw_n\tau_nU_k$ with
$w_n=a_kg(a_kn)$, and $V_k=\sum_{n,n'}w_nw_{n'}D_k(a_k|n-n'|)$ by the
identity of the proof of Proposition~\ref{prop:msplit}(iv). The $n$ with
$w_n\ne0$ lie in $[n_0,n_1]$, a set of $N\le(t_1-t_0)/a_k+1$ integers, so
$a_kN\le T_g$. Lemma~\ref{lem:timekernel}(i) with $v_n=w_nu_k$ and
$|w_n|\le a_k\|g\|_\infty$ gives
\[
V_k\le2\|g\|_\infty^2(a_kN)\,I_k(a_kN)\le2\|g\|_\infty^2T_g\Bigl\lceil
\frac{T_g}\delta\Bigr\rceil I_k(\delta) ,
\]
by (iii) of the lemma. The set $J$ of $n$ with $a_kn\in I$ consists of
$M\ge\ell_I/a_k-1\ge\frac34\ell_I/a_k$ consecutive integers, and $w_n\ge
a_kc_g$ there. Lemma~\ref{lem:timekernel}(ii) gives, with
$b=a_k\lceil M/2\rceil\ge\frac38\ell_I$,
\[
V_k\ge a_k^2c_g^2M\!\!\sum_{j<\lceil M/2\rceil}\!\!D_k(a_kj)
=c_g^2(a_kM)\,I_k(b)\ge\tfrac34c_g^2\ell_I\,I_k(b),
\]
and $I_k(\delta)\le\lceil\delta/b\rceil I_k(b)\le\lceil8\delta/(3\ell_I)
\rceil I_k(b)$. The bounds on $C_k(0)$ are those of the proof of
Proposition~\ref{prop:sliceratio}(i), $C_k(0)=\int W^2d\nu$ with
$\|w\|_1\lambda^{n_1}\le W(\lambda)\le\|w\|_1\lambda^{n_0}$, together with
$\|w\|_1\ge a_kc_gM\ge\frac34c_g\ell_I$ and $\|w\|_1\le a_kN\|g\|_\infty
\le T_g\|g\|_\infty$.

(ii) Since $D_k$ is nonincreasing, $I_k(\delta)\ge\frac\delta2D_k(\delta/2)$
and $I_k(\delta)\ge a_kD_k(0)$, which gives the two bounds; in particular
$c=\delta/(2C)\le1$, because $D_k(\delta)\le D_k(\delta/2)$ and
$D_k(\delta/2)>0$ by Proposition~\ref{prop:sliceratio}(i). Let
$\delta'$ be dyadic. If $\delta'<\delta$, then $I_k(\delta')\le
I_k(\delta)\le CD_k(\delta)\le CD_k(\delta')$. If $\delta'>\delta$,
Proposition~\ref{prop:sliceratio}(ii) with $r=\delta/2$, $r'=\delta$ gives
$D_k(\delta')\ge c^{e}D_k(\delta)$ with $e=\max(1,2(\delta'-\delta)/\delta)$,
and
\[
I_k(\delta')\le I_k(\delta)+(\delta'-\delta)D_k(\delta)\le
(C+\delta')\,c^{-e}D_k(\delta') .
\]

(iii) Suppose $\Upsilon_k\le\Upsilon$ for all $k$, and take a dyadic
$\delta\le2t_0$. Then $2a_kn_0\ge2t_0\ge\delta$, and by (i)
\[
I_k(\delta)\le\frac{V_k}{c_-(\delta)}\le\frac{\Upsilon C_k(0)}{c_-(\delta)}
\le\frac{\Upsilon\|g\|_\infty^2T_g^2}{c_-(\delta)}D_k(\delta) ,
\]
which is (Z$_{\mathrm{sl}}$). Conversely, assume (Z$_{\mathrm{sl}}$) at
$\delta$ with the constant $C$, and take a dyadic $R\ge\max(2t_1,\delta)$.
Then $D_k(2a_kn_1)\ge D_k(R)\ge c^eD_k(\delta)$ with $c=\delta/(2C)$ and
$e=\max(1,2(R-\delta)/\delta)$, as in (ii), and by (i)
\[
\Upsilon_k=\frac{V_k}{C_k(0)}\le\frac{c_+(\delta)\,C\,c^{-e}}
{(\frac34c_g\ell_I)^2}
\]
for all large $k$; the finitely many other $\Upsilon_k$ are finite, since
$C_k(0)>0$. Condition (Z$_{\mathrm{sl}}$) involves $h$ and not $g$, and
(M$_Z$) implies $(\mathrm N_u)$ by Proposition~\ref{prop:msplit}(iv).
\end{proof}

So for product packets (M$_Z$) is a statement about the slice field alone:
the variance of $U_k$ averaged over a physical time $\delta$ is at most a
constant times $D_k(\delta)/\delta$. Since $I_k(\delta)\ge a_kD_k(0)$, it
contains the bound $a_k\Var U_k\le C\,D_k(\delta)$: the equal-time variance
of the slice field may exceed its correlation at a physical separation by
at most a factor of order $1/a_k$. In terms of the spectral measure
$\mu_k$ of $\mathbb T_k$ at $u_k$, in energies $E=-a_k^{-1}\log\lambda$,
$I_k(\delta)$ is the integral of $a_k(1-e^{-\delta E})/(1-e^{-a_kE})$, a
weight between $(1-e^{-\delta E})/E$ and that plus $a_k$, and
(Z$_{\mathrm{sl}}$) bounds it by $\int e^{-\delta E}d\mu_k$; it bounds the
spectral weight at high energy, counted with the factor $1/E$, by the
weight at bounded physical energy. By (ii) it contains a ratio bound for
$D_k$, hence $(\mathrm N_0)$, and it is strictly stronger than
$(\mathrm N_u)$: for the field of Proposition~\ref{prop:msplit}(vi),
$\rho_k(u,\sigma)=e^{-m\sigma}$ while $a_kD_k(0)$, which contains
$a_k\cdot a_k^{-5}a_k^6\sum_xh(a_kx)^2$, grows like $a_k^{-1}$, and
$D_k(\delta)$ converges. Along the constant tunings of
Proposition~\ref{prop:cubecompatible}(ii) the hypothesis of
Theorem~\ref{thm:transfer} holds and (Z$_{\mathrm{sl}}$) fails, since
$(\mathrm N_u)$ fails there. So (M$_Z$) reduces to $(\mathrm N_u)$ in one
direction only, and no argument that uses (D) only through the hypothesis of
Theorem~\ref{thm:transfer} gives it.

\begin{proposition}\label{prop:mlocslice}
Let $\delta$ and $k$ be as in Proposition~\textup{\ref{prop:mzslice}}.

\textup{(i)} Let $g_1,g_2\in C_c(\R)$ be supported in an interval of length
$L$, $y_1,y_2\in a_k\Z^3$ and $f_i=g_i\otimes h(\cdot-y_i)$. Then
\[
\bigl|\omega_k\bigl(A_k(f_1)A_k(f_2)\bigr)\bigr|\le K_L\,V_k\,
\|g_1\|_\infty\|g_2\|_\infty ,
\]
with $K_L=2(L+\delta)\lceil(L+\delta)/\delta\rceil/c_-(\delta)$. So
\textup{(M$_{\mathrm{loc}}$)} holds for $n=2$ on these products, along every
sequence of couplings.

\textup{(ii)} \textup{(M$_{\mathrm{loc}}$)} holds for $n=2$ if and only if
the following holds for one dyadic $\delta>0$, and then it holds for every
dyadic $\delta>0$:
\begin{enumerate}[label=\textup{(M$_{\mathrm{sp}}$)},leftmargin=*]
\item For every cube $Q_3\subset\R^3$ there is $C<\infty$ with
$I^{h'}_k(\delta)\le C\,I_k(\delta)$ for all large $k$ and all
$h'\in C_c(\R^3)$ supported in $Q_3$ with $\|h'\|_\infty\le1$.
\end{enumerate}

\textup{(iii)} \textup{(M$_{\mathrm{loc}}$)} holds if and only if for every
even $n\ge2$ and every cube $Q$ there are $C_n(Q)$ and $k_0$ with
$\omega_k(|A_k(f)|^n)\le C_n(Q)V_k^{n/2}\|f\|_\infty^n$ for $k\ge k_0$ and
$f\in C_c(\R^4)$ supported in $Q$. The case $n=2$ is equivalent to
\textup{(M$_{\mathrm{sp}}$)}, and the case $n$ implies the cases below it.

\textup{(iv)} Let $m>0$, $q_k=e^{-ma_k}$, $\kappa(\mathbf z)=e^{-|\mathbf
z|^2}$ on $\R^3$, and let $\psi_k$ be the centred Gaussian field on $\Z^4$
with covariance
\[
q_k^{|x_0-y_0|}\Bigl(\kappa\bigl(a_k(\mathbf x-\mathbf y)\bigr)+a_k^{-1}
(-1)^{\sum_{i=1}^3(x_i-y_i)}\Bigr),
\]
$A_k(f)=\sum_xa_k^4f(a_kx)\psi_k(x)$, and $f_0=g\otimes h$ a product packet as in
Proposition~\textup{\ref{prop:sliceratio}} with $g,h\ge0$ nonzero and
continuously differentiable. The law of $\psi_k$ is invariant
under translations and $\Gamma$ and reflection positive for the time
reflections through sites and bisecting links, its transfer matrix has gap
$ma_k$, $\rho_k(u,\sigma)=e^{-m\sigma}$ for all $u,\sigma$, so \textup{(RC)}
holds for every $\sigma_0$, and \textup{(M$_Z$)} holds. But
\textup{(M$_{\mathrm{sp}}$)} fails, and \textup{(M$_{\mathrm{loc}}$)} and
\textup{(M)} fail for $n=2$.

\textup{(v)} Let $m>0$, $q_k=e^{-ma_k}$, $\epsilon_k=a_k$, let
$(\xi_n)_{n\in\Z}$ be the stationary Markov chain on $\{-1,0,1\}$ with the
law $\pi$ of Remark~\textup{\ref{rem:markov}} at $\epsilon=\epsilon_k$ and
transition operator $P=q_kI+(1-q_k)\Pi$, and $X_n=\xi_n/\sqrt{\epsilon_k}$.
Let $\psi_k(x)=X_{x_0}$, and $A_k$, $f_0$ as in \textup{(iv)}. This field has the properties listed in \textup{(iv)}, and
\textup{(M$_{\mathrm{sp}}$)} holds; but $\omega_k(A_k^4)/V_k^2\to\infty$, so
\textup{(M$_{\mathrm{loc}}$)} and \textup{(M)} fail for $n=4$.
\end{proposition}

\begin{proof}
(i) Since $\Phi$ is real, $A_k(\bar f)=\overline{A_k(f)}$, so by the
Cauchy--Schwarz inequality
\[
\bigl|\omega_k\bigl(A_k(f_1)A_k(f_2)\bigr)\bigr|\le\prod_{i=1}^2
\omega_k\bigl(|A_k(f_i)|^2\bigr)^{1/2},
\]
and it suffices to bound $\omega_k(|A_k(f)|^2)$ for $f=g\otimes h(\cdot-y)$
by $K_LV_k\|g\|_\infty^2$. By spatial translation invariance $y$ may be
taken to be $0$. As in the proof of Proposition~\ref{prop:mzslice}(i),
$\omega_k(|A_k(f)|^2)$ is $B$ of Lemma~\ref{lem:timekernel} with
$v_n=a_kg(a_kn)u_k$, nonzero for $n$ in a set of $N\le L/a_k+1$ consecutive
integers, so
\[
\begin{split}
\omega_k(|A_k(f)|^2)&\le2\|g\|_\infty^2(a_kN)I_k(a_kN)\\
&\le2\|g\|_\infty^2(L+\delta)\Bigl\lceil\frac{L+\delta}\delta\Bigr\rceil
I_k(\delta),
\end{split}
\]
and Proposition~\ref{prop:mzslice}(i) gives the claim.

(ii) Independence of $\delta$: for dyadic $\delta'>\delta$,
$I^{h'}_k(\delta')\le\lceil\delta'/\delta\rceil I^{h'}_k(\delta)\le
\lceil\delta'/\delta\rceil C\,I_k(\delta')$, and for $\delta'<\delta$,
$I^{h'}_k(\delta')\le I^{h'}_k(\delta)\le C\,I_k(\delta)\le C\lceil\delta/
\delta'\rceil I_k(\delta')$.
Assume (M$_{\mathrm{sp}}$), and let $f\in C_c(\R^4)$ be supported in a cube
$Q=[t_Q,t_Q+L]\times Q_3$. As in (i) it suffices to bound
$\omega_k(|A_k(f)|^2)$. By time translation invariance $A_k(f)=\sum_n\tau_n
(a_kU^{h_n}_k)$ with $h_n=f(a_kn,\cdot)$, supported in $Q_3$ with
$\|h_n\|_\infty\le\|f\|_\infty$, and nonzero for $n$ in a set of $N\le
L/a_k+1$ consecutive integers. The identity of the proof of
Proposition~\ref{prop:msplit}(iv) and translation invariance give
$\omega_k(\bar U^{h_n}_k\tau_jU^{h_{n'}}_k)=\ip{\Psi_{U^{h_n}_k}}{\mathbb
T_k^j\Psi_{U^{h_{n'}}_k}}$ for $j\ge0$, so $\omega_k(|A_k(f)|^2)$ is $B$ of
Lemma~\ref{lem:timekernel} with $v_n=a_k\Psi_{U^{h_n}_k}$, and
\[
\begin{split}
\omega_k(|A_k(f)|^2)&\le2(a_kN)\max_nI^{h_n}_k(a_kN)\\
&\le\frac{2(L+\delta)C}{c_-(\delta)}\Bigl\lceil\frac{L+\delta}\delta
\Bigr\rceil\|f\|_\infty^2V_k ,
\end{split}
\]
by (iii) of the lemma, (M$_{\mathrm{sp}}$) and
Proposition~\ref{prop:mzslice}(i). Conversely, let $g_*\in C_c(\R)$ satisfy
$0\le g_*\le1$, $g_*=0$ outside $[0,1]$ and $g_*=1$ on $[\frac14,\frac34]$,
and let $h'$ be as in (M$_{\mathrm{sp}}$). For $a_k\le\frac14$ the $n$ with
$a_kn\in[\frac14,\frac34]$ are $M'\ge1/(4a_k)$ consecutive integers, and
Lemma~\ref{lem:timekernel}(ii) with $v_n=a_kg_*(a_kn)\Psi_{U^{h'}_k}$ and
$\eta=a_k$ gives, with $b=a_k\lceil M'/2\rceil\ge\frac18$,
\[
\omega_k\bigl(|A_k(g_*\otimes h')|^2\bigr)\ge a_kM'\,I^{h'}_k(b)\ge
\frac{I^{h'}_k(\delta)}{4\lceil8\delta\rceil} .
\]
Since $A_k(g_*\otimes\bar h')=\overline{A_k(g_*\otimes h')}$,
(M$_{\mathrm{loc}}$) for $n=2$ on a cube $Q\supseteq[0,1]\times Q_3$ bounds
the left side by $M^{\mathrm{loc}}_2(Q)V_k\le M^{\mathrm{loc}}_2(Q)c_+(\delta)
I_k(\delta)$, which is (M$_{\mathrm{sp}}$).

(iii) The bounds are (M$_{\mathrm{loc}}$) with $f_j$ equal to $\bar f$ and
$f$ alternately, since $A_k(\bar f)=\overline{A_k(f)}$. Conversely, for
$f_1,\dots,f_n$ supported in $Q$ and an even $n'\ge n$, H\"older's
inequality gives $|\omega_k(\prod_jA_k(f_j))|\le\prod_j\omega_k(|A_k(f_j)|
^{n'})^{1/n'}$. The case $n=2$ is (M$_{\mathrm{loc}}$) for $n=2$ by the
Cauchy--Schwarz inequality, hence (M$_{\mathrm{sp}}$) by (ii), and the last
claim is the monotonicity of $L^n$ norms for the probability measure
$\omega_k$.

(iv) The spatial kernel is the sum of two positive definite functions on
$\Z^3$, the first because the Fourier transform of $\kappa$ is positive, the
second because it is $\varepsilon_{\mathbf x}\varepsilon_{\mathbf y}$ with
$\varepsilon_{\mathbf x}=(-1)^{x_1+x_2+x_3}$; both are invariant under the
signed permutations of the spatial coordinates. The field is the stationary
Markov chain of the proof of Proposition~\ref{prop:osobstruction}(a), with
$\gamma$ the Gaussian law of this spatial covariance, which gives the
invariance, reflection positivity and the gap, and as in
Proposition~\ref{prop:msplit}(vi) the time factor gives
$\rho_k(u,\sigma)=e^{-m\sigma}$. Put $S_k=\sum_{\mathbf x}a_k^3h(a_k
\mathbf x)\varepsilon_{\mathbf x}$. Grouping $\mathbf x$ with $x_1$ even with
$\mathbf x+e_1$, $|S_k|\le a_k\|\partial_1h\|_\infty(L_h+2a_k)^3$, where
$L_h$ is the side of a cube containing the support of $h$. The part of $V_k$
from the second term of the kernel is
\[
a_k^{-1}\sum_{n,n'}a_k^2g(a_kn)g(a_kn')q_k^{|n-n'|}S_k^2\le a_k^{-1}
\Bigl(a_k\sum_ng(a_kn)\Bigr)^2S_k^2 ,
\]
which tends to $0$, and the same holds for $C_k(0)$. The parts from $\kappa$
are Riemann sums converging to
\[
\begin{split}
&\iint f_0(x)f_0(y)e^{-m|x_0-y_0|}\kappa(\mathbf x-\mathbf y)\,dx\,dy>0,\\
&\iint g(t)g(s)e^{-m(t+s)}dt\,ds\iint h(\mathbf x)h(\mathbf y)
\kappa(\mathbf x-\mathbf y)\,d\mathbf x\,d\mathbf y>0 .
\end{split}
\]
So $\Upsilon_k$ converges, which is (M$_Z$). Let
\[
f_k(t,\mathbf x)=g(t)h(\mathbf x)\cos\bigl(\pi(x_1+x_2+x_3)/a_k\bigr),
\]
a continuous function supported in the support of $f_0$, with
$\|f_k\|_\infty\le\|g\|_\infty\|h\|_\infty$, equal to $g(a_kx_0)h(a_k
\mathbf x)\varepsilon_{\mathbf x}$ at the point $a_kx$. Both terms of the kernel are positive definite, so
\[
\omega_k\bigl(A_k(f_k)^2\bigr)\ge a_k^{-1}\sum_{n,n'}a_k^2g(a_kn)g(a_kn')
q_k^{|n-n'|}\Bigl(\sum_{\mathbf x}a_k^3h(a_k\mathbf x)\Bigr)^2 ,
\]
and the factor of $a_k^{-1}$ on the right converges to
\[
\iint g(t)g(s)e^{-m|t-s|}dt\,ds\,\Bigl(\int h\Bigr)^2>0 ,
\]
while $V_k$ converges. So (M$_{\mathrm{loc}}$) fails for $n=2$, and
with it (M$_{\mathrm{sp}}$), by (ii), and (M), by
Proposition~\ref{prop:msplit}(ii).

(v) $P=\Pi+q_k(I-\Pi)$ is symmetric on $L^2(\pi)$ with spectrum
$\{1,q_k\}$ and $1$ simple, and $P\ge0$; the argument of the proof of
Proposition~\ref{prop:osobstruction}(a) gives reflection positivity, and the
gap is $ma_k$. The field does not depend on the spatial coordinates, which
gives the invariance. Since $X\perp1$ and $\pi(X^2)=1$, $P^jX=q_k^jX$ and
the covariance is $q_k^{|x_0-y_0|}$, that of
Proposition~\ref{prop:osobstruction}(b); so $\rho_k(u,\sigma)=e^{-m\sigma}$,
and $V_k$ and $C_k(0)$ converge to positive limits, which gives (M$_Z$).
Further $U^{h'}_k=(\sum_{\mathbf x}a_k^3h'(a_k\mathbf x))X_0$, so
$I^{h'}_k(\delta)/I_k(\delta)=|\sum a_k^3h'(a_k\mathbf x)|^2/(\sum a_k^3
h(a_k\mathbf x))^2$, which is bounded for $h'$ as in (M$_{\mathrm{sp}}$),
since the denominator converges to $(\int h)^2>0$. For times $s_1\le s_2\le
s_3\le s_4$ with $j_i=s_{i+1}-s_i$, the Markov property and $P^j=\Pi+
q_k^j(I-\Pi)$ give, as in Remark~\ref{rem:markov} and with $X^3=X/\epsilon$,
\[
\E\Bigl[\prod_{i=1}^4X_{s_i}\Bigr]=q_k^{j_1+j_3}\bigl(q_k^{j_2}/\epsilon_k
+1-q_k^{j_2}\bigr)\ge\epsilon_k^{-1}q_k^{s_4-s_1} .
\]
With $F_n=a_k^3\sum_{\mathbf x}f_0(a_kn,a_k\mathbf x)\ge0$, $A_k=\sum_n
a_kF_nX_n$, and $F_n=0$ unless $a_kn\in[t_0,t_1]$, so
\[
\omega_k(A_k^4)\ge\epsilon_k^{-1}e^{-m(t_1-t_0)}\Bigl(a_k\sum_nF_n\Bigr)^4 ,
\]
and $a_k\sum_nF_n\to\int f_0>0$. Since $\epsilon_k=a_k\to0$ and $V_k$
converges, the ratio diverges.
\end{proof}

Part (i) is the part of (M$_{\mathrm{loc}}$) that the positivity of the
transfer matrix gives: test functions in time, on both sides of the
reflection plane and of either sign, cost no more than the packet $f_0$, for
every state with a positive transfer matrix. What remains for $n=2$ is
(M$_{\mathrm{sp}}$), a comparison between spatial profiles at one spacing,
which involves neither the reflection nor the tuning. Example (iv) has a
spatial mode at the lattice scale whose variance diverges, and the time
structure of an exact Markov field; example (v) has no spatial structure
and four-point functions of order $1/\epsilon_k$, as in
Remark~\ref{rem:markov}. For a Gaussian field the linear heat flow in space at the flow time
$\tau/a_k^2$ multiplies the variance of the lattice-scale mode of (iv) by
$e^{-c\tau/a_k^2}$, with $c>0$ fixed by the normalisation of the flow, and
removes the divergence there. For the gauge field the flow does not do this
configuration by configuration.

\begin{proposition}\label{prop:centralpattern}
Let $G=\SU(N)$, $N\ge2$, $\zeta=e^{2\pi i/N}$ and $c_N=N(1-\cos(2\pi/N))$.
Let $m:\Z\to\Z$ satisfy $m(j+1)-m(j)=1$ for $j\equiv0,1$ and
$m(j+1)-m(j)=0$ for $j\equiv2,3$ modulo $4$, and let $U^\sharp$ be the
configuration with all temporal links equal to $1$ and spatial links
\[
U^\sharp_{(x,x+e_1)}=U^\sharp_{(x,x+e_3)}=1,\qquad
U^\sharp_{(x,x+e_2)}=\zeta^{m(x_1)} .
\]

\textup{(i)} The spatial plaquettes of $U^\sharp$ in the plane of $e_1,e_2$
with base point $x$ are $\zeta^{\pm1}$ for $x_1\equiv0,1$ and $1$ for
$x_1\equiv2,3$ modulo $4$, all other spatial plaquettes are $1$, and
$\Phi_s(gU^\sharp)=gU^\sharp$ for every gauge transformation $g$ and every
$s\in\R$.

\textup{(ii)} Let $\Phi$ be the sum of $N-\ReTr U_p$ over the twelve spatial
plaquettes with a corner at $0$. Then for all $x$ and $s$
\[
\Phi_x\circ\Phi_s(U^\sharp)=2c_N\Bigl(1+\cos\frac{\pi(x_1-1)}2\Bigr).
\]

\textup{(iii)} Let $g\in C_c(\R)$ and $h\in C_c(\R^3)$ be nonnegative and
$h^\sharp_k(\mathbf x)=h(\mathbf x)\cos(\pi(x_1/a_k-1)/2)$, and let
$\omega$ be as in Proposition~\textup{\ref{prop:stationary}(iii)}. At every
flow time the $\omega$-essential supremum and infimum of $A_k(g\otimes
h^\sharp_k)$ differ by at least
\[
4c_N\,a_k^4\sum_ng(a_kn)\!\!\sum_{\mathbf x:\,x_1\equiv1\ (4)}\!\!h(a_k
\mathbf x) ,
\]
which converges to $c_N\int g\int h$. For $A_k(g\otimes h)$ the
difference is at least
\[
12c_Na_k^4\sum_ng(a_kn)\sum_{\mathbf x}h(a_k\mathbf x) ,
\]
which converges to $12c_N\int g\int h$.
\end{proposition}

\begin{proof}
(i) With the plaquette formula of the proof of
Proposition~\ref{prop:stationary}(i), the plaquette in the plane of $e_1,e_2$
at $x$ is $\zeta^{m(x_1+1)-m(x_1)}$; in the plane of $e_1,e_3$ all four links
are $1$, and in the plane of $e_2,e_3$ it is $\zeta^{m(x_1)}\zeta^{-m(x_1)}
=1$, because $x$ and $x+e_3$ have the same first coordinate. All links are
central, and the computation of the proof of
Proposition~\ref{prop:stationary}(i) shows that the gradient in the flow
equation vanishes; uniqueness and gauge covariance give the rest.

(ii) Only the four plaquettes of the plane of $e_1,e_2$ with a corner at
$x$ can be nontrivial; their base points have first coordinates $x_1$ and
$x_1-1$, twice each. So $\Phi_x(U^\sharp)=2c_N(d(x_1)+d(x_1-1))$ with
$d(j)=m(j+1)-m(j)$, which is $2c_N$ times $1,2,1,0$ for $x_1\equiv0,1,2,3$,
and the flow does not move $U^\sharp$.

(iii) With $c_x=\cos(\pi(x_1-1)/2)\in\{1,0,-1,0\}$ for $x_1\equiv1,2,3,0$,
\[
\begin{split}
&\sum_xa_k^4g(a_kx_0)h^\sharp_k(a_k\mathbf x)\,\Phi_x\circ\Phi_s(U^\sharp)\\
&\qquad=2c_N\sum_xa_k^4g(a_kx_0)h(a_k\mathbf x)(c_x+c_x^2) ,
\end{split}
\]
and $c_x+c_x^2$ is $2$ for $x_1\equiv1$ and $0$ otherwise; at the
configuration $1$ the sum is $0$. The proof of
Proposition~\ref{prop:stationary}(iii) applies with $U^\sharp$ in place of
$U^*$; the centring constant cancels in the difference. The points with
$x_1\equiv1$ modulo $4$ form a sublattice of index four, which gives the
limit. The second statement is Proposition~\ref{prop:stationary}(iii).
\end{proof}

At every flow time the packet with a spatial profile oscillating at the
lattice scale has, at the stationary configurations, a range of values of
the same order as the smooth packet, the ratio of the two lower bounds
tending to $1/12$. A proof of (M$_{\mathrm{sp}}$) by way of the flow has
therefore to bound the probability of the configurations near those with
nontrivial central plaquettes, uniformly along the tuning; this is an
estimate on large fields of the Wilson measure at the couplings $\beta_k$,
of the kind of Sec.~\ref{ssec:largefields}, compared with the size of
$I_k(\delta)$, which is not known.

\begin{remark}\label{rem:opensplit}
For the flowed fields along a tuning, with a product packet $f_0=g\otimes
h$, the five statements stand as follows.

(M$_{\mathrm{loc}}$): the case $n=1$ holds since the packets are centred,
and the case $n=2$ holds on the products of time profiles with the lattice
translates of $h$ (Proposition~\ref{prop:mlocslice}(i)), for every state with
a positive transfer matrix. Not proved: (M$_{\mathrm{sp}}$), equivalent to
the case $n=2$, and the bounds $\omega_k(|A_k(f)|^n)\le C_n(Q)V_k^{n/2}
\|f\|_\infty^n$ for even $n\ge4$, which with it are equivalent to
(M$_{\mathrm{loc}}$). Both concern one spacing at a time, without
reflection; they are not consequences of the gap, $(\mathrm N_u)$, (RC),
(M$_Z$), reflection positivity and the symmetry $\Gamma$, by
Proposition~\ref{prop:mlocslice}(iv), (v), so no argument that uses (D)
only through the transfer-matrix gap, together with $(\mathrm N_u)$, gives
them.

(M$_Z$): equivalent to (Z$_{\mathrm{sl}}$), $I_k(\delta)\le C\,D_k(\delta)$
for the slice field, and independent of $g$
(Proposition~\ref{prop:mzslice}). Not proved. It implies $(\mathrm N_u)$ for
every $u$; it is not implied by $(\mathrm N_u)$, the gap and the lattice
symmetries (Proposition~\ref{prop:msplit}(vi)), nor by the hypothesis of
Theorem~\ref{thm:transfer} (Proposition~\ref{prop:cubecompatible}(ii)). The
missing estimate is a bound on the high-energy spectral weight of the slice
field, with the factor $1/E$, and on $a_k\Var U_k$, by its correlation at a
physical separation.

(W): equivalent to $\Delta^{E_{12}}_k(f_1,\dots,f_n)\to0$ for all $n$ and
$f_j\in C^\infty_c(\R^4)$ (Proposition~\ref{prop:wardform}(ii)); a bound
$C(f_1,\dots,f_n)a_k^p$ with $p>0$ suffices. Not proved. Example (a) of
Proposition~\ref{prop:osobstruction} has the gap in every direction, (RC),
(M), hence (M$_{\mathrm{sp}}$) and (Z$_{\mathrm{sl}}$), and (U), and not
(W); so no argument that uses (D) only through the gap, together with
$(\mathrm N_u)$ and (M), gives (W). The lattice
symmetry gives the cancellation of $\Delta^{E_{12}}_k$ only on average over
the angle.

(U1) and (U2), given (RC): (U1) is $\delta_k\to0$, for which
$\sum_k|\delta_k|<\infty$ on a set with dense span suffices
(Proposition~\ref{prop:tuned}(iii)), and (U2) is the total disconnectedness
of $\mathfrak L$. Not proved. Example (iv) of Proposition~\ref{prop:tuned}
and its alternating variant satisfy (RC), (M) and (W), each with one of
(U1), (U2) and not the other, so neither follows from the gap,
$(\mathrm N_u)$, (RC), (M) and (W); (U1) compares two spacings, which no
statement at one spacing contains.

The examples are Gaussian and Markov fields, not lattice gauge theories. They
show that a proof of any of the four open statements has to use properties
of the Wilson measure along the tuning beyond translation and $\Gamma$
invariance, reflection positivity, the transfer-matrix gap, the
normalisation (RC) and the parts of (M) proved or assumed here.
\end{remark}

\emph{The spatial spectral measure of the slice field.} The comparison
(M$_{\mathrm{sp}}$) is a statement about the distribution in spatial
momentum of the time-integrated correlations of the slice field. In this
paragraph the states are invariant under translations and $\vartheta$ and
reflection positive, with the transfer matrices of
Appendix~\ref{app:transfer}, $\Phi$ is real, $\delta>0$ is dyadic and $k$ is
so large that $n_\delta=\delta/a_k$ is an even integer. Write
$\mathring\varphi_k(x)=\varphi_k(x)-\omega_k(\varphi_k(x))$,
\[
\begin{split}
K_k(z)&=a_k\sum_{j=0}^{n_\delta-1}\omega_k\bigl(\mathring\varphi_k(0,0)\,
\mathring\varphi_k(j,z)\bigr),\\
K^V_k(z)&=a_k^2\sum_{n,n'=0}^{n_\delta-1}\omega_k\bigl(\mathring\varphi_k(n,0)\,
\mathring\varphi_k(n',z)\bigr)
\end{split}
\]
for $z\in\Z^3$. For a finitely supported $c:\Z^3\to\C$ put $\hat c(p)=
\sum_xc_xe^{ip\cdot x}$ on $\mathbf T^3=(\R/2\pi\Z)^3$,
$U^c_k=\sum_xc_x\mathring\varphi_k(0,x)$, and
\[
I^c_k=a_k\sum_{j=0}^{n_\delta-1}\omega_k\bigl(\bar U^c_k\,\tau_jU^c_k\bigr),
\qquad V^c_k=\omega_k\Bigl(\Bigl|a_k\sum_{n=0}^{n_\delta-1}\tau_nU^c_k
\Bigr|^2\Bigr).
\]
For $c_x=a_k^3h'(a_kx)$, $U^c_k=U^{h'}_k$ and $I^c_k=I^{h'}_k(\delta)$. By
translation invariance $I^c_k=\sum_{x,y}\bar c_xc_yK_k(y-x)$ and $V^c_k=
\sum_{x,y}\bar c_xc_yK^V_k(y-x)$. For a closed box $\mathcal B_r(p_0)=
\{p:|p_i-p_{0,i}|\le r,\ i=1,2,3\}$ in $\mathbf T^3$, $r>0$, and a finite
positive measure $\varpi$ on $\mathbf T^3$, put $\bar\varpi(r)=\sup_{p_0}
\varpi(\mathcal B_r(p_0))$. A box of half-side $r'$ is covered by
$\lceil r'/r\rceil^3$ boxes of half-side $r$, so $\bar\varpi(r')\le\lceil
r'/r\rceil^3\bar\varpi(r)$.

\begin{lemma}\label{lem:spatialmeasure}
\textup{(i)} There are unique finite positive measures $\varpi_k$ and
$\varpi^V_k$ on $\mathbf T^3$ with $K_k(z)=\int e^{ip\cdot z}d\varpi_k(p)$
and $K^V_k(z)=\int e^{ip\cdot z}d\varpi^V_k(p)$ for $z\in\Z^3$. For every
finitely supported $c$
\[
I^c_k=\int|\hat c|^2d\varpi_k,\qquad V^c_k=\int|\hat c|^2d\varpi^V_k,
\qquad\tfrac\delta2I^c_k\le V^c_k\le2\delta I^c_k ,
\]
and $\varpi_k(\mathbf T^3)=K_k(0)\le\delta\|\Phi\|_\infty^2$.

\textup{(ii)} Let $\varpi$ be a finite positive measure on $\mathbf T^3$,
$L\ge4a_k$, and $c_x=a_k^3h'(a_kx)$ with $h'$ supported in a cube of side
$L$ and $|h'|\le1$. Then
\[
\int|\hat c|^2d\varpi\le7\cdot10^6L^6\,\bar\varpi(\pi a_k/L) .
\]

\textup{(iii)} Let $\chi\in C_c(\R^3)$ take values in $[0,1]$, be
supported in a cube $Q'$ of side $\ell\ge4a_k$ and equal $1$ on the cube of
side $\ell/2$ with the same centre, and for $p_0\in\mathbf T^3$ let
$h'(\mathbf y)=\chi(\mathbf y)e^{-ip_0\cdot\mathbf y/a_k}$. Then for every
finite positive measure $\varpi$
\[
\varpi\bigl(\mathcal B_{a_k/(3\ell)}(p_0)\bigr)\le16384\,\ell^{-6}\!\int
|\hat c|^2d\varpi,\qquad c_x=a_k^3h'(a_kx).
\]

\textup{(iv)} Let $h\in C_c(\R^3)$ be real with $\int h\ne0$, supported in
a cube of side $L_h$, and $\rho_h=L_h^{-1}(|\int h|/(72\int|h|))^{1/2}$.
For all large $k$, with $c_x=a_k^3h(a_kx)$, $|\hat c|\ge\frac34|\int h|$ on
$\mathcal B_{a_k\rho_h}(0)$, so $\int|\hat c|^2d\varpi\ge\frac12(\int h)^2
\varpi(\mathcal B_{a_k\rho_h}(0))$ for every finite positive measure
$\varpi$.

\textup{(v)} Let $\varkappa(p)=\sum_{i=1}^34\sin^2(p_i/2)$, $m\ge1$, $h\in
C^{2m}_c(\R^3)$ real, supported in a cube of side $L_h$, $\|h\|_{2m}$ the
largest supremum of a derivative of order $2m$ of $h$, and $\Theta_m=3^m
\|h\|_{2m}(L_h+2m+1)^3$. For $a_k\le1$ and $c_x=a_k^3h(a_kx)$,
$\varkappa^m|\hat c|\le\Theta_ma_k^{2m}$ on $\mathbf T^3$.
\end{lemma}

\begin{proof}
(i) With $u_c=\Psi_{U^c_k}$, the identity of the proof of
Proposition~\ref{prop:msplit}(iv) gives $\omega_k(\bar U^c_k\tau_jU^c_k)=
\ip{u_c}{\mathbb T_k^ju_c}\ge0$ for $j\ge0$, so $I^c_k\ge0$ and $K_k$ is
positive definite; $V^c_k\ge0$ shows the same for $K^V_k$. For a positive
definite bounded $K$ on $\Z^3$ and an integer $M\ge1$, the function
\[
f_M(p)=M^{-3}\!\!\sum_{x,y\in\{0,\dots,M-1\}^3}\!\!K(y-x)e^{-ip\cdot(y-x)}
\]
is nonnegative, and $\int e^{ip\cdot z}f_M(p)\frac{dp}{(2\pi)^3}=K(z)
\prod_i(1-|z_i|/M)_+$. The measures $f_M\,dp/(2\pi)^3$ have mass $K(0)$, so
by Lemma~\ref{lem:helly} a subsequence converges weakly to a measure with
Fourier coefficients $K(z)$; trigonometric polynomials are dense in
$C(\mathbf T^3)$, which gives uniqueness. Then $\sum_{x,y}\bar c_xc_y
\int e^{ip\cdot(y-x)}d\varpi=\int|\hat c|^2d\varpi$. The numbers $\ip{u_c}{\mathbb
T_k^ju_c}$ are real, so translation invariance and complex conjugation
give
$\omega_k(\overline{\tau_nU^c_k}\,\tau_{n'}U^c_k)=\ip{u_c}{\mathbb
T_k^{|n-n'|}u_c}$ for all $n,n'$, and $V^c_k$ is $B$ of
Lemma~\ref{lem:timekernel} with $v_n=a_ku_c$ for $0\le n<n_\delta$. Part (i)
of that lemma gives $V^c_k\le2n_\delta a_kI^c_k=2\delta I^c_k$; part (ii)
with $\eta=a_k$, $M=n_\delta$ and part (iii) give $V^c_k\ge\delta\,a_k
\sum_{j<n_\delta/2}\ip{u_c}{\mathbb T_k^ju_c}\ge\frac\delta2I^c_k$. Finally
$|\omega_k(\mathring\varphi_k(0,0)\mathring\varphi_k(j,0))|\le\|\Phi\|_\infty^2$, since
$\varphi_k$ takes values in $[-\|\Phi\|_\infty,\|\Phi\|_\infty]$.

(ii) Translating $c$ by a lattice vector multiplies $\hat c$ by a phase.
With $n=\lceil L/(2a_k)\rceil$ the support of $c$ may therefore be taken in
$\{|x_i|\le n\}$; it has at most $(L/a_k+1)^3$ points. Let $F_n(t)=
\sum_{|j|\le n}(1-\frac{|j|}{n+1})e^{ijt}=\frac1{n+1}\bigl(\sin\frac{(n+1)t}
2/\sin\frac t2\bigr)^2$ be the Fej\'er kernel and $W_n=2F_{2n+1}-F_n$. Its
coefficients equal $1$ for $|j|\le n$, $\int|W_n|\frac{dt}{2\pi}\le3$, and
from $F_n\le n+1$ and $\sin\frac t2\ge\frac t\pi$ on $[0,\pi]$,
$F_n(t)\le2(n+1)/(1+((n+1)t/\pi)^2)$ for $|t|\le\pi$, so
\[
|W_n(t)|\le\frac{10(n+1)}{1+((n+1)t/\pi)^2}\qquad(|t|\le\pi) .
\]
With $W(q)=\prod_iW_n(q_i)$, $\hat c(p)=\int\hat c(q)W(p-q)dq'$, where
$dq'=dq/(2\pi)^3$, and the Cauchy--Schwarz inequality gives $|\hat c(p)|^2
\le27\int|\hat c(q)|^2|W(p-q)|dq'$. Divide $\mathbf T^3$ into the
$(2n+2)^3$ half-open boxes of side $\pi/(n+1)$ centred at the points
$q+\pi j/(n+1)$, $j\in\{-n,\dots,n+1\}^3$; each lies in a closed box of
half-side $\pi/(2(n+1))\le\pi a_k/L$, and on the box with index $j$ the
$i$-th factor of $|W(p-q)|$ is at most $10(n+1)$ if $j_i=0$ and at most
$10(n+1)/(1+(|j_i|-\frac12)^2)$ otherwise. Since $(1+(x-\frac12)^2)^{-1}$
decreases on $[\frac12,\infty)$, $\sum_{j\ge2}(1+(j-\frac12)^2)^{-1}\le
\frac\pi2-\arctan\frac12\le1.1125$, using $\arctan\frac12\ge\frac12-
\frac1{24}$. The bounds of the $i$-th factor therefore add up to at most
$10(n+1)(1+2(0.8+1.1125))\le50(n+1)$, the term $j=1$ being $0.8$, and
\[
\int|W(p-q)|d\varpi(p)\le\bigl(50(n+1)\bigr)^3\bar\varpi(\pi a_k/L).
\]
Integrating against $|\hat c(q)|^2dq'$ and using $\int|\hat c|^2dq'=
\sum_x|c_x|^2\le a_k^3(L+a_k)^3$ and $n+1\le(L+4a_k)/(2a_k)$,
\[
\int|\hat c|^2d\varpi\le\frac{27\cdot50^3}8(L+a_k)^3(L+4a_k)^3\,
\bar\varpi(\pi a_k/L),
\]
and $\frac{27\cdot50^3}8(L+a_k)^3(L+4a_k)^3\le421875(\frac54)^3\,8\,L^6
<7\cdot10^6L^6$ for $a_k\le L/4$.

(iii) Here $\hat c(p)=\sum_xa_k^3\chi(a_kx)e^{i(p-p_0)\cdot x}$. Let
$\mathbf y_0$ be the centre of $Q'$ and $x_0\in\Z^3$ a nearest lattice
point to $\mathbf y_0/a_k$. For $a_kx\in Q'$, $|x_i-x_{0,i}|\le\ell/(2a_k)+
\frac12\le\frac58\ell/a_k$, so for $p\in\mathcal B_{a_k/(3\ell)}(p_0)$ the
phase $(p-p_0)\cdot(x-x_0)$ is at most $\frac58$ in absolute value and
$|\hat c(p)|\ge\cos(1)\sum_xa_k^3\chi(a_kx)\ge\frac12a_k^3\#\{x:a_kx\in
Q''\}$, $Q''$ the middle cube. It has at least $\lfloor\ell/(2a_k)\rfloor\ge
\ell/(4a_k)$ lattice points in each direction, so $|\hat c(p)|\ge
\ell^3/128$ on the box, and $\varpi(\mathcal B_{a_k/(3\ell)}(p_0))
(\ell^3/128)^2\le\int|\hat c|^2d\varpi$.

(iv) Let $\mathbf x_*$ be the centre of the cube divided by $a_k$. For
$p\in\mathcal B_{a_k\rho_h}(0)$ and $a_kx$ in the cube, $\theta_x=p\cdot
(x-\mathbf x_*)$ satisfies $|\theta_x|\le3a_k\rho_hL_h/(2a_k)$, so
$\theta_x^2/2\le\frac98\rho_h^2L_h^2=|\int h|/(64\int|h|)$, and
\[
\begin{split}
|\hat c(p)|&\ge\Bigl|\sum_xa_k^3h(a_kx)\cos\theta_x\Bigr|\\
&\ge\Bigl|\sum_xa_k^3h(a_kx)\Bigr|-\frac{|\int h|}{64\int|h|}\sum_x
a_k^3|h(a_kx)| .
\end{split}
\]
For large $k$ the Riemann sums are within $\frac18|\int h|$ of $\int h$
and below $2\int|h|$, which gives $|\hat c|\ge(\frac78-\frac1{32})|\int h|$.

(v) With $(\Delta c)_x=\sum_i(c_{x+e_i}+c_{x-e_i}-2c_x)$,
$\widehat{\Delta c}=-\varkappa\hat c$, so $\varkappa^m|\hat c|\le\sum_x|(\Delta^mc)
_x|$. The operator $\Delta^m$ is a sum of $3^m$ products of $m$ second
differences $D_i\phi(x)=\phi(x+e_i)+\phi(x-e_i)-2\phi(x)=\int_{-1}^1(1-|t|)
\partial_t^2\phi(x+te_i)\,dt$, so $|(\Delta^mc)_x|\le3^ma_k^{3+2m}
\|h\|_{2m}$, and $(\Delta^mc)_x=0$ unless $x$ is within distance $m$ of
$a_k^{-1}\operatorname{supp}h$ in each coordinate, which leaves at most
$(L_h/a_k+2m+1)^3$ points.
\end{proof}

\begin{proposition}\label{prop:boxform}
Let $f_0=g\otimes h$ be a product packet as in
Proposition~\textup{\ref{prop:sliceratio}}, so that $I_k=\int|\hat c_h|^2
d\varpi_k$ with $(c_h)_x=a_k^3h(a_kx)$.

\textup{(i)} \textup{(M$_{\mathrm{sp}}$)} holds at $\delta$ if and only if
there are $\rho>0$ and $C<\infty$ with
\[
\bar\varpi_k(a_k\rho)\le C\,I_k(\delta)\quad\text{for all large }k ;
\]
if it holds for $\rho'$ with $C$, it holds for every $\rho>0$ with
$\lceil\rho/\rho'\rceil^3C$. If
\textup{(M$_{\mathrm{sp}}$)} holds with the constant $C$ for the unit cube,
the bound holds with $\rho=\frac13$ and $16384\,C$; conversely the bound
gives \textup{(M$_{\mathrm{sp}}$)} with the constant $7\cdot10^6L^6\lceil
\pi/(L\rho)\rceil^3C$ for cubes of side $L$.

\textup{(ii)} If the bound of \textup{(i)} holds with $\rho$ and $C$, then
$K_k(0)\le C\lceil\pi/(a_k\rho)\rceil^3I_k(\delta)$ for all large $k$.

\textup{(iii)} If $\int h\ne0$, \textup{(M$_{\mathrm{sp}}$)} holds as soon
as $\bar\varpi_k(a_k\rho_h)\le C\,\varpi_k(\mathcal B_{a_k\rho_h}(0))$ for
all large $k$, with $\rho_h$ as in Lemma~\textup{\ref{lem:spatialmeasure}(iv)}.
\end{proposition}

\begin{proof}
(i) Since $\bar\varpi(r')\le\lceil r'/r\rceil^3\bar\varpi(r)$ and
$\bar\varpi$ is nondecreasing, the bound for $\rho'$ gives it for every
$\rho>0$. If (M$_{\mathrm{sp}}$) holds for the unit cube, apply
Lemma~\ref{lem:spatialmeasure}(iii) with $\ell=1$ to a fixed $\chi$ and
every $p_0$: $\varpi_k(\mathcal B_{a_k/3}(p_0))\le16384\,I^{h'}_k(\delta)
\le16384\,C\,I_k(\delta)$; if only real $h'$ are admitted, the real and
imaginary parts of the probe give the same with $4\cdot16384\,C$, since
$|\hat c|^2\le2(|\widehat{\operatorname{Re}c}|^2+|\widehat{\operatorname{Im}
c}|^2)$. Conversely, for $h'$ supported in a cube of side
$L$ with $|h'|\le1$, Lemma~\ref{lem:spatialmeasure}(ii) gives
$I^{h'}_k(\delta)\le7\cdot10^6L^6\bar\varpi_k(\pi a_k/L)\le7\cdot10^6L^6
\lceil\pi/(L\rho)\rceil^3\bar\varpi_k(a_k\rho)$ once $a_k\le L/4$.

(ii) $K_k(0)=\varpi_k(\mathbf T^3)$, and $\mathbf T^3$ is covered by
$\lceil\pi/(a_k\rho)\rceil^3$ boxes of half-side $a_k\rho$.

(iii) Lemma~\ref{lem:spatialmeasure}(iv) gives $\varpi_k(\mathcal
B_{a_k\rho_h}(0))\le2I_k(\delta)/(\int h)^2$, and (i) applies with
$\rho=\rho_h$.
\end{proof}

So (M$_{\mathrm{sp}}$) says that no box of lattice momenta of side of order
$a_k$ carries more of the time-integrated spectral weight than a constant
times $I_k(\delta)$; by (ii) it contains the bound $K_k(0)\le C'a_k^{-3}
I_k(\delta)$ on the time-integrated autocorrelation at one site. Part (iii)
reduces it, for $\int h\ne0$, to a comparison of the weight of every box
with that of the box at zero momentum. Reflection positivity in the spatial
directions gives that comparison when it holds exactly. For $r\ge0$,
$i\in\{1,2,3\}$, let $\iota^{\mathrm s}_i$ and $\iota^{\mathrm b}_i$
be the reflections $x_i\mapsto-x_i$ and $x_i\mapsto-1-x_i$ of $\Z^4$, and
consider
\begin{enumerate}[label=\textup{(SR$_r$)},leftmargin=*]
\item Let $i\in\{1,2,3\}$ and $\iota\in\{\iota^{\mathrm s}_i,
\iota^{\mathrm b}_i\}$. For every $c:\Z^4\to\C$ of finite support in
the half-space $\{x_i\ge r\}$,
\[
\sum_{x,y}\bar c_xc_y\,\omega_k\bigl(\mathring\varphi_k(\iota x)\,
\mathring\varphi_k(y)\bigr)\ge0 .
\]
\end{enumerate}
For a field $\varphi_k(x)=\Phi_x$ without flow, with $\Phi$ a function of
the links within distance $r$ of $0$ in the slice, and a state reflection
positive for the spatial reflections, \textup{(SR$_r$)} holds, since $\Phi$
is $W_3$-invariant; for the flowed fields no $r$ is known.

\begin{theorem}\label{thm:spatialrp}
Assume \textup{(SR$_0$)} for the slice fields at the spacing $a_k$.

\textup{(i)} $\varpi^V_k(\mathcal B_r(p_0))\le\varpi^V_k(\mathcal B_r(0))$
for every $p_0\in\mathbf T^3$ and $r>0$.

\textup{(ii)} Let $h\in C_c(\R^3)$ be real with $\int h\ne0$, and $\rho_h$
as in Lemma~\textup{\ref{lem:spatialmeasure}(iv)}. If \textup{(SR$_0$)}
holds for all large $k$, then for every cube of side $L$, all large $k$ and
all $h'$ supported in it with $|h'|\le1$,
\[
I^{h'}_k(\delta)\le\frac{6\cdot10^7L^6}{(\int h)^2}\Bigl\lceil\frac\pi
{L\rho_h}\Bigr\rceil^3I^h_k(\delta) ,
\]
so \textup{(M$_{\mathrm{sp}}$)} holds for the spatial factor $h$.
\end{theorem}

\begin{proof}
(i) Fix $i$, write $x=(x_i,x_\perp)$, and let $b$ be a finitely supported
function of $x_\perp$. Put $k_b(n)=\sum_{x_\perp,y_\perp}\bar b_{x_\perp}
b_{y_\perp}K^V_k(ne_i+y_\perp-x_\perp)$ for $n\in\Z$. For $\alpha$ finitely
supported in $\Z_{\ge0}$ let $c_{(t,x)}=a_k\mathbf 1_{0\le t<n_\delta}
\alpha_{x_i}b_{x_\perp}$, supported in $\{x_i\ge0\}$. By translation
invariance the sum of (SR$_0$) for $\iota^{\mathrm s}_i$ is
$\sum_{j,l\ge0}\bar\alpha_j\alpha_lk_b(j+l)$, and for $\iota^{\mathrm b}_i$
it is $\sum_{j,l\ge0}\bar\alpha_j\alpha_lk_b(j+l+1)$; both are
nonnegative. On finitely supported sequences put $\ip\alpha\beta_b=\sum_{j,l}
\bar\alpha_j\beta_lk_b(j+l)$ and $(S\alpha)_j=\alpha_{j-1}$, with
$\alpha_{-1}=0$. Then $\ip\cdot\cdot_b$ is positive semidefinite, $S$ is
symmetric with $\ip\alpha{S\alpha}_b\ge0$, and $\|S^m\alpha\|_b^2\le
(\sum_j|\alpha_j|)^2\sup_n|k_b(n)|$ is bounded in $m$. Since $S$ is symmetric, the Cauchy--Schwarz
inequality gives $\|S^j\alpha\|_b^2=\ip\alpha{S^{2j}\alpha}_b\le\|\alpha\|_b
\|S^{2j}\alpha\|_b$ for $j\ge1$, and with $j=1,2,4,\dots$, by induction
\[
\|S\alpha\|_b\le\|\alpha\|_b^{1-2^{-q}}\|S^{2^q}\alpha\|_b^{2^{-q}}
\qquad(q\ge1),
\]
so $\|S\alpha\|_b\le\|\alpha\|_b$. Hence $S$ passes to the completion of
the quotient by the null vectors as a self-adjoint operator with $0\le S\le1$,
and $k_b(n)=\ip{e_0}{S^ne_0}_b$ for $n\ge0$. By
Lemma~\ref{lem:spectralmeasure} there is a finite positive measure $\mu_b$
on $[0,1]$ with $k_b(n)=\int\lambda^nd\mu_b$, real, and $k_b(-n)=
\overline{k_b(n)}$ because $K^V_k$ is positive definite. So $k_b(n)=\int
\lambda^{|n|}d\mu_b(\lambda)$ for all $n\in\Z$.

The measure $\varpi_b$ on the circle with Fourier coefficients $k_b(n)$ is
the image of $|\hat b(p_\perp)|^2d\varpi^V_k(p)$ under $p\mapsto p_i$.
Since $\int e^{int}P_\lambda(t)\frac{dt}{2\pi}=\lambda^{|n|}$ for the Poisson
kernel $P_\lambda(t)=(1-\lambda^2)/(1-2\lambda\cos t+\lambda^2)$, $0\le
\lambda<1$, uniqueness of Fourier coefficients gives $\varpi_b=\int
P_\lambda\frac{dt}{2\pi}\,d\mu_b(\lambda)$, with $P_1\frac{dt}{2\pi}$ read
as the point mass at $0$. Each $P_\lambda$ is even and nonincreasing in
$|t|$ on $[-\pi,\pi]$, so its superlevel sets are arcs centred at $0$, and
for an arc $J$ of length $|J|<2\pi$ and the arc $J_0$ of the same length
centred at $0$,
\[
\begin{split}
\int_JP_\lambda\,dt&=\int_0^\infty|J\cap\{P_\lambda>s\}|\,ds\\
&\le\int_0^\infty|J_0\cap\{P_\lambda>s\}|\,ds=\int_{J_0}P_\lambda\,dt ;
\end{split}
\]
the point mass also gives $J_0$ at least the weight of $J$. So
$\varpi_b(J)\le\varpi_b(J_0)$, that is $\int(\mathbf 1_{J_0}-\mathbf 1_J)
(p_i)\,|\hat b(p_\perp)|^2d\varpi^V_k\ge0$. Every continuous $g\ge0$ on
the transverse torus is a uniform limit of functions $|\hat b|^2$, since
$\sqrt g$ is a uniform limit of trigonometric polynomials, so the signed
measure $A\mapsto\varpi^V_k(\{p_i\in J_0,\ p_\perp\in A\})-\varpi^V_k(\{p_i
\in J,\ p_\perp\in A\})$ is nonnegative. Applying this with $A$ a product of
two closed arcs, successively for $i=1,2,3$, moves each coordinate of the
centre of $\mathcal B_r(p_0)$ to $0$ without decreasing the weight; for
$r\ge\pi$ there is nothing to prove.

(ii) Let $k$ be so large that $a_k\le L/4$ and
Lemma~\ref{lem:spatialmeasure}(iv) applies. Then
Lemma~\ref{lem:spatialmeasure}(i), (ii), (iv) and part (i) give
\[
\begin{split}
I^{h'}_k(\delta)&\le\tfrac2\delta V^{h'}_k\le\tfrac2\delta\,7\cdot10^6L^6
\Bigl\lceil\frac\pi{L\rho_h}\Bigr\rceil^3\varpi^V_k\bigl(\mathcal
B_{a_k\rho_h}(0)\bigr)\\
&\le\tfrac2\delta\,7\cdot10^6L^6\Bigl\lceil\frac\pi{L\rho_h}\Bigr\rceil^3
\frac{2V^h_k}{(\int h)^2}\\
&\le\frac{56\cdot10^6L^6}{(\int h)^2}\Bigl\lceil
\frac\pi{L\rho_h}\Bigr\rceil^3I^h_k(\delta),
\end{split}
\]
using $V^h_k\le2\delta I^h_k(\delta)$.
\end{proof}

\begin{proposition}\label{prop:rpexamples}
Let $m>0$ and $q_k=e^{-ma_k}$, let $\varkappa$ and $\Theta_2$ be as in
Lemma~\textup{\ref{lem:spatialmeasure}(v)}, and let $\Delta$ be the
spatial lattice Laplacian, $(\Delta\phi)(x)=\sum_{i=1}^3(\phi(x+e_i)+
\phi(x-e_i)-2\phi(x))$.

\textup{(a)} Let $\psi_k$ be the field of
Proposition~\textup{\ref{prop:osobstruction}(a)} and $\varphi_k=\Delta^2
\psi_k$. Its law is invariant under translations and $\Gamma$ and reflection
positive for the time reflections through sites and bisecting links, its
transfer matrix has gap $ma_k$, $\rho_k(u,\sigma)=e^{-m\sigma}$,
\textup{(Z$_{\mathrm{sl}}$)} and \textup{(M$_Z$)} hold for every product
packet, and \textup{(SR$_2$)} holds. For every real $h\in C^4_c(\R^3)$ and
every cube $Q_3$, \textup{(M$_{\mathrm{sp}}$)} fails.

\textup{(b)} The field $\phi_k=\psi_k+a_k^{-5/2}\xi_k$ of
Proposition~\textup{\ref{prop:msplit}(vi)} satisfies \textup{(SR$_0$)} and,
for every nonzero real $h\in C_c(\R^3)$, \textup{(M$_{\mathrm{sp}}$)}; and
\textup{(Z$_{\mathrm{sl}}$)} fails.
\end{proposition}

\begin{proof}
(a) The covariance of $\varphi_k$ is $q_k^{|x_0-y_0|}$ times the spatial
kernel with Fourier transform $\varkappa(p)^4\prod_iP_{q_k}(p_i)\ge0$,
$P_q(t)=(1-q^2)/(1-2q\cos t+q^2)$, as in the proof of
Proposition~\ref{prop:osobstruction}(a). That proof, with $\gamma$ the
centred Gaussian law with this spatial covariance, gives reflection
positivity for the time reflections and a transfer matrix with spectrum
$\{q_k^N:N\ge0\}$ and $1$ simple; invariance under translations and
$\Gamma$ holds because $\Delta^2$ commutes with translations and $W_3$. The
slice field is linear, so $D^{h'}_k(r)=q_k^{r/a_k}D^{h'}_k(0)$, which gives
the ratio and
$I_k(\delta)=T_kD_k(0)\le\delta e^{m\delta}D_k(\delta)$ with $T_k=a_k
\sum_{j<n_\delta}q_k^j$; (M$_Z$) follows from
Proposition~\ref{prop:mzslice}(iii). The field $\varphi_k(y)$ is a linear
combination of $\psi_k$ at points $y+z$ with $|z|_1\le2$ in the slice of
$y$, with coefficients invariant under $z_i\mapsto-z_i$, so for $c$
supported in $\{x_i\ge2\}$ the sum of (SR$_2$) is
$\omega_k(\overline{F\circ\iota}\,F)$ for a linear function $F$ of
$\psi_k$ in $\{x_i\ge0\}$, nonnegative by the reflection positivity of
$\psi_k$ in the spatial directions.

In the notation of Lemma~\ref{lem:spatialmeasure},
$d\varpi_k=T_k\varkappa^4\prod_iP_{q_k}(p_i)\frac{dp}{(2\pi)^3}$. For
$c_x=a_k^3h(a_kx)$, Lemma~\ref{lem:spatialmeasure}(v) gives $\varkappa^2|\hat
c|\le\Theta_2a_k^4$ for $a_k\le1$. Since
$\int P_q\frac{dt}{2\pi}=1$,
\[
I_k(\delta)\le T_k\Theta_2^2a_k^8 .
\]
Let $Q_3$ have side $\ell$, $\chi$ as in
Lemma~\ref{lem:spatialmeasure}(iii) for $Q'=Q_3$, and $h'_k(\mathbf y)=
\chi(\mathbf y)\cos(\pi(y_1+y_2+y_3)/a_k)$, real, supported in $Q_3$, with
$|h'_k|\le1$; this is the $h'$ of the lemma with $p_0=(\pi,\pi,\pi)$. On
$\mathcal B_{a_k/(3\ell)}(p_0)$, of half-side at most $\frac1{12}$, each
$\sin^2(p_i/2)\ge\cos^2\frac1{24}$, so $\varkappa\ge11$, and $P_{q_k}(p_i)\ge
(1-q_k)/(1+q_k)\ge ma_k/4$ for $ma_k\le1$. The lower bound of the proof of
Lemma~\ref{lem:spatialmeasure}(iii), $|\hat c'|\ge\ell^3/128$ on that box,
gives
\[
\begin{split}
I^{h'_k}_k(\delta)&\ge T_k\,11^4\Bigl(\frac{\ell^3}{128}\Bigr)^2\Bigl(
\frac{ma_k}4\Bigr)^3\Bigl(\frac{2a_k}{3\ell}\Bigr)^3\frac1{(2\pi)^3}\\
&\ge10^{-5}\,T_k\,\ell^3m^3a_k^6 .
\end{split}
\]
So $I^{h'_k}_k(\delta)/I_k(\delta)\ge10^{-5}\ell^3m^3\Theta_2^{-2}a_k^{-2}
\to\infty$.

(b) The covariance is $\prod_\mu q_k^{|x_\mu-y_\mu|}+a_k^{-5}\mathbf
1_{x=y}$. For $c$ supported in $\{x_i\ge0\}$ the second term contributes
$a_k^{-5}\sum|c_x|^2$ over $x_i=0$ for $\iota^{\mathrm s}_i$ and $0$
for $\iota^{\mathrm b}_i$, and the first is reflection positive by
Proposition~\ref{prop:osobstruction}(a); this is (SR$_0$). The noise is
independent in time, so $I^{h'}_k(\delta)=I^{h'}_{\psi,k}(\delta)+a_k^2
\sum_x|h'(a_kx)|^2$, where the first term, for the field $\psi_k$, is at
most $T_k(\sum_xa_k^3|h'(a_kx)|)^2\le\delta(L+1)^6$ for $h'$ supported in a
cube of side $L$ with $|h'|\le1$ and $a_k\le1$, and the second is at most
$a_k^{-1}(L+1)^3$. For $h\ne0$, $I_k(\delta)\ge a_k^2\sum_xh(a_kx)^2\ge
(2a_k)^{-1}\int h^2$ for large $k$, so $I^{h'}_k(\delta)\le2(\delta+1)
(L+1)^6I_k(\delta)/\int h^2$, which is (M$_{\mathrm{sp}}$). By
Proposition~\ref{prop:msplit}(vi), $\Upsilon_k\to\infty$, so (M$_Z$) and,
by Proposition~\ref{prop:mzslice}(iii), (Z$_{\mathrm{sl}}$) fail.
\end{proof}

So exact spatial reflection positivity gives (M$_{\mathrm{sp}}$) for every
spatial factor with $\int h\ne0$, while positivity beyond a fixed lattice
distance, as for local functions of a reflection positive field, does not;
and neither gives (Z$_{\mathrm{sl}}$). The flow enters through the size of
the lattice-scale part of $\varpi_k$. For a function $\Phi$ as in Sec.~\ref{ssec:osaxioms} put
$\Delta\Phi=\sum_{i=1}^3(\Phi_{e_i}+\Phi_{-e_i})-6\Phi$. It is again a
bounded real gauge-invariant $W_3$-invariant function of finitely many
spatial links of the slice, since $W_3$ permutes the six translates, and
since the flow commutes with translations, the field of $\Delta\Phi$ is
$\Delta\varphi_k$.

\begin{proposition}\label{prop:laplaceladder}
Let $\Phi$ be as above, and $m$, $h$, $\Theta_m$ as in
Lemma~\textup{\ref{lem:spatialmeasure}(v)}. Let
$\varpi^{(m)}_k$ be the measure of Lemma~\textup{\ref{lem:spatialmeasure}}
for $\Delta^m\Phi$.

\textup{(i)} $\varpi^{(m)}_k=\varkappa^{2m}\varpi_k$, and for $a_k\le1$ the
integral $I_k(\delta)$ formed with $\Delta^m\Phi$ is at most $\Theta_m^2
a_k^{4m}K_k(0)\le\Theta_m^2\,\delta\,\|\Phi\|_\infty^2a_k^{4m}$.

\textup{(ii)} If \textup{(M$_{\mathrm{sp}}$)} holds for $\Delta^m\Phi$ and
the spatial factor $h$, with the constant $C$ for a cube of side $\ell$,
then for all large $k$
\[
\varpi_k\bigl(\{p:|p|_\infty\ge2\}\bigr)\le1.4\cdot10^8\,\frac{C\Theta_m^2
\delta\|\Phi\|_\infty^2}{\ell^3}\,a_k^{4m-3} .
\]
This holds at every flow time $\tau$, with constants that do not depend on
$\tau$.
\end{proposition}

\begin{proof}
(i) Summation by parts gives $U^c_k$ for $\Delta^m\Phi$ equal to
$U^{\Delta^mc}_k$ for $\Phi$, and $\widehat{\Delta c}=-\varkappa\hat c$; so
$\int|\hat c|^2d\varpi^{(m)}_k=\int\varkappa^{2m}|\hat c|^2d\varpi_k$ for all
finitely supported $c$, which determines the measure. For $c_x=a_k^3
h(a_kx)$, Lemma~\ref{lem:spatialmeasure}(v) gives
$\int\varkappa^{2m}|\hat c|^2d\varpi_k\le
\Theta_m^2a_k^{4m}\varpi_k(\mathbf T^3)$, with $\varpi_k(\mathbf T^3)=
K_k(0)\le\delta\|\Phi\|_\infty^2$ by Lemma~\ref{lem:spatialmeasure}(i).

(ii) Let $a_k\le\min(1,\ell/4)$ and $r=a_k/(3\ell)\le\frac1{12}$. Divide
$\mathbf T^3$ into $\lceil3\pi\ell/a_k\rceil^3\le(4\pi\ell/a_k)^3$
half-open boxes of side at most $2r$. A box meeting $\{|p|_\infty\ge2\}$
lies in $\mathcal B_r(p_0)$ for its centre $p_0$, which has a coordinate
$|p_{0,i}|\ge2-r\ge\frac\pi2$; on $\mathcal B_r(p_0)$ that coordinate lies
at distance at least $\frac\pi2-\frac1{12}$ from $0$ on the circle, and
$4\sin^2(\frac\pi4-\epsilon)=2(\cos\epsilon-\sin\epsilon)^2\ge2(1-\epsilon-
\frac{\epsilon^2}2)^2\ge1$ for $\epsilon=\frac1{24}$, so $\varkappa\ge1$
there. By
Lemma~\ref{lem:spatialmeasure}(iii) with $Q'$ the cube of side $\ell$,
(M$_{\mathrm{sp}}$) for $\Delta^m\Phi$ and (i),
\[
\varpi_k(\mathcal B_r(p_0))\le\varpi^{(m)}_k(\mathcal B_r(p_0))\le
16384\,\ell^{-6}C\,\Theta_m^2\,\delta\,\|\Phi\|_\infty^2a_k^{4m} ,
\]
and summing over the boxes gives the bound, since $4\cdot16384\cdot
64\pi^3\le1.4\cdot10^8$; the factor $4$ covers the case in which only real
$h'$ are admitted, as in the proof of Proposition~\ref{prop:boxform}(i). The constants involve $\Phi$ only through $\|\Phi\|_\infty$,
which the flow does not change.
\end{proof}

So a proof of (M$_{\mathrm{sp}}$) for all the fields $\Delta^m\Phi$, which
are admissible observables, must show that the time-integrated spectral
weight of $\varphi_k$ at lattice momenta tends to zero faster than every
power of $a_k$. Such suppression is what the linear heat flow does to a Gaussian field at
flow time $\tau/a_k^2$; for the gauge field the flow leaves the central
configurations unchanged, and with them their lattice-scale patterns
(Proposition~\ref{prop:centralpattern} and
Proposition~\ref{prop:centralsecond}(iv) below).

\begin{proposition}\label{prop:centralsecond}
Let $G=\SU(N)$, $\zeta=e^{2\pi i/N}$ and $c_N=N(1-\cos(2\pi/N))$. Let
$U^\circ$ be a configuration of the spatial links of a slice with values in
the centre $\{\zeta^j\}$, $X$ a finitely supported assignment of elements
of $\mathfrak{su}(N)$ to the spatial links, and $U^\epsilon_e=U^\circ_e
e^{\epsilon X_e}$. For a plaquette $p$ with links $e_1,e_2$ traversed
forwards and $e_3,e_4$ backwards put $Y_p=X_{e_1}+X_{e_2}-X_{e_3}-X_{e_4}$,
$|Y|^2=-\Tr Y^2$, and let $z_p\in\{\zeta^j\}$ be the plaquette of
$U^\circ$.

\textup{(i)} The finite sum $S(\epsilon)=\sum_p\bigl(\ReTr U^\circ_p-\ReTr
U^\epsilon_p\bigr)$ over the spatial plaquettes of the slice satisfies
$S'(0)=0$ and $S''(0)=\sum_p\operatorname{Re}(z_p)\,|Y_p|^2$.

\textup{(ii)} At $U^\circ=1$, $S''(0)=0$ if and only if there is a finitely
supported $\Lambda:\Z^3\to\mathfrak{su}(N)$ with $X_{(x,y)}=\Lambda(x)-
\Lambda(y)$ for every link, that is, $X$ is an infinitesimal gauge
transformation.

\textup{(iii)} Let $U^\zeta$ have $U^\zeta_{e_*}=\zeta$ on one spatial link
$e_*$ and all other links $1$, and let $S_0''$ be the form of \textup{(ii)}.
For $N\ge5$, $S''(0)\ge\cos(2\pi/N)S_0''(0)\ge0$, with equality to $0$ only
at infinitesimal gauge transformations; for $N=4$, $S''(0)\ge0$; for
$N=2,3$ and $X$ supported on $e_*$, $S''(0)=4\cos(2\pi/N)|X_{e_*}|^2<0$.

\textup{(iv)} For $\Phi$ the sum of $N-\ReTr U_p$ over the twelve spatial
plaquettes with a corner at $0$ and every $s\in\R$, $\Phi_x\circ\Phi_s
(U^\zeta)=c_Nn_x$, where $n_x=4$ at the two endpoints of $e_*$, $n_x=1$ at
the eight other corners of the four plaquettes containing $e_*$, and
$n_x=0$ elsewhere.
\end{proposition}

\begin{proof}
(i) Central elements commute with everything, so $U^\epsilon_p=z_p
e^{\epsilon X_{e_1}}e^{\epsilon X_{e_2}}e^{-\epsilon X_{e_3}}e^{-\epsilon
X_{e_4}}=z_pe^{Z_p(\epsilon)}$ with $Z_p(\epsilon)\in\mathfrak{su}(N)$ and,
by the Baker--Campbell--Hausdorff formula, $Z_p(\epsilon)=\epsilon Y_p+
O(\epsilon^2)$. Since $\Tr Z_p=0$, $\Tr e^{Z_p}=N+\frac12\Tr Z_p^2+
O(\epsilon^3)=N-\frac{\epsilon^2}2|Y_p|^2+O(\epsilon^3)$, and only the
finitely many plaquettes meeting the support of $X$ contribute.

(ii) The vectors $\Lambda(x)-\Lambda(y)$ give $Y_p=0$ by telescoping.
Conversely, $S''(0)=\sum_p|Y_p|^2=0$ means that $X$ is a closed
$\mathfrak{su}(N)$-valued cochain on the cubical complex of $\Z^3$. Choose
a box $B$ containing the endpoints of the support of $X$ and a point
$x_\infty\notin B$, and let $\Lambda(x)$ be minus the sum of $\pm X_e$ along
a lattice path from $x_\infty$ to $x$, the sign recording the orientation.
Two paths with the same ends differ by a sum of boundaries of plaquettes, so
$\Lambda$ is well defined, and $X_{(x,y)}=\Lambda(x)-\Lambda(y)$. The
complement of $B$ in $\Z^3$ is connected and $X$ vanishes on its links, so
$\Lambda=0$ there.

(iii) The plaquettes of $U^\zeta$ are $1$ except the four containing
$e_*$, which are $\zeta^{\pm1}$, so $S''(0)=S_0''(0)-(1-\cos\frac{2\pi}N)
\sum_{p\ni e_*}|Y_p|^2$, and $\sum_{p\ni e_*}|Y_p|^2\le S_0''(0)$. For
$N\ge5$, $\cos\frac{2\pi}N>0$, which with (ii) gives the first claim, and
$\cos\frac\pi2=0$ gives the case $N=4$. For $X$ supported on $e_*$,
$Y_p=\pm X_{e_*}$ for the four plaquettes containing $e_*$ and $Y_p=0$
otherwise, and $\cos\pi=-1$, $\cos\frac{2\pi}3=-\frac12$.

(iv) By (i) the first variation of the action of the slice vanishes in
every direction, so the right side of the flow equation vanishes at
$U^\zeta$ and $\Phi_s(U^\zeta)=U^\zeta$ by uniqueness. Each of the four
plaquettes containing $e_*$ contributes $N-\ReTr\zeta^{\pm1}=c_N$ to
$\Phi_x$ for each of its four corners $x$; the two endpoints of $e_*$ are
corners of all four, and each of the other eight corners of exactly one.
\end{proof}

\emph{Spatial reflection positivity of a field and of its Laplacian.}
Theorem~\ref{thm:spatialrp} turns (SR$_0$) for one field into
(M$_{\mathrm{sp}}$) for that field. The admissible fields are closed under
$\Phi\mapsto\Delta\Phi$, and by Proposition~\ref{prop:laplaceladder} a proof
of (M$_{\mathrm{sp}}$) for all of them has to suppress the lattice-scale
spectral weight. This paragraph shows that (SR$_0$) cannot hold for $\Phi$
and $\Delta\Phi$ together in a state that clusters in space, that the linear
heat flow destroys (SR$_0$) at every positive flow time, and that (SR$_0$) for
one field forces spectral weight at the lattice scale.

Write $\mathbf T=\R/2\pi\Z$, identified with $(-\pi,\pi]$. A finite positive
measure $\nu$ on $\mathbf T$ is \emph{of Poisson type} if there is a finite
positive measure $\mu$ on $[0,1]$ with
\[
\hat\nu(n)=\int e^{int}d\nu(t)=\int\lambda^{|n|}d\mu(\lambda)\qquad
(n\in\Z),
\]
with $0^0=1$. The moments determine $\mu$, as in the proof of
Lemma~\ref{lem:spectralmeasure}. Since $\int e^{int}P_\lambda(t)\frac{dt}
{2\pi}=\lambda^{|n|}$ for $P_\lambda(t)=(1-\lambda^2)/(1+\lambda^2-2\lambda
\cos t)$, $0\le\lambda<1$, uniqueness of Fourier coefficients gives
\begin{equation}\label{eq:poissonform}
\nu=\mu(\{1\})\,\delta_0+f\,\frac{dt}{2\pi},\qquad f=\int_{[0,1)}
P_\lambda\,d\mu(\lambda) .
\end{equation}
For $i\in\{1,2,3\}$ write $p=(p_i,p_\perp)$ for $p\in\mathbf T^3$, with
$p_\perp$ in the torus $\mathbf T^2$ of the other two coordinates, and put
$\varkappa_\perp(p_\perp)=\sum_{j\ne i}4\sin^2(p_j/2)$, so that
$\varkappa(p)=4\sin^2(p_i/2)+\varkappa_\perp(p_\perp)$. For a finite positive
measure $\varpi$ on $\mathbf T^3$ and a continuous $g\ge0$ on $\mathbf T^2$
let $\varpi^i_g$ be the image of $g(p_\perp)\,d\varpi(p)$ under $p\mapsto
p_i$. Call $\varpi$ \emph{of Poisson type in direction $i$} if every
$\varpi^i_g$ is of Poisson type.

\begin{lemma}\label{lem:poissontype}
\textup{(i)} Let $\nu_r$ be measures of Poisson type on $\mathbf T$ with
$\sup_r\nu_r(\mathbf T)<\infty$, and let $\nu$ be a finite positive measure
with $\hat\nu_r(n)\to\hat\nu(n)$ for every $n$. Then $\nu$ is of Poisson
type.

\textup{(ii)} If \textup{(SR$_0$)} holds for the slice field at the spacing
$a_k$, then $\varpi^V_k$ is of Poisson type in every direction
$i\in\{1,2,3\}$. The same holds for every real field on $\Z^4$ with
translation invariant, bounded covariance that satisfies the inequalities of
\textup{(SR$_0$)}, with $K^V_k$ formed from its covariance.

\textup{(iii)} If $\nu$ is of Poisson type, then for every integer $n\ge1$
\[
\begin{split}
\hat\nu(0)-\hat\nu(n)&\le n\bigl(\hat\nu(0)-\hat\nu(1)\bigr),\\
\nu\bigl(\{t:2\le|t|\le\pi\}\bigr)&\ge\frac{\pi-2}{2\pi}\bigl(\hat\nu(0)
-\hat\nu(1)\bigr) .
\end{split}
\]
\end{lemma}

\begin{proof}
(i) Let $\mu_r$ be the measures of $\nu_r$. Their masses $\mu_r([0,1])=
\hat\nu_r(0)$ converge to $\hat\nu(0)$. If $\hat\nu(0)=0$, then $\nu=0$ and
$\mu=0$ will do. Otherwise Lemma~\ref{lem:helly}, applied to the
probability measures $\mu_r/\hat\nu_r(0)$ for large $r$, gives a subsequence
along which $\mu_r$ converges weakly to a finite positive measure $\mu$ of
mass $\hat\nu(0)$. Since $\lambda\mapsto\lambda^{|n|}$ is continuous on
$[0,1]$, $\hat\nu(n)=\lim\int\lambda^{|n|}d\mu_r=\int\lambda^{|n|}d\mu$.

(ii) For a finitely supported $b$ on the transverse lattice, the proof of
Theorem~\ref{thm:spatialrp}(i) shows that $k_b(n)=\int e^{inp_i}|\hat
b(p_\perp)|^2d\varpi^V_k(p)$ equals $\int\lambda^{|n|}d\mu_b$ for all
$n\in\Z$, so $\varpi^{V,i}_{k,|\hat b|^2}$ is of Poisson type. That proof uses
only translation invariance, the boundedness and positive definiteness of
$K^V_k$, and (SR$_0$). For a continuous $g\ge0$ on $\mathbf T^2$, $\sqrt g$
is a uniform limit of trigonometric polynomials $\hat b_r$, so $|\hat
b_r|^2\to g$ uniformly, the Fourier coefficients converge, the masses are
bounded, and (i) applies.

(iii) By the representation, $\hat\nu(0)-\hat\nu(n)=\int(1-\lambda^n)d\mu$
and $1-\lambda^n\le n(1-\lambda)$ on $[0,1]$. Further $P_\lambda(t)\ge
(1-\lambda^2)/(1+\lambda)^2=(1-\lambda)/(1+\lambda)\ge(1-\lambda)/2$ for
$0\le\lambda<1$, and the set $\{2\le|t|\le\pi\}$ has measure $2(\pi-2)$, so
by~\eqref{eq:poissonform} its $\nu$-measure is at least
$\frac{\pi-2}{2\pi}\int(1-\lambda)\,d\mu=\frac{\pi-2}{2\pi}(\hat\nu(0)-
\hat\nu(1))$; the atom at $\lambda=1$ contributes $0$ to both sides.
\end{proof}

The measures of $\Delta\Phi$ are those of $\Phi$ times $\varkappa^2$: the
summation by parts of the proof of Proposition~\ref{prop:laplaceladder}(i)
gives $V^c_k$ for $\Delta\Phi$ equal to $V^{\Delta c}_k$ for $\Phi$, so the
measure $\varpi^V_k$ of $\Delta\Phi$ is $\varkappa^2\varpi^V_k$, and that of
$K_k$ is $\varkappa^2\varpi_k$.

\begin{theorem}\label{thm:srladder}
Let $\Phi$ be as in Proposition~\textup{\ref{prop:laplaceladder}}, and
assume \textup{(SR$_0$)} at the spacing $a_k$ for the slice fields of both
$\Phi$ and $\Delta\Phi$.

\textup{(i)} $\varpi^V_k=K^V_k(0)\,\delta_0$ and $\varpi_k=K_k(0)\,\delta_0$.
So $K^V_k$ and $K_k$ are constant on $\Z^3$, and the time average
$Y_k(\mathbf x)=a_k\sum_{n=0}^{n_\delta-1}\mathring\varphi_k(n,\mathbf x)$
satisfies $Y_k(\mathbf x)=Y_k(0)$ almost surely for every $\mathbf x$.

\textup{(ii)} The slice field of $\Delta\Phi$ equals its mean almost
surely at every point: $\Delta\mathring\varphi_k(x)=0$ for every
$x\in\Z^4$.

\textup{(iii)} If $\omega_k(\mathring\varphi_k(0,0)\,\mathring\varphi_k(j,
\mathbf z))\to0$ as $|\mathbf z|\to\infty$ for every integer $j\ge0$, then
$\mathring\varphi_k(x)=0$ almost surely for every $x$, and $C_k(0)=0$ for
every packet $f_0$.
\end{theorem}

\begin{proof}
(i) Fix $i$. By Lemma~\ref{lem:poissontype}(ii), applied to $\Phi$ with
$g=1,\varkappa_\perp,\varkappa_\perp^2$ and to $\Delta\Phi$ with $g=1$, the
images $\nu_0,\nu_1,\nu_2$ of $\varpi^V_k$, $\varkappa_\perp\varpi^V_k$,
$\varkappa_\perp^2\varpi^V_k$ and the image $\nu'$ of $\varkappa^2
\varpi^V_k$ under $p\mapsto p_i$ are of Poisson type, with measures
$\mu_0,\mu_1,\mu_2,\mu'$ on $[0,1]$. Put $k_l=\hat\nu_l$ and $F=\hat\nu'$.
With $4\sin^2(t/2)=2-e^{it}-e^{-it}$,
\[
\varkappa^2=(2-e^{it}-e^{-it})^2+2(2-e^{it}-e^{-it})\varkappa_\perp+
\varkappa_\perp^2 ,\qquad t=p_i,
\]
so $\nu'$ is $\nu_0$, $\nu_1$, $\nu_2$ multiplied by these trigonometric
polynomials in $t$ and added, and
\[
\begin{split}
F(n)&=6k_0(n)-4k_0(n-1)-4k_0(n+1)\\
&\quad+k_0(n-2)+k_0(n+2)+4k_1(n)\\
&\quad-2k_1(n-1)-2k_1(n+1)+k_2(n) .
\end{split}
\]
Insert $k_l(m)=\int\lambda^{|m|}d\mu_l$. For $n\ge2$ all the exponents
$|n-j|$, $|j|\le2$, equal $n-j$, and the integrands combine to
\[
\lambda^{n-2}(1-\lambda)^4,\qquad-2\lambda^{n-1}(1-\lambda)^2,\qquad
\lambda^n
\]
against $\mu_0$, $\mu_1$, $\mu_2$; these are polynomial identities, valid
at $\lambda=0$ with $0^0=1$. For $n=1$ the integrand against $\mu_0$ is
$6\lambda-4-4\lambda^2+\lambda+\lambda^3$, which for $\lambda>0$ equals
$\lambda^{-1}(1-\lambda)^4-\lambda^{-1}+\lambda$, and the integrand against
$\mu_1$ is $4\lambda-2-2\lambda^2=-2(1-\lambda)^2$.

For $n\ge3$ the three integrands vanish at $\lambda=0$, and $F(n)=\int
\lambda^nd\mu'$. So the finite signed measure
\[
\lambda^3\mu'-\lambda(1-\lambda)^4\mu_0+2\lambda^2(1-\lambda)^2\mu_1-
\lambda^3\mu_2
\]
on $[0,1]$ annihilates every polynomial, hence every continuous function,
and it is zero. Dividing by $\lambda$ and by $\lambda^2$ on $(0,1]$,
\begin{equation}\label{eq:srladdermeas}
\begin{split}
\lambda^2\mu'&=(1-\lambda)^4\mu_0-2\lambda(1-\lambda)^2\mu_1+\lambda^2
\mu_2,\\
\lambda\mu'&=\lambda^{-1}(1-\lambda)^4\mu_0-2(1-\lambda)^2\mu_1+\lambda
\mu_2
\end{split}
\end{equation}
as measures on $(0,1]$. For $n=2$, $F(2)=\int\lambda^2d\mu'=\int_{(0,1]}
\lambda^2d\mu'$ and $F(2)=\int_{[0,1]}((1-\lambda)^4d\mu_0-2\lambda
(1-\lambda)^2d\mu_1+\lambda^2d\mu_2)$; integrating the first line
of~\eqref{eq:srladdermeas} over $(0,1]$ and subtracting leaves
$\mu_0(\{0\})=0$. Integrating the second line over $[\epsilon,1]$,
\[
\int_{[\epsilon,1]}\frac{(1-\lambda)^4}\lambda\,d\mu_0\le\nu'(\mathbf T)+
2\nu_1(\mathbf T)
\]
for every $\epsilon>0$, so $\int_{(0,1]}\lambda^{-1}(1-\lambda)^4d\mu_0
<\infty$, and since $(1-\lambda)^4\ge\frac1{16}$ on $(0,\frac12]$,
$\int_{(0,1]}\lambda^{-1}d\mu_0<\infty$. Now, with $\mu_0(\{0\})=0$,
\[
\begin{split}
F(1)&=\int_{(0,1]}\Bigl(\frac{(1-\lambda)^4}\lambda-\frac1\lambda+\lambda
\Bigr)d\mu_0\\
&\quad-2\int_{[0,1]}(1-\lambda)^2d\mu_1+\int\lambda\,d\mu_2,\\
F(1)&=\int\lambda\,d\mu'=\int_{(0,1]}\frac{(1-\lambda)^4}\lambda\,d\mu_0\\
&\quad-2\int_{(0,1]}(1-\lambda)^2d\mu_1+\int\lambda\,d\mu_2 ,
\end{split}
\]
the second by the second line of~\eqref{eq:srladdermeas}. Subtracting,
\[
\int_{(0,1]}\Bigl(\frac1\lambda-\lambda\Bigr)d\mu_0+2\mu_1(\{0\})=0 .
\]
Both terms are nonnegative and $1/\lambda-\lambda>0$ on $(0,1)$, so $\mu_0$
is carried by $\{1\}$, $k_0$ is constant, and $\nu_0$ is a point mass at
$0$. Thus $\varpi^V_k(\{p:p_i\ne0\})=0$ for $i=1,2,3$, and $\varpi^V_k=
\varpi^V_k(\mathbf T^3)\delta_0=K^V_k(0)\delta_0$. By
Lemma~\ref{lem:spatialmeasure}(i), $\frac\delta2\int|\hat c|^2d\varpi_k\le
\int|\hat c|^2d\varpi^V_k\le2\delta\int|\hat c|^2d\varpi_k$ for every
finitely supported $c$. As in the proof of Theorem~\ref{thm:spatialrp}(i)
the functions $|\hat c|^2$ approximate every continuous $g\ge0$ on
$\mathbf T^3$ uniformly, so $\frac2\delta\varpi^V_k-\varpi_k$ and
$2\delta\varpi_k-\varpi^V_k$ are positive functionals on $C(\mathbf T^3)$,
hence positive measures:
\begin{equation}\label{eq:varpicompare}
\tfrac\delta2\varpi_k\le\varpi^V_k\le2\delta\varpi_k .
\end{equation}
So $\varpi_k(\{p\ne0\})=0$. Finally $Y_k$
is real with $\omega_k(Y_k(0)Y_k(\mathbf z))=K^V_k(\mathbf z)$, so
$\omega_k((Y_k(\mathbf x)-Y_k(0))^2)=2K^V_k(0)-2K^V_k(\mathbf x)=0$.

(ii) The measure of $K_k$ for $\Delta\Phi$ is $\varkappa^2\varpi_k=
K_k(0)\varkappa(0)^2\delta_0=0$. So, with $U^c_k$ formed from $\Delta\Phi$,
$0=I^c_k=a_k\sum_{j<n_\delta}\ip{u_c}{\mathbb T_k^ju_c}$ for every $c$,
and each term is nonnegative because $\mathbb T_k\ge0$; the term $j=0$ is
$a_k\,\omega_k(|U^c_k|^2)$. With $c=\delta_{\mathbf x}$ this gives
$\Delta\mathring\varphi_k(0,\mathbf x)=0$ almost surely, and time
translation invariance gives every time.

(iii) $K^V_k(\mathbf z)$ is a finite sum of the correlations
\[
a_k^2\,\omega_k\bigl(\mathring\varphi_k(n,0)\,\mathring\varphi_k(n',
\mathbf z)\bigr),\qquad0\le n,n'<n_\delta ,
\]
and by translation invariance each of them equals
\[
a_k^2\,\omega_k\bigl(\mathring\varphi_k(0,0)\,\mathring\varphi_k(j,
\pm\mathbf z)\bigr),\qquad j=|n'-n| .
\]
Under the hypothesis $K^V_k(\mathbf z)\to0$, and since it
is constant by (i), $K^V_k=0$, so $\varpi^V_k=0$ and $\varpi_k=0$. As in
(ii), now for $\Phi$, $\omega_k(|\mathring\varphi_k(0,\mathbf x)|^2)=0$ for
every $\mathbf x$, hence $\mathring\varphi_k(x)=0$ almost surely for every
$x\in\Z^4$. Every $A_k$ is then $0$ almost surely, and $C_k(0)=
\omega_k(\vartheta(\bar A_k)A_k)=0$.
\end{proof}

\begin{corollary}\label{cor:srladder}
Suppose that $D(n_k,\alpha)$ holds at $\beta_k$, as in
Theorem~\textup{\ref{thm:transfer}}, and that $C_k(0)>0$ for the packet
$f_0$ of $\Phi$. Then at every spacing $a_k$, \textup{(SR$_0$)} fails for
the slice field of $\Phi$ or for that of $\Delta\Phi$. So along such a
sequence no class of admissible fields closed under $\Phi\mapsto\Delta\Phi$
satisfies \textup{(SR$_0$)}, and Theorem~\textup{\ref{thm:spatialrp}}
applies at the spacing $a_k$ to at most one of $\Phi$ and $\Delta\Phi$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:onescale}, part (v) of Proposition~\ref{prop:state}
holds at $\beta_k$: covariances of gauge-invariant local functions, one of
them Lipschitz in each link, decay exponentially in the distance. A
continuous gauge-invariant function of finitely many links is a uniform
limit of Lipschitz ones, which may be averaged over the gauge
transformations at the sites they involve, since these act by isometries.
By Proposition~\ref{prop:spatialflow}(ii), $\varphi_k(x)$ is a uniform limit
of continuous gauge-invariant local functions at the time of $x$, and
$|\Cov(F,F')-\Cov(G,G')|\le2\|F-G\|_\infty\|F'\|_\infty+2\|F'-G'\|_\infty
\|G\|_\infty$. So $\omega_k(\mathring\varphi_k(0,0)\mathring\varphi_k(j,
\mathbf z))\to0$ as $|\mathbf z|\to\infty$. If (SR$_0$) held for both
fields, Theorem~\ref{thm:srladder}(iii) would give $C_k(0)=0$.
\end{proof}

The linear heat flow, the model of the smoothing that the flow is meant to
provide, removes (SR$_0$) at every positive flow time. For $s>0$ let
$p_s(\mathbf z)$ be the probability that the continuous-time random walk on
$\Z^3$ with generator $\Delta$ is at $\mathbf z$ at time $s$, starting from
$0$, so that $\sum_{\mathbf z}p_s(\mathbf z)=1$ and $\sum_{\mathbf z}p_s(\mathbf z)e^{ip\cdot\mathbf z}=
e^{-s\varkappa(p)}$, and let $e^{s\Delta}$ act on the slices of a field on
$\Z^4$ by $(e^{s\Delta}\psi)(t,\mathbf x)=\sum_{\mathbf y}p_s(\mathbf x-
\mathbf y)\psi(t,\mathbf y)$, a series that converges in $L^2$ for fields
with bounded second moments.

\begin{proposition}\label{prop:heatrp}
\textup{(i)} Let $\varpi$ be a finite positive measure on $\mathbf T^3$, $s>0$
and $i\in\{1,2,3\}$. If $\varpi$ and $e^{-2s\varkappa}\varpi$ are both of
Poisson type in direction $i$, then $\varpi(\{p:p_i\ne0\})=0$.

\textup{(ii)} Let $\psi_k$ be the field of
Proposition~\textup{\ref{prop:osobstruction}(a)} and $s>0$. Then
\textup{(SR$_0$)} holds for $\psi_k$ and fails for $e^{s\Delta}\psi_k$, at
every $k$.
\end{proposition}

\begin{proof}
(i) Let $g\ge0$ be continuous on $\mathbf T^2$ and $g'=ge^{-2s\varkappa_
\perp}$. Since $e^{-2s\varkappa}=e^{-4s(1-\cos p_i)}e^{-2s\varkappa_\perp}$,
the measure $\nu=\varpi^i_{g'}$ and the image $e^{-4s(1-\cos t)}\nu$ of
$g\,e^{-2s\varkappa}\varpi$ are of Poisson type, with measures $\mu$ and
$\mu^s$. Write $\nu$ as in~\eqref{eq:poissonform} and put
\[
F(c)=\int_{[0,1)}\frac{1-\lambda^2}{1+\lambda^2-2\lambda c}\,d\mu(\lambda)
\]
for $c$ in $\Omega=\C\setminus[1,\infty)$, and $F^s$ likewise with $\mu^s$,
so that $f(t)=F(\cos t)$ for $t\ne0$. The denominator vanishes only at
$c=(1+\lambda^2)/(2\lambda)\ge1$. On a compact $K\subset\Omega$ with
$|c|\le R$ and distance $d>0$ to $[1,\infty)$, it is at least $\frac12$ for
$\lambda\le1/(4R)$ and at least $2\lambda d\ge d/(2R)$ for larger
$\lambda$, so the integrand is bounded on $K$ uniformly in $\lambda$, and
$F$ is analytic on $\Omega$. For $\operatorname{Im}c>0$,
\[
\operatorname{Im}F(c)=\int_{[0,1)}\frac{2\lambda(1-\lambda^2)
\operatorname{Im}c}{|1+\lambda^2-2\lambda c|^2}\,d\mu(\lambda)\ge0 ,
\]
and the same holds for $F^s$. The absolutely continuous parts of
$e^{-4s(1-\cos t)}\nu$ in its two representations agree, so
$F^s(\cos t)=e^{-4s(1-\cos t)}F(\cos t)$ for almost every $t$, hence for
all $c\in(-1,1)$ by continuity, and on $\Omega$, which is connected, by
analyticity: $F^s(c)=e^{-4s(1-c)}F(c)$.

If $\mu((0,1))>0$, then $\operatorname{Im}F>0$ on the upper half plane,
and $\theta(y)=\arg F(iy)\in(0,\pi)$ is continuous in $y>0$. Since
$e^{-4s(1-iy)}=e^{-4s}e^{4isy}$,
\[
\operatorname{Im}F^s(iy)=e^{-4s}|F(iy)|\sin\bigl(4sy+\theta(y)\bigr)\ge0
\]
and $F^s(iy)\ne0$, so the continuous function
$4sy+\theta(y)$ takes its values in the union of the disjoint closed
intervals $[2\pi j,2\pi j+\pi]$, $j\in\Z$; on the connected set $(0,\infty)$
it stays in one of them, which is impossible since it exceeds $4sy$. So
$\mu((0,1))=0$ and $F$ is the constant $B=\mu(\{0\})\ge0$. Then
$\operatorname{Im}F^s(iy)=Be^{-4s}\sin(4sy)$, which is $-Be^{-4s}$ at
$y=3\pi/(8s)$, so $B=0$. Hence $\nu=\mu(\{1\})\delta_0$. For $g=1$ this
says $\int_{\{p_i\ne0\}}e^{-2s\varkappa_\perp}d\varpi=0$, and
$e^{-2s\varkappa_\perp}>0$.

(ii) The covariance of $\psi_k$ is $q_k^{|x_0-y_0|}\prod_{i=1}^3q_k^{|x_i-
y_i|}$, so its measure $\varpi^V_k$ is $T_k\prod_iP_{q_k}(p_i)\frac{dp}
{(2\pi)^3}$ with $T_k=a_k^2\sum_{n,n'<n_\delta}q_k^{|n-n'|}>0$, and that
of $e^{s\Delta}\psi_k$, whose spatial covariance kernel has Fourier
transform $e^{-2s\varkappa}\prod_iP_{q_k}(p_i)$, is $e^{-2s\varkappa}
\varpi^V_k$. Both covariances are bounded and translation invariant. The
law of $\psi_k$ is reflection positive for the spatial reflections through
sites and bisecting links (Proposition~\ref{prop:osobstruction}(a)); for
$c$ supported in $\{x_i\ge0\}$ the sum of (SR$_0$) is
$\E[\overline{\psi_k(\iota c)}\,\psi_k(c)]\ge0$ with $\psi_k(c)=\sum c_x
\psi_k(x)$ and $\psi_k(\iota c)=\sum c_x\psi_k(\iota x)$, which is (SR$_0$).
If (SR$_0$) held for $e^{s\Delta}\psi_k$, Lemma~\ref{lem:poissontype}(ii)
for both fields and (i) would give $\varpi^V_k(\{p_i\ne0\})=0$, but
$\varpi^V_k$ has a positive density.
\end{proof}

The continuum analogue is the spatially flowed free field of
Proposition~\ref{prop:osobstruction}(c). It is reflection positive in
time, and the proof of Proposition~\ref{prop:fourflow}(i), with $x_1$ in
the role of time, shows that it is not reflection positive for the
reflection of $x_1$: it uses only $H_0(0)>0$ and $H_0''(0)<0$, and here
$H_0''(0)=-(2\pi)^{-1}\int p_1^2e^{-2t_fp_1^2}(p_1^2+\mu^2)^{-1}dp_1$. For
one field, (SR$_0$) forces spectral weight at the lattice scale: by part
(i) below with $n=L/a_k$, $\varpi_k(\{|p|_\infty\ge2\})$ is at least
$a_k/(12\delta L)$ times $K^V_k(0)-K^V_k(ne_i)$, the decorrelation of the
time-averaged field over the physical distance $L$.

\begin{proposition}\label{prop:srrough}
Assume \textup{(SR$_0$)} at the spacing $a_k$ for the slice field of
$\Phi$, and let $i\in\{1,2,3\}$ and $n\ge1$.

\textup{(i)}
\[
\begin{split}
K^V_k(0)-K^V_k(ne_i)&\le n\bigl(K^V_k(0)-K^V_k(e_i)\bigr)\\
&\le\frac{2\pi n}{\pi-2}\,\varpi^V_k\bigl(\{|p_i|\ge2\}\bigr)\\
&\le12\,\delta\,n\,\varpi_k\bigl(\{|p|_\infty\ge2\}\bigr) .
\end{split}
\]

\textup{(ii)} For $h'$ supported in a cube of side $L'$ with $|h'|\le1$,
$a_k\le1$ and $h'_n(\mathbf y)=h'(\mathbf y-na_ke_i)$,
\[
I^{h'-h'_n}_k(\delta)\le\frac4\delta(L'+1)^6\bigl(K^V_k(0)-K^V_k(ne_i)
\bigr) .
\]

\textup{(iii)} If in addition \textup{(M$_{\mathrm{sp}}$)} holds for the
slice field of $\Delta^m\Phi$, $m\ge1$, and the spatial factor $h$, with
the constant $C$ for a cube of side $\ell$, then for all large $k$
\[
K^V_k(0)-K^V_k(ne_i)\le1.7\cdot10^9\,\frac{C\Theta_m^2\delta^2\|\Phi\|_
\infty^2}{\ell^3}\,n\,a_k^{4m-3} .
\]
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{lem:poissontype}(ii) with $g=1$, $\nu=\varpi^{V,i}_{k,1}$
is of Poisson type, and $\hat\nu(n)=K^V_k(ne_i)$. Lemma~\ref{lem:poissontype}
(iii) gives the first two inequalities. The third follows from~\eqref{eq:varpicompare}, which uses only
Lemma~\ref{lem:spatialmeasure}(i), and from $4\pi/(\pi-2)<12$, since
$\pi-2>1.14$ and $4\pi<12.57<13.68$.

(ii) With $c_{\mathbf x}=a_k^3h'(a_k\mathbf x)$ the coefficients of
$h'-h'_n$ are $c-c(\cdot-ne_i)$, with Fourier transform $\hat c\,(1-
e^{inp_i})$. So, by~\eqref{eq:varpicompare} and
$|1-e^{inp_i}|^2=2(1-\cos np_i)$,
\[
\begin{split}
I^{h'-h'_n}_k(\delta)&\le\|\hat c\|_\infty^2\,\frac2\delta\int2(1-\cos
np_i)\,d\varpi^V_k\\
&=\frac4\delta\|\hat c\|_\infty^2\bigl(K^V_k(0)-K^V_k(ne_i)\bigr),
\end{split}
\]
because $K^V_k$ is real and even. Finally $\|\hat c\|_\infty\le\sum_{\mathbf
x}a_k^3|h'(a_k\mathbf x)|\le a_k^3(L'/a_k+1)^3\le(L'+1)^3$.

(iii) Proposition~\ref{prop:laplaceladder}(ii) bounds
$\varpi_k(\{|p|_\infty\ge2\})$, and $12\cdot1.4\cdot10^8\le1.7\cdot10^9$.
\end{proof}

So (SR$_0$) for $\Phi$ together with (M$_{\mathrm{sp}}$) for
$\Delta^2\Phi$ gives, by (ii) and (iii) with $n=L/a_k$, $I^{h'-h'_n}_k(
\delta)\le C'La_k^4$ for spatial translates by a physical distance $L$.
Hence $I^{h'-h'_n}_k(\delta)/I_k(\delta)\to0$ for every bounded $L$
unless $\liminf_ka_k^{-4}I_k(\delta)<\infty$: the time-averaged slice field
becomes invariant, relative to $I_k(\delta)$, under spatial translations by
bounded physical distances. No lower bound on $I_k(\delta)$ along a tuning
is proved here.

\begin{remark}\label{rem:spatialstatus}
For the flowed fields of the Wilson measure along a tuning, the two
statements stand as follows.

(M$_{\mathrm{sp}}$) is equivalent to the box bound of
Proposition~\ref{prop:boxform}(i) and, for $\int h\ne0$, follows from the
comparison of Proposition~\ref{prop:boxform}(iii). Exact spatial reflection
positivity (SR$_0$) gives that comparison
(Theorem~\ref{thm:spatialrp}). The Wilson action is reflection positive in
every coordinate hyperplane~\cite{OSei78}, so for states whose restrictions
to gauge-invariant functions are reflection positive for the spatial
reflections, a field $\Phi_x$ without flow, depending on the links within
distance $r$ of $x$, satisfies (SR$_r$); the flowed field
$\Phi_x\circ\Phi_{s_k}$ depends on all links of its slice, and
Proposition~\ref{prop:spatialflow}(i) bounds the influence of links at
distance $R$ only for $R$ beyond a multiple of $s_k=\tau/a_k^2$, so no
(SR$_r$) is known for it. Positivity beyond a fixed distance does not
suffice (Proposition~\ref{prop:rpexamples}(a)). Nor can (SR$_0$) hold for a
field and its Laplacian together: in a state that clusters in space, in
particular under the hypothesis of Theorem~\ref{thm:transfer}, it forces
$C_k(0)=0$ (Theorem~\ref{thm:srladder}, Corollary~\ref{cor:srladder}),
and the linear heat flow destroys it at every positive flow time
(Proposition~\ref{prop:heatrp}). So Theorem~\ref{thm:spatialrp} cannot
give (M$_{\mathrm{sp}}$) for a class of fields closed under $\Phi\mapsto
\Delta\Phi$, and for one field (SR$_0$) forces spectral weight at the
lattice scale (Proposition~\ref{prop:srrough}). Compactness of $G$ gives
$\bar\varpi_k\le\delta\|\Phi\|_\infty^2$, an upper bound of order one, and
no lower bound on $I_k(\delta)$; by
Proposition~\ref{prop:laplaceladder} a proof valid for the admissible
fields $\Delta^m\Phi$ must suppress the lattice-scale spectral weight of
$\varphi_k$ faster than every power of $a_k$. For $G=\SU(2)$ the estimates of
Sec.~\ref{ssec:largefields} give each plaquette a conditional probability
at least $v_*e^{-3\beta_W}$ of being bad (Proposition~\ref{prop:manydefects}),
a power of $a_k$ along couplings of order $\log(1/a_k)$, and the
single-link defects of Proposition~\ref{prop:centralsecond} are fixed by the
flow at every flow time, with nonnegative second variation for $N\ge4$ and a
direction of negative second variation for $N=2,3$. Whether the flow over
the time $\tau/a_k^2$ moves the configurations near such defects to
configurations with lattice-scale weight below every power of $a_k$ is not
known; this is the missing estimate.

(Z$_{\mathrm{sl}}$) is equivalent to (M$_Z$) and implies $(\mathrm N_u)$
(Proposition~\ref{prop:mzslice}); for $G=\SU(2)$ it fails along every
sequence with $\beta_{W,k}\le0.348$ (Proposition~\ref{prop:msplit}(v)) and
along the constant tunings (Proposition~\ref{prop:cubecompatible}(ii)). Compactness bounds $D_k(0)$ above and gives no
lower bound on $D_k(\delta)$, which is what (Z$_{\mathrm{sl}}$) requires;
exact spatial reflection positivity together with (M$_{\mathrm{sp}}$) does
not give it (Proposition~\ref{prop:rpexamples}(b)), and there the term
that breaks it is constant in space, so that no spatial smoothing removes
it. The
missing estimate is that of Remark~\ref{rem:opensplit}: a bound on the
high-energy spectral weight of the slice field by its weight at bounded
physical energy.

At a fixed $k$ both inequalities hold with a constant depending on $k$
whenever $C_k(0)>0$, since then $D_k(\delta)>0$ and $I_k(\delta)>0$ by
Proposition~\ref{prop:sliceratio}(i); their content is the uniformity in
$k$, and neither is proved along any sequence of couplings with
$a_k\to0$.
\end{remark}

\emph{Status of (M), (W) and (U).} None of the three statements is proved.
Proposition~\ref{prop:msplit}(i)--(iii) uses translation and
$\vartheta$-invariance and reflection positivity of the states and the
reality of $\Phi$, part (iv) also the transfer matrix, and part (v)
Theorem~\ref{thm:strongratio}; none of them uses the hypothesis of
Theorem~\ref{thm:transfer} or $(\mathrm N_u)$. Proposition
\ref{prop:stationary} is deterministic except for the positivity of the
conditional densities in part (iii). Proposition~\ref{prop:wardform} uses
(M) and the invariance of the states under translations and $\Gamma$,
through Theorem~\ref{thm:osaxioms}(i), (ii), and part (iv) the tree bounds.
Proposition~\ref{prop:fourflow} concerns the free field and limits of
families. Proposition~\ref{prop:tuned}(i) assumes (RC), whose existence
along a tuning is not proved and which contains $(\mathrm N_0)$, and the
hypothesis of Theorem~\ref{thm:transfer} for the bound on $m_*$; parts
(ii) and (iii) assume (M). Lemma~\ref{lem:timekernel} and
Propositions~\ref{prop:mzslice} and~\ref{prop:mlocslice}(i)--(iii) use
translation and $\vartheta$-invariance, reflection positivity and the
positivity of the transfer matrix, and no hypothesis on the tuning; so do
Lemma~\ref{lem:spatialmeasure} and Propositions~\ref{prop:boxform}
and~\ref{prop:laplaceladder}, while Theorem~\ref{thm:spatialrp} assumes
the exact spatial reflection positivity (SR$_0$) of the slice field, which
is not known for the flowed fields and, under the hypothesis of
Theorem~\ref{thm:transfer}, fails for $\Phi$ or for $\Delta\Phi$
(Corollary~\ref{cor:srladder}). Proposition~\ref{prop:centralsecond} is
deterministic. What
remains open is (M$_{\mathrm{loc}}$), whose time direction for $n=2$ is
Proposition~\ref{prop:mlocslice}(i) and whose remainder is the spatial
comparison (M$_{\mathrm{sp}}$) and the bounds of
Proposition~\ref{prop:mlocslice}(iii) for even $n\ge4$; (M$_Z$), which for
product packets is the short-time bound (Z$_{\mathrm{sl}}$) on the slice
field and is strictly stronger than $(\mathrm N_0)$; the Ward identity
$\Delta^X_k\to0$ for one $X\in\mathfrak{so}(3)_{\mathrm{sp}}$; and, given
(RC), (U1) and (U2) (Remark~\ref{rem:opensplit}).

\subsection{Tuning by the ratio}\label{ssec:ratiotuning}

This subsection uses the ratio of Sec.~\ref{ssec:ratiocube} as the
renormalisation condition: the couplings $\beta_k$ are chosen so that
$\rho_k(u,\sigma)=r$ for a fixed $r\in(0,1)$. It determines how the ratio
depends on the coupling, when the value $r$ is attained, what is known about
the location of the couplings and their relation to the one-loop tuning of
Proposition~\ref{prop:scalelosses}, and what the choice gives for (U). The
tuning exists if and only if $(\mathrm N_u)$ holds along some sequence of
couplings. Along it, $(\mathrm N_u)$ and the convergence of the ratio
required in Proposition~\ref{prop:uniquelimit}(iii) hold by construction.
Whether $\beta_k\to\infty$, and whether (D) holds along it, remain open, and
the joint input of (D) and $(\mathrm N_u)$ is the same as before.

\emph{Admissible states.} Throughout, $\beta_W\ge0$ denotes the Wilson
coupling, $G=\SU(N)$, and the weight of a configuration is
$\exp(\beta_W\sum_pN^{-1}\ReTr Q_p)$. Let $\mathcal A$ be the closure in the
supremum norm of the continuous gauge-invariant local functions of the links
of $\Z^4$. It is a commutative $C^*$-algebra with unit, and it contains the
flowed fields $\Phi_x\circ\Phi_s$ and the packets $A_k$ by
Proposition~\ref{prop:spatialflow}(ii). For a finite set $\Lambda$ of links,
let $\gamma^{\beta_W}_\Lambda$ resample the links of $\Lambda$ from the law
whose density with respect to Haar measure on $G^\Lambda$ is proportional to
$\exp(\beta_W\sum_{p\cap\Lambda\ne\emptyset}N^{-1}\ReTr Q_p)$, given the other
links. The weight is gauge invariant and Haar measure is invariant under
translations of the group, so $\gamma^{\beta_W}_\Lambda$ commutes with gauge
transformations; it preserves locality and continuity, and maps $\mathcal A$
into itself. Let $P_\Lambda$ be the number of plaquettes that meet $\Lambda$.

\begin{definition}\label{def:admissible}
For $\beta_W\ge0$, $\mathcal S(\beta_W)$ is the set of states $\omega$ on
$\mathcal A$ that are invariant under translations and the hypercubic group,
reflection positive for reflections in hyperplanes through sites and in
hyperplanes bisecting links, and satisfy $\omega(\gamma^{\beta_W}_\Lambda
H)=\omega(H)$ for every finite set $\Lambda$ of links and every
$H\in\mathcal A$.
\end{definition}

Every $\omega\in\mathcal S(\beta_W)$ is a state as in
Appendix~\ref{app:transfer}. For the data $\Phi$, $\tau$, $f_0$ of
Sec.~\ref{ssec:ratiocube} we write $C^\omega_k(t)$ and
$\rho^\omega_k(u,\sigma)$ for the quantities $C_k(t)$ and $\rho_k(u,\sigma)$
computed in $\omega$. If $\tilde A_k$ is the packet before centring, then
$A_k=\tilde A_k-\omega(\tilde A_k)$, and invariance of $\omega$ under
$\vartheta$ and $\tau$ gives
\begin{equation}\label{eq:Comega}
C^\omega_k(t)=\omega\bigl(\vartheta(\bar{\tilde A}_k)\,\tau_{t/a_k}\tilde
A_k\bigr)-|\omega(\tilde A_k)|^2 .
\end{equation}

\begin{lemma}\label{lem:admissible}
\textup{(i)} For every finite set $\Lambda$ of links, $H\in\mathcal A$ and
$\beta_W,\beta'_W\ge0$,
\[
\|\gamma^{\beta_W}_\Lambda H-\gamma^{\beta'_W}_\Lambda H\|_\infty\le
\bigl(e^{2P_\Lambda|\beta_W-\beta'_W|}-1\bigr)\|H\|_\infty .
\]

\textup{(ii)} $\mathcal S(\beta_W)$ is convex and weak-$*$ compact, and the
set of pairs $(\beta_W,\omega)$ with $\omega\in\mathcal S(\beta_W)$ is closed.

\textup{(iii)} $\mathcal S(\beta_W)$ is not empty: it contains every limit
point, as $L\to\infty$ through even values, of the Wilson measures on the
tori $(\Z/L\Z)^4$, and the states of Propositions~\ref{prop:state}
and~\ref{prop:blockstate}, of Theorems~\ref{thm:su2}, \ref{thm:blocks}
and~\ref{thm:groups}, and of Theorem~\ref{thm:onescale}, whenever their
hypotheses hold at $\beta_W$.

\textup{(iv)} $\mathcal S(0)$ consists of the restriction of the product of
Haar measures, and there $C_k(t)=0$ for all $k$ and $t$.

\textup{(v)} For a compact interval $I\subset[0,\infty)$ the set
$\Gamma_I$ of pairs $(\beta_W,\omega)$ with $\beta_W\in I$ and
$\omega\in\mathcal S(\beta_W)$ is compact and connected.
\end{lemma}

\begin{proof}
(i) Write the density of $\gamma^{\beta_W}_\Lambda$ as $e^{\beta_WV}/Z$,
where $V$ is the sum of $N^{-1}\ReTr Q_p$ over the plaquettes that meet
$\Lambda$, so that $|V|\le P_\Lambda$.
Changing $\beta_W$ by $\delta$ multiplies the numerator and the normalisation
by factors in $[e^{-P_\Lambda|\delta|},e^{P_\Lambda|\delta|}]$, so the ratio
$q$ of the two densities lies in $[e^{-2P_\Lambda|\delta|},
e^{2P_\Lambda|\delta|}]$ and $|q-1|\le e^{2P_\Lambda|\delta|}-1$. Integrate
$|H||q-1|$ against the second law.

(ii) Invariance, the inequalities $\omega(\vartheta(\bar H)H)\ge0$ and, at
fixed $\beta_W$, the identities $\omega(\gamma^{\beta_W}_\Lambda H)=
\omega(H)$ are preserved by convex combinations and weak-$*$ limits, and the
states of $\mathcal A$ form a weak-$*$ compact set. If $\beta_n\to\beta_W$,
$\omega_n\in\mathcal S(\beta_n)$ and $\omega_n\to\omega$, then by (i)
\[
|\omega(\gamma^{\beta_W}_\Lambda H)-\omega(H)|=\lim_n|\omega_n
(\gamma^{\beta_W}_\Lambda H-\gamma^{\beta_n}_\Lambda H)|=0 .
\]

(iii) For even $L$ the Wilson measure $\mu_L$ on $(\Z/L\Z)^4$ is invariant
under the translations and the hypercubic group of the torus and reflection
positive for both kinds of planes~\cite{OSei78,Sei82}. A gauge-invariant local
function of $\Z^4$ is a gauge-invariant function on the torus once $L$
exceeds the diameter of its support by two, and for such $H$ and $\Lambda$
with $L$ large, $\mu_L(\gamma^{\beta_W}_\Lambda H)=\mu_L(H)$ because the
plaquettes that meet $\Lambda$ are plaquettes of the torus. Since $\mathcal A$
is separable, a diagonal sequence $L_n$ makes $\mu_{L_n}(H)$ converge for
all local $H$; the limit is positive, normalised and bounded by
$\|H\|_\infty$, extends to a state on $\mathcal A$, and inherits the three
properties. The free-boundary states are limits of $W_{\Lambda'}$ along
boxes, $W_{\Lambda'}(\gamma^{\beta_W}_\Lambda H)=W_{\Lambda'}(H)$ once
every plaquette that meets $\Lambda$ lies in $P(\Lambda')$, and invariance
and reflection positivity are part of each of the cited statements for
$\beta_W\ge0$.

(iv) At $\beta_W=0$ the law of $\gamma^0_\Lambda$ is Haar measure on
$G^\Lambda$, so $\omega(H)=\omega(\gamma^0_\Lambda H)$ is the Haar integral
of $H$ for every $H$ depending on the links of $\Lambda$. The packet $A_k$ is
a uniform limit of functions of the spatial links at times $x_0\ge1$, and
$\vartheta(\bar A_k)$ of those at times $x_0\le-1$
(Proposition~\ref{prop:spatialflow}(i)); under the product measure the two
are independent, so $C_k(t)=\omega(\vartheta(\bar A_k))\,\omega(\tau_{t/a_k}
A_k)=0$.

(v) $\Gamma_I$ is closed in the product of $I$ with the compact set of
states, by (ii). Suppose $\Gamma_I=U\cup V$ with $U,V$ disjoint, nonempty and
closed. Each fibre $\{\beta_W\}\times\mathcal S(\beta_W)$ is convex, hence
connected, and lies in $U$ or in $V$. The projections of $U$ and $V$ to $I$
are then disjoint, compact, nonempty by (iii), and cover $I$, which
contradicts the connectedness of $I$.
\end{proof}

\begin{lemma}\label{lem:gibbsunique}
Let $\beta=\beta_W/N^2\ge0$ be such that $\gamma^F$ has exactly one Gibbs
measure $\mu_F$, and let $\omega_\beta(O)=\mu_F(O^F)$ for gauge-invariant
local $O$. Then every state $\omega$ on $\mathcal A$ with
$\omega(\gamma^{\beta_W}_\Lambda H)=\omega(H)$ for all finite $\Lambda$ and
$H\in\mathcal A$ equals $\omega_\beta$. In particular $\mathcal S(\beta_W)$
has no element other than $\omega_\beta$, and if $\beta_n\to\beta_W$ and
$\omega_n\in\mathcal S(\beta_n)$, then $\omega_n\to\omega_\beta$ weak-$*$.
This applies under the hypotheses of Propositions~\ref{prop:state}
and~\ref{prop:blockstate} and of Theorem~\ref{thm:onescale}, where
$\mathcal S(\beta_W)=\{\omega_\beta\}$ by Lemma~\ref{lem:admissible}(iii),
in particular for $G=\SU(2)$ and $0\le\beta_W\le0.348$.
\end{lemma}

\begin{proof}
Let $E$ be the set of links and $\mathcal G=G^{\Z^4}$ the compact gauge group
with its Haar measure $dg$. For $H\in C(G^E)$ put $(\mathcal PH)(Q)=\int
H(Q^g)\,dg$. If $H$ is local, $\mathcal PH$ is local and gauge invariant, and
$\mathcal P$ is a contraction, so $\mathcal P$ maps $C(G^E)$ onto
$\mathcal A$ and is the identity on $\mathcal A$. Since
$\gamma^{\beta_W}_\Lambda$ commutes with gauge transformations,
$\mathcal P\gamma^{\beta_W}_\Lambda=\gamma^{\beta_W}_\Lambda\mathcal P$.
Hence $\tilde\omega=\omega\circ\mathcal P$ is a probability measure on $G^E$
with $\tilde\omega\gamma^{\beta_W}_\Lambda=\tilde\omega$ for every finite
$\Lambda$, as measures.

By Lemma~\ref{lem:structure}(i), the line field $F$ is a disjoint union
of straight bi-infinite lines. On a line in the direction $\mu$ put $g=1$ at its site
with $x_\mu=0$, and extend by $g(y+e_\mu)=g(y)Q_{(y,\mu)}$ in both directions.
This defines a continuous map $Q_F\mapsto g$, and the gauge transform
$T(Q)=(Q^g_e)_{e\in A}$, $Q^g_e=g_xQ_eg_y^{-1}$ for $e=(x,y)$, is a continuous
map $G^E\to G^A$; $Q^g$ equals $1$ on $F$. Let $V\subset A$ be finite and
$h$ bounded and measurable on $G^A$. Given the links outside $V$, which fix
$g$ and $T(Q)_{A\setminus V}$, the map $Q_V\mapsto T(Q)_V$ is a product of
left and right translations and preserves Haar measure, and
$\ReTr Q_p=\ReTr Q^g_p$ for every plaquette. With $\beta_WN^{-1}=N\beta$ this
gives $\gamma^{\beta_W}_V(h\circ T)=(\gamma^F_Vh)\circ T$, where
$\gamma^F_V$ is the kernel of the specification $\gamma^F$ on $V$. The law
$\nu=\tilde\omega\circ T^{-1}$ therefore satisfies
\[
\nu(\gamma^F_Vh)=\tilde\omega(\gamma^{\beta_W}_V(h\circ T))=
\tilde\omega(h\circ T)=\nu(h),
\]
so $\nu$ is a Gibbs measure of $\gamma^F$ and $\nu=\mu_F$. For
gauge-invariant local $O$, $O(Q)=O(Q^g)=O^F(T(Q))$, because $O$ depends on
finitely many links. Hence $\omega(O)=\tilde\omega(O^F\circ T)=\mu_F(O^F)=
\omega_\beta(O)$, and two states that agree on a dense set are equal.

For the last statement, every limit point of $(\omega_n)$ lies in
$\mathcal S(\beta_W)$ by Lemma~\ref{lem:admissible}(ii). The three cited
statements give (i) and (ii) of Proposition~\ref{prop:state}, and
Theorems~\ref{thm:su2} and~\ref{thm:blocks} are proved through
Propositions~\ref{prop:state} and~\ref{prop:blockstate}.
\end{proof}

For $\SU(2)$ and $\beta_W\le0.348$ the upper bound of
Theorem~\ref{thm:strongratio} therefore holds for every admissible state.
For the other groups in the range of Theorem~\ref{thm:groups} the bound holds
for the state of that theorem; uniqueness of the Gibbs measure of $\gamma^F$
is not established there, so it is not known for all of
$\mathcal S(\beta_W)$.

\begin{proposition}\label{prop:ratiovalues}
Fix $\Phi$, $\tau$, $f_0$, dyadic $u\ge0$ and $\sigma>0$, and $k$ with
$u/a_k,\sigma/a_k\in\Z$.

\textup{(i)} For each $t$, $\omega\mapsto C^\omega_k(t)$ is weak-$*$
continuous on the states of $\mathcal A$. For $\omega\in\mathcal
S(\beta_W)$, $0\le C^\omega_k(t')\le C^\omega_k(t)$ for $t'\ge t$, and
$C^\omega_k(t)>0$ for all $t$ if and only if $C^\omega_k(0)>0$.

\textup{(ii)} Let $I$ be a compact interval with
\begin{enumerate}[label=\textup{(P$_k$)},leftmargin=*]
\item $C^\omega_k(0)>0$ for every $(\beta_W,\omega)\in\Gamma_I$.
\end{enumerate}
Then $(\beta_W,\omega)\mapsto\rho^\omega_k(u,\sigma)$ is continuous on
$\Gamma_I$ with values in $(0,1]$; its set of values on $\Gamma_I$, and on
each fibre $\mathcal S(\beta_W)$, is a compact interval.

\textup{(iii)} If $\mathcal S(\beta_*)=\{\omega_*\}$ and
$C^{\omega_*}_k(0)>0$, then for every $\varepsilon>0$ there is $\delta>0$
such that $C^\omega_k(0)>0$ and $|\rho^\omega_k(u,\sigma)-
\rho^{\omega_*}_k(u,\sigma)|<\varepsilon$ for all $\omega\in\mathcal
S(\beta_W)$ with $|\beta_W-\beta_*|<\delta$.
\end{proposition}

\begin{proof}
(i) In~\eqref{eq:Comega}, $\tilde A_k$ and
$\vartheta(\bar{\tilde A}_k)\tau_{t/a_k}\tilde A_k$ are finite sums of
elements of $\mathcal A$, which gives continuity. By
Appendix~\ref{app:transfer}, $C^\omega_k(t)=\ip{\Psi_{A_k}}{\mathbb
T^{t/a_k}\Psi_{A_k}}$ with $0\le\mathbb T\le1$, which is nonnegative and
nonincreasing in $t$; the last statement is
Proposition~\ref{prop:ratioexact}(i).

(ii) By (i) the ratio is a quotient of continuous functions with a positive
denominator, with values in $(0,1]$ by
Proposition~\ref{prop:ratioexact}(ii). The image of the compact connected set
$\Gamma_I$ (Lemma~\ref{lem:admissible}(v)) and of each convex fibre is
compact and connected.

(iii) Otherwise there are $\beta_n\to\beta_*$ and $\omega_n\in\mathcal
S(\beta_n)$ violating one of the two properties. A subsequence converges,
its limit lies in $\mathcal S(\beta_*)$ by Lemma~\ref{lem:admissible}(ii) and
equals $\omega_*$, and by (i) $C^{\omega_n}_k(t)\to C^{\omega_*}_k(t)$ for
$t=0,2u,2u+\sigma$, a contradiction.
\end{proof}

So the ratio depends continuously on the coupling wherever the admissible
state is unique, and in general its values at one coupling form a compact
interval. The hypothesis (P$_k$) is qualitative, a nonvanishing at each
fixed $k$, and it is open in infinite volume: Theorem~\ref{thm:flowlimit}
assumes it, and in a periodic box it is
Proposition~\ref{prop:flowpositive}. It fails at $\beta_W=0$ by
Lemma~\ref{lem:admissible}(iv). In the box the ratio is real-analytic.

\begin{proposition}\label{prop:boxratio}
In the box $\Z\times(\Z/L_k\Z)^3$ of Proposition~\textup{\ref{prop:flowpositive}},
with its $f_0=g\otimes h$ and $\Phi$, let $\rho_k(\beta_W)$ be the ratio
$\rho_k(u,\sigma)$ of the infinite-time Wilson state of the box at
$\beta_W>0$.

\textup{(i)} $\rho_k$ is real-analytic on $(0,\infty)$, takes values in
$(0,1)$, and $\rho_k(\beta_W)\to0$ as $\beta_W\to0$.

\textup{(ii)} For $r\in(0,1)$ the set $\{\beta_W>0:\rho_k(\beta_W)=r\}$ has
no accumulation point in $(0,\infty)$, and it is nonempty if and only if
$\rho_k(\beta_W)\ge r$ for some $\beta_W>0$.
\end{proposition}

\begin{proof}
(i) In the notation of the proof of Proposition~\ref{prop:flowpositive},
the transfer matrix is $T_{\beta_W}=MKM$ on the gauge-invariant part
$\mathcal K$ of $L^2(G^E)$, $E$ the finite set of spatial links of a slice.
The function $e^{\beta_WN^{-1}\operatorname{Re}\chi}$ is an entire function
of $\beta_W$ with values in $C(G)$, and convolution with a continuous
function has operator norm at most its supremum, so $K$ is entire in
$\beta_W$ in operator norm; so is $M$, multiplication by the exponential of
$\beta_W$ times a bounded function. At $\beta_W=0$, $K$ is the projection
onto the constants and $M=1$, so $T_0$ is the projection onto the constant
function $1$. For $\beta_W\ge0$ the largest eigenvalue $\lambda_0$ of the
compact positive operator $T_{\beta_W}$ is simple and isolated, by the proof
of Proposition~\ref{prop:flowpositive} for $\beta_W>0$ and because $T_0$
is a projection of rank one for $\beta_W=0$. For $\beta_W$ near a
point $\beta_*\ge0$ the Riesz projection $P_0=(2\pi i)^{-1}\oint(z-
T_{\beta_W})^{-1}dz$, over a fixed circle around $\lambda_0(\beta_*)$ that
separates it from the rest of the spectrum, is analytic in $\beta_W$, has
rank one because $\|P_0-P_0(\beta_*)\|<1$, and projects onto the eigenspace
of $\lambda_0(\beta_W)=\Tr(T_{\beta_W}P_0)$; by Weyl's inequality the other
eigenvalues stay outside the circle, so this is the largest eigenvalue. For
real $\beta_W$, $P_0$ is the orthogonal projection onto $\psi_0>0$, so
$\ip1{P_01}=\ip1{\psi_0}^2>0$ and $\psi_0=P_01/\ip1{P_01}^{1/2}$ is
real-analytic. The flowed fields do not depend on $\beta_W$. Hence, with
$A=T_{\beta_W}/\lambda_0$, $F=\sum_xh(a_kx)\Phi_x\circ\Phi_{s_k}$ and
$F^c=F-\ip{\psi_0}{F\psi_0}$,
\[
C_k(t)=a_k^8\ip{p(A)F^c\psi_0}{A^{t/a_k}p(A)F^c\psi_0}
\]
is real-analytic in $\beta_W\ge0$, and positive for $\beta_W>0$ by
Proposition~\ref{prop:flowpositive}, so $\rho_k$ is real-analytic on
$(0,\infty)$. The vector $\Psi_u=A^{u/a_k}p(A)F^c\psi_0$ is nonzero and
orthogonal to $\psi_0$, so with $\lambda_1$ the largest eigenvalue of
$T_{\beta_W}$ on $\psi_0^\perp$,
\[
\rho_k(\beta_W)=\frac{\ip{\Psi_u}{A^{\sigma/a_k}\Psi_u}}{\|\Psi_u\|^2}\le
\Bigl(\frac{\lambda_1}{\lambda_0}\Bigr)^{\sigma/a_k}<1 .
\]
By the minimax principle with the vector $1$,
\[
\lambda_1\le\max_{w\perp1,\ \|w\|=1}\ip w{T_{\beta_W}w}\le
\|T_{\beta_W}-T_0\|\to0 ,
\]
while $\lambda_0\ge\ip1{T_{\beta_W}1}\to1$ as $\beta_W\to0$.

(ii) The function $\rho_k-r$ is real-analytic on the connected set
$(0,\infty)$ and not identically zero, since it tends to $-r$ at $0$, so its
zeros do not accumulate in $(0,\infty)$. If $\rho_k(\beta'_W)\ge r$, then
$\rho_k<r$ near $0$ and the intermediate value theorem gives a zero in
$(0,\beta'_W]$.
\end{proof}

At $\beta_W=0$ in the box, $\Psi_u\to0$: both $C_k(2u)$ and
$C_k(2u+\sigma)$ vanish there, as in Lemma~\ref{lem:admissible}(iv). For the
packet of Proposition~\ref{prop:flowpositive}, whether
$\rho_k(\beta_W)\ge r$ for some $\beta_W$, at fixed $k$ and $L_k$, is not
known; Proposition~\ref{prop:largeb} below shows that concentration on flat
configurations does not decide it. For packets odd under the centre of
$\SU(2)$ in a box of fixed size it holds for every $r\in(0,1)$
(Corollary~\ref{cor:centreodd}).

\begin{definition}\label{def:ratiotuning}
Fix $\Phi$, $\tau$, $f_0$, dyadic $u\ge0$ and $\sigma>0$, and $r\in(0,1)$. A
\emph{ratio tuning at level $r$} is a sequence $(\beta_k,\omega_k)$ with
$\omega_k\in\mathcal S(\beta_k)$, $C^{\omega_k}_k(0)>0$ and
$\rho^{\omega_k}_k(u,\sigma)=r$ for all $k\ge k_0$. In the box of
Proposition~\textup{\ref{prop:boxratio}}, $\omega_k$ is the state of the box.
\end{definition}

\begin{theorem}\label{thm:ratiotuning}
Let $G=\SU(2)$, $r\in(0,1)$ and $\beta_-\in(0,0.348]$, and assume
\textup{(P$_k$)} on every compact interval in $[\beta_-,\infty)$, for all
large $k$.

\textup{(i)} A ratio tuning at level $r$ with $\beta_k\ge\beta_-$ exists if
and only if, for every large $k$, some $\beta_W\ge\beta_-$ and
$\omega\in\mathcal S(\beta_W)$ have $\rho^\omega_k(u,\sigma)\ge r$. If
$\liminf_k\rho^{\omega_k}_k(u,\sigma)=c>0$ for some $\omega_k\in\mathcal
S(\beta_k)$ with $\beta_k\ge\beta_-$, ratio tunings exist at every level
$r\in(0,c)$; conversely, a ratio tuning at level $r$ satisfies
$(\mathrm N_u)$. In the box the same holds without \textup{(P$_k$)} and
without the condition $\beta_k\ge\beta_-$.

\textup{(ii)} Every ratio tuning at level $r$ in infinite volume has
$\beta_k>0.348$ for all large $k$, and along every ratio tuning, in infinite
volume or in the box:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\rho_k(u',\sigma)\ge r$ for $u'\ge u$; for dyadic $\sigma'$ with
$\sigma'/a_k\in\Z$, $r^{\sigma'/\sigma}\le\rho_k(u,\sigma')\le r$ if
$\sigma'\ge\sigma$, and $r\le\rho_k(u,\sigma')\le r^{\sigma'/\sigma}$ if
$\sigma'\le\sigma$;
\item every limit of Theorem~\textup{\ref{thm:flowlimit}} for $f_{0,u}$ is
nontrivial and has $\rho(\sigma)=r$;
\item the spectral measures of
Proposition~\textup{\ref{prop:ratioexact}(iv)} satisfy, with
$\Lambda=\sigma^{-1}\log(2/r)$ and every $\lambda\ge0$,
\[
\mu_{k,u}([0,\Lambda])\ge\tfrac r2,\qquad\mu_{k,u}([0,\lambda])\le
re^{\sigma\lambda};
\]
\item the norm $e^{-m_k}$ of $\mathbb T_k$ on $\Omega_k^\perp$ satisfies
$m_k\le a_k\sigma^{-1}\log(1/r)$.
\end{enumerate}

\textup{(iii)} Let $u=0$, let $\Phi$ be real and $W_3$-invariant as in
Sec.~\textup{\ref{ssec:osaxioms}}, and suppose that $D(n_k,\alpha)$ holds
at $\beta_k$ with $n_ka_k\le\ell$ and that \textup{(M)} holds. Then
$\omega_k$ is the state of Theorem~\textup{\ref{thm:onescale}},
$\alpha\ge r^{2\ell/\sigma}$ and $m_*\le\sigma^{-1}\log(1/r)$. If every
subsequential limit of Theorem~\textup{\ref{thm:osaxioms}(i)} lies in a set
$\mathfrak F$ as in Proposition~\textup{\ref{prop:uniquelimit}(iii)} with
$\sigma_0=\sigma$, then \textup{(U)} holds and the moments
$\omega_k(\prod_jZ_kA_k(f_j))$ converge for all $n$ and $f_j\in
C_c(\R^4)$.
\end{theorem}

\begin{proof}
(i) Let $k$ be so large that $e^{-m_0\sigma/a_k}<r$, with $m_0$ of
Theorem~\ref{thm:strongratio}, and let $\rho^{\omega'}_k(u,\sigma)\ge r$
with $\omega'\in\mathcal S(\beta'_W)$, $\beta'_W\ge\beta_-$. By
Lemma~\ref{lem:gibbsunique}, $\mathcal S(\beta_-)$ consists of the state of
Theorem~\ref{thm:blocks}, where $\rho_k(u,\sigma)\le e^{-m_0\sigma/a_k}<r$
by Theorem~\ref{thm:strongratio}. By
Proposition~\ref{prop:ratiovalues}(ii) on $I=[\beta_-,\beta'_W]$ the values
of the ratio on $\Gamma_I$ form an interval that contains $r$. The other
implication is clear. If the $\liminf$ is $c$ and $r<c$, then
$\rho^{\omega_k}_k\ge r$ for large $k$. In the box,
Proposition~\ref{prop:boxratio}(ii) replaces this argument.

(ii) For large $k$ every admissible state at $\beta_W\le0.348$ has
$\rho_k(u,\sigma)\le e^{-m_0\sigma/a_k}<r$, by Lemma~\ref{lem:gibbsunique}
and Theorem~\ref{thm:strongratio}. Part (a) is
Proposition~\ref{prop:ratioexact}(ii), the power bound applied once to the
pair $(\sigma,\sigma')$ and once to $(\sigma',\sigma)$, and (b) is
Proposition~\ref{prop:ratioexact}(iii). In (c) the first bound is
Proposition~\ref{prop:ratioexact}(iv) with $c=r$, and the second follows from
$r=\int e^{-\sigma E}d\mu_{k,u}\ge e^{-\sigma\lambda}\mu_{k,u}([0,\lambda])$.
For (d), $\Psi_{k,u}$ is a unit vector in $\Omega_k^\perp$, so
$r=\ip{\Psi_{k,u}}{\mathbb T_k^{\sigma/a_k}\Psi_{k,u}}\le
e^{-m_k\sigma/a_k}$.

(iii) Lemma~\ref{lem:gibbsunique} under the hypothesis of
Theorem~\ref{thm:onescale} identifies $\omega_k$, and
Proposition~\ref{prop:cubecompatible}(i) with $c=r$ gives the bounds on
$\alpha$ and $m_*$. The sequence $\rho_k(0,\sigma)=r$ converges, so
Proposition~\ref{prop:uniquelimit}(iii) gives (U), and
Proposition~\ref{prop:uniquelimit}(i) the convergence of the moments.
\end{proof}

The same holds for $\SU(N)$ with $\beta_-$ in the range of
Theorem~\ref{thm:groups} and $m_0=m_G(\beta_-/N^2)$, provided the state of
that theorem is the only admissible state at $\beta_-$; in (ii) the bound
$\beta_k>0.348$ is then replaced by the exclusion of the couplings at which
the admissible state is that of Theorem~\ref{thm:groups}. Part (d) is the
precise sense in which the tuning has to leave every region of couplings
with a lattice gap bounded below: the lattice gap at $\beta_k$ is at most
$a_k\sigma^{-1}\log(1/r)$.

\emph{Circularity with (D).} The ratio is defined for every admissible state
without (D), and (D) is a property of the specification at one coupling, so
the definition of the ratio tuning does not use (D), and (D) can be posed
along it, as in Theorem~\ref{thm:ratiotuning}(iii). The next statement shows
that this does not reduce the joint input.

\begin{proposition}\label{prop:ratiodregion}
Fix $k$ and a compact interval $I=[\beta_-,B]$ such that, at every
$\beta_W\in I$, $D(n,\alpha)$ holds with $na_k\le\ell$ ($n$ may depend on
$\beta_W$) and $C_k(0)>0$ for the state of Theorem~\textup{\ref{thm:onescale}}.
Then $\mathcal S(\beta_W)$ is that state for $\beta_W\in I$, the function
$\beta_W\mapsto\rho_k(u,\sigma)$ is continuous on $I$ and bounded by
$\alpha^{\sigma/(2\ell)}$, and for $r>\rho_k(u,\sigma)|_{\beta_-}$ the value
$r$ is attained on $I$ if and only if $\max_I\rho_k(u,\sigma)\ge r$.
Consequently, given such intervals $I_k$ for all large $k$, with
$\rho_k(u,\sigma)<r$ at $\beta_-$ (for $\SU(2)$ this holds for large $k$ when
$\beta_-\le0.348$), a ratio tuning at level $r$ with $\beta_k\in I_k$ exists
if and only if $(\mathrm N_u)$ holds
with $\rho_k(u,\sigma)\ge r$ along some sequence $\beta_k\in I_k$, and then
$r\le\alpha^{\sigma/(2\ell)}$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:gibbsunique} under Theorem~\ref{thm:onescale} gives
uniqueness, Proposition~\ref{prop:ratiovalues}(iii) continuity,
Proposition~\ref{prop:cubecompatible}(i) the bound, and the intermediate value
theorem the rest.
\end{proof}

So the ratio tuning moves no difficulty: (D) at the couplings where the ratio
equals $r$ is the same requirement as (D) and $(\mathrm N_u)$ at common
couplings, with the compatibility $\alpha\ge r^{2\ell/\sigma}$ of
Proposition~\ref{prop:cubecompatible}. What it adds is that the
normalisation in Proposition~\ref{prop:uniquelimit}(iii) is built into the
choice of the couplings, and that the couplings are defined by a quantity
of the theory, not by perturbation theory.

\emph{Location of the couplings.} For $B\ge\beta_-$ let $R_k(B)$ be the
supremum of $\rho^\omega_k(u,\sigma)$ over $\omega\in\mathcal S(\beta_W)$
and $\beta_W\in[\beta_-,B]$. The rescaling below uses
$f_0^{(2)}=f_0(\cdot/2)$, which is supported in $\{t>0\}$, and the
coefficient $b=\frac{11N^2}{12\pi^2}$ of Proposition~\ref{prop:scalelosses},
with $h=b\log2$.

\begin{proposition}\label{prop:ratiolocation}
Assume the hypotheses of Theorem~\textup{\ref{thm:ratiotuning}}.

\textup{(i)} If for every $B$, $R_k(B)<r$ for all large $k$, then every
ratio tuning at level $r$ has $\beta_k\to\infty$. If $R_k(B)\ge r$ for
infinitely many $k$ and a ratio tuning at level $r$ exists, then one exists
with $\beta_k\le B$ for infinitely many $k$. If for every $B$ there is
$m(B)>0$ such that the transfer matrix of every $\omega\in\mathcal
S(\beta_W)$, $\beta_W\le B$, has norm at most $e^{-m(B)}$ on
$\Omega^\perp$, then $R_k(B)\le e^{-m(B)\sigma/a_k}$ and every ratio tuning
has $\beta_k\to\infty$.

\textup{(ii)} For every state $\omega$ as in
Appendix~\textup{\ref{app:transfer}} and every $k$,
\begin{equation}\label{eq:rescale}
\rho^\omega_{k+1}(u,\sigma;\tau,f_0)=\rho^\omega_k(2u,2\sigma;4\tau,
f_0^{(2)}) .
\end{equation}
So $\beta_{k+1}$ of a ratio tuning for $(u,\sigma,\tau,f_0)$ solves at level
$k$ the equation for $(2u,2\sigma,4\tau,f_0^{(2)})$, and with
$\Delta_k=\beta_{k+1}-\beta_k$ and $D_k=\beta_k-b\log(1/a_k)$,
\[
D_K-D_{k_0}=\sum_{j=k_0}^{K-1}(\Delta_j-h) .
\]

\textup{(iii)} If $\beta_j>0$ and $\Delta_j\ge h+c/\beta_{j+1}$ for $j\ge
k_0$, with $c>0$, then $D_K$ is nondecreasing for $K\ge k_0$ and
$D_K\to\infty$. If $\sum_j|\Delta_j-h|<\infty$, then $D_K$ converges.

\textup{(iv)} Suppose that $\rho^\omega_k(u,\sigma)\le\rho^{\omega'}_k
(u,\sigma)$ whenever $\omega\in\mathcal S(\beta_W)$,
$\omega'\in\mathcal S(\beta'_W)$, $\beta_W<\beta'_W$ and $k$ is large, and
that for every $r'\in(0,1)$ there is a ratio tuning at level $r'$ with
$\Delta_j\ge h+c(r')/\beta_{j+1}$, $c(r')>0$. Then $(\mathrm N_u)$ fails
along every sequence of admissible states at couplings $\beta_k\le
b\log(1/a_k)+M$.
\end{proposition}

\begin{proof}
(i) In the first case, for every $B$ the couplings $\beta_k$ exceed $B$ for
large $k$. In the second, the intermediate value theorem of
Proposition~\ref{prop:ratiovalues}(ii) on $[\beta_-,B]$ gives solutions
$\beta_k\le B$ at those $k$, which replace the given terms. In the third,
$\rho^\omega_k(u,\sigma)=\ip{\Psi_{k,u}}{\mathbb
T^{\sigma/a_k}\Psi_{k,u}}\le e^{-m(B)\sigma/a_k}$, and the first case
applies.

(ii) Since $a_k=2a_{k+1}$, $\tau/a_{k+1}^2=4\tau/a_k^2$ and
$a_k^4f_0^{(2)}(a_kx)=2^4a_{k+1}^4f_0(a_{k+1}x)$, the packet of
$(4\tau,f_0^{(2)})$ at level $k$ is $2^4$ times that of $(\tau,f_0)$ at
level $k+1$, and a time $t$ at level $k+1$ is $t/a_{k+1}=2t/a_k$ lattice
steps. Hence $C^\omega_k(2t;4\tau,f_0^{(2)})=2^8C^\omega_{k+1}(t;\tau,f_0)$,
which gives~\eqref{eq:rescale}. The identity for $D_K$ follows from
$b\log(1/a_{j+1})-b\log(1/a_j)=h$.

(iii) The terms of the sum are positive. If $D_K\le M'$ for all $K$, then
$0<\beta_{j+1}\le b\log(1/a_{j+1})+M'$, which grows linearly in $j$, and
$\sum_jc/\beta_{j+1}=\infty$, a contradiction; a nondecreasing sequence that
is not bounded above tends to $\infty$. The second statement is clear.

(iv) If $(\mathrm N_u)$ holds along admissible states at couplings
$\beta_k$, choose $r'$ with $\rho^{\omega_k}_k(u,\sigma)\ge2r'$ for large
$k$, and let $(\beta'_k,\omega'_k)$ be a ratio
tuning at level $r'$ as assumed. If $\beta_k<\beta'_k$, monotonicity would
give $2r'\le r'$; hence $\beta_k\ge\beta'_k$ and
$\beta_k-b\log(1/a_k)\ge D'_k\to\infty$ by (iii).
\end{proof}

By~\eqref{eq:rescale}, $\Delta_k$ is the change of coupling that compensates,
at a fixed lattice level, a doubling of all physical scales of the
renormalisation condition: a step-scaling function of the ratio. Neither the
monotonicity in (iv) nor any bound on $\Delta_k$ is proved here.

\begin{remark}\label{rem:twoloop}
Perturbation theory to two loops~\cite{GW73,Pol73,Cas74,Jon74} gives, with
$b_0=\frac{11N}{48\pi^2}$, $b_1=\frac{34N^2}{3(16\pi^2)^2}$ and
$L=\log\frac1{a\Lambda}$,
\[
g(a)^{-2}=2b_0L+\frac{b_1}{b_0}\log L+O(1) ,
\]
so the coupling of fixed physics is $\beta_W=bL+\gamma\log L+O(1)$ with
$b=4Nb_0$ and $\gamma=\frac{b_1}{2b_0^2}\,b=\frac{51}{121}\,b$, the ratio
$\frac{51}{121}$ being the same for every $N$. Along $a_k=2^{-k}a_0$ its
increments are $\Delta_j=h+\gamma h/\beta_{j+1}+O(\log\beta_j/\beta_j^2)$,
which is the hypothesis of Proposition~\ref{prop:ratiolocation}(iii) for every
$c<\gamma h$. For $\SU(2)$, $b=11/(3\pi^2)$ and $h=b\log2$, and $9.8696<\pi^2<9.8697$,
$0.69314<\log2<0.69315$ give $b\in[0.37150,0.37152]$,
$h\in[0.25750,0.25752]$, $\gamma\in[0.15658,0.15659]$ and
$\gamma h\in[0.04032,0.04033]$. By the same expansion, along a tuning with
$\beta_k=b\log(1/a_k)+M$ the invariant scale is $\Lambda\propto
(\log(1/a_k))^{\gamma/b}$, so masses grow like
$(\log(1/a_k))^{51/121}$ and the limit is trivial. This is the perturbative
prediction, not a result: it says that the tuning to fixed physics differs
from the one-loop tuning of Proposition~\ref{prop:scalelosses} by
$\gamma\log\log(1/a_k)$, as the footnote in
Sec.~\ref{sec:limits} records, and that a tuning with bounded $M$ is,
by this prediction, a tuning to a trivial limit.
\end{remark}

The estimates of Proposition~\ref{prop:scalelosses} do not use the one-loop
form of the tuning, only the size of its increments.

\begin{corollary}\label{cor:scalelossesgeneral}
Let $(\beta_k)$ be couplings with $\beta_{k+1}-\beta_k\in[h_-,h_+]$ for
$k\ge k_0$, where $0<h_-\le h_+$, let $\sigma=a_i$ with $i\ge k_0$ and
$\beta_i>0$, and for $k\ge i$ put $J_k=k-i$ and $\beta^{(j)}_k=\beta_{k-j}$,
the coupling at the scale $2^ja_k$. Let $c_{k,j}\in[0,\frac12]$.

\textup{(i)} If $c_{k,j}\ge c/\beta^{(j)}_k$ for $0\le j\le J_k$, with
$c>0$, then
\[
\prod_{j=0}^{J_k}(1-c_{k,j})\le\Bigl(\frac{\beta_i}{\beta_i+h_+(J_k+1)}
\Bigr)^{c/h_+}\to0 .
\]

\textup{(ii)} If $c_{k,j}\le c/(\beta^{(j)}_k)^2$ for $0\le j\le J_k$,
then for every $k\ge i$
\[
\prod_{j=0}^{J_k}(1-c_{k,j})\ge\exp\Bigl(-2c\Bigl(\frac1{\beta_i^2}+
\frac1{h_-\beta_i}\Bigr)\Bigr).
\]
\end{corollary}

\begin{proof}
With $l=J_k-j$, $\beta_i+h_-l\le\beta^{(j)}_k\le\beta_i+h_+l$. The proofs of
Proposition~\ref{prop:scalelosses}(ii) and~(iii) apply with $\beta_i$ in
place of $\beta^\pm_\sigma$ and $h_\pm$ in place of $h$.
\end{proof}

The two-loop tuning of Remark~\ref{rem:twoloop} has increments in
$[h,h+\gamma h/\beta_{k_0}]$, so the conclusion drawn from
Proposition~\ref{prop:scalelosses}, that a scale-by-scale comparison has to
be exact to first order in the running coupling, holds for it as well, and
for a ratio tuning whose increments are bounded above and below.

\emph{Large couplings.} Concentration on flat configurations does not
determine the ratio. Let $\delta_1$ be the evaluation at the configuration
with every link equal to $1$, a character of $\mathcal A$.

\begin{proposition}\label{prop:largeb}
Let $\omega_n$ be states on $\mathcal A$, invariant under translations and
the hypercubic group, with $\varepsilon_{\omega_n}\to0$. Then
$\omega_n\to\delta_1$ weak-$*$, and $C^{\omega_n}_k(t)\to0$ for every $k$
and $t$. For $\SU(2)$ this applies to limit points of the torus measures at
couplings $\beta_n\to\infty$, which lie in $\mathcal S(\beta_n)$.
\end{proposition}

\begin{proof}
Let $O$ be a continuous gauge-invariant function of the links of a box $B$,
and $\eta>0$. There is $\delta>0$ such that $|O(U)-O(1)|<\eta$ whenever
$s_p(U)<\delta$ for all $p\in P(B)$. Otherwise, by compactness,
some $U$ with $U_p=1$ for all $p\in P(B)$ would have
$|O(U)-O(1)|\ge\eta$; but a flat configuration of a box is a gauge transform
of the trivial one (in the axial gauge, which sets the links of a maximal
tree to $1$, the plaquettes determine the remaining links inductively over
the coordinates), and $O$ is gauge invariant. Hence, pointwise,
\[
|O-O(1)|\le\eta+\frac{2\|O\|_\infty}\delta\sum_{p\in P(B)}s_p ,
\]
and $|\omega_n(O)-O(1)|\le\eta+2\|O\|_\infty|P(B)|\varepsilon_{\omega_n}/
\delta$. This gives $\omega_n(O)\to O(1)$ for local $O$, and for all of
$\mathcal A$ by density. In~\eqref{eq:Comega}, $\delta_1$ is multiplicative
and fixed by $\vartheta$ and $\tau$, so $C^{\omega_n}_k(t)\to|\tilde
A_k(1)|^2-|\tilde A_k(1)|^2=0$. For $\SU(2)$,
Proposition~\ref{prop:energybeta} gives $\varepsilon\le(K_1+K_3/
\beta_n)/\beta_n$ for the limit points, and Lemma~\ref{lem:admissible}(iii)
places them in $\mathcal S(\beta_n)$.
\end{proof}

At fixed $k$ both $C_k(2u)$ and $C_k(2u+\sigma)$ therefore tend to zero as
$\beta_W\to\infty$ along these states, and the ratio is a quotient of two
vanishing quantities, on which concentration gives no information. In
particular (P$_k$) holds at no uniform level: $\inf C_k(0)$ over these states
is zero.

\emph{Centre-odd packets in a fixed box.} In the box, the question left open
after Proposition~\ref{prop:boxratio} has an answer for packets that change
sign under the centre of $\SU(2)$. For these packets the ratio tends to $1$
as $\beta_W\to\infty$ at every fixed $k$. Ratio tunings exist at every
level, and $(\mathrm N_u)$ holds along every sequence with
$a_k^2\beta_k/\log(1/a_k)\to\infty$. The limits are degenerate, and the
mechanism has no counterpart in infinite volume.

Let $G=\SU(2)$, fix $L\ge3$, and take the box $\Z\times(\Z/L\Z)^3$ of
Proposition~\ref{prop:flowpositive} with $L_k=L$ for all $k$. Let $E$ be the
set of $3L^3$ spatial links of a slice and $dU$ the Haar probability measure
on $G^E$. For $V\in G$ put $s(V)=1-\frac12\Tr V$, so that
$|V-I|^2=4s(V)$. Write $s_p=s(U_p)$ and
\[
e_s(U)=\sum_ps_p(U),\qquad e_t(U,U')=\sum_{e\in E}s(U_eU_e'^{-1}),
\]
where the first sum runs over the $3L^3$ plaquettes of the slice. With
$b=\beta_W$, the transfer matrix $\mathbb T_b=MKM$ of the proof of
Proposition~\ref{prop:flowpositive} is the integral operator with the
continuous positive kernel
\[
t_b(U,U')=\exp\Bigl(b\bigl(6L^3-\tfrac12e_s(U)-e_t(U,U')-\tfrac12e_s(U')
\bigr)\Bigr).
\]
Here $M$ contributes half of the weight $b(1-s_p)$ of every plaquette of the
two slices, and $K$ contributes the weight $b(1-s(U_eU_e'^{-1}))$ of the
time-like plaquette above $e$ in the temporal gauge. The kernel, the largest
eigenvalue $\lambda_0=\lambda_0(b)$, the eigenvector $\psi_0>0$ and
$A=\mathbb T_b/\lambda_0$ do not depend on $k$. Put $\omega(F)=\ip{\psi_0}
{F\psi_0}$ for functions $F$ of the slice and
\[
\begin{split}
\varepsilon_s(b)&=\omega(s_p),\\
\varepsilon_t(b)&=\frac1{\lambda_0}\iint s(U_eU_e'^{-1})\,\psi_0(U)
t_b(U,U')\psi_0(U')\,dU\,dU' .
\end{split}
\]
These are the energies of a spatial and of a time-like plaquette in the
state of the box. The function $\psi_0(U)t_b(U,U')\psi_0(U')/\lambda_0$ is a
probability density on $G^E\times G^E$.

The following maps act on $G^E$: the translations of the slice, the
permutations of the three axes, and, for $\mu=1,2,3$, the map $\zeta_\mu$
that multiplies by $-I$ the links $(x,\mu)$ with $x_\mu=L-1$. Each of them
preserves the Haar measure, commutes with the gauge transformations, and
leaves $t_b$ invariant. For $\zeta_\mu$ this holds because a plaquette
contains either none or two of the links it changes, $-I$ is central, and
$U_eU_e'^{-1}$ is unchanged. Hence $\psi_0$ composed with any of these maps
is again a positive normalised eigenvector for $\lambda_0$, and so it equals
$\psi_0$. The translations and permutations act transitively on the
plaquettes and on the links, and $s(V^{-1})=s(gVg^{-1})=s(V)$, so
$\varepsilon_s$ and $\varepsilon_t$ do not depend on $p$ and $e$.

\begin{lemma}\label{lem:boxenergy}
For $b\ge1$,
\[
\varepsilon_s(b)+\varepsilon_t(b)\le\varepsilon(b):=\frac{3(\log b+5)}{2b}.
\]
The function $\varepsilon$ decreases on $[1,\infty)$, and for $0<\epsilon'
\le3$ the inequality $\varepsilon(b)\le\epsilon'$ holds for every
$b\ge B(\epsilon')$, where $B(\epsilon')=(3/\epsilon')(\log(3/\epsilon')+4)$.
\end{lemma}

\begin{proof}
\emph{The eigenvalue.} The operator $\mathbb T_b$ on $L^2(G^E)$ is positive
and compact, and its kernel is continuous and positive. By Jentzsch's
theorem its largest eigenvalue is simple, with a positive eigenfunction. The
gauge transformations commute with $\mathbb T_b$ and preserve positivity, so
that eigenfunction is gauge invariant. Hence it is $\psi_0$, and $\lambda_0$
is also the largest eigenvalue on $L^2(G^E)$. In particular $\int t_b(U,U')
\psi_0(U')\,dU'=\lambda_0\psi_0(U)$ for every $U$, and $\lambda_0=\sup_f
\ip f{\mathbb T_bf}/\|f\|^2$ over $f\in L^2(G^E)$.

\emph{Convexity.} Since $\ip1{\psi_0}>0$, we have $\lambda_0^n\ip1{\psi_0}^2
\le\ip1{\mathbb T_b^n1}\le\lambda_0^n$. Hence $\log\lambda_0=\lim_n
n^{-1}\log\ip1{\mathbb T_b^n1}$. Here $\ip1{\mathbb T_b^n1}$ is the integral
over $(G^E)^{n+1}$ of $\prod_{i<n}t_b(U_i,U_{i+1})$, which is the exponential
of $b$ times a function of the configuration. By H\"older's inequality its
logarithm is convex in $b\in\R$. So $\log\lambda_0$ is convex on
$[0,\infty)$.

\emph{Derivative.} The kernel is smooth in $b$, uniformly on the compact set
$G^E\times G^E$, so $\mathbb T_b$ is differentiable in the Hilbert--Schmidt
norm. Its derivative has the kernel $(6L^3-\frac12e_s(U)-e_t(U,U')-\frac12
e_s(U'))t_b(U,U')$. By the proof of Proposition~\ref{prop:boxratio}, the
eigenvector $\psi_0$ is real-analytic in $b$. Differentiating
$\lambda_0=\ip{\psi_0}{\mathbb T_b\psi_0}$ and using $\|\psi_0\|=1$ gives
$\lambda_0'=\ip{\psi_0}{\mathbb T_b'\psi_0}$. The eigenvector equation then
gives
\[
\begin{split}
(\log\lambda_0)'&=6L^3-\omega(e_s)-\frac1{\lambda_0}\iint e_t\,\psi_0t_b\psi_0
\\&=6L^3-3L^3(\varepsilon_s+\varepsilon_t) .
\end{split}
\]

\emph{Concavity.} The function $F(b)=6L^3b-\log\lambda_0(b)$ is concave, and
$F(0)=0$, since $t_0=1$ makes $\mathbb T_0$ the projection onto the
constants. It also satisfies $F'=3L^3(\varepsilon_s+\varepsilon_t)$.
Concavity gives $F(0)\le F(b)-bF'(b)$, that is,
\[
\varepsilon_s+\varepsilon_t\le\frac{F(b)}{3L^3b} .
\]

\emph{Upper bound on $F$.} Let $\theta(V)\in[0,\pi]$ be the angle of
$V\in\SU(2)$. It is a bi-invariant distance from $I$, so $\theta(VW)\le
\theta(V)+\theta(W)$, and $s(V)=1-\cos\theta(V)\le\frac12\theta(V)^2$. Let
$0<r\le\pi/2$ and $B_r=\{U:\theta(U_e)\le r\ \forall e\in E\}$. On
$B_r\times B_r$ every spatial plaquette has $\theta(U_p)\le4r$ and every
$U_eU_e'^{-1}$ has angle at most $2r$, so $\frac12e_s(U)+e_t(U,U')+\frac12
e_s(U')\le3L^3\cdot8r^2+3L^3\cdot2r^2=30L^3r^2$. The Haar measure of
$\{\theta\le r\}$ is $\frac2\pi\int_0^r\sin^2\theta\,d\theta\ge
8r^3/(3\pi^3)$, by $\sin\theta\ge2\theta/\pi$. Testing with the indicator
$f$ of $B_r$, whose squared norm is $|B_r|$, gives
\[
\lambda_0\ge\frac{\ip f{\mathbb T_bf}}{|B_r|}\ge|B_r|\,e^{b(6L^3-30L^3r^2)},
\qquad |B_r|\ge\Bigl(\frac{8r^3}{3\pi^3}\Bigr)^{3L^3}.
\]
With $r^2=3/(20b)\le\frac3{20}$ this gives
\[
\begin{split}
F(b)&\le30L^3br^2+3L^3\log\frac{3\pi^3}{8r^3}\\
&=\frac92L^3\Bigl(\log b+1+\log\frac{20}3+\frac23\log\frac{3\pi^3}8\Bigr).
\end{split}
\]
The constant in parentheses beside $\log b$ is less than $5$. Indeed
$e^2>2.718^2>7.38$, so $\log\frac{20}3<\log7<2$. Also $\pi<3.15$ gives
$\pi^3<31.3<32$ and $\frac{3\pi^3}8<12$, while $e^5>2.718^5>148>144=12^2$
gives $\frac23\log12<\frac53$. So the constant is less than
$1+2+\frac53<5$, and $\varepsilon_s+\varepsilon_t\le\frac3{2b}(\log
b+5)$.

\emph{The coupling.} The derivative of $(\log b+5)/b$ is $(-4-\log b)/b^2<0$.
Let $x=3/\epsilon'\ge1$ and $b\ge x(\log x+4)\ge1$. Since $\log y\le y-1$,
\[
\begin{split}
\log b+5&\le\log x+\log(\log x+4)+5\\
&\le2\log x+8=\frac2x\,x(\log x+4) .
\end{split}
\]
So $(\log b+5)/b\le2/x$ at $b=x(\log x+4)$, hence for all larger $b$, and
then $\varepsilon(b)\le3/x=\epsilon'$.
\end{proof}

For a site $x$ of the slice and $\mu\in\{1,2,3\}$, let $W_\mu(x)=
U_{(x,\mu)}U_{(x+\hat\mu,\mu)}\cdots U_{(x+(L-1)\hat\mu,\mu)}$ be the holonomy
of the straight loop of $L$ links through $x$ in direction $\mu$. Put
\begin{equation}\label{eq:centreoddPhi}
\Phi=\Tr W_1(0)+\Tr\bigl(W_1(0)W_2(0)\bigr) ,
\end{equation}
a real, continuous, gauge-invariant function of $2L$ spatial links of the
slice. The second term is the trace of the holonomy of the closed path that
goes once around direction $1$ and then once around direction $2$. The loop
$W_1(x)$ contains exactly one link changed by $\zeta_1$ and none changed by
$\zeta_2$, and $W_2(x)$ contains one link changed by $\zeta_2$. So
$\Phi_x\circ\zeta_1=-\Phi_x$ for every translate $\Phi_x$, while
$\zeta_2$ changes the sign of the second term only. The packets of $\Phi$ are
therefore odd under the centre transformation $\zeta_1$. In infinite volume
no nonzero element of $\mathcal A$ is odd under the corresponding map (Remark~\ref{rem:centreodd}).

\begin{lemma}\label{lem:loops}
\textup{(a)} For $V,W\in\SU(2)$ put $x=\Tr V$, $y=\Tr W$, $z=\Tr VW$ and
$q=2-\Tr(VWV^{-1}W^{-1})\in[0,4]$. Then
\[
x^2+y^2+z^2-xyz=4-q,\qquad x^2+y^2+z^2\ge3-\tfrac34q .
\]
The identity is the trace identity of Fricke for $\mathrm{SL}(2)$, which
expresses the trace of a commutator through $\Tr V$, $\Tr W$ and $\Tr VW$.

\textup{(b)} For unitary $g_1,\dots,g_n$, $|g_1\cdots g_n-I|\le\sum_i|g_i-I|$.
For $U_i,V_i\in\SU(2)$, $|\Tr(U_1\cdots U_m)-\Tr(V_1\cdots V_m)|\le\sqrt2
\sum_i|U_i-V_i|$.

\textup{(c)} Let $\gamma$ be a closed path of links of the slice, $\gamma'$
its translate by $\pm\hat\mu$, and $h_\gamma$, $h_{\gamma'}$ their
holonomies. Each link of $\gamma$ not parallel to $\mu$ spans, with its
translate, a plaquette. Let $R(\gamma,\mu)$ be the list of these
plaquettes, one entry for each such link. Then
\[
|\Tr h_\gamma-\Tr h_{\gamma'}|\le\sqrt2\sum_{p\in R(\gamma,\mu)}|U_p-I| .
\]

\textup{(d)} Let $P_{12}$ be the set of $L^2$ plaquettes of the plane
$x_3=0$ in the directions $1,2$. Then
\[
|W_2(0)W_1(0)W_2(0)^{-1}W_1(0)^{-1}-I|\le\sum_{p\in P_{12}}|U_p-I| .
\]
\end{lemma}

\begin{proof}
(a) By the Cayley--Hamilton theorem, $V^{-1}=x-V$, $W^{-1}=y-W$, $W^2=yW-I$,
$V^2=xV-I$ and $(VW)^2=zVW-I$. So $\Tr(VW^2)=yz-x$, $\Tr(VWV)=\Tr(V^2W)=xz-y$
and $\Tr((VW)^2)=z^2-2$. Hence
\[
\begin{split}
\Tr(VWV^{-1}W^{-1})&=\Tr\bigl(VW(x-V)(y-W)\bigr)\\
&=xyz-x(yz-x)-y(xz-y)+z^2-2,
\end{split}
\]
which is the identity. Put $S=x^2+y^2+z^2$. If $S\ge3$, the inequality holds
because $q\ge0$. If $S<3$, then $|xyz|\le(S/3)^{3/2}\le S/3$ by the
inequality of the arithmetic and geometric means for $x^2,y^2,z^2$. So
$4-q\le S+S/3$, and $S\ge3-\frac34q$.

(b) Write $g_1\cdots g_n-I=\sum_ig_1\cdots g_{i-1}(g_i-I)$, and use
$|gM|=|M|$ for unitary $g$. Similarly, $U_1\cdots U_m-V_1\cdots V_m=\sum_i
U_1\cdots U_{i-1}(U_i-V_i)V_{i+1}\cdots V_m$. Finally, $|\Tr M|\le\sqrt2|M|$
for $2\times2$ matrices, by the Cauchy--Schwarz inequality.

(c) Let $\gamma$ visit $x_0,x_1,\dots,x_m=x_0$, and let $U_{x_i\to x_{i+1}}$
be the link variable of its $i$-th step, inverted when the step runs against
the orientation of the link. Let $x_i'=x_i\pm\hat\mu$, let $c_i$ be the link
variable of the step from $x_i$ to $x_i'$, and let $V_i=U_{x_0\to x_1}\cdots
U_{x_{i-1}\to x_i}$, with $V_m=h_\gamma$. Put
\[
D_i=V_i\,c_i\,\bigl(U_{x_0'\to x_1'}\cdots U_{x_{i-1}'\to x_i'}\bigr)^{-1}
c_0^{-1},
\]
so that $D_0=I$. A direct computation gives
$D_{i+1}=V_iP_iV_i^{-1}D_i$, with
$P_i=U_{x_i\to x_{i+1}}c_{i+1}U_{x_i'\to x_{i+1}'}^{-1}c_i^{-1}$. If the
$i$-th step is not parallel to $\mu$, then $P_i$ is the holonomy of the
plaquette spanned by that step and its translate. If it is parallel to $\mu$,
then $P_i=I$: for a step $+\hat\mu$ the two step variables are $c_i$ and
$c_{i+1}$, and for a step $-\hat\mu$ they are $c_{i+1}^{-1}$ and $c_i^{-1}$,
in the case of the translate by $+\hat\mu$, and symmetrically for
$-\hat\mu$. Since $c_m=c_0$, $D_m=h_\gamma c_0h_{\gamma'}^{-1}
c_0^{-1}$, where $h_{\gamma'}$ is based at $x_0'$. So $\Tr h_{\gamma'}=
\Tr(D_m^{-1}h_\gamma)$, and
\[
\begin{split}
|\Tr h_\gamma-\Tr h_{\gamma'}|&=|\Tr((D_m^{-1}-I)h_\gamma)|\le\sqrt2\,
|D_m-I|\\&\le\sqrt2\sum_{p\in R(\gamma,\mu)}|U_p-I| ,
\end{split}
\]
by (b) and $|gU_pg^{-1}-I|=|U_p-I|$.

(d) Let $y_j=(j,0,0)$, let $\gamma_j$ be the loop in direction $2$ through
$y_j$, with holonomy $W_2(y_j)$, and let $c_j=U_{(y_j,1)}$. The proof of (c),
for $\gamma_j$ and $\mu=1$, gives $W_2(y_j)c_j=D^{(j)}c_jW_2(y_{j+1})$. Here
$D^{(j)}$ is a product of conjugates of the holonomies of the $L$
plaquettes between the columns $j$ and $j+1$. Let $H_j=c_0\cdots c_{j-1}$,
so that $H_L=W_1(0)$. By induction on $j$, $W_2(0)H_j=E_jH_jW_2(y_j)$ with
$E_0=I$ and $E_{j+1}=E_jH_jD^{(j)}H_j^{-1}$. For $j=L$, periodicity gives
$W_2(y_L)=W_2(0)$, so $E_L=W_2(0)W_1(0)W_2(0)^{-1}W_1(0)^{-1}$. This is a
product of conjugates of the holonomies of the $L^2$ plaquettes of
$P_{12}$, and (b) gives the bound.
\end{proof}

The spatial flow $\Phi_s$ of the box is the gradient flow, on $G^E$ with
the product of the bi-invariant metric of Proposition~\ref{prop:spatialflow}, of
$\sum_p(2-\Tr U_p)=2e_s$. Let $c_G$ be a constant with $|V-W|\le c_G\,
\delta(V,W)$ for the geodesic distance $\delta$ of that metric. For the
metric $\ReTr(X^*Y)$, $c_G=1$, because $\delta(V,W)$ is the length of a curve
in $M_2(\C)$ with the Frobenius norm. For a packet $f_0=g\otimes h$ with
$g$ supported in $[t_0,t_1]$, let $n_1=\lfloor t_1/a_k\rfloor$ and
$p(z)=\sum_{n\ge1}g(a_kn)z^n$, as in the proof of
Proposition~\ref{prop:flowpositive}.

\begin{theorem}\label{thm:centreodd}
In this box, let $\Phi$ be given by~\eqref{eq:centreoddPhi} and let $\tau>0$.
Let $f_0=g\otimes h$ with $g\ge0$ supported in $[t_0,t_1]\subset(0,\infty)$,
and with $h\ge0$ and $h(0)>0$. Let $k$ be such that $g(a_kn)>0$ for some
integer $n\ge1$.

\textup{(i)} $C_k(0)>0$ for every $\beta_W>0$.

\textup{(ii)} Let $\kappa>0$, $\eta\in(0,1)$ and dyadic $u\ge0$ with
$u/a_k\in\Z$, and put
\[
\begin{split}
\epsilon_k(\kappa,\eta)&=\min\Bigl(\frac1{1600L^4},\frac{\kappa a_k}{36L^2},
\frac{\eta^2a_k^2}{72c_G^2L^4\tau}\Bigr),\\
v&=\frac{1-(t_1+u)\kappa-\eta}{1+\eta} .
\end{split}
\]
If $\beta_W\ge1$ and $\varepsilon(\beta_W)\le\epsilon_k(\kappa,\eta)$, which
holds for every $\beta_W\ge B(\epsilon_k(\kappa,\eta))$, then for every
$\sigma\ge2a_k$ with $\sigma/a_k\in\Z$
\[
\rho_k(u,\sigma)\ge\Bigl(v-\sqrt{\kappa\sigma/2}\Bigr)_+^2 .
\]

\textup{(iii)} Let $e^{-m(\beta_W)}$ be the norm of $A$ on $\psi_0^\perp$. If
$\beta_W\ge1$ and $\varepsilon(\beta_W)\le1/(1600L^4)$, then
$1-e^{-m(\beta_W)}\le36L^2\varepsilon(\beta_W)$. In particular $m(\beta_W)\to0$
as $\beta_W\to\infty$.
\end{theorem}

\begin{proof}
Write $a=a_k$, $s=\tau/a^2$, $S_h=\sum_xh(ax)$ and $w_x=h(ax)/S_h$, the sum
running over the sites of the slice. The weights $w_x\ge0$ are well defined,
since $h\ge0$ and $S_h\ge h(0)>0$. Put $G_0=\sum_xw_x\Phi_x$, $\varphi=G_0
\psi_0$ and $\psi=(G_0\circ\Phi_s)\psi_0$. The flow commutes with $\zeta_1$,
because the slice action is invariant under it and its gradient is
equivariant. Hence $F=S_hG_0\circ\Phi_s$ is odd under $\zeta_1$, and
$\omega(F)=0$. By the proof of Proposition~\ref{prop:flowpositive},
$\Psi_{A_k}=a^4S_hp(A)\psi$. With $R=A^{u/a}p(A)$, therefore,
$\Psi_{k,u}=R\psi/\|R\psi\|$.

(i) The configuration $1$ with every link equal to $I$ minimises the slice
action, so $\Phi_s(1)=1$ and $F(1)=S_hG_0(1)=4S_h>0$. Since $F$ is continuous and
$\psi_0>0$, $F\psi_0\ne0$. The operator $p(A)$ is injective by the proof of
Proposition~\ref{prop:flowpositive}. So $C_k(0)=a^8S_h^2\|p(A)\psi\|^2>0$.

\emph{Lipschitz constants.} By Lemma~\ref{lem:loops}(b), $\Tr W_1(x)$ has
the constant $\sqrt2$ on each of its $L$ links, and $\Tr(W_1(x)W_2(x))$ has
$\sqrt2$ on each of its $2L$ links. So $\Phi_x$ has constants $L_e\le2\sqrt2$,
with $\sum_eL_e=3\sqrt2L$. The same bounds hold for the convex combination
$G_0$. Hence $\Lambda(G_0)\le3\sqrt2L$ and $\sum_eL_e^2\le2\sqrt2\cdot3\sqrt2
L=12L$.

\emph{Norm.} Put $y_1=\Tr W_1(0)$ and $y_2=\Tr W_2(0)$, and let
$y_{12}=\Tr(W_1(0)W_2(0))$. Under $\zeta_2$ the product $y_1y_{12}$ is odd,
so $\omega(y_1y_{12})=0$. The exchange of the axes $1$ and $2$ maps $W_1(0)$
to $W_2(0)$, so $\omega(y_1^2)=\omega(y_2^2)$.
By Lemma~\ref{lem:loops}(a),
\[
\begin{split}
\|\Phi\psi_0\|^2&=\tfrac12\omega(y_1^2+y_2^2)+\omega(y_{12}^2)\\
&\ge\tfrac12\omega(y_1^2+y_2^2+y_{12}^2)\ge\tfrac32-\tfrac38\omega(q) .
\end{split}
\]
By Lemma~\ref{lem:loops}(d), with $q=\frac12|C-I|^2$ for the commutator $C$
there, which has the same trace as its inverse, we get $q\le\frac12L^2
\sum_{p\in P_{12}}|U_p-I|^2=2L^2\sum_{p\in P_{12}}s_p$. So $\omega(q)\le
2L^4\varepsilon_s$. Next, move the site $0$ to a site $x$ by at most $\lfloor L/2\rfloor$
steps $\pm\hat\mu$ in each direction. Steps in direction $1$ do not change
$\Tr W_1$, and the other steps cost $L$ plaquettes each in
Lemma~\ref{lem:loops}(c), at most $L^2$ in all. For the path of
$W_1W_2$ the steps cost $L$, $L$ and $2L$ plaquettes in the directions $1$,
$2$ and $3$, at most $2L^2$ in all. Since $\|\,|U_p-I|\,\psi_0\|=
(4\varepsilon_s)^{1/2}$,
\[
\|(\Phi_x-\Phi)\psi_0\|\le\sqrt2\cdot3L^2\cdot2\varepsilon_s^{1/2}=
6\sqrt2L^2\varepsilon_s^{1/2},
\]
and the same bound holds for $\|\varphi-\Phi\psi_0\|$. If $L^4\varepsilon_s
\le1/1600$, then $(\frac32-\frac3{6400})^{1/2}\ge1.22$, because
$1.22^2=1.4884$. Also $6\sqrt2/40<0.22$, so $\|\varphi\|\ge1$ and
$\|\Phi\psi_0\|\ge1$.

\emph{Energy.} For a real slice function $X$, the eigenvector equation and
the symmetry of $t_b$ give
\[
\begin{split}
&\ip{X\psi_0}{(1-A)X\psi_0}=\frac1{2\lambda_0}\iint\bigl(X(U)-X(U')\bigr)^2\\
&\qquad\qquad\times\psi_0(U)t_b(U,U')\psi_0(U')\,dU\,dU' .
\end{split}
\]
With $(\sum_eL_e|U_e-U_e'|)^2\le\Lambda\sum_eL_e|U_e-U_e'|^2$ and
$|U_e-U_e'|^2=4s(U_eU_e'^{-1})$, this is at most $2\Lambda(X)^2
\varepsilon_t\le36L^2\varepsilon_t$ for $X=G_0$ and for $X=\Phi$.

(iii) The vector $\Phi\psi_0$ is orthogonal to $\psi_0$, because $\Phi$ is
odd under $\zeta_1$, and $A$ preserves $\psi_0^\perp$. So the spectral
measure of $A$ at $\Phi\psi_0$ lives on $[0,e^{-m}]$. Hence $1-e^{-m}\le
\ip{\Phi\psi_0}{(1-A)\Phi\psi_0}/\|\Phi\psi_0\|^2\le36L^2\varepsilon_t$, by
the two previous steps and Lemma~\ref{lem:boxenergy}.

(ii) By Lemma~\ref{lem:boxenergy}, $\varepsilon_s$ and $\varepsilon_t$ are at
most $\epsilon_k(\kappa,\eta)$. Let $\nu$ be the spectral measure of $A$ at
$\varphi$, and $\kappa_\varphi a=\int(1-\lambda)\,d\nu/\|\varphi\|^2\le
36L^2\varepsilon_t\le\kappa a$; also $\kappa_\varphi a\le1$.

\emph{Flow.} The energy identity $\frac d{ds'}2e_s=-|\nabla2e_s|^2$ and the
Cauchy--Schwarz inequality bound the length of the path $s'\mapsto
\Phi_{s'}(U)$, $0\le s'\le s$, by $(2s\,e_s(U))^{1/2}$. By Minkowski's
inequality, the lengths $\ell_e$ of its components have $\sum_e\ell_e^2\le
2s\,e_s(U)$. Hence
\[
|G_0(\Phi_sU)-G_0(U)|\le c_G\sum_eL_e\ell_e\le c_G(12L)^{1/2}(2s\,e_s(U))
^{1/2},
\]
and $\|\psi-\varphi\|^2\le24c_G^2Ls\,\omega(e_s)=72c_G^2L^4s\varepsilon_s
\le\eta^2\le\eta^2\|\varphi\|^2$.

\emph{Overlap.} If $v\le0$ there is nothing to prove, so assume $v>0$. Then
$\theta=(t_1+u)\kappa<1-\eta$. Since $p$ has nonnegative coefficients
supported in $[1,n_1]$, we have $p(1)\lambda^{n_1}\le p(\lambda)\le p(1)$ on
$[0,1]$, and $\|R\|\le p(1)$. Jensen's inequality for $\lambda^{2j}$ with
$j=u/a+n_1$, and Bernoulli's inequality, give
\[
\begin{split}
\|R\varphi\|^2&\ge p(1)^2\int\lambda^{2j}d\nu\ge p(1)^2\|\varphi\|^2
(1-\kappa_\varphi a)^{2j},\\
\|R\varphi\|&\ge p(1)\|\varphi\|(1-\theta),
\end{split}
\]
since $ja\le u+t_1$. So $\varrho=\|R(\psi-\varphi)\|/\|R\varphi\|\le
\eta/(1-\theta)<1$. Let $\chi=R\varphi/\|R\varphi\|$. Then
\[
\begin{split}
|\ip\chi{\Psi_{k,u}}|&\ge\frac{\|R\varphi\|^2-\|R\varphi\|\,\|R(\psi-\varphi)
\|}{\|R\varphi\|(\|R\varphi\|+\|R(\psi-\varphi)\|)}\\
&=\frac{1-\varrho}{1+\varrho}\ge\frac{1-\theta-\eta}{1-\theta+\eta}\ge v .
\end{split}
\]
The function $\lambda^{2u/a}p(\lambda)^2$ is nondecreasing on $[0,1]$ and
$1-\lambda$ is nonincreasing. As in the proof of
Theorem~\ref{thm:softhard}, this gives $\int\lambda^{2u/a}p^2(1-\lambda)\,
d\nu\le\|R\varphi\|^2\kappa_\varphi a$, so $\ip\chi{(1-A)\chi}\le\kappa a$.
Lemma~\ref{lem:trial}(a) with $\mathbb T=A$ gives the bound. The last
statement of (ii) is Lemma~\ref{lem:boxenergy}, since
$\epsilon_k(\kappa,\eta)\le3$.
\end{proof}

Fig.~\ref{fig:centreodd} draws the box, the observable $\Phi$ and the energy bound.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_centreodd.png}
\caption{The box of Theorem~\ref{thm:centreodd}. (a)~The spatial torus
$(\Z/L\Z)^3$ as a cube with identified faces, the winding loops $W_1$ and
$W_2$ of~\eqref{eq:centreoddPhi}, and a plane $x_1=\text{const}$ across
which the centre transformation multiplies the links of direction $1$ by
$-1$; $\Tr W_1$ and $\Tr W_1W_2$ change sign. (b)~The energy bound
$\varepsilon(b)=3(\log b+5)/(2b)$ of Lemma~\ref{lem:boxenergy} against the
threshold $1/(1600L^4)$ of Theorem~\ref{thm:centreodd}(ii) at $L=3$.}
\label{fig:centreodd}
\end{figure*}

\begin{corollary}\label{cor:centreodd}
Under the hypotheses of Theorem~\textup{\ref{thm:centreodd}}, let $u\ge0$ and
$\sigma>0$ be dyadic, and let $\rho_k(\beta_W)=\rho_k(u,\sigma)$ at the
coupling $\beta_W$.

\textup{(i)} At every fixed large $k$, $\rho_k$ is real-analytic on
$(0,\infty)$, with $\rho_k(\beta_W)\to0$ as $\beta_W\to0$ and
$\rho_k(\beta_W)\to1$ as $\beta_W\to\infty$. For every $r\in(0,1)$ the set
$\{\beta_W>0:\rho_k(\beta_W)=r\}$ is nonempty and has no accumulation point
in $(0,\infty)$. So ratio tunings at every level $r\in(0,1)$ exist in this
box.

\textup{(ii)} For every $B>0$ there is $q_B<1$ such that, for every packet in
this box with $C_k(0)>0$, $\rho_k(\beta_W)\le q_B^{\sigma/a_k}$ for
$0<\beta_W\le B$ and all $k$. So every ratio tuning in this box has
$\beta_k\to\infty$.

\textup{(iii)} For $r\in(0,1)$ let $\beta_k(r)$ be the smallest solution of
$\rho_k(\beta_W)=r$. Then $\beta_k(r)\to\infty$, and $\beta_k(r)\le
C\,a_k^{-2}\log(1/a_k)$ for large $k$, with $C$ depending on $r$, $L$,
$\tau$, $t_1$, $u$, $\sigma$ and $c_G$.

\textup{(iv)} Let $\beta_k$ be couplings with $a_k^2\beta_k/\log(1/a_k)\to
\infty$. Then $\rho_k(u,\sigma)\to1$ for all dyadic $u\ge0$ and $\sigma>0$,
so $(\mathrm N_u)$ holds for every $u$. Every limit of
Theorem~\textup{\ref{thm:flowlimit}} in the box along these couplings is
two-dimensional. In it, $\psi(f_0(\cdot-(t,0)))=\psi_*$ is the same unit
vector for every dyadic $t>0$, $\psi_*\perp\Omega$, and $H=0$. The
inequality of \textup{(Z$_{\mathrm{sl}}$)} in
Proposition~\textup{\ref{prop:mzslice}} holds in the box at every dyadic
$\delta>0$: $I_k(\delta)\le2\delta D_k(\delta)$ for large $k$.
\end{corollary}

\begin{proof}
(i) The proof of Proposition~\ref{prop:boxratio} uses the packet only
through $C_k(0)>0$ at every $\beta_W>0$. That positivity is
Theorem~\ref{thm:centreodd}(i), so analyticity, the limit at $0$ and the
discreteness follow as there. Given $\varepsilon'>0$, choose $\eta\in(0,1)$
and $\kappa>0$ so small that $(v-\sqrt{\kappa\sigma/2})^2\ge1-\varepsilon'$.
Theorem~\ref{thm:centreodd}(ii) then gives $\rho_k\ge1-\varepsilon'$ for
$\beta_W\ge B(\epsilon_k(\kappa,\eta))$. Existence follows from the
intermediate value theorem, as in Proposition~\ref{prop:boxratio}(ii).

(ii) By the proof of Proposition~\ref{prop:boxratio}, the Riesz projection
$P_0$ onto $\psi_0$ is continuous in $\beta_W\in[0,B]$ in operator norm. Hence
so is $\mathbb T_{\beta_W}(1-P_0)$, whose norm is the largest eigenvalue
$\lambda_1$ of $\mathbb T_{\beta_W}$ on $\psi_0^\perp$. By simplicity,
$\lambda_1<\lambda_0$ for $\beta_W>0$, and at $\beta_W=0$ we have
$\lambda_1=0<1=\lambda_0$. So $q_B=\max_{[0,B]}\lambda_1/\lambda_0<1$, and
$\rho_k\le(\lambda_1/\lambda_0)^{\sigma/a_k}$ as in that proof. The
transfer matrix does not depend on $k$, so $q_B$ does not either. If a ratio
tuning at level $r$ had $\beta_k\le B$ for infinitely many $k$, then
$r\le q_B^{\sigma/a_k}\to0$ along them.

(iii) By (i), $\rho_k<r$ on some $(0,\delta_k]$, and $\rho_k$ takes the
value $r$. So the solutions form a nonempty closed subset of
$[\delta_k,\infty)$, and the smallest one exists. Fix $\eta\in(0,1)$ and
$\kappa>0$ with $(v-\sqrt{\kappa\sigma/2})_+^2>r$. For large $k$,
$\epsilon_k=\epsilon_k(\kappa,\eta)=\eta^2a_k^2/(72c_G^2L^4\tau)$, and at
$\beta'_k=B(\epsilon_k)$ Theorem~\ref{thm:centreodd}(ii) gives
$\rho_k>r$. By the intermediate value theorem, $\beta_k(r)\le\beta'_k=
(3/\epsilon_k)(\log(3/\epsilon_k)+4)$, which is at most $Ca_k^{-2}
\log(1/a_k)$. By (ii), $\beta_k(r)\to\infty$.

(iv) Write $\beta_k=M_ka_k^{-2}\ell_k$ with $\ell_k=\log(1/a_k)$, so that
$M_k\to\infty$. Then
\[
\frac{\log\beta_k+5}{a_k^2\beta_k}=\frac{\log M_k+2\ell_k+\log\ell_k+5}
{M_k\ell_k}\to0 .
\]
So $\varepsilon(\beta_k)/a_k^2\to0$, hence also $\varepsilon(\beta_k)/a_k\to0$
and $\varepsilon(\beta_k)\to0$. For fixed $\kappa$ and $\eta$,
$\varepsilon(\beta_k)\le\epsilon_k(\kappa,\eta)$ for large $k$, and
Theorem~\ref{thm:centreodd}(ii) gives $\liminf_k\rho_k(u,\sigma)\ge(v-
\sqrt{\kappa\sigma/2})_+^2$. Letting $\kappa,\eta\to0$ and using
$\rho_k\le1$ gives $\rho_k(u,\sigma)\to1$. In the limit of
Theorem~\ref{thm:flowlimit}(iii) in the box, put $y=(t,0)$ and $y'=(t',0)$.
The vectors $\psi(f_0(\cdot-y))$ have inner products $\lim_k\rho_k(0,t+t')=1$
and are orthogonal to $\Omega$, since the packets are centred. So they
coincide with one unit vector $\psi_*$. Moreover $\psi(f_*)=\Omega$, since
$\|\psi(f_*)\|=\ip\Omega{\psi(f_*)}=1$, and $\ip{\psi_*}{e^{-\tau'H}\psi_*}=1$
for dyadic $\tau'$. So $H\psi_*=0$, the range of $\psi$ is spanned by $\Omega$
and $\psi_*$, and $H=0$. For the slice bound, $D_k(r)=a_k^6S_h^2\ip\psi
{A^{r/a_k}\psi}$, in the notation of the proof of
Theorem~\ref{thm:centreodd}, and $\ip\psi{A^n\psi}=\|A^{n/2}\psi\|^2$. As in
the overlap step, for $na_k=\delta$ and $k$ so large that $n\ge2$,
\[
\begin{split}
\|A^{n/2}\psi\|&\ge\|\varphi\|(1-\kappa_\varphi a_k)^{n/2}-\|\psi-\varphi\|\\
&\ge\|\varphi\|(1-\tfrac12\kappa\delta-\eta),
\end{split}
\]
while $\|\psi\|\le(1+\eta)\|\varphi\|$. Hence $D_k(\delta)\ge
\bigl((1-\frac12\kappa\delta-\eta)/(1+\eta)\bigr)^2D_k(0)$. For small $\kappa,\eta$ the factor exceeds $\frac12$, and
$I_k(\delta)\le\delta D_k(0)\le2\delta D_k(\delta)$.
\end{proof}

\begin{proposition}\label{prop:axialvariance}
Let $G\subset\mathrm U(N)$ be closed, let $\omega$ be a state as in
Appendix~\textup{\ref{app:transfer}}, and let $X$ be a real bounded slice
function whose links join sites of the cube $B_R=\{0,\dots,R\}^3$ of the
slice. Then
\[
\Var_\omega X\le8NR^2\Lambda(X)^2\varepsilon_\omega .
\]
Let $\chi$ be the unit vector along $\Psi_{X-\omega(X)}$. The bound of
Lemma~\textup{\ref{lem:slabdirichlet}(iii)} for $\ip\chi{(1-\mathbb T)\chi}$,
which is $N\Lambda(X)^2\varepsilon_\omega/\Var_\omega X$, is then at least
$1/(8R^2)$. If it
is at most $\kappa a_k$, then $R\ge(8\kappa a_k)^{-1/2}$.
\end{proposition}

\begin{proof}
Set to $I$, by a gauge transformation of the slice that is the identity off
$B_R$, the links of the comb tree of $B_R$. This tree consists of the links
in direction $3$, the links in direction $2$ with $x_3=0$, and the links in
direction $1$ with $x_2=x_3=0$. This changes neither $X$ nor the plaquette
holonomies, up to conjugation. In this gauge, a link in direction $2$ at
height $x_3$ is the product of the $x_3$ plaquettes of the
$(2,3)$-plane below it, inverted where needed. A link in direction $1$ at
$(x_2,x_3)$ is a product of at most $x_3+x_2\le2R$ plaquettes, first in the
$(1,3)$-plane down to $x_3=0$ and then in the $(1,2)$-plane. Let $P(e)$ be
the plaquettes used for the link $e$, so $|P(e)|\le2R$. With $X(1)$ the
value at the configuration with all links equal to $I$,
Lemma~\ref{lem:loops}(b) gives
\[
|X-X(1)|\le\sum_eL_e\sum_{p\in P(e)}|U_p-I| .
\]
By the Cauchy--Schwarz inequality twice and $|U_p-I|^2=2Ns_p$,
\[
\begin{split}
\Var_\omega X&\le\omega\bigl((X-X(1))^2\bigr)\\
&\le\Lambda(X)\sum_eL_e|P(e)|\sum_{p\in P(e)}2N\omega(s_p)\\
&\le8NR^2\Lambda(X)^2\varepsilon_\omega .
\end{split}
\]
\end{proof}

\begin{remark}\label{rem:centreodd}
Theorem~\ref{thm:centreodd} and Corollary~\ref{cor:centreodd} prove
$(\mathrm N_u)$ without hypotheses, but only for a degenerate limit. The
couplings grow like $a_k^{-2}\log(1/a_k)$, not like $\log(1/a_k)$. The box
has physical size $La_k\to0$. The limit vector $\psi_*$ has energy zero and
is orthogonal to $\Omega$, so $0$ is not a simple eigenvalue of $H$, and the
gap of the box closes as $\beta_W\to\infty$
(Theorem~\ref{thm:centreodd}(iii)). The mechanism is the centre degeneracy
of a periodic box. The packet is odd under $\zeta_1$. Its unflowed slice
field has norm at least $1$ once $\varepsilon(\beta_W)\le1/(1600L^4)$, by
the trace identity of Lemma~\ref{lem:loops}(a), its time-step energy is at most
$36L^2\varepsilon(\beta_W)$, and the flow moves it by at most
$(72c_G^2L^4s\varepsilon(\beta_W))^{1/2}$ in norm.

None of this carries over to infinite volume. There, the map that multiplies
by $-I$ the links $(x,\mu)$ with $x_\mu=c$ is the gauge transformation equal
to $-I$ at the sites with $x_\mu>c$ and to $I$ elsewhere. So every element of
$\mathcal A$ is invariant under it, and no centre-odd packet exists.
Proposition~\ref{prop:axialvariance} shows the loss for slice functions of a
cube. The bound of Lemma~\ref{lem:slabdirichlet}(iii) reaches $\kappa a_k$
only for cubes of side at least $(8\kappa a_k)^{-1/2}$ lattice spacings, at
every coupling. Together with Proposition~\ref{prop:lipobstruction}(ii),
the slab-energy route needs both $a_k\beta_k$ bounded below and supports of
diverging lattice size. In the box the winding loops $W_\mu$ are not
functions of a cube, and the comb gauge cannot remove their holonomy.

Three points are not proved. First, the infinite-volume condition, which is
$(\mathrm N_u)$ along some sequence of couplings, equivalently the existence
of a ratio tuning (Theorem~\ref{thm:ratiotuning}). Second, the question of
Proposition~\ref{prop:boxratio} for the centre-even packet of
Proposition~\ref{prop:flowpositive}. Third, the case $\SU(N)$ with $N\ge3$.
For the last, the proof uses $N=2$ in Lemma~\ref{lem:loops}(a). For
$N\ge3$, the commuting pair $W_1=W_2=\mathrm{diag}(1,e^{2\pi i/N},\dots,
e^{2\pi i(N-1)/N})$, with $W_3=I$, comes from a flat configuration of the
slice, with the links $(x,1)$ with $x_1=L-1$ and $(x,2)$ with $x_2=L-1$
equal to that matrix and all others equal to $I$. It has
$\Tr W_1=\Tr W_2=\Tr W_1W_2=0$, so the inequality of (a) has no
analogue for these three words. With $L_k=\ell/a_k$ and the loops of length
$L_k$, the proof gives the bounds of Theorem~\ref{thm:centreodd}(ii) with
$L$ replaced by $L_k$, at couplings with $\varepsilon(\beta_k)\le
\eta^2a_k^6/(72c_G^2\ell^4\tau)$ and $a_k$ small. These packets are not of
the form of Theorem~\ref{thm:flowlimit}, because $\Phi$ then depends on $k$.
\end{remark}

\emph{What is proved.} In infinite volume: the admissible states form
compact convex sets with closed graph; the ratio is continuous in the state,
continuous in the coupling wherever the admissible state is unique (for
$\SU(2)$ at $\beta_W\le0.348$, and wherever (D) holds), and its values over a
compact interval of couplings form a compact interval under (P$_k$). In the
box: (P$_k$) holds, the ratio is real-analytic in $\beta_W>0$ and tends to
zero at $\beta_W=0$, and the couplings at which it equals $r$ form a discrete
set, nonempty exactly when the ratio reaches $r$. In a box of fixed size,
for packets odd under the centre of $\SU(2)$: $(\mathrm N_u)$ holds along
every sequence with $a_k^2\beta_k/\log(1/a_k)\to\infty$, ratio tunings exist
at every level, at couplings at most of order $a_k^{-2}\log(1/a_k)$ and
tending to infinity, and the limits are two-dimensional with $H=0$
(Theorem~\ref{thm:centreodd}, Corollary~\ref{cor:centreodd}). A ratio tuning exists
exactly when $(\mathrm N_u)$ holds along some sequence of couplings; it
leaves the strong-coupling range, has lattice gap at most
$a_k\sigma^{-1}\log(1/r)$, satisfies $(\mathrm N_u)$ with two-sided bounds,
and, with (D), (M) and the family $\mathfrak F$, gives (U). Its increments
are a step-scaling function, and if they exceed $h$ by $c/\beta_{k+1}$, as two
loops predict, it is not a one-loop tuning of bounded $M$.

\emph{What is moved, not proved.} In infinite volume the existence of a
ratio tuning is equivalent to $(\mathrm N_u)$ along some sequence, and no
packet is odd under the centre (Remark~\ref{rem:centreodd}); (P$_k$) is open in
infinite volume; $\beta_k\to\infty$ is equivalent to $\lim_kR_k(B)<r$ for
every $B$ and follows from a lattice gap bounded below on compact sets of
couplings, proved only for $\beta_W\le0.348$; (D), (M) and $\mathfrak F$
along the ratio tuning remain hypotheses, and
Proposition~\ref{prop:ratiodregion} shows that (D) along it is the joint
input of Sec.~\ref{ssec:ratiocube} unchanged. Monotonicity of the ratio in
$\beta_W$ is not proved and is used only in
Proposition~\ref{prop:ratiolocation}(iv). The Ward-identity route is not
pursued here.

\subsection{Estimates uniform in the coupling}\label{ssec:uniform}

Some local quantities of the Wilson measure can be controlled uniformly in
$\beta_W$, the volume and the boundary condition, by integrating by parts in a
single link. Such estimates hold along every tuning, but they concern local
fields in lattice units, and the three results below show how far they are
from the open inputs: the force has bounded moments but its centred form is a
null vector of the reflected form, the plaquette has fluctuations of order
$\beta_W^{-2}$ but this is a single-site variance, and bare links over a fixed
physical distance become independent Haar variables.

Let $G=\SU(N)$, write $b=\beta_W$, so that the Wilson weight is $e^{bS}$ with
$S=\sum_pN^{-1}\ReTr Q_p$, and give $\g$ the metric $\ip TR=-\Tr(TR)$. For a link
$e$ let $S_e$ be the sum of the six plaquette terms containing $e$, $X_T$ the
derivative along $U_e\mapsto e^{uT}U_e$ at $u=0$, $\nabla_e$ and $\Delta_e$ the
gradient and Laplacian in $U_e$, $q=N^2-1$, $c_N=(N^2-1)/N$, and
\[
E_e=b|\nabla_eS_e|^2,\qquad W_e=E_e-c_NS_e=b|\nabla_eS_e|^2+\Delta_eS_e .
\]
Below, $\omega$ is a Wilson Gibbs state at $b>0$: a finite-volume measure in
which $e$ is not fixed by the boundary condition, or an infinite-volume state
whose conditional law of $U_e$ given the other links is proportional to
$e^{bS_e}dU_e$ with $dU_e$ the Haar measure.

\begin{proposition}\label{prop:force}
\textup{(i)} For every unit $T\in\g$, $t\in\R$ and $0\le\eta<N/12$,
\[
\begin{split}
\E_\omega\bigl[e^{t\sqrt b\,X_TS_e}\bigm|U_{e^c}\bigr]&\le e^{3t^2/N},\\
\E_\omega\bigl[e^{\eta E_e}\bigm|U_{e^c}\bigr]&\le(1-12\eta/N)^{-q/2},
\end{split}
\]
so $\E_\omega E_e^m\le m!\,(24/N)^m2^{q/2}$ for $m\ge1$, uniformly in $b$,
the volume and the boundary condition. Moreover $\E_\omega E_e=c_N\E_\omega
S_e$.

\textup{(ii)} For a bounded function $F$ of finitely many links,
continuously differentiable in $U_e$,
$\E_\omega[W_eF]=-\E_\omega\ip{\nabla_eS_e}{\nabla_eF}$. In particular
$\E_\omega[W_eF]=0$ if $F$ does not depend on $U_e$, and
$\E_\omega[W_eW_f]=0$ if no plaquette contains both $e$ and $f$.

\textup{(iii)} Let $\omega$ be reflection positive as in
Appendix~\textup{\ref{app:transfer}}, and let $A=\sum_eh_eW_e$ be a finite
sum over links whose endpoints have times at least $2$. Then
$\omega(\vartheta(\bar A)A)=0$, so $\Psi_A=0$: in the reconstructed Hilbert
space the packets $\sum_eh_eE_e$ and $c_N\sum_eh_eS_e$ define the same vector.
\end{proposition}

\begin{proof}
(i) Along $u\mapsto e^{uT}U_e$ a plaquette term containing $e$ is
$N^{-1}\ReTr(e^{uT}V)$ or $N^{-1}\ReTr(Ve^{-uT})$ with $V$ unitary, whose
second derivative is $N^{-1}\ReTr(T^2e^{\pm uT}V)$. Since $-T^2\ge0$ and
$\Tr(-T^2)=1$, $|\Tr(T^2M)|\le1$ for unitary $M$, so the second derivative of
$S_e$ along the curve is at most $6/N$ in absolute value. Taylor's formula with
$u=t/\sqrt b$ gives
$b\bigl(S_e(e^{tT/\sqrt b}U_e)-S_e(U_e)\bigr)\ge t\sqrt bX_TS_e(U_e)-3t^2/N$.
The conditional density is $e^{bS_e}/Z$ with respect to Haar measure, and the
left invariance of Haar measure gives
$\E_\omega[e^{b(S_e(e^{tT/\sqrt b}U_e)-S_e(U_e))}\mid U_{e^c}]=1$, which with
the Taylor bound proves the first inequality. For the second let $G_0$ be a
standard Gaussian vector in $\g$, independent of $\omega$; then
$e^{\eta|Y|^2}=\E e^{\sqrt{2\eta}\ip{G_0}Y}$ for $Y=\sqrt b\nabla_eS_e$, and the
first inequality in the direction of $G_0$ with $t=\sqrt{2\eta}|G_0|$ gives
the bound $\E e^{6\eta|G_0|^2/N}=(1-12\eta/N)^{-q/2}$. With $\eta=N/24$ and
$x^m\le m!\,\eta^{-m}e^{\eta x}$ the moment bound follows. For the mean,
$\sum_AT_A^2=-c_NI$ in an orthonormal basis gives $\Delta_eS_e=-c_NS_e$, and the
integral of the divergence of $e^{bS_e}\nabla_eS_e$ over $G$ vanishes.

(ii) The integral over $U_e$ of the divergence of $e^{bS_e}F\nabla_eS_e$
vanishes, and that divergence is $e^{bS_e}(W_eF+\ip{\nabla_eS_e}{\nabla_eF})$;
integrate the conditional identity. The function $W_f$ depends only on the
links of the plaquettes containing $f$.

(iii) Each $W_e$ in the sum depends on links with times at least $1$, so
$\vartheta(\bar A)$ depends only on links with times at most $0$, none of which
is a link $e$ of the sum. By (ii), $\omega(\vartheta(\bar A)W_e)=0$ for each $e$.
\end{proof}

\begin{proposition}\label{prop:plaqvar}
Let $G=\SU(2)$, $b\ge0$, $\omega$ a Wilson Gibbs state at $b$ and $p$ a
plaquette with a link that is not fixed by the boundary condition. Then
\[
\Var_\omega\bigl(\tfrac12\Tr Q_p\bigr)\ge\frac1{2^{19}(1+6b)^2},\quad
\E_\omega\bigl[1-\tfrac12\Tr Q_p\bigr]\ge\frac1{4b+1}.
\]
\end{proposition}

\begin{proof}
Let $e$ be the link and identify $\SU(2)$ with the unit quaternions. Given the
other links, $U_e=x$ has density proportional to $e^{rx\cdot u}$ with $|u|=1$
and $0\le r\le6b$, since the six staples have norm one, and $\frac12\Tr Q_p=x\cdot
v$ for a unit vector $v$ fixed by the conditioning. Let $X=x\cdot u$ and
$T=1-X$; the law of $T$ has density proportional to $e^{-rt}\sqrt{t(2-t)}$ on
$[0,2]$. Put $n=1+r$. Since $e^{-rt}\le e^2e^{-nt}$, the normalisation is at
most $e^2\int_0^\infty\sqrt{2t}e^{-nt}dt=e^2\sqrt{\pi/2}\,n^{-3/2}<14n^{-3/2}$.
On $I=[\frac1{4n},\frac1{2n}]$ the density is at least
$\frac12n^{-1/2}e^{-1/2}$ and on $J=[\frac1n,\frac3{2n}]$ at least
$\frac12n^{-1/2}e^{-3/2}$, so $P(T\in I)\ge\frac1{224}$ and
$P(T\in J)\ge\frac1{336}$. With an independent copy $T'$,
$\Var T=\frac12\E(T-T')^2\ge P(T\in I)P(T\in J)(2n)^{-2}>2^{-19}n^{-2}$. By
symmetry the conditional covariance of $x$ is diagonal in $u$ and
$u^\perp$, with eigenvalues $\Var X$ and $\E(1-X^2)/3$; on $I$,
$1-X^2=T(2-T)\ge\frac3{8n}$, so $\E(1-X^2)/3\ge\frac1{1792n}\ge2^{-19}n^{-2}$.
Hence the conditional variance of $x\cdot v$ is at least $2^{-19}(1+6b)^{-2}$,
and so is the variance, by the law of total variance. For the mean, integrating
$\frac d{dX}\bigl(e^{rX}(1-X^2)^{3/2}\bigr)$ over $[-1,1]$ gives
$3\E X=r\E(1-X^2)\le r(1-(\E X)^2)$, whence
$\E X\le(\sqrt{9+4r^2}-3)/(2r)\le2r/(2r+3)$ for $r>0$, and
$\E[1-x\cdot v]\ge1-\E X\ge3/(2r+3)\ge1/(4b+1)$.
\end{proof}

For the blocking statement let $G=\SU(2)$, $B\ge4$ an integer and, for a
coarse edge $(x,\mu)$, $V_{(x,\mu)}=\prod_{r=0}^{B-1}U_{(Bx+r\hat\mu,\mu)}$ the
ordered product of the fine links along it.

\begin{proposition}\label{prop:blocking}
For every Wilson Gibbs state $\omega$ of $\SU(2)$ at $b>0$ and every set $\mathcal
E$ of $K$ coarse edges,
\[
\begin{split}
\bigl\|\mathrm{Law}_\omega\bigl((V_e)_{e\in\mathcal E}\bigr)-m^{\otimes K}\bigr\|_{\mathrm{TV}}
&\le\frac K2e^{3b}\Bigl(\frac{4b}{4b+1}\Bigr)^{B-3}\\
&\le\frac K2\exp\Bigl(3b-\frac{B-3}{4b+1}\Bigr),
\end{split}
\]
where $m$ is the Haar measure. If $F$ is a function of the $V_e$ of a set of
coarse edges at positive times, $|F|\le1$, and $\epsilon$ is this bound for
those edges and their reflections, then
$0\le\omega(\vartheta(\bar F^c)F^c)\le6\epsilon$ with $F^c=F-\omega(F)$.
\end{proposition}

\begin{proof}
Select on each coarse edge the fine links with $1\le r\le B-2$. No plaquette
contains two selected links: collinear links do not share a plaquette,
parallel coarse edges are $B$ apart, and a plaquette containing a selected link
of $(x,\mu)$ has its links in direction $\nu\ne\mu$ at $\mu$-offsets $r,r+1\in
[1,B-1]$ from $Bx$, while coarse edges in direction $\nu$ lie at offsets in
$B\Z$. Given the other links, the selected ones are therefore independent, each
with density $e^{r_i\,x\cdot u_i}/Z(r_i)$, $0\le r_i\le6b$. Convolution with
such a density acts on the representation of spin $l\ge1$ by $D^{(l)}(u_i)$
times $I_{l+1}(r_i)/I_1(r_i)$, whose absolute value is at most
$I_2(r_i)/I_1(r_i)$ because $I_\nu(r)$ decreases in $\nu\ge0$, and
$I_2(r_i)/I_1(r_i)=\E X\le4b/(4b+1)$ by the proof of
Proposition~\ref{prop:plaqvar}, so it contracts the mean-zero part of $L^2$ by
that factor. The density is at most $e^{6b}$ because $Z\ge1$ by Jensen's
inequality, so its distance to $1$ in $L^2$ is at most $e^{3b}$. The
conditional law of $V_e$ is that of a product of $B-2$ such independent
variables between two fixed ones, so its total variation distance to $m$ is at
most $\frac12e^{3b}(4b/(4b+1))^{B-3}$, and the coarse edges are conditionally
independent. Total variation distance from a product is at most the sum over
the factors, and averaging over the conditioning does not increase it.
For the last statement, under $m^{\otimes K}$ the covariance vanishes because
$F$ and its reflection depend on disjoint edges; replacing $\omega$ by
$m^{\otimes K}$ changes $\omega(\vartheta(\bar F)F)$ by at most $2\epsilon$ and
$|\omega(F)|^2$ by at most $4\epsilon$.
\end{proof}

With $B=\ell/a_k$ for a fixed physical length $\ell$ and $b_k=O(\log(1/a_k))$
the bound tends to zero: the bare coarse links of a fixed coarse graph become
independent Haar variables, their reflected form has rank one, and a
renormalisation $Z_k$ that keeps the reflected norm of $Z_kF^c$ at least $c>0$
must grow at least like $(c/6\epsilon)^{1/2}$. The renormalised flowed fields
of Theorem~\ref{thm:flowlimit} are not bounded functions of bare coarse links,
and none of the three propositions bears on the slice ratio, the tree bounds or
(D).

\subsection{What the cube estimate requires}\label{ssec:cubeneeds}

This subsection proves seven facts about $D(n,\alpha)$. It holds at small
coupling for every even $n$ above an explicit size
(Proposition~\ref{prop:cubesmall}), and it survives small perturbations of
the action (Proposition~\ref{prop:cubeopen}), although gauge-invariant
perturbations still need strong coupling at the scale of the cube
(Proposition~\ref{prop:smallfield}). It forces the gauge-fixed variables of a
cube with trivial exterior to stay a fixed distance from the identity on
average (Theorem~\ref{thm:cubeneeds}, and Proposition~\ref{prop:tetra} for
$\SU(2)$), so that for every fixed $n$ it fails
once $\beta$ is large (Corollary~\ref{cor:cubefails}). And it cannot be
obtained from bounds on the conditional law of a single line of links that
are uniform in the configuration around the line
(Proposition~\ref{prop:slowline}). For the compact abelian theory with
the Villain action it fails at every size once $\beta$ is large
(Proposition~\ref{prop:coulomb}). In Sec.~\ref{ssec:constrained} the
estimate is posed for block averages, where its quadratic approximation
holds along the tuning. None of these decides (D) along the
continuum tuning, where $n$ grows while $\beta$ grows.\footnote{The four
statements answer the question of which parts of (D) can be settled with
the methods of this paper. The first places (D) in the range where the
single-link method already works, the second and third show what any proof
of (D) at weak coupling has to produce, and the fourth excludes the most
direct one-dimensional route. }

For a finite $V\subset A$ and $j\in A\setminus V$ let $b(V,j)$ be the number
of links of $V$ that share a plaquette with $j$, and write $k\sim i$ when two
active links share a plaquette.

\begin{lemma}\label{lem:cubesingle}
Suppose that $C_{ee'}\le c_0$ for all active $e,e'$, with $12c_0<1$. Then
$C_{V,j}\le c_0\,b(V,j)/(1-12c_0)$ for every finite $V\subset A$ and every
$j\in A\setminus V$.
\end{lemma}

\begin{proof}
Fix $Q,Q'$ that differ only at $j$, put $d=\delta(Q_j,Q'_j)$,
$\mu=\gamma_V(\cdot\mid Q)$ and $\nu=\gamma_V(\cdot\mid Q')$. The couplings of
$\mu$ and $\nu$ form a weakly compact set on which $\pi\mapsto\int d_V\,d\pi$
is continuous, so one of them, $\pi$, minimises it; let
$\rho_i=\int\delta(X_i,Y_i)\,d\pi$. Fix $i\in V$. Under $\mu$ the conditional
law of $X_i$ given the other links of $V$ is $\gamma^F_i(\cdot\mid X)$, and
likewise for $\nu$. Replace $(X_i,Y_i)$ by a pair drawn from an optimal
coupling of $\gamma^F_i(\cdot\mid X)$ and $\gamma^F_i(\cdot\mid Y)$, chosen
measurably~\cite[Cor.~5.22]{Vil09}, and keep the other coordinates. The new
coupling still has marginals $\mu$ and $\nu$, and changing the links in which
$X$ and $Y$ differ one at a time gives
\[
W_1\bigl(\gamma^F_i(\cdot\mid X),\gamma^F_i(\cdot\mid Y)\bigr)\le
\sum_{k\in V,\,k\ne i}C_{ik}\,\delta(X_k,Y_k)+C_{ij}\,d .
\]
Minimality of $\pi$ therefore gives $\rho_i\le c_0\sum_{k\in V,\,k\sim
i}\rho_k+c_0[i\sim j]\,d$. Sum over $i\in V$: every $\rho_k$ occurs at most
twelve times by Lemma~\ref{lem:structure}(iv), so $(1-12c_0)\sum_i\rho_i\le
c_0\,b(V,j)\,d$. Since $W_1^{d_V}(\mu,\nu)\le\sum_i\rho_i$, dividing by $d$
proves the lemma.
\end{proof}

\begin{proposition}\label{prop:cubesmall}
Let $n=2m$ and let $V$ be the cube of Definition~\ref{def:cube}. For every
class $c$,
\[
\sum_{j\in c\setminus V}b(V,j)\le10m^3-2m^2 ,
\]
with equality for three classes. Consequently, if $C_{ee'}\le c_0$ for all
$e,e'$ with $12c_0<1$, then $D(n,\alpha)$ holds for every $\alpha\in(0,1)$
with
\[
\alpha\ge\hat\alpha_n=\frac{c_0}{1-12c_0}\Bigl(\frac{20}n-\frac8{n^2}\Bigr).
\]
For $\SU(2)$ and $|\beta_W|<\frac13$ this reads $\hat\alpha_n=
\frac{|\beta_W|}{1-3|\beta_W|}\bigl(\frac5n-\frac2{n^2}\bigr)$, which is below
one for every even $n>5|\beta_W|/(1-3|\beta_W|)$.
\end{proposition}

\begin{proof}
Let $j=(y,\mu)$ lie in the class $c$, with $y\equiv r$ modulo two. A link of
$V$ that shares a plaquette with $j$ has base point $y+d$ with
$d\in\{-1,0,1\}^4$ and at most two nonzero coordinates, and the twelve
offsets $d$ depend only on $c$. For a fixed offset we count the $y\equiv r$
with $y+d\in[0,n)^4$ and $y\notin[0,n)^4$. In the coordinate $l$ there are
$m$ values of $y_l\equiv r_l$ with $y_l+d_l\in[0,n)$, and one of them lies
outside $[0,n)$ exactly when $d_l=1$ and $r_l=1$ (the value $y_l=-1$) or
$d_l=-1$ and $r_l=0$ (the value $y_l=n$). If $q$ is the number of such
coordinates, the count is $m^4-m^{4-q}(m-1)^q$, that is $0$, $m^3$ or
$2m^3-m^2$ for $q=0,1,2$. Summing over the twelve offsets, the class sum is
$a_cm^3-b_cm^2$, where $b_c$ is the number of offsets with $q=2$ and $a_c$ is
the number with $q=1$ plus twice $b_c$. Reading the offsets from
Table~\ref{tab:sigma}, the pairs $(a_c,b_c)$ over the $48$ classes are
$(2,0)$, $(7,0)$, $(7,1)$, $(9,1)$, $(9,2)$ and $(10,2)$ three times each and
$(3,0)$, $(4,0)$, $(5,0)$, $(6,0)$ and $(8,1)$ six times each. In every case
$a_c\le10$ and $8-a_c+b_c\ge0$, so
\[
\begin{split}
(10m^3-2m^2)-(a_cm^3-b_cm^2)&=m^2\bigl((10-a_c)m+b_c-2\bigr)\\
&\ge m^2(8-a_c+b_c)\ge0,
\end{split}
\]
with equality for the three classes with $(a_c,b_c)=(10,2)$. By
Lemma~\ref{lem:cubesingle}, $K_c\le c_0(10m^3-2m^2)/(1-12c_0)$, and $N_n=m^4$
gives $K_c/N_n\le\hat\alpha_n$. For $\SU(2)$ the proof of
Theorem~\ref{thm:su2} gives $c_0=|\beta|=|\beta_W|/4$.
\end{proof}

At $\beta_W=\frac3{10}$ and $n=16$, for instance, $\hat\alpha_{16}=
\frac{117}{128}$, and Theorem~\ref{thm:onescale} gives the gap
$\log\frac{128}{117}/32$, much weaker than Theorem~\ref{thm:su2}. The
proposition shows that the cube condition is not empty; it does not extend
the range, because the absorption $12c_0<1$ is the single-link condition
itself.

The cube condition is also stable under small changes of the action, which
is what a block renormalisation would need at its last scale, where the
effective action is no longer of Wilson form. Let $r\ge0$ and
$\varepsilon\ge0$, and let $(w_X)$ be real functions on $G^A$ indexed by
finite sets $X\subset A$ of diameter at most $r$, with $w_X$ depending only
on the links of $X$, such that the family is invariant under the
translations by $2\Z^4$, every active link lies in at most $M$ of the sets
$X$, every $X$ has at most $s$ links, and
\[
|w_X(Q)-w_X(Q')|\le\varepsilon\sum_{i\in X}\delta(Q_i,Q'_i)
\]
for all $Q,Q'$. Let $\gamma^W_V(\cdot\mid Q)$ be the probability measure
with density proportional to $\exp\sum_{X\cap V\ne\emptyset}w_X$ with respect
to $\gamma_V(\cdot\mid Q)$, and define $C^W_{V,j}$, $K^W_c$ and the condition
$D^W(n,\alpha)$ as in Definition~\ref{def:cube}, with $\gamma^W_V$ in place
of $\gamma_V$.

\begin{proposition}\label{prop:cubeopen}
Let $n$ be even and suppose that $D(n,\alpha)$ holds at $\beta$. Then
$D^W(n,\alpha')$ holds with
\[
\alpha'=\alpha\,e^{\Omega}(1+2\Omega)+96\,s\,\Omega,\qquad
\Omega=48\,M\,D\,N_n\,\varepsilon .
\]
In particular $\alpha'<1$ for all $\varepsilon$ below an explicit
$\varepsilon_0(n,\alpha,M,s)>0$.
\end{proposition}

\begin{proof}
The cube has $|V|=48N_n$ links, so $d_V$ has diameter $\Delta_V=48N_nD$.
For fixed exterior links put $u=\sum_{X\cap V\ne\emptyset}w_X$ as a function
on $G^V$. Each link of $V$ lies in at most $M$ sets $X$, so $u$ is
$M\varepsilon$-Lipschitz for $d_V$ and its oscillation is at most
$M\varepsilon\Delta_V=\Omega$; we normalise $u$ so that $\sup u=0$, which
does not change the tilted measures, and put $h=e^u$, so that
$e^{-\Omega}\le h\le1$ and $h$ is $M\varepsilon$-Lipschitz.

\emph{A common tilt.} Let $\mu,\nu$ be probability measures on $G^V$ and
$\mu_h=h\mu/\mu(h)$, $\nu_h=h\nu/\nu(h)$. Let $f$ be $1$-Lipschitz for $d_V$;
subtracting a constant we may take $|f|\le\Delta_V$. Then $fh$ is
$(1+\Delta_VM\varepsilon)$-Lipschitz, $|\nu(fh)|\le\Delta_V\nu(h)$,
$|\mu(h)-\nu(h)|\le M\varepsilon W_1^{d_V}(\mu,\nu)$ and $\mu(h)\ge
e^{-\Omega}$, so
\[
\begin{split}
\mu_h(f)-\nu_h(f)&=\frac{\mu(fh)-\nu(fh)}{\mu(h)}+\nu(fh)\,
\frac{\nu(h)-\mu(h)}{\mu(h)\nu(h)}\\
&\le e^{\Omega}(1+2\Omega)\,W_1^{d_V}(\mu,\nu),
\end{split}
\]
since $\Delta_VM\varepsilon=\Omega$. By Kantorovich duality
$W_1^{d_V}(\mu_h,\nu_h)\le e^{\Omega}(1+2\Omega)W_1^{d_V}(\mu,\nu)$.

\emph{Two tilts.} If $u'$ is another weight with $|u-u'|\le\eta$, the
density of $\nu_{h'}$ with respect to $\nu_h$ lies in $[e^{-2\eta},e^{2\eta}]$,
so the total variation distance of the two is at most $1-e^{-2\eta}\le
2\eta$, and $W_1^{d_V}(\nu_h,\nu_{h'})\le2\eta\Delta_V$.

\emph{The coefficients.} Let $Q,Q'$ differ only at $j\notin V$, with
$\delta=\delta(Q_j,Q'_j)$, and let $u,u'$ be the weights for the two
exteriors. They differ only through the sets $X$ that contain $j$ and meet
$V$; if there are $m_j$ of them, $|u-u'|\le m_j\varepsilon\delta$. With
$\mu=\gamma_V(\cdot\mid Q)$ and $\nu=\gamma_V(\cdot\mid Q')$, the triangle
inequality and the two steps give
\[
C^W_{V,j}\le e^{\Omega}(1+2\Omega)\,C_{V,j}+2\Delta_V\,m_j\,\varepsilon .
\]
The pairs $(X,j)$ with $j\in X\setminus V$ and $X\cap V\ne\emptyset$ number
at most $s$ times the number of sets meeting $V$, hence at most $sM|V|$. Summing
over $j\in c\setminus V$,
\[
\begin{split}
K^W_c&\le e^{\Omega}(1+2\Omega)\,\alpha N_n+2\Delta_VsM|V|\varepsilon\\
&=\bigl(\alpha e^{\Omega}(1+2\Omega)+96\,s\,\Omega\bigr)N_n .
\end{split}
\]
The family is invariant under $2\Z^4$, so the coefficients are, and this is
$D^W(n,\alpha')$.
\end{proof}

The admissible perturbation is of order $1/N_n=(2/n)^4$, so the proposition
is useful in a box of a fixed number of lattice spacings, which is how a
renormalisation argument would use it: after enough block steps that the
cube of physical size $\ell$ has become a cube of fixed side, the effective
action has to lie within $\varepsilon_0$ of an action that satisfies the
condition there. Whether the effective actions along the tuning do so is
not decided here, and that is where the problem lies: at the scale where
the blocked theory is strongly coupled enough for a condition of this kind,
the running coupling is of order one, which is outside the range of the
existing ultraviolet analysis. The proposition shows only that the
condition itself is not the obstacle.

The next theorem uses the configuration in which every link outside $V$ is
the identity. Write $\gamma^1_V=\gamma_V(\cdot\mid1)$ and
\[
\varepsilon_V(\beta)=\frac1{|V|}\sum_{i\in V}\int\delta(1,Q_i)\,
d\gamma^1_V(Q)
\]
for the mean distance of the gauge-fixed variables of the cube from the
identity. Recall that $\delta$ is bi-invariant of diameter $D$.

\begin{theorem}\label{thm:cubeneeds}
Let $n$ be even, $V$ the cube of Definition~\ref{def:cube}, and suppose that
$D(n,\alpha)$ holds at $\beta$. Then
\[
\varepsilon_V(\beta)\ge\frac{(1-\alpha)\,D}3 .
\]
\end{theorem}

\begin{proof}
\emph{A flat configuration.} By Lemma~\ref{lem:structure}(i) and the period
two of $\sigma$, the sixteen residues modulo two fall into eight pairs
$\{r,r+e_{\sigma(r)}\}$, the residues met by one line of $F$. The eight
residues $0010$, $0011$, $0100$, $0110$, $1001$, $1011$, $1100$, $1101$ form
four of these pairs. Choose $z,w\in G$ with $\delta(z,w)=D$, put $g(x)=w$ if
$x$ is congruent to one of those eight residues and $g(x)=z$ otherwise, and
let $Q^g_{(x,\mu)}=g(x)g(x+e_\mu)^{-1}$ for every link of $\Z^4$. Then $g$ is
constant on every line of $F$, so $Q^g$ equals $1$ on $F$, every plaquette
variable of $Q^g$ is $1$, and $Q^g$ has period two. By bi-invariance
$\delta(1,Q^g_{(x,\mu)})=\delta(g(x+e_\mu),g(x))$, which is $D$ when $x$ and
$x+e_\mu$ receive different values and $0$ otherwise; from
Table~\ref{tab:sigma} the first case occurs for exactly $32$ of the $48$
classes. Let $\delta_c$ be the common value of $\delta(1,Q^g_e)$ for $e$ in
the class $c$, so that $\sum_c\delta_c=32D$.

\emph{Gauge covariance.} Let $\Phi(Q)_{(x,\mu)}=g(x)Q_{(x,\mu)}g(x+e_\mu)^{-1}$
on $G^V$. The gauge transformation by $g$ maps the configuration equal to
$Q_V$ on $V$ and to $1$ elsewhere to the one equal to $\Phi(Q_V)$ on $V$ and
to $Q^g$ elsewhere; it leaves every plaquette trace unchanged and every link
of $F$ equal to $1$, and $\Phi$ preserves Haar measure. Hence
$\gamma_V(\cdot\mid Q^g)=\Phi_*\gamma^1_V$.

\emph{Upper bound.} Only the finitely many links outside $V$ that share a
plaquette with $V$ enter $\gamma_V$. Changing them one at a time from $1$ to
$Q^g$ and applying the definition of $C_{V,j}$ at each step,
\[
\begin{split}
W_1^{d_V}\bigl(\gamma^1_V,\gamma_V(\cdot\mid Q^g)\bigr)&\le\sum_{j\in
A\setminus V}C_{V,j}\,\delta(1,Q^g_j)=\sum_c\delta_cK_c\\
&\le\alpha N_n\sum_c\delta_c=32\,\alpha DN_n .
\end{split}
\]

\emph{Lower bound.} The function $f(Q)=-\sum_{i\in V}\delta(Q_i,Q^g_i)$ is
$1$-Lipschitz for $d_V$. By gauge covariance and bi-invariance, $\int
f\,d\gamma_V(\cdot\mid Q^g)=-\int\sum_i\delta(Q_i,1)\,d\gamma^1_V=-|V|
\varepsilon_V$, and by the triangle inequality $\int f\,d\gamma^1_V\le
-\sum_i\delta(1,Q^g_i)+|V|\varepsilon_V$. Every class has $N_n$ links in $V$,
so $\sum_i\delta(1,Q^g_i)=32DN_n$ and
\[
W_1^{d_V}\bigl(\gamma^1_V,\gamma_V(\cdot\mid Q^g)\bigr)\ge32DN_n-2|V|
\varepsilon_V .
\]
With $|V|=48N_n$ the two bounds give $96N_n\varepsilon_V\ge32(1-\alpha)DN_n$.
\end{proof}

\begin{corollary}\label{cor:cubefails}
For every even $n$ and every $\alpha<1$ there is $\beta_0(n,\alpha)$ such that
$D(n,\alpha)$ fails at every $\beta\ge\beta_0(n,\alpha)$. In particular, if
$D(n_k,\alpha)$ holds at couplings $\beta_k\to\infty$, then $n_k\to\infty$.
\end{corollary}

\begin{proof}
For $\beta>0$, $\gamma^1_V$ has density proportional to $e^{-N\beta S}$ with
respect to Haar measure, where $S=\sum_{p\cap V\ne\emptyset}(N-\ReTr Q^F_p)$
is continuous and nonnegative on $G^V$ and vanishes exactly when $Q^F_p=1$
for every plaquette $p$ that meets $V$. We show that this forces $Q_V=1$.
The other plaquettes have all their links equal to $1$, so every plaquette
variable is $1$; since the plaquettes of $\Z^4$ fill every closed lattice
path, there is a function $h$ on the sites with $Q_{(x,\mu)}=h(x)h(x+e_\mu)^{-1}$
on every link, and $h$ takes equal values at the two ends of every link on
which $Q=1$. Every link with base point outside $[0,n)^4$ is such a link. From
a site with a coordinate at least $n$ one can move in every positive
direction along links of this kind, and from a site with a negative
coordinate $x_\nu$ one can move in the positive directions other than $\nu$
until another coordinate reaches $n$; so $h$ is constant on the sites outside
the box. Every line of $F$ leaves the box, and $h$ is constant along it, so
$h$ is constant and $Q_V=1$.

Let $U$ be a neighbourhood of $1$ in $G^V$, $s=\min_{G^V\setminus U}S>0$, and
$U'\subset U$ a neighbourhood of $1$ on which $S<s/2$. Then
$\gamma^1_V(G^V\setminus U)\le e^{-N\beta s}/(|U'|e^{-N\beta s/2})$, which
tends to zero, so $\varepsilon_V(\beta)\to0$ as $\beta\to\infty$, and
Theorem~\ref{thm:cubeneeds} excludes $D(n,\alpha)$ once
$\varepsilon_V(\beta)<(1-\alpha)D/3$.
\end{proof}

For $\SU(2)$ the constant of Theorem~\ref{thm:cubeneeds} can be improved: a
flat configuration with four values instead of two moves every class of
active links, and the means of the gauge-fixed links are scalar.

\begin{proposition}\label{prop:tetra}
Let $G=\SU(2)$ with the chordal metric, let $n$ be even, $V$ the cube of
Definition~\ref{def:cube}, and suppose that $D(n,\alpha)$ holds at $\beta$.
Then
\[
\frac1{|V|}\sum_{i\in V}\Bigl|\int\ReTr Q_i\,d\gamma^1_V\Bigr|\le2\alpha,
\]
\[
\frac1{|V|}\sum_{i\in V}\int\delta(1,Q_i)^2\,d\gamma^1_V\ge2(1-\alpha),
\]
and $\varepsilon_V(\beta)\ge1-\alpha$.
\end{proposition}

\begin{proof}
Write $\langle\cdot,\cdot\rangle$ for the Euclidean product of quaternions;
then $\ReTr q=2\langle q,1\rangle$ and $\delta(p,q)=|p-q|$.

\emph{Four colours.} Split the sixteen residues modulo two into the sets
\[
\begin{aligned}
X_1&=\{0000,1000,0111,1111\},\\
X_2&=\{0001,0101,1010,1110\},\\
X_3&=\{0010,0011,1100,1101\},\\
X_4&=\{0100,0110,1001,1011\}.
\end{aligned}
\]
Each is the union of two of the eight pairs $\{r,r+e_{\sigma(r)}\}$, and
Table~\ref{tab:sigma} shows that $r$ and $r+e_\mu$ lie in different sets for
every residue $r$ and every $\mu\ne\sigma(r)$. (The eight residues used in the
proof of Theorem~\ref{thm:cubeneeds} form $X_3\cup X_4$.) Let
\[
\begin{split}
z_1&=(\mathbf i+\mathbf j+\mathbf k)/\sqrt3,\quad
z_2=(\mathbf i-\mathbf j-\mathbf k)/\sqrt3,\\
z_3&=(-\mathbf i+\mathbf j-\mathbf k)/\sqrt3,\quad
z_4=(-\mathbf i-\mathbf j+\mathbf k)/\sqrt3,
\end{split}
\]
unit quaternions with $\langle z_k,z_l\rangle=-\frac13$ for $k\ne l$, so that
$\delta(z_k,z_l)=d_*=(8/3)^{1/2}$. Put $g(x)=z_k$ when the residue of $x$ lies
in $X_k$, and $Q^g_{(x,\mu)}=g(x)g(x+e_\mu)^{-1}$. As in the proof of
Theorem~\ref{thm:cubeneeds}, $Q^g$ equals $1$ on $F$, every plaquette
variable of $Q^g$ is $1$, and $\gamma_V(\cdot\mid Q^g)=\Phi_*\gamma^1_V$ with
$\Phi(Q)_{(x,\mu)}=g(x)Q_{(x,\mu)}g(x+e_\mu)^{-1}$; now
$\delta(1,Q^g_e)=d_*$ for every active link $e$.

\emph{Upper bound.} Changing the exterior links one at a time,
\[
W_1^{d_V}\bigl(\gamma^1_V,\gamma_V(\cdot\mid Q^g)\bigr)\le
d_*\sum_cK_c\le48\,\alpha\,d_*N_n=\alpha\,d_*|V| .
\]

\emph{Lower bound.} Conjugating every link of $V$ by one unit quaternion
leaves the exterior $1$, the links of $F$, Haar measure and every plaquette
trace unchanged, so it preserves $\gamma^1_V$. The mean $m_i=\int Q_i\,
d\gamma^1_V$, taken in the space of quaternions, therefore commutes with
every unit quaternion, and $m_i=a_i1$ with $a_i=\frac12\int\ReTr Q_i\,
d\gamma^1_V$ real. Since $\Phi$ acts on each link by a fixed left and right
multiplication, the mean of $Q_i$ under $\gamma_V(\cdot\mid Q^g)$ is $a_iQ^g_i$.
Choose unit quaternions $w_i$ with $\langle w_i,a_iQ^g_i-a_i1\rangle=
|a_i|\,|Q^g_i-1|$. The function $f(Q)=\sum_{i\in V}\langle w_i,Q_i\rangle$ is
$1$-Lipschitz for $d_V$, and Kantorovich duality gives
\[
W_1^{d_V}\bigl(\gamma^1_V,\gamma_V(\cdot\mid Q^g)\bigr)\ge
\sum_{i\in V}|a_i|\,\delta(1,Q^g_i)=d_*\sum_{i\in V}|a_i| .
\]

\emph{Conclusion.} Comparing the two bounds, $\sum_i|a_i|\le\alpha|V|$,
which is the first inequality. Since $\delta(1,q)^2=2-2\langle q,1\rangle$,
$\int\delta(1,Q_i)^2\,d\gamma^1_V=2(1-a_i)\ge2(1-|a_i|)$, and averaging gives
the second. As $\delta\le2$, $\delta\ge\delta^2/2$, and the bound on
$\varepsilon_V$ follows.
\end{proof}

The four colours need nothing from $\SU(2)$ except four elements whose
pairwise quotients are conjugate, and every compact simple group contains
such elements. For a metric that comes from a representation the bound then
compares the cube with Haar measure.

\begin{proposition}\label{prop:fourcolours}
Let $G$ be a compact simple group, $\rho$ a nontrivial irreducible unitary
representation of $G$ of dimension $d$, and $\delta(p,q)=\kappa^{-1/2}\|\rho(p)
-\rho(q)\|_{\mathrm{HS}}$ for some $\kappa>0$. Let $n$ be even, $V$ the cube of
Definition~\ref{def:cube}, and suppose that $D(n,\alpha)$ holds at $\beta$.
Then
\[
\frac1{|V|}\sum_{i\in V}\Bigl|\int\Tr\rho(Q_i)\,d\gamma^1_V\Bigr|\le
\alpha\,d,
\]
\[
\frac1{|V|}\sum_{i\in V}\int\delta(1,Q_i)^2\,d\gamma^1_V\ge(1-\alpha)
\int_G\delta(1,q)^2\,dq ,
\]
where $dq$ is Haar measure, and $\varepsilon_V(\beta)\ge(1-\alpha)D/2$.
\end{proposition}

\begin{proof}
\emph{Four elements.} Let $\varphi\colon\SU(2)\to G$ be the homomorphism of
the $\SU(2)$ subgroup of a root, and $z_1,\dots,z_4$ the tetrahedral
quaternions of Proposition~\ref{prop:tetra}. For $k\ne l$ the quaternion
$z_kz_l^{-1}$ has real part $\langle z_k,z_l\rangle=-\frac13$; unit
quaternions with equal real parts are conjugate in $\SU(2)$, so the twelve
elements $\varphi(z_kz_l^{-1})$ are conjugate in $G$, and by bi-invariance
$\delta(\varphi(z_k),\varphi(z_l))=d_*$ for all $k\ne l$, with one number
$d_*$. If $d_*=0$, then $\varphi(z_kz_l^{-1})$ lies in $\ker\rho$, a proper
normal subgroup of the simple group $G$ and therefore central; it then
commutes with $\varphi(\SU(2))$, so it is central there, and $z_kz_l^{-1}$
lies in $\{\pm1\}\ker\varphi\subset\{\pm1\}$, which its real part $-\frac13$
excludes. So $d_*>0$.

\emph{The two bounds.} Put $g(x)=\varphi(z_k)$ when the residue of $x$ lies
in $X_k$. The proof of Proposition~\ref{prop:tetra} applies word for word:
$Q^g$ equals $1$ on $F$ and on every plaquette, $\delta(1,Q^g_e)=d_*$ on
every active link, and $W_1^{d_V}(\gamma^1_V,\gamma_V(\cdot\mid Q^g))\le
\alpha d_*|V|$. Simultaneous conjugation of the links of $V$ preserves
$\gamma^1_V$, so the mean $\int\rho(Q_i)\,d\gamma^1_V$ commutes with
$\rho(G)$, and by Schur's lemma it is $c_iI$ with $c_i=d^{-1}\int\Tr\rho(Q_i)
\,d\gamma^1_V$. Its mean under $\gamma_V(\cdot\mid Q^g)$ is $c_i\rho(Q^g_i)$.
With matrices $W_i$ of Hilbert--Schmidt norm $\kappa^{-1/2}$ chosen so that
$\operatorname{Re}\Tr(W_i^*c_i(\rho(Q^g_i)-I))=|c_i|\,\delta(1,Q^g_i)$, the
function $f(Q)=\sum_i\operatorname{Re}\Tr(W_i^*\rho(Q_i))$ is $1$-Lipschitz
for $d_V$, and Kantorovich duality gives $W_1^{d_V}\ge d_*\sum_i|c_i|$.
Hence $\sum_i|c_i|\le\alpha|V|$, the first inequality.

\emph{Comparison with Haar measure.} Since $\kappa\,\delta(1,q)^2=2d-2
\operatorname{Re}\Tr\rho(q)$ and $\int_G\Tr\rho(q)\,dq=0$ for a nontrivial
irreducible $\rho$, $\int_G\delta(1,q)^2dq=2d/\kappa$, while $\int\delta(1,
Q_i)^2d\gamma^1_V=2d(1-\operatorname{Re}c_i)/\kappa\ge2d(1-|c_i|)/\kappa$.
Averaging gives the second inequality. Finally $\kappa D^2\le4d$, because
$\|\rho(p)-\rho(q)\|_{\mathrm{HS}}\le2\sqrt d$, so $\delta\ge\delta^2/D$
gives $\varepsilon_V\ge2d(1-\alpha)/(\kappa D)\ge(1-\alpha)D/2$.
\end{proof}

For $\SU(N)$ with the Hilbert--Schmidt distance this improves the constant
$\frac13$ of Theorem~\ref{thm:cubeneeds} to $\frac12$, and for $\SU(3)$, where
$D^2=9$ and the Haar mean of $\delta^2$ is $6$, to $\frac23$: in a cube with
the identity outside, $D(n,\alpha)$ leaves the gauge-fixed links at least the
fraction $1-\alpha$ of the disorder of independent Haar-distributed links.

The size $\beta_0(n,\alpha)$ in Corollary~\ref{cor:cubefails} comes from a
compactness argument. For $\SU(2)$ it can be made explicit, and then reads as
a lower bound on the side of any cube that satisfies the condition.

\begin{proposition}\label{prop:cubesize}
Let $G=\SU(2)$ with the chordal metric, so that $D=2$, let $b=\beta_W\ge\frac19$,
let $n\ge2$ be even and put $L(b)=1+\log24+\frac32\log(9b)$. Then
\[
\frac1{|V|}\sum_{e\in V}\int\delta(1,Q_e)^2\,d\gamma^1_V\le
\frac{n^2(n+2)(2n+1)\,L(b)}b ,
\]
so $\varepsilon_V(\beta)^2$ is at most the same quantity. Consequently, if
$D(n,\alpha)$ holds at $b$, then
\[
n^4\ge\frac{2(1-\alpha)\,b}{5\,L(b)} .
\]
\end{proposition}

\begin{proof}
Put $m=n/2$. Under $\gamma^1_V$ every link outside $V$ equals $1$: the links
of $F$ always, the others by the choice of exterior. A plaquette that does
not meet $V$ therefore has plaquette variable $1$.

\emph{Links as loops.} Let $e=(x,\mu)\in V$, $y=x+e_\mu$, $\sigma=\sigma(x)$
and $\tau=\sigma(y)$. The directions $\sigma,\tau,\mu$ are distinct:
$\sigma\ne\mu$ because $e$ is active; $\tau\ne\mu$ because otherwise the line of
$F$ through $y$ would contain $x$, and the lines of $F$ are disjoint; and
$\tau\ne\sigma$ by Table~\ref{tab:sigma}, in which $\sigma(x+e_\mu)\ne\sigma(x)$
whenever $\mu\ne\sigma(x)$. Since $0\le x_\sigma<n$, one of $n-x_\sigma$ and
$x_\sigma+1$ is at most $m$; call it $s$ and let $\epsilon=\pm1$ be the sign
for which $x'=x+s\epsilon e_\sigma$ has $\sigma$-coordinate outside $[0,n)$.
Choose $t\le m$ and $\epsilon'$ in the same way for $y$ and $\tau$ (note
$y_\tau=x_\tau$). Let $R_1$ be the $s$ plaquettes of the rectangle with corners
$x$, $x'$, $x'+e_\mu$, $y$ in the plane $\{\sigma,\mu\}$, and $R_2$ the $st$
plaquettes of the rectangle with corners $y$, $x'+e_\mu$,
$x'+e_\mu+t\epsilon'e_\tau$, $y+t\epsilon'e_\tau$ in the plane $\{\sigma,\tau\}$.
The union $R(e)=R_1\cup R_2$ is a disc, and its boundary runs from $x$ along
the line of $F$ through $x$ to $x'$, then to $x'+e_\mu$, along $e_\tau$ to
$x'+e_\mu+t\epsilon'e_\tau$, along $e_\sigma$ to $y+t\epsilon'e_\tau$, back
along the line of $F$ through $y$ to $y$, and over $e$ to $x$. The links of the
first and fifth pieces lie in $F$. The links of the second and third pieces
have base points with $\sigma$-coordinate $x'_\sigma\notin[0,n)$, and those of
the fourth have base points with $\tau$-coordinate outside $[0,n)$; none of
them lies in $V$. So the holonomy of the boundary of $R(e)$ is $Q_e^{\pm1}$.
Adding the plaquettes of a disc one at a time along its boundary shows that
this holonomy is a product of conjugates of the plaquette variables
$(Q^F_p)^{\pm1}$, $p\in R(e)$, one for each plaquette. By bi-invariance and the
triangle inequality,
\[
\delta(1,Q_e)\le\sum_{p\in R(e)}\delta(1,Q^F_p),\qquad |R(e)|=s(t+1)\le
m(m+1).
\]

\emph{Multiplicity.} If a plaquette $p$ lies in $R_2(e)$, its plane is
$\{\sigma,\tau\}$, $\mu$ is one of the two other directions, and the base point
of $p$ is $y+ae_\sigma+ce_\tau$ with $-m\le a,c\le m-1$. Given $p$, there are
two ways to name the directions of its plane, two choices of $\mu$ and $(2m)^2$
of $(a,c)$, and they determine $y$, hence $e$; so $p$ lies in at most $16m^2$
of the sets $R_2(e)$. Likewise $p\in R_1(e)$ forces its plane to be
$\{\sigma,\mu\}$ and its base point to be $x+ae_\sigma$ with $-m\le a\le m-1$,
which leaves at most $4m$ links $e$. Every plaquette therefore lies in at most
$16m^2+4m=4n^2+2n$ of the discs $R(e)$.

\emph{The energy.} For the chordal metric $\delta(1,q)^2=2-\ReTr q$. Let
$S=\sum_{p\cap V\ne\emptyset}\delta(1,Q^F_p)^2$; then $\gamma^1_V$ has density
$e^{-bS/2}/Z$ with $Z=\int e^{-bS/2}$, the integral over $\SU(2)^V$ with Haar
measure. The function $t\mapsto\log\int e^{-tS}$ is convex and vanishes at
$t=0$, so its derivative at $t=b/2$, which is $-\int S\,d\gamma^1_V$, is at least
$2\log Z/b$. A plaquette that meets $V$ contains at most three links of $V$ and
the other links are $1$, so $\delta(1,Q^F_p)^2\le3\sum_{e\in p\cap V}
\delta(1,Q_e)^2$; every link lies in six plaquettes, so
$S\le18\sum_{e\in V}\delta(1,Q_e)^2$ and $Z\ge I^{|V|}$ with
$I=\int e^{-9b\,\delta(1,q)^2}dq$. The chordal distance is at most the geodesic
one, and the geodesic ball of radius $r=(9b)^{-1/2}\le1$ has measure greater
than $r^3/24$ (proof of Proposition~\ref{prop:slowline}), so $I\ge
e^{-1}(9b)^{-3/2}/24$ and
\[
\int S\,d\gamma^1_V\le\frac{2|V|\,L(b)}b .
\]

\emph{Conclusion.} The Cauchy--Schwarz inequality inside each disc squares
the loop bound:
\[
\begin{aligned}
\delta(1,Q_e)^2&\le|R(e)|\sum_{p\in R(e)}\delta(1,Q^F_p)^2\\
&\le m(m+1)\sum_{p\in R(e)}\delta(1,Q^F_p)^2 .
\end{aligned}
\]
Summing over
$e\in V$ and using the multiplicity,
\[
\sum_{e\in V}\delta(1,Q_e)^2\le m(m+1)(4n^2+2n)\,S
=\frac{n^2(n+2)(2n+1)}2\,S ,
\]
and integrating against $\gamma^1_V$ gives the first bound; the bound on
$\varepsilon_V$ follows by the Cauchy--Schwarz inequality. If $D(n,\alpha)$
holds, Proposition~\ref{prop:tetra} gives $2(1-\alpha)\le
n^2(n+2)(2n+1)L(b)/b$, and $(n+2)(2n+1)\le5n^2$ for $n\ge2$.
\end{proof}

The loops and their multiplicity use nothing of $\SU(2)$ but the
bi-invariance of $\delta$, and the energy uses only the form of the action and
the measure of small balls. The bound therefore holds for every $\SU(N)$,
with the same power of $n$.

\begin{proposition}\label{prop:cubesizeN}
Let $G=\SU(N)$, $N\ge2$, with the weight $\exp(\frac{b}N\sum_p\ReTr Q_p)$,
$b=\beta_W\ge N/9$, and the Hilbert--Schmidt distance
$\delta(p,q)=\|p-q\|_{\mathrm{HS}}$. Let $n\ge2$ be even and put
\[
L_N(b)=1+\frac{N^2-1}2\log(81\pi^2b)+N(N-1)\log\frac{12}{11} .
\]
Then
\[
\frac1{|V|}\sum_{e\in V}\int\delta(1,Q_e)^2\,d\gamma^1_V\le
\frac{N\,n^2(n+2)(2n+1)\,L_N(b)}b .
\]
Consequently, if $D(n,\alpha)$ holds at $b$, then
\[
n^4\ge\frac{2(1-\alpha)\,b}{5\,L_N(b)} .
\]
\end{proposition}

\begin{proof}
\emph{Loops.} The discs $R(e)$ of the proof of
Proposition~\ref{prop:cubesize} and the bound $4n^2+2n$ on their multiplicity
do not depend on the group, and the loop bound uses only bi-invariance and the
triangle inequality. With $S=\sum_{p\cap V\ne\emptyset}\delta(1,Q^F_p)^2$ the
same Cauchy--Schwarz step gives
$\sum_{e\in V}\delta(1,Q_e)^2\le\frac12n^2(n+2)(2n+1)\,S$.

\emph{The energy.} Since $\delta(1,q)^2=2N-2\ReTr q$, the measure $\gamma^1_V$
has density $e^{-bS/(2N)}/Z$ with respect to Haar measure. As in the proof of
Proposition~\ref{prop:cubesize}, the convexity of $t\mapsto\log\int e^{-tS}$
gives $\int S\,d\gamma^1_V\le2N\log(1/Z)/b$, and $S\le18\sum_{e\in V}
\delta(1,Q_e)^2$ gives $Z\ge I^{|V|}$ with $I=\int e^{-9b\,\delta(1,q)^2/N}dq$.

\emph{Small balls.} Give $\mathfrak{su}(N)$ the inner product
$\Tr(X^*Y)$ and $\SU(N)$ the corresponding bi-invariant metric, of volume
$v_N$. In exponential coordinates the Riemannian measure is $j(X)\,dX$, where
$dX$ is Lebesgue measure and
\[
j(X)=\Bigl|\det\frac{1-e^{-\operatorname{ad}X}}{\operatorname{ad}X}\Bigr|
=\prod_{k<l}\Bigl(\frac{\sin(\varphi_{kl}/2)}{\varphi_{kl}/2}\Bigr)^2
\]
if $X$ has eigenvalues $i\theta_1,\dots,i\theta_N$ and
$\varphi_{kl}=\theta_k-\theta_l$~\cite[Ch.~II,
Thm.~1.7]{Hel01}; in particular $j\le1$. Every $q\in\SU(N)$ is conjugate to a
diagonal matrix with entries $e^{i\psi_k}$, $-\pi\le\psi_k<\pi$; then
$\sum_k\psi_k=2\pi k_0$ with $|k_0|\le N/2$, and changing $|k_0|$ of the
$\psi_k$ by $\mp2\pi$ gives angles $\theta_k$ with sum zero and
$|\theta_k|\le3\pi$. So $q=e^X$ with $X\in\mathfrak{su}(N)$ and
$\|X\|_{\mathrm{HS}}\le3\pi\sqrt N$, and
$v_N\le\omega_{N^2-1}(3\pi\sqrt N)^{N^2-1}$, where $\omega_k$ is the volume
of the unit ball of $\R^k$. Now let $\|X\|_{\mathrm{HS}}\le r\le1$. The
eigenvalues have $|\theta_k|\le1<\pi$, so $\exp$ is injective on this ball;
$\delta(1,e^X)^2=\sum_k|e^{i\theta_k}-1|^2\le\|X\|_{\mathrm{HS}}^2$; and
$|\varphi_{kl}|/2\le(\theta_k^2+\theta_l^2)^{1/2}/\sqrt2\le2^{-1/2}$, so each
factor of $j(X)$ is at least $(1-\frac1{12})^2$ because $\sin x/x\ge1-x^2/6$.
Dividing by $v_N$, the Haar measure of $\{q:\delta(1,q)\le r\}$ is at least
\[
\Bigl(\frac{11}{12}\Bigr)^{N(N-1)}\frac{\omega_{N^2-1}r^{N^2-1}}{v_N}\ge
\Bigl(\frac{11}{12}\Bigr)^{N(N-1)}\Bigl(\frac r{3\pi\sqrt N}\Bigr)^{N^2-1}.
\]
With $r=(N/9b)^{1/2}\le1$ this gives $I\ge e^{-1}$ times the right-hand side,
and since $3\pi\sqrt N/r=9\pi\sqrt b$, $\log(1/I)\le L_N(b)$. Hence
$\int S\,d\gamma^1_V\le2N|V|L_N(b)/b$, and the first bound follows from the
loops.

\emph{Conclusion.} Proposition~\ref{prop:fourcolours} with the defining
representation and $\kappa=1$, for which the Haar mean of $\delta(1,q)^2$ is
$2N$, gives $2N(1-\alpha)\le N\,n^2(n+2)(2n+1)L_N(b)/b$ when $D(n,\alpha)$
holds, and $(n+2)(2n+1)\le5n^2$.
\end{proof}

For every $N$, a cube on which the condition holds therefore has side at
least of order $(\beta_W/\log\beta_W)^{1/4}$, with a constant that depends on
$N$ only through $L_N$, which grows like $\frac{N^2}2\log\beta_W$.

The cube condition is a statement about strong coupling at its own scale,
and this persists under the perturbations of
Proposition~\ref{prop:cubeopen} when they respect the gauge. Call $(w_X)$
\emph{gauge invariant} if $w_X(Q^h)=w_X(Q)$ for every function $h$ on the
sites that is constant on every line of $F$, where
$Q^h_{(x,\mu)}=h(x)Q_{(x,\mu)}h(x+e_\mu)^{-1}$. Such transformations keep
the links of $F$ equal to $1$, so they act on $G^A$, and the restriction to
the gauge of an action invariant under all gauge transformations is gauge
invariant in this sense. Write $\varepsilon^W_V$ for $\varepsilon_V$ with
$\gamma^W_V(\cdot\mid1)$ in place of $\gamma^1_V$.

\begin{proposition}\label{prop:smallfield}
Let $(w_X)$ be as in Proposition~\ref{prop:cubeopen} and gauge invariant,
let $n=2m$, and suppose that $D^W(n,\alpha)$ holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\varepsilon^W_V\ge(1-\alpha)D/3$.
\item If $\eta\ge0$, $0\le\kappa\le1$, and the event that
$\delta(1,Q^F_p)\le\eta$ for every plaquette $p$ that meets $V$ has
probability at least $1-\kappa$ under $\gamma^W_V(\cdot\mid1)$, then
\[
m(m+1)\,\eta+\kappa D\ge\frac{(1-\alpha)D}3 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The proof of Theorem~\ref{thm:cubeneeds} uses the action only through
the identity $\gamma_V(\cdot\mid Q^g)=\Phi_*\gamma^1_V$ and through the
coefficients $C_{V,j}$. The function $g$ of that proof is constant on every
line of $F$, so the gauge transformation by $g$ leaves every $w_X$
unchanged, as it leaves every plaquette trace, and the same identity holds
for $\gamma^W_V$. Only finitely many links outside $V$ enter $\gamma^W_V$,
because the sets $X$ have bounded diameter, so the upper bound holds with
$C^W_{V,j}$ and $K^W_c$ in place of $C_{V,j}$ and $K_c$; the lower bound is
unchanged.

(ii) Under $\gamma^W_V(\cdot\mid1)$ every link outside $V$ equals $1$, so a
plaquette that does not meet $V$ has variable $1$. The loop bound of the
proof of Proposition~\ref{prop:cubesize}, which uses only the bi-invariance
of $\delta$, gives $\delta(1,Q_e)\le\sum_{p\in R(e)}\delta(1,Q^F_p)\le
m(m+1)\eta$ for every $e\in V$ on the event of the statement, and
$\delta(1,Q_e)\le D$ off it. Averaging over $e\in V$ and integrating,
$\varepsilon^W_V\le m(m+1)\eta+\kappa D$, and (i) completes the proof.
\end{proof}

In the small-field region of a gauge-covariant block renormalisation the
blocked plaquette variables lie within a distance $\eta$ that tends to zero
with the running coupling, and large fields have small probability
$\kappa$. If $\kappa<(1-\alpha)/3$, part (ii) allows the cube condition on
the blocked lattice only when $m(m+1)\ge x$, where
$x=((1-\alpha)/3-\kappa)D/\eta$, so the side must grow like $\eta^{-1/2}$.
On such a cube $N_n=m^4\ge x^2/4$, and since $\alpha'\ge\alpha+96s\Omega$,
Proposition~\ref{prop:cubeopen} gives $\alpha'<1$ only for
\[
\begin{split}
\varepsilon&<\frac{1-\alpha}{4608\,sMD\,N_n}\\
&\le\frac{(1-\alpha)\,\eta^2}{1152\,sMD^3\bigl((1-\alpha)/3-\kappa\bigr)^2},
\end{split}
\]
which is of order $\eta^2$. At a fixed side the condition is therefore a
statement about strong coupling, and a renormalisation argument has to carry
the blocked theory out of the small-field regime before the condition can
be checked. That passage, at a running coupling of order one, is the step
that remains open.

The next statement shows that the cube condition separates a theory with a
massless photon from the expected behaviour of $\SU(N)$: for the compact
abelian theory in its Coulomb phase it fails at every scale. Let $G=\U(1)$
with the chordal metric, $D=2$, and replace the Wilson weight by the
Villain weight
\[
\varphi_\beta(\theta)=\sum_{k\in\Z}e^{-\beta(\theta+2\pi k)^2/2},
\]
so that the measure of a box $\Lambda$ has density proportional to
$\prod_{p\in P(\Lambda)}\varphi_\beta(\theta_p)$, where $e^{i\theta_p}$ is
the plaquette variable. Define $\gamma^F$, $C_{V,j}$, $K_c$ and $D(n,\alpha)$
as before with $\varphi_\beta$ in place of the Wilson weight.

\begin{proposition}\label{prop:coulomb}
There is $\beta_0$ such that for the Villain theory at every $\beta>\beta_0$
the condition $D(n,\alpha)$ fails for every even $n\ge2$ and every
$\alpha<1$. In particular, for couplings $\beta_k\to\infty$ and any even
$n_k$, the hypothesis of Theorem~\ref{thm:transfer} fails for this theory.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:gaugefix}, Proposition~\ref{prop:state}(i)--(iii) and (v),
Lemma~\ref{lem:comparison}, Corollary~\ref{cor:decay} and
Lemma~\ref{lem:dscomparison} use the Wilson weight only as a positive
continuous class function of the plaquette variable, with one exception:
the Doeblin bound in Lemma~\ref{lem:dscomparison}(a), which for the Villain
weight reads that each single-link density is at least
$(\min\varphi_\beta/\max\varphi_\beta)^6>0$ times its maximum. Suppose that
$D(n,\alpha)$ holds. As in the proof of Theorem~\ref{thm:onescale}, the limit
$\omega(O)=\lim W_\Lambda(O)$ of the measures of boxes with free boundary
conditions then exists along every sequence of boxes exhausting $\Z^4$, and
for gauge-invariant local $O,O'$ with $O$ Lipschitz in each link,
\[
|\Cov_\omega(O,O')|\le\|O'\|_\infty L_O\,
\frac{D(1+c_ne^{\lambda\rho_n})}{1-\theta}\,|S_{O'}|\,
e^{-\lambda\dist(O,O')}
\]
for every $\lambda>0$ with $\theta=\alpha e^{\lambda\rho_n}<1$, where $L_O$
is a Lipschitz constant of $O$ and $S_{O'}$ the support of $O'$.

Put $\Psi_p=\varphi_\beta'(\theta_p)/\varphi_\beta(\theta_p)$; up to the factor
$-\mathbf i$ this is the lattice field strength of Fr\"ohlich and
Spencer~\cite[Sect.~2]{FS82} for the Villain action. It is real, odd and
smooth in $\theta_p$, so it is gauge invariant, local and Lipschitz in each
of its four links, with constants that do not depend on $p$, and
$\omega(\Psi_p)=0$ by the symmetry $\theta\mapsto-\theta$. The bound above
gives $\sum_{p'}|\omega(\Psi_p\Psi_{p'})|<\infty$, the sum over the
plaquettes $p'$ parallel to $p$. The state of~\cite{FS82} is the limit of
the same free-boundary measures over boxes, which is $\omega$. Fr\"ohlich
and Spencer prove, for $\beta$ larger than some $\beta_0$, that the Fourier
transform of the two-plaquette function of the field strength is
discontinuous at zero momentum, so that this sum is
infinite~\cite[Sect.~2]{FS82}; see also~\cite{Gut80}. This contradiction
proves the first statement, and the second follows because $\beta_k>\beta_0$
for all large $k$.
\end{proof}

At large $\beta$ the plaquette variables of the abelian theory are
Gaussian to leading order, as are those of $\SU(N)$, and every property of
the action used in this paper (compactness, locality, positivity and
smoothness of the weight, reflection positivity, the forest gauge) is shared
by the two theories. A proof of (D) along the continuum tuning therefore has
to use the non-abelian structure of $G$; Proposition~\ref{prop:coulomb}
holds at every cube size, so letting the side grow with $\beta$, which
Corollary~\ref{cor:cubefails} already requires, does not remove the need.
Fr\"ohlich and Spencer indicate how their result extends to the Wilson
action without giving the details~\cite[Sect.~2]{FS82}, so the
proposition is stated for the Villain action only.

\begin{remark}\label{rem:fluxloop}
The proof loses the area of a disc, of order $n^2$, in passing from plaquettes
to links, and on loops that loss is of the right order. On the periodic
lattice $(\Z/L\Z)^4$ with $L$ even and coordinates $0\le x_j<L$, let
$\phi=4\pi/L^2$, $q(\theta)=\cos\theta+\mathbf i\sin\theta$, and put
$U_{(x,2)}=q(\phi x_1)$, $U_{(x,1)}=q(-\phi Lx_2)$ when $x_1=L-1$, and $U=1$ on
every other link. Every plaquette of the plane $\{1,2\}$ equals $q(\phi)$,
including those on the seam $x_1=L-1$ and at the corner $x_1=x_2=L-1$, where
the angle is $\phi-4\pi$; all other plaquettes equal $1$. So every plaquette
variable lies within $\phi$ of the identity, while the boundary of the square
$[0,L/2]^2$ of the plane $\{1,2\}$ has holonomy $q(\phi L^2/4)=-1$, at the
largest possible distance $D=2$, against the bound $\phi L^2/4=\pi$ given by
the disc. Every staple sum of this configuration is parallel to its link, so
it is a stationary point of the Wilson action, and gradient
flow~\cite{Lus10} does not change it. Plaquette variables within $O(n^{-2})$
of the identity therefore do not force loops of length $n$ near the identity,
and an argument of the kind above that places gauge-fixed links near the
identity needs plaquette bounds of order $o(n^{-2})$.
\end{remark}

Up to the factor $L(b)^{1/2}$ the rate $b^{-1/2}$ of
Proposition~\ref{prop:cubesize} is the right one, and the lower bound below
holds for every $n$ and every exterior.

\begin{proposition}\label{prop:epslower}
Let $G=\SU(2)$ with the chordal metric and $b=\beta_W>0$. For every Gibbs
specification of the gauge-fixed theory, every active link $e$ and every
configuration of the other links, the conditional law of $Q_e$ satisfies
\[
\int\delta(1,Q_e)\,d\mu_e\ge\frac1{9\max(6b,1)^{1/2}} .
\]
In particular $\varepsilon_V(\beta)\ge\frac19\max(6b,1)^{-1/2}$ for every
$n$; at every fixed $n$, $\varepsilon_V(\beta)$ lies between constant
multiples of $b^{-1/2}$ and $(L(b)/b)^{1/2}$.
\end{proposition}

\begin{proof}
Write $\langle\cdot,\cdot\rangle$ for the Euclidean product of quaternions,
so that $\ReTr q=2\langle q,1\rangle$. The six plaquettes that contain $e$
contribute $\exp(b\langle Q_e,W_p\rangle)$ to the conditional density, with
$|W_p|=1$; so $\mu_e$ has density $e^{\langle u,v\rangle}/Z(|v|)$ with respect
to normalised Haar measure, for some $v$ with $a=|v|\le6b$. Put
$a'=\max(a,1)$ and $\eta=a'^{-1/2}\le1$. On the geodesic ball of radius $\eta$
about $v/|v|$ the exponent is at least $a(1-\eta^2/2)\ge a-\frac12$, and that
ball has measure greater than $\eta^3/24$ (proof of
Proposition~\ref{prop:slowline}); hence $Z(a)\ge e^{a-1/2}\eta^3/24$ and the
density is at most $24e^{1/2}a'^{3/2}$ (for $a<1$ directly, since $Z\ge1$ by
Jensen's inequality). A chordal ball of radius $r$ is a geodesic ball of
radius $\theta$ with $2\sin(\theta/2)=r$, so $\theta\le\pi r/2$, and its
measure is $(\theta-\sin\theta\cos\theta)/\pi\le2\theta^3/(3\pi)\le\pi^2r^3/12$
(Lemma~\ref{lem:haarsu2}).
With $r=\frac29a'^{-1/2}$,
\[
\mu_e\bigl(\delta(1,Q_e)<r\bigr)\le24e^{1/2}a'^{3/2}\,\frac{\pi^2r^3}{12}
=2e^{1/2}\pi^2\Bigl(\frac29\Bigr)^3<\frac12 ,
\]
so the mean of $\delta(1,Q_e)$ is at least $r/2=\frac19a'^{-1/2}$. Averaging
over $e\in V$ and over the configuration gives the bound on $\varepsilon_V$.
\end{proof}

Along the continuum tuning Theorem~\ref{thm:cubeneeds} says the following.
If (D) holds, then in a cube of fixed physical size $\ell$ with the identity
outside, the forest-gauge variables stay on average at distance at least
$(1-\alpha)D/3$ from the identity, and at least $1-\alpha$ for $\SU(2)$, at
every spacing. This is not a
contradiction: $n=\ell/a$ grows like $1/a$, while asymptotic freedom makes
$\beta(a)$ grow only like $\log(1/a)$, and the corollary concerns fixed $n$.
The size bound of Proposition~\ref{prop:cubesize} is likewise met along the
tuning, since its right side grows only like $\log(1/a)$.
It turns the hypothesis of Remark~\ref{rem:cubeheuristic}, that the
gauge-fixed links decorrelate on the scale of the cube, into a necessary
condition: (D) requires the forest-gauge variables to be disordered at a
fixed physical scale. For gauge-invariant observables of a massive theory
that disorder is clustering; for the gauge-fixed variables it is not proved.

The last statement concerns the following strategy: control the
conditional law of one line of links, given everything else, uniformly in
the configuration around it, and assemble the cube from lines. Fix a site
$x$, let $s=\sigma(x)$ and $\mu\ne s$, and let $c_k=(x+ke_s,\mu)$, $k\in\Z$.
All $c_k$ are active, since $\sigma$ is constant along the line through $x$.

\begin{proposition}\label{prop:slowline}
Let $G=\SU(2)$, identified with the unit quaternions, and $b=\beta_W\ge1$.
There is a configuration of the active links outside $\{c_k\}$, independent
of $b$, for which the conditional law of $(Q_{c_k})_k$ has a ten-step
transfer operator, similar to a positive self-adjoint operator $K_b$ on
$L^2(S^3)$ with simple top eigenvalue $\Lambda_b$, whose gap satisfies
\[
0<1-\frac{\Lambda_{b,1}}{\Lambda_b}\le e^{20}\,24^{10}\,b^{15}\,e^{-b/1280},
\]
where $\Lambda_{b,1}$ is the next point of the spectrum.
\end{proposition}

\begin{proof}
\emph{The interactions.} By Lemma~\ref{lem:structure}(iii), $c_k$ lies in
two plaquettes of the plane $\{\mu,s\}$, which contain $c_{k-1}$ or
$c_{k+1}$, the link $(x+ke_s,s)$ or $(x+(k-1)e_s,s)$ of $F$, and an active
twist link of direction $s$; and in four plaquettes of the planes
$\{\mu,t\}$ and $\{\mu,\rho\}$, each containing $c_k$, one link of $F$ and
two active links not on the line. The four plaquettes at $c_k$ lie in the
hyperplane of $s$-coordinate $x_s+k$, so these plaquettes at different $k$
share no link; two plaquettes through $c_k$ share no other link; and their
links have directions other than $s$, so they are not twists. Set every
twist to $1$; then the plaquette at $x+ke_s$ in the plane $\{\mu,s\}$
contributes $b\ip{q_k}{q_{k+1}}$ to the exponent, with $q_k=Q_{c_k}$. In each
of the four other plaquettes at $c_k$ set one of its two links to $1$ and the
other to $X$; after a cyclic rotation and possibly an inversion the plaquette
variable is $q_kX^{\pm1}$ or $q_k^{-1}X^{\pm1}$, and since $\operatorname{Re}
(q\bar u)=\operatorname{Re}(\bar qu)=\ip qu$ for unit quaternions, $X$ can be
chosen so that the plaquette contributes $b\ip{q_k}u$ for any prescribed unit
vector $u$. Every other active link is set to $1$. Four unit vectors add up
to any vector of length at most $4$ (two copies each of $t\pm(1-|t|^2)^{1/2}
\nu$ with $t=v/4$ and $\nu\perp t$ a unit vector), so the conditional density
of the line is proportional to $\exp\bigl(b\sum_k\ip{q_k}{q_{k+1}}+\sum_k\ip
{h_k}{q_k}\bigr)$ for any fields $h_k$ with $|h_k|\le4b$.

\emph{The fields.} Let $a=\frac12$, $c=\frac{\sqrt3}2$, let $e_1,\dots,e_4$ be
the standard basis of $\R^4$, and let $r_k$ have period ten with
$(r_0,\dots,r_9)=a(e_1,-e_1,e_2,-e_2,e_3,-e_3,e_3,-e_2,e_2,-e_1)$. Put
$h_k=b(2r_k-r_{k-1}-r_{k+1})$, so $|h_k|\le4ab=2b$, and the configuration is
independent of $b$ because $h_k/b$ is. With $v_k=q_k-r_k$ and
$|q_k|=1$, $|r_k|=a$, summation by parts gives, over $0\le k\le9$,
\[
\begin{split}
\frac12\sum_k|v_{k+1}-v_k|^2&=\sum_k\bigl(1-\ip{q_k}{q_{k+1}}\bigr)
-\frac1b\sum_k\ip{h_k}{q_k}\\
&\quad+\frac12\sum_k|r_{k+1}-r_k|^2+B(q_0)-B(q_{10}),
\end{split}
\]
with $B(q)=\ip q{r_0-r_9}$. The boundary terms only conjugate the ten-step
transfer kernel by a multiplication operator, so up to similarity it is
\[
K_b(x,y)=\int_{(S^3)^9}\exp\Bigl(-\frac b2\sum_{k=0}^9|v_{k+1}-v_k|^2\Bigr)
dq_1\cdots dq_9,
\]
with $q_0=x$, $q_{10}=y$ and normalised Haar measure. The sequence $r_0,\dots,r_{10}$ is a
palindrome, so $K_b=B_bB_b^*$ for the five-step kernel $B_b$; $K_b$ is
compact, positive and self-adjoint with a continuous positive kernel, its top
eigenvalue $\Lambda_b$ is simple, and its eigenfunction $\psi_b>0$ is even
under the reflection $x_4\mapsto-x_4$, which commutes with $K_b$.

\emph{A barrier.} Let $E=\frac12\sum_{k=0}^9|v_{k+1}-v_k|^2$ and suppose
that $(q_0)_4\ge0\ge(q_{10})_4$ and $E\le\frac1{1280}$. Put $\Delta=
(20E)^{1/2}\le\frac18$ and $w=v_0$; by Cauchy--Schwarz $|w-v_k|\le\Delta$ for
all $k$, and $0\le w_4\le\Delta$ because the $r_k$ have no fourth coordinate.
From $|v_k+r_k|=1$, $\bigl||w+r_k|^2-1\bigr|\le\Delta(2+\Delta)=:\eta$ for
$0\le k\le5$. The pairs $r_k=\pm ae_l$ give $|w_l|\le\eta/(2a)=\eta$ for
$l=1,2,3$ and $|w|^2\ge\frac34-\eta$, so $\frac34\le3\eta^2+\Delta^2+\eta\le
3(\frac{17}{64})^2+\frac1{64}+\frac{17}{64}=\frac{2019}{4096}$, a contradiction.
Hence $K_b(x,y)\le e^{-b/1280}$ whenever $x_4\ge0\ge y_4$.

\emph{The top eigenvalue.} Let $\epsilon=b^{-1/2}$. The geodesic ball of
radius $\epsilon\le1$ in $S^3$ has normalised measure $\frac2\pi\int_0^\epsilon
\sin^2\theta\,d\theta\ge\frac{8\epsilon^3}{3\pi^3}>\frac{\epsilon^3}{24}$. If
each $q_k$ lies in the ball of radius $\epsilon$ about $r_k+ce_4$, then
$|v_k-ce_4|\le\epsilon$ and $E\le20\epsilon^2$, so the integrand is at least
$e^{-20}$. Testing $K_b$ on the normalised indicator of the ball about
$r_0+ce_4$ gives $\Lambda_b\ge e^{-20}(\epsilon^3/24)^{10}=e^{-20}24^{-10}
b^{-15}$.

\emph{The gap.} Let $\phi(x)=\operatorname{sign}(x_4)\psi_b(x)$, a unit vector
orthogonal to $\psi_b$. Then
\[
\begin{split}
\Lambda_b-\ip\phi{K_b\phi}&=4\int_{x_4>0>y_4}\psi_b(x)K_b(x,y)\psi_b(y)\,dx\,dy\\
&\le e^{-b/1280},
\end{split}
\]
because $\int_{x_4>0}\psi_b\le\frac12$ by Cauchy--Schwarz. By the
variational principle $\Lambda_{b,1}\ge\ip\phi{K_b\phi}$, and dividing by the
lower bound on $\Lambda_b$ proves the estimate; the gap is positive because
$\Lambda_b$ is simple.
\end{proof}

The exterior of Proposition~\ref{prop:slowline} is legal at every coupling,
so a bound on the conditional law of single lines that is uniform in the
exterior cannot be better than $e^{-b/1280}$ up to powers of $b$, and an
argument of this kind cannot give (D) along the tuning. A proof of (D) has to
use what such a bound discards: the joint resampling of the transverse links
inside the cube, which the averaged coefficients $C_{V,j}$ retain, or the
smallness of the probability of such exteriors under the Wilson measure.

\subsection{The limit at separated points}\label{ssec:limitE}

This subsection treats (E) for local fields without flow, under the
averaged condition of Theorem~\ref{thm:avgtransfer}. Two features separate
it from Sec.~\ref{ssec:osaxioms}. A local field without flow is covariant
under the whole hypercubic group $B_4$, so reflection positivity and the gap
pass from the time direction to every coordinate direction; the limit then
clusters in every direction at the rate $m_*$ without the tree bounds
(Theorem~\ref{thm:limitEsep}(v)), and by
Proposition~\ref{prop:rotations}(iv) one rotation of infinite order gives
$\mathrm O(4)$. On the other hand, asymptotic freedom predicts for the action density a
two-point function of order $|x-y|^{-8}$ at short distance, up to
logarithms (the discussion after Proposition~\ref{prop:growth}), and such a
two-point function is incompatible with the moment bound (M) at coinciding supports
(Proposition~\ref{prop:limitEsing}). The moment bound is therefore posed
for separated supports, on which it determines distributions on the
complement of the coinciding points (Theorem~\ref{thm:limitEsep}(i)). The
Schwinger functions of~\cite{OS73} are defined on test functions that
vanish, with all their derivatives, where two arguments coincide.

Throughout, the hypothesis of Theorem~\ref{thm:avgtransfer} holds,
$\omega_k$ is the torus limit there and $m_*=16\varpi/(625e^2\ell)$. By
Corollary~\ref{cor:avggap}, $\omega_k$ is invariant under translations and
$B_4$, reflection positive for the reflections in coordinate hyperplanes
through sites and bisecting links, and its transfer matrix $\mathbb T_k$ has
spectrum on $\Omega_k^\perp$ in $[0,e^{-m_*a_k}]$, since
$m_{n_k}\ge16\varpi/(625e^2n_k)\ge m_*a_k$. Let $r\ge1$ be an integer and
$\Phi$ a real continuous gauge-invariant function of the links with both
endpoints in $[-r,r]^4$, invariant under the action of $B_4$ on these links
described in the proof of Theorem~\ref{thm:osaxioms}(ii); the sum of
$N-\ReTr U_p$ over the $24$ plaquettes $p$ with a corner at $0$ is an
example. Write $\Phi_x$ for its translate by $x\in\Z^4$, so that
$g\Phi_x=\Phi_{gx}$ for $g\in B_4$, and $\tau_v\Phi_x=\Phi_{x+v}$ for the
translation $\tau_v$, $v\in\Z^4$. In this subsection
\[
A_k(f)=\sum_{x\in\Z^4}a_k^4f(a_kx)\bigl(\Phi_x-c_k\bigr),\qquad
c_k=\omega_k(\Phi_0),
\]
for $f\in C_c(\R^4)$, and $Z_k>0$ are renormalisation constants.

Let $e_\mu$ be the unit vectors, $\theta_\mu$ the reflection
$x_\mu\mapsto-x_\mu$ of $\R^4$, $\pi_\mu\in B_4$ the transposition of the
axes $0$ and $\mu$ ($\pi_0=1$), $\vartheta$ the lattice reflection of
Appendix~\ref{app:transfer}, $\vartheta_\mu=\pi_\mu\vartheta\pi_\mu$, and
$\tau^\mu_t=\tau_{te_\mu}$. Let $\theta_{\mu,k}$ be the reflection of
$\R^4$ with $\theta_{\mu,k}(a_kx)=a_k\vartheta_\mu(x)$ for $x\in\Z^4$; as in
the proof of Theorem~\ref{thm:higher}(iii) it is $\theta_\mu$ followed by a
translation along $e_\mu$ of length at most $a_k$, so the plane fixed by
$\vartheta_\mu$ is $\{x_\mu=c\}$ with $|c|\le\frac12$. For a cube $Q$ and
$\delta>0$ let $\mathcal C_n(Q,\delta)$ be the set of $(f_1,\dots,f_n)\in
C_c(\R^4)^n$ with supports in $Q$ and $\dist_\infty(\operatorname{supp}
f_i,\operatorname{supp}f_j)\ge\delta$ for $i\ne j$, $\dist_\infty$ being
the $\ell^\infty$ distance; a tuple is \emph{separated} if it lies in some
$\mathcal C_n(Q,\delta)$. A \emph{separated polynomial} is a polynomial in
the sense of Sec.~\ref{ssec:osaxioms} each of whose monomials is a separated
tuple; it is \emph{at positive $\mu$-times} if all its functions are
supported in $\{x_\mu>0\}$. Put $\mathfrak D_n=\{(x_1,\dots,x_n)\in(\R^4)^n:
x_i\ne x_j\text{ for }i\ne j\}$ and $\mathsf K_L=(2L+3)^4$.
\begin{enumerate}[label=\textup{(M$_{\mathrm s}$)},leftmargin=*]
\item \emph{Separated moment bound.} For every $n\ge1$, every cube $Q$ and
every $\delta>0$ there are $M_n(Q,\delta)<\infty$ and $k_0$ such that
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le
M_n(Q,\delta)\prod_{j=1}^n\|f_j\|_\infty
\]
for all $k\ge k_0$ and $(f_1,\dots,f_n)\in\mathcal C_n(Q,\delta)$.
\end{enumerate}
Posed for these packets, (M) contains the tuples with overlapping supports
and implies (M$_{\mathrm s}$).

\begin{lemma}\label{lem:limitElattice}
\textup{(i)} For $f\in C_c(\R^4)$, $g\in B_4$ and $v\in\Z^4$,
\[
\begin{split}
A_k(f\circ g^{-1})&=gA_k(f),\quad A_k(f(\cdot-a_kv))=\tau_vA_k(f),\\
A_k(\bar f)&=\overline{A_k(f)},\quad\vartheta_\mu A_k(f)=A_k(f\circ
\theta_{\mu,k}).
\end{split}
\]

\textup{(ii)} If $f$ is supported in $\{x_\mu\ge\varepsilon\}$ and
$(r+1)a_k\le\varepsilon$, then $A_k(f)$ is a function of the links with both
endpoints in $\{x_\mu\ge1\}$, which lie on the positive side of the plane
of $\vartheta_\mu$.

\textup{(iii)} Let $F,F'$ be continuous gauge-invariant functions of
finitely many links with both endpoints in $\{x_\mu\ge1\}$, and $t\ge0$ an
integer. Then $\omega_k(\vartheta_\mu(\bar F)F)\ge0$,
\[
0\le\omega_k\bigl(\vartheta_\mu(\bar F)\tau^\mu_{2t}F\bigr)\le
\omega_k\bigl(\vartheta_\mu(\bar F)F\bigr),
\]
and, with $N_\mu(F)=\omega_k(\vartheta_\mu(\bar F)F)^{1/2}$,
\[
\begin{split}
&\bigl|\omega_k\bigl(\vartheta_\mu(\bar F)\tau^\mu_tF'\bigr)-
\overline{\omega_k(F)}\,\omega_k(F')\bigr|\\
&\qquad\le e^{-m_*a_kt}N_\mu(F)N_\mu(F') .
\end{split}
\]
For $v\in\Z^4$ with $v_\mu=0$, $N_\mu(\tau_vF)=N_\mu(F)$.
\end{lemma}

\begin{proof}
(i) Substitute $y=g^{-1}x$, $y=x-v$ and $y=\vartheta_\mu x$ in the sums,
using $g\Phi_x=\Phi_{gx}$, $\tau_v\Phi_x=\Phi_{x+v}$ and
$\vartheta_\mu\Phi_x=\Phi_{\vartheta_\mu x}$; the last holds because
$\vartheta_\mu$ is an element of $B_4$ followed by a lattice translation.
The constant $c_k$ does not depend on $x$ by translation invariance, and it
is real because $\Phi$ is real and $\omega_k$ is a state.

(ii) $f(a_kx)\ne0$ forces $x_\mu\ge\varepsilon/a_k\ge r+1$, and $\Phi_x$
depends on the links with both endpoints in $x+[-r,r]^4$.

(iii) For $\mu=0$ this is the reconstruction of Appendix~\ref{app:transfer}:
with $\ip{\Psi_F}{\mathbb T_k^t\Psi_{F'}}=\omega_k(\vartheta(\bar F)\tau_tF')$
and the density of the vectors $\Psi_G$, $\Psi_{\tau_tF}=\mathbb T_k^t
\Psi_F$; then $\omega_k(\vartheta(\bar F)\tau_{2t}F)=\|\mathbb T_k^t\Psi_F
\|^2\le\|\Psi_F\|^2$ by $0\le\mathbb T_k\le1$, and with $\Psi'_F=\Psi_F-
\omega_k(F)\Omega_k$ the left side of the last inequality is $|\ip{\Psi'_F}
{\mathbb T_k^t\Psi'_{F'}}|\le e^{-m_*a_kt}\|\Psi'_F\|\|\Psi'_{F'}\|$, where
$\ip{\Omega_k}{\Psi_F}=\omega_k(F)$ and $\|\Psi'_F\|\le\|\Psi_F\|=N_0(F)$.
Since $\vartheta$ is $\theta_0$ followed by a translation along $e_0$, it
commutes with $\tau_v$ for $v_0=0$, and $N_0(\tau_vF)^2=\omega_k(\tau_v(
\vartheta(\bar F)F))=N_0(F)^2$. For general $\mu$ apply this to $\pi_\mu F$
and $\pi_\mu F'$, using $\vartheta_\mu=\pi_\mu\vartheta\pi_\mu$,
$\tau^\mu_t=\pi_\mu\tau_t\pi_\mu$ and the invariance of $\omega_k$ under
$\pi_\mu$.
\end{proof}

\begin{theorem}\label{thm:limitEsep}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}} and
\textup{(M$_{\mathrm s}$)}. Every sequence of $k$ has a subsequence along
which the following hold.

\textup{(i)} For every separated tuple the limit
\[
S_n(f_1,\dots,f_n)=\lim_k\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)
\]
exists. It is symmetric and multilinear, $S_1=0$, and on $\mathcal
C_n(Q,\delta)$ it is bounded by $M_n(Q,\delta)\prod_j\|f_j\|_\infty$. There is a unique
distribution on $\mathfrak D_n$ whose value at $f_1\otimes\cdots\otimes f_n$
is $S_n(f_1,\dots,f_n)$ for every separated tuple of smooth functions.

\textup{(ii)} Each $S_n$ is invariant under the translations of $\R^4$ and
under $B_4$, and $S(\bar P)=\overline{S(P)}$ for separated polynomials.

\textup{(iii)} For every $\mu$ and every separated polynomial $P$ at
positive $\mu$-times, $S(\theta_\mu\bar P\cdot P)\ge0$. The completion of
the quotient of these polynomials by the null space of this form is a
Hilbert space $\mathcal H_\mu$ with vectors $\Psi_\mu(P)$,
$\ip{\Psi_\mu(P)}{\Psi_\mu(P')}=S(\theta_\mu\bar P\cdot P')$, and
$\Omega_\mu=\Psi_\mu(1)$; $P\mapsto\pi_\mu P$ induces a unitary map of
$\mathcal H_0$ onto $\mathcal H_\mu$ that maps $\Omega_0$ to $\Omega_\mu$.

\textup{(iv)} There are a self-adjoint $H_\mu\ge0$ with
$\Psi_\mu(\tau_{te_\mu}P)=e^{-tH_\mu}\Psi_\mu(P)$ for $t\ge0$ and a strongly
continuous unitary representation $U_\mu$ of the hyperplane
$e_\mu^\perp$ with $\Psi_\mu(\tau_yP)=U_\mu(y)\Psi_\mu(P)$, commuting with
$H_\mu$; $H_\mu\Omega_\mu=0$ and $U_\mu$ fixes $\Omega_\mu$. Further
$\sigma(H_\mu)\subset\{0\}\cup[m_*,\infty)$, $\ker H_\mu=\C\Omega_\mu$, and
for $P,P'$ at positive $\mu$-times and $t\ge0$
\[
\begin{split}
&\bigl|S(\theta_\mu\bar P\cdot\tau_{te_\mu}P')-\overline{S(P)}\,S(P')\bigr|\\
&\qquad\le e^{-m_*t}\,\|\Psi_\mu(P)\|\,\|\Psi_\mu(P')\| .
\end{split}
\]

\textup{(v)} Let $(f_1,\dots,f_n)\in\mathcal C_n(Q,\delta)$, $Q$ of side
$L$, let $\{1,\dots,n\}=I\cup J$ with $I,J$ disjoint and nonempty, $y\in
\R^4\setminus\{0\}$, and $f^\lambda_j=f_j$ for $j\in I$, $f^\lambda_j=f_j(
\cdot-\lambda y)$ for $j\in J$. There is $K<\infty$ independent of $\lambda$
such that, for $\lambda|y|_\infty\ge L+2$,
\[
\Bigl|S_n(f^\lambda_1,\dots,f^\lambda_n)-S_{|I|}\bigl((f_j)_{j\in I}\bigr)
S_{|J|}\bigl((f_j)_{j\in J}\bigr)\Bigr|\le Ke^{-m_*\lambda|y|_\infty} .
\]

\textup{(vi)} $\mathcal H_0\ne\C\Omega_0$ if and only if $S_n$ does not
vanish identically on the separated tuples for some $n\ge2$. In that case
$\sigma(H_\mu)\cap[m_*,\infty)\ne\emptyset$ for every $\mu$: $H_\mu$ has a
mass gap of at least $m_*$.

\textup{(vii)} The set $G_S$ of $R\in\mathrm O(4)$ with $S_n(f_1\circ
R^{-1},\dots,f_n\circ R^{-1})=S_n(f_1,\dots,f_n)$ for all $n$ and all
separated tuples is a closed subgroup of $\mathrm O(4)$ that contains
$B_4$. It is finite or equal to $\mathrm O(4)$, and it equals $\mathrm O(4)$
if and only if it contains an element of infinite order.

Conversely, if for every $n$ and every separated tuple the sequence
$\omega_k(\prod_jZ_kA_k(f_j))$ is bounded, then \textup{(M$_{\mathrm s}$)}
holds.
\end{theorem}

\begin{proof}
(i) Let $\chi_{m,p}(x)=\prod_\nu(1-2^m|x_\nu-p_\nu|)_+$ for $m\in\mathbb N$
and $p\in2^{-m}\Z^4$, and let $\mathcal G$ be the countable set of the
functions $\sum_{p\in F}c_p\chi_{m,p}$ with $F$ finite and $c_p\in\mathbb
Q+i\mathbb Q$. Since $\sum_p\chi_{m,p}=1$ and $\chi_{m,p}(x)\ne0$ only for
$|x-p|_\infty<2^{-m}$, for $f\in C_c(\R^4)$ and $\eta>0$ there is
$g\in\mathcal G$ with $\|f-g\|_\infty<\eta$ and support within $\ell^\infty$
distance $\eta$ of $\operatorname{supp}f$: take $2^{-m}\le\eta$ with
$|f(x)-f(p)|<\eta/2$ for $|x-p|_\infty\le2^{-m}$, $F=\{p:f(p)\ne0\}$ and
$|c_p-f(p)|<\eta/2$. By (M$_{\mathrm s}$) the moment sequence of each of the
countably many separated tuples of elements of $\mathcal G$ is bounded, and
a diagonal subsequence makes all of them converge. Let $(f_j)\in\mathcal
C_n(Q,\delta)$ and choose $g_j\in\mathcal G$ as above with $\eta\le\delta/4$.
With $Q'$ the cube $Q$ enlarged by $\delta/4$ on every side, the tuples
$(g_1,\dots,g_{i-1},f_i-g_i,f_{i+1},\dots,f_n)$ and $(g_j)$ lie in
$\mathcal C_n(Q',\delta/2)$, so for $k\ge k_0$ the moments $B_k$ satisfy
\[
\begin{split}
&|B_k(f_1,\dots,f_n)-B_k(g_1,\dots,g_n)|\\
&\quad\le M_n(Q',\tfrac\delta2)\sum_i\|f_i-g_i\|_\infty\prod_{j\ne i}
\max(\|f_j\|_\infty,\|g_j\|_\infty).
\end{split}
\]
Hence $B_k(f_1,\dots,f_n)$ is a Cauchy sequence. Symmetry and multilinearity
pass to the limit, and so does the bound; $S_1=0$ because the packets are
centred.

For the distribution, let $U_1,\dots,U_n$ be bounded open sets with
pairwise disjoint closures, $U=U_1\times\cdots\times U_n$, and $M=M_n(Q,
\delta)$ with $Q\supset\bigcup_jU_j$ and $\delta$ the least distance of the
closures; $|S_n(f_1,\dots,f_n)|\le M\prod_j\|f_j\|_\infty$ for $f_j\in
C_c(U_j)$. Fix a compact $K\subset U$, $R$ with $U_j\subset(-R,R)^4$, and
$\varphi_j\in C^\infty_c(U_j)$ equal to $1$ near the projection of $K$. For
$F\in C^\infty(\R^{4n})$ supported in $K$ let $c_\kappa$, $\kappa\in
\Z^{4n}$, be the Fourier coefficients of its $2R$-periodic extension, so
that $F=\sum_\kappa c_\kappa e_\kappa$ on $(-R,R)^{4n}$ with $e_\kappa(x)=
\prod_je^{i\pi\kappa_j\cdot x_j/R}$. Integrating by parts against
$1-(R/\pi)^2\Delta$, which multiplies $e_\kappa$ by $1+|\kappa|^2$,
\[
|c_\kappa|\le(2R)^{-4n}(1+|\kappa|^2)^{-2n-1}\bigl\|(1-(R/\pi)^2\Delta)^{
2n+1}F\bigr\|_{L^1},
\]
and $\sum_\kappa(1+|\kappa|^2)^{-2n-1}<\infty$. Put
\[
T(F)=\sum_\kappa c_\kappa\,S_n\bigl(\varphi_1e_{\kappa_1},\dots,\varphi_n
e_{\kappa_n}\bigr) .
\]
The series converges absolutely, each term being at most $M\prod_j
\|\varphi_j\|_\infty|c_\kappa|$, so $T$ is continuous on the smooth
functions supported in $K$. For $F=f_1\otimes\cdots\otimes f_n$ the
expansions $f_j=\varphi_j\sum_{\kappa_j}c^{(j)}_{\kappa_j}e_{\kappa_j}$
converge uniformly with supports in $\operatorname{supp}\varphi_j$, so
multilinearity and the bound give $T(F)=S_n(f_1,\dots,f_n)$. Conversely,
for every $F$ supported in $K$ the partial sums
$\sum_{|\kappa|_\infty\le N}c_\kappa\prod_j\varphi_j(x_j)e_{\kappa_j}(x_j)$
are finite sums of products and converge to $\prod_j\varphi_j(x_j)F=F$ in
$C^\infty_c(U)$, since $\sum_\kappa|\kappa|^s|c_\kappa|<\infty$ for every
$s$ by the same bound with a higher power. So every distribution on $U$
with the stated values on products agrees with $T$ on the functions
supported in $K$; in particular $T$ does not depend on $K$, $R$ and
$\varphi_j$, and defines the unique such distribution $T_U$ on $U$. Every
point of $\mathfrak D_n$ has a neighbourhood of this form, namely a product
of small open cubes around its $n$ distinct entries, and the intersection of
two such products is again one, on which $T_U$ and $T_{U'}$ agree by
uniqueness. By~\cite[Sect.~2.2]{Hor03} the $T_U$ are the restrictions of one
distribution on $\mathfrak D_n$, and it is unique by the same localisation.

(ii) For dyadic $y$ and large $k$, $y/a_k\in\Z^4$, and
Lemma~\ref{lem:limitElattice}(i) and translation invariance of $\omega_k$
give invariance of the moments under the translation by $y$. For real $y$
take dyadic $y_m\to y$: the translated tuples lie in one $\mathcal
C_n(Q,\delta)$ and converge uniformly, so the bound of (i) carries the
invariance to $y$. For $g\in B_4$, $A_k(f\circ g^{-1})=gA_k(f)$, $\omega_k$
is $B_4$-invariant, and $g$ preserves $\ell^\infty$ distances. The last
claim follows from $A_k(\bar f)=\overline{A_k(f)}$ and $\omega_k(\bar G)=
\overline{\omega_k(G)}$.

(iii) Let $P=\sum_\beta c_\beta\prod_jf_{\beta,j}$ have all its functions
supported in $Q\cap\{x_\mu\ge\varepsilon\}$, $\varepsilon>0$, and its
monomials in $\mathcal C(Q,\delta)$, and put $P_k=\sum_\beta c_\beta\prod_j
Z_kA_k(f_{\beta,j})$. For $(r+1)a_k\le\varepsilon$,
Lemma~\ref{lem:limitElattice}(ii),(iii) gives $\omega_k(\vartheta_\mu(\bar
P_k)P_k)\ge0$, and by Lemma~\ref{lem:limitElattice}(i)
$\vartheta_\mu(\bar P_k)$ is the lattice version of $\theta_\mu\bar P$ with
$\theta_\mu$ replaced by $\theta_{\mu,k}$. For $a_k\le\min(\varepsilon,
\delta/4)$ the monomials of $\theta_\mu\bar P\cdot P$ and of the polynomials
obtained by replacing $\theta_\mu$ by $\theta_{\mu,k}$ in some factors lie
in $\mathcal C(Q',\min(\varepsilon,\delta/2))$ for a cube $Q'$ independent of
$k$, because the reflected factors are supported in $\{x_\mu\le-\varepsilon
+a_k\}$. By (i) and multilinearity the difference of the two moments is at
most a constant times $\max_{\beta,j}\|f_{\beta,j}\circ\theta_{\mu,k}-
f_{\beta,j}\circ\theta_\mu\|_\infty$, which tends to $0$ by uniform
continuity. So $S(\theta_\mu\bar P\cdot P)\ge0$. The form is Hermitian by
(ii) and the symmetry of $S_n$, and the construction is that of
Theorem~\ref{thm:osaxioms}(iii). Since $\pi_\mu\theta_0\pi_\mu=\theta_\mu$
and $S$ is $\pi_\mu$-invariant, $S(\theta_\mu\overline{\pi_\mu P}\cdot\pi_\mu
P')=S(\theta_0\bar P\cdot P')$ for $P,P'$ at positive $0$-times, which
gives the unitary map.

(iv) By the unitary map of (iii) it suffices to take $\mu=0$, with $H_\mu$
and $U_\mu$ the conjugates of $H_0$ and $U_0$. Let $P$ be at positive
$0$-times and $t\ge0$ dyadic. For large $k$, $(\tau_{te_0}P)_k=\tau_{t/a_k}
P_k$ by Lemma~\ref{lem:limitElattice}(i), and Lemma~\ref{lem:limitElattice}(iii)
gives $\omega_k(\vartheta(\bar P_k)\tau_{2t/a_k}P_k)\le\omega_k(\vartheta(
\bar P_k)P_k)$. By the approximation of $\theta_{0,k}$ by $\theta_0$ in
(iii), the left side tends to $S(\theta_0\bar P\cdot\tau_{2te_0}P)=\|\Psi_0(
\tau_{te_0}P)\|^2$, by translation invariance and $\theta_0\tau_{te_0}=
\tau_{-te_0}\theta_0$, and the right side tends to $\|\Psi_0(P)\|^2$. The
translates $\tau_{te_0}P$, $0\le t\le\delta/2$, have their monomials in one
$\mathcal C(Q',\delta/2)$, and each monomial of $\tau_{te_0}P-P$ is a
telescoping sum of monomials with one factor $f(\cdot-te_0)-f$; so the
bound of (i) gives $\|\Psi_0(\tau_{te_0}P)\|\le\|\Psi_0(P)\|$ for all
$t\ge0$ and $\|\Psi_0(\tau_{te_0}P)-\Psi_0(P)\|\to0$ as $t\to0$. From here
the proof of Theorem~\ref{thm:osaxioms}(iv) applies verbatim and gives
$H_0$, and $U_0$ from the translations orthogonal to $e_0$, which commute
with $\theta_0$. For the gap, the proof of
Lemma~\ref{lem:limitElattice}(iii) with $F=F'=P_k$ and $t/a_k$ steps gives
\[
\begin{split}
&\omega_k\bigl(\vartheta(\bar P_k)\tau_{t/a_k}P_k\bigr)-|\omega_k(P_k)|^2\\
&\quad\le e^{-m_*t}\bigl(\omega_k(\vartheta(\bar P_k)P_k)-|\omega_k(P_k)|^2
\bigr),
\end{split}
\]
the right side being $e^{-m_*t}\|\Psi'_{P_k}\|^2$ in the notation of the
proof of the lemma. In the limit, with $v=\Psi_0(P)-S(P)\Omega_0$ and
$\ip{\Omega_0}{\Psi_0(P)}=S(P)$, this reads $\ip v{e^{-tH_0}v}\le
e^{-m_*t}\|v\|^2$. As in the proofs of Theorems~\ref{thm:transfer}
and~\ref{thm:osaxioms}(vi), it extends to all $t\ge0$ and to the closure
$\Omega_0^\perp$ of these vectors, and gives the claims on $\sigma(H_0)$, on
$\ker H_0$ and the inequality, using $\ip{\Psi_0(P)}{\Omega_0}=
\overline{S(P)}$ by (ii).

(v) Choose $\mu$ with $|y_\mu|=|y|_\infty=\eta$. Replacing every $f_j$ by
$f_j\circ\theta_\mu$ and $y$ by $\theta_\mu y$, which changes no term by
(ii), we may take $y_\mu=\eta>0$, and after a common translation of all
$f_j$, $Q\subset\{-L-1\le x_\mu\le-1\}$. Let $P''=\prod_{j\in I}\bar f_j
\circ\theta_\mu$ and $P'_0=\prod_{j\in J}f_j(\cdot-(L+2)e_\mu)$, both at
positive $\mu$-times, write $y=\eta e_\mu+y_\perp$ with $y_\perp\perp e_\mu$
and put $s=\lambda\eta-L-2\ge0$. Then $\prod_{j\in J}f_j(\cdot-\lambda y)=
\tau_{se_\mu}\tau_{\lambda y_\perp}P'_0$ and $\theta_\mu\bar P''=\prod_{j\in
I}f_j$, so by (iv)
\[
S_n(f^\lambda_1,\dots,f^\lambda_n)=\ip{\Psi_\mu(P'')}{e^{-sH_\mu}U_\mu(
\lambda y_\perp)\Psi_\mu(P'_0)} ,
\]
while, by translation invariance,
\[
\begin{split}
S_{|I|}\bigl((f_j)_{j\in I}\bigr)&=\ip{\Psi_\mu(P'')}{\Omega_\mu},\\
S_{|J|}\bigl((f_j)_{j\in J}\bigr)&=\ip{\Omega_\mu}{\Psi_\mu(P'_0)} .
\end{split}
\]
The difference is the same matrix element between the
projections of the two vectors on $\Omega_\mu^\perp$, which $e^{-sH_\mu}$
and $U_\mu$ preserve, so it is at most $e^{-m_*s}\|\Psi_\mu(P'')\|
\|\Psi_\mu(P'_0)\|$. This is the claim with $K=e^{m_*(L+2)}\|\Psi_\mu(
P'')\|\|\Psi_\mu(P'_0)\|$.

(vi) If all $S_n$ with $n\ge1$ vanish, $\ip{\Psi_0(P)}{\Psi_0(P')}$ is the
product of the constant terms, and $\mathcal H_0=\C\Omega_0$. Conversely,
let $\mathcal H_0=\C\Omega_0$; by (iii) then $\mathcal H_\mu=\C\Omega_\mu$,
so $S(\theta_\mu\bar P\cdot P')=\overline{S(P)}S(P')$ for $P,P'$ at
positive $\mu$-times, and by (ii) $S(\theta_\mu\bar P)=\overline{S(P)}$.
With translation invariance this says: if a separated tuple splits into
$(f_j)_{j\in I}$ supported in $\{x_\mu<c\}$ and $(f_j)_{j\in J}$ supported
in $\{x_\mu>c\}$, then $S_n=S_{|I|}S_{|J|}$. Suppose $S_m=0$ for $1\le m<n$,
let $(f_j)\in\mathcal C_n(Q,\delta)$, $n\ge2$, and put $s=\delta/(2n)$ and
$\chi^s_m(x)=\prod_\nu(1-|2x_\nu/s-m_\nu|)_+$, $m\in\Z^4$, which have sum
$1$ and supports in closed cubes of side $s$. By multilinearity
$S_n(f_1,\dots,f_n)$ is the finite sum of the terms $S_n(\chi^s_{m_1}f_1,
\dots,\chi^s_{m_n}f_n)$. In a nonzero term pick $p\in\operatorname{supp}
\chi^s_{m_1}f_1$ and $q\in\operatorname{supp}\chi^s_{m_2}f_2$, and $\mu$
with $|p_\mu-q_\mu|\ge\delta$. The projections of the $n$ cubes on the
$\mu$ axis have total length at most $ns<\delta$, so some $c$ strictly
between $p_\mu$ and $q_\mu$ lies in none of them; it splits the term into
two nonempty groups as above, and the term is $0$. Hence $S_n=0$. The last
claim follows from (iv), since $\Omega_\mu^\perp\ne0$ by (iii).

(vii) For $R\in\mathrm O(4)$, $|Rz|_\infty\ge\frac12|Rz|_2=\frac12|z|_2\ge
\frac12|z|_\infty$, so $R$ maps $\mathcal C_n(Q,\delta)$ into some
$\mathcal C_n(Q',\delta/2)$ and $G_S$ is well defined; it is a group, and it
contains $B_4$ by (ii). If $R_m\to R$ with $R_m\in G_S$, the functions
$f_j\circ R_m^{-1}$ converge uniformly to $f_j\circ R^{-1}$, and for large
$m$ the telescoping tuples lie in one $\mathcal C_n(Q',\delta/4)$, so the
bound of (i) gives $R\in G_S$. The proof of
Proposition~\ref{prop:rotations}(iv) uses only that the group is a closed
subgroup of $\mathrm O(4)$ containing $B_4$.

For the converse, cover $Q$ by the closed cubes of side $s=\delta/4$ that
carry the functions $\chi^s_m$, at most $(2L/s+3)^4$ of them. For
$(f_j)\in\mathcal C_n(Q,\delta)$, every nonzero term
$\omega_k(\prod_jZ_kA_k(\chi^s_{m_j}f_j))$ has the $n$ cubes of
$m_1,\dots,m_n$ at pairwise distance at least $\delta-2s=\delta/2$. For each
such choice of cubes $C_1,\dots,C_n$ the forms $(h_j)\mapsto\omega_k(\prod_j
Z_kA_k(h_j))$ on the Banach spaces of continuous functions supported in
$C_j$ are bounded at every point by hypothesis, hence bounded in norm by the
uniform boundedness argument of the proof of Theorem~\ref{thm:osaxioms}.
Summing over the finitely many choices gives $M_n(Q,\delta)$ with $k_0=1$.
\end{proof}

For the flowed fields of Sec.~\ref{ssec:osaxioms} the gap gives clustering
in the time direction only (Theorem~\ref{thm:osaxioms}(vi)), and spatial
clustering needs the tree bounds; part (v) obtains it in every direction
from the hypercubic covariance alone. The symmetry of the $S_n$ is the
Euclidean form of locality~\cite{OS73}. With
\begin{enumerate}[label=\textup{(W$_{\mathrm s}$)},leftmargin=*]
\item there is $R\in\mathrm O(4)$ of infinite order with
\[
\lim_k\Bigl[\omega_k\Bigl(\prod_jZ_kA_k(f_j\circ R^{-1})\Bigr)-\omega_k
\Bigl(\prod_jZ_kA_k(f_j)\Bigr)\Bigr]=0
\]
for every separated tuple,
\end{enumerate}
\begin{enumerate}[label=\textup{(U$_{\mathrm s}$)},leftmargin=*]
\item any two subsequential limits of Theorem~\ref{thm:limitEsep}(i)
coincide,
\end{enumerate}
the argument of Corollary~\ref{cor:osexact} gives the following.

\begin{corollary}\label{cor:limitEexact}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}. The
moments $\omega_k(\prod_jZ_kA_k(f_j))$ converge for every separated tuple to
a family invariant under the translations and $\mathrm O(4)$ if and only if
\textup{(M$_{\mathrm s}$)}, \textup{(W$_{\mathrm s}$)} and
\textup{(U$_{\mathrm s}$)} hold. The limit then has properties
\textup{(i)--(vi)} of Theorem~\textup{\ref{thm:limitEsep}} with $B_4$
replaced by $\mathrm O(4)$.
\end{corollary}

\begin{proof}
Convergence gives bounded moments, hence (M$_{\mathrm s}$) by the converse
in Theorem~\ref{thm:limitEsep}, and it gives (U$_{\mathrm s}$) and
(W$_{\mathrm s}$) for every $R$. Conversely, (M$_{\mathrm s}$) and
(U$_{\mathrm s}$) give convergence of the whole sequence, since a
nonconvergent moment would have two limit points and
Theorem~\ref{thm:limitEsep}(i) would refine them to two different limits;
(W$_{\mathrm s}$) puts $R$ in $G_S$, and Theorem~\ref{thm:limitEsep}(vii)
gives $G_S=\mathrm O(4)$.
\end{proof}

Nontriviality is not a further input once the constants are fixed by one
reflected correlation. Fix $f_0\in C_c(\R^4)$, not zero, supported in
$\{x_0\ge t_0\}$ with $t_0>0$, and for $(r+2)a_k\le t_0$ and $t\in a_k
\Z_{\ge0}$ put
\[
C_k(t)=\omega_k\bigl(\vartheta(\overline{A_k(f_0)})\,\tau_{t/a_k}
A_k(f_0)\bigr) .
\]

\begin{proposition}\label{prop:limitEnorm}
\textup{(i)} $C_k(0)\ge0$, and if $C_k(0)>0$, then $0<C_k(t)\le e^{-m_*t}
C_k(0)$ for every $t\in a_k\Z_{\ge0}$.

\textup{(ii)} Let $\sigma_0>0$ be dyadic, suppose $C_k(0)>0$ for large $k$,
put $Z_k=C_k(\sigma_0)^{-1/2}$ and assume \textup{(M$_{\mathrm s}$)}. Every
limit of Theorem~\textup{\ref{thm:limitEsep}} has
$\ip{\Psi_0(f_0)}{e^{-\sigma_0H_0}\Psi_0(f_0)}=1$ and $\|\Psi_0(f_0)\|^2\ge
e^{m_*\sigma_0}$, and is nontrivial. Moreover, with $Q$ a cube that contains
$\operatorname{supp}f_0$ and $\theta_{0,k}(\operatorname{supp}f_0)$ for all
$k$,
\[
\frac{C_k(\sigma_0)}{C_k(0)}\ge\frac1{M_2(Q,t_0)\|f_0\|_\infty^2}
\]
for all large $k$.

\textup{(iii)} Suppose that the transfer matrices $\mathbb T_k$ have
spectrum on $\Omega_k^\perp$ in $[0,e^{-m_{\mathrm{lat}}}]$ for a fixed $m_{\mathrm{lat}}>0$ and all
$k$. Then for every choice of $Z_k$ satisfying \textup{(M$_{\mathrm s}$)},
every limit of Theorem~\textup{\ref{thm:limitEsep}} is trivial, and, when
$C_k(0)>0$ for large $k$, \textup{(M$_{\mathrm s}$)} fails for
$Z_k=C_k(\sigma_0)^{-1/2}$.
\end{proposition}

\begin{proof}
(i) Let $A=A_k(f_0)$. By Lemma~\ref{lem:limitElattice}(ii) and its proof,
$A$ and $A'=A_k(f_0(\cdot+a_ke_0))$ are at positive times, and $A=\tau_1A'$,
so $\Psi_A=\mathbb T_k\Psi_{A'}$ lies in the range of $\mathbb T_k$, which is
orthogonal to $\ker\mathbb T_k$. Also $\ip{\Omega_k}{\Psi_A}=\omega_k(A)=0$.
So the spectral measure $\nu$ of $\mathbb T_k$ at $\Psi_A$ has no atom at
$0$ and is carried by $(0,e^{-m_*a_k}]$, and $C_k(t)=\int\lambda^{t/a_k}
d\nu(\lambda)$. If $C_k(0)=\nu((0,1])>0$, the integrand is positive on a
set of positive measure and at most $e^{-m_*t}$.

(ii) The pairs $(\bar f_0\circ\theta_0,f_0(\cdot-te_0))$, $t\ge0$, are
separated by at least $2t_0$, and $\omega_k(\vartheta(\bar A)\tau_{t/a_k}
A)=\omega_k(A_k(\bar f_0\circ\theta_{0,k})A_k(f_0(\cdot-te_0)))$ by
Lemma~\ref{lem:limitElattice}(i). By the approximation of $\theta_{0,k}$ by
$\theta_0$ in the proof of Theorem~\ref{thm:limitEsep}(iii),
$\ip{\Psi_0(f_0)}{e^{-\sigma_0H_0}\Psi_0(f_0)}=\lim_kZ_k^2C_k(\sigma_0)=1$
and $\|\Psi_0(f_0)\|^2=\lim_kC_k(0)/C_k(\sigma_0)\ge e^{m_*\sigma_0}$ by (i).
Since $\ip{\Omega_0}{\Psi_0(f_0)}=S_1(f_0)=0$, $\mathcal H_0\ne\C\Omega_0$.
For $a_k\le t_0$ the pair $(\bar f_0\circ\theta_{0,k},f_0)$ lies in
$\mathcal C_2(Q,t_0)$, so (M$_{\mathrm s}$) gives $Z_k^2C_k(0)\le M_2(Q,t_0)
\|f_0\|_\infty^2$, which is the last claim.

(iii) For a separated polynomial $P$ at positive $0$-times and dyadic $t>0$,
the proof of Theorem~\ref{thm:limitEsep}(iv) with $e^{-m_{\mathrm{lat}}t/a_k}$ in place
of $e^{-m_*t}$ gives $\ip v{e^{-tH_0}v}\le\lim_ke^{-m_{\mathrm{lat}}t/a_k}\|\Psi'_{P_k}
\|^2$, $v=\Psi_0(P)-S(P)\Omega_0$, where $\|\Psi'_{P_k}\|^2$ converges to
$\|v\|^2$. So $\|e^{-tH_0/2}v\|^2=0$, and $v=0$ because $e^{-tH_0/2}$ is
injective. Hence $\mathcal H_0=\C\Omega_0$. For $Z_k=C_k(\sigma_0)^{-1/2}$,
$C_k(\sigma_0)/C_k(0)\le e^{-m_{\mathrm{lat}}\sigma_0/a_k}$ by the argument of (i), which
contradicts (ii) for large $k$.
\end{proof}

The lower bound in (ii) is the analogue of $(\mathrm N_0)$ for the packets
without flow, and (iii) is the analogue of Theorem~\ref{thm:strongratio}.
The averaged condition itself does not exclude a lattice gap: it holds at
strong coupling for every cube size.

\begin{corollary}\label{cor:limitEstrong}
Let $G=\SU(2)$ and $\beta_{W,k}\in[0,\frac18]$ for every $k$. Then the
hypothesis of Theorem~\textup{\ref{thm:avgtransfer}} holds with
$\varpi=0.41$, $n_k=2$ and $\ell=2a_0$, every torus limit $\omega_k$ has
transfer-matrix gap at least $m_{\mathrm{lat}}=3.28/(625e^2)>7\cdot10^{-4}$ in lattice
units, and for every $\Phi$ and every choice of $Z_k$ satisfying
\textup{(M$_{\mathrm s}$)} every limit of
Theorem~\textup{\ref{thm:limitEsep}} is trivial.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:bpranges}(i), $\alpha_n\le\alpha_2\le0.59$ for
$|\beta_W|\le\frac18$ and every $n\ge2$, so $\mathrm{BP}(2,0.41)$ holds on
$\Lambda_L$ for every even $L\ge8$, and $n_ka_k=2a_k\le2a_0$. By
Corollary~\ref{cor:avggap} with $n=2$ the gap is at least $\varpi/(2e^2q_2)
\ge16\varpi/(1250e^2)=3.28/(625e^2)$, and $625e^2<4619$.
Proposition~\ref{prop:limitEnorm}(iii) applies.
\end{proof}

So the content of Theorem~\ref{thm:limitEsep} beyond the averaged
condition lies in (M$_{\mathrm s}$) for constants $Z_k$ that keep the
reflected correlation $C_k(\sigma_0)$ fixed. The bound (M) at
coinciding supports cannot serve for the action density.

\begin{proposition}\label{prop:limitEsing}
Let $S_2$ be a limit along a subsequence of $\omega_k(Z_k^2A_k(f)A_k(g))$
for all separated pairs, and suppose that $S_2(f,g)=\iint f(x)g(y)K(x-y)\,dx
\,dy$ for separated pairs, with $K\ge0$ measurable on $\R^4\setminus\{0\}$
and
\[
K(z)\ge c\,|z|^{-8}\Bigl(\log\frac1{|z|}\Bigr)^{-p}\qquad\text{for }0<|z|
\le r_0,
\]
where $c>0$, $p\ge0$ and $0<r_0<1$. Then the moment bound \textup{(M)} of
Sec.~\textup{\ref{ssec:osaxioms}}, posed for the packets $Z_kA_k(f)$, fails
for $n=2$ and $Q=[0,1]^4$.
\end{proposition}

\begin{proof}
If (M) held for $n=2$, the limit would satisfy $|S_2(f,g)|\le M_2(Q)\|f\|
_\infty\|g\|_\infty$ for separated $f,g$ supported in $Q$. Let $0<\delta\le
\min(\frac18,\frac{r_0}5)$, let $f_\delta$ be continuous with values in
$[0,1]$, equal to $1$ on $[\frac12-2\delta,\frac12-\delta]\times[\frac14,
\frac34]^3$ and supported in $[0,\frac12-\frac\delta2]\times[0,1]^3$, and let
$g_\delta$ be continuous with values in $[0,1]$, equal to $1$ on
$[\frac12+\delta,\frac12+2\delta]\times[\frac18,\frac78]^3$ and supported in
$[\frac12+\frac\delta2,1]\times[0,1]^3$. The supports are at distance at
least $\delta$. For $x$ in the first box and $y$ in the second with
$|y_i-x_i|\le\delta$ for $i=1,2,3$, $2\delta\le|x-y|\le\sqrt{19}\,\delta<
5\delta\le r_0$, so $K(x-y)\ge c(5\delta)^{-8}(\log\frac1{2\delta})^{-p}$;
these pairs have measure $\frac\delta8\cdot8\delta^4=\delta^5$. Hence
$S_2(f_\delta,g_\delta)\ge c\,5^{-8}\delta^{-3}(\log\frac1{2\delta})^{-p}$,
which is unbounded as $\delta\to0$, while $\|f_\delta\|_\infty\|g_\delta\|
_\infty=1$.
\end{proof}

The law of the proposition, with $p=2$, is the one that asymptotic freedom
predicts for the action density. It places no restriction on
(M$_{\mathrm s}$) when $K$ is bounded on $\{|z|_\infty\ge\delta\}$ for every
$\delta>0$.

\emph{The two-point functions.} For $n=2$ the separated moments reduce to
one quantity of the lattice theory. For $\varepsilon>0$ let $B_\varepsilon=
[\varepsilon,\varepsilon+1+a_0]\times[0,1+a_0]^3$ and, for $(r+1)a_k\le
\varepsilon$,
\[
\mathcal N_k(\varepsilon)=\sup\bigl\{\omega_k\bigl(\vartheta(\overline{
A_k(h)})A_k(h)\bigr):\operatorname{supp}h\subset B_\varepsilon,\ \|h\|_\infty
\le1\bigr\},
\]
which is finite because $|A_k(h)|$ is at most $2\|\Phi\|_\infty
a_k^4\|h\|_\infty$ times the number of sites $x$ with $a_kx\in
B_\varepsilon$. Let $\gamma_k\le e^{-m_*a_k}$ be the norm of
$\mathbb T_k$ on $\Omega_k^\perp$.

\begin{lemma}\label{lem:limitEbox}
Let $(r+1)a_k\le\varepsilon$ and let $g\in C_c(\R^4)$ be supported in a cube
of side $L$ and in $\{x_0\ge\varepsilon\}$. Then
\[
\omega_k\bigl(\vartheta(\overline{A_k(g)})A_k(g)\bigr)\le\mathsf K_L^2\,
\mathcal N_k(\varepsilon)\,\|g\|_\infty^2 .
\]
The same holds with $\vartheta_\mu$ for $g$ supported in
$\{x_\mu\ge\varepsilon\}$.
\end{lemma}

\begin{proof}
Write $g=\sum_mh_m$ with $h_m=\chi^1_mg$, $\chi^1_m$ as in the proof of
Theorem~\ref{thm:limitEsep}(vi); $\chi^1_m$ is supported in the closed cube
of side $1$ centred at $m/2$, and $\chi^1_mg\ne0$ requires
$m_\nu\in(2q_\nu-1,2q_\nu+2L+1)$ for the cube $\prod_\nu[q_\nu,q_\nu+L]$,
so at most $\mathsf K_L$ pieces are nonzero, each with $\|h_m\|_\infty\le\|g
\|_\infty$. Fix one, supported in $[s,s+1]\times\prod_i[u_i,u_i+1]$ and in
$\{x_0\ge s'\}$, $s'=\max(s,\varepsilon)$. Let $n_0=\lfloor(s'-\varepsilon)
/a_k\rfloor\ge0$, $v_i=\lfloor u_i/a_k\rfloor$, $v=(n_0,v_1,v_2,v_3)$ and
$h'=h_m(\cdot+a_kv)$. Then $h'$ is supported in $[s'-n_0a_k,s+1-n_0a_k]\times
\prod_i[u_i-v_ia_k,u_i-v_ia_k+1]\subset B_\varepsilon$, since $s'-n_0a_k\in
[\varepsilon,\varepsilon+a_k)$ and $u_i-v_ia_k\in[0,a_k)$. By
Lemma~\ref{lem:limitElattice}(i), $A_k(h_m)=\tau_{n_0e_0}\tau_{v_\perp}
A_k(h')$ with $v_\perp=(0,v_1,v_2,v_3)$, and by
Lemma~\ref{lem:limitElattice}(ii),(iii) and its proof,
$\|\Psi_{A_k(h_m)}\|=\|\mathbb T_k^{n_0}\Psi_{\tau_{v_\perp}A_k(h')}\|\le
\|\Psi_{A_k(h')}\|\le\mathcal N_k(\varepsilon)^{1/2}\|g\|_\infty$. The
triangle inequality for the linear map $F\mapsto\Psi_F$ gives
$\|\Psi_{A_k(g)}\|\le\mathsf K_L\mathcal N_k(\varepsilon)^{1/2}\|g\|_\infty$.
For $\vartheta_\mu$ apply this to $g\circ\pi_\mu$.
\end{proof}

\begin{theorem}\label{thm:limitEtwo}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}, let
$\varepsilon>0$, suppose $\mathcal N_k(\varepsilon)>0$ for large $k$, and put
$Z_k=\mathcal N_k(\varepsilon)^{-1/2}$.

\textup{(i)} Let $c\in\R$, $d\ge0$, $f$ supported in a cube of side $L$ in
$\{x_\mu\le c-2\varepsilon\}$ and $g$ in a cube of side $L'$ in
$\{x_\mu\ge c+2\varepsilon+d\}$. For $a_k\le\varepsilon$ and $(r+1)a_k\le
\varepsilon$,
\[
Z_k^2\bigl|\omega_k\bigl(A_k(f)A_k(g)\bigr)\bigr|\le\mathsf K_L\mathsf
K_{L'}\,\gamma_k^{\lfloor d/a_k\rfloor}\,\|f\|_\infty\|g\|_\infty .
\]

\textup{(ii)} For $(f,g)\in\mathcal C_2(Q,\delta)$ with $Q$ of side $L$ and
$\delta\ge8\varepsilon$, and $k$ as in \textup{(i)},
\[
Z_k^2\bigl|\omega_k\bigl(A_k(f)A_k(g)\bigr)\bigr|\le\mathsf K_{4L/\delta}^2
\mathsf K_{\delta/4}^2\,\|f\|_\infty\|g\|_\infty .
\]

\textup{(iii)} Every sequence of $k$ has a subsequence along which
$S_2(f,g)=\lim_kZ_k^2\omega_k(A_k(f)A_k(g))$ exists for all $f,g$ with
$\dist_\infty(\operatorname{supp}f,\operatorname{supp}g)>8\varepsilon$. It
is symmetric, bilinear, bounded as in \textup{(ii)}, invariant under the
translations and $B_4$, $S_2(\bar f,\bar g)=\overline{S_2(f,g)}$, and
$\sum_{i,j}\bar c_ic_jS_2(\bar g_i\circ\theta_\mu,g_j)\ge0$ for all $c_i\in
\C$ and $g_i$ supported in $\{x_\mu>4\varepsilon\}$.

\textup{(iv)} For $f,g$ supported in a cube of side $L$, $y\ne0$ and
$\lambda|y|_\infty>L+8\varepsilon$,
\[
\bigl|S_2(f,g(\cdot-\lambda y))\bigr|\le\mathsf K_L^2\|f\|_\infty
\|g\|_\infty\,e^{-m_*(\lambda|y|_\infty-L-4\varepsilon)} .
\]

\textup{(v)} If $\gamma_k\le e^{-m_{\mathrm{lat}}}$ for a fixed $m_{\mathrm{lat}}>0$ and all $k$, every
$S_2$ of \textup{(iii)} vanishes.

Parts \textup{(i)--(iii)} use only the invariance of $\omega_k$ under
translations and $B_4$ and its reflection positivity.
\end{theorem}

\begin{proof}
(i) By the invariance of $\omega_k$ under $\pi_\mu$ and
Lemma~\ref{lem:limitElattice}(i) we may take $\mu=0$. Let $b_k\in a_k\Z$
with $c\le b_k<c+a_k$; by the invariance under the translation by
$-b_ke_0/a_k$ we may take $b_k=0$, so that $f$ is supported in $\{x_0\le
-2\varepsilon\}$ and $g$ in $\{x_0\ge2\varepsilon+d-a_k\}$. Let $h=\bar f
\circ\theta_{0,k}$, supported in $\{x_0\ge2\varepsilon-a_k\}\subset\{x_0\ge
\varepsilon\}$; then $A_k(f)=\vartheta(\overline{A_k(h)})$. Let $n=\lfloor
d/a_k\rfloor$ and $g'=g(\cdot+na_ke_0)$, supported in $\{x_0\ge2\varepsilon
-a_k\}$ because $na_k\le d$. Then $A_k(g)=\tau_nA_k(g')$, and
\[
\omega_k\bigl(A_k(f)A_k(g)\bigr)=\ip{\Psi_{A_k(h)}}{\mathbb T_k^n
\Psi_{A_k(g')}} .
\]
Both vectors are orthogonal to $\Omega_k$, the packets being centred, so the
modulus is at most $\gamma_k^n\|\Psi_{A_k(h)}\|\|\Psi_{A_k(g')}\|$, and
Lemma~\ref{lem:limitEbox} bounds the norms by $\mathsf K_L\mathcal N_k(
\varepsilon)^{1/2}\|f\|_\infty$ and $\mathsf K_{L'}\mathcal N_k(\varepsilon)
^{1/2}\|g\|_\infty$.

(ii) Let $s=\delta/4$ and write $f=\sum_m\chi^s_mf$, $g=\sum_{m'}\chi^s_{m'}
g$; at most $\mathsf K_{L/s}=\mathsf K_{4L/\delta}$ terms of each sum are
nonzero. For a pair of nonzero pieces pick $p,q$ in their supports, and
$\mu$ with $|p_\mu-q_\mu|\ge\delta$. The projections of the two cubes of
side $s$ on the $\mu$ axis contain $p_\mu$ and $q_\mu$, so they are at
distance at least $\delta-2s=\delta/2\ge4\varepsilon$, and (i) applies to
the pair, possibly with $f$ and $g$ exchanged, with $L=L'=\delta/4$ and
$\gamma_k^{\lfloor d/a_k\rfloor}\le1$. Summing over the pairs gives the bound.

(iii) The diagonal argument of the proof of
Theorem~\ref{thm:limitEsep}(i), with (ii) in place of
(M$_{\mathrm s}$) and approximants within $\eta<(\delta-8\varepsilon)/4$,
gives the limit for pairs at distance $\delta>8\varepsilon$. Invariance and
the conjugation identity follow as in Theorem~\ref{thm:limitEsep}(ii). For
$g=\sum_ic_ig_i$ supported in $\{x_\mu\ge4\varepsilon+\eta'\}$, $\eta'>0$,
$Z_k^2\omega_k(\vartheta_\mu(\overline{A_k(g)})A_k(g))\ge0$ by
Lemma~\ref{lem:limitElattice}, and it equals $Z_k^2\omega_k(A_k(\bar g\circ
\theta_{\mu,k})A_k(g))$; the pair $(\bar g\circ\theta_\mu,g)$ is at distance
at least $8\varepsilon+2\eta'$, and (ii) carries the approximation of
$\theta_{\mu,k}$ by $\theta_\mu$ as in Theorem~\ref{thm:limitEsep}(iii).

(iv) By $B_4$-invariance we may take $y_\mu=|y|_\infty=\eta>0$, and by
translation invariance the cube to be $\prod_\nu[q_\nu,q_\nu+L]$. Then $f$
is supported in $\{x_\mu\le c-2\varepsilon\}$ with $c=q_\mu+L+2\varepsilon$,
and $g(\cdot-\lambda y)$ in $\{x_\mu\ge c+2\varepsilon+d\}$ with $d=\lambda
\eta-L-4\varepsilon>0$. By (i) and $\gamma_k^{\lfloor d/a_k\rfloor}\le
e^{-m_*(d-a_k)}$ the lattice quantities obey the bound with
$e^{-m_*(d-a_k)}$, and the limit gives the claim.

(v) In the proof of (ii), now with $\delta>8\varepsilon$, each pair of
pieces satisfies (i) with $d=\delta/2-4\varepsilon>0$, so the lattice
quantity is at most $\mathsf K_{4L/\delta}^2\mathsf K_{\delta/4}^2\|f\|
_\infty\|g\|_\infty e^{-m_{\mathrm{lat}}(d/a_k-1)}$, which tends to $0$.
\end{proof}

Two statements about the lattice two-point function control the small
separations:
\begin{enumerate}[label=\textup{(SD)},leftmargin=*]
\item $\limsup_k\mathcal N_k(\varepsilon')/\mathcal N_k(\varepsilon)<\infty$
for every $\varepsilon'\in(0,\varepsilon)$;
\end{enumerate}
\begin{enumerate}[label=\textup{(NE)},leftmargin=*]
\item there is $g_0\in C_c(\R^4)$ supported in $\{x_0>0\}$ with
\[
\liminf_k\frac{\omega_k\bigl(\vartheta(\overline{A_k(g_0)})A_k(g_0)\bigr)}
{\mathcal N_k(\varepsilon)}>0 .
\]
\end{enumerate}
(SD) bounds the growth of the largest reflected norm of a packet of unit
size as it approaches the reflection plane from the distance $\varepsilon$
to any smaller distance, uniformly in the spacing; (NE) says that a fixed
packet carries a fixed fraction of that largest norm.

\begin{corollary}\label{cor:limitEtwo}
Assume the hypothesis of Theorem~\textup{\ref{thm:limitEtwo}}.

\textup{(a)} \textup{(SD)} holds if and only if \textup{(M$_{\mathrm s}$)}
holds for $n=2$.

\textup{(b)} Under \textup{(SD)}, every sequence of $k$ has a subsequence
along which $S_2(f,g)$ exists for every separated pair. It is given by a
distribution on $\mathfrak D_2$, invariant under the translations and $B_4$,
satisfies $S_2(\bar f,\bar g)=\overline{S_2(f,g)}$ and
$S_2(\bar g\circ\theta_\mu,g)\ge0$ for $g$ supported in $\{x_\mu>0\}$, and
for $f,g$ supported in a cube of side $L$, $y\ne0$, $\varepsilon'\in(0,
\varepsilon]$ and $\lambda|y|_\infty>L+4\varepsilon'$,
\[
\bigl|S_2(f,g(\cdot-\lambda y))\bigr|\le C_{\varepsilon'}\mathsf K_L^2
\|f\|_\infty\|g\|_\infty\,e^{-m_*(\lambda|y|_\infty-L-4\varepsilon')}
\]
with $C_{\varepsilon'}=\limsup_k\mathcal N_k(\varepsilon')/\mathcal N_k(
\varepsilon)$. The time translations define on the completion
$\mathcal H^{(1)}$ of the functions supported in $\{x_0>0\}$ for the form
$S_2(\bar g\circ\theta_0,g')$ a semigroup $e^{-tH^{(1)}}$ with
$\sigma(H^{(1)})\subset[m_*,\infty)$. Some limit $S_2$ is not identically
zero if and only if $\limsup_k\omega_k(\vartheta(\overline{A_k(g)})A_k(g))
/\mathcal N_k(\varepsilon)>0$ for some $g$ supported in $\{x_0>0\}$; under
\textup{(NE)} every limit is not identically zero, and then
$\sigma(H^{(1)})$ is a nonempty subset of $[m_*,\infty)$.
\end{corollary}

\begin{proof}
(a) If (M$_{\mathrm s}$) holds for $n=2$, let $h$ be supported in
$B_{\varepsilon'}$ with $\|h\|_\infty\le1$. For $a_k\le\varepsilon'$ the pair
$(\bar h\circ\theta_{0,k},h)$ lies in $\mathcal C_2(Q,\varepsilon')$ for a
cube $Q$ independent of $k$ and $h$, and $\omega_k(\vartheta(\overline{
A_k(h)})A_k(h))=\omega_k(A_k(\bar h\circ\theta_{0,k})A_k(h))$, so
$\mathcal N_k(\varepsilon')\le M_2(Q,\varepsilon')\mathcal N_k(\varepsilon)$
for large $k$. Conversely, let $(f,g)\in\mathcal C_2(Q,\delta)$ and
$\varepsilon'=\min(\varepsilon,\delta/8)$. The proof of
Theorem~\ref{thm:limitEtwo}(i), (ii) with $\varepsilon'$ in place of
$\varepsilon$ gives $|\omega_k(A_k(f)A_k(g))|\le\mathsf K_{4L/\delta}^2
\mathsf K_{\delta/4}^2\mathcal N_k(\varepsilon')\|f\|_\infty\|g\|_\infty$
for large $k$, and dividing by $\mathcal N_k(\varepsilon)$ and using (SD)
gives (M$_{\mathrm s}$) for $n=2$.

(b) By (a), the proof of Theorem~\ref{thm:limitEsep}(i) for $n=2$ gives the
limits and the distribution, and that of Theorem~\ref{thm:limitEsep}(ii),
(iii) the invariance, the conjugation identity and the positivity. The
decay follows from Theorem~\ref{thm:limitEtwo}(i) with $\varepsilon'$ in
place of $\varepsilon$, multiplied by $\mathcal N_k(\varepsilon')/\mathcal
N_k(\varepsilon)$, as in the proof of Theorem~\ref{thm:limitEtwo}(iv).
The semigroup comes from the proof of Theorem~\ref{thm:limitEsep}(iv)
restricted to single functions. Since $\ip{\Omega_k}{\Psi_{A_k(g)}}=0$,
Lemma~\ref{lem:limitElattice}(iii) gives $\omega_k(\vartheta(\overline{
A_k(g)})\tau_{t/a_k}A_k(g))\le e^{-m_*t}\omega_k(\vartheta(\overline{
A_k(g)})A_k(g))$, hence $\ip w{e^{-tH^{(1)}}w}\le e^{-m_*t}\|w\|^2$ on a dense
set of $w$, and $\|e^{-tH^{(1)}}\|\le e^{-m_*t}$. If the $\limsup$ is
positive for $g$, a subsequence along which the ratio converges to it has a
further subsequence with $S_2(\bar g\circ\theta_0,g)$ equal to that limit,
by the approximation of $\theta_{0,k}$ by $\theta_0$. Conversely, if
$S_2(\bar g\circ\theta_\mu,g)=0$ for all $\mu$ and all $g$ supported in
$\{x_\mu>0\}$, the Cauchy--Schwarz inequality for these positive forms and
translation invariance give $S_2(f,g)=0$ whenever $f$ and $g$ lie on
opposite sides of a coordinate hyperplane, and the decomposition in the
proof of Theorem~\ref{thm:limitEtwo}(ii) splits every separated pair into
such pairs; by $B_4$-invariance $S_2(\bar g\circ\theta_\mu,g)=S_2(\overline{
g\circ\pi_\mu}\circ\theta_0,g\circ\pi_\mu)$, so a nonzero $S_2$ has
$S_2(\bar g\circ\theta_0,g)>0$ for some $g$, and the ratio for $g$ converges
to it along the subsequence. Under (NE), $S_2(\bar g_0\circ\theta_0,g_0)$ is
at least the $\liminf$ in (NE), so $\mathcal H^{(1)}\ne0$.
\end{proof}

\emph{The short-distance comparison.} The comparison (SD) is a statement
about the spectrum of the transfer matrices. For $\Lambda>0$ let
$\mathbb E_k(\Lambda)$ be the spectral projection of $\mathbb T_k$ on
$[e^{-\Lambda a_k},1]$, the states of energy at most $\Lambda$ in physical
units, put $\mathsf K=\mathsf K_{1+a_0}=(5+2a_0)^4$ and, for $(r+1)a_k\le
\varepsilon$,
\[
\begin{split}
\mathcal N_k(\varepsilon;\Lambda)=\sup\bigl\{&\ip{\Psi_{A_k(h)}}{\mathbb
E_k(\Lambda)\Psi_{A_k(h)}}:\\
&\operatorname{supp}h\subset B_\varepsilon,\ \|h\|_\infty\le1\bigr\}.
\end{split}
\]
\begin{enumerate}[label=\textup{(UV)},leftmargin=*]
\item For every $\varepsilon'\in(0,\varepsilon)$ there are $\Lambda<\infty$
and $c>0$ with $\mathcal N_k(\varepsilon';\Lambda)\ge c\,\mathcal
N_k(\varepsilon')$ for all large $k$.
\end{enumerate}
(UV) says that the largest reflected norm of a unit packet near the
reflection plane is carried, up to a fixed fraction, by energies bounded in
physical units.

\begin{proposition}\label{prop:limitEsd}
Assume the hypothesis of Theorem~\textup{\ref{thm:limitEtwo}}.

\textup{(i)} For $(r+1)a_k\le\varepsilon'<\varepsilon$,
\[
\mathcal N_k(\varepsilon)\le\mathsf K^2\gamma_k^{2\lfloor(\varepsilon-
\varepsilon')/a_k\rfloor}\mathcal N_k(\varepsilon')\le\mathsf K^2
e^{-2m_*(\varepsilon-\varepsilon'-a_k)}\mathcal N_k(\varepsilon') .
\]

\textup{(ii)} \textup{(SD)} holds if and only if \textup{(UV)} holds.

\textup{(iii)} If \textup{(SD)} holds, then for every $\varepsilon'\in(0,
\varepsilon)$
\[
\limsup_k\frac1{a_k}\log\frac1{\gamma_k}\le\frac{\log(\mathsf K^2
C_{\varepsilon'})}{2(\varepsilon-\varepsilon')},\qquad C_{\varepsilon'}=
\limsup_k\frac{\mathcal N_k(\varepsilon')}{\mathcal N_k(\varepsilon)} .
\]
In particular, if $\gamma_k\le e^{-m_{\mathrm{lat}}}$ for a fixed
$m_{\mathrm{lat}}>0$ and all $k$, then $\mathcal N_k(\varepsilon')/\mathcal
N_k(\varepsilon)\to\infty$ for every $\varepsilon'\in(0,\varepsilon)$ and
\textup{(SD)} fails; this is the case under the hypotheses of
Corollary~\textup{\ref{cor:limitEstrong}} whenever $\mathcal
N_k(\varepsilon)>0$ for large $k$.
\end{proposition}

\begin{proof}
(i) Let $h$ be supported in $B_\varepsilon$ with $\|h\|_\infty\le1$, put
$n=\lfloor(\varepsilon-\varepsilon')/a_k\rfloor$ and $h'=h(\cdot+na_ke_0)$,
supported in a cube of side $1+a_0$ in $\{x_0\ge\varepsilon'\}$. By
Lemma~\ref{lem:limitElattice}(i) and the proof of
Lemma~\ref{lem:limitElattice}(iii), $\Psi_{A_k(h)}=\mathbb T_k^n
\Psi_{A_k(h')}$, and $\Psi_{A_k(h')}\perp\Omega_k$ because the packet is
centred. So $\|\Psi_{A_k(h)}\|\le\gamma_k^n\|\Psi_{A_k(h')}\|\le\gamma_k^n
\mathsf K\mathcal N_k(\varepsilon')^{1/2}$ by Lemma~\ref{lem:limitEbox}, and
$\gamma_k^n\le e^{-m_*a_kn}\le e^{-m_*(\varepsilon-\varepsilon'-a_k)}$.

(ii) First a version of Lemma~\ref{lem:limitEbox} for $\mathbb E=\mathbb
E_k(\Lambda)$. For a function $F$ of links in $\{x_0\ge1\}$ and $v\in\Z^4$
with $v_0=0$, the spectral measures of $\mathbb T_k$ at $\Psi_F$ and at
$\Psi_{\tau_vF}$ are measures on $[0,1]$ with the same moments
$\omega_k(\vartheta(\bar F)\tau_jF)=\omega_k(\tau_v(\vartheta(\bar F)
\tau_jF))$, $j\ge0$, so they coincide and $\|\mathbb E\Psi_{\tau_vF}\|=
\|\mathbb E\Psi_F\|$. If $g$ is supported in a cube of side $L$ in
$\{x_0\ge\varepsilon\}$, the proof of Lemma~\ref{lem:limitEbox} writes
$\Psi_{A_k(g)}$ as a sum of at most $\mathsf K_L$ vectors $\mathbb
T_k^{n_m}\Psi_{\tau_{v_m}A_k(h'_m)}$ with $(v_m)_0=0$, $h'_m$ supported in
$B_\varepsilon$ and $\|h'_m\|_\infty\le\|g\|_\infty$; since $\mathbb E$
commutes with $\mathbb T_k$ and $\|\mathbb T_k\|\le1$,
\[
\|\mathbb E\Psi_{A_k(g)}\|\le\mathsf K_L\,\mathcal N_k(\varepsilon;
\Lambda)^{1/2}\|g\|_\infty .
\]

Assume (UV) and let $\varepsilon'\in(0,\varepsilon)$, with $\Lambda$, $c$ as
in (UV). Take $h$ supported in $B_{\varepsilon'}$ with $\|h\|_\infty\le1$
and $\ip{\Psi}{\mathbb E\Psi}\ge\frac c2\mathcal N_k(\varepsilon')$,
$\Psi=\Psi_{A_k(h)}$, let $n=\lceil(\varepsilon-\varepsilon')/a_k\rceil$ and
$h_n=h(\cdot-na_ke_0)$, supported in a cube of side $1+a_0$ in
$\{x_0\ge\varepsilon\}$. With $\nu$ the spectral measure of $\mathbb T_k$ at
$\Psi$,
\[
\begin{split}
\|\Psi_{A_k(h_n)}\|^2&=\int\lambda^{2n}d\nu(\lambda)\ge e^{-2\Lambda a_kn}
\nu\bigl([e^{-\Lambda a_k},1]\bigr)\\
&\ge e^{-2\Lambda(\varepsilon-\varepsilon'+a_k)}\tfrac c2\mathcal
N_k(\varepsilon'),
\end{split}
\]
and Lemma~\ref{lem:limitEbox} bounds the left side by $\mathsf K^2\mathcal
N_k(\varepsilon)$. So $\mathcal N_k(\varepsilon')/\mathcal N_k(\varepsilon)
\le2c^{-1}\mathsf K^2e^{2\Lambda(\varepsilon-\varepsilon'+a_k)}$, which is
(SD).

Conversely, let (SD) hold and $\varepsilon'\in(0,\varepsilon)$, and fix a
number $C$ greater than $\limsup_k\mathcal N_k(\varepsilon')/\mathcal
N_k(\varepsilon)$, and put $\Lambda=\log(4C\mathsf K^2)/(\varepsilon-
\varepsilon')$. For $h$, $n$ and $h'$ as in the proof of (i), $\|\mathbb T_k(1-\mathbb E)\|\le
e^{-\Lambda a_k}$, so
\[
\|\Psi_{A_k(h)}\|=\|\mathbb T_k^n\Psi_{A_k(h')}\|\le\|\mathbb E
\Psi_{A_k(h')}\|+e^{-\Lambda a_kn}\|\Psi_{A_k(h')}\|,
\]
and the two forms of Lemma~\ref{lem:limitEbox} give
\[
\mathcal N_k(\varepsilon)\le2\mathsf K^2\bigl(\mathcal N_k(\varepsilon';
\Lambda)+e^{-2\Lambda a_kn}\mathcal N_k(\varepsilon')\bigr).
\]
For large $k$, $a_k\le
\frac12(\varepsilon-\varepsilon')$, so $a_kn\ge\frac12(\varepsilon-
\varepsilon')$ and $2C\mathsf K^2e^{-2\Lambda a_kn}\le\frac12$; with
$\mathcal N_k(\varepsilon')\le C\mathcal N_k(\varepsilon)$ this gives
$\mathcal N_k(\varepsilon')\le4C\mathsf K^2\mathcal
N_k(\varepsilon';\Lambda)$, which is (UV) at $\varepsilon'$.

(iii) By (i), $\mathcal N_k(\varepsilon')/\mathcal N_k(\varepsilon)\ge
\mathsf K^{-2}\gamma_k^{-2n}$ with $n\ge(\varepsilon-\varepsilon')/a_k-1$;
in particular $\mathsf K^2C_{\varepsilon'}\ge1$. For $C>C_{\varepsilon'}$
and large $k$ this gives $2n\log(1/\gamma_k)\le\log(\mathsf K^2C)$, that is
$a_k^{-1}\log(1/\gamma_k)\le\log(\mathsf K^2C)/(2(\varepsilon-\varepsilon'
-a_k))$, and $C\downarrow C_{\varepsilon'}$ gives the bound. Under a lattice
gap the same inequality gives $\mathcal N_k(\varepsilon')/\mathcal
N_k(\varepsilon)\ge\mathsf K^{-2}e^{2m_{\mathrm{lat}}((\varepsilon-
\varepsilon')/a_k-1)}\to\infty$. Corollary~\ref{cor:limitEstrong} provides
the lattice gap $m_{\mathrm{lat}}=3.28/(625e^2)$.
\end{proof}

So (SD) bounds the physical gap from above, and it fails in the
strong-coupling range of Corollary~\ref{cor:limitEstrong}. It does not
follow from invariance, reflection positivity and a gap bounded above and
below in physical units: a heavy species with a growing weight removes it.

\begin{proposition}\label{prop:limitEheavy}
Let $m>0$, $\varrho\in(0,1)$, $q_k=e^{-ma_k}$, let $\phi^{(1)}_k$ and
$\phi^{(2)}_k$ be independent centred Gaussian fields on $\Z^4$ with
covariances $\prod_\mu q_k^{|x_\mu-y_\mu|}$ and $\prod_\mu
\varrho^{|x_\mu-y_\mu|}$, let $\lambda_k>0$, $\phi_k=\phi^{(1)}_k+\lambda_k
\phi^{(2)}_k$, $A_k(f)=\sum_xa_k^4f(a_kx)\phi_k(x)$, and form $\mathcal
N_k(\varepsilon)$ with these packets and $r=0$.

\textup{(a)} The law of $\phi_k$ is invariant under translations and $B_4$
and reflection positive for the reflections in coordinate hyperplanes
through sites and bisecting links. For $q_k\ge \varrho$ the spectrum of its
transfer matrix in each coordinate direction on $\Omega_k^\perp$ lies in
$[0,q_k]$ and contains $q_k$: the gap is $m$ in physical units.

\textup{(b)} Given $\varepsilon>0$, there are $\lambda_k$ with $\mathcal
N_k(\varepsilon')/\mathcal N_k(\varepsilon)\to\infty$ for every
$\varepsilon'\in(0,\varepsilon)$, so that \textup{(SD)} fails.

\textup{(c)} For these $\lambda_k$ and every $Z_k$ for which
\textup{(M$_{\mathrm s}$)} holds at $n=2$, $Z_k^2\omega_k(A_k(f)A_k(g))\to0$
for every separated pair: every limit of the two-point functions vanishes.
\end{proposition}

\begin{proof}
(a) Each $\phi^{(i)}_k$ is the field of
Proposition~\ref{prop:osobstruction}(a), with $q_k$ replaced by $\varrho$
for $i=2$, which has the invariance and the
reflection positivity, with the transfer operators $P_1$, $P_2$ of spectra
$\{q_k^N\}$ and $\{\varrho^N\}$, $1$ simple, given in its proof. The pair
$(\phi^{(1)}_k,\phi^{(2)}_k)$ is then a reversible Markov chain in each
coordinate direction with transfer operator $P_1\otimes P_2$, of spectrum
$\{q_k^N\varrho^{N'}\}$ with $1$ simple, and the argument of that proof gives
$\E[\vartheta(\bar F)F']=\ip{g_F}{g_{F'}}$ for functions $F,F'$ of the pair
at positive times. The functions of $\phi_k$ at positive times are functions
of the pair there, so $\phi_k$ is reflection positive, its transfer matrix
is the restriction of $P_1\otimes P_2$ to an invariant subspace, and its
spectrum on $\Omega_k^\perp$ lies in $[0,\max(q_k,\varrho)]=[0,q_k]$. For a site
$x$ at positive time, $g_{\phi_k(x)}$ is a sum of two orthogonal
eigenvectors, of eigenvalues $q_k$ and $\varrho$, the first one nonzero, so $q_k$
is in the spectrum.

(b) Let $\vartheta$ fix the plane $\{x_0=c\}$, $|c|\le\frac12$, so that
$\vartheta x=(2c-x_0,\mathbf x)$. By independence and centring,
$\omega_k(\vartheta(\overline{A_k(h)})A_k(h))=\mathcal N^{(1)}(h)+
\lambda_k^2\mathcal N^{(2)}(h)$, with $\mathcal N^{(i)}(h)\ge0$ formed with
$\phi^{(i)}_k$. For $h$ supported in $\{x_0\ge a_k\}$,
\[
\begin{split}
\mathcal N^{(2)}(h)&=a_k^8\sum_{\mathbf x,\mathbf y}\overline{H(\mathbf x)}
H(\mathbf y)\prod_{i=1}^3\varrho^{|x_i-y_i|},\\
H(\mathbf x)&=\sum_{x_0}h(a_kx)\varrho^{x_0-c} .
\end{split}
\]
If $h$ is supported in $B_\varepsilon$ with $\|h\|_\infty\le1$ and
$a_k\le1$, then $|H|\le \varrho^{\varepsilon/a_k-1/2}/(1-\varrho)$, at most
$((2+a_0)/a_k)^3$ points $\mathbf x$ have $H(\mathbf x)\ne0$, and
$\sum_{\mathbf y}\prod_i\varrho^{|x_i-y_i|}=((1+\varrho)/(1-\varrho))^3$, so
\[
\mathcal N^{(2)}(h)\le U_k(\varepsilon)=c_\varrho a_k^5\varrho^{2\varepsilon/a_k},\qquad
c_\varrho=\frac{(2+a_0)^3(1+\varrho)^3}{\varrho(1-\varrho)^5} .
\]
For $\varepsilon'>0$ and $\tau\in(0,\frac12)$ let $h_*$ be continuous with
values in $[0,1]$, supported in $B_{\varepsilon'}$ and equal to $1$ on
$D=[\varepsilon'+\tau,\varepsilon'+1]\times[\tau,1]^3$. All terms of
$\mathcal N^{(2)}(h_*)$ are nonnegative; keeping $x=y$ with $x_0=\lceil
(\varepsilon'+\tau)/a_k\rceil$ and $a_k\mathbf x\in[\tau,1]^3$, for
$a_k\le\frac12(1-\tau)$,
\[
\mathcal N^{(2)}(h_*)\ge L_k(\varepsilon')=\Bigl(\frac{1-\tau}2\Bigr)^3
a_k^5\varrho^{2(\varepsilon'+\tau)/a_k+3} .
\]
Let $\mathcal N^{(1)}_k(\varepsilon)$ be the supremum of $\mathcal
N^{(1)}(h)$ over $h$ supported in $B_\varepsilon$ with $\|h\|_\infty\le1$.
For $a_kx,a_ky\in D_\varepsilon=[\varepsilon+\frac14,\varepsilon+1]\times
[\frac14,1]^3$ the covariance of $\phi^{(1)}_k(\vartheta x)$ and
$\phi^{(1)}_k(y)$ is at least $e^{-m(2\varepsilon+6)}$; with the function
$h_*$ for $\varepsilon$ and $\tau=\frac14$ this gives
$\mathcal N^{(1)}_k(\varepsilon)\ge\ell_0=(\frac38)^8e^{-m(2\varepsilon+6)}
>0$ for $a_k\le\frac38$, and it is finite. Put $\lambda_k^2=\mathcal
N^{(1)}_k(\varepsilon)/U_k(\varepsilon)$. Then $\mathcal N_k(\varepsilon)\le
\mathcal N^{(1)}_k(\varepsilon)+\lambda_k^2U_k(\varepsilon)=2\mathcal
N^{(1)}_k(\varepsilon)$ and $\mathcal N_k(\varepsilon')\ge\lambda_k^2
L_k(\varepsilon')$, so for $\tau<\varepsilon-\varepsilon'$
\[
\begin{split}
\frac{\mathcal N_k(\varepsilon')}{\mathcal N_k(\varepsilon)}&\ge
\frac{L_k(\varepsilon')}{2U_k(\varepsilon)}\\
&=\Bigl(\frac{1-\tau}2\Bigr)^3\frac{\varrho^4(1-\varrho)^5\,
\varrho^{-2(\varepsilon-\varepsilon'-\tau)/a_k}}{2(2+a_0)^3(1+\varrho)^3}
\to\infty .
\end{split}
\]

(c) Let $(f,g)\in\mathcal C_2(Q_0,\delta)$, $Q_0$ of side $L_0$, and fix
$\varepsilon',\tau>0$ with $\varepsilon'+\tau<\min(\varepsilon,\delta/2)$
and $\tau<\frac12$. For $a_k\le\varepsilon'$ the pair $(\bar h_*\circ
\theta_{0,k},h_*)$ lies in $\mathcal C_2(Q',\varepsilon')$ for a cube $Q'$
independent of $k$, so (M$_{\mathrm s}$) gives $Z_k^2\lambda_k^2
L_k(\varepsilon')\le Z_k^2\omega_k(\vartheta(A_k(h_*))A_k(h_*))\le
M=M_2(Q',\varepsilon')$, that is $Z_k^2\mathcal N^{(1)}_k(\varepsilon)\le MU_k(
\varepsilon)/L_k(\varepsilon')$. The covariance of $\phi^{(1)}_k$ is at
most $1$ and at most $(L_0/a_k+1)^4$ sites carry $f$ or $g$, so
$|\E[A^{(1)}_k(f)A^{(1)}_k(g)]|\le(L_0+1)^8\|f\|_\infty\|g\|_\infty$ for
$a_k\le1$, and
\[
Z_k^2\bigl|\E[A^{(1)}_k(f)A^{(1)}_k(g)]\bigr|\le\frac{M(L_0+1)^8}{\ell_0}
\,\frac{U_k(\varepsilon)}{L_k(\varepsilon')}\|f\|_\infty\|g\|_\infty\to0 .
\]
For the second field the sites carrying $f$ and $g$ are at
$\ell^\infty$ distance at least $\delta/a_k$, and $\sum_{|z|_\infty\ge d}
\prod_\mu \varrho^{|z_\mu|}\le8\varrho^d(1+\varrho)^3/(1-\varrho)^4$, so
$\lambda_k^2|\E[A^{(2)}_k(f)A^{(2)}_k(g)]|\le\lambda_k^2C_1a_k^4
\varrho^{\delta/a_k}\|f\|_\infty\|g\|_\infty$ with $C_1=8(L_0+1)^4(1+\varrho)^3/
(1-\varrho)^4$. Since $Z_k^2\lambda_k^2\le M/L_k(\varepsilon')$,
\[
\begin{split}
&Z_k^2\lambda_k^2\bigl|\E[A^{(2)}_k(f)A^{(2)}_k(g)]\bigr|\\
&\quad\le MC_1\Bigl(\frac2{1-\tau}\Bigr)^3\frac{\varrho^{(\delta-2
\varepsilon'-2\tau)/a_k-3}}{a_k}\|f\|_\infty\|g\|_\infty\to0 ,
\end{split}
\]
because $\delta>2(\varepsilon'+\tau)$. The cross terms vanish.
\end{proof}

In the example the part $\lambda_k^2\mathcal N^{(2)}$ of the reflected norm,
which produces the growth, is carried by energies at least
$a_k^{-1}\log(1/\varrho)\to\infty$, and (UV) fails, by the proof of
Proposition~\ref{prop:limitEsd}(ii), which uses only the invariance,
reflection positivity and the gap. For $\lambda_k=0$ it is the field of
Proposition~\ref{prop:osobstruction}(a), for which (SD) and
(M$_{\mathrm s}$) hold. Like that field, it is not a lattice gauge theory; it shows that
(SD), equivalently (UV), is an input on the ultraviolet behaviour of the
Wilson measure that reflection positivity and the gap do not supply.

\emph{The nonvanishing condition.} Under (SD) the condition (NE) is
exactly the nontriviality of the limits. Write $R_k(g)=\omega_k(\vartheta(\overline{
A_k(g)})A_k(g))/\mathcal N_k(\varepsilon)$ for $g$ supported in
$\{x_0\ge(r+1)a_k\}$.

\begin{proposition}\label{prop:limitEne}
Assume the hypothesis of Theorem~\textup{\ref{thm:limitEtwo}} and
\textup{(SD)}.

\textup{(i)} The following are equivalent: \textup{(NE)}; every limit $S_2$
of Corollary~\textup{\ref{cor:limitEtwo}(b)} is not identically zero; every
such limit has $\mathcal H^{(1)}\ne0$.

\textup{(ii)} If $\omega_k(\Phi_0\Phi_z)\ge c_k^2$ for all large $k$ and all
$z\in\Z^4$ with $|z|_\infty\ge2r+1$, then $R_k(g_0)\ge1$ for large $k$ and
every continuous $g_0$ with values in $[0,1]$, equal to $1$ on
$B_\varepsilon$ and supported in $\{x_0\ge\varepsilon/2\}$; in particular
\textup{(NE)} holds.
\end{proposition}

\begin{proof}
(i) The first statement implies the second by
Corollary~\ref{cor:limitEtwo}(b). The second and the third are equivalent:
$\mathcal H^{(1)}\ne0$ means $S_2(\bar g\circ\theta_0,g)>0$ for some $g$
supported in $\{x_0>0\}$, and the proof of Corollary~\ref{cor:limitEtwo}(b)
shows that a limit with this property for no $g$ vanishes identically.

Suppose (NE) fails, so that $\liminf_kR_k(g)=0$ for every $g\in C_c(\R^4)$
supported in $\{x_0>0\}$. Let $g_1,\dots,g_J$ be supported in a cube of side
$L$ and in $\{x_0\ge\eta\}$, $\eta>0$, let $D>0$ be dyadic and
$G=\sum_jg_j(\cdot-jDe_1)$. For large $k$, $jD/a_k\in\Z$ and
$R_k(g_j(\cdot-jDe_1))=R_k(g_j)$ by Lemma~\ref{lem:limitElattice}(i),(iii).
For $i\ne j$ the cross term $\ip{\Psi_{A_k(g_i(\cdot-iDe_1))}}
{\Psi_{A_k(g_j(\cdot-jDe_1))}}$ equals $\omega_k(A_k(\bar g_i(\cdot-iDe_1)
\circ\theta_{0,k})A_k(g_j(\cdot-jDe_1)))$, two packets in cubes of side $L$
whose projections on the $e_1$ axis are at distance at least $|i-j|D-L$; by
Theorem~\ref{thm:limitEtwo}(i) in the direction $e_1$ with $d=D-L-4
\varepsilon$, its modulus is at most $\mathcal N_k(\varepsilon)\mathsf
K_L^2e^{-m_*(D-L-4\varepsilon-1)}\max_j\|g_j\|_\infty^2$. Hence
$\sum_jR_k(g_j)\le R_k(G)+J^2\mathsf K_L^2e^{-m_*(D-L-4\varepsilon-1)}
\max_j\|g_j\|_\infty^2$ for large $k$, and since $\liminf_kR_k(G)=0$ and $D$
is arbitrary, $\liminf_k\sum_jR_k(g_j)=0$.

Enumerate as $g_1,g_2,\dots$ the elements of the countable set $\mathcal G$
of the proof of Theorem~\ref{thm:limitEsep}(i) that are supported in
$\{x_0>0\}$, and choose $k_1<k_2<\cdots$ with $\sum_{j\le J}R_{k_J}(g_j)<
1/J$. Then $R_{k_J}(g_j)\to0$ for every $j$. Let $g$ be supported in a cube
of side $L$ and in $\{x_0\ge\eta\}$, and let $\tau\in(0,\min(\eta,1)/2]$. That proof
gives $g_j\in\mathcal G$ with $\|g-g_j\|_\infty<\tau$ and support within
$\tau$ of $\operatorname{supp}g$, so $g-g_j$ is supported in a cube of side
$L+1$ in $\{x_0\ge\eta/2\}$, and by Lemma~\ref{lem:limitEbox}
\[
R_k(g)^{1/2}\le R_k(g_j)^{1/2}+\mathsf K_{L+1}\Bigl(\frac{\mathcal N_k(
\eta/2)}{\mathcal N_k(\varepsilon)}\Bigr)^{1/2}\tau .
\]
The ratio has finite $\limsup$, by (SD) if $\eta/2<\varepsilon$ and by
Proposition~\ref{prop:limitEsd}(i) otherwise. As $\tau$ is arbitrary,
$R_{k_J}(g)\to0$. By Corollary~\ref{cor:limitEtwo}(b) a subsequence of
$(k_J)$ has a limit $S_2$, and by the approximation of $\theta_{0,k}$ by
$\theta_0$ in the proof of Theorem~\ref{thm:limitEsep}(iii), $S_2(\bar g
\circ\theta_0,g)=\lim_JR_{k_J}(g)=0$ for every $g$ supported in
$\{x_0>0\}$. So this limit vanishes identically, and the second statement
fails.

(ii) Let $h$ be supported in $B_\varepsilon$ with $\|h\|_\infty\le1$, and
$(r+1)a_k\le\varepsilon/2$. By Lemma~\ref{lem:limitElattice}(i),
$\omega_k(\vartheta(\overline{A_k(h)})A_k(h))=\sum_{x,y}a_k^8\overline{h(a_k
x)}h(a_ky)K(x,y)$ with $K(x,y)=\omega_k(\Phi_{\vartheta x}\Phi_y)-c_k^2=
\omega_k(\Phi_0\Phi_{y-\vartheta x})-c_k^2$. For $a_kx_0,a_ky_0\ge
\varepsilon/2$, $x_0,y_0\ge r+1$ and the time component of $y-\vartheta x$
is $x_0+y_0-2c\ge2r+1$, so $K(x,y)\ge0$ and the sum is at most
$\sum_{x,y}a_k^8g_0(a_kx)g_0(a_ky)K(x,y)=\omega_k(\vartheta(A_k(g_0))
A_k(g_0))$, because $|h|\le g_0$. Taking the supremum over $h$ gives
$\mathcal N_k(\varepsilon)\le\omega_k(\vartheta(A_k(g_0))A_k(g_0))$.
\end{proof}

The condition of (ii) is a correlation inequality of Griffiths type for the
connected two-point function of $\Phi$; it is not proved here for the
Wilson measure.

\emph{Products of packets.} For $n\ge3$ the moment bound reduces to
reflected norms of products. Consider
\begin{enumerate}[label=\textup{(RN)},leftmargin=*]
\item For every $m\ge1$, every cube $Q$ and every $\delta>0$ there are
$R_m(Q,\delta)<\infty$ and $k_0$ such that
\[
Z_k^{2m}\omega_k\bigl(\vartheta(\bar P_k)P_k\bigr)\le R_m(Q,\delta)
\prod_{j=1}^m\|f_j\|_\infty^2,\qquad P_k=\prod_{j=1}^mA_k(f_j),
\]
for all $k\ge k_0$ and $(f_1,\dots,f_m)\in\mathcal C_m(Q,\delta)$ with
supports in $\{x_0\ge\delta\}$.
\end{enumerate}
We write (RN$_m$) for the statement at a fixed $m$, and (M$_{\mathrm s,n}$)
for (M$_{\mathrm s}$) at a fixed $n$.

\begin{proposition}\label{prop:limitEreflect}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}.

\textup{(i)} \textup{(M$_{\mathrm s,2m}$)} implies \textup{(RN$_m$)}.

\textup{(ii)} Let $n\ge2$. If \textup{(RN$_i$)} holds for $1\le i\le n-1$, then
\textup{(M$_{\mathrm s,n}$)} holds, with
\[
M_n(Q,\delta)=\mathsf K_{2nL/\delta}^{\,n}\max_{1\le i\le n-1}\bigl(R_i(Q^*,
\delta_n)R_{n-i}(Q^*,\delta_n)\bigr)^{1/2}
\]
for $Q$ of side $L$, $Q^*=[-L-2,L+2]^4$ and $\delta_n=\delta/(16(n+1))$.

\textup{(iii)} \textup{(M$_{\mathrm s}$)} holds if and only if
\textup{(RN)} holds, and \textup{(M$_{\mathrm s,2}$)} if and only if
\textup{(RN$_1$)}. With $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$ as in
Theorem~\textup{\ref{thm:limitEtwo}}, \textup{(RN$_1$)} is equivalent to
\textup{(SD)}, and \textup{(M$_{\mathrm s,3}$)} follows from \textup{(SD)}
and \textup{(RN$_2$)}.
\end{proposition}

\begin{proof}
(i) Let $(f_j)\in\mathcal C_m(Q,\delta)$ be supported in $\{x_0\ge\delta\}$
and $a_k\le\delta$. The functions $\bar f_j\circ\theta_{0,k}$ are supported in
$\{x_0\le a_k-\delta\}$, so the $2m$-tuple of these and the $f_j$ lies in
$\mathcal C_{2m}(Q',\delta)$ for a cube $Q'$ containing $Q$ and all
$\theta_{0,k}(Q)$, and $\omega_k(\vartheta(\bar P_k)P_k)=\omega_k(\prod_j
A_k(\bar f_j\circ\theta_{0,k})\prod_jA_k(f_j))$ by
Lemma~\ref{lem:limitElattice}(i). (M$_{\mathrm s,2m}$) gives (RN$_m$) with
$R_m(Q,\delta)=M_{2m}(Q',\delta)$.

(ii) Let $(f_j)\in\mathcal C_n(Q,\delta)$, $s=\delta/(2n)$, and decompose
every $f_j$ with the functions $\chi^s_\kappa$ of the proof of
Theorem~\ref{thm:limitEsep}(vi); at most $\mathsf K_{L/s}=\mathsf
K_{2nL/\delta}$ pieces of each are nonzero, each with norm at most
$\|f_j\|_\infty$. Fix a nonzero term, with pieces in closed cubes
$C_1,\dots,C_n$ of side $s$, points $p\in C_1$ and $q\in C_2$ in the supports
and $\mu$ with $q_\mu-p_\mu\ge\delta$ (after exchanging $f_1$ and $f_2$).
The projections of the $C_j$ on the $\mu$ axis have total length $\delta/2$,
so their complement in $[p_\mu,q_\mu]$ contains an interval of length at
least $\delta/(2(n+1))$; let $c$ be its midpoint. Every projection is at
distance at least $\delta/(4(n+1))=4\delta_n$ from $c$; let $I$ and $J$ be
the indices of the cubes below and above $c$, nonempty since $1\in I$ and
$2\in J$. Translate all pieces by one vector of $a_k\Z^4$ so that $c$ moves
within $a_k/2$ of the plane $\{x_\mu=a_kc_\mu\}$ fixed by $\theta_{\mu,k}$,
$|c_\mu|\le\frac12$, and so that the pieces lie in $Q^*$; the moment does not
change. For $a_k\le2\delta_n$ the pieces of $I$ lie in $\{x_\mu\le a_kc_\mu
-3\delta_n\}$ and those of $J$ in $\{x_\mu\ge a_kc_\mu+3\delta_n\}$. With
$F=\prod_{j\in I}A_k(\bar f'_j\circ\theta_{\mu,k})$ and $G=\prod_{j\in J}
A_k(f'_j)$, $f'_j$ the translated pieces, Lemma~\ref{lem:limitElattice}(i)
gives $\prod_{j\in I}A_k(f'_j)=\vartheta_\mu(\bar F)$, and by the invariance
under $\pi_\mu$ and the Cauchy--Schwarz inequality for the positive form of
Lemma~\ref{lem:limitElattice}(iii),
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nA_k(f'_j)\Bigr)\Bigr|=|\omega_k(
\vartheta(\overline{\pi_\mu F})\pi_\mu G)|\le N_0(\pi_\mu F)N_0(\pi_\mu G).
\]
The factors of $\pi_\mu F$ and $\pi_\mu G$ are supported in $Q^*$ and in
$\{x_0\ge3\delta_n-a_k\}\subset\{x_0\ge\delta_n\}$, pairwise at distance at
least $\delta$, so (RN$_{|I|}$) and (RN$_{|J|}$) bound $Z_k^nN_0(\pi_\mu F)
N_0(\pi_\mu G)$ by $(R_{|I|}R_{|J|})^{1/2}\prod_j\|f_j\|_\infty$ for large $k$.
Summing over the at most $\mathsf K_{2nL/\delta}^n$ terms gives the claim.

(iii) The first two statements follow from (i) and (ii). For $Z_k=\mathcal
N_k(\varepsilon)^{-1/2}$, (RN$_1$) at $Q\supset B_{\varepsilon'}$ and
$\delta=\varepsilon'$ gives $\mathcal N_k(\varepsilon')\le R_1\mathcal
N_k(\varepsilon)$, which is (SD); conversely Lemma~\ref{lem:limitEbox}
bounds the left side of (RN$_1$) by $\mathsf K_L^2\|f\|_\infty^2$ times
$\mathcal N_k(\delta)/\mathcal N_k(\varepsilon)$, which is bounded by (SD)
for $\delta<\varepsilon$ and by Proposition~\ref{prop:limitEsd}(i) for
$\delta\ge\varepsilon$. The last claim is (ii) for $n=3$.
\end{proof}

The Cauchy--Schwarz inequality of reflection positivity bounds a moment by
the reflected norms of the products of the two groups of packets on the two
sides of a plane, and for $n\ge3$ one group contains at least two packets;
the reduction therefore stops at (RN$_m$) with $m\ge2$, the reflected norms
of products of separated packets. If the packets are jointly Gaussian,
Wick's formula writes $\omega_k(\vartheta(\bar P_k)P_k)$ as a sum of
$(2m-1)!!$ products of covariances of separated pairs, and (RN) follows from
(RN$_1$) by (ii) with $n=2$; for the Wilson measure (RN$_m$) with $m\ge2$ is
not proved.

\emph{Rotations at separated points.} The hypercubic group fixes the
lowest anisotropy that a separated two-point function can carry. Let
$\mathcal P_l$ be the space of homogeneous polynomials of degree $l$ on
$\R^4$, $\mathcal Y_l\subset\mathcal P_l$ the harmonic ones, and
$\mathcal Y_l^{B_4}$ the elements of $\mathcal Y_l$ invariant under $B_4$.
Put
\[
\begin{split}
Y_4(z)&=\sum_\mu z_\mu^4-\tfrac12|z|^4,\\
Y_6(z)&=\sum_\mu z_\mu^6-\tfrac54|z|^2\sum_\mu z_\mu^4+\tfrac5{16}|z|^6 .
\end{split}
\]

\begin{lemma}\label{lem:limitEharm}
$\mathcal Y_l^{B_4}=0$ for odd $l$, and $\dim\mathcal Y_{2j}^{B_4}=
p(j)-p(j-1)$ for $j\ge1$, where $p(j)$ is the number of partitions of $j$
into at most four parts. In particular $\dim\mathcal Y_l^{B_4}$ is $0$, $1$,
$1$, $2$ for $l=2,4,6,8$, and $\mathcal Y_4^{B_4}=\R Y_4$,
$\mathcal Y_6^{B_4}=\R Y_6$.
\end{lemma}

\begin{proof}
A sign change $z_\mu\mapsto-z_\mu$ multiplies a monomial by $-1$ to the
power of its degree in $z_\mu$, so a polynomial invariant under the sign
changes contains only monomials of even degree in every variable; it is a
polynomial in $w_\mu=z_\mu^2$, and invariance under the permutations makes
it symmetric in $w_0,\dots,w_3$. The monomial symmetric polynomials
$m_\kappa(w)$, $\kappa$ a partition of $j$ into at most four parts, form a
basis of the symmetric polynomials of degree $j$ in four variables, so
$\dim\mathcal P_{2j}^{B_4}=p(j)$ and $\mathcal P_l^{B_4}=0$ for odd $l$.
By~\cite[Ch.~IV]{SW71}, $\mathcal P_l=\mathcal Y_l\oplus|z|^2\mathcal
P_{l-2}$, and both summands are invariant under $\mathrm O(4)$, so the
projections on them commute with $B_4$ and $\mathcal P_l^{B_4}=\mathcal
Y_l^{B_4}\oplus|z|^2\mathcal P_{l-2}^{B_4}$; multiplication by $|z|^2$ is
injective. This gives the dimension, and $p(0),\dots,p(4)$ are $1,1,2,3,5$.
In $\R^4$, $\Delta|z|^{2i}=2i(2i+2)|z|^{2i-2}$, $\Delta\sum_\mu z_\mu^{2i}=
2i(2i-1)\sum_\mu z_\mu^{2i-2}$ and $\Delta(|z|^2\sum_\mu z_\mu^4)=
24\sum_\mu z_\mu^4+12|z|^4$, so $\Delta Y_4=12|z|^2-\frac12\cdot24|z|^2=0$
and $\Delta Y_6=30\sum_\mu z_\mu^4-\frac54(24\sum_\mu z_\mu^4+12|z|^4)+
\frac5{16}\cdot48|z|^4=0$. Both are invariant and nonzero, since
$Y_4(e_0)=\frac12$ and $Y_6(e_0)=\frac1{16}$.
\end{proof}

\begin{proposition}\label{prop:limitEaniso}
Let $S_2$ be a bilinear form on the separated pairs, invariant under the
translations and $B_4$, with $S_2(f,g)=\iint f(x)g(y)K(x-y)\,dx\,dy$ for
separated pairs, where $K$ is square integrable on every compact subset of
$\R^4\setminus\{0\}$.

\textup{(i)} For $\varphi\in C_c(\R^4\setminus\{0\})$ and $g_\varepsilon=
\varepsilon^{-4}\chi(\cdot/\varepsilon)$, $\chi\ge0$ continuous with
$\int\chi=1$ and support in $[-1,1]^4$,
\[
\int K\varphi\,dz=\lim_{\varepsilon\to0}S_2(\varphi,g_\varepsilon),
\]
so $K$ is determined almost everywhere by $S_2$. For $R\in\mathrm O(4)$,
$S_2(f\circ R^{-1},g\circ R^{-1})=S_2(f,g)$ for all separated pairs if and
only if $K\circ R=K$ almost everywhere; in particular $K\circ g=K$ for
$g\in B_4$.

\textup{(ii)} For almost every $\rho>0$, $K(\rho\,\cdot)\in L^2(S^3)$ and
$K(\rho\omega)=\sum_{j\ge0}K_{2j}(\rho,\omega)$ in $L^2(S^3)$, with
$K_{2j}(\rho,\cdot)$ the restriction of an element of
$\mathcal Y_{2j}^{B_4}$. Hence $K_2=0$, $K_0(\rho)$ is the mean of $K$ on
the sphere of radius $\rho$, and there are measurable $k_4,k_6$ with
\[
K_4(\rho,\omega)=k_4(\rho)Y_4(\omega),\qquad K_6(\rho,\omega)=
k_6(\rho)Y_6(\omega).
\]

\textup{(iii)} The following are equivalent: \textup{(a)} $S_2$ is
invariant under $\mathrm O(4)$ on the separated pairs; \textup{(b)} it is
invariant under one $R\in\mathrm O(4)$ of infinite order; \textup{(c)}
$K_{2j}(\rho,\cdot)=0$ for every $j\ge2$ and almost every $\rho$;
\textup{(d)} $K(z)=K_0(|z|)$ for almost every $z$.
\end{proposition}

\begin{proof}
(i) Let $\varphi$ be supported in $\{|z|_\infty\ge3\eta\}$ and
$\varepsilon\le\eta$; the pair $(\varphi,g_\varepsilon)$ is separated by
at least $2\eta$, and
\[
S_2(\varphi,g_\varepsilon)=\int K(z)\varphi_\varepsilon(z)\,dz,\qquad
\varphi_\varepsilon(z)=\int\varphi(z+y)g_\varepsilon(y)\,dy .
\]
The functions $\varphi_\varepsilon$ are supported in one compact subset of
$\R^4\setminus\{0\}$ and converge uniformly to $\varphi$, and $K$ is
integrable there. For $R\in\mathrm O(4)$ the substitution $x=Ru$, $y=Rv$
gives $S_2(f\circ R^{-1},g\circ R^{-1})=\iint f(u)g(v)K(R(u-v))\,du\,dv$, so
invariance holds if and only if the form with kernel $K\circ R-K$ vanishes
on the separated pairs, and by the formula just proved this happens if and
only if $K\circ R=K$ almost everywhere.

(ii) By Fubini's theorem in polar coordinates, $K(\rho\,\cdot)\in L^2(S^3)$
for almost every $\rho$, and for each of the finitely many $g\in B_4$,
$K(\rho g\,\cdot)=K(\rho\,\cdot)$ for almost every $\rho$. The restrictions
of the spaces $\mathcal Y_l$ to $S^3$ are orthogonal in $L^2(S^3)$ and span
it~\cite[Ch.~IV]{SW71}; each is invariant under $\mathrm O(4)$, so the
orthogonal projections on them commute with composition by elements of
$\mathrm O(4)$. The component of degree $l$ of $K(\rho\,\cdot)$ is
therefore invariant under $B_4$, and Lemma~\ref{lem:limitEharm} gives the
claims.

(iii) Let $G_K$ be the set of $R\in\mathrm O(4)$ with $K\circ R=K$ almost
everywhere. On every closed annulus $A=\{r\le|z|\le r'\}$, $0<r<r'$, the
map $R\mapsto K\circ R$ into $L^2(A)$ is continuous, as one sees by
approximating $K$ in $L^2(A)$ by continuous functions; so $G_K$ is a closed
subgroup of $\mathrm O(4)$, and it contains $B_4$ by (i). By the proof of
Proposition~\ref{prop:rotations}(iv), which uses only these two properties,
$G_K$ is finite or equal to $\mathrm O(4)$, so (a) and (b) are equivalent
by (i). If (a) holds, let $R_1,R_2,\dots$ be dense in $\mathrm O(4)$; for
almost every $\rho$, $K(\rho R_i\,\cdot)=K(\rho\,\cdot)$ in $L^2(S^3)$ for
every $i$, hence, by continuity of $R\mapsto u\circ R$ in $L^2(S^3)$, for
every $R$, and each component $K_l(\rho,\cdot)$ is the restriction of an
$\mathrm O(4)$-invariant element of $\mathcal Y_l$. Such an element is
constant on spheres, hence equal to $c|z|^l$, and
$\Delta|z|^l=l(l+2)|z|^{l-2}$ vanishes only for $l=0$; so (d) holds. (d)
implies (c), (c) implies (d) because $K_2=0$, and (d) implies (a) by (i).
\end{proof}

So the part of a separated two-point kernel that is invariant under $B_4$
and not under $\mathrm O(4)$ has no components of degree below four, and
its component of degree four has the fixed angular profile $Y_4$, with one
radial coefficient $k_4$; by (i), $\int K(z)Y_4(z)\psi(|z|)\,dz=\lim_{\varepsilon\to0}
S_2(Y_4\psi(|\cdot|),g_\varepsilon)$ for $\psi\in C_c((0,\infty))$, a
separated two-point function of packets. By (iii), (W$_{\mathrm s}$) for
$n=2$ is the vanishing of all $K_{2j}$ with $j\ge2$. Reflection positivity
and clustering do not remove the component of degree four, by
Proposition~\ref{prop:limitEproduct}(iv) below.

Two statements about the lattice moments
\[
M_k(x)=\omega_k\Bigl(\prod_{j=1}^n(\Phi_{x_j}-c_k)\Bigr),\qquad
x=(x_1,\dots,x_n)\in(\Z^4)^n,
\]
give (W$_{\mathrm s}$). For $0<\delta<\Lambda$ let $\mathcal W_k(\delta,
\Lambda)$ be the set of $x\in(\Z^4)^n$ with $\delta/a_k\le|x_i-x_j|\le
\Lambda/a_k$ for $i\ne j$, $|\cdot|$ being the Euclidean norm. For $n\ge2$:
\begin{enumerate}[label=\textup{(SB$_n$)},leftmargin=*]
\item for $0<\delta<\Lambda$,
\[
b_n(\delta,\Lambda)=\limsup_k\sup_{x\in\mathcal W_k(\delta,\Lambda)}
Z_k^n|M_k(x)|<\infty ;
\]
\end{enumerate}
\begin{enumerate}[label=\textup{(RI$_n$)},leftmargin=*]
\item for $0<\delta<\Lambda$, $\lim_k\sup Z_k^n|M_k(x)-M_k(x')|=0$, the
supremum over the pairs $x,x'\in\mathcal W_k(\delta,\Lambda)$ with
$\bigl||x_i-x_j|-|x'_i-x'_j|\bigr|\le4$ for all $i<j$.
\end{enumerate}
(SB$_n$) is a pointwise bound of Symanzik type on the renormalised lattice
moments at separated points. (RI$_n$) says that at separations of physical
size, that is of order $1/a_k$ lattice units, the renormalised moments
depend on the configuration only through its mutual Euclidean distances,
up to an error that tends to zero, when these distances are changed by at
most four lattice units. This is rotation invariance at large lattice
distance, the form in which the restoration of rotation invariance
predicted by Symanzik's improvement programme enters; neither statement is
proved here for the Wilson measure.

\begin{theorem}\label{thm:limitErot}
Let the states $\omega_k$ be invariant under the translations of $\Z^4$,
let $\Phi$ be as above and $Z_k>0$, and let $n\ge2$.

\textup{(i)} \textup{(SB$_n$)} implies \textup{(M$_{\mathrm s}$)} for this
$n$.

\textup{(ii)} \textup{(SB$_n$)} and \textup{(RI$_n$)} imply that for every
$R\in\mathrm O(4)$ and every separated $n$-tuple
\[
\lim_k\Bigl[\omega_k\Bigl(\prod_jZ_kA_k(f_j\circ R^{-1})\Bigr)-\omega_k
\Bigl(\prod_jZ_kA_k(f_j)\Bigr)\Bigr]=0 .
\]

\textup{(iii)} If \textup{(SB$_n$)} and \textup{(RI$_n$)} hold for every
$n\ge2$, then \textup{(M$_{\mathrm s}$)} holds and \textup{(W$_{\mathrm
s}$)} holds for every $R$. Under the hypothesis of
Theorem~\textup{\ref{thm:avgtransfer}} every limit of
Theorem~\textup{\ref{thm:limitEsep}} then has $G_S=\mathrm O(4)$, and with
\textup{(U$_{\mathrm s}$)} the conclusions of
Corollary~\textup{\ref{cor:limitEexact}} hold.

\textup{(iv)} Under \textup{(SB$_2$)} and \textup{(RI$_2$)}, every
subsequence has a further subsequence along which
$\lim_kZ_k^2\omega_k(A_k(f)A_k(g))=\iint f(x)g(y)K(x-y)\,dx\,dy$ for every
separated pair, with $K(z)=K_0(|z|)$ and $K_0$ bounded on every compact
subset of $(0,\infty)$.
\end{theorem}

\begin{proof}
For $u\in\R^4$ let $\varrho_k(u)$ be the point of $\Z^4$ nearest to
$u/a_k$, ties broken by a fixed rule. Then $|u/a_k-\varrho_k(u)|\le1$, the
half diagonal of the unit cube of $\Z^4$, and each set
$\varrho_k^{-1}(x)$ is, up to a null set, the cube of side $a_k$ centred at
$a_kx$. Let $(f_j)\in\mathcal C_n(Q,\delta)$, $Q$ of side $L$, so that all
supports lie in a ball $B$ of radius $L$, points of different supports are
at Euclidean distance between $\delta$ and $2L$, and the same holds for the
rotated functions $f_j\circ R^{-1}$ with the ball $RB$ about the rotated
centre. Let $a_k\le\min(\delta/4,L/2)$ and put $F(u)=\prod_jf_j(u_j)$,
$\mathcal B_k(F)=\omega_k(\prod_jZ_kA_k(f_j))$ and
\[
I_k(F)=\int F(u)\,Z_k^nM_k\bigl(\varrho_k(u_1),\dots,\varrho_k(u_n)\bigr)
\,du .
\]

(i) $\mathcal B_k(F)=Z_k^na_k^{4n}\sum_x\prod_jf_j(a_kx_j)M_k(x)$, the nonzero terms
have $x\in\mathcal W_k(\delta,2L)$, and at most $(3L/a_k)^4$ sites $x_j$
have $a_kx_j\in B$, because the cubes of side $a_k$ about them are disjoint
and lie in a ball of radius $L+a_k\le\frac32L$ and volume at most
$\frac{\pi^2}2(\frac32L)^4<(3L)^4$. So $|\mathcal B_k(F)|\le(b_n(\delta,2L)+1)(3L)^{4n}
\prod_j\|f_j\|_\infty$ for large $k$.

(ii) Since $\varrho_k$ is constant on the cubes,
\[
I_k(F)-\mathcal B_k(F)=\sum_xZ_k^nM_k(x)\int_{\prod_j\varrho_k^{-1}(x_j)}
\bigl(F(u)-F(a_kx)\bigr)du .
\]
A nonzero term has $|u_j-a_kx_j|\le a_k$ for some $u_j$ in the support of
$f_j$, hence $x\in\mathcal W_k(\delta/2,3L)$, and the number of such $x$
is at most $(3L/a_k)^{4n}$, the cubes about the $x_j$ lying in a ball of
radius $L+2a_k\le2L$ and volume $8\pi^2L^4<(3L)^4$. So $|I_k(F)-\mathcal B_k(F)|\le(b_n(\delta/2,3L)+1)
(3L)^{4n}\varpi_F(a_k)$ for large $k$, with $\varpi_F(s)$ the largest
change of $F$ when every $u_j$ moves by at most $s$; it tends to $0$, and
the same holds for $F_R(u)=\prod_jf_j(R^{-1}u_j)$. By the substitution
$u=Rv$,
\[
I_k(F_R)-I_k(F)=\int F(v)Z_k^n\bigl[M_k(x'(v))-M_k(x(v))\bigr]dv,
\]
with $x_j(v)=\varrho_k(v_j)$ and $x'_j(v)=\varrho_k(Rv_j)$. For $v$ in the
support of $F$, $|x_i-x_j|$ and $|x'_i-x'_j|$ differ from $|v_i-v_j|/a_k=
|Rv_i-Rv_j|/a_k$ by at most $2$, hence from each other by at most $4$, and
both configurations lie in $\mathcal W_k(\delta/2,3L)$. By
(RI$_n$) the bracket is at most $\epsilon_k\to0$, and $|I_k(F_R)-I_k(F)|\le
\epsilon_k\prod_j\|f_j\|_{L^1}$.

(iii) The first claims are (i) and (ii) for every $n$, and the rest is
Theorem~\ref{thm:limitEsep}(vii) and Corollary~\ref{cor:limitEexact}.

(iv) By translation invariance $M_k(x_1,x_2)=G_k(x_2-x_1)$ with
$G_k(y)=M_k(0,y)$; put $\kappa_k(z)=Z_k^2G_k(\varrho_k(z))$. For separated
$f,g$ as above, $y=\varrho_k(v)-\varrho_k(u)$ and $y'=\varrho_k(v-u)$ have
$|y|$ and $|y'|$ within $2$ and $1$ of $|v-u|/a_k$, so (RI$_2$) and the
proof of (ii) give $Z_k^2\omega_k(A_k(f)A_k(g))-\iint f(u)g(v)\kappa_k(v-u)
\,du\,dv\to0$. For $r\le|z|\le r'$ and large $k$, $|\varrho_k(z)|\in[r/(2a_k),
2r'/a_k]$, so $|\kappa_k|\le b_2(r/2,2r')+1$ there, and $|\kappa_k(Rz)-
\kappa_k(z)|\to0$ uniformly there for every $R\in\mathrm O(4)$ by (RI$_2$),
since $|\varrho_k(Rz)|$ and $|\varrho_k(z)|$ differ by at most $2$. A
diagonal subsequence converges weakly-$*$ in $L^\infty$ of every annulus
to some $K$, and then $K\circ R=K$ almost everywhere for every $R$. For
separated $f,g$, $\iint f(u)g(v)\kappa_k(v-u)\,du\,dv=\int\kappa_k(z)
\Theta(z)\,dz$ with $\Theta(z)=\int f(u)g(u+z)\,du$ integrable and
supported in an annulus, so the limit is $\iint f(u)g(v)K(v-u)\,du\,dv$, and
$K(-z)=K(z)$. Proposition~\ref{prop:limitEaniso}(iii) gives $K(z)=K_0(|z|)$
almost everywhere.
\end{proof}

Part (i) does not use the averaged condition, and parts (i), (ii), (iv) use
of the states only their translation invariance. (SB$_n$) alone does not
give (W$_{\mathrm s}$), and neither do reflection positivity, the gap in
every coordinate direction and non-Gaussian moments, by the following
family; it is not a lattice gauge theory, and, as in
Remark~\ref{rem:limitEscope}, the proofs of this subsection use the states
only through the properties in (i) below.

\begin{proposition}\label{prop:limitEproduct}
Let $m>0$, $q_k=e^{-ma_k}$, $p\ge1$, let $\phi^{(1)},\dots,\phi^{(p)}$ be
independent copies of the Gaussian field of
Proposition~\textup{\ref{prop:osobstruction}(a)}, $\Phi_x=\prod_i
\phi^{(i)}_x$, $A_k(f)=\sum_xa_k^4f(a_kx)\Phi_x$ and $Z_k=1$.

\textup{(i)} The law of $(\phi^{(1)},\dots,\phi^{(p)})$ is invariant under
translations and $B_4$, reflection positive for the reflections in
coordinate hyperplanes through sites and bisecting links, and its transfer
matrix in each coordinate direction has spectrum $\{q_k^N:N\ge0\}$ with $1$
a simple eigenvalue.

\textup{(ii)} For all $n$ and $f_j\in C_c(\R^4)$ the moments converge,
\[
\begin{split}
&\lim_k\omega_k\Bigl(\prod_jA_k(f_j)\Bigr)\\
&\quad=\int\prod_jf_j(u_j)\Bigl(\sum_\pi\prod_{\{a,b\}\in\pi}
e^{-m\|u_a-u_b\|_1}\Bigr)^pdu,
\end{split}
\]
the sum over the perfect matchings $\pi$ of $\{1,\dots,n\}$; for $f_j$
supported in a cube of side $L\ge a_k$ they are at most
$(n!)^p(2L)^{4n}\prod_j\|f_j\|_\infty$. So \textup{(M)},
\textup{(M$_{\mathrm s}$)}, \textup{(SB$_n$)} and \textup{(U$_{\mathrm
s}$)} hold.

\textup{(iii)} For $p\ge2$ the limit is not Gaussian.

\textup{(iv)} $G_S=B_4$, \textup{(RI$_2$)} fails, and the kernel
$K(z)=e^{-pm\|z\|_1}$ of $S_2$ has $k_4\ne0$ on a set of positive measure.
\end{proposition}

\begin{proof}
(i) In each coordinate direction the field $(\phi^{(1)},\dots,\phi^{(p)})$
is the stationary reversible Markov chain with transition operator
$P^{\otimes p}$, $P$ that of the proof of
Proposition~\ref{prop:osobstruction}(a); the spectrum of $P^{\otimes p}$
consists of the products $q^{N_1+\dots+N_p}$, and $1$ is simple. That proof
uses only these properties.

(ii) By independence and Wick's formula, $\omega_k(\prod_j\Phi_{x_j})=
\bigl(\sum_\pi\prod_{\{a,b\}\in\pi}w_k(x_a-x_b)\bigr)^p$ with $w_k(z)=
\prod_\mu q_k^{|z_\mu|}=e^{-ma_k\|z\|_1}$, so $c_k=0$; this is at most the
number of matchings to the power $p$ when $n$ is even and $0$ otherwise,
and the moments are Riemann sums of a bounded continuous function. At most
$(L/a_k+1)^4\le(2L/a_k)^4$ sites $x$ have $a_kx$ in a cube of side $L\ge
a_k$, which gives the bound, hence (M), (M$_{\mathrm s}$) and (SB$_n$), and
the convergence of the whole sequence gives (U$_{\mathrm s}$).

(iii) For $n=4$ write $a=w_{12}w_{34}$, $b=w_{13}w_{24}$, $c=w_{14}w_{23}$
with $w_{ij}=e^{-m\|u_i-u_j\|_1}$. The Gaussian family with the same $S_2$
has the integrand $a^p+b^p+c^p$, and $(a+b+c)^p>a^p+b^p+c^p$ for $p\ge2$ and
$a,b,c>0$; so $S_4$ differs from it for nonnegative nonzero $f_j$.

(iv) $B_4\subset G_S\subset G_{S_2}$, and $G_{S_2}=B_4$ by the argument of
Proposition~\ref{prop:osobstruction}(a) with $pm$ in place of $m$. For
$y=(2N,0,0,0)$ and $y'=(N,N,N,N)$, $|y|=|y'|=2N$ and $M_k(0,y)-M_k(0,y')=
e^{-2pma_kN}-e^{-4pma_kN}$; with $N=\lceil\delta/a_k\rceil$ both lie in
$\mathcal W_k(\delta,3\delta)$ for large $k$, and the difference tends to
$e^{-2pm\delta}-e^{-4pm\delta}>0$, so (RI$_2$) fails. Finally
$Y_4(z)=\frac12\sum_\mu z_\mu^4-\sum_{\mu<\nu}z_\mu^2z_\nu^2$, and with
$I_i=\int_\R|t|^ie^{-M|t|}dt=2\,i!/M^{i+1}$, $M=pm$,
\[
\int_{\R^4}K(z)Y_4(z)\,dz=2I_4I_0^3-6I_2^2I_0^2=\frac{768-384}{M^8}>0 .
\]
In polar coordinates the left side is $\|Y_4\|^2_{L^2(S^3)}\int_0^\infty
\rho^7k_4(\rho)\,d\rho$, by the orthogonality of the components in
Proposition~\ref{prop:limitEaniso}(ii), so $k_4$ is not almost everywhere
zero.
\end{proof}

For a product kernel $K(z)=\prod_\mu k(z_\mu)$ with $k\ge0$ and moments
$I_i=\int|t|^ik(t)\,dt$ the same computation gives $\int KY_4\,dz=2I_0^2
I_2^2(I_4I_0/I_2^2-3)$: the weighted coefficient $\int\rho^7k_4\,d\rho$
has the sign of the excess kurtosis of $k$, which is $3$ for $e^{-M|t|}$
and $0$ for a Gaussian $k$. The family satisfies every hypothesis of
Theorem~\ref{thm:limitErot} except (RI$_2$), so among the lattice
statements used here it is (RI$_n$) that excludes it.

\emph{The scale.} For a family $S=(S_n)$ on the separated tuples and
$\lambda,c>0$ put
\[
(D_{\lambda,c}S)_n(f_1,\dots,f_n)=c^nS_n\bigl(f_1(\lambda\,\cdot),\dots,
f_n(\lambda\,\cdot)\bigr) ;
\]
this is a family on the separated tuples, because the map taking $f$ to
$f(\lambda\,\cdot)$ takes $\mathcal C_n(Q,\delta)$ onto $\mathcal
C_n(\lambda^{-1}Q,\delta/\lambda)$. Moreover
$D_{\lambda,c}D_{\lambda',c'}=D_{\lambda\lambda',cc'}$. For a nontrivial limit $S$ of
Theorem~\ref{thm:limitEsep} let $m(S)=\min(\sigma(H_0)\setminus\{0\})$,
which exists and is at least $m_*$ by Theorem~\ref{thm:limitEsep}(iv),
(vi).

\begin{lemma}\label{lem:limitEdil}
Let $S$ be a limit of Theorem~\textup{\ref{thm:limitEsep}} and
$\lambda,c>0$. For $P$ at positive $0$-times let $P^{\lambda,c}$ be
obtained by replacing every $f_{\beta,j}$ by $f_{\beta,j}(\lambda\,\cdot)$
and every coefficient $c_\beta$ by $c^{n_\beta}c_\beta$. Then
$D_{\lambda,c}S(\theta_0\bar P\cdot P')=S(\theta_0\overline{P^{\lambda,c}}
\cdot P'^{\lambda,c})$, and $\Psi'(P)\mapsto\Psi_0(P^{\lambda,c})$ extends to
a unitary map $V$ of the Hilbert space $\mathcal H'$ of $D_{\lambda,c}S$
onto $\mathcal H_0$ with $V\Omega'=\Omega_0$. With
$H'=\lambda^{-1}V^{-1}H_0V$, $\Psi'(\tau_{te_0}P)=e^{-tH'}\Psi'(P)$ for
$t\ge0$, and $\sigma(H')=\lambda^{-1}\sigma(H_0)$; when $D_{\lambda,c}S$ is
itself a limit of Theorem~\textup{\ref{thm:limitEsep}}, its Hamiltonian in
the time direction is $H'$, and for nontrivial $S$, $m(D_{\lambda,c}S)=
m(S)/\lambda$. If $S$ is nontrivial and
$D_{\lambda,c}S=S$, then $\lambda=c=1$.
\end{lemma}

\begin{proof}
Since $\theta_0$ is linear, $(f\circ\theta_0)(\lambda\,\cdot)=f(\lambda\,
\cdot)\circ\theta_0$, which gives the identity; it shows that the form of
$D_{\lambda,c}S$ is positive and that $V$ is isometric, and $V$ has dense
range because $P=(P^{1/\lambda,1/c})^{\lambda,c}$. Further
$(f(\cdot-te_0))(\lambda\,\cdot)=(f(\lambda\,\cdot))(\cdot-\frac t\lambda
e_0)$, so $V\Psi'(\tau_{te_0}P)=\Psi_0(\tau_{(t/\lambda)e_0}P^{\lambda,c})=
e^{-(t/\lambda)H_0}V\Psi'(P)$. A semigroup with this property is
determined by its values on the dense set of the $\Psi'(P)$, which gives
the claim on the Hamiltonian of a limit. If $D_{\lambda,c}S=S$, the two
constructions coincide, $\sigma(H_0)=\lambda^{-1}\sigma(H_0)$, and the
least point $m(S)$ of $\sigma(H_0)\setminus\{0\}$ satisfies $m(S)=m(S)/
\lambda$; so $\lambda=1$, and $c^nS_n=S_n$ with $S_n\ne0$ for some $n\ge2$
by Theorem~\ref{thm:limitEsep}(vi) gives $c=1$.
\end{proof}

The normalisation of Proposition~\ref{prop:limitEnorm}(ii) fixes the size
of the field, not the scale: assigning the states to the spacings with a
shift produces a dilated limit with the same normalisation.

\begin{proposition}\label{prop:limitEscale}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}, and
suppose that the moments $\omega_k(\prod_jZ_kA_k(f_j))$ converge for every
separated tuple to a nontrivial family $S$. Let $j\ge1$, and let
$\omega''_k=\omega_k$ for even $k$ and $\omega''_k=\omega_{k+j}$ for odd
$k$, with the packets $A''_k$ formed from $\omega''_k$ at the spacing $a_k$.

\textup{(i)} $(\omega''_k)$ satisfies the hypothesis of
Theorem~\textup{\ref{thm:avgtransfer}} with $2^j\ell$ in place of $\ell$.

\textup{(ii)} For every choice of $Z''_k>0$ for which \textup{(M$_{\mathrm
s}$)} holds along $(\omega''_k)$, the moments $\omega''_k(\prod_jZ''_k
A''_k(f_j))$ either fail to converge for some separated tuple or converge
to the trivial family.

\textup{(iii)} If $C''_k(0)>0$ for large $k$ and \textup{(M$_{\mathrm s}$)}
holds along $(\omega''_k)$ for $Z''_k=C''_k(\sigma_0)^{-1/2}$, then
\textup{(U$_{\mathrm s}$)} fails for it.
\end{proposition}

\begin{proof}
(i) For odd $k$, $\omega_{k+j}$ satisfies $\mathrm{BP}(n_{k+j},\varpi)$ and
$n_{k+j}a_k=2^jn_{k+j}a_{k+j}\le2^j\ell$.

(ii) For odd $k$, $a_k=2^ja_{k+j}$ gives $A''_k(f)=2^{4j}A_{k+j}(f(2^j\,
\cdot))$. Write $Z''_k=\zeta_kZ_k$ for even $k$ and $Z''_k=\zeta_k2^{-4j}
Z_{k+j}$ for odd $k$. The even moments are $\zeta_k^n$ times moments that
converge to $S_n(f_1,\dots,f_n)$, and the odd ones $\zeta_k^n$ times
moments that converge to $(D_{2^j,1}S)_n(f_1,\dots,f_n)$. Both families are
nontrivial, so (M$_{\mathrm s}$) bounds $\zeta_k$. Along a subsequence
$\zeta_k\to\zeta_e$ on the even and $\zeta_k\to\zeta_o$ on the odd $k$, and
the two limits are $D_{1,\zeta_e}S$ and $D_{2^j,\zeta_o}S$. If they
coincide and $\zeta_e\zeta_o\ne0$, then $D_{2^j,\zeta_o/\zeta_e}S=S$,
contrary to Lemma~\ref{lem:limitEdil}; if exactly one of $\zeta_e,\zeta_o$
vanishes, one limit is trivial and the other not. So a common limit has
$\zeta_e=\zeta_o=0$ and is trivial.

(iii) By Proposition~\ref{prop:limitEnorm}(ii) every limit is nontrivial,
so by (ii) some separated moment does not converge, and by
Corollary~\ref{cor:limitEexact} (U$_{\mathrm s}$) fails.
\end{proof}

The scale is fixed by a mass. With $f_0$, $\sigma_0$, $C_k$ as in
Proposition~\ref{prop:limitEnorm} and $\gamma_k$ the norm of $\mathbb T_k$
on $\Omega_k^\perp$, consider for $m_0>0$:
\begin{enumerate}[label=\textup{(MC$_{m_0}$)},leftmargin=*]
\item $\liminf_k a_k^{-1}\log(1/\gamma_k)\ge m_0$, and there are $c_0>0$
and $k_1$ with $C_k(t)\ge c_0e^{-m_0t}C_k(\sigma_0)$ for $k\ge k_1$ and
$t\in a_k\Z$, $t\ge\sigma_0$;
\end{enumerate}
and the statement that the limits differ at most by the scale and the size
of the field:
\begin{enumerate}[label=\textup{(O$_{\mathrm s}$)},leftmargin=*]
\item for any two limits $S,S'$ of Theorem~\ref{thm:limitEsep} along
subsequences there are $\lambda,c>0$ with $S'=D_{\lambda,c}S$.
\end{enumerate}

\begin{theorem}\label{thm:limitEunique}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}},
$C_k(0)>0$ for large $k$, $Z_k=C_k(\sigma_0)^{-1/2}$ and
\textup{(M$_{\mathrm s}$)}.

\textup{(i)} Every limit $S$ of Theorem~\textup{\ref{thm:limitEsep}}
satisfies
\[
\ip{\Psi_0(f_0)}{e^{-\sigma_0H_0}\Psi_0(f_0)}=1,
\]
and under \textup{(MC$_{m_0}$)} it has $m(S)=m_0$.

\textup{(ii)} Under \textup{(MC$_{m_0}$)} and \textup{(O$_{\mathrm s}$)},
\textup{(U$_{\mathrm s}$)} holds and the moments converge for every
separated tuple.

\textup{(iii)} For the Gaussian field of
Proposition~\textup{\ref{prop:osobstruction}(a)} at mass $m$,
\textup{(MC$_m$)} holds; for the same field at two masses $m\ne m'$,
interleaved, \textup{(O$_{\mathrm s}$)} holds and \textup{(MC$_{m_0}$)}
fails for every $m_0$.
\end{theorem}

\begin{proof}
(i) The first claim and nontriviality are
Proposition~\ref{prop:limitEnorm}(ii). The proof of
Theorem~\ref{thm:limitEsep}(iv) with $\gamma_k^{t/a_k}$ in place of
$e^{-m_*t}$ gives $\ip v{e^{-tH_0}v}\le\limsup_k\gamma_k^{t/a_k}\|v\|^2\le
e^{-m_0t}\|v\|^2$ on a dense set of $v\in\Omega_0^\perp$, so $m(S)\ge m_0$.
By the approximation of $\theta_{0,k}$ by $\theta_0$, as in the proof of
Proposition~\ref{prop:limitEnorm}(ii), $\ip{\Psi_0(f_0)}{e^{-tH_0}
\Psi_0(f_0)}=\lim_kZ_k^2C_k(t)\ge c_0e^{-m_0t}$ for dyadic $t\ge\sigma_0$.
Since $\Psi_0(f_0)\perp\Omega_0$, its spectral measure for $H_0$ is carried
by $[m(S),\infty)$, and the left side is at most $e^{-m(S)t}\|\Psi_0(f_0)
\|^2$; letting $t\to\infty$ gives $m(S)\le m_0$.

(ii) Let $S,S'$ be two limits and $S'=D_{\lambda,c}S$. By (i) and
Lemma~\ref{lem:limitEdil}, $m_0=m(S')=m(S)/\lambda=m_0/\lambda$, so
$\lambda=1$; then $S'_2=c^2S_2$, and the normalisation in (i) gives $c=1$.
Convergence follows as in the proof of Corollary~\ref{cor:limitEexact}.

(iii) The transfer matrix has $\gamma_k=q_k=e^{-ma_k}$. The packet
$\vartheta(\overline{A_k(f_0)})$ involves sites at negative times and
$\tau_{t/a_k}A_k(f_0)$ sites at positive times, so the time factor of the
covariance is $q_k^{y_0-x_0}$ and $C_k(t)=e^{-mt}C_k(0)$; this is
(MC$_m$). At two masses the limits are the two Gaussian families with
kernels $\kappa e^{-m\|z\|_1}$ and $\kappa'e^{-m'\|z\|_1}$, and
$D_{\lambda,c}$ with $\lambda=m/m'$ and $c^2=\kappa'\lambda^8/\kappa$ maps
the first to the second, Gaussian families being determined by $S_2$.
The first part of (MC$_{m_0}$) needs $m_0\le\min(m,m')$, and the second,
since $C_k(t)/C_k(\sigma_0)=e^{-m_k(t-\sigma_0)}$ with $m_k\in\{m,m'\}$,
needs $m_0\ge\max(m,m')$.
\end{proof}

(O$_{\mathrm s}$) is the form, for the separated moments, of the statement
that the continuum theory has no free dimensionless parameter; it is not
proved here, nor is (MC$_{m_0}$) for the Wilson measure along any tuning.
The second part of (MC$_{m_0}$) asks that the reflected correlation of
$f_0$ decay no faster than at the rate $m_0$, which holds when $f_0$
couples to the lowest state; together with the first part it fixes the
mass of every limit. A condition fixing the ratio $C_k(\sigma_0)/C_k(0)$,
the analogue of (RC), fixes the scale within a set of limits related by
dilations only where the corresponding ratio of the limits is injective
along that set, which is not proved.

\emph{The pointwise bound on an axis.} Reflection positivity in the
coordinate directions bounds the separated two-point moments at every point
by their values on a coordinate axis, where they form a completely monotone
function of the distance. For $n=2$ write $g_k(s)=M_k(0,se_0)$ for
$s\in\Z$, and $\lfloor t\rceil=\lfloor t+\frac12\rfloor$. Let $h\in\{1,-1\}$
be such that $\vartheta x=(h-x_0,\mathbf x)$ for $x=(x_0,\mathbf x)\in\Z^4$;
the plane fixed by $\vartheta$ is $\{x_0=h/2\}$.

\begin{proposition}\label{prop:limitEaxial}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}, and let
$\gamma_k$ be the norm of $\mathbb T_k$ on $\Omega_k^\perp$.

\textup{(i)} For integers $s\ge2r+3$ and $j\ge0$, $0\le g_k(s+j)\le
\gamma_k^jg_k(s)$, and for $s\ge4r+6$
\[
0\le g_k(s)-g_k(s+j)\le\frac{4j}s\,g_k\bigl(\lceil s/2\rceil\bigr) .
\]

\textup{(ii)} For $y\in\Z^4$ with $|y|_\infty\ge2r+4$, $|M_k(0,y)|\le
g_k(|y|_\infty-1)$.

\textup{(iii)} \textup{(SB$_2$)} holds if and only if $\limsup_kZ_k^2
g_k(\lceil\delta/a_k\rceil)<\infty$ for every $\delta>0$. In that case, for
every $\delta>0$ and with $b(\delta)=\limsup_kZ_k^2g_k(\lceil\delta/(4a_k)
\rceil)$,
\[
Z_k^2|M_k(0,y)|\le\bigl(b(\delta)+1\bigr)e^{-m_*(a_k|y|_\infty-\delta/2)}
\]
for all large $k$ and all $y\in\Z^4$ with $|y|\ge\delta/a_k$; in particular
$b_2(\delta,\Lambda)\le b(\delta)+1$ for every $\Lambda>\delta$.

\textup{(iv)} Under \textup{(SB$_2$)}, \textup{(RI$_2$)} holds if and only
if for $0<\delta<\Lambda$
\[
\lim_k\sup_yZ_k^2\bigl|M_k(0,y)-g_k(\lfloor|y|\rceil)\bigr|=0,
\]
the supremum over the $y\in\Z^4$ with $\delta/a_k\le|y|\le\Lambda/a_k$.

\textup{(v)} Under \textup{(SB$_2$)}, every limit of
Theorem~\textup{\ref{thm:limitEsep}} has $S_2(f,g)=\iint f(x)g(y)K(x-y)\,dx
\,dy$ for the separated pairs, with $K$ measurable on $\R^4\setminus\{0\}$,
$K(-z)=K(z)$, $K\circ g=K$ almost everywhere for $g\in B_4$, and
$|K(z)|\le(b(\delta)+1)e^{-m_*(|z|_\infty-\delta/2)}$ for almost every $z$
with $|z|\ge2\delta$, for every $\delta>0$.
\end{proposition}

\begin{proof}
For $j\ge r+1$ let $F_j=\Phi_{je_0}-c_k$, a real function of the links with
both endpoints in $\{x_0\ge1\}$. Since $\vartheta\Phi_x=\Phi_{\vartheta x}$,
$\vartheta F_j=\Phi_{(h-j)e_0}-c_k$, and by translation invariance
\[
\omega_k\bigl(\vartheta(F_j)\tau_tF_{j'}\bigr)=M_k\bigl((h-j)e_0,(j'+t)e_0
\bigr)=g_k(j+j'+t-h)
\]
for integers $t\ge0$. In particular $N_0(F_j)^2=g_k(2j-h)$.

(i) By the proof of Lemma~\ref{lem:limitElattice}(iii), with $s_0=2r+2-h$
and $\Psi=\Psi_{F_{r+1}}$, $g_k(s_0+t)=\ip\Psi{\mathbb T_k^t\Psi}$ for
integers $t\ge0$, and $\ip{\Omega_k}\Psi=\omega_k(F_{r+1})=0$. Since
$\mathbb T_k$ is self-adjoint, fixes $\Omega_k$ and has spectrum on
$\Omega_k^\perp$ in $[0,\gamma_k]$, the spectral measure $\nu$ of
$\mathbb T_k$ at $\Psi$ is a positive measure on $[0,\gamma_k]$, and
$g_k(s_0+t)=\int\lambda^t\,d\nu(\lambda)$, $0^0=1$. As $s_0\le2r+3$, this
gives $g_k(s)\ge0$ and $g_k(s+j)\le\gamma_k^jg_k(s)$ for $s\ge2r+3$. Let
$s\ge4r+6$ and $u=s-s_0$. From $1-\lambda^j\le j(1-\lambda)$ and $\max_{0\le
x\le1}x^p(1-x)=p^p(p+1)^{-p-1}\le(p+1)^{-1}$, applied with $p=\lfloor u/2
\rfloor$ to $\lambda^u(1-\lambda)=\lambda^{\lceil u/2\rceil}\lambda^p(1-
\lambda)$,
\[
\begin{split}
g_k(s)-g_k(s+j)&=\int\lambda^u(1-\lambda^j)\,d\nu\le\frac j{p+1}
\int\lambda^{\lceil u/2\rceil}d\nu\\
&=\frac{j\,g_k(s_0+\lceil u/2\rceil)}{\lfloor u/2\rfloor+1} .
\end{split}
\]
Here $s_0+\lceil u/2\rceil=\lceil(s+s_0)/2\rceil\ge\lceil s/2\rceil\ge2r+3$,
so the numerator is at most $j\,g_k(\lceil s/2\rceil)$, and $\lfloor u/2
\rfloor+1\ge(s-s_0+1)/2\ge(s-2r-2)/2\ge s/4$.

(ii) Let $s=|y|_\infty$. Choose $g\in B_4$, a permutation of the axes
followed by a sign change, with $(gy)_0=s$; then $M_k(0,y)=M_k(0,gy)$, since
$\omega_k$ is invariant under $B_4$ and $g\Phi_x=\Phi_{gx}$. Write
$gy=se_0+v$ with $v_0=0$, and let $j=\lfloor(s+h)/2\rfloor$ and $j'=s+h-j$,
both at least $\lfloor(s-1)/2\rfloor\ge r+1$. By translation invariance
\[
M_k(0,gy)=M_k\bigl((h-j)e_0,j'e_0+v\bigr)=\omega_k\bigl(\vartheta(F_j)
\tau_vF_{j'}\bigr),
\]
and $\tau_vF_{j'}$ is again a function of the links in $\{x_0\ge1\}$. The
Cauchy--Schwarz inequality for the positive form of
Lemma~\ref{lem:limitElattice}(iii) and $N_0(\tau_vF_{j'})=N_0(F_{j'})$ give
$|M_k(0,y)|\le(g_k(2j-h)g_k(2j'-h))^{1/2}$. If $s+h$ is even, $2j-h=2j'-h=
s$; otherwise the two arguments are $s-1$ and $s+1$. By (i) both products
are at most $g_k(s-1)^2$.

(iii) Let $a_k\le\delta$. The pair $(0,\lceil\delta/a_k\rceil e_0)$ lies in
$\mathcal W_k(\delta,2\delta)$, and (SB$_2$) gives
\[
\limsup_kZ_k^2g_k(\lceil\delta/a_k\rceil)\le b_2(\delta,2\delta).
\] Conversely let $\delta>0$,
$s_1=\lceil\delta/(4a_k)\rceil$ and $|y|\ge\delta/a_k$. Then $|y|_\infty\ge
|y|/2\ge\delta/(2a_k)$, which for large $k$ is at least $2r+4$ and at least
$s_1+1$. By (ii) and (i), and $\gamma_k\le e^{-m_*a_k}$,
\[
|M_k(0,y)|\le g_k(|y|_\infty-1)\le e^{-m_*a_k(|y|_\infty-1-s_1)}g_k(s_1),
\]
and $a_k(1+s_1)\le2a_k+\delta/4\le\delta/2$ for $a_k\le\delta/8$. Since
$Z_k^2g_k(s_1)\le b(\delta)+1$ for large $k$, this is the bound, and
$a_k|y|_\infty\ge\delta/2$ gives the last claim.

(iv) Suppose (RI$_2$), and let $\delta/a_k\le|y|\le\Lambda/a_k$. The point
$y'=\lfloor|y|\rceil e_0$ has $||y|-|y'||\le\frac12$, both pairs $(0,y)$,
$(0,y')$ lie in $\mathcal W_k(\delta/2,2\Lambda)$ for large $k$, and
$M_k(0,y')=g_k(\lfloor|y|\rceil)$; so (RI$_2$) with $(\delta/2,2\Lambda)$
gives the condition. Conversely, let $x,x'\in\mathcal W_k(\delta,\Lambda)$
with $||x_1-x_2|-|x'_1-x'_2||\le4$, $y=x_2-x_1$, $y'=x'_2-x'_1$,
$s=\lfloor|y|\rceil$ and $s'=\lfloor|y'|\rceil$. By translation invariance
$M_k(x)=M_k(0,y)$ and $M_k(x')=M_k(0,y')$, and
\[
\begin{split}
Z_k^2|M_k(x)-M_k(x')|&\le Z_k^2|M_k(0,y)-g_k(s)|\\
&\quad+Z_k^2|g_k(s)-g_k(s')|\\
&\quad+Z_k^2|M_k(0,y')-g_k(s')| .
\end{split}
\]
The first and last terms tend to $0$ uniformly by the condition. Since
$|s-s'|\le5$ and $\min(s,s')\ge\delta/(2a_k)$ for large $k$, (i) bounds the
middle term by $40a_k\delta^{-1}Z_k^2g_k(\lceil\delta/(4a_k)\rceil)$, which
tends to $0$ by (iii).

(v) Let $S$ be a limit along a subsequence, $f,g$ separated, supported in a
cube $Q$ of side $L$ at $\ell^\infty$ distance $\eta>0$, and $\Theta(z)=\int
f(u)g(u+z)\,du$, continuous and supported in $\{|z|_\infty\ge\eta\}\cap
[-L,L]^4$. With $\varrho_k$ as in the proof of Theorem~\ref{thm:limitErot}
put $K_k(z)=Z_k^2M_k(0,\varrho_k(z))$. By translation invariance,
\[
\begin{split}
&Z_k^2\omega_k\bigl(A_k(f)A_k(g)\bigr)-\int K_k\Theta\,dz=\sum_wZ_k^2
M_k(0,w)\\
&\quad\times\Bigl(a_k^8\sum_xf(a_kx)g(a_kx+a_kw)-\int_{\varrho_k^{-1}(w)}
\Theta\,dz\Bigr) .
\end{split}
\]
The bracket vanishes unless $|w|_\infty\ge\eta/a_k-2$ and $|w|_\infty\le
L/a_k+2$, and it is at most $a_k^4\epsilon_k$, where $\epsilon_k\to0$ by
the uniform continuity of $f$, $g$ and $\Theta$, the inner sum being a
Riemann sum for $\Theta(a_kw)$ with error uniform in $w$. At most
$(2L/a_k+5)^4$ vectors $w$ contribute, and by (iii) with $\delta=\eta/2$
each has $Z_k^2|M_k(0,w)|\le b(\eta/2)+1$ for large $k$. So the difference
tends to $0$. By (iii), $K_k$ is bounded on every set $\{|z|\ge\delta\}$,
$\delta>0$, for large $k$, and a further subsequence converges weakly-$*$
in $L^\infty(\{|z|\ge\delta\})$ for every $\delta=1/i$ to some $K$. Since
$\Theta$ is integrable and supported in $\{|z|\ge\eta\}$, $\int K_k\Theta\,dz
\to\int K\Theta\,dz$, which is the representation. For $|z|\ge2\delta$ and
large $k$, $|\varrho_k(z)|\ge|z|/a_k-1\ge\delta/a_k$ and $a_k|\varrho_k(z)|
_\infty\ge|z|_\infty-a_k$, so (iii) gives $|K_k(z)|\le(b(\delta)+1)
e^{-m_*(|z|_\infty-a_k-\delta/2)}$, a bound that passes to the weak-$*$ limit.
Finally $M_k(0,-w)=M_k(0,w)$ and $M_k(0,gw)=M_k(0,w)$ for $g\in B_4$, while
$\varrho_k(-z)=-\varrho_k(z)$ and $\varrho_k(gz)=g\varrho_k(z)$ off a null
set; so $K_k$ and $K$ are even and $B_4$-invariant almost everywhere.
\end{proof}

So (SB$_2$) is a bound on one function of one variable, the renormalised
two-point moment on a coordinate axis, and (RI$_2$) asks that the
renormalised moment at a point be close to its value on the axis at the
same Euclidean length. Under (SB$_2$) the kernel of (v) is square
integrable on every compact subset of $\R^4\setminus\{0\}$, so
Proposition~\ref{prop:limitEaniso} applies to it, and (W$_{\mathrm s}$) for
$n=2$ is the radial symmetry of $K$. Neither part follows from the other
properties. For (RI$_2$) this is Proposition~\ref{prop:limitEproduct}, whose
fields satisfy (SB$_n$) for every $n$. For (SB$_2$) it is part (b) of the
following proposition, whose fields satisfy the separated moment bound with
constants independent of the separation, the mass condition and
(U$_{\mathrm s}$), and concentrate the two-point function on the coordinate
axes, where the bound of (M$_{\mathrm s}$) on averages over regions of
physical size does not control the pointwise values.

\begin{proposition}\label{prop:limitEgauss}
Let $m>0$ and $q_k=e^{-ma_k}$.

\textup{(a)} Let $J$ be a finite set, $q_{j,\mu}\in[0,1)$ for $j\in J$ and
$\mu=0,\dots,3$, and let $\psi=(\psi_j(x))_{j\in J,x\in\Z^4}$ be the centred
Gaussian field with $\E\psi_j(x)\psi_{j'}(y)=\delta_{jj'}\prod_\mu
q_{j,\mu}^{|x_\mu-y_\mu|}$, $0^0=1$. Its law is invariant under translations
and reflection positive for the reflections in coordinate hyperplanes
through sites and bisecting links, and in the direction $\mu$ its transfer
matrix $\mathbb T$ has $0\le\mathbb T\le1$, $\mathbb T\Omega=\Omega$ and norm
at most $\max_jq_{j,\mu}$ on $\Omega^\perp$.

\textup{(b)} Let $J=\{0,1,2,3\}$, $q_{j,\mu}=q_k$ for $j=\mu$ and $0$
otherwise, $\Phi_x=\sum_j\psi_j(x)$, $A_k(f)=\sum_xa_k^4f(a_kx)\Phi_x$,
$f_0\ge0$ not zero, $C_k$ formed from $f_0$, and $Z_k=C_k(\sigma_0)^{-1/2}$.
The law is invariant under $B_4$, acting by $\psi_j(x)\mapsto\psi_{\bar gj}
(gx)$ with $\bar g$ the permutation of the axes underlying $g$, so that
$g\Phi_x=\Phi_{gx}$. Moreover $C_k(t)=e^{-mt}C_k(0)$ for $t\in a_k\Z_{\ge0}$
and $a_k^{-3}C_k(0)\to\mathcal J=\int_{\R^3}(\int_\R f_0(s,\mathbf x)
e^{-ms}ds)^2d\mathbf x>0$. There is $B<\infty$ such that for large $k$,
every $n$ and all $f_j\in C_c(\R^4)$ supported in a cube of side $L\ge a_k$,
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le(n-1)!!\,
\bigl(B(2L)^4\bigr)^{n/2}\prod_{j=1}^n\|f_j\|_\infty
\]
for even $n$, the moments vanishing for odd $n$; so \textup{(M$_{\mathrm
s}$)} holds with constants independent of $\delta$, and the growth
condition \textup{(G$_{\mathrm s}$)} posed below holds with $p=0$. The
moments converge along the whole sequence to the Gaussian family with
\[
S_2(f,g)=\frac{e^{m\sigma_0}}{\mathcal J}\sum_{\mu=0}^3\int_{\R^4}\int_\R
f(x)g(x+ue_\mu)e^{-m|u|}\,du\,dx ,
\]
so \textup{(U$_{\mathrm s}$)} holds, and \textup{(MC$_m$)} holds. Further
\textup{(SB$_2$)} and \textup{(RI$_2$)} fail, $G_S=B_4$, and there is no
locally integrable $K$ on $\R^4\setminus\{0\}$ with $S_2(f,g)=\iint f(x)g(y)
K(x-y)\,dx\,dy$ for all separated pairs.

\textup{(c)} Let $m'>m$, $q'_k=e^{-m'a_k}$, and let $\omega_k$ be the law of
the field $\Phi=\psi_1$ of \textup{(a)} with $J=\{1\}$, $q_{1,\mu}=q_k$, for
even $k$, and of $\Phi=\psi_1+\psi_2$ with $J=\{1,2\}$, $q_{1,\mu}=q_k$,
$q_{2,\mu}=q'_k$, for odd $k$; let $f_0\ge0$ be not zero and $Z_k=C_k(
\sigma_0)^{-1/2}$. The laws are invariant under translations and $B_4$,
reflection positive as in \textup{(a)}, with transfer matrices of norm at
most $q_k$ on $\Omega_k^\perp$. \textup{(M$_{\mathrm s}$)} and
\textup{(MC$_m$)} hold along the whole sequence. The moments converge along
the even and along the odd $k$ to Gaussian families $S$ and $S'$ with
continuous kernels $\kappa e^{-m\|z\|_1}$ and $\kappa'(e^{-m\|z\|_1}+
e^{-m'\|z\|_1})$, $\kappa,\kappa'>0$, and $S'\ne D_{\lambda,c}S$ for all
$\lambda,c>0$. So \textup{(O$_{\mathrm s}$)} and \textup{(U$_{\mathrm s}$)}
fail.
\end{proposition}

\begin{proof}
(a) Fix $\mu=0$ as time; the other directions are the same. The field at
time $0$ has a Gaussian law $\gamma$ with covariance $C=\delta_{jj'}
\prod_{i\ge1}q_{j,i}^{|x_i-y_i|}$, positive definite as a product of the
one-dimensional covariances $q^{|n|}$, $0\le q<1$, whose Fourier transforms
$(1-q^2)/(1-2q\cos p+q^2)$ are positive. Let $(Qh)_j(\mathbf x)=q_{j,0}
h_j(\mathbf x)$ on the finitely supported $h$; $Q$ commutes with $C$, so the
stationary chain $\psi_{t+1}=Q\psi_t+(1-Q^2)^{1/2}\xi_{t+1}$, with $\xi_t$
independent of law $\gamma$, has covariance $Q^{|t-s|}C$, which is that of
the field. As in the proof of Proposition~\ref{prop:osobstruction}(a), its
transition operator $P$ satisfies $P\mathcal E_h=\mathcal E_{Qh}$, so on the
$N$-th Wiener chaos, the closure of the parts of the $\mathcal E_h$
homogeneous of degree $N$ in $h$, it acts as the $N$-th tensor power of $Q$
on the symmetric tensors over the space of the $h$ with the inner product
$\ip h{Ch'}$. $Q$ is self-adjoint there with $0\le Q\le q_{\max}=\max_j
q_{j,0}$, so $0\le P\le1$, $P$ fixes the constants and has norm at most
$q_{\max}^N\le q_{\max}$ on the chaos of order $N\ge1$. The rest of that
proof gives reflection positivity for both kinds of planes and identifies
the transfer matrix with $P$.

(b) Here $\E\Phi_x\Phi_y=w_k(y-x)$ with $w_k(z)=q_k^{|z_\mu|}$ if $z\ne0$
is a multiple of $e_\mu$, $w_k(0)=4$, and $w_k(z)=0$ otherwise. Since $(gz)_{\bar gj}=\pm z_j$, the covariance of the
transformed field is that of $\psi$, which gives the $B_4$ invariance;
$\omega_k(\Phi_0)=0$, so $c_k=0$. For $f_0(a_kx)f_0(a_ky)\ne0$ the time
coordinate of $y+(t/a_k)e_0-\vartheta x$ is $x_0+y_0-h+t/a_k\ge1$, so only
the term $\mu=0$ contributes, with $\mathbf x=\mathbf y$, and
\[
C_k(t)=e^{-mt}e^{mha_k}a_k^3\cdot a_k^3\sum_{\mathbf x}\Bigl(a_k
\sum_{x_0}f_0(a_kx)e^{-ma_kx_0}\Bigr)^2 .
\]
The last factor is a Riemann sum converging to $\mathcal J$, which is
positive because $f_0\ge0$ is not zero. For the pairs,
\[
\begin{split}
&\omega_k\bigl(A_k(f)A_k(g)\bigr)\\
&\quad=a_k^3\sum_\mu a_k^5\sum_{x\in\Z^4,\,s\in\Z}f(a_kx)g(a_kx+a_kse_\mu)
e^{-ma_k|s|} .
\end{split}
\]
The inner sums are Riemann sums converging to $\int\!\int f(x)g(x+ue_\mu)
e^{-m|u|}du\,dx$, and since at most $(L+a_k)^4/a_k^4\le(2L)^4/a_k^4$ sites
have $a_kx$ in the cube and $a_k\sum_se^{-ma_k|s|}=a_k(1+q_k)/(1-q_k)\le4/m$
for $ma_k\le1$, they are at most $(4/m)(2L)^4\|f\|_\infty\|g\|_\infty$.
With $Z_k^2a_k^3=e^{m\sigma_0}a_k^3/C_k(0)\to e^{m\sigma_0}/\mathcal J$ this
gives the bound for $n=2$ with $B=32e^{m\sigma_0}/(m\mathcal J)$ and the
limit of $S_2$, and Wick's formula, a sum over the $(n-1)!!$ pairings,
gives the bound for all $n$ and the convergence of all moments. Since
$(n-1)!!\le(n!)^{1/2}$ and $(B(2L)^4)^{n/2}\le(4B^{1/2})^n(1+L)^{2n}$, the
bound has the form of (G$_{\mathrm s}$) with $\beta=\frac12$, $q=2$ and
$p=0$. By (a) the transfer matrix has norm at most $q_k$ on $\Omega_k^\perp$,
so $\liminf_ka_k^{-1}\log(1/\gamma_k)\ge m$, and $C_k(t)=e^{-m(t-\sigma_0)}
C_k(\sigma_0)$; this is (MC$_m$) with $c_0=e^{m\sigma_0}$.

For $s\ge1$, $g_k(s)=w_k(se_0)=q_k^s$, so $Z_k^2g_k(\lceil\delta/a_k\rceil)
\ge(e^{m\sigma_0}/(2\mathcal J))a_k^{-3}e^{-m(\delta+a_k)}\to\infty$; as
the pair $(0,\lceil\delta/a_k\rceil e_0)$ lies in $\mathcal W_k(\delta,
2\delta)$ for large $k$, (SB$_2$) fails. With $N=\lceil
\delta/a_k\rceil+1$, the points $y=Ne_0$ and $y'=(N-1)e_0+e_1$ have
$N-1\le|y'|\le|y|=N$, both pairs $(0,y)$, $(0,y')$ lie in $\mathcal W_k(
\delta,2\delta)$ for large $k$, $M_k(0,y')=w_k(y')=0$ and $Z_k^2M_k(0,y)=
Z_k^2q_k^N\to\infty$; so (RI$_2$) fails.

Let $T(\varphi)=\frac{e^{m\sigma_0}}{\mathcal J}\sum_\mu\int\varphi(ue_\mu)
e^{-m|u|}du$ for $\varphi\in C_c(\R^4\setminus\{0\})$; then $S_2(f,g)=
T(\Theta)$ with $\Theta(z)=\int f(u)g(u+z)\,du$. If $S_2$ had a locally
integrable kernel $K$, the argument of Proposition~\ref{prop:limitEaniso}(i)
would give $T(\varphi)=\int K\varphi\,dz$ for all $\varphi$, $T$ being
even. Take
$\varphi_\varepsilon$ with values in $[0,1]$, equal to $1$ on the segment
$\{ue_0:1\le u\le2\}$ and supported in its $\varepsilon$-neighbourhood
$N_\varepsilon$; then $T(\varphi_\varepsilon)\ge\frac{e^{m\sigma_0}}
{\mathcal J}\int_1^2e^{-mu}du>0$, while $\int|K|\varphi_\varepsilon\le
\int_{N_\varepsilon}|K|\to0$ as $\varepsilon\to0$, since $N_\varepsilon$
decreases to a null set. Let $R\in G_S$ and suppose $R^{-1}e_0$ is not one
of the $\pm e_\nu$; then it has positive distance $3\varepsilon$ from the
union $A$ of the coordinate axes. Take $f,g\ge0$ supported in the balls of
radius $\varepsilon$ about $0$ and $R^{-1}e_0$, with $f(0)>0$ and
$g(R^{-1}e_0)>0$. Then $\Theta$ is supported in the ball of radius
$2\varepsilon$ about $R^{-1}e_0$, which misses $A$, so $S_2(f,g)=0$, while
$S_2(f\circ R^{-1},g\circ R^{-1})=T(\Theta\circ R^{-1})\ge\frac{e^{m
\sigma_0}}{\mathcal J}\int\Theta(R^{-1}ue_0)e^{-m|u|}du>0$, because
$\Theta(R^{-1}e_0)>0$. So $R^{-1}e_0\in\{\pm e_\nu\}$, and applying this to
$\pi_\mu R\in G_S$ gives $R^{-1}e_\mu\in\{\pm e_\nu\}$ for every $\mu$, that
is, $R\in B_4$.

(c) The symmetries, positivity and the norm of the transfer matrices follow
from (a), the covariances $\prod_\mu q^{|z_\mu|}$ being invariant under
$B_4$. Let $C^{(i)}_k$ be formed with the covariance $\prod_\mu
q_i^{|z_\mu|}$, $q_1=q_k$, $q_2=q'_k$. As in (b), the time factor of the
covariance between the two packets of $C^{(i)}_k(t)$ is $q_i^{t/a_k}$ times
that at $t=0$, so $C^{(1)}_k(t)=e^{-mt}C^{(1)}_k(0)$, $C^{(2)}_k(t)=
e^{-m't}C^{(2)}_k(0)$, and $C^{(i)}_k(0)$ converges to
$\mathcal J_1=\iint f_0(x)f_0(y)e^{-m\|\theta_0x-y\|_1}dx\,dy>0$ and
$\mathcal J_2$, defined with $m'$ in place of $m$, by Riemann sums. For even $k$, $C_k=C^{(1)}_k$; for odd $k$,
$C_k=C^{(1)}_k+C^{(2)}_k$, and for $t\ge\sigma_0$
\[
\begin{split}
\frac{C_k(t)}{C_k(\sigma_0)}&\ge\frac{e^{-mt}C^{(1)}_k(0)}{e^{-m\sigma_0}
(C^{(1)}_k(0)+C^{(2)}_k(0))}\\
&\ge\frac{\mathcal J_1}{2(\mathcal J_1+\mathcal J_2)}e^{-m(t-\sigma_0)}
\end{split}
\]
for large $k$. With the norm bound $q_k$ this is (MC$_m$) with $c_0=
e^{m\sigma_0}\mathcal J_1/(2(\mathcal J_1+\mathcal J_2))$. As in the proof
of Proposition~\ref{prop:osobstruction}(a), the moments converge along the
even and along the odd $k$ to the Gaussian families with the stated
kernels, $\kappa=e^{m\sigma_0}/\mathcal J_1$, $\kappa'=(e^{-m\sigma_0}
\mathcal J_1+e^{-m'\sigma_0}\mathcal J_2)^{-1}$, and the moments of
packets supported in a cube of side $L$ are bounded by $(n-1)!!$ times
$((2L)^4\sup_kZ_k^2a_k^4\sum_z(q_k^{|z|_1}+q_k'^{|z|_1}))^{n/2}\prod_j\|f_j
\|_\infty$, where $a_k^4\sum_zq_k^{|z|_1}=(a_k(1+q_k)/(1-q_k))^4$ is bounded;
this gives (M$_{\mathrm s}$). The kernel of $D_{\lambda,c}S$ is $c^2
\lambda^{-8}\kappa e^{-(m/\lambda)\|z\|_1}$, by the substitution $u=\lambda
x$, $v=\lambda y$. If $S'=D_{\lambda,c}S$, then the two continuous kernels
coincide, since by Proposition~\ref{prop:limitEaniso}(i) a continuous kernel
is determined by $S_2$; at $z=te_0$, after multiplication by $e^{mt}$,
\[
\kappa'\bigl(1+e^{-(m'-m)t}\bigr)=c^2\lambda^{-8}\kappa\,e^{(m-m/\lambda)t}
\]
for all $t>0$. The left side tends to $\kappa'>0$ as $t\to\infty$, which
forces $\lambda=1$, and then the right side is constant while the left side
is strictly decreasing.
\end{proof}

\emph{The mass.} The gap of Theorem~\ref{thm:avgtransfer} gives the first
half of (MC$_{m_0}$) with $m_0=m_*$, and reflection positivity with
(M$_{\mathrm s}$) gives the second half, but with a rate that is in general
larger.

\begin{proposition}\label{prop:limitEbracket}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}},
$C_k(0)>0$ for large $k$, $Z_k=C_k(\sigma_0)^{-1/2}$ and
\textup{(M$_{\mathrm s}$)}. Let $Q$ be a cube that contains
$\operatorname{supp}f_0$ and $\theta_{0,k}(\operatorname{supp}f_0)$ for all
$k$, and $m_1=\sigma_0^{-1}\log(M_2(Q,t_0)\|f_0\|_\infty^2)$.

\textup{(i)} $m_1\ge m_*$; $\liminf_ka_k^{-1}\log(1/\gamma_k)\ge m_*$; and
for large $k$ and $t\in a_k\Z$ with $t\ge\sigma_0$,
\[
C_k(t)\ge e^{-m_1(t-\sigma_0)}C_k(\sigma_0) .
\]

\textup{(ii)} Every limit $S$ of Theorem~\textup{\ref{thm:limitEsep}} has
$m_*\le m(S)\le m_1$. If \textup{(MC$_{m_0}$)} holds, then $m_*\le m_0\le
m_1$.

\textup{(iii)} If $S$ and $S'$ are limits of
Theorem~\textup{\ref{thm:limitEsep}} with $S'=D_{\lambda,c}S$, then
$\lambda=m(S)/m(S')$ lies in $[m_*/m_1,m_1/m_*]$.
\end{proposition}

\begin{proof}
(i) By Proposition~\ref{prop:limitEnorm}(i),(ii), $(M_2(Q,t_0)\|f_0\|_\infty^2
)^{-1}\le C_k(\sigma_0)/C_k(0)\le e^{-m_*\sigma_0}$ for large $k$, which gives
$m_1\ge m_*$ and $C_k(\sigma_0)/C_k(0)\ge e^{-m_1\sigma_0}$. The second claim
is $\gamma_k\le e^{-m_*a_k}$. By the proof of
Proposition~\ref{prop:limitEnorm}(i), $C_k(t)=\int\lambda^{t/a_k}d\nu(
\lambda)$ with a positive measure $\nu$, so by H\"older's inequality, with
$i=t/a_k$ and $p=\sigma_0/a_k$, $C_k(\sigma_0)^i\le C_k(0)^{i-p}C_k(t)^p$.
Hence
\[
C_k(t)\ge C_k(\sigma_0)\Bigl(\frac{C_k(\sigma_0)}{C_k(0)}\Bigr)^{(t-\sigma_0)/
\sigma_0}\ge e^{-m_1(t-\sigma_0)}C_k(\sigma_0) .
\]

(ii) $m(S)\ge m_*$ is Theorem~\ref{thm:limitEsep}(iv). As in the proof of
Theorem~\ref{thm:limitEunique}(i), (i) gives $\ip{\Psi_0(f_0)}{e^{-tH_0}
\Psi_0(f_0)}=\lim_kZ_k^2C_k(t)\ge e^{-m_1(t-\sigma_0)}$ for dyadic
$t\ge\sigma_0$, while the left side is at most $e^{-m(S)t}\|\Psi_0(f_0)
\|^2$; so $m(S)\le m_1$. Under (MC$_{m_0}$), $m(S)=m_0$ by
Theorem~\ref{thm:limitEunique}(i).

(iii) By Lemma~\ref{lem:limitEdil}, $m(S')=m(S)/\lambda$, and (ii)
applies to both.
\end{proof}

So the two halves of (MC$_{m_0}$) hold separately, with the rates $m_*$
and $m_1$, and (MC$_{m_0}$) asks that they coincide. Since $C_k(t)\le
\gamma_k^{(t-\sigma_0)/a_k}C_k(\sigma_0)$ for $t\ge\sigma_0$, by the spectral
representation, its second half gives $a_k^{-1}\log(1/\gamma_k)\le m_0$ for
$k\ge k_1$, so (MC$_{m_0}$) says that the lattice gaps in physical units
converge to $m_0$ and that the reflected correlation of $f_0$ decays at
this rate uniformly in $k$. This is not implied by the other
properties: the interleaved two-mass field of
Theorem~\ref{thm:limitEunique}(iii) has them and violates (MC$_{m_0}$) for
every $m_0$. Nor is it necessary for (U$_{\mathrm s}$): for the products of
Proposition~\ref{prop:limitEproduct} with $p\ge2$, the transfer matrix has
norm $q_k$ on $\Omega_k^\perp$, attained on the first chaos of one factor,
while the covariance of $\Phi$ is $e^{-pma_k\|z\|_1}$ and $C_k(t)=e^{-pmt}
C_k(0)$ for $f_0\ge0$; so (MC$_{m_0}$) would need $m_0\le m$ and $m_0\ge
pm$, while (U$_{\mathrm s}$) holds, also with $Z_k=C_k(\sigma_0)^{-1/2}$,
which converges to a positive limit.

\emph{The dilations.} (O$_{\mathrm s}$) is a statement about the set of
limits. It is equivalent to a statement about the lattice moments alone:
convergence after a change of the spacing by a bounded factor. Write
$B_k(f_1,\dots,f_n)=\omega_k(\prod_jZ_kA_k(f_j))$ and $(D_{\lambda,c}
B_k)(f_1,\dots,f_n)=c^nB_k(f_1(\lambda\,\cdot),\dots,f_n(\lambda\,\cdot))$.
Since $A_k(f(\lambda\,\cdot))=\lambda^{-4}\sum_x(\lambda a_k)^4f(\lambda
a_kx)(\Phi_x-c_k)$, $D_{\lambda,c}B_k$ is the moment family of the packets of
the same states formed at the spacing $\lambda a_k$, with the constants
$c\lambda^{-4}Z_k$. Consider
\begin{enumerate}[label=\textup{(DS)},leftmargin=*]
\item there are $\Lambda\ge1$, $\lambda_k\in[\Lambda^{-1},\Lambda]$,
$c_k>0$ and a nontrivial family $T$ with $D_{\lambda_k,c_k}B_k\to T$ on
every separated tuple.
\end{enumerate}
A family is trivial if it vanishes on all separated tuples of length
$n\ge1$.

\begin{proposition}\label{prop:limitEdilate}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}},
$C_k(0)>0$ for large $k$, $Z_k=C_k(\sigma_0)^{-1/2}$ and \textup{(M$_{\mathrm
s}$)}, and let $m_1$ be as in Proposition~\textup{\ref{prop:limitEbracket}}.

\textup{(i)} \textup{(DS)} implies \textup{(O$_{\mathrm s}$)}: every limit
$S$ of Theorem~\textup{\ref{thm:limitEsep}} has $T=D_{\lambda,c}S$ for some
$\lambda,c>0$.

\textup{(ii)} \textup{(O$_{\mathrm s}$)} implies \textup{(DS)} with
$\Lambda=m_1/m_*$, and $T$ can be taken to be any limit of
Theorem~\textup{\ref{thm:limitEsep}}.

\textup{(iii)} Under \textup{(DS)}, \textup{(U$_{\mathrm s}$)} holds if and
only if $(\lambda_k,c_k)$ converges in $(0,\infty)^2$.
\end{proposition}

\begin{proof}
For $\lambda>0$ the map $f\mapsto f(\lambda\,\cdot)$ is a bijection of the
separated tuples. Let $(f_j)\in\mathcal C_n(Q,\delta)$, $\lambda_k\to
\lambda\in[\Lambda^{-1},\Lambda]$. For large $k$ the tuples $(f_j(\lambda_k
\,\cdot))$, $(f_j(\lambda\,\cdot))$ and the telescoping tuples with one
factor $f_i(\lambda_k\,\cdot)-f_i(\lambda\,\cdot)$ lie in one $\mathcal C_n(
Q',\delta/(2\Lambda))$, and $f_i(\lambda_k\,\cdot)\to f_i(\lambda\,\cdot)$
uniformly; so (M$_{\mathrm s}$) and multilinearity give $B_k(f_1(\lambda_k
\,\cdot),\dots)-B_k(f_1(\lambda\,\cdot),\dots)\to0$. Hence, along a
subsequence with $B_k\to S$ on every separated tuple,
\[
B_k\bigl(f_1(\lambda_k\,\cdot),\dots,f_n(\lambda_k\,\cdot)\bigr)\to S_n\bigl(
f_1(\lambda\,\cdot),\dots,f_n(\lambda\,\cdot)\bigr) .\tag{$*$}
\]
By Proposition~\ref{prop:limitEnorm}(ii) every limit is nontrivial.

(i) Let $S$ be the limit along a subsequence, and pass to a further one
with $\lambda_k\to\lambda$ and $c_k\to c\in[0,\infty]$. By ($*$), $T_n(f)=
\lim_kc_k^nB_k(f(\lambda_k\,\cdot))$ with $B_k(f(\lambda_k\,\cdot))\to
S_n(f(\lambda\,\cdot))$. If $c=\infty$, then $S_n(f(\lambda\,\cdot))=0$ for
every separated tuple of length $n\ge1$, and $S$ is trivial; if $c=0$, $T$
is trivial. So $0<c<\infty$ and $T=D_{\lambda,c}S$. For two limits,
$D_{\lambda,c}S=D_{\lambda',c'}S'$ gives $S'=D_{\lambda/\lambda',c/c'}S$.

(ii) Let $\mathcal G$ be the countable set of the proof of
Theorem~\ref{thm:limitEsep}(i), $F_1,F_2,\dots$ the separated tuples of its
elements, and $d(B,B')=\sum_i2^{-i}\min(1,|B(F_i)-B'(F_i)|)$ for families
$B,B'$. By the approximation in that proof, a family bounded on every
$\mathcal C_n(Q,\delta)$ by a multiple of $\prod_j\|f_j\|_\infty$ that
vanishes at every $F_i$ vanishes on all separated tuples; such bounds hold
for every $D_{\lambda,c}S$ with $S$ a limit. Fix a limit $S$, let $I=[m_*/
m_1,m_1/m_*]$, $e_k(\lambda,c)=d(D_{\lambda,c}B_k,S)$, and choose
$(\lambda_k,c_k)\in I\times(0,\infty)$ with $e_k(\lambda_k,c_k)\le
\inf_{I\times(0,\infty)}e_k+1/k$. Suppose $e_k(\lambda_k,c_k)\ge\varepsilon>0$
along a subsequence. A further subsequence has $B_k\to S'$ on every
separated tuple, and (O$_{\mathrm s}$) gives $S=D_{\lambda,c}S'$ with
$\lambda\in I$ by Proposition~\ref{prop:limitEbracket}(iii). Then
$D_{\lambda,c}B_k\to S$ on every separated tuple by ($*$) with constant
$\lambda_k=\lambda$, so $e_k(\lambda,c)\to0$ and $e_k(\lambda_k,c_k)\to0$, a
contradiction. Hence $e_k(\lambda_k,c_k)\to0$. Now take any subsequence and
a further one with $\lambda_k\to\lambda\in I$ and $B_k\to S'$. Some $F_i$,
of length $n_i\ge1$, has $S(F_i)\ne0$, and $c_k^{n_i}B_k(F_i(\lambda_k\,
\cdot))\to S(F_i)$. If $c_k\to\infty$ along a further subsequence, then
$B_k(F_l(\lambda_k\,\cdot))\to0$ for every $l$ with $n_l\ge1$, so by ($*$)
$D_{\lambda,1}S'$ vanishes at every $F_l$, and $S'$ is trivial; if $c_k\to0$,
then $S(F_i)=0$. So a further subsequence has $c_k\to c\in(0,\infty)$, and
$D_{\lambda_k,c_k}B_k\to D_{\lambda,c}S'$ on every separated tuple by ($*$).
This family agrees with $S$ at every $F_l$, hence everywhere. Every
subsequence thus has a further subsequence along which $D_{\lambda_k,c_k}
B_k\to S$, which is (DS) with $T=S$.

(iii) If $(\lambda_k,c_k)\to(\lambda,c)$, the proof of (i) gives $S=
D_{1/\lambda,1/c}T$ for every limit $S$, which is (U$_{\mathrm s}$).
Conversely, under (U$_{\mathrm s}$) let $S$ be the limit. By the proof of
(i), $(c_k)$ has no subsequence tending to $0$ or $\infty$, so
$(\lambda_k,c_k)$ lies in a compact subset of $(0,\infty)^2$, and every
limit point $(\lambda,c)$ has $D_{\lambda,c}S=T$. Two limit points
$(\lambda,c)$, $(\lambda',c')$ give $D_{\lambda/\lambda',c/c'}S=S$, so
$\lambda=\lambda'$ and $c=c'$ by Lemma~\ref{lem:limitEdil}.
\end{proof}

So (O$_{\mathrm s}$) says that the spacings $a_k$ can be corrected by
bounded factors $\lambda_k$ so that the moments of the same states converge,
and under it (U$_{\mathrm s}$) is the convergence of the corrections and of
the constants, which (MC$_{m_0}$) gives by Theorem~\ref{thm:limitEunique}(ii).
Neither
(O$_{\mathrm s}$) nor (U$_{\mathrm s}$) follows from the properties proved
here together with (MC$_{m_0}$): the fields of
Proposition~\ref{prop:limitEgauss}(c) are reflection positive, invariant
under translations and $B_4$, have the gap $ma_k$ in every coordinate
direction and satisfy (M$_{\mathrm s}$) and (MC$_m$), and their two limits
are not related by any $D_{\lambda,c}$. Conversely (O$_{\mathrm s}$) does
not give (MC$_{m_0}$) (Theorem~\ref{thm:limitEunique}(iii)). The proofs of
Propositions~\ref{prop:limitEaxial}, \ref{prop:limitEbracket}
and~\ref{prop:limitEdilate} use the averaged condition only through
Lemma~\ref{lem:limitElattice}(iii) and the bound $\gamma_k\le e^{-m_*a_k}$,
which the fields of Proposition~\ref{prop:limitEgauss} have with $m$ in
place of $m_*$.

\emph{Temperedness.} The Schwinger functions of~\cite{OS73} are linear
functionals on the space $\mathcal S_0(\R^{4n})$ of the
$F\in\mathcal S(\R^{4n})$ that vanish, with all their derivatives, at every
$x=(x_1,\dots,x_n)$ with $x_i=x_j$ for some $i\ne j$, and~\cite{OS75} adds the
linear growth condition: $|S_n(F)|\le\sigma_n|F|_{sn}$ on
$\mathcal S_0(\R^{4n})$ for a fixed integer $s$ and $\sigma_n\le\alpha
(n!)^{\beta'}$, with the norms $|F|_w=\sup_{x,\,|\gamma|\le w}(1+|x|^2)^{w/2}
|\partial^\gamma F(x)|$ of Lemma~\ref{lem:hermite}. Theorem~\ref{thm:limitEsep}
gives the $S_n$ only on $C^\infty_c(\mathfrak D_n)$. The test functions of
$\mathcal S_0(\R^{4n})$ approach the coinciding points, where (M$_{\mathrm
s}$) gives no control, since its constants $M_n(Q,\delta)$ may grow arbitrarily
as $\delta\to0$. The following rate closes this gap.
\begin{enumerate}[label=\textup{(G$_{\mathrm s}$)},leftmargin=*]
\item \emph{Growth at coinciding points.} There are $K,\beta,p,q\ge0$ such
that for every $n\ge1$, every cube $Q$ of side $L$ and every $\delta\in(0,1]$
there is $k_0$ with
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le
K^n(n!)^\beta(1+L)^{qn}\delta^{-pn}\prod_{j=1}^n\|f_j\|_\infty
\]
for all $k\ge k_0$ and $(f_1,\dots,f_n)\in\mathcal C_n(Q,\delta)$.
\end{enumerate}
Since $\mathcal C_n(Q,\delta)\subset\mathcal C_n(Q,1)$ for $\delta\ge1$,
(G$_{\mathrm s}$) implies (M$_{\mathrm s}$), and the limits of
Theorem~\ref{thm:limitEsep}(i) obey the same bound.

For $x\in\R^{4n}$ write $x_{j\nu}$ for the coordinates of $x_j$, $|x|$ for the
Euclidean norm, $|x|_\infty=\max_{j,\nu}|x_{j\nu}|$, and
$d(x)=\min_{i\ne j}|x_i-x_j|_\infty$. For a coordinate direction $\mu$ let
$\mathcal S^{\mu+}_0(\R^{4n})$ be the set of $F\in\mathcal S_0(\R^{4n})$ with
$F(x)=0$ whenever $x_{j\mu}\le0$ for some $j$, and
$V_\mu=\{x\in\mathfrak D_n:x_{j\mu}>0\text{ for all }j\}$. Such an $F$
vanishes with all its derivatives on $\{x_{j\mu}\le0\}$, by continuity from the
interior of this set. Fix $\eta_0\in C^\infty_c((-\frac12,\frac12))$ with
$\eta_0\ge0$ and $\int\eta_0=1$, let $\psi=\mathbf 1_{[-1/2,1/2)}*\eta_0$, so
that $0\le\psi\le1$, $\operatorname{supp}\psi\subset(-1,1)$ and
$\sum_{m\in\Z}\psi(t-m)=1$, and put $C_\psi=\max(1,\|\psi'\|_\infty,\|\psi''\|
_\infty)$. For $h>0$ and $m=(m_1,\dots,m_n)\in(\Z^4)^n$ let
$\psi^h_m(x)=\prod_{j,\nu}\psi(x_{j\nu}/h-m_{j\nu})$; call $m$
\emph{separated} if $|m_i-m_j|_\infty\ge4$ for $i\ne j$, and let $E_h$ be the
sum of $\psi^h_m$ over the separated $m$.

\begin{lemma}\label{lem:limitEcut}
\textup{(i)} $E_h$ is smooth with values in $[0,1]$, $E_h=0$ on $\{d<2h\}$ and
$E_h=1$ on $\{d\ge6h\}$. For every multi-index $\gamma\ne0$,
$|\partial^\gamma E_h|\le2^{4n}h^{-|\gamma|}\prod_{j,\nu}\|\psi^{(\gamma_{j\nu})}
\|_\infty$; in particular $|\partial^\gamma(1-E_h)|\le(2C_\psi)^{4n}
h^{-|\gamma|}$ for all $\gamma\in\{0,1,2\}^{4n}$.

\textup{(ii)} Let $F\in\mathcal S_0(\R^{4n})$, $\alpha$ a multi-index and
$w,N,w'$ integers with $w'\ge\max(w,|\alpha|+N)$. If
$|x_i-x_j|_\infty=t\le1$ for some $i\ne j$, then
\[
(1+|x|^2)^{w/2}|\partial^\alpha F(x)|\le3^w\frac{(4t)^N}{N!}|F|_{w'} .
\]
If $F\in\mathcal S^{\mu+}_0(\R^{4n})$ and $0<x_{j\mu}=t\le1$ for some $j$, the
same holds with $2^wt^N/N!$ in place of $3^w(4t)^N/N!$.

\textup{(iii)} $C^\infty_c(\mathfrak D_n)$ is dense in $\mathcal S_0(\R^{4n})$
for every norm $|\cdot|_w$. Every $F\in\mathcal S^{\mu+}_0(\R^{4n})$ is, for
every $w$, a $|\cdot|_w$-limit of finite sums of products
$f_1\otimes\cdots\otimes f_n$ with $f_j\in C^\infty_c(\R^4)$ supported in
$\{x_\mu>0\}$ and with pairwise disjoint supports.
\end{lemma}

\begin{proof}
(i) The sum of all $\psi^h_m$ is $1$, and at each $x$ at most two integers
$m_{j\nu}$ have $\psi(x_{j\nu}/h-m_{j\nu})\ne0$, so at most $2^{4n}$ terms are
nonzero near $x$; this gives smoothness and the derivative bounds, the same
ones holding for $1-E_h$, the sum over the other $m$. If $\psi^h_m(x)\ne0$,
then $|x_j-hm_j|_\infty<h$ for all $j$. For separated $m$ this gives
$|x_i-x_j|_\infty>h|m_i-m_j|_\infty-2h\ge2h$, so $E_h=0$ where $d<2h$. If
$d(x)\ge6h$, it gives $h|m_i-m_j|_\infty>4h$ for every $m$ with
$\psi^h_m(x)\ne0$, so all these $m$ are separated and $E_h(x)=1$.

(ii) Let $u=x_i-x_j$, let $x(\tau)$ be $x$ with $x_i$ replaced by $x_j+\tau
u$, and $g(\tau)=\partial^\alpha F(x(\tau))$. All derivatives of $g$ vanish
at $\tau=0$, where two arguments coincide, so Taylor's formula gives
$|g(1)|\le\sup_\tau|g^{(N)}(\tau)|/N!$, and $g^{(N)}=(u\cdot\nabla_{x_i})^N
\partial^\alpha F$ is at most $|u|_1^N\le(4t)^N$ times $\max_{|\gamma|=N}
|\partial^{\gamma+\alpha}F(x(\tau))|\le|F|_{w'}(1+|x(\tau)|^2)^{-w/2}$. Since
$|x-x(\tau)|\le|u|\le2t\le2$, $(1+|x|^2)^{1/2}\le3(1+|x(\tau)|^2)^{1/2}$. In the
second case move $x_{j\mu}$ from $0$ to $t$ instead; the path has length
$t\le1$, which gives the factor $2^w$.

(iii) Let $F\in\mathcal S_0(\R^{4n})$, fix $w$, let $\chi\in C^\infty_c(
\R^{4n})$ with values in $[0,1]$ equal to $1$ on $\{|x|\le1\}$, $\chi_R=\chi(
\cdot/R)$ with $R\ge1$, and $0<h\le\frac16$. Then $\chi_RE_hF\in C^\infty_c(
\mathfrak D_n)$ by (i), and $F-\chi_RE_hF=(1-E_h)F+(1-\chi_R)E_hF$. By the
Leibniz rule and (i), $(1+|x|^2)^{w/2}|\partial^\gamma((1-E_h)F)(x)|$ for
$|\gamma|\le w$ is at most $c_wh^{-w}\max_{\alpha\le\gamma}(1+|x|^2)^{w/2}
|\partial^\alpha F(x)|$ with $c_w$ depending only on $w$, $n$ and $\psi$, and
it vanishes unless $d(x)<6h$; there (ii) with $N=w+1$ bounds it by
$c_w3^w24^{w+1}h|F|_{2w+1}$. The second term is supported in $\{|x|\ge R\}$
and its $|\cdot|_w$ norm is at most $c_{w,h}(1+R^2)^{-1/2}|F|_{w+1}$. Taking
$h$ small and then $R$ large proves the first claim. For the second, let
$\eta\in C^\infty(\R)$ with values in $[0,1]$, $\eta=0$ on $(-\infty,1]$ and
$\eta=1$ on $[2,\infty)$, and $G=\chi_RE_h\prod_j\eta(x_{j\mu}/h)F$, which is
smooth with compact support in $V_\mu$. The additional term
$E_h(1-\prod_j\eta(x_{j\mu}/h))F$ vanishes unless $0<x_{j\mu}<2h$ for some
$j$, and the second case of (ii) bounds it in the same way. Finally, every
point of $V_\mu$ has a neighbourhood $U_1\times\cdots\times U_n$ of open
cubes in $\{x_\mu>0\}$ with pairwise disjoint closures; finitely many of them
cover $\operatorname{supp}G$, a partition of unity
subordinate to them~\cite[Sect.~1.4]{Hor03} writes $G$ as a finite sum of
smooth functions supported in such products, and for each the partial sums
of the Fourier series in the proof of Theorem~\ref{thm:limitEsep}(i) are
finite sums of products of the required form converging in
$C^\infty$ with supports in a fixed compact set, hence in every $|\cdot|_w$.
\end{proof}

\begin{lemma}\label{lem:limitEextend}
Let $n\ge2$, $C,p',q'\ge0$, and let $S$ be a multilinear form on the separated
$n$-tuples with
\[
|S(f_1,\dots,f_n)|\le C(1+L)^{q'}\delta^{-p'}\prod_{j=1}^n\|f_j\|_\infty
\]
for every cube $Q$ of side $L$, every $\delta\in(0,1]$ and $(f_1,\dots,f_n)
\in\mathcal C_n(Q,\delta)$. Let $S$ also denote the distribution on
$\mathfrak D_n$ with $S(f_1\otimes\cdots\otimes f_n)=S(f_1,\dots,f_n)$ for
the separated tuples of smooth functions, which exists and is unique by the
proof of Theorem~\textup{\ref{thm:limitEsep}(i)}. There is a number $c_\star$,
independent of $n$, $C$, $p'$, $q'$ and $S$, such that, with
$w=\lceil q'\rceil+\lceil p'\rceil+12n+1$,
\[
|S(F)|\le c_\star^n\,C\,6^{q'}16^{p'}\,|F|_w\qquad\text{for }F\in
C^\infty_c(\mathfrak D_n).
\]
Hence $S$ extends uniquely to a linear functional on $\mathcal S_0(\R^{4n})$
that is continuous for $|\cdot|_w$, with the same bound.
\end{lemma}

\begin{proof}
\emph{One piece.} Let $h\in(0,\frac1{16}]$, $m$ separated, $z_j=hm_j$, and
$G\in C^\infty(\R^{4n})$ supported in $\prod_j(z_j+(-h,h)^4)$. The open cubes
$U_j=z_j+(-\frac32h,\frac32h)^4$ are at mutual $\ell^\infty$ distance at least
$h$, and lie in a cube $Q$ of side $L\le2\max_j|z_j|_\infty+3h$. Let
$B=\prod_j(z_j+[-2h,2h]^4)$, $e_\kappa(x)=\prod_j\exp(i\pi\kappa_j\cdot(x_j-
z_j)/(2h))$ for $\kappa\in(\Z^4)^n$, $c_\kappa=(4h)^{-4n}\int_BG\,\bar e_\kappa$,
and $\varphi_j\in C^\infty_c(U_j)$ with values in $[0,1]$, equal to $1$ on
$z_j+[-h,h]^4$. With $\mathsf D=\prod_{i=1}^{4n}(1-(2h/\pi)^2\partial_i^2)$
over the $4n$ coordinates, $\mathsf D\bar e_\kappa=\prod_i(1+\kappa_i^2)\bar
e_\kappa$, so integration by parts gives $|c_\kappa|\le\prod_i(1+\kappa_i^2)^{-1}
\|\mathsf DG\|_\infty$, and the same with powers of $\mathsf D$ shows that the
partial sums of $\sum_\kappa c_\kappa\prod_j\varphi_j(x_j)e_{\kappa_j}(x_j)$
converge to $G$ in $C^\infty$ with supports in $\prod_j\operatorname{supp}
\varphi_j$. Hence $S(G)$ is the sum of the values of $S$ on the terms. Each
term is $c_\kappa$ times a product in $\mathcal C_n(Q,h)$ with factors of norm
at most $1$, and $\sum_{k\in\Z}(1+k^2)^{-1}\le1+2\int_0^\infty\frac{dt}{1+t^2}
<5$, so
\[
|S(G)|\le C(1+L)^{q'}h^{-p'}\,5^{4n}\,\|\mathsf DG\|_\infty .
\]

\emph{Decomposition.} Let $F\in C^\infty_c(\mathfrak D_n)$, $h_l=2^{-l-4}$
and $E_l=E_{h_l}$. Since $d$ is bounded below on $\operatorname{supp}F$,
Lemma~\ref{lem:limitEcut}(i) gives $E_lF=F$ for large $l$, and with
$E_{l+1}-E_l=E_{l+1}(1-E_l)-E_l(1-E_{l+1})$,
\[
F=E_0F+\sum_{l\ge0}\bigl(E_{l+1}(1-E_l)F-E_l(1-E_{l+1})F\bigr),
\]
a finite sum. Each term has the form $\sum_m\psi^h_mH$ over separated $m$,
with $(h,H)$ equal to $(h_0,F)$, $(h_{l+1},(1-E_l)F)$ or $(h_l,(1-E_{l+1})F)$;
in the last two cases $H=(1-E_{h'})F$ with $h/h'\in\{\frac12,2\}$, and $H$
vanishes where $d\ge12h$.

\emph{Derivatives.} Write $\mathsf D=\prod_i\mathsf D_i$ and $\psi^h_m=\prod_i
\psi_i$. Since $\mathsf D_i(\psi_iG)=\psi_iG-(2h/\pi)^2(\psi_i''G+2\psi_i'
\partial_iG+\psi_i\partial_i^2G)$ and $|\psi_i^{(k)}|\le C_\psi h^{-k}$,
induction over the coordinates gives
\[
|\mathsf D(\psi^h_mH)|\le b_\psi^{4n}\max_{\gamma\in\{0,1,2\}^{4n}}h^{|\gamma|}
|\partial^\gamma H|,\qquad b_\psi=1+2C_\psi,
\]
on the box $X_m=\prod_j(hm_j+[-h,h]^4)$, outside which $\psi^h_m=0$, since
$1+16C_\psi/\pi^2\le b_\psi$. For $H=(1-E_{h'})F$, the Leibniz rule,
Lemma~\ref{lem:limitEcut}(i), $h/h'\le2$ and $h\le1$ give $h^{|\gamma|}
|\partial^\gamma H|\le3^{|\gamma|}(2C_\psi)^{4n}\max_{\alpha\le\gamma}
|\partial^\alpha F|$. Put $w_0=\lceil q'\rceil+8n$ and $N=\lceil p'\rceil+4n+1$,
so that $w\ge\max(w_0,8n+N)$. At a point of the support of $H$, $d\le12h\le
\frac34$, and Lemma~\ref{lem:limitEcut}(ii) gives $(1+|x|^2)^{w_0/2}
|\partial^\alpha F(x)|\le3^{w_0}(48h)^N|F|_w/N!$ for $|\alpha|\le8n$; for $H=F$
the same quantity is at most $|F|_w$.

\emph{Summation.} For $x\in X_m$, $|z_j|_\infty\le|x|_\infty+h$, so the cube
of the first step has $1+L\le2(1+|x|_\infty)\le2(1+|x|^2)^{1/2}$. Evaluating at
the point of the compact box $X_m$ where $(1+|x|^2)^{-w_0/2}$ is largest, and
using $q'-w_0\le-8n$ and $(1+|x|^2)^{4n}\ge\prod_{j,\nu}(1+x_{j\nu}^2)$, the
piece $\psi^h_mH$ of a term of the second or third kind contributes at most
\[
C2^{q'}h^{-p'}\bigl(5b_\psi\cdot2C_\psi\cdot9\bigr)^{4n}3^{w_0}\frac{(48h)^N}
{N!}|F|_w\sup_{x\in X_m}\prod_{j,\nu}(1+x_{j\nu}^2)^{-1} .
\]
The sum over $m\in(\Z^4)^n$ of the supremum is the $4n$-th power of
$\sum_{k\in\Z}\sup_{|t-hk|\le h}(1+t^2)^{-1}\le3+2\int_0^\infty\frac{du}{1+h^2u^2}
<\frac7h$. With $48^N/N!\le e^{48}$, $3^{w_0}\le3^{q'+1}3^{8n}$ and
$h^{N-p'-4n}\le h$, the terms of the second and third kinds at the scale $h$
contribute at most $C6^{q'}c_1^nh|F|_w$ with $c_1=3^{10}e^{48}(5\cdot7\cdot9
\cdot2C_\psi b_\psi)^4$, and each $h_l$ occurs in at most two of them, with
$\sum_l2h_l=\frac14$. The term $E_0F$ contributes at most
$C2^{q'}16^{p'}(5\cdot7\cdot16\,b_\psi)^{4n}|F|_w$ by the same count without
the Taylor factor. This gives the bound with $c_\star=c_1+(5\cdot7\cdot16\,
b_\psi)^4$.

The extension follows from the density of $C^\infty_c(\mathfrak D_n)$ in
$\mathcal S_0(\R^{4n})$ for $|\cdot|_w$ (Lemma~\ref{lem:limitEcut}(iii)), and
it is unique by the same density.
\end{proof}

For a function $F$ of $n$ points put
\begin{gather*}
(\Theta_\mu F)(x)=F(\theta_\mu x_1,\dots,\theta_\mu x_n),\\
(\tau_vF)(x)=F(x_1-v,\dots,x_n-v),\\
(F\otimes F')(x,x')=F(x)F'(x').
\end{gather*}
For $F_n\in\mathcal S^{\mu+}_0(\R^{4n})$
and $F'_{n'}\in\mathcal S^{\mu+}_0(\R^{4n'})$, $\Theta_\mu\bar F_n\otimes
F'_{n'}\in\mathcal S_0(\R^{4(n+n')})$, because at a coincidence of a
reflected point with an unreflected one some argument of $F_n$ or of
$F'_{n'}$ has $\mu$-coordinate at most $0$.

\begin{theorem}\label{thm:limitEtempered}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}} and
\textup{(M$_{\mathrm s}$)}, and let $S_n$ be limits as in
Theorem~\textup{\ref{thm:limitEsep}}.

\textup{(i)} Let $n\ge2$, and suppose that there are $C,p',q'\ge0$ such that
\[
|S_n(f_1,\dots,f_n)|\le C(1+L)^{q'}\delta^{-p'}\prod_j\|f_j\|_\infty
\]
on $\mathcal C_n(Q,\delta)$ for every cube $Q$ of side $L$ and
$\delta\in(0,1]$. Then $S_n$
extends uniquely to a linear functional on $\mathcal S_0(\R^{4n})$ continuous
for the topology of $\mathcal S(\R^{4n})$, and $|S_n(F)|\le c_\star^nC6^{q'}
16^{p'}|F|_w$ with $w$ and $c_\star$ as in
Lemma~\textup{\ref{lem:limitEextend}}.

\textup{(ii)} Under \textup{(G$_{\mathrm s}$)}, for every $n\ge1$ and
$F\in\mathcal S_0(\R^{4n})$,
\[
|S_n(F)|\le\sigma_n|F|_{sn},\qquad\sigma_n=(6^q16^pc_\star K)^n(n!)^\beta,
\]
with $s=\lceil p\rceil+\lceil q\rceil+13$, and $\sigma_n\le e^{6^q16^pc_\star K}(n!)^{\beta+1}$, since $y^n\le e^yn!$ for
$y\ge0$; this is the linear growth condition of~\cite{OS75}.

\textup{(iii)} Suppose that the hypothesis of \textup{(i)} holds for every
$n\ge2$, with constants depending on $n$, and put $S_0=1$. Then the extended
$S_n$ are symmetric, invariant under the translations, $B_4$ and $G_S$, and
satisfy $S_n(\bar F)=\overline{S_n(F)}$. For every $\mu$ and every finite
family $F_n\in\mathcal S^{\mu+}_0(\R^{4n})$, $0\le n\le n_0$ \textup{(}$F_0\in
\C$\textup{)},
\[
\sum_{n,n'=0}^{n_0}S_{n+n'}\bigl(\Theta_\mu\bar F_n\otimes F_{n'}\bigr)\ge0 ,
\]
and there are vectors $\Psi_\mu(F)$ of the space $\mathcal H_\mu$ of
Theorem~\textup{\ref{thm:limitEsep}(iii)} whose inner products are these
sums, which agree with $\Psi_\mu(P)$ for separated polynomials $P$ of smooth
functions, are dense in $\mathcal H_\mu$, and satisfy
$e^{-tH_\mu}\Psi_\mu(F)=\Psi_\mu(\tau_{te_\mu}F)$ for $t\ge0$. For
$y\perp e_\mu$, $y\ne0$, and $F_n\in\mathcal S^{\mu+}_0(\R^{4n})$,
$F'_{n'}\in\mathcal S^{\mu+}_0(\R^{4n'})$,
\[
\lim_{\lambda\to\infty}S_{n+n'}\bigl(\Theta_\mu\bar F_n\otimes\tau_{\lambda y}
F'_{n'}\bigr)=S_n(\Theta_\mu\bar F_n)\,S_{n'}(F'_{n'}) .
\]
\end{theorem}

\begin{proof}
(i) This is Lemma~\ref{lem:limitEextend}; continuity for $|\cdot|_w$ is
continuity in $\mathcal S(\R^{4n})$.

(ii) For $n=1$, $S_1=0$. For $n\ge2$ the limits satisfy the hypothesis of (i)
with $C=K^n(n!)^\beta$, $q'=qn$ and $p'=pn$, and $\lceil qn\rceil+\lceil pn
\rceil+12n+1\le sn$, while $|F|_w\le|F|_{sn}$ for $w\le sn$.

(iii) Let $g$ be a permutation of the arguments, or the diagonal action of a
translation, of an element of $B_4$ or of an element of $G_S$. Then $F\mapsto
F\circ g^{-1}$ maps $C^\infty_c(\mathfrak D_n)$ onto itself and is continuous
for the topology of $\mathcal S(\R^{4n})$. The distributions
$F\mapsto S_n(F\circ g^{-1})$ and $S_n$ agree on the products of separated
smooth functions by the symmetry of $S_n$, by
Theorem~\ref{thm:limitEsep}(ii) and by the definition of $G_S$, hence on
$C^\infty_c(\mathfrak D_n)$ by the uniqueness in
Theorem~\ref{thm:limitEsep}(i), hence on $\mathcal S_0(\R^{4n})$ by density;
the conjugation identity follows in the same way. Choose an integer $s'$ such
that the bounds of (i) for $n\le2n_0$ hold with $|\cdot|_{s'n}$, and by
Lemma~\ref{lem:limitEcut}(iii) finite sums $P^{(i)}_n$ of products of smooth
functions with disjoint supports in $\{x_\mu>0\}$ with $|P^{(i)}_n-F_n|_{2s'n_0}
\to0$, and $P^{(i)}_0=F_0$. Then $P^{(i)}=\sum_nP^{(i)}_n$ is a separated
polynomial at positive $\mu$-times, and $\sum_{n,n'}S_{n+n'}(\Theta_\mu\bar
P^{(i)}_n\otimes P^{(i)}_{n'})=S(\theta_\mu\bar P^{(i)}\cdot P^{(i)})\ge0$ by
Theorem~\ref{thm:limitEsep}(iii), each $\Theta_\mu\bar P^{(i)}_n\otimes
P^{(i)}_{n'}$ being a finite sum of products of separated smooth functions.
Since $|G\otimes G'|_w\le|G|_w|G'|_w$ and $|\Theta_\mu G|_w=|G|_w$,
$\Theta_\mu\bar P^{(i)}_n\otimes P^{(i)}_{n'}\to\Theta_\mu\bar F_n\otimes
F_{n'}$ in $|\cdot|_{s'(n+n')}$, and the positivity passes to the limit. The
same convergence, applied to $P^{(i)}-P^{(i')}$, shows that
$\Psi_\mu(P^{(i)})$ is a Cauchy sequence in $\mathcal H_\mu$; its limit
$\Psi_\mu(F)$ does not depend on the approximants and has the stated inner
products. Separated polynomials of smooth functions are among the families
$F$, and their vectors are dense in $\mathcal H_\mu$: those of separated
polynomials of continuous functions are dense by construction, and each of
them is a limit of vectors of smooth ones, by uniform approximation with
supports in slightly larger sets and the bound of
Theorem~\ref{thm:limitEsep}(i). The relation with $e^{-tH_\mu}$ holds for the
$P^{(i)}$ by Theorem~\ref{thm:limitEsep}(iv) and passes to the limit because
$\tau_{te_\mu}$ preserves $\mathcal S^{\mu+}_0$ and is continuous. For the
last claim, by Theorem~\ref{thm:limitEsep}(v) applied to every pair of
monomials, $\ip{\Psi_\mu(P)}{U_\mu(\lambda y)\Psi_\mu(P')}=S(\theta_\mu\bar
P\cdot\tau_{\lambda y}P')$ tends to $S(\theta_\mu\bar P)S(P')=\ip{\Psi_\mu(P)}
{\Omega_\mu}\ip{\Omega_\mu}{\Psi_\mu(P')}$ for separated polynomials $P,P'$ at
positive $\mu$-times; the $U_\mu(\lambda y)$ are unitary and these vectors
are dense, so $U_\mu(\lambda y)$ converges weakly to the projection on
$\C\Omega_\mu$. With $U_\mu(\lambda y)\Psi_\mu(F')=\Psi_\mu(\tau_{\lambda
y}F')$, obtained as for $e^{-tH_\mu}$, and $\ip{\Psi_\mu(F_n)}{\Omega_\mu}=
S_n(\Theta_\mu\bar F_n)$, $\ip{\Omega_\mu}{\Psi_\mu(F'_{n'})}=S_{n'}(F'_{n'})$,
this is the claim.
\end{proof}

With (W$_{\mathrm s}$) and (U$_{\mathrm s}$),
Corollary~\ref{cor:limitEexact} and Theorem~\ref{thm:limitEtempered} give the
axioms of~\cite{OS73,OS75}. The positivity of
Theorem~\ref{thm:limitEtempered}(iii) contains that of~\cite{OS73}, whose test
functions are supported where $0<x_{10}<\dots<x_{n0}$, and the symmetry of the
$S_n$ makes the order of the arguments irrelevant.

\begin{corollary}\label{cor:limitEOS}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}},
\textup{(G$_{\mathrm s}$)}, \textup{(W$_{\mathrm s}$)} and
\textup{(U$_{\mathrm s}$)}. Then the moments converge for every separated
tuple, and their limits, extended to $\mathcal S_0(\R^{4n})$ by
Theorem~\textup{\ref{thm:limitEtempered}} and with $S_0=1$, satisfy the linear
growth condition of~\cite{OS75} and the axioms of~\cite{OS73} of Euclidean
invariance, reflection positivity, symmetry and clustering. The Hilbert space
and the Hamiltonian of their reconstruction are $\mathcal H_0$ and $H_0$, with
$\sigma(H_0)\subset\{0\}\cup[m_*,\infty)$ and $\ker H_0=\C\Omega_0$. If
moreover $C_k(0)>0$ for large $k$ and $Z_k=C_k(\sigma_0)^{-1/2}$, they are not
the Schwinger functions of the vacuum alone.
\end{corollary}

\begin{proof}
(G$_{\mathrm s}$) gives (M$_{\mathrm s}$), and Corollary~\ref{cor:limitEexact}
gives convergence, invariance under the translations and $\mathrm O(4)$, so
$G_S=\mathrm O(4)$, and properties (i)--(vi) of
Theorem~\ref{thm:limitEsep}. Theorem~\ref{thm:limitEtempered}(ii) gives the
growth condition, and part (iii) for $\mu=0$ gives the invariance on
$\mathcal S_0$, positivity and clustering, and identifies the Hilbert space
built from $\mathcal S^{0+}_0$ with $\mathcal H_0$ and its time translations
with $e^{-tH_0}$; Theorem~\ref{thm:limitEsep}(iv) gives the spectrum.
Proposition~\ref{prop:limitEnorm}(ii) gives $\mathcal H_0\ne\C\Omega_0$, so
some $S_n$ with $n\ge2$ is not zero, by Theorem~\ref{thm:limitEsep}(vi).
\end{proof}

By the reconstruction theorem of~\cite{OS75}, Schwinger functions with these
properties are those of a Wightman theory on $\mathcal H_0$ with Hamiltonian
$H_0$. So the averaged condition along the tuning, (G$_{\mathrm s}$) with the
constants of Proposition~\ref{prop:limitEnorm}(ii), (W$_{\mathrm s}$) and
(U$_{\mathrm s}$) together give (E) for the field $\Phi$ at separated points,
with mass gap at least $m_*$. None of these four statements is proved. For
$n=2$ the rate in (G$_{\mathrm s}$) is a rate in (SD):
\begin{enumerate}[label=\textup{(SD$_{\mathrm p}$)},leftmargin=*]
\item there are $C_0,p_0\ge0$ such that for every $\varepsilon'\in(0,
\varepsilon]$ there is $k_0$ with $\mathcal N_k(\varepsilon')\le C_0(
\varepsilon/\varepsilon')^{p_0}\mathcal N_k(\varepsilon)$ for $k\ge k_0$.
\end{enumerate}

\begin{proposition}\label{prop:limitEtwotempered}
Assume the hypothesis of Theorem~\textup{\ref{thm:limitEtwo}}.

\textup{(a)} \textup{(SD$_{\mathrm p}$)} holds if and only if there are
$C,p',q'\ge0$ such that for every cube $Q$ of side $L$ and $\delta\in(0,1]$
there is $k_0$ with
\[
Z_k^2\bigl|\omega_k\bigl(A_k(f)A_k(g)\bigr)\bigr|\le C(1+L)^{q'}\delta^{-p'}
\|f\|_\infty\|g\|_\infty
\]
for $k\ge k_0$ and $(f,g)\in\mathcal C_2(Q,\delta)$. One can take $q'=8$ and
$p'=8+p_0$ in one direction and $p_0=p'$ in the other.

\textup{(b)} Under \textup{(SD$_{\mathrm p}$)} every limit $S_2$ of
Corollary~\textup{\ref{cor:limitEtwo}(b)} extends uniquely to a linear
functional on $\mathcal S_0(\R^8)$ with $|S_2(F)|\le C'|F|_{\lceil p_0\rceil
+41}$, invariant under the translations and $B_4$, with
$S_2(\Theta_\mu\bar f\otimes f)\ge0$ for $f\in\mathcal S^{\mu+}_0(\R^4)$.
\end{proposition}

\begin{proof}
(a) Let (SD$_{\mathrm p}$) hold, $(f,g)\in\mathcal C_2(Q,\delta)$ with
$\delta\le1$, and $\varepsilon'=\min(\varepsilon,\delta/8)$. The proof of
Corollary~\ref{cor:limitEtwo}(a) gives, for large $k$ depending only on
$\delta$, $Z_k^2|\omega_k(A_k(f)A_k(g))|\le\mathsf K_{4L/\delta}^2\mathsf
K_{\delta/4}^2\mathcal N_k(\varepsilon')\mathcal N_k(\varepsilon)^{-1}\|f\|
_\infty\|g\|_\infty$, and $\mathcal N_k(\varepsilon')/\mathcal N_k(\varepsilon)
\le\max(1,C_0)\max(1,8\varepsilon)^{p_0}\delta^{-p_0}$. Since $\mathsf
K_{4L/\delta}^2=(8L/\delta+3)^8\le11^8(1+L)^8\delta^{-8}$ and $\mathsf
K_{\delta/4}^2\le(\frac72)^8$, the bound holds with $q'=8$, $p'=8+p_0$.
Conversely, the proof of Corollary~\ref{cor:limitEtwo}(a) gives $\mathcal
N_k(\varepsilon')\le M\,\mathcal N_k(\varepsilon)$ for large $k$, where $M$
is the constant of the bound for a cube $Q_0$ of side $L_0=2(\varepsilon+2+
2a_0)$, which contains $B_{\varepsilon'}$ and $\theta_{0,k}(B_{\varepsilon'})$
for all $k$ and $\varepsilon'\le\varepsilon$, and for the separation
$\min(\varepsilon',1)$. So $M\le C(1+L_0)^{q'}\max(1,\varepsilon^{-p'})
(\varepsilon/\varepsilon')^{p'}$, which is (SD$_{\mathrm p}$) with $p_0=p'$.

(b) By (a) the limits satisfy the hypothesis of
Lemma~\ref{lem:limitEextend} with $n=2$, $q'=8$, $p'=8+p_0$, and $\lceil q'
\rceil+\lceil p'\rceil+25=\lceil p_0\rceil+41$. Invariance and positivity
follow as in the proof of Theorem~\ref{thm:limitEtempered}(iii), from those of
Corollary~\ref{cor:limitEtwo}(b) and Lemma~\ref{lem:limitEcut}(iii) with
$n=1$.
\end{proof}

The rate cannot be dropped: the structure that Theorem~\ref{thm:limitEsep}
and Corollary~\ref{cor:limitEtwo}(b) give at separated points does not imply
temperedness.

\begin{proposition}\label{prop:limitEnotempered}
\textup{(i)} Let $K\ge0$ be integrable on the compact subsets of
$\R^4\setminus\{0\}$ and $S_2(F)=\iint F(x,y)K(x-y)\,dx\,dy$ for $F\in
C^\infty_c(\mathfrak D_2)$. If $|S_2(F)|\le C|F|_w$ on $C^\infty_c(\mathfrak
D_2)$, then $\int_{\delta\le|z|_\infty\le1}K\le c_wC\delta^{-w}$ for
$\delta\in(0,1]$, with $c_w$ depending only on $w$. Conversely, if
$\int_{\delta\le|z|_\infty\le\rho}K\le C(1+\rho)^{q'}\delta^{-p'}$ for
$0<\delta\le1\le\rho$, then $S_2$ extends to $\mathcal S_0(\R^8)$ as in
Lemma~\textup{\ref{lem:limitEextend}}.

\textup{(ii)} Let $K(z)=\int_1^\infty e^{\sqrt\lambda-\lambda\|z\|_1}d\lambda$
for $z\ne0$, $\|z\|_1=\sum_\nu|z_\nu|$, and $S_2(f,g)=\iint f(x)g(y)K(x-y)\,dx
\,dy$ for separated pairs. Then $S_2$ is given by a distribution on
$\mathfrak D_2$, is symmetric, invariant under the translations and $B_4$,
real on real functions, bounded on $\mathcal C_2(Q,\delta)$ by $L^8\mathsf
k(\delta)\|f\|_\infty\|g\|_\infty$ with $\mathsf k(\delta)=\int_1^\infty
e^{\sqrt\lambda-\lambda\delta}d\lambda$, and satisfies $|S_2(f,g(\cdot-\lambda
y))|\le e\mathsf k(1)L^8\|f\|_\infty\|g\|_\infty e^{-(\lambda|y|_\infty-L)}$ for
$f,g$ supported in a cube of side $L$ and $\lambda|y|_\infty\ge L+1$. For $g$
supported in $\{x_\mu>0\}$, $S_2(\bar g\circ\theta_\mu,g)\ge0$; the time
translations define on the completion $\mathcal H^{(1)}\ne0$ of the functions
supported in $\{x_0>0\}$ for the form $S_2(\bar g\circ\theta_0,g')$ a semigroup
$e^{-tH^{(1)}}$ with $\sigma(H^{(1)})\subset[1,\infty)$. These are the
properties of Corollary~\textup{\ref{cor:limitEtwo}(b)}, with $m_*=1$. But
$\int_{\delta\le|z|_\infty\le2\delta}K\ge240\,\delta^4e^{1/(64\delta)}$ for
$\delta\le\frac1{32}$, so $S_2$ is bounded by no norm $|\cdot|_w$ on
$C^\infty_c(\mathfrak D_2)$ and does not extend to a continuous functional on
$\mathcal S_0(\R^8)$.
\end{proposition}

\begin{proof}
(i) Let $\chi_0\in C^\infty(\R)$ be even, nonincreasing on $[0,\infty)$, equal
to $1$ on $[0,1]$ and to $0$ on $[2,\infty)$, $\chi_1(z)=\prod_\nu\chi_0(z_\nu)$,
and $\psi_\delta(z)=\chi_1(z)-\chi_1(2z/\delta)$. Then $0\le\psi_\delta\le1$,
$\psi_\delta=1$ on $\{\delta\le|z|_\infty\le1\}$, $\psi_\delta=0$ on
$\{|z|_\infty\le\delta/2\}\cup\{|z|_\infty\ge2\}$, and $|\partial^\gamma
\psi_\delta|\le c_\gamma\delta^{-|\gamma|}$. With $\phi\in C^\infty_c((-1,
1)^4)$, $\phi\ge0$, $\int\phi=1$, the function $F_\delta(x,y)=\phi(x)
\psi_\delta(x-y)$ lies in $C^\infty_c(\mathfrak D_2)$, has $|F_\delta|_w\le c_w
\delta^{-w}$, and $S_2(F_\delta)=\int\psi_\delta K\ge\int_{\delta\le|z|_\infty
\le1}K$. For the converse, $|S_2(f,g)|\le\|f\|_\infty\|g\|_\infty\int_Qdx\int_{
\delta\le|z|_\infty\le\max(L,1)}K\le2^{q'}C(1+L)^{q'+4}\delta^{-p'}\|f\|_\infty
\|g\|_\infty$ on $\mathcal C_2(Q,\delta)$, and $S_2$ is the distribution of
Lemma~\ref{lem:limitEextend} by uniqueness.

(ii) For $|z|_\infty\ge\delta$, $\|z\|_1\ge\delta$ and $K(z)\le\mathsf
k(\delta)$; for $\|z\|_1=u\ge1$ and $\lambda\ge1$, $\lambda u\ge\lambda+u-1$, so
$K(z)\le e\mathsf k(1)e^{-u}$. Hence $K$ is continuous on $\R^4\setminus\{0\}$,
which gives the distribution, and the two bounds follow, since $\|x-y\|_1\ge
|x-y|_\infty$. Symmetry, reality and invariance hold because $K$ is real, even
and a function of $\|z\|_1$, which $B_4$ preserves. Let $g,g'$ be supported
in $\{x_0\ge t_0\}$, $t_0>0$. Substituting $x\mapsto\theta_0x$ and $y\mapsto
y+te_0$,
\[
S_2\bigl(\bar g\circ\theta_0,g'(\cdot-te_0)\bigr)=\int_1^\infty e^{\sqrt\lambda
-\lambda t}\,\mathsf B_\lambda(G_\lambda,G'_\lambda)\,d\lambda ,
\]
where $G'_\lambda$ is formed from $g'$ as $G_\lambda$ from $g$, with
\begin{gather*}
G_\lambda(\mathbf x)=\int g(x_0,\mathbf x)e^{-\lambda x_0}dx_0,\\
\mathsf B_\lambda(u,v)=\iint\bar u(\mathbf x)v(\mathbf y)e^{-\lambda\|\mathbf
x-\mathbf y\|_1}d\mathbf x\,d\mathbf y\qquad(u,v\colon\R^3\to\C) .
\end{gather*}
The integrand is bounded by $e^{\sqrt\lambda-2\lambda t_0}\|g\|_1
\|g'\|_1$. From $e^{-\lambda|\varsigma|}=\frac1\pi\int_\R\frac{\lambda}
{\lambda^2+k^2}e^{ik\varsigma}dk$ one obtains
\[
\mathsf B_\lambda(u,u)=\pi^{-3}\int|\hat u(k)|^2\prod_{i=1}^3\frac\lambda
{\lambda^2+k_i^2}\,dk\ge0 .
\]
So the form is positive, and
\[
\|g(\cdot-te_0)\|^2=\int_1^\infty e^{\sqrt\lambda-2\lambda t}\mathsf
B_\lambda(G_\lambda,G_\lambda)\,d\lambda\le e^{-2t}\|g\|^2 .
\]
The time
translations therefore induce symmetric contractions $\mathsf T(t)$ of
$\mathcal H^{(1)}$ with $\mathsf T(s)\mathsf T(t)=\mathsf T(s+t)$ and $\|\mathsf
T(t)\|\le e^{-t}$, strongly continuous by dominated convergence, so $\mathsf
T(t)=e^{-tH^{(1)}}$ with $H^{(1)}\ge1$, as in the proof of
Theorem~\ref{thm:osaxioms}(iv). For $g\ge0$ not zero, $G_\lambda\ge0$ is not
zero and $\mathsf B_\lambda(G_\lambda,G_\lambda)>0$, so $\mathcal H^{(1)}\ne0$.
Positivity for $\mu\ne0$ follows from $\theta_\mu\pi_\mu=\pi_\mu\theta_0$ and
the invariance under $\pi_\mu$. Finally, let $0<|z|_\infty\le2\delta\le\frac1
{16}$, so that $u=\|z\|_1\le8\delta\le\frac14$, and $\lambda_0=(4u)^{-2}\ge1$.
For $\lambda\in[\lambda_0,2\lambda_0]$, $\sqrt\lambda-\lambda u\ge\frac1{4u}-
\frac1{8u}=\frac1{8u}$, so $K(z)\ge\lambda_0e^{1/(8u)}\ge e^{1/(64\delta)}$, and
$\{\delta\le|z|_\infty\le2\delta\}$ has volume $240\delta^4$. By (i), a bound
$|S_2(F)|\le C|F|_w$ would give $240\delta^4e^{1/(64\delta)}\le c_wC\delta^{-w}$
for all small $\delta$, which is false; and a continuous functional on
$\mathcal S_0(\R^8)$ is bounded by some $C|\cdot|_w$.
\end{proof}

The kernel of (ii) is the superposition, with weight $e^{\sqrt\lambda}d
\lambda$, of the kernels $e^{-\lambda\|z\|_1}$ of the limits of
Proposition~\ref{prop:osobstruction}(a). By (i), for a two-point function
with a nonnegative kernel, a power rate as in
Lemma~\ref{lem:limitEextend} is also necessary for temperedness.

\begin{remark}\label{rem:limitEcontact}
\emph{Coinciding points.} The axioms of~\cite{OS73,OS75} involve only
$\mathcal S_0(\R^{4n})$, and positivity involves only test functions whose
reflected and unreflected arguments are separated. Under (G$_{\mathrm s}$)
the bound of Theorem~\ref{thm:limitEtempered}(ii) extends by the Hahn--Banach
theorem~\cite{RS80} to a functional on all of $\mathcal S(\R^{4n})$ with the
same bound; averaging over the finite group generated by the permutations of
the arguments and the diagonal action of $B_4$, which preserve every
$|\cdot|_w$, makes it symmetric and $B_4$-invariant. Every such extension
agrees with $S_n$ on $\mathcal S_0(\R^{4n})$ and so satisfies the positivity
of Theorem~\ref{thm:limitEtempered}(iii); two of them differ by a distribution
supported on the coinciding points. Translation invariance of the extension
is not claimed here. For the action density the extension cannot be an
integral: under the hypothesis of Proposition~\ref{prop:limitEsing}, the
functions $F_\delta$ of the proof of
Proposition~\ref{prop:limitEnotempered}(i) are supported in one compact set
and bounded by $\|\phi\|_\infty$, while, since $|z|\le2|z|_\infty$,
$S_2(F_\delta)\ge\int_{\delta\le|z|_\infty\le2\delta}K\ge240\cdot4^{-8}c\,
\delta^{-4}(\log\frac1\delta)^{-p}$ for $2\delta\le\min(1,r_0/2)$; so no
extension of $S_2$ to $\R^8$ is a distribution of order zero, and its values
at coinciding points are fixed only by a renormalisation, which the axioms do
not see. The same law satisfies the hypothesis of
Theorem~\ref{thm:limitEtempered}(i) for $n=2$: if in addition $K(z)\le
C|z|^{-8}$ for $z\ne0$, then $|S_2(f,g)|\le\|f\|_\infty\|g\|_\infty L^4C\int_{
|z|\ge\delta}|z|^{-8}dz=\frac{\pi^2}2CL^4\delta^{-4}\|f\|_\infty\|g\|_\infty$ on
$\mathcal C_2(Q,\delta)$, which is that hypothesis with $q'=p'=4$, while (M)
fails by Proposition~\ref{prop:limitEsing}. At strong coupling
(Corollary~\ref{cor:limitEstrong}) every limit vanishes at separated points,
and its extension is $0$.
\end{remark}

\emph{Asymptotic freedom at short distance.} Renormalised perturbation
theory predicts how the two-point function of $\Phi$ behaves at short
distance, and this behaviour can be posed as a condition on the lattice
states. Let $G_k(z)=\omega_k(\Phi_0\Phi_z)-
c_k^2$ for $z\in\Z^4$, as in the proof of Theorem~\ref{thm:limitErot}(iv),
so that $\omega_k((\Phi_x-c_k)(\Phi_y-c_k))=G_k(y-x)$; let
$\log^+t=\max(\log t,0)$ and, for $\gamma\ge0$ and $\rho>0$,
\[
\ell(\rho)=1+\log^+\frac1\rho,\qquad w_\gamma(\rho)=\rho^{-8}\ell(\rho)^
{-\gamma} .
\]
\begin{enumerate}[label=\textup{(AF)},leftmargin=*]
\item There are $\gamma\ge0$, $0<c_1\le C_1$, $r_0\in(0,1]$ and $k_0$ such
that for all $k\ge k_0$ and $z\in\Z^4$ with $|z|_\infty\ge2r+1$
\[
Z_k^2|G_k(z)|\le C_1w_\gamma(a_k|z|),
\]
and $Z_k^2G_k(z)\ge c_1w_\gamma(a_k|z|)$ if moreover $a_k|z|\le r_0$.
\end{enumerate}
\begin{enumerate}[label=\textup{(AF$_\infty$)},leftmargin=*]
\item There are $\gamma\ge0$ and $C_{\mathrm{AF}}>0$ such that every limit
$S_2$ of $Z_k^2\omega_k(A_k(f)A_k(g))$ on the separated pairs along a
subsequence is $S_2(f,g)=\iint f(x)g(y)K(x-y)\,dx\,dy$ with $K$ locally
integrable on $\R^4\setminus\{0\}$ and
\[
\lim_{\rho\to0}\ \operatorname*{ess\,sup}_{0<|z|\le\rho}\Bigl||z|^8\Bigl(
\log\frac1{|z|}\Bigr)^\gamma K(z)-C_{\mathrm{AF}}\Bigr|=0 .
\]
\end{enumerate}
\begin{enumerate}[label=\textup{(AF$_\beta$)},leftmargin=*]
\item For some $\Lambda>0$, with $L_k=\log(1/(a_k\Lambda))$, the couplings
are $\beta_{W,k}=2N/g_k^2$ with $g_k^{-2}=2b_0L_k+(b_1/b_0)\log L_k+O(1)$.
\end{enumerate}
(AF) is the two-sided form, at every lattice distance from $2r+1$ to
$r_0/a_k$, of the law $|x-y|^{-8}(\log\frac1{|x-y|})^{-\gamma}$, with only
a power bound at physical distances; (AF$_\infty$) is the exact law of the
limit at short distance; (AF$_\beta$) is the two-loop tuning of
Remark~\ref{rem:twoloop}. None of the three is proved here for the Wilson
measure.

\begin{remark}\label{rem:limitEafpert}
\emph{The perturbative values.} Renormalised perturbation theory gives the
following values; they are predictions and no proof below uses them. Let
$F^a_{\mu\nu}$ be the field strength normalised by the action $\frac14\int
F^a_{\mu\nu}F^a_{\mu\nu}$, with generators $\Tr(T^aT^b)=\frac12\delta^{ab}$,
and let $\beta(g)=-b_0g^3+O(g^5)$, $b_0=11N/(48\pi^2)$~\cite{GW73,Pol73}.
The trace of the energy--momentum tensor, $\Theta=(\beta(g)/2g)F^a_{\mu\nu}
F^a_{\mu\nu}$, is finite and invariant under the renormalisation
group~\cite{CDJ77}, so $\ip{\Theta(x)}{\Theta(0)}$, the connected two-point
function, is $|x|^{-8}F(\bar g(|x|))$ with $\bar g(|x|)$ the running coupling
at the scale $1/|x|$, and $F(g)=\frac14b_0^2g^4\,T_0(1+O(g^2))$, where
$T_0|x|^{-8}$ is the connected two-point function of $F^a_{\mu\nu}
F^a_{\mu\nu}$ in the free theory. There, in the Feynman gauge, the
propagator of the gauge field is $\delta^{ab}\delta_{\mu\nu}D(x)$ with
$D(x)=1/(4\pi^2|x|^2)$, and that of the field strength, which is gauge
independent, is $\ip{F^a_{\mu\nu}(x)}{F^b_{\rho\sigma}(0)}=-\delta^{ab}
P_{\mu\nu\rho\sigma}$ with
\[
P_{\mu\nu\rho\sigma}=\delta_{\nu\sigma}D_{\mu\rho}-\delta_{\nu\rho}
D_{\mu\sigma}-\delta_{\mu\sigma}D_{\nu\rho}+\delta_{\mu\rho}D_{\nu\sigma},
\]
$D_{\mu\rho}=\partial_\mu\partial_\rho D=M_{\mu\rho}/(2\pi^2|x|^4)$, where $M=4uu^{\mathsf T}-1$,
$u=x/|x|$. Since $\operatorname{tr}M=0$ and $\operatorname{tr}M^2=12$, each
of the four squared terms of the bracket, summed over $\mu,\nu,\rho,\sigma$,
gives $4\cdot12$, the two cross terms with a trace vanish and the other four
give $-12$ each, so the sum of the squares is $(192-96)(2\pi^2|x|^4)^{-2}=
24\pi^{-4}|x|^{-8}$, and Wick's theorem gives $T_0=2(N^2-1)\cdot24\pi^{-4}=
48(N^2-1)/\pi^4$. With $\bar g(|x|)^{-2}=2b_0\log\frac1{|x|\Lambda}(1+o(1))$
this gives, as $|x|\to0$,
\[
\ip{\Theta(x)}{\Theta(0)}=\frac{3(N^2-1)}{\pi^4}\,|x|^{-8}\Bigl(\log\frac1
{|x|}\Bigr)^{-2}(1+o(1)),
\]
which is (AF$_\infty$) with $\gamma=2$ for every $N$ and with
$C_{\mathrm{AF}}=3(N^2-1)/\pi^4$, a constant free of $b_0$ and $\Lambda$.\footnote{For $\SU(2)$, $C_{\mathrm{AF}}=9/\pi^4\approx0.092$; for
$\SU(3)$, $C_{\mathrm{AF}}=24/\pi^4\approx0.246$.}
For the sum $\Phi$ of $N-\ReTr U_p$ over the $24$ plaquettes with a corner
at $0$, $U_p=\exp(ia_k^2g_kF^a_{\mu\nu}T^a+\cdots)$ gives $N-\ReTr U_p=
\frac14a_k^4g_k^2F^a_{\mu\nu}F^a_{\mu\nu}+\cdots$ (no sum) for $p$ in the
plane $\{\mu,\nu\}$, and each plane carries four of the $24$ plaquettes, so
$\Phi_x=\frac12a_k^4g_k^2F^a_{\mu\nu}F^a_{\mu\nu}+\cdots=-(a_k^4/b_0)
\Theta(1+O(g_k^2))$, up to a constant and fields of higher dimension. Thus
$Z_ka_k^4\to b_0$ makes $Z_kA_k(f)$ tend to $-\Theta(f)$; then (AF) holds
with $\gamma=2$ and $Z_k$ of order $a_k^{-4}$, and $G_k(z)$ at a fixed
lattice distance is of order $g_k^4$, that is of order $\beta_{W,k}^{-2}$
under (AF$_\beta$).
\end{remark}

\begin{theorem}\label{thm:limitEaf}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}} and
\textup{(AF)} for the constants $Z_k$.

\textup{(i)} Let $Q$ be a cube of side $L$ and $\delta\in(0,1]$. For
$k\ge k_0$ with $a_k\le\min(1,\delta/(2r+1))$ and for $(f,g)\in\mathcal
C_2(Q,\delta)$,
\[
Z_k^2\bigl|\omega_k\bigl(A_k(f)A_k(g)\bigr)\bigr|\le100\,C_1(1+L)^4
\delta^{-4}\|f\|_\infty\|g\|_\infty .
\]
So \textup{(M$_{\mathrm s,2}$)} holds; every limit $S_2$ along a
subsequence satisfies
\[
|S_2(f,g)|\le C_1\iint|f(x)||g(y)|w_\gamma(|x-y|)\,dx\,dy
\]
on the separated pairs, and extends uniquely to a continuous linear
functional on $\mathcal S_0(\R^8)$ with $|S_2(F)|\le C|F|_{33}$.

\textup{(ii)} If $f,g\ge0$ form a separated pair and $|x-y|\le r_0$ for
$x\in\operatorname{supp}f$, $y\in\operatorname{supp}g$, then $S_2(f,g)\ge
c_1\iint f(x)g(y)w_\gamma(|x-y|)\,dx\,dy$. In particular no limit $S_2$
vanishes identically, and the moment bound \textup{(M)} of
Sec.~\textup{\ref{ssec:osaxioms}}, posed for the packets $Z_kA_k(f)$, fails
for $n=2$ and $Q=[0,1]^4$.

\textup{(iii)} For every $\varepsilon>0$, $\mathcal N_k(\varepsilon)>0$ for
large $k$ and
\[
0<\liminf_kZ_k^2\mathcal N_k(\varepsilon)\le\limsup_kZ_k^2\mathcal
N_k(\varepsilon)<\infty .
\]

\textup{(iv)} \textup{(SD$_{\mathrm p}$)} holds with $p_0=4$, hence
\textup{(SD)} and \textup{(UV)}, and \textup{(NE)} holds. Every limit
$S_2$ of Corollary~\textup{\ref{cor:limitEtwo}(b)} is not identically zero,
extends to $\mathcal S_0(\R^8)$ as in
Proposition~\textup{\ref{prop:limitEtwotempered}(b)}, and its Hamiltonian
$H^{(1)}$ has a nonempty spectrum in $[m_*,\infty)$.

\textup{(v)} If the transfer matrices $\mathbb T_k$ have spectrum on
$\Omega_k^\perp$ in $[0,e^{-m_{\mathrm{lat}}}]$ for a fixed $m_{\mathrm{lat}}
>0$ and all $k$, then \textup{(AF)} fails for every choice of $Z_k$; this
is the case under the hypotheses of
Corollary~\textup{\ref{cor:limitEstrong}}.
\end{theorem}

\begin{proof}
(i) By Lemma~\ref{lem:limitElattice}(i) and translation invariance,
\[
\omega_k(A_k(f)A_k(g))=\sum_{x,y}a_k^8f(a_kx)g(a_ky)G_k(y-x).
\]
A nonzero
term has $|a_kx-a_ky|_\infty\ge\delta$, so $|y-x|_\infty\ge\delta/a_k\ge
2r+1$, and (AF) with $\ell\ge1$ bounds $Z_k^2|G_k(y-x)|$ by $C_1(a_k|y-x|)
^{-8}\le C_1(a_k|y-x|_\infty)^{-8}$. There are $(2j+1)^4-(2j-1)^4=64j^3+16j
\le80j^3$ points $v\in\Z^4$ with $|v|_\infty=j\ge1$, so with $J=\lceil
\delta/a_k\rceil$
\[
\begin{aligned}
\sum_{|v|_\infty\ge J}a_k^4(a_k|v|_\infty)^{-8}&\le80a_k^{-4}\sum_{j\ge J}
j^{-5}\\
&\le80a_k^{-4}\Bigl(J^{-5}+\frac{J^{-4}}4\Bigr)\le100\,\delta^{-4},
\end{aligned}
\]
while at most $(L/a_k+1)^4$ sites $x$ have $a_kx\in Q$, and $a_k^4(L/a_k+1)
^4\le(1+L)^4$. This gives the bound, and (M$_{\mathrm s,2}$) follows since
$\mathcal C_2(Q,\delta)\subset\mathcal C_2(Q,1)$ for $\delta\ge1$. In the
same sum $Z_k^2|G_k(y-x)|\le C_1w_\gamma(a_k|y-x|)$, and $(x,y)\mapsto|f(x)|
|g(y)|w_\gamma(|x-y|)$ is continuous with compact support in $\R^8$, since
$w_\gamma$ is continuous on $(0,\infty)$; its Riemann sums converge to its
integral, which gives the bound on $S_2$. The extension is
Lemma~\ref{lem:limitEextend} with $n=2$, $C=100C_1$, $q'=p'=4$ and
$w=4+4+24+1=33$.

(ii) For large $k$ every nonzero term of the sum has $|y-x|_\infty\ge2r+1$
and $a_k|y-x|\le r_0$, so the lower bound of (AF) gives $Z_k^2\omega_k(A_k(
f)A_k(g))\ge c_1\sum_{x,y}a_k^8f(a_kx)g(a_ky)w_\gamma(a_k|y-x|)$, and the
Riemann sums converge as in (i). The integral is positive when $f$ and $g$
are not zero. For (M), let $s_0=r_0/2$ and $0<\delta\le r_0/16$; let $f$ be
continuous with values in $[0,1]$, equal to $1$ on $[\frac12-2\delta,
\frac12-\delta]\times[\frac{s_0}4,\frac{3s_0}4]^3$ and supported in
$[\frac12-3\delta,\frac12-\frac\delta2]\times[0,s_0]^3$, and $g$ continuous
with values in $[0,1]$, equal to $1$ on $[\frac12+\delta,\frac12+2\delta]
\times[\frac{s_0}8,\frac{7s_0}8]^3$ and supported in $[\frac12+\frac\delta2,
\frac12+3\delta]\times[0,s_0]^3$. The supports lie in $[0,1]^4$, at distance
$\delta$, and all their points are within $(36\delta^2+3s_0^2)^{1/2}\le r_0$
of each other. The pairs with $x$ in the first box, $x_0+\delta\le y_0\le
x_0+4\delta$ with $y_0\in[\frac12+\delta,\frac12+2\delta]$, and $|y_i-x_i|
\le\delta$ for $i=1,2,3$ have measure $\frac{\delta s_0^3}8\cdot\delta\cdot
8\delta^3=s_0^3\delta^5$, $f(x)g(y)=1$ and $2\delta\le|x-y|\le\sqrt{19}\,
\delta<5\delta$, where $w_\gamma\ge(5\delta)^{-8}\ell(2\delta)^{-\gamma}$.
Hence $S_2(f,g)\ge c_15^{-8}s_0^3\delta^{-3}(1+\log\frac1{2\delta})^{-\gamma}$,
which is unbounded as $\delta\to0$, while $\|f\|_\infty\|g\|_\infty=1$; under
(M) the limit would be bounded by $M_2(Q)$, as in the proof of
Proposition~\ref{prop:limitEsing}.

(iii) Let $Q_0$ be the cube of side $L_0=2(\varepsilon+2+2a_0)$ of the proof
of Proposition~\ref{prop:limitEtwotempered}(a), which contains
$B_{\varepsilon'}$ and $\theta_{0,k}(B_{\varepsilon'})$ for all $k$ and
$\varepsilon'\le\varepsilon$. For $h$ supported in $B_{\varepsilon'}$ with
$\|h\|_\infty\le1$ and $a_k\le\varepsilon'$, $\omega_k(\vartheta(\overline{
A_k(h)})A_k(h))=\omega_k(A_k(\bar h\circ\theta_{0,k})A_k(h))$, and the pair
lies in $\mathcal C_2(Q_0,\varepsilon')$; so by (i)
\[
Z_k^2\mathcal N_k(\varepsilon')\le100\,C_1(1+L_0)^4\max(1,\varepsilon'^{-4})
\]
for large $k$, which with $\varepsilon'=\varepsilon$ is the upper bound.
Suppose that $Z_k^2\mathcal N_k(\varepsilon)\to0$ along a subsequence. By
(M$_{\mathrm s,2}$) and the proof of Theorem~\ref{thm:limitEsep}(i) a further
subsequence has a limit $S_2$ on all separated pairs. Let $g$ be supported in
a cube of side $L$ in $\{x_0\ge\eta\}$, $\eta>0$, and $t\ge4\varepsilon+1$
dyadic. For large $k$, $\bar g\circ\theta_{0,k}$ is supported in $\{x_0\le
-\eta+a_k\}$ and $g(\cdot-te_0)$ in $\{x_0\ge\eta+t\}$, so with $c=2
\varepsilon-\eta+a_k$ and $d=0$ the inequality of
Theorem~\ref{thm:limitEtwo}(i), multiplied by $\mathcal N_k(\varepsilon)$,
whose proof does not use $\mathcal N_k(\varepsilon)>0$, gives
\[
Z_k^2\bigl|\omega_k\bigl(A_k(\bar g\circ\theta_{0,k})A_k(g(\cdot-te_0))
\bigr)\bigr|\le\mathsf K_L^2Z_k^2\mathcal N_k(\varepsilon)\|g\|_\infty^2\to0 .
\]
By the approximation of $\theta_{0,k}$ by $\theta_0$ in the proof of
Theorem~\ref{thm:limitEsep}(iii), $S_2(\bar g\circ\theta_0,g(\cdot-te_0))=0$.
The construction in the proof of Corollary~\ref{cor:limitEtwo}(b), which
uses only (M$_{\mathrm s,2}$), gives a Hilbert space $\mathcal H^{(1)}$ and
a self-adjoint $H^{(1)}\ge0$ with $S_2(\bar g\circ\theta_0,g(\cdot-te_0))=
\|e^{-tH^{(1)}/2}w\|^2$, $w$ the vector of $g$. Since $e^{-tH^{(1)}/2}$ is
injective, $w=0$, that is $S_2(\bar g\circ\theta_0,g)=0$, for every $g$
supported in $\{x_0>0\}$, and by the proof of Corollary~\ref{cor:limitEtwo}(b)
$S_2$ vanishes identically. This contradicts (ii). So $\liminf_kZ_k^2
\mathcal N_k(\varepsilon)>0$, and in particular $\mathcal N_k(\varepsilon)
>0$ for large $k$.

(iv) Let $c_\varepsilon=\frac12\liminf_kZ_k^2\mathcal N_k(\varepsilon)$
and $C_2=100\,C_1(1+L_0)^4$. By (iii), for $\varepsilon'\in(0,\varepsilon]$
and large $k$,
\[
\begin{aligned}
\mathcal N_k(\varepsilon')&\le\frac{C_2\max(1,\varepsilon'^{-4})}
{c_\varepsilon}\,\mathcal N_k(\varepsilon)\\
&\le C_0\Bigl(\frac\varepsilon{\varepsilon'}\Bigr)^4\mathcal N_k(\varepsilon),
\end{aligned}
\]
where $C_0=C_2\max(1,\varepsilon^{-4})/c_\varepsilon$; the second
inequality holds because $\max(1,\varepsilon'^{-4})$ is at most
$\max(1,\varepsilon^{-4})(\varepsilon/\varepsilon')^4$. This is (SD$_{\mathrm p}$) with $p_0=4$; it gives (SD),
and (UV) by Proposition~\ref{prop:limitEsd}(ii). Let $S^\sharp_2$ be a limit
of Corollary~\ref{cor:limitEtwo}(b), formed with $\mathcal N_k(\varepsilon)
^{-1}$ in place of $Z_k^2$. By (i) and (iii) a further subsequence has
$Z_k^2\mathcal N_k(\varepsilon)\to\lambda\in(0,\infty)$ and a limit $S_2$
with the constants $Z_k$, and then $S^\sharp_2=S_2/\lambda$, which is not
identically zero by (ii). By Proposition~\ref{prop:limitEne}(i) this is
(NE), and Corollary~\ref{cor:limitEtwo}(b) and
Proposition~\ref{prop:limitEtwotempered}(b) give the rest.

(v) Under (AF), (iii) and (iv) give $\mathcal N_k(\varepsilon)>0$ for large
$k$ and (SD), which Proposition~\ref{prop:limitEsd}(iii) excludes under a
lattice gap; Corollary~\ref{cor:limitEstrong} provides the gap.
\end{proof}

So the short-distance law, in the two-sided form (AF), gives the two inputs
(SD) and (NE) of Sec.~\ref{ssec:limitE} for $n=2$, with the power rate
(SD$_{\mathrm p}$) that temperedness needs, and it excludes the trivial
limits of the strong-coupling range. It says nothing about $n\ge3$: the
bounds (RN$_m$) with $m\ge2$ of Proposition~\ref{prop:limitEreflect} are
not consequences of it. It also fixes the constants $Z_k$ up to bounded
factors.

\begin{proposition}\label{prop:limitEafscale}
Assume \textup{(AF)} for the constants $Z_k$, and let $z_0\in\Z^4$ with
$|z_0|_\infty\ge2r+1$.

\textup{(i)} For large $k$, $G_k(z_0)>0$ and
\[
c_1|z_0|^{-8}\le Z_k^2a_k^8\,\ell(a_k|z_0|)^\gamma\,G_k(z_0)\le C_1|z_0|^{-8} .
\]

\textup{(ii)} $Z_k\ge c_1^{1/2}|z_0|^{-4}\|\Phi\|_\infty^{-1}a_k^{-4}\ell(a_k
|z_0|)^{-\gamma/2}$ for large $k$; in particular $Z_k\to\infty$.

\textup{(iii)} For large $k$ and every $z\in\Z^4$ with $|z|_\infty\ge2r+1$ and
$a_k|z|\le r_0$,
\[
\frac{c_1}{C_1}\,\frac{w_\gamma(a_k|z|)}{w_\gamma(a_k|z_0|)}\le\frac{G_k(z)}
{G_k(z_0)}\le\frac{C_1}{c_1}\,\frac{w_\gamma(a_k|z|)}{w_\gamma(a_k|z_0|)} .
\]

\textup{(iv)} Under the hypothesis of
Theorem~\textup{\ref{thm:avgtransfer}}, if \textup{(AF)} also holds for
constants $Z'_k$ with an exponent $\gamma'$, then $\gamma'=\gamma$ and
$Z'_k/Z_k$ is bounded above and below by positive constants; both are
comparable to $\mathcal N_k(\varepsilon)^{-1/2}$ for every $\varepsilon>0$.

\textup{(v)} Under \textup{(AF$_\beta$)}, $Z_ka_k^4$ is bounded above and
below by positive constants if and only if $\beta_{W,k}^\gamma G_k(z_0)$ is.
\end{proposition}

\begin{proof}
(i) is (AF) at $z=z_0$, valid for large $k$ because $a_k|z_0|\to0$. (ii)
follows from (i), since $|G_k(z_0)|=|\Cov(\Phi_0,\Phi_{z_0})|\le\Var(\Phi_0)
\le\|\Phi\|_\infty^2$ by the Cauchy--Schwarz inequality and translation
invariance, and $\ell(a_k|z_0|)^\gamma a_k^8\to0$. (iii) is the quotient
of the two bounds of (AF) at $z$ and $z_0$. For (iv), Theorem~\ref{thm:limitEaf}(iii)
applied to $Z_k$ and to $Z'_k$ makes $Z_k^2\mathcal N_k(\varepsilon)$ and
${Z'_k}^2\mathcal N_k(\varepsilon)$ bounded above and below, hence
$Z'_k/Z_k$; and (i) for both gives $\ell(a_k|z_0|)^{\gamma-\gamma'}$ bounded
above and below, which forces $\gamma'=\gamma$ since $\ell(a_k|z_0|)\to
\infty$. For (v), (AF$_\beta$) gives $\beta_{W,k}/\log(1/a_k)\to4Nb_0>0$,
and $\ell(a_k|z_0|)/\log(1/a_k)\to1$, so by (i) $Z_k^2a_k^8$ is bounded
above and below exactly when $\beta_{W,k}^\gamma G_k(z_0)$ is.
\end{proof}

By Remark~\ref{rem:limitEafpert}, perturbation theory predicts $\gamma=2$ and
$G_k(z_0)$ of order $\beta_{W,k}^{-2}$, hence $Z_k$ of order $a_k^{-4}$, and
for the plaquette sum $Z_ka_k^4\to b_0$ in the normalisation of $\Theta$.
Part (iii) is the content of (AF) without reference to $Z_k$: the connected
correlation of $\Phi$ decays from the lattice distance $|z_0|$ to every
distance up to $r_0/a_k$ like the eighth power of the distance, with the
logarithmic correction, within fixed factors. Its lower half is a lower
bound on correlations at physical separations, the kind of input that upper
bounds do not supply (compare Proposition~\ref{prop:upperbounds}).

The two-sided law is consistent with the other properties of
Sec.~\ref{ssec:limitE} and implies neither (W$_{\mathrm s}$) nor the exact
law (AF$_\infty$).

\begin{proposition}\label{prop:limitEafexample}
Let $\gamma\ge0$, $\mu_j=2^{4(j-1)}(1+j)^{-\gamma/2}$ for $j\ge0$, let
$a_k\le1$ and $J_k=\lfloor\log_2(2/a_k)\rfloor$, let $\phi^{(j)}_k$,
$0\le j\le J_k$, be independent copies of the field of
Proposition~\textup{\ref{prop:osobstruction}(a)} with $q_k$ replaced by
$q_{k,j}=e^{-2^{j-1}a_k}$, and put $\phi_k=\sum_{j\le J_k}\mu_j\phi^{(j)}_k$,
$A_k(f)=\sum_xa_k^4f(a_kx)\phi_k(x)$, $r=0$ and $Z_k=1$.

\textup{(a)} The law of $\phi_k$ is invariant under translations and $B_4$
and reflection positive for the reflections in coordinate hyperplanes
through sites and bisecting links, and the spectrum of its transfer matrix
in each coordinate direction on $\Omega_k^\perp$ lies in $[0,e^{-a_k/2}]$
and contains $e^{-a_k/2}$: the gap is $\frac12$ in physical units.

\textup{(b)} \textup{(AF)} holds with this $\gamma$, $r_0=\frac12$,
$c_1=e^{-1}2^{-16-\gamma}$ and $C_1=\max(2^\gamma(A_\gamma+B),B')$, where
$A_\gamma=\sum_{i\ge0}2^{-8i}(1+i)^\gamma$, $B=\sum_{i\ge1}2^{8i}e^{-2^{i-1}}$
and $B'=\sum_{j\ge0}\sup_{t\ge2^j}t^8e^{-t}$.

\textup{(c)} The moments converge along the whole sequence to the Gaussian
family with $S_2(f,g)=\iint f(x)g(y)K(x-y)\,dx\,dy$, $K(v)=h(\|v\|_1)$,
$h(u)=\sum_{j\ge0}\mu_j^2e^{-2^{j-1}u}$. \textup{(G$_{\mathrm s}$)} holds with
$\beta=\frac12$ and $p=q=2$, and \textup{(U$_{\mathrm s}$)} holds; the
conclusions of Theorem~\textup{\ref{thm:limitEaf}}(i)--(iv) hold with
$m_*=\frac12$. The group $G_S$ is $B_4$, so \textup{(W$_{\mathrm s}$)}
fails, and \textup{(AF$_\infty$)} fails.
\end{proposition}

\begin{proof}
(a) As in the proof of Proposition~\ref{prop:limitEheavy}(a), with $J_k+1$
independent fields in place of two: the tuple is a reversible Markov chain
in each coordinate direction with transfer operator $\bigotimes_jP_j$, of
spectrum $\{\prod_jq_{k,j}^{N_j}\}$ with $1$ simple, the functions of
$\phi_k$ at positive times are functions of the tuple there, and the vector
of $\phi_k(x)$ at positive time has a nonzero component of eigenvalue
$q_{k,0}=e^{-a_k/2}$, the largest $q_{k,j}$.

(b) The covariance is $G_k(z)=\sum_{j\le J_k}\mu_j^2e^{-2^{j-1}u}$ with
$u=a_k\|z\|_1$; for $z\ne0$ let $\rho=a_k|z|$, so that $\rho\le u\le2\rho$
and $u\ge a_k$. If $u\le2$, let $j_*=\lfloor\log_2(2/u)\rfloor\ge0$, so that
$\frac12<2^{j_*-1}u\le1$. The terms with $j=j_*-i$, $i\ge0$, are at most
$\mu_{j_*}^22^{-8i}(1+i)^\gamma$, because $(1+j_*)/(1+j)\le1+i$; those with
$j=j_*+i$, $i\ge1$, at most $\mu_{j_*}^22^{8i}e^{-2^{i-1}}$, because
$2^{j-1}u>2^{i-1}$. So $G_k(z)\le(A_\gamma+B)(2^{j_*-1})^8(1+j_*)^{-\gamma}
\le(A_\gamma+B)\rho^{-8}(1+j_*)^{-\gamma}$. Here $1+j_*\ge\max(1,\log_2(2/u))
\ge\max(1,\log_2(1/\rho))$, which is at least $\frac12\ell(\rho)$, so
$G_k(z)\le2^\gamma(A_\gamma+B)w_\gamma(\rho)$. If $u>2$, then $\rho>1$,
$2^{j-1}u\ge2^j$ and $\mu_j^2\le2^{8(j-1)}$, so $G_k(z)\le u^{-8}\sum_j
(2^{j-1}u)^8e^{-2^{j-1}u}\le B'u^{-8}\le B'w_\gamma(\rho)$. For the lower
bound let $\rho\le\frac12$, so $u\le1$; then $j_*\le J_k$ because $u\ge a_k$,
and the term $j_*$ alone is at least $(2u)^{-8}(1+j_*)^{-\gamma}e^{-1}$.
Since $(2u)^{-8}\ge(4\rho)^{-8}$ and $1+j_*\le1+\log_2(2/\rho)=2+\log(1/\rho)/
\log2\le2\ell(\rho)$, because $1/\log2<1.5$, this is at least $e^{-1}
2^{-16-\gamma}w_\gamma(\rho)$. The finiteness of $A_\gamma$, $B$, $B'$
follows from the ratio test, since $t^8e^{-t}$ decreases for $t\ge8$.

(c) $\omega_k(A_k(f)A_k(g))=\sum_{x,y}a_k^8f(a_kx)g(a_ky)h_k(a_k\|y-x\|_1)$
with $h_k$ the partial sum of $h$ up to $J_k$. On a separated pair at
distance $\delta$ only $u\ge\delta$ occurs, where $0\le h-h_k\le\sum_{j>J_k}
\mu_j^2e^{-2^{j-1}\delta}\to0$, and $h$ is continuous on $(0,\infty)$; so
the Riemann sums converge to $\iint f(x)g(y)K(x-y)\,dx\,dy$. The fields are
centred Gaussian, so the moments of separated tuples are sums over the
$(n-1)!!$ pairings of products of these two-point functions, and they
converge as well; this gives (U$_{\mathrm s}$). Theorem~\ref{thm:limitEaf}(i)
and $(n-1)!!\le(n!)^{1/2}$ bound the moments of tuples in $\mathcal
C_n(Q,\delta)$, $\delta\le1$, by $(100C_1)^{n/2}(n!)^{1/2}(1+L)^{2n}
\delta^{-2n}\prod_j\|f_j\|_\infty$ for large $k$, which is
(G$_{\mathrm s}$). The proofs of Theorem~\ref{thm:limitEaf}(i)--(iv) use
the states only through their invariance, reflection positivity and gap, as
in Remark~\ref{rem:limitEscope}. $K$ is continuous on $\R^4\setminus\{0\}$ and
$h$ is strictly decreasing, so by Proposition~\ref{prop:limitEaniso}(i) an
$R\in\mathrm O(4)$ lies in $G_S$ only if $\|Rv\|_1=\|v\|_1$ for all $v$; then
$R$ permutes the vertices $\pm e_\mu$ of the unit ball of $\|\cdot\|_1$, and
$R\in B_4$. Finally, choose $i_1$ with $((1+i)/(2+i))^\gamma\ge\frac12$ for
$i\ge i_1$. Since $\mu_{i+1}^2=2^8((1+i)/(2+i))^\gamma\mu_i^2$,
\[
h(\rho)\ge\sum_{i\ge i_1}\mu_{i+1}^2e^{-2^i\rho}\ge2^7\Bigl(h(2\rho)-
\sum_{i<i_1}\mu_i^2\Bigr),
\]
and $h(2\rho)\to\infty$ as $\rho\to0$, so $\liminf_{\rho\to0}h(\rho)/
h(2\rho)\ge2^7$. With $v=\rho e_0$ and $v'=\frac\rho2(1,1,1,1)$, $|v|=|v'|=
\rho$, $\|v\|_1=\rho$ and $\|v'\|_1=2\rho$, while (AF$_\infty$), $K$ being
continuous, would give $K(v)/K(v')\to1$.
\end{proof}

The example is not a lattice gauge theory. With (AF$_\infty$) in place of
(AF), the leading term at short distance is rotation invariant: if $K$ is
as in (AF$_\infty$) and square integrable on compact subsets of $\R^4
\setminus\{0\}$, the components $K_{2j}(\rho,\cdot)$, $j\ge1$, of
Proposition~\ref{prop:limitEaniso}(ii) satisfy $\rho^8(\log\frac1\rho)
^\gamma\|K_{2j}(\rho,\cdot)\|_{L^2(S^3)}\to0$ as $\rho\to0$ along almost every
$\rho$, because the projection onto $\mathcal Y_{2j}$, $j\ge1$, has norm one
and annihilates the constant $C_{\mathrm{AF}}$. This is not
(W$_{\mathrm s}$), which asks that these components vanish.

\begin{remark}\label{rem:limitEafstatus}
\emph{Status of (AF).} No part of (AF), (AF$_\infty$) or (AF$_\beta$) is
proved for the Wilson measure, in any regime of couplings that tends to the
continuum, and (AF) fails in the strong-coupling range
(Theorem~\ref{thm:limitEaf}(v)). Ba{\l}aban's renormalisation
group~\cite{Bal84a,Bal85a,Bal87,Bal88,Bal89b} constructs effective actions in
a small-field approximation with a coupling constant renormalisation by
recursive renormalisation-group equations~\cite{Bal87}, and proves the
ultraviolet stability of four-dimensional pure lattice gauge theories, that
is, bounds on the partition function in a box of fixed physical size uniform
in the spacing~\cite{Bal89b}; these bounds concern the partition function,
not the two-point function of a local field, and the box is fixed.
Magnen, Rivasseau and S\'en\'eor~\cite{MRS93} give the basis for a
construction of the Schwinger functions of the $\SU(2)$ gauge field with a
fixed infrared cut-off and no ultraviolet cut-off, in a regularised axial
gauge; these are correlations of the gauge field in a gauge, with an
infrared cut-off, not of a gauge-invariant composite field such as $\Phi$,
and they are not states of the Wilson measure along a lattice tuning. An
asymptotically free ultraviolet limit has been constructed by convergent
expansions in the running coupling for the two-dimensional Gross--Neveu
model~\cite{GK85}, not for a gauge theory in four dimensions. What is
missing is exactly the following inequality, for $\Phi$ the plaquette sum,
the torus limits $\omega_k$ along the tuning (AF$_\beta$), $\gamma=2$ and
some $Z_k>0$, $0<c_1\le C_1$, $r_0>0$: for large $k$ and all $z\in\Z^4$
with $|z|_\infty\ge2r+1$, where $G_k(z)=\omega_k(\Phi_0\Phi_z)-\omega_k(
\Phi_0)^2$,
\[
Z_k^2|G_k(z)|\le C_1w_2(a_k|z|),
\]
and $Z_k^2G_k(z)\ge c_1w_2(a_k|z|)$ if moreover $a_k|z|\le r_0$;
equivalently, by Proposition~\ref{prop:limitEafscale}(iii), the
$Z_k$-free two-sided comparison of $G_k(z)$ with $G_k(z_0)\,w_2(a_k|z|)/
w_2(a_k|z_0|)$ for $2r+1\le|z|_\infty$, $a_k|z|\le r_0$, together with the
upper bound for $a_k|z|>r_0$ with $Z_k^2=w_2(a_k|z_0|)/G_k(z_0)$. It is open, both halves, already in a box of
fixed physical size. Given it, Theorem~\ref{thm:limitEaf} supplies (SD$_{\mathrm
p}$) and (NE) for $n=2$; (RN$_m$) for $m\ge2$, (W$_{\mathrm s}$),
(U$_{\mathrm s}$) and the averaged condition along the tuning stay open.
\end{remark}

\emph{Products and the two-point properties.} After
Proposition~\ref{prop:limitEreflect} the separated moments of order
$n\ge3$ rest on (RN$_m$), $m\ge2$, and the rate (G$_{\mathrm s}$) on a rate
in these bounds. Functions of two independent copies of the field of
Proposition~\ref{prop:osobstruction}(a) show what the two-point properties do
not give. Write $\gamma_2$ for the standard Gaussian measure on $\R^2$,
$\|\cdot\|_p$ for the norm of $L^p(\gamma_2)$, and $T_M(u)=\max(-M,\min(M,u))$
for $M>0$.

\begin{lemma}\label{lem:limitEtrunc}
Let $m>0$, $q_k=e^{-ma_k}$, let $\phi^{(1)}_k,\phi^{(2)}_k$ be independent
copies of the field of Proposition~\textup{\ref{prop:osobstruction}(a)},
$\xi_x=(\phi^{(1)}_k(x),\phi^{(2)}_k(x))$, let $U\colon\R^2\to\R$ be
continuous, in $L^p(\gamma_2)$ for every $p<\infty$, with $\int
U\,d\gamma_2=0$, and put $\Phi_x=U(\xi_x)$ and $A_k(f)=\sum_xa_k^4f(a_kx)
\Phi_x$, with $r=0$.

\textup{(i)} The law of $\Phi$ is invariant under translations and $B_4$ and
reflection positive for the reflections in coordinate hyperplanes through
sites and bisecting links, and in each coordinate direction the spectrum of
its transfer matrix on $\Omega_k^\perp$ lies in $[0,q_k]$. It contains $q_k$
if $\int U(u)u_i\,d\gamma_2(u)\ne0$ for $i=1$ or $i=2$.

\textup{(ii)} Let $U_M=T_M\circ U-\int T_M\circ U\,d\gamma_2$, so that
$|U_M|\le2M$. For $n\ge1$ and random vectors $\zeta_1,\dots,\zeta_n$ in
$\R^2$, each of law $\gamma_2$,
\begin{gather*}
\Bigl|\E\prod_iU(\zeta_i)\Bigr|\le\|U\|_n^n,\\
\Bigl|\E\prod_iU_M(\zeta_i)-\E\prod_iU(\zeta_i)\Bigr|\le e_n(M),
\end{gather*}
with $e_n(M)=2n(2\|U\|_n)^{n-1}\|U\mathbf 1_{\{|U|>M\}}\|_n\to0$ as
$M\to\infty$. Hence, if $f_j$ is supported in a cube of side $L_j$, the
moments $\omega_k(\prod_jA_k(f_j))$ formed with $U_M$ and with $U$ differ by
at most $e_n(M)\prod_j(L_j+a_k)^4\|f_j\|_\infty$.
\end{lemma}

\begin{proof}
(i) As in the proof of Proposition~\ref{prop:limitEheavy}(a), the pair
$(\phi^{(1)}_k,\phi^{(2)}_k)$ is invariant, reflection positive, and in
each coordinate direction a reversible Markov chain with transfer operator
$P\otimes P$, of spectrum $\{q_k^{N+N'}\}$ with $1$ simple; the functions of
$\Phi$ at positive times are functions of the pair there, so $\Phi$ has the
stated invariance and positivity, and its transfer matrix is the restriction
of $P\otimes P$ to an invariant subspace. For a site $x$ at time $s\ge1$,
$g_{\Phi_x}$ is $(P\otimes P)^s$ applied to $U(\xi_x)$, viewed as a function
of the field at one time, and $P\otimes P$ acts as $q_k$ on the linear
functions of that field. By Gaussian integration by parts the orthogonal
projection of $U(\xi_x)$ on these linear functions has inner product
$\int U(u)u_i\,d\gamma_2(u)$ with $\phi^{(i)}_k(x)$, so it is not zero, and
$g_{\Phi_x}$ has a nonzero component of eigenvalue $q_k$.

(ii) The first bound is H\"older's inequality with $n$ exponents $n$. Since
$|T_Mu|\le|u|$, $|T_Mu-u|\le|u|\mathbf 1_{\{|u|>M\}}$ and $\int
U\,d\gamma_2=0$,
\[
\|U_M\|_n\le2\|U\|_n,\qquad\|U_M-U\|_n\le2\|U\mathbf 1_{\{|U|>M\}}\|_n .
\]
The difference of the two products is the sum over $j$ of the products
$\prod_{i<j}U_M(\zeta_i)\,(U_M-U)(\zeta_j)\prod_{i>j}U(\zeta_i)$, and
H\"older's inequality for each of them gives the second bound. By dominated
convergence $e_n(M)\to0$, as $|U|^n$ is integrable. The moments
are $\sum_{x_1,\dots,x_n}a_k^{4n}\prod_jf_j(a_kx_j)\E\prod_jU(\xi_{x_j})$,
each $\xi_{x_j}$ has law $\gamma_2$, and $\sum_xa_k^4|f_j(a_kx)|\le(L_j+
a_k)^4\|f_j\|_\infty$.
\end{proof}

The moments of exponentials are explicit. For a centred Gaussian vector
$(X_1,\dots,X_n)$ with unit variances and covariances $\rho_{ii'}$, $t>0$, and
$u_{ii'}=e^{t^2\rho_{ii'}}-1$,
\begin{equation}\label{eq:limitEcover}
\E\prod_{i=1}^n\bigl(e^{tX_i-t^2/2}-1\bigr)=\sum_G\prod_{\{i,i'\}\in G}
u_{ii'} ,
\end{equation}
the sum over the sets $G$ of pairs whose union is $\{1,\dots,n\}$. Indeed
$\E\prod_{i\in S}e^{tX_i-t^2/2}=\prod_{\{i,i'\}\subset S}(1+u_{ii'})$ for
$S\subset\{1,\dots,n\}$; expanding the product of the factors
$e^{tX_i-t^2/2}-1$ and these products, the coefficient of
$\prod_{\{i,i'\}\in G}u_{ii'}$ is the sum of $(-1)^{n-|S|}$ over the $S$
that contain every pair of $G$, which is $1$ if $G$ covers $\{1,\dots,n\}$
and $0$ otherwise. When all $\rho_{ii'}\ge0$, every term is nonnegative and
nondecreasing in each $\rho_{ii'}$.

\begin{proposition}\label{prop:limitEthree}
In the setting of Lemma~\textup{\ref{lem:limitEtrunc}} let $t_k>0$ with
$t_k\to\infty$, $\lambda_k=e^{-t_k^2/2}$ and
\[
U_k(u)=u_1+\lambda_k\bigl(e^{t_ku_2-t_k^2/2}-1\bigr),
\]
let $\varepsilon>0$, form $\mathcal N_k(\varepsilon)$ with $\Phi_x=U_k(\xi_x)$,
and put $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$ and $\ell_0=(\frac38)^8
e^{-m(2\varepsilon+6)}$.

\textup{(a)} The spectrum of the transfer matrix on $\Omega_k^\perp$ lies in
$[0,q_k]$ and contains $q_k$: the gap is $m$ in physical units. For large
$k$, $\ell_0\le\mathcal N_k(\varepsilon)\le2(1+2a_0)^8$. \textup{(SD$_{\mathrm
p}$)} holds with $p_0=0$; hence \textup{(SD)}, \textup{(UV)},
\textup{(RN$_1$)} and \textup{(M$_{\mathrm s,2}$)} hold. \textup{(NE)} holds,
and every limit $S_2$ of Corollary~\textup{\ref{cor:limitEtwo}(b)} is
$S_2(f,g)=z\iint f(x)g(y)e^{-m\|x-y\|_1}dx\,dy$ with $z\in[\frac12(1+2a_0)^{-8},
\ell_0^{-1}]$.

\textup{(b)} Let $n\ge3$, $\eta=1/(4m(3n+5))$, $c_j=3j\eta e_1$, and let
$f_1,\dots,f_n$ be continuous with values in $[0,1]$, $f_j$ equal to $1$ on
$c_j+[-\frac\eta2,\frac\eta2]^4$ and supported in $c_j+[-\eta,\eta]^4$.
Then $(f_j)\in\mathcal C_n(Q,\eta)$ for a cube $Q$ of side $3n\eta$, and for
large $k$
\[
Z_k^n\,\omega_k\Bigl(\prod_{j=1}^nA_k(f_j)\Bigr)\ge\frac{(\eta/2)^{4n}
e^{nt_k^2/4}}{2^{n(n-1)/2}(2(1+2a_0)^8)^{n/2}}\to\infty .
\]
So \textup{(M$_{\mathrm s,n}$)} fails for every $n\ge3$.

\textup{(c)} Let $j\ge2$, $\eta'=1/(4m(3j+10))$, and let $f_1,\dots,f_j$ be
as in \textup{(b)}, with $\eta'$ in place of $\eta$ and centres
$2\eta'e_0+3i\eta'e_1$, $i=1,\dots,j$. They are supported in
$\{x_0\ge\eta'\}$, $(f_i)\in\mathcal C_j(Q',\eta')$ for a cube $Q'$ of side
$3j\eta'$, and for large $k$, with $P_k=\prod_iA_k(f_i)$,
\[
Z_k^{2j}\,\omega_k\bigl(\vartheta(\bar P_k)P_k\bigr)\ge\frac{(\eta'/2)^{8j}
e^{jt_k^2/2}}{2^{j(2j-1)}(2(1+2a_0)^8)^j}\to\infty .
\]
So \textup{(RN$_j$)} fails for every $j\ge2$.

\textup{(d)} There are $M_k\to\infty$ such that \textup{(a)--(c)} hold for
the fields $\Phi_x=U_{k,M_k}(\xi_x)/(2M_k)$, with $U_{k,M}$ formed from $U_k$
as in Lemma~\textup{\ref{lem:limitEtrunc}(ii)}, which take values in
$[-1,1]$, with $\frac12\ell_0$ and $4(1+2a_0)^8$ in place of $\ell_0$ and
$2(1+2a_0)^8$ and the right sides of \textup{(b)}, \textup{(c)} halved. For
these fields $Z_k\to\infty$.
\end{proposition}

\begin{proof}
(a) The spectrum is given by Lemma~\ref{lem:limitEtrunc}(i), since
$\int U_ku_1\,d\gamma_2=1$. Let $\rho(z)=\prod_\mu q_k^{|z_\mu|}=e^{-ma_k\|z\|_1}$ be the
covariance of $\phi^{(i)}_k$ and $E_x=e^{t_k\phi^{(2)}_k(x)-t_k^2/2}$. By
independence and centring, for $h$ supported in $B_{\varepsilon'}$ with
$\|h\|_\infty\le1$ and $(r+1)a_k\le\varepsilon'$,
\[
\omega_k\bigl(\vartheta(\overline{A_k(h)})A_k(h)\bigr)=\sum_{x,y}a_k^8
\overline{h(a_kx)}h(a_ky)\bigl(\rho+\lambda_k^2(e^{t_k^2\rho}-1)\bigr),
\]
with $\rho=\rho(y-\vartheta x)$, since $\E[(E_x-1)(E_y-1)]=e^{t_k^2\rho(x-y)}-1$
by \eqref{eq:limitEcover}. For $a_kx_0,a_ky_0\ge\varepsilon'$ the time
component of $y-\vartheta x$ is at least $2\varepsilon'/a_k-1$, so
$\rho\le e^{-m(2\varepsilon'-a_k)}$, and $\lambda_k^2e^{t_k^2\rho}\le
e^{-t_k^2(1-e^{-m(2\varepsilon'-a_k)})}\to0$. As $\sum_xa_k^4|h(a_kx)|\le
(1+2a_0)^4$ and $\rho\le1$, $\mathcal N_k(\varepsilon')\le2(1+2a_0)^8$ for
large $k$. For the function $h_*\ge0$ of the proof of
Proposition~\ref{prop:limitEheavy}(b), formed for $\varepsilon$ with
$\tau=\frac14$, both parts are nonnegative, and that proof gives
$\sum_{x,y}a_k^8h_*(a_kx)h_*(a_ky)\rho(y-\vartheta x)\ge\ell_0$; so
$\mathcal N_k(\varepsilon)\ge\ell_0$, and the ratio in (NE) with $g_0=h_*$
is at least $\ell_0/(2(1+2a_0)^8)$. Hence $\mathcal N_k(\varepsilon')\le C_0\mathcal
N_k(\varepsilon)$ with $C_0=2(1+2a_0)^8/\ell_0$ for every $\varepsilon'\in
(0,\varepsilon]$ and large $k$, which is (SD$_{\mathrm p}$) with $p_0=0$.
(UV) follows by Proposition~\ref{prop:limitEsd}(ii), (RN$_1$) by
Proposition~\ref{prop:limitEreflect}(iii) and (M$_{\mathrm s,2}$) by
Corollary~\ref{cor:limitEtwo}(a), whose proofs use the state only through
the properties of Lemma~\ref{lem:limitEtrunc}(i). For $(f,g)\in\mathcal
C_2(Q,\delta)$, $Q$ of side $L$, the sites carrying $f$ and $g$ have
$\|a_k(x-y)\|_1\ge\delta$, so the part of $Z_k^2\omega_k(A_k(f)A_k(g))$ with
$\lambda_k^2$ is at most $Z_k^2(L+1)^8e^{-t_k^2(1-e^{-m\delta})}\|f\|_\infty
\|g\|_\infty\to0$, and the other part is $Z_k^2$ times a Riemann sum of the
continuous function $f(x)g(y)e^{-m\|x-y\|_1}$; along a subsequence with
$Z_k^2\to z$ the limit is the stated one.

(b) Distinct $c_j$ differ by $3\eta$ along $e_1$, so the supports are at
$\ell^\infty$ distance at least $\eta$; they lie in
$[2\eta,(3n+1)\eta]\times[-\eta,\eta]^3$, of $\ell^1$ diameter at most
$(3n-1)\eta+6\eta=1/(4m)$. Expanding $\prod_jU_k(\xi_{x_j})$ over the sets
$I$ of indices that take the first summand, independence gives
\[
\E\prod_jU_k(\xi_{x_j})=\sum_I\E\Bigl[\prod_{j\in I}\phi^{(1)}_k(x_j)\Bigr]
\lambda_k^{n-|I|}\E\Bigl[\prod_{j\notin I}(E_{x_j}-1)\Bigr] .
\]
The first factor is a sum of products of the covariances $\rho>0$ by
Wick's formula, and the second is nonnegative by \eqref{eq:limitEcover};
the term $I=\emptyset$ and the term $G$ of all pairs in
\eqref{eq:limitEcover} give
\[
\E\prod_jU_k(\xi_{x_j})\ge\lambda_k^n\prod_{i<i'}\bigl(e^{t_k^2
\rho(x_i-x_{i'})}-1\bigr).
\]
For sites in the supports $\rho\ge e^{-1/4}\ge\frac34$; for
$\frac34t_k^2\ge\log2$, each factor is at least $\frac12e^{t_k^2\rho}$, and
the right side is at least $2^{-n(n-1)/2}\exp(t_k^2n(\frac38(n-1)-\frac12))
\ge2^{-n(n-1)/2}e^{nt_k^2/4}$, since $n\ge3$. All terms of the moment are
nonnegative; keeping the sites with $a_kx_j\in c_j+[-\frac\eta2,\frac\eta2]^4$,
at least $(\eta/(2a_k))^4$ for each $j$ when $a_k\le\eta/2$, and using
$Z_k^2\ge\frac12(1+2a_0)^{-8}$ from (a) gives the bound.

(c) The supports lie in $[\eta',3\eta']\times[2\eta',(3j+1)\eta']\times
[-\eta',\eta']^2$, at $\ell^\infty$ distance at least $\eta'$ from each other.
By Lemma~\ref{lem:limitElattice}(i), $\vartheta(\bar P_k)=\prod_iA_k(f_i\circ
\theta_{0,k})$, and the $2j$ functions $f_i\circ\theta_{0,k}$, $f_i$ are
nonnegative with supports in $\{x_0\le-\eta'+a_k\}$ and $\{x_0\ge\eta'\}$,
whose union has $\ell^1$ diameter at most $(6\eta'+a_k)+(3j-1)\eta'+4\eta'
\le(3j+10)\eta'=1/(4m)$ for $a_k\le\eta'$. The proof of (b) with $n=2j$
applies, the map $x\mapsto\vartheta x$ being a bijection of $\Z^4$.

(d) Choose $M_k\ge k$ with $e_n(M_k)\le1/k$ for $n\le k$, $e_n$ formed with
$U_k$, and $\|U_{k,M_k}-U_k\|_2\le\frac12$. Then $\int U_{k,M_k}(u)u_1\,
d\gamma_2\ge\frac12$, and Lemma~\ref{lem:limitEtrunc} gives the spectrum and
shows that, for each fixed $n$ and fixed supports, the moments and the
reflected norms formed with $U_{k,M_k}$ differ from those of $U_k$ by
$O(1/k)$, uniformly in the functions of norm at most $1$ with supports in
the given cubes; in particular $\mathcal N_k(\varepsilon')$ changes by at
most $(1+2a_0)^8/k$. The field $U_{k,M_k}(\xi_x)/(2M_k)$ has packets
$A_k/(2M_k)$, reflected norms $\mathcal N_k/(4M_k^2)$ and $Z_k$ multiplied
by $2M_k$, so the moments of $Z_kA_k(f_j)$ are those formed with
$U_{k,M_k}$ and its own $\mathcal N_k(\varepsilon)$, and the claims follow
from (a)--(c).
\end{proof}

The fields of Proposition~\ref{prop:limitEthree} have every property that
this subsection uses at separated points, the gap included, and (SD),
(SD$_{\mathrm p}$), (UV), (NE) and nontrivial two-point limits. The
exponential part has variance $\lambda_k^2(e^{t_k^2}-1)=1-e^{-t_k^2}$ at
each site, correlations that vanish at every fixed distance, and moments of
every order $n\ge3$ that grow like $e^{nt_k^2/4}$ at points closer than
$1/(4m)$; it does not enter the two-point functions. So (RN$_m$), $m\ge2$,
does not follow from the invariance, the reflection positivity in the
coordinate hyperplanes, the transfer-matrix gap and the two-point
properties; any argument that uses the state only through these, such as a
chessboard or multiple-reflection estimate or a bound by powers of the
transfer matrix, gives neither (RN$_2$) nor (M$_{\mathrm s,3}$). The
choice of $Z_k$ does not matter: the unnormalised separated two-point moments
are bounded in $k$, so every normalisation for which some separated
two-point limit is nonzero has $\liminf_kZ_k>0$, and for it the moments in
(b) and (c) still tend to infinity; this applies to $Z_k=C_k(\sigma_0)^{-1/2}$
of Proposition~\ref{prop:limitEnorm}(ii) for $f_0\ge0$, $f_0\ne0$. Part (d)
takes into account that $\Phi$ is bounded for the Wilson measure: for
bounded fields (M$_{\mathrm s}$) is automatic when $Z_k$ is bounded, and in
(d) $Z_k\to\infty$.

The rate (G$_{\mathrm s}$) is a rate in (RN). Consider
\begin{enumerate}[label=\textup{(RN$_{\mathrm p}$)},leftmargin=*]
\item there are $K_1,\beta_1,p_1,q_1\ge0$ such that for every $m\ge1$, every
cube $Q$ of side $L$ and every $\delta\in(0,1]$ there is $k_0$ with
\[
Z_k^{2m}\omega_k\bigl(\vartheta(\bar P_k)P_k\bigr)\le K_1^m(m!)^{\beta_1}
(1+L)^{q_1m}\delta^{-p_1m}\prod_{j=1}^m\|f_j\|_\infty^2
\]
for $P_k=\prod_{j=1}^mA_k(f_j)$, all $k\ge k_0$ and all $(f_1,\dots,f_m)\in
\mathcal C_m(Q,\delta)$ with supports in $\{x_0\ge\delta\}$.
\end{enumerate}

\begin{proposition}\label{prop:limitErate}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}.

\textup{(i)} \textup{(G$_{\mathrm s}$)} implies \textup{(RN$_{\mathrm p}$)}
with $K_1=4^\beta7^{2q}K^2$, $\beta_1=2\beta$, $q_1=2q$, $p_1=2p$.

\textup{(ii)} \textup{(RN$_{\mathrm p}$)} implies \textup{(G$_{\mathrm s}$)}
with $K=2^8e^4\,5^{q_1/2}(16e^2)^{p_1/2}K_1^{1/2}$,
$\beta=4+\frac12(\beta_1+p_1)$, $q=4+\frac12q_1$, $p=4+\frac12p_1$.

\textup{(iii)} With $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$ as in
Theorem~\textup{\ref{thm:limitEtwo}}, the case $m=1$ of the bound in
\textup{(RN$_{\mathrm p}$)}, with its own constants, holds if and only if
\textup{(SD$_{\mathrm p}$)} holds. So under \textup{(SD$_{\mathrm p}$)},
\textup{(G$_{\mathrm s}$)} holds if and only if the cases $m\ge2$ hold with
constants of the form in \textup{(RN$_{\mathrm p}$)}.
\end{proposition}

\begin{proof}
(i) Let $(f_j)\in\mathcal C_m(Q,\delta)$ have supports in $\{x_0\ge\delta\}$,
$Q=\prod_\nu[q_\nu,q_\nu+L]$, let $s\ge\delta$ be the least time in the
supports, $n_0=\lfloor(s-\delta)/a_k\rfloor$, $v_\nu=\lfloor q_\nu/a_k\rfloor$
for $\nu\ne0$, $v_\perp=(0,v_1,v_2,v_3)$, and $f'_j=f_j(\cdot+a_k(n_0e_0+
v_\perp))$, supported in $[\delta,L+2]\times[0,L+1]^3$ for $a_k\le1$. With
$P'_k=\prod_jA_k(f'_j)$, $P_k=\tau_{n_0e_0}\tau_{v_\perp}P'_k$ by
Lemma~\ref{lem:limitElattice}(i), and, as in the proof of
Lemma~\ref{lem:limitEbox}, $\omega_k(\vartheta(\bar P_k)P_k)=\|\mathbb
T_k^{n_0}\Psi_{\tau_{v_\perp}P'_k}\|^2\le\omega_k(\vartheta(\bar P'_k)
P'_k)$. The last is the moment of the $2m$ functions $\bar f'_j\circ
\theta_{0,k}$, $f'_j$, which lie in $Q''=[-L-3,L+3]^4$ and are pairwise at
$\ell^\infty$ distance at least $\delta$ for $a_k\le\delta$, the reflected
ones being supported in $\{x_0\le-\delta+a_k\}$. (G$_{\mathrm s}$) with
$n=2m$ and $Q''$, of side $2L+6$, gives the bound with $((2m)!)^\beta\le
4^{\beta m}(m!)^{2\beta}$ and $7+2L\le7(1+L)$.

(ii) The moments of order one vanish. For $n\ge2$, part (ii) of
Proposition~\ref{prop:limitEreflect} gives (M$_{\mathrm s,n}$) with
$M_n(Q,\delta)=\mathsf K_{2nL/\delta}^n\max_i(R_iR_{n-i})^{1/2}$, $R_i$ taken
at $Q^*$, of side $2L+4$, and $\delta_n=\delta/(16(n+1))\le1$. By
(RN$_{\mathrm p}$) and $i!(n-i)!\le n!$,
\begin{multline*}
(R_iR_{n-i})^{1/2}\le K_1^{n/2}(n!)^{\beta_1/2}\bigl(5(1+L)\bigr)^{q_1n/2}\\
\times\bigl(16(n+1)\bigr)^{p_1n/2}\delta^{-p_1n/2} .
\end{multline*}
From $e^n\ge n^n/n!$, $(n+1)^n\le e\,n^n\le e^{n+1}n!\le e^{2n}n!$. For
$\delta\le1$, $4nL/\delta+3\le4n(1+L)/\delta$, so $\mathsf K_{2nL/\delta}^n
\le4^{4n}n^{4n}(1+L)^{4n}\delta^{-4n}\le4^{4n}e^{4n}(n!)^4(1+L)^{4n}
\delta^{-4n}$. Multiplying gives the constants stated.

(iii) If (SD$_{\mathrm p}$) holds, Lemma~\ref{lem:limitEbox} gives, for $f$
supported in a cube of side $L$ in $\{x_0\ge\delta\}$ and large $k$,
\[
Z_k^2\omega_k\bigl(\vartheta(\overline{A_k(f)})A_k(f)\bigr)\le\mathsf K_L^2
\|f\|_\infty^2\frac{\mathcal N_k(\delta)}{\mathcal N_k(\varepsilon)} ,
\]
with $\mathsf K_L^2\le3^8(1+L)^8$. The ratio is at most $C_0\max(1,\varepsilon)^{p_0}
\delta^{-p_0}$ for $\delta\le\varepsilon$ and at most $\mathsf K^2$ for
$\delta>\varepsilon$, by Proposition~\ref{prop:limitEsd}(i). Conversely, if
the case $m=1$ holds, let $\varepsilon'\in(0,\varepsilon]$ and $h$ be
supported in $B_{\varepsilon'}\subset[0,L_0]^4$, $L_0=\varepsilon+1+a_0$;
the bound with $\delta=\min(\varepsilon',1)$ gives $\mathcal
N_k(\varepsilon')\le C_0(\varepsilon/\varepsilon')^{p_1}\mathcal
N_k(\varepsilon)$ with $C_0=K_1(1+L_0)^{q_1}\max(1,\varepsilon^{-p_1})$.
The last claim follows from (i), (ii).
\end{proof}

Bounds on each moment do not give the factor $K^n(n!)^\beta$: in the next
fields every moment is bounded uniformly in the separation, and
(G$_{\mathrm s}$) fails.

\begin{proposition}\label{prop:limitEfactorial}
In the setting of Lemma~\textup{\ref{lem:limitEtrunc}} let $t>0$,
$U(u)=e^{tu_2-t^2/2}-1$, $\varepsilon>0$, form $\mathcal N_k(\varepsilon)$
with $\Phi_x=U(\xi_x)$, and put $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$, with
$\ell_0$ as in Proposition~\textup{\ref{prop:limitEthree}}.

\textup{(a)} The gap is $m$ in physical units. For large $k$, $t^2\ell_0\le
\mathcal N_k(\varepsilon)\le(1+2a_0)^8(e^{t^2}-1)$, \textup{(SD$_{\mathrm
p}$)} holds with $p_0=0$, \textup{(NE)} holds, and for every $n$ and all
$f_j$ supported in a cube of side $L$, separated or not,
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le
\frac{2^ne^{t^2n(n-1)/2}(L+1)^{4n}}{(t^2\ell_0)^{n/2}}\prod_{j=1}^n\|f_j\|
_\infty ;
\]
in particular \textup{(M$_{\mathrm s}$)} and \textup{(RN)} hold.

\textup{(b)} Let $n$ be even with $n\ge e\log2/t^2+\frac12$, $s=\lceil
n^{1/4}\rceil$, $\eta=1/(12(1+m)s)$, let $v_1,\dots,v_n$ be distinct points of
$\{0,\dots,s-1\}^4$, and let $f_j$ be as in
Proposition~\textup{\ref{prop:limitEthree}(b)} with centres $c_j=3\eta v_j$.
Then $(f_j)\in\mathcal C_n(Q,\eta)$ for a cube $Q$ of side at most $1$, and
for large $k$
\[
Z_k^n\,\omega_k\Bigl(\prod_{j=1}^nA_k(f_j)\Bigr)\ge\frac{(\eta/2)^{4n}
e^{t^2n(n-1)/(2e)}}{2^{n+1}\bigl((1+2a_0)^8(e^{t^2}-1)\bigr)^{n/2}} .
\]
\textup{(G$_{\mathrm s}$)} fails for all $K,\beta,p,q$, and no limit of
Theorem~\textup{\ref{thm:limitEsep}} satisfies the bound of
\textup{(G$_{\mathrm s}$)}.

\textup{(c)} For every sequence $M_k\to\infty$, \textup{(a)} and \textup{(b)}
hold for the fields $U_{M_k}(\xi_x)/(2M_k)$, with values in $[-1,1]$, with
$4^n$ in place of $2^n$, $\frac12t^2\ell_0$ in place of $t^2\ell_0$, and the
right side of \textup{(b)} halved, for $k$ large depending on $n$; for these
fields $Z_k\to\infty$.
\end{proposition}

\begin{proof}
(a) The gap is Lemma~\ref{lem:limitEtrunc}(i), with $\int U(u)u_2\,d\gamma_2
=t$. As in the proof of Proposition~\ref{prop:limitEthree}(a), the
reflected norm of $A_k(h)$ is $\sum_{x,y}a_k^8\overline{h(a_kx)}h(a_ky)
(e^{t^2\rho}-1)$, with $\rho=\rho(y-\vartheta x)\in(0,1]$; the upper bound
follows, and the lower one from $e^{t^2\rho}-1\ge t^2\rho$ and the function
$h_*$, which also bounds the ratio in (NE) with $g_0=h_*$ below by
$t^2\ell_0/((1+2a_0)^8(e^{t^2}-1))$, and (SD$_{\mathrm p}$) with $p_0=0$. By
Lemma~\ref{lem:limitEtrunc}(ii) the moments are at most $\|U\|_n^n\prod_j
(L+1)^4\|f_j\|_\infty$, and $\|U\|_n\le\|e^{tu_2-t^2/2}\|_n+1=e^{t^2(n-1)/2}
+1\le2e^{t^2(n-1)/2}$. This gives (M$_{\mathrm s}$), and (RN) by
Proposition~\ref{prop:limitEreflect}(i).

(b) Distinct $v_j$ differ by at least $1$ in some coordinate, so the supports
are at $\ell^\infty$ distance at least $\eta$; they lie in a cube of side
$3\eta s\le1$, of $\ell^1$ diameter at most $12\eta s\le1/m$, so
$\rho\ge e^{-1}$ for all sites in them. By \eqref{eq:limitEcover} and its
monotonicity, $\E\prod_jU(\xi_{x_j})$ is at least its value for the
Gaussian vector $X_i=e^{-1/2}Y+(1-e^{-1})^{1/2}W_i$ with $Y,W_1,\dots,W_n$
independent standard normal, whose covariances are all $e^{-1}$.
Conditionally on $Y$ the factors are independent, and with
$\sigma=te^{-1/2}$ this value is $\E[(e^{\sigma Y-\sigma^2/2}-1)^n]$. For
$n$ even the integrand is nonnegative, and it is at least
$2^{-n}e^{n\sigma Y-n\sigma^2/2}$ where $y_0=(\log2+\sigma^2/2)/\sigma\le
Y$. Since $\E[e^{n\sigma Y}\mathbf 1_{\{Y\ge y_0\}}]=e^{n^2\sigma^2/2}
\mathbb P(Y\ge y_0-n\sigma)\ge\frac12e^{n^2\sigma^2/2}$ for $n\sigma\ge
y_0$, that is $n\ge\log2/\sigma^2+\frac12$, the value is at least
$2^{-n-1}e^{\sigma^2n(n-1)/2}$. Keeping the sites with $a_kx_j\in
c_j+[-\frac\eta2,\frac\eta2]^4$, as in the proof of
Proposition~\ref{prop:limitEthree}(b), gives the bound. If
(G$_{\mathrm s}$) held, these moments would be at most $K^n(n!)^\beta
2^{qn}\eta^{-pn}$, and $\eta^{-1}\le24(1+m)n^{1/4}$; the logarithm of this
is $O(n\log n)$, while the logarithm of the lower bound is $t^2n(n-1)/(2e)-
O(n\log n)$, a contradiction for large even $n$. The limits of
Theorem~\ref{thm:limitEsep}(i) satisfy the same lower bound.

(c) By Lemma~\ref{lem:limitEtrunc}(ii), $|\E\prod_jU_{M_k}(\zeta_j)|\le
(2\|U\|_n)^n$, the moments and reflected norms change by at most
$e_n(M_k)\prod_j(L_j+1)^4\|f_j\|_\infty\to0$ for each fixed $n$, and
$\int U_{M_k}(u)u_2\,d\gamma_2\to t$; the rescaling by $2M_k$ is that of the
proof of Proposition~\ref{prop:limitEthree}(d).
\end{proof}

One inequality between the moments and the separated two-point functions
gives (M$_{\mathrm s}$) and (G$_{\mathrm s}$) from (SD) and
(SD$_{\mathrm p}$). For a cube $Q$ and $\delta>0$ put
\[
\mu_k(Q,\delta)=\sup Z_k^2\bigl|\omega_k\bigl(A_k(h)A_k(h')\bigr)\bigr| ,
\]
the supremum over the $(h,h')\in\mathcal C_2(Q,\delta)$ with
$\|h\|_\infty,\|h'\|_\infty\le1$.
\begin{enumerate}[label=\textup{(GD)},leftmargin=*]
\item There are $K_0,\beta_0\ge0$ such that for every $n\ge3$, every cube $Q$
and every $\delta>0$ there is $k_0$ with
\[
\Bigl|\omega_k\Bigl(\prod_{j=1}^nZ_kA_k(f_j)\Bigr)\Bigr|\le K_0^n(n!)^{
\beta_0}\mu_k(Q,\delta)^{n/2}\prod_{j=1}^n\|f_j\|_\infty
\]
for all $k\ge k_0$ and $(f_1,\dots,f_n)\in\mathcal C_n(Q,\delta)$.
\end{enumerate}

\begin{proposition}\label{prop:limitEdomination}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}.

\textup{(i)} Under \textup{(GD)}, \textup{(M$_{\mathrm s,2}$)} implies
\textup{(M$_{\mathrm s}$)}. With $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$ as in
Theorem~\textup{\ref{thm:limitEtwo}}, \textup{(GD)} and \textup{(SD)} imply
\textup{(M$_{\mathrm s}$)}, and \textup{(GD)} and \textup{(SD$_{\mathrm p}$)}
imply \textup{(G$_{\mathrm s}$)} with $K=\max(1,K_0)C_2^{1/2}$, $\beta=\beta_0$,
$q=4$, $p=4+\frac12p_0$, where $C_2=(\frac{77}2)^8\max(1,C_0)\max(1,
8\varepsilon)^{p_0}$.

\textup{(ii)} If for every $k$ the packets $A_k(f)$ form a centred Gaussian
family, \textup{(GD)} holds with $K_0=1$, $\beta_0=\frac12$.

\textup{(iii)} \textup{(GD)} fails for $n=3$ in the fields of
Proposition~\textup{\ref{prop:limitEthree}}.
\end{proposition}

\begin{proof}
(i) (M$_{\mathrm s,2}$) gives $\mu_k(Q,\delta)\le M_2(Q,\delta)$ for large
$k$, and Corollary~\ref{cor:limitEtwo}(a) gives (M$_{\mathrm s,2}$) from
(SD). Under (SD$_{\mathrm p}$) the proof of
Proposition~\ref{prop:limitEtwotempered}(a) gives $\mu_k(Q,\delta)\le
C_2(1+L)^8\delta^{-8-p_0}$ for $Q$ of side $L$, $\delta\le1$ and large $k$,
which is the case $n=2$; the moments of order one vanish.

(ii) By Wick's formula the moment is $0$ for odd $n$ and, for even $n$, the
sum over the $(n-1)!!$ perfect matchings of the products of the
$\omega_k(A_k(f_a)A_k(f_b))$; each pair lies in $\mathcal C_2(Q,\delta)$, and
$((n-1)!!)^2\le(n-1)!!\,n!!=n!$.

(iii) There (M$_{\mathrm s,2}$) holds, so $\mu_k(Q,\eta)$ is bounded, while
the left side of (GD) for the functions of
Proposition~\ref{prop:limitEthree}(b) with $n=3$ tends to infinity.
\end{proof}

So the case $m=1$ of (RN) is (SD), and its rate is (SD$_{\mathrm p}$)
(Propositions~\ref{prop:limitEreflect}(iii) and~\ref{prop:limitErate}(iii));
the cases $m\ge2$ are a further input on the Wilson measure, which the
two-point properties, reflection positivity and the gap do not supply
(Proposition~\ref{prop:limitEthree}); (G$_{\mathrm s}$) is (RN) with
constants $K_1^m(m!)^{\beta_1}(1+L)^{q_1m}\delta^{-p_1m}$
(Proposition~\ref{prop:limitErate}), and bounds on each moment do not give
the dependence on $n$ (Proposition~\ref{prop:limitEfactorial}). The single
inequality (GD), of Gaussian domination type, gives (M$_{\mathrm s}$) from
(SD) and (G$_{\mathrm s}$) from (SD$_{\mathrm p}$); it holds for Gaussian
packets, fails in the fields of Proposition~\ref{prop:limitEthree}, and is not
proved here for the Wilson measure.

\emph{The effective energy.} Along each lattice of distances from the
reflection plane the largest reflected norm is logarithmically convex, and
(SD) becomes a bound, in physical units, on its rate of decay. For
$(r+2)a_k\le s$ with $\mathcal N_k(s)>0$ put
\[
\mathfrak E_k(s)=\frac1{2a_k}\log\frac{\mathcal N_k(s)}{\mathcal N_k(s+a_k)} .
\]\footnote{For one correlator this is the effective mass of lattice
spectroscopy; here it is taken of the largest reflected norm, a supremum over
packets.}

\begin{lemma}\label{lem:limitElogconvex}
Assume the hypothesis of Theorem~\textup{\ref{thm:avgtransfer}}, let
$(r+2)a_k\le s$ and $\mathcal N(n)=\mathcal N_k(s+na_k)$ for integers $n\ge0$.

\textup{(i)} $\mathcal N(n)$ is the supremum of $\|\mathbb T_k^n
\Psi_{A_k(h)}\|^2$ over $h$ supported in $B_s$ with $\|h\|_\infty\le1$;
$\mathcal N(n+1)\le\gamma_k^2\mathcal N(n)$, and $\mathcal N(n)^2\le
\mathcal N(n-1)\mathcal N(n+1)$ for $n\ge1$.

\textup{(ii)} If $\mathcal N(0)>0$, then $\mathcal N(n)>0$ for every $n$, and
$n\mapsto\mathfrak E_k(s+na_k)$ is nonincreasing, with values in
$[a_k^{-1}\log(1/\gamma_k),\infty)\subset[m_*,\infty)$.
\end{lemma}

\begin{proof}
(i) Since $B_{s+na_k}=B_s+na_ke_0$, $h$ is supported in $B_{s+na_k}$ if and
only if $h'=h(\cdot+na_ke_0)$ is supported in $B_s$, and then $A_k(h)=
\tau_nA_k(h')$ by Lemma~\ref{lem:limitElattice}(i), so $\Psi_{A_k(h)}=
\mathbb T_k^n\Psi_{A_k(h')}$ as in the proof of
Lemma~\ref{lem:limitElattice}(iii). The packets are centred, so
$\Psi_{A_k(h')}\perp\Omega_k$ and $\|\mathbb T_k^{n+1}\Psi_{A_k(h')}\|\le
\gamma_k\|\mathbb T_k^n\Psi_{A_k(h')}\|$. For a vector $\Psi$ and
$f(n)=\|\mathbb T_k^n\Psi\|^2=\ip{\mathbb T_k^{n-1}\Psi}{\mathbb
T_k^{n+1}\Psi}$, the Cauchy--Schwarz inequality gives $f(n)^2\le f(n-1)
f(n+1)\le\mathcal N(n-1)\mathcal N(n+1)$ when $\Psi=\Psi_{A_k(h')}$;
the supremum over $h'$ gives the last claim.

(ii) For $h'$ supported in $B_s$, $h''=h'(\cdot+a_ke_0)$ is supported in
$\{x_0\ge s-a_k\}$ and $(r+1)a_k\le s-a_k$, so $\Psi_{A_k(h')}=\mathbb T_k
\Psi_{A_k(h'')}$ lies in the range of $\mathbb T_k$, which is orthogonal to
$\ker\mathbb T_k=\ker\mathbb T_k^n$. So $\mathbb T_k^n\Psi_{A_k(h')}\ne0$
when $\Psi_{A_k(h')}\ne0$, and $\mathcal N(n)>0$ by (i). The convexity in
(i) says that $\log\mathcal N(n-1)-\log\mathcal N(n)\ge\log\mathcal N(n)-
\log\mathcal N(n+1)$, and the bound $\mathcal N(n+1)\le\gamma_k^2
\mathcal N(n)$ gives the lower bound, with $\gamma_k\le e^{-m_*a_k}$.
\end{proof}

For a single packet, $(2a_k)^{-1}\log(\|\mathbb T_k^n\Psi\|^2/
\|\mathbb T_k^{n+1}\Psi\|^2)$ decreases, as $n\to\infty$, to the least point
of the support of its spectral measure, written in physical energy; so
$\mathfrak E_k(s)$ is the energy, in physical units, at which the largest
reflected norm decays at the distance $s$ from the plane.

\begin{proposition}\label{prop:limitEenergy}
Assume the hypothesis of Theorem~\textup{\ref{thm:limitEtwo}}, and let
$C_{\varepsilon'}$ be as in Proposition~\textup{\ref{prop:limitEsd}(iii)}.

\textup{(i)} \textup{(SD)} holds if and only if $\limsup_k\mathfrak
E_k(s)<\infty$ for every $s\in(0,\varepsilon)$. Under \textup{(SD)},
$\limsup_k\mathfrak E_k(s)\le\log(\mathsf K^4C_{s/2})/s$; conversely, for
$\varepsilon'\in(0,\varepsilon)$,
\[
\limsup_k\frac{\mathcal N_k(\varepsilon')}{\mathcal N_k(\varepsilon)}\le
\mathsf K^2\exp\Bigl(2(\varepsilon-\varepsilon')\limsup_k\mathfrak
E_k(\varepsilon')\Bigr).
\]

\textup{(ii)} Under \textup{(SD$_{\mathrm p}$)}, for every $s\in(0,
\varepsilon]$ and all large $k$,
\[
\mathfrak E_k(s)\le\frac{\log(\mathsf K^4C_0)+p_0\log(2\varepsilon/s)}
{s-2a_k} .
\]
Conversely, if there are $p,E_0\ge0$ and, for every $\varepsilon'\in(0,
\varepsilon]$, a $k_0$ with $\mathfrak E_k(s)\le p/(2s)+E_0$ for all
$s\in[\varepsilon',\varepsilon]$ and $k\ge k_0$, then
\textup{(SD$_{\mathrm p}$)} holds with $p_0=p$.
\end{proposition}

\begin{proof}
For $s\in(0,\varepsilon]$ and large $k$, $\mathcal N_k(s)\ge\mathsf K^{-2}
\mathcal N_k(\varepsilon)>0$ by Proposition~\ref{prop:limitEsd}(i), so
$\mathfrak E_k(s)$ is defined. Let $n=\lfloor s/(2a_k)\rfloor$. By
Lemma~\ref{lem:limitElogconvex}(ii), applied at $s-na_k$,
$\mathfrak E_k(s)\le\mathfrak E_k(s-ia_k)$ for $1\le i\le n$, so
\[
\mathfrak E_k(s)\le\frac1n\sum_{i=1}^n\mathfrak E_k(s-ia_k)=\frac1{2a_kn}
\log\frac{\mathcal N_k(s-na_k)}{\mathcal N_k(s)} .
\]
Since $s-na_k\ge s/2$ and $s\le\varepsilon$,
Proposition~\ref{prop:limitEsd}(i) gives $\mathcal N_k(s-na_k)\le\mathsf
K^2\mathcal N_k(s/2)$ and $\mathcal N_k(s)\ge\mathsf K^{-2}\mathcal
N_k(\varepsilon)$, and $2a_kn\ge s-2a_k$. Hence
\[
\mathfrak E_k(s)\le\frac1{s-2a_k}\log\Bigl(\mathsf K^4\frac{\mathcal
N_k(s/2)}{\mathcal N_k(\varepsilon)}\Bigr),
\]
which gives the bound in (i) under (SD), and the bound in (ii) under
(SD$_{\mathrm p}$) at $\varepsilon'=s/2$.

Conversely, let $\varepsilon'\in(0,\varepsilon)$, $E'>\limsup_k\mathfrak
E_k(\varepsilon')$ and $n=\lceil(\varepsilon-\varepsilon')/a_k\rceil$. For
large $k$, Lemma~\ref{lem:limitElogconvex}(ii) gives
\[
\log\frac{\mathcal N_k(\varepsilon')}{\mathcal N_k(\varepsilon'+na_k)}=
2a_k\sum_{j=0}^{n-1}\mathfrak E_k(\varepsilon'+ja_k)\le2a_knE' ,
\]
and $2a_kn\le2(\varepsilon-\varepsilon'+a_k)$. Since $\varepsilon'+na_k\ge
\varepsilon$, Proposition~\ref{prop:limitEsd}(i) gives $\mathcal
N_k(\varepsilon'+na_k)\le\mathsf K^2\mathcal N_k(\varepsilon)$. Letting
$k\to\infty$ and $E'\downarrow\limsup_k\mathfrak E_k(\varepsilon')$ gives
the inequality of (i), hence (SD). Under the hypothesis of the converse in
(ii) the same sum is at most $\sum_j(pa_k/(\varepsilon'+ja_k)+2a_kE_0)\le
pa_k/\varepsilon'+p\log((\varepsilon+a_k)/\varepsilon')+2(\varepsilon+
a_k)E_0$, so for $a_k\le\min(\varepsilon',\varepsilon,1)$
\[
\frac{\mathcal N_k(\varepsilon')}{\mathcal N_k(\varepsilon)}\le\mathsf
K^2e^{p+2(\varepsilon+1)E_0}2^p\Bigl(\frac\varepsilon{\varepsilon'}
\Bigr)^p ,
\]
which is (SD$_{\mathrm p}$) for $\varepsilon'<\varepsilon$; for
$\varepsilon'=\varepsilon$ it holds with $C_0\ge1$.
\end{proof}

So (SD) says that at every distance from the reflection plane the largest
reflected norm decays at a rate bounded in physical units, and
(SD$_{\mathrm p}$) that this rate grows at most like $p_0/(2s)$ as $s\to0$,
up to the logarithm in (ii). Under a gap $m_{\mathrm{lat}}$ in lattice units
the rate is at least $m_{\mathrm{lat}}/a_k$ at every distance, which is the
failure of (SD) in Proposition~\ref{prop:limitEsd}(iii). By
Proposition~\ref{prop:limitEsd}(ii) the bound on the rate is equivalent to
the spectral condition (UV).

\emph{The abelian theory.} For $G=\U(1)$ the positivity behind
Proposition~\ref{prop:limitEne}(ii) is a theorem.

\begin{corollary}\label{cor:limitEabelian}
Let $G=\U(1)$ with the Wilson weight and $\beta_k\ge0$, assume the
hypothesis of Theorem~\textup{\ref{thm:limitEtwo}}, and let
$\Phi=b_0-\sum_jb_j\cos\theta_j$ with $b_j\ge0$ for $j\ge1$ and each
$\theta_j$ an integer combination of the angles of the links with both
endpoints in $[-r,r]^4$; the sum of $1-\cos\theta_p$ over the $24$
plaquettes with a corner at $0$ is an example. Then $K_k(z)\ge0$ for all
$z\in\Z^4$. If \textup{(SD)} holds, then \textup{(NE)} holds, every limit
$S_2$ of Corollary~\textup{\ref{cor:limitEtwo}(b)} is not identically zero,
and $\mathcal N_k(\varepsilon)\le\omega_k(\vartheta(A_k(g_0))A_k(g_0))$ for
large $k$ and every $g_0$ as in Proposition~\textup{\ref{prop:limitEne}(ii)}.
\end{corollary}

\begin{proof}
Let $\mu_L$ be the Wilson measure on $\Lambda_L$. Its density with respect
to the product of the normalised Lebesgue measures on the link angles is
$Z^{-1}\exp(\beta_k\sum_p\cos\theta_p)$, where each $\theta_p$ is a signed
sum of four link angles. By Ginibre's inequality~\cite{Gin70},
$\int\cos\theta\cos\theta'd\mu_L\ge\int\cos\theta\,d\mu_L\int\cos\theta'
d\mu_L$ for any two integer combinations $\theta,\theta'$ of link angles.
So $\Cov_{\mu_L}(\Phi_0,\Phi_z)=\sum_{j,l\ge1}b_jb_l\Cov_{\mu_L}(\cos
\theta_j,\cos\tau_z\theta_l)\ge0$ once $L$ is large, and the torus limit
preserves this inequality for the local functions $\Phi_0$, $\Phi_z$. This
is the hypothesis of Proposition~\ref{prop:limitEne}(ii), whose proof gives
the last claim, and Proposition~\ref{prop:limitEne}(i) gives the others.
\end{proof}

For $\U(1)$ the averaged condition fails in the Coulomb phase of the Villain
theory (Corollary~\ref{cor:avgcoulomb}), and (SD) fails under a gap in
lattice units (Proposition~\ref{prop:limitEsd}(iii)); whether the
hypotheses of the corollary hold together for $\U(1)$ along any tuning is
not decided here. What the corollary excludes is the mechanism of the
example below, whose two-point function changes sign.

\emph{Spatial momentum.} The spatial translations act on the reconstructed
space. For $v\in\Z^4$ with $v_0=0$, $\omega_k(\vartheta(\tau_v\bar F)
\tau_vF')=\omega_k(\tau_v(\vartheta(\bar F)F'))=\omega_k(\vartheta(\bar F)F')$
for $F,F'$ at positive times, so $\Psi_F\mapsto\Psi_{\tau_vF}$ extends to a
unitary $U_k(v)$; $U_k$ is a representation of $\Z^3$ that commutes with
$\mathbb T_k$, since $\tau_v\tau_1=\tau_1\tau_v$. By the spectral theorem for
the commuting unitaries $U_k(e_i)$ there is a projection-valued measure
$\mathsf P_k$ on $(-\pi,\pi]^3$ with $U_k(v)=\int e^{ip\cdot v}\,d\mathsf
P_k(p)$. For $K>0$ let $\mathbb P_k(K)=\mathsf P_k(\{|p|_\infty\le Ka_k\})$,
the states of spatial momentum at most $K$ in physical units; it commutes
with $\mathbb T_k$ and $\mathbb E_k(\Lambda)$. For $(r+1)a_k\le s$ let
$\mathcal N^{\mathrm{sp}}_k(s;K)$ be the supremum of $\|\mathbb P_k(K)
\Psi_{A_k(h)}\|^2$ over $h$ supported in $B_s$ with $\|h\|_\infty\le1$, and
consider
\begin{enumerate}[label=\textup{(LM)},leftmargin=*]
\item for some $K<\infty$, $c>0$ and $\varepsilon_1\in(0,\varepsilon]$,
$\mathcal N^{\mathrm{sp}}_k(\varepsilon_1;K)\ge c\,\mathcal N_k(\varepsilon)$
for all large $k$.
\end{enumerate}
It says that, up to a fixed fraction, the largest reflected norm is carried
by spatial momenta bounded in physical units, as (UV) says for the energy.
The proofs below use the Fej\'er weights: for an integer $N\ge1$,
\[
F_N(q)=\sum_{|n|<N}\frac1N\Bigl(1-\frac{|n|}N\Bigr)e^{iqn}=\Bigl(\frac{\sin
(Nq/2)}{N\sin(q/2)}\Bigr)^2
\]
for $0<|q|\le\pi$, $F_N(0)=1$. Then $0\le F_N\le1$, $F_N(q)\ge(2/\pi)^2$ for
$N|q|\le\pi$, because $\sin x\ge2x/\pi$ on $[0,\frac\pi2]$ and $N\sin(|q|/2)
\le N|q|/2$, and $F_N(q)\le\pi^2/(Nq)^2$ for $0<|q|\le\pi$, because
$\sin(|q|/2)\ge|q|/\pi$. For $v\in\Z^4$ with $v_0=0$ put $f^N_v=\prod_{i=1}^3
N^{-1}(1-|v_i|/N)_+$, so that $\sum_vf^N_v=1$ and $\sum_vf^N_ve^{ip\cdot v}=
F_N^{(3)}(p)=\prod_iF_N(p_i)$.

\begin{proposition}\label{prop:limitElm}
Assume the hypothesis of Theorem~\textup{\ref{thm:limitEtwo}} and
\textup{(SD)}. Then \textup{(NE)} holds if and only if \textup{(LM)} holds.
\end{proposition}

\begin{proof}
Two facts are used. First, for $g$ supported in a cube of side $L$ in
$\{x_0\ge s\}$, $(r+1)a_k\le s$, the proof of Lemma~\ref{lem:limitEbox}
writes $\Psi_{A_k(g)}$ as a sum of at most $\mathsf K_L$ vectors $\mathbb
T_k^nU_k(v)\Psi_{A_k(h')}$ with $h'$ supported in $B_s$ and $\|h'\|_\infty
\le\|g\|_\infty$; since $\mathbb P_k(K)$ commutes with $\mathbb T_k$ and
$U_k$,
\[
\|\mathbb P_k(K)\Psi_{A_k(g)}\|\le\mathsf K_L\,\mathcal N^{\mathrm{sp}}_k
(s;K)^{1/2}\|g\|_\infty .
\]
Second, for $g$ supported in $\{x_0\ge s\}$ and $g^N=\sum_vf^N_vg(\cdot-
a_kv)$, Lemma~\ref{lem:limitElattice}(i) gives $A_k(g^N)=\sum_vf^N_v\tau_v
A_k(g)$, so $\Psi_{A_k(g^N)}=F^{(3)}_N(\mathsf P_k)\Psi_{A_k(g)}$, where
$F^{(3)}_N(\mathsf P_k)=\int F^{(3)}_N\,d\mathsf P_k$. By (SD) and
Proposition~\ref{prop:limitEsd}(i), for every $s>0$ there is $C(s)$ with
$\mathcal N_k(s)\le C(s)\mathcal N_k(\varepsilon)$ for large $k$.

Let (NE) hold with $g_0$ supported in $\{x_0\ge t_0\}$, $t_0>0$, and in a
cube of side $L$, and $c_0>0$ with $4c_0<\liminf_kR_k(g_0)$. Let $\delta\in(0,1]$,
$a_k\le\delta$ and $N=\lfloor\delta/a_k\rfloor\ge\delta/(2a_k)$. The
function $g_0^N-g_0$ is supported in a cube of side $L+2$ in $\{x_0\ge t_0\}$
and bounded by $\varrho(\delta)=\sup\{|g_0(y)-g_0(y')|:|y-y'|_\infty\le
\delta\}$, because $f^N_v\ne0$ only for $|a_kv|_\infty<\delta$. For
$|p|_\infty>Ka_k$ some $|p_i|>Ka_k$, so $F^{(3)}_N(p)\le(\pi/(NKa_k))^2\le
(2\pi/(\delta K))^2$. With Lemma~\ref{lem:limitEbox},
\[
\begin{split}
&\|(1-\mathbb P_k(K))\Psi_{A_k(g_0)}\|\\
&\quad\le\|\Psi_{A_k(g_0-g_0^N)}\|+
\|(1-\mathbb P_k(K))F^{(3)}_N(\mathsf P_k)\Psi_{A_k(g_0)}\|\\
&\quad\le\Bigl(\mathsf K_{L+2}\varrho(\delta)+\frac{4\pi^2\mathsf K_L
\|g_0\|_\infty}{\delta^2K^2}\Bigr)\mathcal N_k(t_0)^{1/2} .
\end{split}
\]
Fix $\delta$, and then $K$, so that the bracket is at most
$(c_0/C(t_0))^{1/2}$. For large $k$ this gives
\[
\|\mathbb P_k(K)\Psi_{A_k(g_0)}\|\ge(2c_0^{1/2}-c_0^{1/2})\mathcal
N_k(\varepsilon)^{1/2},
\]
and the first fact
gives $\mathcal N^{\mathrm{sp}}_k(t_0;K)\ge c_0\mathsf K_L^{-2}\|g_0\|
_\infty^{-2}\mathcal N_k(\varepsilon)$. If $t_0\le\varepsilon$ this is (LM)
with $\varepsilon_1=t_0$. If $t_0>\varepsilon$, every $h$ supported in
$B_{t_0}$ is $h'(\cdot-na_ke_0)$ with $n\ge0$ and $h'$ supported in a cube of
side $1+a_0$ in $\{x_0\ge\varepsilon\}$, so $\|\mathbb P_k(K)\Psi_{A_k(h)}\|
\le\|\mathbb P_k(K)\Psi_{A_k(h')}\|$ and $\mathcal N^{\mathrm{sp}}_k(t_0;K)
\le\mathsf K^2\mathcal N^{\mathrm{sp}}_k(\varepsilon;K)$, which is (LM) with
$\varepsilon_1=\varepsilon$.

Conversely, let (LM) hold and, for large $k$, $h_k$ be supported in
$B_{\varepsilon_1}$ with $\|h_k\|_\infty\le1$ and $\|\mathbb P_k(K)\Psi_k\|^2
\ge\frac c2\mathcal N_k(\varepsilon)$, $\Psi_k=\Psi_{A_k(h_k)}$.

\emph{Energy.} Let $n=\lfloor\varepsilon_1/(2a_k)\rfloor$ and $h'_k=h_k(
\cdot+na_ke_0)$, supported in a cube of side $1+a_0$ in $\{x_0\ge
\varepsilon_1/2\}$. Then $\Psi_k=\mathbb T_k^n\Psi_{A_k(h'_k)}$ and
$\|\mathbb T_k^n(1-\mathbb E_k(\Lambda))\|\le e^{-\Lambda a_kn}$, so for
$a_k\le\varepsilon_1/4$, by Lemma~\ref{lem:limitEbox},
\[
\|(1-\mathbb E_k(\Lambda))\Psi_k\|\le e^{-\Lambda\varepsilon_1/4}\mathsf K
\,C(\tfrac{\varepsilon_1}2)^{1/2}\mathcal N_k(\varepsilon)^{1/2} .
\]
Fix $\Lambda$ with
\[
e^{-\Lambda\varepsilon_1/4}\mathsf KC(\tfrac{\varepsilon_1}2)^{1/2}\le(c/8)^{1/2}.
\]
Since $\mathbb E_k(\Lambda)$ and $\mathbb P_k(K)$
commute, $\|\mathbb E_k(\Lambda)\mathbb P_k(K)\Psi_k\|\ge(c/8)^{1/2}
\mathcal N_k(\varepsilon)^{1/2}$.

\emph{Smoothing.} Let $\sigma>0$, $M=\lfloor\sigma/a_k\rfloor$, $N=
\lfloor\pi/(Ka_k)\rfloor$, both at least $1$, $w_n=M^{-1}(1-|n-M|/M)_+$ for
$n\in\Z$, which vanish unless $1\le n\le2M-1$ and add up to $1$, and
\[
g_k=\sum_{n,v}w_nf^N_v\,h_k(\cdot-a_k(ne_0+v)) .
\]
By Lemma~\ref{lem:limitElattice}(i), $\Psi_{A_k(g_k)}=W(\mathbb T_k)
F^{(3)}_N(\mathsf P_k)\Psi_k$ with $W(\lambda)=\sum_nw_n\lambda^n\ge
\lambda^{2M}$ on $[0,1]$. On the range of $\mathbb E_k(\Lambda)\mathbb
P_k(K)$ the joint spectrum of $\mathbb T_k$ and $U_k$ lies where
$\lambda\ge e^{-\Lambda a_k}$, so $W\ge e^{-2\Lambda\sigma}$, and
$|p|_\infty\le Ka_k$, so $N|p_i|\le\pi$ and $F^{(3)}_N\ge(2/\pi)^6$. Hence
\[
\omega_k\bigl(\vartheta(\overline{A_k(g_k)})A_k(g_k)\bigr)\ge4c'
\mathcal N_k(\varepsilon),
\]
with $4c'=\frac c8e^{-4\Lambda\sigma}(2/\pi)^{12}$.

\emph{Compactness.} $A_k(g)$ depends only on the values of $g$ on $a_k\Z^4$.
Let $u(t)=M^{-1}(1-|t/a_k-M|/M)_+$, $\varsigma(t)=N^{-1}(1-|t/a_k|/N)_+$,
$\kappa(y)=u(y_0)\prod_{i=1}^3\varsigma(y_i)$ and
\[
G_k(y)=\sum_{z\in\Z^4}\kappa(y-a_kz)h_k(a_kz) .
\]
Then $G_k(a_kx)=g_k(a_kx)$, so $A_k(G_k)=A_k(g_k)$. The function $G_k$ is supported in $S=B_{\varepsilon_1}+[0,
2\sigma]\times[-\pi/K,\pi/K]^3$, a compact subset of $\{x_0\ge
\varepsilon_1\}$ independent of $k$. For $t,t'\in\R$, at most $2M$ terms of
$\sum_{n\in\Z}u(t-a_kn)$ are nonzero, so this sum is at most $2$, and
$\sum_n|u(t-a_kn)-u(t'-a_kn)|\le4|t-t'|/(Ma_k)\le8|t-t'|/\sigma$; likewise
$\sum_n\varsigma(t-a_kn)\le2$ and $\sum_n|\varsigma(t-a_kn)-\varsigma(t'-
a_kn)|\le8K|t-t'|/\pi$, for $a_k\le\min(\sigma,\pi/K)$. Writing the
difference of two products of four factors as a telescoping sum, $|G_k|\le
16$ and $G_k$ is Lipschitz with constant $8(8/\sigma+24K/\pi)$ for the
$\ell^\infty$ norm. By the Arzel\`a--Ascoli theorem the $G_k$ lie in a
compact subset of $C(S)$.

\emph{One packet.} Let $L_S$ be the side of a cube containing $S$ and
$\eta>0$ with $\mathsf K_{L_S}C(\varepsilon_1)^{1/2}\eta\le c'^{1/2}$. A
finite set $G^1,\dots,G^J$ of the $G_k$ is an $\eta$-net, so for each large
$k$ there is $j$ with $\|G_k-G^j\|_\infty\le\eta$, and
Lemma~\ref{lem:limitEbox} gives $\|\Psi_{A_k(G_k)}-\Psi_{A_k(G^j)}\|\le
c'^{1/2}\mathcal N_k(\varepsilon)^{1/2}$, hence $R_k(G^j)\ge c'$. Let
$g_0=\sum_jG^j(\cdot-jDe_1)$ with $D$ dyadic. As in the proof of
Proposition~\ref{prop:limitEne}(i), for large $k$
\[
R_k(g_0)\ge\sum_jR_k(G^j)-16^2J^2\mathsf K_{L_S}^2e^{-m_*(D-L_S-4
\varepsilon-1)} ,
\]
and $R_k\ge0$. For $D$ large the right side is at least $c'/2$ for all large
$k$, and $g_0$ is continuous and supported in $\{x_0\ge\varepsilon_1\}$:
this is (NE).
\end{proof}

\emph{An example.} (NE) is not implied by (SD) together with the properties
used so far: in the following Gaussian field the largest reflected norms
are carried by spatial momenta of order $\pi/a_k$ at energies bounded in
physical units, so that (UV) holds and (LM) fails.\footnote{$D_k$ depends on $p$ only through the product of the four
factors $2-2\cos p_\mu$, so the energy of a spatial momentum is small only
where all three spatial factors are large, near the corner $(\pi,\pi,\pi)$
of the Brillouin zone; the packets that carry the largest reflected norm live
there, and smooth test functions do not see them.}

\begin{proposition}\label{prop:limitEflat}
Let $m>0$, $A_k=(128(\cosh(ma_k)-1))^{-1}$,
\[
D_k(p)=1+A_k\prod_{\mu=0}^3(2-2\cos p_\mu),\qquad p\in(-\pi,\pi]^4,
\]
let $\phi_k$ be the centred Gaussian field on $\Z^4$ with covariance
$\int e^{ip\cdot(x-y)}D_k(p)^{-1}dp/(2\pi)^4$, $A_k(f)=\sum_xa_k^4f(a_kx)
\phi_k(x)$, and form $\mathcal N_k(\varepsilon)$ and $R_k$ with these
packets and $r=0$.

\textup{(a)} The law of $\phi_k$ is invariant under translations and $B_4$
and reflection positive for the reflections in coordinate hyperplanes through
sites and bisecting links. Its transfer matrix in each coordinate direction
has spectrum on $\Omega_k^\perp$ in $[0,e^{-ma_k}]$ containing
$e^{-ma_k}$: the gap is $m$ in physical units.

\textup{(b)} For every $\varepsilon>0$, $\varepsilon'\in(0,\varepsilon]$ and
all large $k$,
\[
2^{-15}me^{-4m(\varepsilon+2)}a_k^4\le\mathcal N_k(\varepsilon),\qquad
\mathcal N_k(\varepsilon')\le(2+a_0)^4a_k^4 ;
\]
so \textup{(SD$_{\mathrm p}$)} holds with $p_0=0$, and \textup{(UV)}.

\textup{(c)} $R_k(g)\to0$ for every $g\in C_c(\R^4)$ supported in
$\{x_0>0\}$: \textup{(NE)} fails, and every limit $S_2$ of
Corollary~\textup{\ref{cor:limitEtwo}(b)} vanishes identically.

\textup{(d)} With $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$,
\textup{(M$_{\mathrm s}$)} holds and every limit of
Theorem~\textup{\ref{thm:limitEsep}} is trivial. With $Z_k=C_k(\sigma_0)
^{-1/2}$, formed from any $f_0$ as before Proposition~\textup{\ref{prop:limitEnorm}}
with $C_k(0)>0$, \textup{(M$_{\mathrm s,2}$)} fails.
\end{proposition}

\begin{proof}
(a) $D_k$ is positive and invariant under permutations and sign changes of
the coordinates, so the covariance is positive definite, real, and
invariant under translations and $B_4$. Write $u_\mu=2-2\cos p_\mu$, and for
$p\in(-\pi,\pi]^3$ let $b(p)=A_ku_1u_2u_3$, $\lambda(p)\in[0,1)$ the root of
$\lambda+\lambda^{-1}=2+1/b(p)$ ($\lambda=0$ if $b(p)=0$), $E(p)=
-\log\lambda(p)$ and $w(p)=(1-\lambda(p))/(1+\lambda(p))=\tanh(E(p)/2)$. Then
$1+b\,u_0=b\lambda^{-1}(1-\lambda e^{ip_0})(1-\lambda e^{-ip_0})$, and
expanding $(1-\lambda^2)/((1-\lambda e^{ip_0})(1-\lambda e^{-ip_0}))=\sum_t
\lambda^{|t|}e^{-ip_0t}$ and using $b(\lambda^{-1}-\lambda)=1/w$,
\[
\frac1{1+b\,u_0}=w\sum_{t\in\Z}\lambda^{|t|}e^{-ip_0t},
\]
also for $b=0$. So the covariance of $\phi_k(t,\mathbf x)$ and $\phi_k(s,
\mathbf y)$ is $\int e^{ip\cdot(\mathbf x-\mathbf y)}w(p)\lambda(p)^{|t-s|}
dp/(2\pi)^3$. Let $\gamma$ be the centred Gaussian law on $\R^{\Z^3}$ with
covariance the multiplier $w$, $\Lambda$ the convolution with multiplier
$\lambda$, and $\xi_t$ independent of law the centred Gaussian with
multiplier $w(1-\lambda^2)\ge0$. The stationary chain $\phi_{t+1}=\Lambda
\phi_t+\xi_{t+1}$ has covariance with multiplier $w\lambda^{|t-s|}$, so it is
the field; it is reversible because $\Lambda$ and the covariance of
$\gamma$ commute and are symmetric. The proof of
Proposition~\ref{prop:osobstruction}(a) applies with the operator $\Lambda$
in place of $q$: the transition operator satisfies $P\mathcal E_h=
\mathcal E_{\Lambda h}$, so it acts on the $N$-th Wiener chaos as the $N$-th
tensor power of the restriction of $\Lambda$ to the one-particle space, the
completion of the finitely supported $h$ for $\int|\hat h|^2w\,dp/(2\pi)^3$,
on which $\Lambda$ is multiplication by $\lambda$. Since $b\le64A_k$ with
equality only at $p=(\pi,\pi,\pi)$, $\cosh E=1+1/(2b)\ge1+1/(128A_k)=
\cosh(ma_k)$, so $0\le\lambda\le e^{-ma_k}$, with equality at that point.
Hence $0\le P\le e^{-ma_kN}$ on the $N$-th chaos for $N\ge1$, and
$e^{-ma_k}$ lies in the spectrum on the first, $\lambda$ being continuous and
$w$ positive. Reflection positivity and the identification of the transfer
matrix with $P$ follow as there, and $B_4$ gives the other directions.

For $h$ supported in $\{x_0\ge1\}$ and $\vartheta$ fixing $\{x_0=c\}$,
$|c|\le\frac12$, the time component of $y-\vartheta x$ is $x_0+y_0-2c\ge0$,
and
\[
\omega_k\bigl(\vartheta(\overline{A_k(h)})A_k(h)\bigr)=\int w|\hat H|^2
\frac{dp}{(2\pi)^3},
\]
where
\[
\hat H(p)=\sum_{x_0}a_k\lambda^{x_0-c}\hat h_{x_0}(p),\qquad\hat h_{x_0}(p)
=a_k^3\sum_{\mathbf x}h(a_kx)e^{ip\cdot\mathbf x} .
\]
Let $h$ be supported in $\{x_0\ge t\}$ with $t\ge a_k$. Since
$\sum_{x_0\ge t/a_k}\lambda^{x_0-c}\le\lambda^{t/a_k-1/2}/(1-\lambda)$ and
$w/(1-\lambda)\le1$, the Cauchy--Schwarz inequality with the weights
$\lambda^{x_0-c}$ gives
\[
w|\hat H|^2\le a_k^2\lambda^{2t/a_k-1}\sum_{x_0}|\hat h_{x_0}|^2 .\tag{$*$}
\]

(b) For $h$ supported in $B_{\varepsilon'}$ with $\|h\|_\infty\le1$ and
$a_k\le\min(\varepsilon',1)$, ($*$) with $\lambda\le1$ and Parseval's
identity give at most $a_k^8$ times the number of sites $x$ with $a_kx\in
B_{\varepsilon'}$, which is at most $(2+a_0)^4a_k^{-4}$. For the lower bound
let $a_k\le\frac1{20}$, $ma_k\le2$, let $b_0$ be continuous with values in
$[0,1]$, supported in $[\varepsilon,\varepsilon+1]$ and equal to $1$ on
$[\varepsilon+\frac14,\varepsilon+\frac34]$, let $b_1$ be the function equal
to $1$ on $[\frac14,\frac34]$, to $0$ outside $[0,1]$ and linear in between,
and $h_k(y)=b_0(y_0)\prod_{i=1}^3\cos(\pi y_i/a_k)b_1(y_i)$, supported in
$B_\varepsilon$ with $\|h_k\|_\infty\le1$. Since $\cos(\pi x_i)=(-1)^{x_i}$,
$\hat H(p)=T(\lambda)\prod_i\beta(p_i+\pi)$ with $T(\lambda)=\sum_{x_0}a_k
b_0(a_kx_0)\lambda^{x_0-c}$ and $\beta(q)=\sum_na_kb_1(a_kn)e^{iqn}$. On
$Q=\{p:|p_i-\pi|\le\frac\pi3\bmod2\pi\}$, $u_i\ge3$, so $b\ge27A_k$ and
$\cosh E-1\le1/(54A_k)\le4(\cosh(ma_k)-1)\le\cosh(2ma_k)-1$, since $\cosh
2x-1=2(\cosh x-1)(\cosh x+1)$; so $ma_k\le E\le2ma_k$ on $Q$. Then $w\ge
\tanh(ma_k/2)\ge ma_k/4$, and $T(\lambda)\ge e^{-2ma_k((\varepsilon+1)/a_k+
1/2)}\sum_{x_0}a_kb_0(a_kx_0)\ge e^{-2m(\varepsilon+2)}/4$. By Parseval's
identity $\int_{-\pi}^\pi|\beta|^2dq/2\pi=a_k^2\sum_nb_1(a_kn)^2\ge a_k/4$,
and since $|1-e^{iq}|\ge1$ for $|q|\ge\frac\pi3$ and $b_1$ is $4$-Lipschitz,
\[
\int_{\frac\pi3\le|q|\le\pi}|\beta|^2\frac{dq}{2\pi}\le a_k^2\sum_n|b_1(a_kn)
-b_1(a_kn-a_k)|^2\le48a_k^3 ,
\]
so $\int_{|q|\le\pi/3}|\beta|^2dq/2\pi\ge a_k/8$. Restricting the integral
to $Q$ gives
\[
\mathcal N_k(\varepsilon)\ge\frac{ma_k}4\cdot\frac{e^{-4m(\varepsilon+2)}}{16}\Bigl(\frac{a_k}8\Bigr)^3 .
\]
(SD$_{\mathrm p}$) follows with $C_0=2^{15}(2+a_0)^4e^{4m(\varepsilon+2)}/m$, and (UV) by Proposition~\ref{prop:limitEsd}(ii),
whose proof uses only the invariance, the reflection positivity and the gap.

(c) Let $g$ be supported in $\{x_0\ge t_0\}$, $t_0>0$, and in a cube of side
$L$, and $\delta\in(0,1]$. Let $V$ be the set of $p$ with $|p_i|<\delta$ for
some $i$. There $u_i<\delta^2$ for that $i$, so $b\le16A_k\delta^2$ and
$\cosh E-1\ge4(\cosh(ma_k)-1)/\delta^2\ge2(ma_k/\delta)^2$; since $\cosh x-1
\le x^2$ for $0\le x\le1$, $E\ge ma_k/\delta$ for $ma_k\le\delta$. By ($*$)
and Parseval's identity the part of the integral over $V$ is at most
$e^{-(m/\delta)(2t_0-a_k)}a_k^8$ times $\sum_x|g(a_kx)|^2\le(L+1)^4a_k^{-4}
\|g\|_\infty^2$. On the complement, $|p_1|\ge\delta$ and $|1-e^{ip_1}|\ge
2\delta/\pi$, and ($*$) with $\lambda\le1$ bounds that part by
\[
\begin{split}
&\Bigl(\frac\pi{2\delta}\Bigr)^2a_k^8\sum_x|g(a_kx)-g(a_kx-a_ke_1)|^2\\
&\quad\le\Bigl(\frac\pi{2\delta}\Bigr)^2(L+2)^4a_k^4\varrho(a_k)^2,
\end{split}
\]
with $\varrho$ the modulus of continuity of $g$ for $|\cdot|_\infty$. With
(b),
\[
\limsup_kR_k(g)\le\frac{2^{15}(L+2)^4\|g\|_\infty^2}{m\,e^{-4m(\varepsilon+
2)}}e^{-2mt_0/\delta},
\]
and $\delta\to0$ gives $R_k(g)\to0$. The last claim is
Corollary~\ref{cor:limitEtwo}(b).

(d) By (b) and Corollary~\ref{cor:limitEtwo}(a), whose proof uses only the
invariance, the reflection positivity and the gap, (M$_{\mathrm s,2}$) holds
for $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$. The moments of a centred Gaussian
field are sums over pairings of products of covariances, and every pair of
a separated tuple is separated; so (M$_{\mathrm s}$) holds with $M_n\le
(n-1)!!M_2^{n/2}$, and by (c) every limit vanishes for $n\ge1$. For $Z_k=
C_k(\sigma_0)^{-1/2}$, (M$_{\mathrm s,2}$) would give, as in the proof of
Corollary~\ref{cor:limitEtwo}(a), $\mathcal N_k(\varepsilon')\le
M_2(Q,\varepsilon')C_k(\sigma_0)$ for $\varepsilon'<\varepsilon$, while
$C_k(\sigma_0)\le C_k(0)=R_k(f_0)\mathcal N_k(\varepsilon)$ by
Proposition~\ref{prop:limitEnorm}(i), $R_k(f_0)\to0$ by (c), and $\mathcal
N_k(\varepsilon')\ge\mathsf K^{-2}\mathcal N_k(\varepsilon)$.
\end{proof}

So (NE) is an input of its own: reflection positivity, the invariance, a
gap bounded above and below in physical units and (SD$_{\mathrm p}$) do not
give it, and with the normalisation $Z_k=\mathcal N_k(\varepsilon)^{-1/2}$
the separated moment bound holds for every $n$ while every limit is trivial.
By Proposition~\ref{prop:limitElm}, under (SD) it is exactly the statement
that bounded spatial momenta carry a fixed fraction of the largest reflected
norm, and by Corollary~\ref{cor:limitEabelian} it follows from (SD) for
$\U(1)$. The example is not a lattice gauge theory. For the Wilson measure
along the tuning the regimes are these: under a gap in lattice units, in
particular in the strong-coupling range of Corollary~\ref{cor:limitEstrong},
(SD) fails and the rate $\mathfrak E_k$ diverges like $a_k^{-1}$; under the
short-distance law (AF) of Theorem~\ref{thm:limitEaf}, which asymptotic
freedom predicts, (SD$_{\mathrm p}$) and (NE) hold; which of the two
occurs, if either, is not decided here.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_limitlogic.png}
\caption{The conditions of Sec.~\ref{ssec:limitE}, given the averaged condition
along the tuning. Bottom: inputs on reflected norms of packets under the
Wilson measure, none of them proved. Middle: lattice bounds; (M$_{\mathrm
s}$) is (RN) (Proposition~\ref{prop:limitEreflect}), and (G$_{\mathrm s}$)
is (RN) with factorial constants (Proposition~\ref{prop:limitErate}). Top:
what the bounds give in the limit (Theorems~\ref{thm:limitEsep}
and~\ref{thm:limitEtempered}, Corollaries~\ref{cor:limitEOS}
and~\ref{cor:limitEexact}). From the bottom row: Theorem~\ref{thm:limitEtwo}
and Proposition~\ref{prop:limitEtwotempered} for $n=2$,
Proposition~\ref{prop:limitEdomination} for every $n$,
Theorems~\ref{thm:limitErot} and~\ref{thm:limitEunique}. Crossed arrows
fail in examples: the two-point properties do not give (RN$_m$), $m\ge2$
(Proposition~\ref{prop:limitEthree}), and the bounds of the middle row do
not give (W$_{\mathrm s}$) (Proposition~\ref{prop:osobstruction}(a)).}\label{fig:limitlogic}
\end{figure*}

\begin{remark}\label{rem:limitEscope}
\emph{What is proved.} Given the averaged condition along the tuning,
Theorem~\ref{thm:limitEsep} turns (M$_{\mathrm s}$) into Schwinger
functions at separated points that are symmetric, invariant under the
translations and $B_4$, reflection positive in every coordinate direction,
with a Hamiltonian of gap $m_*$ in every coordinate direction and
exponential clustering in every direction; with the constants of
Proposition~\ref{prop:limitEnorm}(ii) they are nontrivial, and with
(W$_{\mathrm s}$) and (U$_{\mathrm s}$) they converge and are
$\mathrm O(4)$-invariant (Corollary~\ref{cor:limitEexact}). The averaged
condition enters only through Lemma~\ref{lem:limitElattice}(iii), that is,
through Corollary~\ref{cor:avggap}. For the two-point functions,
Theorem~\ref{thm:limitEtwo} and Corollary~\ref{cor:limitEtwo} reduce
(M$_{\mathrm s}$) for $n=2$ and nontriviality to (SD) and (NE), statements about
reflected norms of single packets under the Wilson measure. For the
rotations, Proposition~\ref{prop:limitEaniso} shows that the anisotropy of a
separated two-point kernel has no components of degree below four and the
angular profile $Y_4$ in degree four, and Theorem~\ref{thm:limitErot}
derives (W$_{\mathrm s}$) from (SB$_n$) and (RI$_n$); for the limit,
Theorem~\ref{thm:limitEunique} derives (U$_{\mathrm s}$) from
(MC$_{m_0}$) and (O$_{\mathrm s}$). For the test functions of~\cite{OS73},
Theorem~\ref{thm:limitEtempered} extends every $S_n$ whose separated moments
grow at most like a power of the inverse separation, and under
(G$_{\mathrm s}$) gives the linear growth condition of~\cite{OS75},
reflection positivity and clustering on $\mathcal S_0$
(Corollary~\ref{cor:limitEOS}); for $n=2$, (G$_{\mathrm s}$) is the rate
(SD$_{\mathrm p}$) in (SD) (Proposition~\ref{prop:limitEtwotempered}). For
every $n$, (G$_{\mathrm s}$) is (RN) with constants
$K_1^m(m!)^{\beta_1}(1+L)^{q_1m}\delta^{-p_1m}$
(Proposition~\ref{prop:limitErate}), and the inequality (GD) gives
(M$_{\mathrm s}$) from (SD) and (G$_{\mathrm s}$) from (SD$_{\mathrm p}$)
(Proposition~\ref{prop:limitEdomination}).

\emph{Which inputs are needed.} (M$_{\mathrm s}$) with constants that keep a
reflected correlation fixed is not implied by the averaged condition, by
Corollary~\ref{cor:limitEstrong}. (W$_{\mathrm s}$) is not implied by the
other properties: the Gaussian field of
Proposition~\ref{prop:osobstruction}(a) is invariant under translations and
$B_4$, reflection positive in the coordinate hyperplanes, has gap $ma_k$ in
every coordinate direction, satisfies (M) and hence (M$_{\mathrm s}$) by
Theorem~\ref{thm:ostree}(i), and the proofs above use the averaged condition
only through these properties, with $m$ in place of $m_*$. Its limit has
the continuous kernel $\kappa e^{-m\|x-y\|_1}$, so invariance under $R$ on
the separated pairs forces $\|Rz\|_1=\|z\|_1$ for $z\ne0$, and $G_S=B_4$.
The same example at two interleaved masses violates (U$_{\mathrm s}$), by
the argument of Proposition~\ref{prop:uniquelimit}(ii); it satisfies
(O$_{\mathrm s}$) and violates (MC$_{m_0}$) for every $m_0$
(Theorem~\ref{thm:limitEunique}(iii)). Products of independent copies of
the field are not Gaussian, have the same properties and $G_S=B_4$, and
violate (RI$_2$) (Proposition~\ref{prop:limitEproduct}). The normalisation
by $C_k(\sigma_0)$ does not fix the scale (Proposition~\ref{prop:limitEscale}).
The bounds (RN$_m$), $m\ge2$, are not implied by the two-point properties:
the fields of Proposition~\ref{prop:limitEthree}, bounded ones included, have
the invariance, the reflection positivity, gap $m$, (SD), (SD$_{\mathrm p}$),
(UV), (NE) and nonzero two-point limits, and violate (M$_{\mathrm s,n}$) for
every $n\ge3$ and (RN$_m$) for every $m\ge2$. Bounds at each order do not
give (G$_{\mathrm s}$): the fields of Proposition~\ref{prop:limitEfactorial}
satisfy (M$_{\mathrm s}$), (RN) and (SD$_{\mathrm p}$), with moment bounds
uniform in the separation, and their moments grow faster than
$K^n(n!)^\beta$ for all $K,\beta$.

\emph{Short-distance law.} The two-sided condition (AF), the lattice form of
the law $|x-y|^{-8}(\log\frac1{|x-y|})^{-\gamma}$ that asymptotic freedom
predicts with $\gamma=2$ (Remark~\ref{rem:limitEafpert}), gives
(M$_{\mathrm s,2}$), (SD$_{\mathrm p}$) with $p_0=4$, (SD), (UV) and (NE),
excludes trivial limits and fails in the strong-coupling range
(Theorem~\ref{thm:limitEaf}). It fixes $Z_k$ up to bounded factors, with
$Z_k\to\infty$ and $Z_k$ comparable to $\mathcal N_k(\varepsilon)^{-1/2}$
(Proposition~\ref{prop:limitEafscale}), it is consistent with a gap in
physical units and with (U$_{\mathrm s}$), and it implies neither
(W$_{\mathrm s}$) nor the exact law (AF$_\infty$)
(Proposition~\ref{prop:limitEafexample}). It is not proved for the Wilson
measure; the missing inequality is stated in
Remark~\ref{rem:limitEafstatus}.

\emph{Relation to Theorem~\ref{thm:srladder}.} Under the hypothesis of
Theorem~\ref{thm:transfer}, Corollary~\ref{cor:srladder} shows that, when
$C_k(0)>0$, (SR$_0$) fails at every spacing for the slice field of $\Phi$
or for that of $\Delta\Phi$. Nothing here
uses (SR$_0$): the positivity used is that of the Wilson measure for
products of packets with supports at distance at least $\varepsilon$ from
the reflection plane, that is, for functions of links at lattice distance at
least $\varepsilon/a_k-r$ from it, and $r\ge1$ for every nonconstant
$\Phi$. The nontriviality of Proposition~\ref{prop:limitEnorm}(ii) comes
from (M$_{\mathrm s}$) and the choice of $Z_k$, not from positivity at short
distance.

\emph{What is not proved.} (M$_{\mathrm s}$) for $n\ge3$ with the constants
of Proposition~\ref{prop:limitEnorm}(ii), equivalently the bounds (RN$_m$),
$m\ge2$, on reflected norms of products of separated packets
(Proposition~\ref{prop:limitEreflect}), which do not follow from the
two-point properties, reflection positivity and the gap
(Proposition~\ref{prop:limitEthree}), and the inequality (GD) that gives them
from (SD) (Proposition~\ref{prop:limitEdomination}); (SD), equivalently the spectral
condition (UV) (Proposition~\ref{prop:limitEsd}), which fails under a gap in
lattice units, is not implied by reflection positivity and a gap bounded
in physical units (Proposition~\ref{prop:limitEheavy}), is a bound in
physical units on the rate $\mathfrak E_k$ at which the largest reflected
norm decays (Proposition~\ref{prop:limitEenergy}), and follows from the
short-distance law (AF) (Theorem~\ref{thm:limitEaf}); (NE), which under (SD) is the
nontriviality of every limit (Proposition~\ref{prop:limitEne}) and the
condition (LM) that spatial momenta bounded in physical units carry a fixed
fraction of the largest reflected norm (Proposition~\ref{prop:limitElm}),
which follows from (SD) for $\U(1)$ (Corollary~\ref{cor:limitEabelian}) and
is not implied by (SD$_{\mathrm p}$), reflection positivity, the invariance
and a gap bounded above and below in physical units
(Proposition~\ref{prop:limitEflat});
(W$_{\mathrm s}$), and (SB$_n$), (RI$_n$), of which (SB$_2$) is a bound on
the axis and is not implied by the separated moment bounds
(Propositions~\ref{prop:limitEaxial} and~\ref{prop:limitEgauss}(b));
(U$_{\mathrm s}$), and (MC$_{m_0}$), of which the two halves hold separately
with different rates (Proposition~\ref{prop:limitEbracket}), and
(O$_{\mathrm s}$), equivalently (DS) (Proposition~\ref{prop:limitEdilate});
whether $\mathrm O(4)$ invariance of $S_2$
together with the other properties gives (W$_{\mathrm s}$); the rate
(G$_{\mathrm s}$) at coinciding points, equivalently (RN$_{\mathrm p}$)
(Proposition~\ref{prop:limitErate}), and its form (SD$_{\mathrm p}$) for
$n=2$, which with (M$_{\mathrm s}$) does not give (G$_{\mathrm s}$)
(Proposition~\ref{prop:limitEfactorial}); and the averaged condition along
the tuning. None of these is proved
here, and the mass gap of the continuum theory is not proved. The extension
of the $S_n$ to the test functions of~\cite{OS73} with the linear growth
condition of~\cite{OS75} is therefore proved only under (G$_{\mathrm s}$),
and it does not follow from the properties at separated points: the
two-point function of Proposition~\ref{prop:limitEnotempered}(ii) has those
that Corollary~\ref{cor:limitEtwo}(b) gives and is not tempered.
\end{remark}

\subsection{The conditional chain for every compact simple group}
\label{ssec:chainG}

The lattice gap of Theorem~\ref{thm:groups} holds for every compact simple
group in the range $N|\beta|<2\kappa_G/29$. The continuum chain from
Sec.~\ref{ssec:averaged} to Corollary~\ref{cor:limitEOS} is posed in the
setting of Sec.~\ref{ssec:averaged}, for any compact nontrivial
$G\subset\U(N)$ and any positive continuous class weight, but several of its
statements are proved for $\SU(2)$ or $\SU(N)$ only. This subsection lists
where a property of these groups enters, states the chain for every compact
simple group with each hypothesis named, and treats the statements that use
$\SU(2)$ or $\SU(N)$: the centre sectors, the strong-coupling range of the
averaged condition, the response of one link that the sharp quarter bounds
for $\SU(2)$, the obstruction at fixed cube size, and the holonomy flow.

Throughout, $G$, $N$, $\ip XY=-\Tr(XY)$, $\kappa_G$, $d=\dim G$,
$K=\kappa_G/(d-1)$ and $C_0(G)$ are as in Sec.~\ref{ssec:groups13}, the
inclusion $G\subset\U(N)$ is irreducible, as for every row of
Table~\ref{tab:groups}, and the Wilson measure of $\Lambda_L$ has the weight
$\varphi=e^{N\beta\ReTr(\cdot)}$, that is, $\beta_W=N^2\beta$. The centre
$Z(G)$ is finite, since $\g$ is simple, and $\widehat{Z(G)}$ is its group of
characters. Lemma~\ref{lem:wilsonZG} gives, for $N\beta\ge K$ and every
plaquette,
\begin{equation}\label{eq:chainGeps}
\varepsilon_G(\beta)=2\mu(N-\ReTr U_p)\le\frac{2}{N\beta}\Bigl(\frac d3\log
(N^2\beta)+C_0(G)\Bigr),
\end{equation}
since $N-\ReTr U_p=Ns_p$ and the plaquettes are equivalent under the
symmetries of $\Lambda_L$. This replaces Lemma~\ref{lem:bpflat}: for
$\SU(2)$ it reads $\mu(2-\Tr U_p)\le(\log\beta+5.71)/(2\beta)$.

\emph{Where the group enters.} Table~\ref{tab:chainG} lists the statements
of Secs.~\ref{ssec:averaged}--\ref{ssec:bpup} and~\ref{ssec:limitE}, the
property of $G$ that each proof uses, and its status for a general $G$. The
forest gauge, the plaquette blocks and the chart bounds do not enter the
chain: the averaged condition is posed without gauge fixing.

\begin{table*}[t]
\caption{The statements of the conditional chain, the property of the gauge
group used in their proofs, and their status for every compact simple group
$G$.}
\label{tab:chainG}
\raggedcells
\begin{ruledtabular}
\begin{tabular}{p{0.31\textwidth}p{0.33\textwidth}p{0.26\textwidth}}
Statement&Property of $G$ used&Every compact simple $G$\\
\colrule
Lemma~\ref{lem:avgspeed}, Theorem~\ref{thm:avgdecay}&locality of the
cube moves; $\ReTr U_p$ is not constant&as stated\\
Corollary~\ref{cor:avggap}, Theorem~\ref{thm:avgtransfer},
Proposition~\ref{prop:spatialflow}\textup{(iii)}&reflection positivity for
$\beta\ge0$~\cite{OSei78}; Appendix~\ref{app:transfer}&as stated\\
Propositions~\ref{prop:avgsup}, \ref{prop:bpscales},
\ref{prop:bpnoloc}, \ref{prop:bpsharp}, Theorem~\ref{thm:bpstrong},
Lemma~\ref{lem:bpstokes}&a bi-invariant metric; Haar measure&as stated\\
Corollary~\ref{cor:bpranges}\textup{(i)}, \textup{(ii)}&the sharp quarter on
$S^3$; the $\SU(3)$ bounds&part \textup{(iii)}, with $\kappa_G$;
Proposition~\ref{prop:modulusG}\\
Lemma~\ref{lem:bpflat}&$\SU(N)$; Haar density of $\SU(2)$&\eqref{eq:chainGeps}\\
Proposition~\ref{prop:bpcentre}, Definition~\ref{def:bploc}\textup{(b)},
Theorem~\ref{thm:bplocal}\textup{(i)}, \textup{(iv)}&the centre $\{\omega^jI\}$
of $\SU(N)$&Proposition~\ref{prop:bpcentreG}\\
Theorem~\ref{thm:bplocal}, other clauses; Lemma~\ref{lem:bpintegrated}&none
beyond Sec.~\ref{ssec:averaged}&as stated\\
Lemma~\ref{lem:bpcommute}, Theorem~\ref{thm:bpfixed},
Corollaries~\ref{cor:bpresponse}, \ref{cor:bpcharged},
\ref{cor:bpcoupling}&centre of $\SU(N)$; commuting pairs in $\SU(N)$&under
\textup{(CP)}, Proposition~\ref{prop:bpfixedG}; \textup{(CP)} fails for
$\mathrm{Sp}(n)$, $n$ even\\
Lemma~\ref{lem:bpflow}, Theorem~\ref{thm:bpneutral}&polar coordinates of
$\SU(2)$&Proposition~\ref{prop:bpflowG}\\
Theorem~\ref{thm:bpdescent}, Corollary~\ref{cor:bpdescent}&\textup{(B1)},
\textup{(B2)}&as stated\\
Lemma~\ref{lem:bpupcond}, Theorems~\ref{thm:bpup}, \ref{thm:bpuptower},
Corollaries~\ref{cor:bpuptuning}, \ref{cor:bpupseparate},
Proposition~\ref{prop:bpuphaar}&gauge invariance; translation invariance of
Haar measure&as stated\\
Sec.~\ref{ssec:limitE} except Corollary~\ref{cor:limitEstrong}&reflection
positivity and the transfer gap of Corollary~\ref{cor:avggap}&as stated\\
Corollary~\ref{cor:limitEstrong}&Corollary~\ref{cor:bpranges}\textup{(i)}&Corollary~\ref{cor:limitEstrongG}\\
\end{tabular}
\end{ruledtabular}
\end{table*}

\emph{Centre sectors.} For a direction $\nu$, $t\in\Z/L\Z$ and $z\in Z(G)$
let $Z^\nu_{t,z}$ multiply every link $(y,\nu)$ with $y_\nu=t$ by $z$ and
fix the other links; for $\SU(N)$, $Z^\nu_t=Z^\nu_{t,\omega I}$. For
$r=(r_0,\dots,r_3)\in\widehat{Z(G)}^4$ let $\mathcal A_r$ be the set of
$f\in\mathcal A_\C$ with $f\circ Z^\nu_{t,z}=r_\nu(z)f$ for all $\nu$, $t$
and $z$, and let $\mathrm{BP}_0(n,\varpi)$ be the inequality of
$\mathrm{BP}(n,\varpi)$ for the real $f\in\mathcal A_0$, $0$ the trivial
character. For $\SU(N)$ these are the objects of Sec.~\ref{ssec:bpweak}.

\begin{proposition}[centre sectors for every group]\label{prop:bpcentreG}
Statements \textup{(i)}--\textup{(v)} of Proposition~\textup{\ref{prop:bpcentre}}
hold for $G$, with $Z^\nu_{t,z}$ in place of $Z^\nu_t$, $r\in\widehat{Z(G)}^4$,
and the condition $f\circ Z^\nu_{t,z}=r_\nu(z)f$ in place of $f\circ Z^\nu
=\omega^{r_\nu}f$. Theorem~\textup{\ref{thm:bplocal}} holds with the clauses
for $\SU(N)$ read for $G$: $\mathrm{BP}(n,\varpi)$ implies
$\mathrm{BP}_0(n,\varpi)$, which implies $\mathrm{BP}_{\rm loc}(n,\varpi)$,
and in \textup{(iv)}, $h\in\mathcal A_0$. If $Z(G)=\{I\}$, then $\mathcal
A_0=\mathcal A_\C$ and $\mathrm{BP}_0(n,\varpi)$ is $\mathrm{BP}(n,\varpi)$.
\end{proposition}

\begin{proof}
The proof of Proposition~\ref{prop:bpcentre}(i) uses of $z$ only that it
commutes with every element of $G$: then every plaquette variable and the
density of $\gamma^0_{V_x}(\cdot\mid U)$ are unchanged, Haar measure is
invariant under multiplication by $z$, $Z^\nu_{t,z}$ commutes with the gauge
group, and $Z^\nu_{t,z}$ is invertible, with inverse $Z^\nu_{t,z^{-1}}$. In
(ii) the gauge transformation equal to $z^{-1}$ at the sites with $y_\nu=t+1$
and to $I$ elsewhere shows that $f\circ Z^\nu_{t,z}$ does not depend on $t$
for $f\in\mathcal A_\C$; write $Z^\nu_z$ for the induced map. The maps
$f\mapsto f\circ Z^\nu_z$ are unitary on $\mathcal A_\C$, commute with each
other, and $Z^\nu_zZ^\nu_{z'}=Z^\nu_{zz'}$, so they form a unitary
representation of the finite abelian group $Z(G)^4$. For (iii) put
\[
\Pi_rf=\frac1{|Z(G)|^4}\sum_{w\in Z(G)^4}\overline{r(w)}\,f\circ Z^0_{w_0}
\cdots Z^3_{w_3},
\]
with $r(w)=\prod_\nu r_\nu(w_\nu)$; the orthogonality of the characters of
$Z(G)^4$ makes the $\Pi_r$ orthogonal projections onto the $\mathcal A_r$
with $\sum_r\Pi_r=I$ and $\Pi_r\Pi_{r'}=0$ for $r\ne r'$, and by (i) they
commute with every $\mathcal P_x$. The proofs of (iv) and (v) and of the
clauses of Theorem~\ref{thm:bplocal} use only (i)--(iii) and the fact that
spectral projections of $\mathcal K$ commute with the $\Pi_r$. If
$Z(G)=\{I\}$, the only character is trivial.
\end{proof}

For the groups of Table~\ref{tab:groups} the centre is cyclic of order $N$
for $\SU(N)$, of order two for $\SO(2m)$, $\mathrm{Sp}(n)$ and $E_7$, of
order three for $E_6$, and trivial for $\SO(2m+1)$, $G_2$, $F_4$ and $E_8$;
for the last four groups every gauge-invariant function is neutral.

\emph{The chain for every group.} Let $a_k\to0$ be the lattice spacings of
Definition~\ref{def:limit}, $\varpi>0$, $\ell>0$ and $n_k\ge2$ integers with
$n_ka_k\le\ell$, $\beta_k\ge0$, and $\mathcal L_k$ infinite sets of even
integers $L\ge2n_k+4$.
\begin{enumerate}[label=\textup{(BP$_{\rm loc}^G$)},leftmargin=*]
\item For every $k$ and every $L\in\mathcal L_k$, $\mathrm{BP}_{\rm loc}(n_k,
\varpi)$ holds for the Wilson measure of $G$ on $\Lambda_L$ at $\beta_k$.
\end{enumerate}

\begin{theorem}[the conditional chain for every compact simple group]
\label{thm:chainG}
\textup{(a)} Each of the following implies \textup{(BP$_{\rm loc}^G$)}:
\textup{(a1)} $\mathrm{BP}(n_k,\varpi)$ on the same tori;
\textup{(a2)} $\mathrm{BP}_0(n_k,\varpi)$ on the same tori;
\textup{(a3)} $a_k=2^{-k}a_0$, $n_k=2^kn_0$, the sets $\mathcal L_k$ of
Corollary~\textup{\ref{cor:bpuptuning}}, and its hypotheses \textup{(H1)} and
\textup{(H2)} for block-spin maps of $G$, with $\varpi=\min(\varpi_0,1/C_A)
/\Gamma$.

\textup{(b)} Assume \textup{(BP$_{\rm loc}^G$)}. Every torus limit $\omega_k$
along $\mathcal L_k$ is invariant under the translations and $B_4$,
reflection positive, and its transfer matrix has gap at least
$16\varpi/(625e^2n_k)$ on $\Omega_k^\perp$. Every continuum limit of
$(\omega_k,O_k)$, and of $(\omega_k,O_k\circ\Phi_{s_k})$ for the spatial
flow of Proposition~\textup{\ref{prop:spatialflow}}, satisfies
$\sigma(H)\subset\{0\}\cup[m_*,\infty)$ with $m_*=16\varpi/(625e^2\ell)$,
and $0$ is a simple eigenvalue.

\textup{(c)} Assume \textup{(BP$_{\rm loc}^G$)}. For every field $\Phi$ as in
Sec.~\textup{\ref{ssec:limitE}} and constants $Z_k$, every lemma,
proposition, theorem and corollary of Sec.~\textup{\ref{ssec:limitE}} other
than
Corollary~\textup{\ref{cor:limitEstrong}} holds for $G$ under the
hypotheses stated in it; in particular Theorem~\textup{\ref{thm:limitEsep}}
under \textup{(M$_{\mathrm s}$)}, Proposition~\textup{\ref{prop:limitEnorm}},
and Theorem~\textup{\ref{thm:limitEtempered}}.

\textup{(d)} Assume \textup{(BP$_{\rm loc}^G$)}, \textup{(G$_{\mathrm s}$)},
\textup{(W$_{\mathrm s}$)} and \textup{(U$_{\mathrm s}$)}. Then the
conclusions of Corollary~\textup{\ref{cor:limitEOS}} hold for $G$: the
limits extend to $\mathcal S_0(\R^{4n})$, satisfy the linear growth
condition of~\cite{OS75} and the axioms of~\cite{OS73} of Euclidean
invariance, reflection positivity, symmetry and clustering, the
reconstructed Hamiltonian has $\sigma(H_0)\subset\{0\}\cup[m_*,\infty)$
and $\ker H_0=\C\Omega_0$, and for $C_k(0)>0$ and $Z_k=C_k(\sigma_0)^{-1/2}$
the limit is nontrivial.
\end{theorem}

\begin{proof}
The proofs cited below use of $G$ only the following:
(G1) $G\subset\U(N)$ is a compact group with Haar measure, and the weight
$e^{N\beta\ReTr(\cdot)}$ is a positive continuous class function;
(G2) for $\beta\ge0$ and even $L$ the Wilson measure is reflection positive
for reflections in planes through sites and bisecting
links~\cite{OSei78,Sei82}, which the proof of Corollary~\ref{cor:avggap}
uses in the setting of Sec.~\ref{ssec:averaged};
(G3) $\ReTr$ is not constant on $G$, since $\ReTr g=N$ only for $g=I$;
(G4) gauge invariance of the measures, the conditions (B1) and (B2), and the
invariance of Haar measure under translations. The straight-path map of
Sec.~\ref{ssec:bpblock} is a block-spin map of range one for every $G$.

(a) Part (a1) is Theorem~\ref{thm:bplocal}(i), whose first clause holds in
the setting of Sec.~\ref{ssec:averaged}, and (a2) is
Proposition~\ref{prop:bpcentreG}. For (a3), the proofs of
Lemma~\ref{lem:bpupcond}, Theorems~\ref{thm:bpup} and~\ref{thm:bpuptower}
and Corollary~\ref{cor:bpuptuning} use (G4) only, and give
$\mathrm{BP}(n_k,\varpi)$; (a1) applies.

(b) This is Theorem~\ref{thm:bplocal}(ii), (iii). Its proof uses
Lemma~\ref{lem:avgspeed}, which uses the locality of the cube moves only,
the bound $\varpi\le4$, which uses (G3), and the proofs of
Corollary~\ref{cor:avggap}, Theorem~\ref{thm:avgtransfer} and
Proposition~\ref{prop:spatialflow}(iii), which use (G1), (G2) and
Appendix~\ref{app:transfer}; the spatial flow is defined for a bi-invariant
metric on any compact $G$.

(c) By Remark~\ref{rem:limitEscope}, Sec.~\ref{ssec:limitE} uses the
averaged condition only through Lemma~\ref{lem:limitElattice}(iii), that is,
through the reflection positivity and the transfer gap of
Corollary~\ref{cor:avggap}, which (b) supplies. The remaining arguments
concern $\omega_k$, the field $\Phi$, its covariance under $B_4$ and the
translations, and Gaussian comparison fields, and contain no property of
$G$; the one statement that does, Corollary~\ref{cor:limitEstrong}, is
excluded.

(d) The proof of Corollary~\ref{cor:limitEOS} uses
Corollary~\ref{cor:limitEexact}, Theorems~\ref{thm:limitEsep}
and~\ref{thm:limitEtempered} and Proposition~\ref{prop:limitEnorm}(ii),
which hold for $G$ by (c).
\end{proof}

None of the hypotheses of Theorem~\ref{thm:chainG}(b)--(d) is proved for any
group along the continuum tuning: neither (BP$_{\rm loc}^G$) with
$n_ka_k\le\ell$, nor (H1) and (H2), nor (M$_{\mathrm s}$), (G$_{\mathrm s}$),
(W$_{\mathrm s}$), (U$_{\mathrm s}$). The theorem places the open inputs of
the continuum step in the same statements for every compact simple group.
At strong coupling the averaged condition holds for every group, and the
limits are trivial.

\begin{corollary}\label{cor:limitEstrongG}
Let $0\le N\beta_k\le\kappa_G/48$ for every $k$. Then
$\mathrm{BP}(2,\frac{21}{32})$ holds for the Wilson measure of $G$ on every
$\Lambda_L$ with $L\ge8$ even, so \textup{(BP$_{\rm loc}^G$)} holds with
$\varpi=\frac{21}{32}$, $n_k=2$ and $\ell=2a_0$; every torus limit has
transfer-matrix gap at least $m_{\mathrm{lat}}=21/(2500e^2)>1.13\cdot10^{-3}$
in lattice units, and for every $\Phi$ and every choice of $Z_k$ satisfying
\textup{(M$_{\mathrm s}$)} every limit of
Theorem~\textup{\ref{thm:limitEsep}} is trivial.
\end{corollary}

\begin{proof}
At $n=2$ Corollary~\ref{cor:bpranges}(iii) requires $N|\beta|<4\kappa_G/129$,
which holds since $129<192$, and gives
\[
\alpha_2=\frac{33N|\beta|}{4(\kappa_G-24N|\beta|)},
\]
increasing in $N|\beta|$ and equal to $\frac{33}{96}=\frac{11}{32}$ at
$N|\beta|=\kappa_G/48$. So $\mathrm{BP}(2,\frac{21}{32})$ holds on
$\Lambda_L$, $L\ge2n+4=8$, and $n_ka_k=2a_k\le2a_0$. By
Corollary~\ref{cor:avggap} with $q_2=\frac{625}{16}$ the gap is at least
$\varpi/(2e^2q_2)=8\varpi/(625e^2)=21/(2500e^2)$, and $e<2.7183$ gives
$2500e^2<18473$, so the gap exceeds $21/18473>1.13\cdot10^{-3}$.
Proposition~\ref{prop:limitEnorm}(iii) holds for $G$ by
Theorem~\ref{thm:chainG}(c), and applies.
\end{proof}

For $\SU(2)$ the range of Corollary~\ref{cor:limitEstrongG} is $\beta_W\le
\frac1{24}$, a third of the range $\beta_W\le\frac18$ of
Corollary~\ref{cor:limitEstrong}; the difference comes from the sharp
quarter.

\emph{The response of one link.} For $S\in M_N(\C)$ let $\nu_S$ be the
probability measure on $G$ with density proportional to $e^{\ReTr(SU)}$
with respect to Haar measure; given the other links, the law of a link
under the Wilson measure is $\nu_S$ with $S=N\beta$ times the sum of the six
staples. For $A\in M_N(\C)$ put
\[
\Lambda_S(A)=\sup_f\Cov_{\nu_S}\bigl(f,\ReTr(AU)\bigr),
\]
the supremum over the real $f$ on $G$ with $|f(U)-f(V)|\le\lVert U-V
\rVert_{\rm HS}$. This is the derivative of $\nu_{S+tA}(f)$ at $t=0$,
maximised over these $f$, so by the Kantorovich--Rubinstein duality
$W_1(\nu_S,\nu_{S'})\le\sup_{0\le t\le1}\Lambda_{S+t(S'-S)}(S'-S)$ for the
Hilbert--Schmidt distance. Moving one partner link by $\delta$ in this
distance moves one staple by $\delta$, so $C^0_{ee'}\le N|\beta|
\Lambda_G(6N|\beta|)$ for the Hilbert--Schmidt metric, where
\[
\Lambda_G(r)=\sup\bigl\{\Lambda_S(A):\lVert S\rVert_{\rm op}\le r,\
\lVert A\rVert_{\rm HS}=1\bigr\}.
\]
The sharp quarter (Theorem~\ref{q-thm:quarter}) computes $\Lambda_G$ for
$\SU(2)$; for a general group the following holds.

\begin{proposition}\label{prop:modulusG}
\textup{(i)} For $\lVert A\rVert_{\rm HS}=1$, $\Lambda_0(A)\le1/\sqrt d$,
and $\Lambda_0(e^{i\theta}A)\ge1/(2N)$ for some $\theta\in\R$; so
$1/(2N)\le\Lambda_G(0)\le1/\sqrt d$.

\textup{(ii)} For $0\le r<\kappa_G$, $\Lambda_G(r)\le1/(\kappa_G-r)$.

\textup{(iii)} For $G=\SU(2)$, $\Lambda_S(A)\le\frac12\lVert A\rVert_{\rm
HS}$ for all $S$ and $A$, with equality for some $A\ne0$ at $S=0$; so
$\Lambda_G(r)=\frac12$ for every $r\ge0$.
\end{proposition}

\begin{proof}
(i) Let $g(U)=\ReTr(AU)$ and $X_1,\dots,X_d$ an orthonormal basis of $\g$.
Since the inclusion is irreducible, $\sum_aX_a^2=-cI$ by Schur's lemma, and
taking traces, $cN=d$. With the left-invariant fields $\tilde X_af(U)=
\frac d{ds}f(Ue^{sX_a})|_{s=0}$, the Laplacian is $\Delta=\sum_a\tilde X_a^2$
and $\Delta g=\ReTr(AU\sum_aX_a^2)=-\frac dNg$. The $a$-th component of
$\nabla g$ is $\ReTr(AUX_a)$, the real Hilbert--Schmidt product of
$(AU)^*$ with $X_a$, so $|\nabla g|\le\lVert A\rVert_{\rm HS}=1$ and $g$ is
$1$-Lipschitz for the Hilbert--Schmidt distance. By Schur orthogonality,
$\int|\Tr(AU)|^2dU=\lVert A\rVert_{\rm HS}^2/N$ and $\int\Tr(AU)dU=0$, and
\[
\int g^2\,dU=\frac12\int|\Tr(AU)|^2dU+\frac12\operatorname{Re}\int\Tr(AU)^2
dU
\]
lies between $0$ and $1/N$. A function that is $1$-Lipschitz for the
Hilbert--Schmidt distance is $1$-Lipschitz for the geodesic distance, which
is larger, so $|\nabla f|\le1$ almost everywhere, and
\[
\Cov(f,g)=-\frac Nd\int f\Delta g=\frac Nd\int\ip{\nabla f}{\nabla g}\le
\frac Nd\Bigl(\int|\nabla g|^2\Bigr)^{1/2},
\]
with $\int|\nabla g|^2=-\int g\Delta g=\frac dN\int g^2\le\frac dN\cdot
\frac1N$; so $\Cov(f,g)\le1/\sqrt d$. Choose $\theta$ with $e^{2i\theta}
\int\Tr(AU)^2dU\ge0$; for $A'=e^{i\theta}A$ and $g'=\ReTr(A'U)$, $\int
g'^2\ge1/(2N)$, and $f=g'$ is admissible, so $\Lambda_0(A')\ge1/(2N)$.

(ii) Let $\lVert S\rVert_{\rm op}\le r$ and $V(U)=-\ReTr(SU)$. Along a
geodesic $e^{tX}U$ the second derivative of $V$ is $-\ReTr(SX^2U)$, whose
absolute value is at most
\[
\lVert S\rVert_{\rm op}\lVert X^2\rVert_1=\lVert S\rVert_{\rm op}|X|^2,
\]
so $\Ric_G+\Hess V\ge\kappa_G-r>0$. As in the proof of
Lemma~\ref{lem:bponelink}, $|\Cov_{\nu_S}(f,g)|$ is at most $\lVert\nabla f
\rVert_\infty\lVert\nabla g\rVert_\infty/(\kappa_G-r)$, and both gradients
are at most one for $\lVert A\rVert_{\rm HS}=1$.

(iii) Write $U=x_0I+x_1\mathbf i+x_2\mathbf j+x_3\mathbf k$ with $x\in S^3
\subset\R^4$, and $U'$ likewise with $x'$, so that $\lVert U-U'\rVert_{\rm
HS}=\sqrt2|x-x'|$ and $\ReTr(AU)=\ip wx$, where $w_a$ is the real Hilbert--Schmidt product of $A^*$
with the $a$-th basis matrix, of norm $\sqrt2$; hence $|w|\le\sqrt2\lVert A
\rVert_{\rm HS}$, with equality when $A^*$ is a real multiple of an element
of $\SU(2)$. Then $\nu_S=\nu_b$ in the notation of
Theorem~\ref{q-thm:quarter}, with $b\in\R^4$ defined by $\ReTr(SU)=\ip bx$,
and $f$ is $\sqrt2$-Lipschitz for the chordal distance of the unit sphere.
So, for $w\ne0$,
\[
\begin{split}
\Cov_{\nu_S}(f,\ip wx)&=\sqrt2|w|\Cov_{\nu_b}\bigl(f/\sqrt2,\ip{w/|w|}x
\bigr)\\
&\le\sqrt2|w|\,L(b,w/|w|)\le\tfrac12\lVert A\rVert_{\rm HS},
\end{split}
\]
with equality at $b=0$ for $A^*\in\R\,\SU(2)$ and $f=\sqrt2\ip{w/|w|}x$.
\end{proof}

Lemma~\ref{lem:bponelink} is the bound of Proposition~\ref{prop:modulusG}(ii)
with $r=6N|\beta|$, in the geodesic metric, and Corollary~\ref{cor:bpranges}(i)
rests on part (iii): $C^0_{ee'}\le N|\beta|\cdot\frac12=|\beta|$, uniformly
in $\beta$. Through Theorem~\ref{thm:bpstrong}, a bound $\Lambda_G(6N|\beta|)
\le\lambda$ gives $\mathrm{BP}(n,1-\alpha_n)$ with $\alpha_n<1$ for large $n$
whenever $18N|\beta|\lambda<1$. With $\lambda=1/(\kappa_G-6N|\beta|)$ this is
the range $N|\beta|<\kappa_G/24$ that Corollary~\ref{cor:bpranges}(iii)
reaches as $n\to\infty$; for $\SU(2)$, $\lambda=\frac12$ gives $|\beta|<
\frac1{18}$, that is $\beta_W<\frac29$, the range of
Corollary~\ref{cor:bpranges}(i). The analogue of the sharp quarter for $G$
is a bound $\lambda$ of the order of $\Lambda_G(0)\le1/\sqrt d$, uniform in
$r\le6N|\beta|$, which would give a range of order $\sqrt d$ in place of
$\kappa_G$. At $r=0$ the ratio of the bound of part (ii) to that of part (i)
is $\sqrt d/\kappa_G$, which is $2\sqrt{N^2-1}/N<2$ for $\SU(N)$ and
$4\sqrt{248}>62$ for $E_8$. The value of $\Lambda_G(r)$ for $r>0$ and $G\ne
\SU(2)$ is not determined here. The proof of Theorem~\ref{q-thm:quarter} uses
that $\SU(2)$ is the unit sphere of $\R^4$, on which $\nu_S$ is a von
Mises--Fisher law, and the harmonic extension of a Lipschitz function to the
ball; it is not extended here to other groups.

\emph{The obstruction at fixed cube size.} Theorem~\ref{thm:bpfixed} uses
the centre of $\SU(N)$ twice: the charged traces of Polyakov loops have
mean zero, and on commuting pairs some charged trace is bounded below.
For a general group the first part carries over whenever $Z(G)\ne\{I\}$,
and the second becomes a condition on $G$. Let $A=P_0$ and $B$ be the
Polyakov loops of directions $0$ and $1$ based at the site $0$, as in
Sec.~\ref{ssec:bpstrong}.
\begin{enumerate}[label=\textup{(CP)},leftmargin=*]
\item There are continuous $F_1,\dots,F_m:G\times G\to\C$ and $\ell>0$ such
that for every $k$: $F_k(gA'g^{-1},gB'g^{-1})=F_k(A',B')$; there are
$z,z'\in Z(G)$ and $\lambda_k\ne1$ with $F_k(zA',z'B')=\lambda_kF_k(A',B')$;
$|F_k|\le1$ and $|F_k(HA',H'B')-F_k(A',B')|\le\ell(\lVert H-I\rVert_{\rm op}
+\lVert H'-I\rVert_{\rm op})$; for all $g,A',B',H,H'\in G$. Moreover
$\sum_k|F_k(A',B')|^2>0$ for every commuting pair $(A',B')$.
\end{enumerate}
Under (CP), by compactness there are $c_F>0$ and $\eta_F>0$ with
$\sum_k|F_k(A',B')|^2\ge c_F$ whenever $\lVert A'B'A'^{-1}B'^{-1}-I
\rVert_{\rm HS}\le\eta_F$, as in the proof of Lemma~\ref{lem:bpcommute}.

\begin{proposition}\label{prop:bpfixedG}
Let $\beta\ge0$ and $n\ge2$.

\textup{(i)} If $Z(G)\ne\{I\}$, there is an irreducible unitary
representation $\sigma$ of $G$, of dimension $N_\sigma$, whose central
character is not trivial, and $\mathrm{BP}(n,\varpi)$ on $\Lambda_L$ implies
\[
\frac1{L^3}\sum_{y:\,y_0=0}\mu\bigl(\chi_\sigma(P_0)\overline{\chi_\sigma
(P_y)}\bigr)\le\frac{2N_\sigma^2n^2}{\varpi L^2},\quad\chi_\sigma=\Tr
\sigma.
\]

\textup{(ii)} Under \textup{(CP)}, for $N\beta\ge K$, $\mathrm{BP}(n,\varpi)$
on $\Lambda_{2n+4}$ implies
\[
\varpi\le2048\,n^4\varepsilon_G(\beta)\max\Bigl(\frac{m\ell^2}{c_F},
\frac1{\eta_F^2}\Bigr),
\]
with $\varepsilon_G(\beta)$ bounded by~\eqref{eq:chainGeps}; so along any
sequence with $n_k^4\log(N^2\beta_k)/\beta_k\to0$ no $\varpi>0$ satisfies
$\mathrm{BP}(n_k,\varpi)$ uniformly in the torus.

\textup{(iii)} $\SU(N)$ satisfies \textup{(CP)} with $F_{ab}=\Tr(A^aB^b)/N$,
$(a,b)\in I_N$, $m=N^2-1$ and $\ell=N-1$. $\mathrm{Sp}(n')\subset\U(2n')$
with $n'$ even does not satisfy \textup{(CP)}: there is a commuting pair at
which every function with the first two properties of \textup{(CP)}
vanishes. If $Z(G)=\{I\}$, no function satisfies the second property.
\end{proposition}

\begin{proof}
(i) Let $I\ne z\in Z(G)$. The inclusion $G\subset\U(N)$ is faithful and
irreducible, so $z$ acts as a scalar $\zeta\ne1$ and $\sigma$ may be the
inclusion; in general any irreducible $\sigma$ with $\sigma(z)\ne I$ serves.
The twist $Z^0_{0,z}$ preserves $\mu$ (Proposition~\ref{prop:bpcentreG}) and
maps $\chi_\sigma(P_y)$ to $\zeta_\sigma\chi_\sigma(P_y)$, $\zeta_\sigma\ne
1$, so $\mu(\chi_\sigma(P_y))=0$. The proof of Theorem~\ref{thm:bpfixed}(i)
applies to $g_y=\operatorname{Re}\chi_\sigma(P_y)$ and to the imaginary
parts, with $|\chi_\sigma|\le N_\sigma$ in place of $|\Tr|\le N$.

(ii) Let $L=2n+4\le4n$, $\varepsilon=\varepsilon_G(\beta)=\mu(\lVert U_p-I
\rVert_{\rm HS}^2)$, and $f$ the real or the imaginary part of some
$F_k(A,B)$. The twist that multiplies the links $(y,0)$ with $y_0=0$ by $z$
and the links $(y,1)$ with $y_1=0$ by $z'$ preserves $\mu$ and maps
$F_k(A,B)$ to $\lambda_kF_k(A,B)$, so $\mu(F_k(A,B))=0$.

If $V_x$ meets neither $A$ nor $B$, $\mathcal P_xf=f$. Otherwise the proof
of Theorem~\ref{thm:bpfixed}(ii) gives loops $A'$, $B'$ that avoid $V_x$,
a holonomy $\Gamma$, and $A=H_0\Gamma A'\Gamma^{-1}$, $B=H_1\Gamma
B'\Gamma^{-1}$ with $H_0,H_1\in G$ and $\lVert H_0-I\rVert_{\rm op}+
\lVert H_1-I\rVert_{\rm op}\le S_0+S_1$, the sum of $\lVert U_p-I
\rVert_{\rm op}$ over at most $2Ln$ plaquettes. By the invariance under
simultaneous conjugation, $F_k(\Gamma A'\Gamma^{-1},\Gamma B'\Gamma^{-1})=
F_k(A',B')$, a function of the links outside $V_x$, so $\lVert f-\mathcal
P_xf\rVert_2\le\ell\lVert S_0+S_1\rVert_2\le2\ell Ln\sqrt\varepsilon$. At most
$2Ln^3$ points $x$ have $V_x$ meeting $A\cup B$, so $\mathcal E_n(f)\le
8\ell^2L^3n\varepsilon$.

By Lemma~\ref{lem:bpstokes} the commutator of $A$ and $B$ is within
$\sum_p\lVert U_p-I\rVert_{\rm HS}$ of $I$, a sum over $L^2$ plaquettes,
so it exceeds $\eta_F$ with probability at most $L^2\sqrt\varepsilon/
\eta_F$, and $\sum_k\mu(|F_k(A,B)|^2)\ge c_F(1-L^2\sqrt\varepsilon/\eta_F)$.
As $\mu(F_k(A,B))=0$, one of the $2m$ functions $f$ has $\Var_\mu(f)\ge
c_F(1-L^2\sqrt\varepsilon/\eta_F)/(2m)$. If $L^2\sqrt\varepsilon\le\eta_F/
2$, $\mathrm{BP}(n,\varpi)$ gives $\varpi\le32m\ell^2L^3n\varepsilon/c_F
\le2048m\ell^2n^4\varepsilon/c_F$. Otherwise $\eta_F^2<4L^4\varepsilon\le
1024n^4\varepsilon$, and $\varpi\le2$ by Proposition~\ref{prop:bpscales}(ii)
gives $\varpi\le2048n^4\varepsilon/\eta_F^2$.

(iii) For $\SU(N)$, $F_{ab}$ is invariant under simultaneous conjugation;
for $(c,d)$ with $ac+bd\not\equiv0$ modulo $N$, $z=\omega^cI$ and $z'=
\omega^dI$ give $\lambda=\omega^{ac+bd}\ne1$; $|F_{ab}|\le1$; telescoping,
$\lVert(HA')^a-A'^a\rVert_{\rm op}\le a\lVert H-I\rVert_{\rm op}$, so
$\ell=N-1$; and Lemma~\ref{lem:bpcommute} gives the last property.

For $\mathrm{Sp}(n')=\{g\in\U(2n'):g^T\Omega g=\Omega\}$, $\Omega=
\bigl(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\bigr)$, $n'$ even, put
$A'=\operatorname{diag}(iI,-iI)$ and $B'=\operatorname{diag}(D,D)$ with
$D=\operatorname{diag}(I_{n'/2},-I_{n'/2})$. Both lie in $\mathrm{Sp}(n')$
and commute, and $Z(\mathrm{Sp}(n'))=\{\pm I\}$. The element $\Omega$ lies
in $\mathrm{Sp}(n')$ and exchanges the two diagonal blocks, so $\Omega A'
\Omega^{-1}=-A'$ and $\Omega B'\Omega^{-1}=B'$. With $Q$ the permutation
matrix that exchanges the two halves of $\{1,\dots,n'\}$, $q=
\operatorname{diag}(Q,Q)\in\mathrm{Sp}(n')$, $qA'q^{-1}=A'$ and $qB'q^{-1}
=-B'$. So $(A',B')$ is simultaneously conjugate to $(zA',z'B')$ for all
$z,z'\in\{\pm I\}$, and a function invariant under simultaneous
conjugation with $F(zA',z'B')=\lambda F(A',B')$, $\lambda\ne1$, has
$F(A',B')=\lambda F(A',B')=0$. If $Z(G)=\{I\}$, $F(zA',z'B')=F(A',B')$.
\end{proof}

For $\mathrm{Sp}(1)=\SU(2)$ the pair of Proposition~\ref{prop:bpfixedG}(iii)
does not exist, and (CP) holds. For $\mathrm{Sp}(n')$ with $n'$ even the
proof of Theorem~\ref{thm:bpfixed}(ii), (iii) fails at the variance bound
when the law of $(A,B)$ is near the orbit of $(A',B')$, and for
$\SO(2m+1)$, $G_2$, $F_4$ and $E_8$ there is no charged function at all.
Whether $\mathrm{BP}(n,\varpi)$ fails on $\Lambda_{2n+4}$ at weak coupling for
these groups, and whether (CP) holds for $\mathrm{Sp}(n')$ with $n'\ge3$
odd, $\SO(2m)$, $E_6$ and $E_7$, is not determined here. Part (i)
holds for every $G$ with nontrivial centre and has no content for the four
groups with trivial centre.

\emph{The holonomy flow.} Let $\chi$ be a smooth real class function on $G$
with $\chi(zW)=\chi(W)$ for $z\in Z(G)$, and define $J(W)\in\g$ by $\ip{J(W)}X
=\frac d{ds}\chi(e^{sX}W)|_{s=0}$. Put $\ell_0=\sup|\chi(W)-\chi(W')|/\lVert
W-W'\rVert_{\rm op}$, $\ell_1=\sup\lVert J(W)-J(W')\rVert_{\rm HS}/\lVert
W-W'\rVert_{\rm HS}$ and $D_\chi=\sup|\Delta\chi|$, all finite since $G$ is a
compact submanifold of $M_N(\C)$. On $G^E$ let $\mathcal V$ have the
component $L^{-1}J(P_b)U_{(b,0)}$ at the link $(b,0)$, with $P_b$ the
Polyakov loop of direction $0$ based at $b$, and vanish at the links of
the other directions; put $S=-N\beta\sum_p\ReTr U_p$, $H=\sum_p(N-\ReTr
U_p)$ and $\Theta=\mathcal VS-\operatorname{div}\mathcal V$. For $\SU(2)$
and $\chi(W)=-\frac12(\Tr W)^2$, $J(W)=\Tr W\cdot\frac12(W-W^*)$ is the field
of Sec.~\ref{ssec:bpneutral}, with $\ell_1\le4$ and $\Delta\chi=2(\Tr W)^2-2$.

\begin{proposition}[the holonomy flow for every group]\label{prop:bpflowG}
\textup{(i)} $J(gWg^{-1})=gJ(W)g^{-1}$, $J(W)$ commutes with $W$,
$J(zW)=J(W)$ for $z\in Z(G)$, and $J(z)=0$.

\textup{(ii)} $\mathcal VP_y=J(P_y)P_y$ and $\mathcal V\chi(P_y)=|J(P_y)|^2$
for every site $y$.

\textup{(iii)} $\operatorname{div}\mathcal V=\sum_{y:\,y_0=0}\Delta\chi(P_y)$.

\textup{(iv)} $|\mathcal VS|\le2N\beta\ell_1H$, and $\lVert\Theta\rVert_2\le
4\ell_1(M+2)+L^3D_\chi$ with $M=\log\mu(e^{N\beta H/2})$; for $N\beta\ge2K$,
$M\le6L^4(\frac d3\log\frac{N^2\beta}2+C_0(G))$.

\textup{(v)} $\mu(\mathcal Vh)=\mu(h\Theta)$ and $\mu(\mathcal Vh)^2\le
\Var_\mu(h)\lVert\Theta\rVert_2^2$ for every real $h$ of class $C^1$.

\textup{(vi)} If $N\beta\ge2K$, $n\ge2$, $L\ge2n+4$ is even and
$\mathrm{BP}_0(n,\varpi)$ holds on $\Lambda_L$, then
\[
\mu\bigl(|J(P_0)|^2\bigr)^2\le\frac{\ell_0^2L^3n\,\varepsilon_G(\beta)}
{\varpi}\,\lVert\Theta\rVert_2^2 .
\]
\end{proposition}

\begin{proof}
(i) Since $\chi$ is a class function and the metric is invariant under
$\operatorname{Ad}$, $\ip{J(gWg^{-1})}{X}=\ip{J(W)}{g^{-1}Xg}$, which is the
first identity. Conjugating by $e^{sX}$, $\chi(We^{sX})=\chi(e^{sX}W)$, and
$\chi(We^{sX})=\chi(e^{s\operatorname{Ad}_WX}W)$; so $\ip{J(W)}X=\ip{J(W)}
{\operatorname{Ad}_WX}$ for all $X$, and $J(W)$ is fixed by
$\operatorname{Ad}_{W^{-1}}$. The third identity follows from $\chi(e^{sX}zW)
=\chi(e^{sX}W)$. For $z$ central, $J(z)=gJ(z)g^{-1}$ for all $g$, so $J(z)$
lies in the centre of $\g$, which is zero.

(ii) The computation in the proof of Lemma~\ref{lem:bpflow}(i) uses only the
first identity of (i). Then $\mathcal V\chi(P_y)=\frac d{ds}\chi(e^{sJ(P_y)}
P_y)|_{s=0}=\ip{J(P_y)}{J(P_y)}$.

(iii) As in the proof of Lemma~\ref{lem:bpflow}(ii), the right translation
$U_e\mapsto W=U_eR$ carries the component at $e$ to $L^{-1}J(W)W$, which is
$L^{-1}$ times the gradient of $\chi$ for the bi-invariant metric; its
divergence for Haar measure is $L^{-1}\Delta\chi(W)$, and $W$ is a conjugate
of the loop through the initial site of $e$, so $\Delta\chi(W)=\Delta\chi
(P_y)$. Each of the $L^3$ loops has $L$ links.

(iv) The computation of Lemma~\ref{lem:bpflow}(iii) uses only the first
identity of (i) and gives $\mathcal V\ReTr U_p=L^{-1}\operatorname{Re}\Tr
(U_p\Delta_p)$ with $\Delta_p=J(P_b)-J(VP_{b+e_\nu}V^{-1})\in\g$ and
$\lVert\Delta_p\rVert_{\rm HS}\le\ell_1Q_\sigma$. Since $\operatorname{Re}
\Tr\Delta_p=0$, $|\operatorname{Re}\Tr(U_p\Delta_p)|\le\lVert U_p-I
\rVert_{\rm HS}\ell_1Q_\sigma$, and the Cauchy--Schwarz inequality over each
strip and $\lVert U-I\rVert_{\rm HS}^2=2(N-\ReTr U)$ give $|\mathcal VS|\le
2N\beta\ell_1H$. Put $X=N\beta H/2$, so $\mu(e^X)=e^M$; the inequality $X^2\le
M^2+(2M+2)e^{X-M}$ of that proof gives $\mu(X^2)\le(M+2)^2$, so $\lVert
\mathcal VS\rVert_2\le4\ell_1\lVert X\rVert_2\le4\ell_1(M+2)$, and $|
\operatorname{div}\mathcal V|\le L^3D_\chi$ by (iii). With $\phi(t)=\log\int
e^{-NtH}dU$, convexity gives $M=\phi(\beta/2)-\phi(\beta)\le\frac{N\beta}2
\mu_{\beta/2}(H)$, where $\mu_{\beta/2}$ is the Wilson measure at $\beta/2$,
and Lemma~\ref{lem:wilsonZG} at $\beta_W=N^2\beta/2\ge KN$ bounds
$\mu_{\beta/2}(H)$ by $6L^4N(\frac d3\log\frac{N^2\beta}2+C_0(G))/(N^2
\beta/2)$.

(v) This is the proof of Lemma~\ref{lem:bpflow}(iv).

(vi) Let $h=\chi(P_0)$, real and gauge invariant. The twist $Z^0_{0,z}$ maps
$P_0$ to $zP_0$, and $Z^\nu_{t,z}$, $\nu\ne0$, fixes it, so $h\in\mathcal
A_0$. As in the proof of Theorem~\ref{thm:bpneutral}(i), for each of the
$Ln^3$ points $x$ with $V_x$ meeting $P_0$ there is a loop $A'$ avoiding
$V_x$ with $P_0=H_0\Gamma A'\Gamma^{-1}$ and $\lVert H_0-I\rVert_{\rm op}\le
S_0$, a sum over at most $Ln$ plaquettes; then $|h-\chi(A')|=|\chi(H_0W)-
\chi(W)|\le\ell_0S_0$ with $W=\Gamma A'\Gamma^{-1}$, and $\mu((h-\mathcal
P_xh)^2)\le\ell_0^2L^2n^2\varepsilon_G(\beta)$. So $\mathcal E_n(h)\le
\ell_0^2L^3n\varepsilon_G(\beta)$, $\mathrm{BP}_0(n,\varpi)$ bounds $\Var_\mu
(h)$ by this over $\varpi$, and (v) with $\mathcal Vh=|J(P_0)|^2$ from (ii)
gives the claim.
\end{proof}

On $\Lambda_{2n+4}$, part (iv) gives $\lVert\Theta\rVert_2\le c_1n^4(\log
(N^2\beta)+c_2)$ with $c_1,c_2$ depending on $G$ and $\chi$ only, so
$\mathrm{BP}_0(n,\varpi)$ with a fixed $\varpi$ at $\beta\gg n^{12}\log^3\beta$
forces $\mu(|J(P_0)|^2)$ to zero: the law of the Polyakov loop concentrates
near the critical set of $\chi$, which contains $Z(G)$ by (i). For $\SU(2)$
and $\chi=-\frac12(\Tr W)^2$, $|J(W)|^2=\frac12(\Tr W)^2(4-(\Tr W)^2)$ and
$\ell_0\le4$, and (vi) reproduces Theorem~\ref{thm:bpneutral}(i) with
\eqref{eq:chainGeps} in place of Lemma~\ref{lem:bpflat}. For $\SU(2)$ every
admissible field vanishes on $\{\pm I\}\cup\{\Tr W=0\}$ (the discussion after
Theorem~\ref{thm:bpneutral}); for other groups the common critical set of
the admissible $\chi$ is not determined here. As for $\SU(2)$, a lower
bound on $\mu(|J(P_0)|^2)$ at weak coupling on $\Lambda_{2n+4}$ is not proved
for any $\chi$, so the failure of $\mathrm{BP}_0$ there is not proved for
any group.

\begin{remark}[what is proved for every group and what remains]
\label{rem:chainG}
Proved for every compact simple $G$: the conditional chain of
Theorem~\ref{thm:chainG}, with the hypothesis (BP$_{\rm loc}^G$) and, for
the Schwinger functions, (M$_{\mathrm s}$), (G$_{\mathrm s}$),
(W$_{\mathrm s}$) and (U$_{\mathrm s}$); the centre sectors for $Z(G)$
(Proposition~\ref{prop:bpcentreG}); the averaged condition
$\mathrm{BP}(2,\frac{21}{32})$ for $N\beta\le\kappa_G/48$ and the
triviality of the limits there (Corollary~\ref{cor:limitEstrongG});
two-sided bounds on the response of one link at $S=0$ and the
Bakry--\'Emery bound for $\lVert S\rVert_{\rm op}<\kappa_G$
(Proposition~\ref{prop:modulusG}); the obstruction at fixed cube size under
(CP), which holds for $\SU(N)$ and fails for $\mathrm{Sp}(n')$ with $n'$
even (Proposition~\ref{prop:bpfixedG}); the holonomy flow for every
centre-invariant class function (Proposition~\ref{prop:bpflowG}). Not
proved: the hypotheses of Theorem~\ref{thm:chainG} along the tuning for any
group; an analogue of the sharp quarter, a bound on $\Lambda_G(r)$ of the
order of $\Lambda_G(0)$, for any $G\ne\SU(2)$; (CP) for the groups other
than $\SU(N)$ and $\mathrm{Sp}(n')$, $n'$ even; any obstruction at fixed
cube size for the groups with trivial centre; and the mass gap.
\end{remark}

\section{Block averages}\label{sec:blocks}

Proposition~\ref{prop:gaussforest} locates the failure of (D) in the
quadratic approximation: gauge transformations constant on the lines of $F$
move the whole cube and change few links outside it. By
Proposition~\ref{prop:gaussevery} every gauge fixed on an invariant forest
fails in the same way, through the constant fields. This section takes
up the programme of the report~\cite{Loc26} of the third author, which keeps
the cube condition but changes the gauge and conditions the cube on block
averages of the field, as in Ba{\l}aban's renormalisation
group~\cite{Bal84a,Bal85a}. The natural block averages of the line field
leave one class of lines invisible and fail at every size
(Proposition~\ref{prop:invisible}). In a gauge whose fixed links are trees
inside blocks of side two, the averages over whole blocks remove every zero
mode, the constrained quadratic form has a gap that does not depend on the
volume (Theorem~\ref{thm:blockgap}), and the constrained cube condition holds
at every coupling once the cube is large (Theorem~\ref{thm:constrainedcube}).
Integrating out one scale bounds the cube coefficients by the constrained
ones plus those of the averages (Corollary~\ref{cor:compose}), and the
averages carry the coarse quadratic form at every scale up to a factor
between $1$ and $256$, through forms that are local uniformly in the scale
(Proposition~\ref{prop:effective} and Theorems~\ref{thm:effectiveupper}
and~\ref{thm:effectivelocal}), and the constrained cube condition holds at
every scale with one cube side (Theorem~\ref{thm:constrainedscales}). For the group-valued links themselves,
the straight paths between block roots satisfy a coercivity bound for all
fields but do not compose, a continuous covariant map cannot treat the
transverse positions alike, and a cut-off of Ba{\l}aban's averaging operation
is coercive for all fields and agrees with the block averages to first
order (Sec.~\ref{ssec:pathblocks}). It composes across all scales on fields
of small curvature for every compact group (Sec.~\ref{ssec:scales}), and
under the $\SU(2)$ Wilson measure the fields that are not small form
clusters of vanishing physical size (Sec.~\ref{ssec:largefields}).

\subsection{Block-constrained cubes}\label{ssec:constrained}

In this subsection everything concerns the quadratic approximation: real
fields $\varphi$ on links, $(d\varphi)_p$ the signed sum around the plaquette
$p$, and $(dh)_{(x,\mu)}=h(x)-h(x+e_\mu)$ for a function $h$ on sites.

\begin{proposition}[\cite{Loc26}]\label{prop:invisible}
In the setting of Proposition~\ref{prop:gaussforest}, condition the cube in
addition on any family of the face averages
\[
V^{\mathrm{face}}_{y,\mu}(\varphi)=\frac18\sum_{x}\bigl(\varphi_{(x,\mu)}
+\varphi_{(x+e_\mu,\mu)}\bigr),
\]
where $x$ runs over the eight sites of the block $2y+\{0,1\}^4$ with
$x_\mu=2y_\mu$. Then $\sum_{c\in C_I}K_c\ge12N_n$ for the twelve classes
\[
\begin{split}
C_I=\{&(0111,\mu),(1111,\mu),(0111+e_\mu,\mu),(1111+e_\mu,\mu)\\
&:\mu=1,2,3\},
\end{split}
\]
written as residue of the base and direction. Hence $K_c\ge N_n$ for some
class, and the constrained condition fails for every $\alpha<1$, at every
even $n$ and every $b$.
\end{proposition}

\begin{proof}
By Table~\ref{tab:sigma}, $\sigma(0111)=\sigma(1111)=0$, so the lines of $F$
through the sites with $x_1,x_2,x_3$ odd have direction $0$; call them
invisible. Let $\ell$ be one of them and $h_\ell$ its indicator. The sum of
$dh_\ell$ along a path of length two from $x$ is $h_\ell(x)-h_\ell(x+2e_\mu)$.
For $\mu\ne0$ both end points have even $\mu$-coordinate and are off $\ell$;
for $\mu=0$ they have the same transverse coordinates and are both on $\ell$
or both off it. So $dh_\ell$ changes no face average, and the translation
argument of Proposition~\ref{prop:gaussforest} applies to the constrained
laws: $\sum_{i\in V}|(dh_\ell)_i|\le\sum_{j\notin V}C_{V,j}|(dh_\ell)_j|$. An
active link $e=(x,\mu)$ has $|(dh_\ell)_e|=1$ for at most one invisible
$\ell$, since its two ends lie on different lines and both cannot be
invisible (for $\mu\ne0$ they differ in the coordinate $\mu$, and for $\mu=0$
the link would lie in $F$). It has one such $\ell$ exactly when its base or
its end has residue $0111$ or $1111$, which by Table~\ref{tab:sigma} are the
classes of $C_I$: the six classes with base residue $0111$ or $1111$ and
direction $\mu\ne0$, and the six with base residue $r+e_\mu$, $r\in\{0111,
1111\}$, whose directions $\mu$ differ from $\sigma(r+e_\mu)$ (for instance
$\sigma(0011)=3\ne1$). Summing over the invisible lines gives $12N_n\le
\sum_{c\in C_I}K_c$.
\end{proof}

\begin{definition}\label{def:blockgauge}
The blocks are $B(y)=2y+\{0,1\}^4$, $y\in\Z^4$, and $o=x\bmod2$ is the offset
of a site. A link $(x,\mu)$ is a \emph{tree link} if $o_\mu=0$ and $o_\nu=0$
for every $\nu>\mu$, and \emph{active} otherwise; fields vanish on tree
links. For a coarse link $(y,\mu)$ the \emph{block average} is
\[
V_{y,\mu}(\varphi)=\frac1{16}\sum_{x\in B(y)}\bigl(\varphi_{(x,\mu)}+
\varphi_{(x+e_\mu,\mu)}\bigr),
\]
the mean of $\varphi$ summed along the sixteen paths of length two in the
direction $\mu$ that start in $B(y)$.
\end{definition}

\begin{lemma}\label{lem:blocktree}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The fifteen tree links of a block form a spanning tree of its sixteen
sites. Each block carries $49$ active links: the $17$ active links inside
it, with $o_\mu=0$, and the $32$ links with $o_\mu=1$, which join $B(y)$ to
$B(y+e_\mu)$.
\item If $dh$ vanishes on the tree links, $h$ is constant on every block,
and $V_{y,\mu}(\varphi+dh)=V_{y,\mu}(\varphi)+h_{B(y)}-h_{B(y+e_\mu)}$.
\item With $S^\mu_y=\sum_{x\in B(y),\,o_\mu=0}\varphi_{(x,\mu)}$,
\[
V_{y,\mu}(\varphi)=\frac18\sum_{x\in B(y),\,o_\mu=1}\varphi_{(x,\mu)}
+\frac1{16}\bigl(S^\mu_y+S^\mu_{y+e_\mu}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A tree link of direction $\mu$ has $o_\mu=0$ and stays in its block;
there are $2^\mu$ of them for each $\mu$, fifteen in all. From any site,
the tree links of direction $3$ lead to $o_3=0$, then those of direction $2$
to $o_2=0$, and so on to the corner, so the tree links connect the sixteen
sites, and fifteen edges connecting sixteen vertices form a tree. Of the
$64$ links with base in the block, the $32$ with $o_\mu=0$ stay inside it.
(ii) $h$ is constant along the edges of a spanning tree. The path of length
two from $x\in B(y)$ ends at $x+2e_\mu\in B(y+e_\mu)$, and the sum of $dh$
along it is $h(x)-h(x+2e_\mu)$. (iii) The path from $x$ consists of
$(x,\mu)$ and $(x+e_\mu,\mu)$; a link with $o_\mu=1$ is the second link of
one path and the first of another, and the links of $S^\mu_{y+e_\mu}$ are the
second links of the paths that start with $o_\mu=1$.
\end{proof}

By (ii) the residual gauge freedom is the coarse gauge group, which acts on
the block averages as on the links of the coarse lattice. Let $W$ be a set
of blocks and let $\Phi_W$ be the space of finitely supported real $\varphi$
on the active links with base in $\bigcup W$, with $V_{y,\mu}(\varphi)=0$ for
every $y\in W$ and every $\mu$. Write $Q(\varphi)=\sum_p(d\varphi)_p^2$ over
all plaquettes, $\varphi$ being zero off its support.

\begin{theorem}\label{thm:blockgap}
For every set of blocks $W$ and every $\varphi\in\Phi_W$,
\[
\sum_e\varphi_e^2\le52\,Q(\varphi).
\]
\end{theorem}

\begin{proof}
\emph{Inside a block.} Let $e=(x,\mu)$ be an active link with $o_\mu=0$, and
let $\nu_1>\dots>\nu_k$ be the directions above $\mu$ in which $o$ equals one;
$1\le k\le3$. Put $x_0=x$ and $x_i=x_{i-1}-e_{\nu_i}$. The plaquette $p_i$ at
$x_i$ in the plane $\{\mu,\nu_i\}$ has the links $(x_i,\mu)$, $(x_{i-1},\mu)$
and the tree links $(x_i,\nu_i)$, $(x_i+e_\mu,\nu_i)$, whose offsets vanish in
$\nu_i$ and above it; and $(x_k,\mu)$ is a tree link. Hence $\varphi_e=\pm
(d\varphi)_{p_1}\pm\dots\pm(d\varphi)_{p_k}$ and $\varphi_e^2\le k\sum_i
(d\varphi)_{p_i}^2$. The plaquette at $x'$ in the plane $\{\mu,\nu\}$ is used
only by the links $(x'+e_\nu+\sum_{\rho\in R}e_\rho,\mu)$ with $R\subset\{\nu+1,
\dots,3\}$, each with $k=c+1+|R|$, where $c$ is the number of ones of the
offset of $x'$ strictly between $\mu$ and $\nu$. Its total weight
$2^{3-\nu}(c+1)+(3-\nu)2^{2-\nu}$ is at most $8$, the value at $\mu=0$,
$\nu=1$. So the sum $I$ of $\varphi_e^2$ over the active links inside the
blocks is at most $8Q_{\rm in}$, where $Q_{\rm in}$ is the sum over the
plaquettes inside a block.

\emph{Between blocks.} Fix $y\in W$ and $\mu$, and label the eight links
$(x,\mu)$, $x\in B(y)$, $o_\mu=1$, by the transverse offset $a\in\{0,1\}^3$.
If $a$ and $a'$ differ in the coordinate $\nu$, with $o_\nu=0$ at $a$, the
plaquette at $x$ in the plane $\{\mu,\nu\}$ contains these two links,
$(x,\nu)$ in $B(y)$ and $(x+e_\mu,\nu)$ in $B(y+e_\mu)$, the last two inside
their blocks. So $\varphi_a-\varphi_{a'}=\pm(d\varphi)_p\pm\psi\pm\psi'$ with
$\psi,\psi'$ inside blocks, and these twelve face plaquettes correspond to the
twelve edges of the cube $\{0,1\}^3$. By Lemma~\ref{lem:blocktree}(iii) and
$V_{y,\mu}(\varphi)=0$, the mean of the $\varphi_a$ is $m=-(S^\mu_y+
S^\mu_{y+e_\mu})/16$, so $8m^2\le\frac12$ times the sum of the squares of the
sixteen links of $S^\mu_y$ and $S^\mu_{y+e_\mu}$. The Laplacian of the graph
$\{0,1\}^3$ has smallest nonzero eigenvalue $2$, so
\[
\begin{split}
\sum_a\varphi_a^2&=8m^2+\sum_a(\varphi_a-m)^2\\
&\le8m^2+\frac32\sum_{\rm edges}\bigl((d\varphi)_p^2+\psi^2+\psi'^2\bigr).
\end{split}
\]
Summed over $y\in W$ and $\mu$, a link $(z,\nu)$ inside a block occurs as
$\psi$ or $\psi'$ once for each $\mu\ne\nu$ (as $\psi$ if $o_\mu=1$, as
$\psi'$ of the face of the block below if $o_\mu=0$) and in two of the sums
$S^\nu$, so it receives weight at most $3\cdot\frac32+2\cdot\frac12=
\frac{11}2$. The face plaquettes are distinct and lie in no block, so the
links between blocks contribute at most $\frac32Q_{\rm face}+\frac{11}2I$,
and
\[
\sum_e\varphi_e^2\le\frac{13}2I+\frac32Q_{\rm face}\le52\,Q_{\rm in}+
\frac32Q_{\rm face}\le52\,Q(\varphi).\qedhere
\]
\end{proof}

The constant $52$ is not sharp. A certificate of one of us (T.~Romanov)
lowers it to within one part in a thousand of the bulk value; it rests on
a computation, and no result of the paper uses it.

\begin{remark}[a computation, used by no theorem]\label{rem:blockgapsharp}
Let $c=\frac{537}{5000}$, and let $S(y)=B(y)\cup B(y+e_0)\cup\dots\cup
B(y+e_3)$, whose active links number $5\cdot49=245$. The certificate of
T.~Romanov consists of $196$ rational numbers $l_{\mu,b}$, $\mu=0,\dots,3$,
indexed by the $49$ active links $b$ of a block, and a rational symmetric
matrix $G$ of size $245$ on the active links of $S(0)$. With
$L_{y,\mu}(\varphi)=\sum_bl_{\mu,b}\varphi_{(y,b)}$, where $(y,b)$ is the
link $b$ of $B(y)$, and $G_y$ the translate of $G$ to $S(y)$, these are
stated to satisfy the identity of quadratic forms in finitely supported
$\varphi$
\begin{equation}\label{eq:blockgapcert}
Q(\varphi)-c\sum_e\varphi_e^2-\sum_{y,\mu}V_{y,\mu}(\varphi)L_{y,\mu}
(\varphi)=\sum_yG_y(\varphi|_{S(y)}),
\end{equation}
and $G$ is positive definite. Both sides of~\eqref{eq:blockgapcert} are
invariant under translations by $2\Z^4$, so the identity amounts to finitely
many equalities of coefficients, one for each pair of active links of
$B(0)$ and of a block near it. Granted these, take $\varphi\in\Phi_W$. If
$y\in W$ then $V_{y,\mu}(\varphi)=0$; if $y\notin W$ then $\varphi$ vanishes
on the links with base in $B(y)$, so $L_{y,\mu}(\varphi)=0$. Every term of
the middle sum vanishes, and
\[
\sum_e\varphi_e^2\le\frac{5000}{537}\,Q(\varphi)=9.31098\ldots\,Q(\varphi)
\]
for every set of blocks $W$ and every $\varphi\in\Phi_W$. On a periodic
lattice of even side both sides of~\eqref{eq:blockgapcert} are the
periodisations of the same forms, so the same holds there.

The certificate was found by semidefinite programming and rounded to
rationals: the $l_{\mu,b}$ have denominators dividing $2^{24}$ and the
entries of $G$ the denominator $2^{30}\cdot5^5$. The coefficient identity
of~\eqref{eq:blockgapcert} and the positivity of all $245$ leading
principal minors of the integer matrix $2^{30}5^5G$ are checked by
computer in exact arithmetic, not by hand: by the program of T.~Romanov
and independently by our program in the archive, which rebuilds the four
forms from Definition~\ref{def:blockgauge} alone. With $W$ the set of all
blocks the best constant is the inverse of the Bloch value $0.1074878$
quoted below, that is $9.3034$, so $\frac{5000}{537}$ is within $0.09$ per
cent of it; the semidefinite optimum for this window and this class of
multipliers is $c^*=0.107488$. These floating-point values are not used.
The results of the paper are stated with $52$, which is proved by hand
(Theorem~\ref{thm:blockgap}); with the computation, those that use only
Theorem~\ref{thm:blockgap} would hold with $52$ replaced by
$\frac{5000}{537}$. No result of the paper uses this remark.
\end{remark}

With $W$ all blocks the bound extends to $\ell^2$, so the block-constrained
quadratic form on $\Z^4$ has a spectral gap at least $\frac1{52}$; it removes
in particular the four flat connections that are zero modes of the
unconstrained form. In the Bloch decomposition the exact gap is
$0.10748776948684\dots$, attained at the momentum $(0,\pi,\pi,\pi)$, a
floating-point value computed in~\cite{Loc26} and reproduced in the archive;
the theorem does not use it. The cube conditions now take the following
form. Let $n$ be even, $V$ the active links with base in $[0,n)^4$, $W$ its
blocks, and for an exterior $\eta$ and values $v=(v_{y,\mu})_{y\in W}$ let
$\gamma^{\rm c}_V(\cdot\mid\eta,v)$ be the law on $\R^V$ with density
proportional to $\exp(-\frac b2\sum_{p\cap V\ne\emptyset}(d\varphi)_p^2)$ on
the affine set $\{V_{y,\mu}(\varphi)=v_{y,\mu}\}$, with $\varphi=\eta$ off $V$.
Define $C^{\rm c}_{V,j}$, $K^{\rm c}_c$ and $D_{\rm c}(n,\alpha)$ as $C_{V,j}$,
$K_c$ and $D(n,\alpha)$, with $v$ held fixed and the $49$ classes of active
links modulo two.

\begin{lemma}\label{lem:saddle}
Let $H\ge0$ be symmetric on $\R^m$ with $\|H\|\le h$, let $B:\R^m\to\R^k$ with
$BB^\top\ge\beta>0$ and $\langle x,Hx\rangle\ge a|x|^2$ on $\ker B$, and
$s>0$. Then $K=\bigl(\begin{smallmatrix}H&sB^\top\\sB&0\end{smallmatrix}
\bigr)$ is invertible, and the solution of $K(x,y)=(f,g)$ has
$|x|\le(|f|+h|x_1|)/a+|x_1|$ with $|x_1|\le|g|/(s\sqrt\beta)$, and $|y|\le
(|f|+h|x|)/(s\sqrt\beta)$.
\end{lemma}

\begin{proof}
Put $x_1=B^\top(BB^\top)^{-1}g/s$, so $sBx_1=g$ and $|x_1|\le|g|/(s\sqrt
\beta)$. On $\ker B$ the compression of $H$ is at least $a$, so there is a
unique $x_0\in\ker B$ with $Hx_0-f+Hx_1\perp\ker B$, and $a|x_0|\le|f|+h
|x_1|$. Then $f-H(x_0+x_1)$ lies in $(\ker B)^\perp=\operatorname{ran}B^\top$,
and $y=(BB^\top)^{-1}B(f-Hx)/s$ solves $sB^\top y=f-Hx$. For $f=g=0$ the
construction gives zero, so $K$ is injective.
\end{proof}

\begin{lemma}[Combes--Thomas~\cite{CT73}]\label{lem:combes}
Let $K$ be an invertible symmetric matrix indexed by a finite set $X$, with
$\|K^{-1}\|\le M_0$ and $\sum_b|K_{ab}|\le S$ for every $a$, and let
$d:X\to\R$ satisfy $|d(a)-d(b)|\le1$ whenever $K_{ab}\ne0$. If $(e^\lambda-1)
SM_0\le\frac12$, then $\|e^{\lambda d}K^{-1}e^{-\lambda d}\|\le2M_0$.
\end{lemma}

\begin{proof}
$e^{\lambda d}Ke^{-\lambda d}=K+E$ with $|E_{ab}|\le(e^\lambda-1)|K_{ab}|$,
so $\|E\|\le(e^\lambda-1)S$ by the Schur test, $\|K^{-1}E\|\le\frac12$, and
$(K+E)^{-1}=(1+K^{-1}E)^{-1}K^{-1}$ has norm at most $2M_0$.
\end{proof}

\begin{theorem}\label{thm:constrainedcube}
For every $b>0$, every even $n$ and every exterior link $j$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\gamma^{\rm c}_V(\cdot\mid\eta,v)$ is a Gaussian law whose covariance
depends on neither $\eta$ nor $v$ and whose mean is affine in $(\eta,v)$, and
$C^{\rm c}_{V,j}=\|u_j\|_1$, where $u_j\in\R^V$ is the change of the mean when
$\eta_j$ increases by one; $u_j$ does not depend on $b$;
\item $\sum_{e\in V}e^{2\lambda_0d(e)}u_j(e)^2\le3500^2$ and $\|u_j\|_1\le
10^{14}$, where $\lambda_0=2.4\cdot10^{-5}$ and $d(e)$ is the $\ell^\infty$
distance between the midpoints of $e$ and $j$;
\item $D_{\rm c}(n,\alpha)$ holds for every $\alpha\in(0,1)$ and every even
$n\ge2\cdot10^{15}/\alpha$, at every $b>0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $H$ be the matrix of $\sum_{p\cap V\ne\emptyset}(d\varphi)_p^2$ on
$\R^V$ and $B$ that of the averages $V_{y,\mu}$, $y\in W$, restricted to
$V$. By Theorem~\ref{thm:blockgap} with this $W$, $H\ge\frac1{52}$ on $\ker
B$, so the density is that of a non-degenerate Gaussian on the affine set,
its covariance is $b^{-1}$ times the inverse of $H$ on $\ker B$, and its mean
$m$ minimises the quadratic form on the affine set. The mean is affine in
$(\eta,v)$, and two exteriors that differ at $j$ give translates by $u_j$,
which minimises $Q(u+\delta_j)$ subject to $B u=g$, $g$ being minus the
coefficients of $j$ in the averages. The translation argument of
Proposition~\ref{prop:gaussforest} gives $C^{\rm c}_{V,j}=\|u_j\|_1$.

(ii) The pair $(u_j,y)$, with $y$ the Lagrange multipliers, solves
$K(u_j,y)=(f,sg)$ with $K$ as in Lemma~\ref{lem:saddle}, $s=96$ and $f=
-\sum_{p\ni j}(d\delta_j)_p\,d_p|_V$, where $d_p|_V$ is the row of the
plaquette $p$ restricted to $V$. Each link lies in six plaquettes of four
links, so the row sums of $|H|$ are at most $24$ and $h\le24$; $|f|\le
6\sqrt3$; and $|g|\le\frac1{16}$, since an exterior link enters at most one
average of $W$, with weight $\frac1{16}$. By Lemma~\ref{lem:blocktree}(iii)
each average has squared norm at least $8\cdot\frac1{64}=\frac18$, two
averages share links only if they are $(y,\mu)$ and $(y\pm e_\mu,\mu)$, and
then their inner product is at most $8\cdot\frac1{256}=\frac1{32}$; so $BB^\top
\ge\frac1{16}$ by Gershgorin's theorem. With $a=\frac1{52}$,
Lemma~\ref{lem:saddle} gives $\|K^{-1}\|\le M_0=105$. The rows of $K$ have
absolute sums at most $S=\max(24+\frac{96}8,96\cdot2)=192$, because an
average has eight coefficients $\frac18$ and sixteen of $\frac1{16}$ and a
link enters averages with total weight at most $\frac18$. Index the rows of
$B$ by the centre $2y+\frac12(1,1,1,1)+e_\mu$ of the two blocks of the
average and put $d$ equal to the $\ell^\infty$ distance to the midpoint of
$j$. Links of one plaquette, and an average and its links, are within
distance one, so Lemma~\ref{lem:combes} applies with $\lambda=\log(1+
1/40320)>\lambda_0$, and
\[
\sum_ee^{2\lambda d(e)}u_j(e)^2\le\bigl(2M_0e^\lambda(|f|+s|g|)\bigr)^2
\le3500^2,
\]
since $f$ and $g$ live at distance at most one from $j$. At most
$4(64k^3+16k)$ links have their base at $\ell^\infty$ distance $k\ge1$ from
the base of $j$, and their midpoints are at distance at least $k-1$, so
Cauchy--Schwarz gives
\[
\|u_j\|_1^2\le3500^2\cdot4e^{2\lambda}\Bigl(1+\sum_{k\ge1}(64k^3+16k)
e^{-2\lambda k}\Bigr)\le(10^{14})^2 .
\]

(iii) $C^{\rm c}_{V_x,j}=0$ unless $j$ shares a plaquette with $V_x$ or
enters an average of $V_x$, which forces the base $z$ of $j$ into
$x+[-1,n+1]^4$, while $z\notin x+[0,n)^4$ when $j\notin V_x$. For each
coordinate at most $\frac n2+2$ even $x_i$ satisfy the first condition and
exactly $\frac n2$ the second, so
\[
K^{\rm c}_c\le\Bigl(\Bigl(\frac n2+2\Bigr)^4-\Bigl(\frac n2\Bigr)^4\Bigr)
10^{14}\le\frac{17}n\,10^{14}N_n
\]
for $n\ge10^4$, which is at most $\alpha N_n$ when $n\ge2\cdot10^{15}/\alpha$.
\end{proof}

The constants are crude. The computations of~\cite{Loc26} give $C^{\rm
c}_{V,j}\le12.48$ at $n=4$, and an exact face expansion $K^{\rm c}_c/N_n=
a_c/n+O(n^{-2})$ with $\max_ca_c=61.18$, so that $D_{\rm c}(n,0.95)$ first
holds at $n=64$; they are floating-point values, reproduced in the archive
for $n\le4$, and the theorem does not use them. The coefficients are large
because the constrained responses obey no maximum principle: an exterior
link changes the curvature of up to six plaquettes, and keeping the
curvature small moves a dozen links inside the cube with alternating signs.
Re-weighting the classes does not help much: if $\sum_{j\in c\setminus V}
\sum_{c'}w_{c'}C^{c'}_{V,j}\le\alpha N_nw_c$ for positive weights $w$, where
$C^{c'}_{V,j}$ is the part of $\|u_j\|_1$ on the links of the class $c'$,
then $\alpha N_n$ is at least the spectral radius of the non-negative matrix
of these sums, hence at least $\min_cK^{\rm c}_c$, by the Collatz--Wielandt
inequality~\cite{Loc26}.

The block averages can be integrated out one scale at a time. For a field
$v$ on the coarse links put $Q_1(v)=\sum_P(dv)_P^2$ over the plaquettes $P$
of the coarse lattice, and write $V(\varphi)=(V_{y,\mu}(\varphi))_{y,\mu}$.
The averages of averages are formed in the same way on the coarse lattice,
and $V^{(k)}$, $Q_k$ denote the $k$-fold averages and the plaquette form of
the lattice of spacing $2^k$.

\begin{proposition}\label{prop:effective}
Let $\varphi$ be a finitely supported field on $\Z^4$ that vanishes on the
tree links.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For the coarse plaquette $P$ at $y$ in the plane $\{\mu,\nu\}$,
$16\,(dV(\varphi))_P$ is the sum over $x\in B(y)$ of the curvatures of the
squares of side two spanned by $x$, $x+2e_\mu$, $x+2e_\nu$, and every
plaquette of $\Z^4$ lies in exactly four of these squares. Hence $Q_1(V(
\varphi))\le Q(\varphi)$, and $Q_k(V^{(k)}(\varphi))\le Q(\varphi)$ for
every $k\ge1$.
\item For every finitely supported $v$ on the coarse links, the field
$\varphi^*(v)$ equal to $v_{y,\mu}$ on the eight links $(x,\mu)$, $x\in B(y)$,
$o_\mu=1$, and to zero on the other links, vanishes on the tree links, has
$V(\varphi^*(v))=v$ and $Q(\varphi^*(v))=4\,Q_1(v)$.
\item The effective form $S_1(v)=\inf\{Q(\varphi):V(\varphi)=v\}$ satisfies
$Q_1\le S_1\le4\,Q_1$, and $S_k(w)=\inf\{Q(\varphi):V^{(k)}(\varphi)=w\}
\ge Q_k(w)$ for every $k$, the infima over finitely supported fields that
vanish on the tree links.
\item For every $k$, every set $W$ of blocks of the lattice of spacing
$2^k$ and every $w$ in the space $\Phi_W$ of that lattice, $\sum_ew_e^2\le
52\,S_k(w)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The path of length two from $x\in B(y)$ in the direction $\mu$ ends at
$x+2e_\mu\in B(y+e_\mu)$, at the same offset, and so on around the square;
so the four averages of $(dV)_P$ pair the sixteen paths into sixteen closed
squares, and the sum of $\varphi$ around a square is the sum of the
curvatures of its four plaquettes. A plaquette at $z$ in the plane
$\{\mu,\nu\}$ lies in the square from $x$ exactly when $z-x\in\{0,1\}e_\mu+
\{0,1\}e_\nu$, which gives four points $x$, each in one block. By
Cauchy--Schwarz, $(dV)_P^2\le\frac1{16}\sum_x\ell_x^2\le\frac14\sum_x\sum_{p
\subset\square_x}(d\varphi)_p^2$, where $\ell_x$ is the curvature of the
square from $x$; summing over $P$ gives $Q_1(V(\varphi))\le Q(\varphi)$. The
argument uses neither the tree links nor the spacing, so it applies on every
lattice, and induction gives the bound for $V^{(k)}$.

(ii) The tree links have $o_\mu=0$. By Lemma~\ref{lem:blocktree}(iii) the
average of $\varphi^*$ is $\frac18\cdot8v_{y,\mu}$. A plaquette inside a block
has only links with $o_\mu=0$ in its direction $\mu$, and so vanishes. A
plaquette at $x$ in the plane $\{\mu,\nu\}$ with $o_\mu=1$, $o_\nu=0$ has the
two links $(x,\mu)$, $(x+e_\nu,\mu)$ of the same block, both equal to
$v_{y,\mu}$, and two links with offset zero in the direction $\nu$; its
curvature vanishes, and so does that of the plaquettes with $o_\mu=0$,
$o_\nu=1$. If $o_\mu=o_\nu=1$, its four links carry $v_{y,\mu}$,
$v_{y+e_\mu,\nu}$, $v_{y+e_\nu,\mu}$, $v_{y,\nu}$, so its curvature is
$(dv)_P$, and there are four such plaquettes for each $P$.

(iii) The lower bound is (i) and the upper bound is (ii); for $S_k$ apply
(i) to the $k$-fold averages.

(iv) Theorem~\ref{thm:blockgap} holds on every lattice, so $\sum_ew_e^2\le
52\,Q_k(w)\le52\,S_k(w)$ by (iii).
\end{proof}

In the Bloch decomposition the eigenvalues of $S_1$ relative to $Q_1$ lie
in $[1,4]$ by (iii). The value four is attained at the momentum
$(\pi,\pi,0,0)$, and on the torus of side $L$ the least eigenvalue is at
most $t_L^{-2}$, which tends to one, by a long-wavelength field
(Theorem~\ref{thm:stepsharp}(i)). So
at this order the averages carry the coarse quadratic form with no loss at
long wavelengths; the coupling does not run here, and its running is the
order-$g^2$ effect of Remark~\ref{rem:constrainedopen}(c). Part (iv) is a
gap for the averages at every scale, with the constant of
Theorem~\ref{thm:blockgap}; it does not give the localisation of
Theorem~\ref{thm:constrainedcube}(ii) for $S_k$, since $S_k$ is not a
nearest-neighbour form.

The effective forms are equivalent to the coarse plaquette forms uniformly
in the scale. Write $L=2^k$ and $B_k(y)=Ly+\{0,\dots,L-1\}^4$.

\begin{lemma}\label{lem:straightpaths}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $k\ge1$, every coarse link $(y,\mu)$ and every field
$\varphi$,
\[
V^{(k)}_{y,\mu}(\varphi)=\frac1{L^4}\sum_{x\in B_k(y)}\sum_{t=0}^{L-1}
\varphi_{(x+te_\mu,\mu)} .
\]
\item For a function $h$ on sites, $V^{(k)}_{y,\mu}(dh)=\bar h(y)-\bar
h(y+e_\mu)$, where $\bar h(y)$ is the mean of $h$ over $B_k(y)$.
\item $S_k(w)$ equals the infimum of $Q(\varphi)$ over all finitely
supported fields with $V^{(k)}(\varphi)=w$, whether or not they vanish on
the tree links.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $k=1$ this is the definition. If it holds for $k$, then
$V^{(k)}_{y',\mu}+V^{(k)}_{y'+e_\mu,\mu}$ is $L^{-4}$ times the sum over
$x\in B_k(y')$ of the sums of $\varphi$ along the straight paths of length
$2L$ from $x$, because $B_k(y'+e_\mu)=B_k(y')+Le_\mu$. The blocks $B_k(y')$,
$y'\in2y+\{0,1\}^4$, tile $B_{k+1}(y)$, and averaging over $y'$ with weight
$\frac1{16}$ gives (i) for $k+1$. (ii) The sum of $dh$ along the path of
length $L$ from $x$ is $h(x)-h(x+Le_\mu)$; average over $x\in B_k(y)$.
(iii) Let $\varphi$ be finitely supported. On each block $B(y')$ of side
two the tree links form a spanning tree (Lemma~\ref{lem:blocktree}(i)), so
there is $h_0$ on $B(y')$ with $(dh_0)_e=-\varphi_e$ on its tree links,
unique up to a constant, which we take to be zero where $\varphi$ vanishes
on the tree links of $B(y')$. Each $B_k(y)$ is a union of blocks of side
two, since $k\ge1$; adding a constant to $h_0$ on one of them makes the mean
over $B_k(y)$ vanish, and this changes $h_0$ on finitely many blocks. The
resulting $h$ is finitely supported, $\varphi+dh$ vanishes on the tree
links, $Q(\varphi+dh)=Q(\varphi)$, and $V^{(k)}(dh)=0$ by (ii).
\end{proof}

The extension uses the lowest-order Whitney forms of the coarse cubical
complex whose vertices are the centres
\[
c_z=Lz+\tfrac{L-1}2(1,1,1,1),\qquad z\in\Z^4,
\]
of the blocks $B_k(z)$, rather than the coarse sites. Let $\lambda(t)=\max
(0,1-|t|)$, let $\chi^\mu_z$ be the indicator of $\{\xi\in\R^4:c_{z,\mu}\le
\xi_\mu<c_{z,\mu}+L\}$, and $\lambda^\nu_z(\xi)=\lambda((\xi_\nu-c_{z,\nu})
/L)$. For a square-summable field $u$ on the coarse links put
\[
\begin{split}
\omega_\mu(\xi)&=\frac1L\sum_zu_{(z,\mu)}\,\chi^\mu_z(\xi)\prod_{\nu\ne\mu}
\lambda^\nu_z(\xi),\\
(\Pi u)_{(x,\mu)}&=\int_0^1\omega_\mu(x+te_\mu)\,dt .
\end{split}
\]
Fig.~\ref{fig:whitney} shows the construction along one direction.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_whitney.png}
\caption{The extension of Theorem~\ref{thm:effectiveupper} along one
direction. (a)~A block of side $L=4$: the nodes are the block centres $c_z$,
the hat functions $\lambda_z$ interpolate between them, and the straight
path of length $L$ from a site $x$ meets the segments of three centres;
averaged over the block, their weights are $\frac18$, $\frac34$, $\frac18$
at every scale. (b)~The symbol of this filter stays at least $\frac12$,
while the filter obtained with the coarse sites as nodes has symbol of
modulus $1/L$ at $\theta=\pi$.}\label{fig:whitney}
\end{figure*}

\begin{lemma}\label{lem:whitney}
Let $k\ge1$, $u$ a square-summable field on the coarse links, and let $T$
act on each component of $u$ by $T=\tau_1\tau_2\tau_3\tau_4$, where
$(\tau_\nu f)(z)=\frac34f(z)+\frac18\bigl(f(z-e_\nu)+f(z+e_\nu)\bigr)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For the plaquette $p$ at $x$ in the plane $\{\mu,\nu\}$,
\[
\begin{split}
(d\Pi u)_p&=\int_0^1\!\!\int_0^1\Omega_{\mu\nu}(x+se_\mu+te_\nu)\,ds\,dt,\\
\Omega_{\mu\nu}&=\frac1{L^2}\sum_z(du)_{z,\mu\nu}\,\chi^\mu_z\chi^\nu_z
\!\!\prod_{\rho\ne\mu,\nu}\!\!\lambda^\rho_z ,
\end{split}
\]
where $(du)_{z,\mu\nu}$ is the curvature of $u$ at the coarse plaquette at
$z$ in the plane $\{\mu,\nu\}$. In particular $\Pi(db)$ is a gradient.
\item $Q(\Pi u)\le Q_k(u)$.
\item $V^{(k)}(\Pi u)=Tu$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The function $\omega_\mu$ is continuous and piecewise linear in every
coordinate $\xi_\nu$, $\nu\ne\mu$, and $\omega_\nu$ in $\xi_\mu$. Hence
\[
\begin{split}
(d\Pi u)_p={}&\int_0^1\bigl(\omega_\mu(x+te_\mu)-\omega_\mu(x+e_\nu+te_\mu)
\bigr)dt\\
&+\int_0^1\bigl(\omega_\nu(x+e_\mu+te_\nu)-\omega_\nu(x+te_\nu)\bigr)dt
\end{split}
\]
is the integral over the unit square of $\partial_\mu\omega_\nu-\partial_\nu
\omega_\mu$, which exists almost everywhere. Since $\partial_\mu\lambda^\mu_z
=\frac1L(\chi^\mu_{z-e_\mu}-\chi^\mu_z)$ and $\chi^\nu_z$ and
$\lambda^\rho_z$, $\rho\ne\mu$, do not change when $z$ is shifted by
$e_\mu$, a shift of the summation index gives
\[
\partial_\mu\omega_\nu=\frac1{L^2}\sum_z\bigl(u_{(z+e_\mu,\nu)}-u_{(z,\nu)}
\bigr)\chi^\mu_z\chi^\nu_z\prod_{\rho\ne\mu,\nu}\lambda^\rho_z ,
\]
and the same with $\mu,\nu$ exchanged. The difference is $\Omega_{\mu\nu}$,
with $(du)_{z,\mu\nu}=u_{(z,\mu)}+u_{(z+e_\mu,\nu)}-u_{(z+e_\nu,\mu)}-
u_{(z,\nu)}$, the sign convention of the fine plaquettes. If $u=db$ then
$\Omega=0$, every curvature of $\Pi u$ vanishes, and $\Pi u$ is a gradient.

(ii) By Cauchy--Schwarz, $(d\Pi u)_p^2$ is at most the integral of
$\Omega_{\mu\nu}^2$ over the unit square of $p$. At a point $\xi$ exactly
one pair $(z_\mu,z_\nu)$ has $\chi^\mu_z\chi^\nu_z=1$, and the hat
functions form a partition of unity, $\sum_{z_\rho,z_\sigma}\lambda^\rho_z
\lambda^\sigma_z=1$ for $\{\rho,\sigma\}$ the other two directions; so
$\Omega_{\mu\nu}^2\le L^{-4}\sum_{z_\rho,z_\sigma}\lambda^\rho_z\lambda^
\sigma_z(du)^2_{z,\mu\nu}$. Summing over the plaquettes of the plane
$\{\mu,\nu\}$ integrates over $\xi_\mu,\xi_\nu$, which gives the factor
$L^2$ for each pair $(z_\mu,z_\nu)$, and sums over the integers $x_\rho,
x_\sigma$. Since $c_{z,\rho}-x_\rho$ lies in $\Z+\frac12$, $\sum_{x_\rho\in
\Z}\lambda^\rho_z=2\sum_{j=0}^{L-1}\bigl(1-\frac{j+1/2}L\bigr)=L$, and the
same for $\sigma$. So the plaquettes of the plane $\{\mu,\nu\}$ contribute
at most $L^{-4}\cdot L^2\cdot L^2\sum_z(du)^2_{z,\mu\nu}$.

(iii) By Lemma~\ref{lem:straightpaths}(i), $V^{(k)}_{y,\mu}(\Pi u)$ is the
mean over $x=Ly+s$, $s\in\{0,\dots,L-1\}^4$, of $\int_0^L\omega_\mu(x+te_\mu)
\,dt$. The term of $u_{(z,\mu)}$ in it is a product of a factor of the
coordinate $\mu$ and one of each $\nu\ne\mu$, and the mean over $s$ is the
product of the means over the single coordinates. Put $\delta=s_\mu-
\frac{L-1}2$. The interval $[x_\mu,x_\mu+L)$ meets $[c_{z,\mu},c_{z,\mu}+L)$
in length $L-|\delta|$ if $z_\mu=y_\mu$, in $\max(0,-\delta)$ if $z_\mu=
y_\mu-1$, in $\max(0,\delta)$ if $z_\mu=y_\mu+1$, and not otherwise. As $L$
is even, $\sum_s|\delta|=2\sum_{j=0}^{L/2-1}(j+\frac12)=\frac{L^2}4$, so the
means of these lengths divided by $L$ are $\frac34$, $\frac18$, $\frac18$.
For $\nu\ne\mu$ put $\delta=s_\nu-\frac{L-1}2$; then $\lambda^\nu_z(x)$ is
$1-|\delta|/L$ if $z_\nu=y_\nu$, $\max(0,\mp\delta)/L$ if $z_\nu=y_\nu\mp1$,
and zero otherwise, with the same means. The product of the four means is
the coefficient of $u_{(z,\mu)}$ in $(Tu)_{(y,\mu)}$.
\end{proof}

\begin{theorem}\label{thm:effectiveupper}
For every $k\ge1$ and every finitely supported field $w$ on the links of the
lattice of spacing $2^k$,
\[
Q_k(w)\le S_k(w)\le256\,Q_k(w).
\]
\end{theorem}

\begin{proof}
The lower bound is Proposition~\ref{prop:effective}(iii). The operator $T$
of Lemma~\ref{lem:whitney} is a convolution, the same on every component, so
it commutes with $d$; its symbol is $\prod_\nu(\frac34+\frac14\cos\theta_\nu)
\ge\frac1{16}$, so it is invertible on square-summable fields with
$\|T^{-1}\|\le16$. Let $u=T^{-1}w$. By Lemma~\ref{lem:whitney},
$V^{(k)}(\Pi u)=w$ and
\[
Q(\Pi u)\le Q_k(u)=\|T^{-1}dw\|^2\le256\,Q_k(w).
\]
It remains to replace $\Pi u$ by a finitely supported field. Let $u_R$ be
$u$ on the coarse links with base in $[-R,R]^4$ and zero elsewhere, and
$e_R=w-Tu_R=T(u-u_R)$, which is finitely supported and tends to zero.
Let $\psi_R$ equal $e_R(y,\mu)$ on the links $(x,\mu)$ with $x\in B_k(y)$
and $x_\mu\equiv L-1$ modulo $L$, and zero elsewhere. Each straight path of
length $L$ from a site of $B_k(y)$ in the direction $\mu$ contains exactly
one such link of $B_k(y)$, so $V^{(k)}(\psi_R)=e_R$ by
Lemma~\ref{lem:straightpaths}(i), and $Q(\psi_R)\le24\|\psi_R\|^2=24L^3
\|e_R\|^2$, since a link lies in six plaquettes of four links. The field
$\Pi u_R+\psi_R$ is finitely supported, its $k$-fold averages are $w$, and
$Q(\Pi u_R+\psi_R)^{1/2}\le Q_k(u_R)^{1/2}+(24L^3)^{1/2}\|e_R\|$, which
tends to $Q_k(u)^{1/2}$. Lemma~\ref{lem:straightpaths}(iii) gives
$S_k(w)\le Q_k(u)\le256\,Q_k(w)$.
\end{proof}

So at every scale the averages carry the coarse plaquette form up to a
factor at most $256$, independent of $k$. The construction inverts the
averages by a fixed convolution: the filter $(\frac18,\frac34,\frac18)$ does
not depend on the scale because the nodes are the block centres, and its
symbol is at least $\frac12$. With the coarse sites as nodes the
corresponding filter is $\frac{L+1}{2L}\delta_0+\frac{L-1}{2L}\delta_1$,
whose symbol has modulus $1/L$ at $\theta=\pi$ (Fig.~\ref{fig:whitney}(b)). In floating
point, on a grid of $12^4$ momenta, the largest ratio of $S_k$ to $Q_k$ on
curvatures is $3.9$, $7.8$ and $10.2$ for $k=1,2,3$, and the kernel of $S_k$
decreases by the factors $0.17$, $0.23$ and $0.25$ per coarse spacing; these
values are reproduced in the archive.
The theorem gives no decay. The decay comes from an exact formula for $S_k$
in Fourier variables: in a Feynman gauge for the fine field the effective
form is diagonal in the six planes, and the pole of the fine propagator at
zero momentum cancels between numerator and denominator.

For $t\in\C$ put $D_L(t)=\frac1L\sum_{j=0}^{L-1}e^{ijt}$, and for
$\vartheta\in\C^4$ put $\Psi(\vartheta)=\prod_\nu D_L(\vartheta_\nu)$,
$E_\mu(\vartheta)=e^{i\vartheta_\mu}-1$ and $\varepsilon(\vartheta)=
\sum_\nu(2-2\cos\vartheta_\nu)$. For an entire function $f$ let
$f^\sharp(\vartheta)=\overline{f(\bar\vartheta)}$, so that $ff^\sharp=|f|^2$
on real arguments. For $\theta\in\C^4$ and $n\in\{0,\dots,L-1\}^4$ let
$\theta^{(n)}=(\theta+2\pi n)/L$; every function below is $2\pi$-periodic in
each coordinate of $\theta^{(n)}$, and we take the real parts of these
coordinates in $[-\pi,\pi]$. Write $\Psi_n=(\Psi\Psi^\sharp)(\theta^{(n)})$,
$D_{n,\sigma}=(D_LD_L^\sharp)(\theta^{(n)}_\sigma)$, and put
\begin{gather*}
A_\sigma=\Psi_0D_{0,\sigma},\qquad\hat\varepsilon=L^2\varepsilon(
\theta^{(0)}),\qquad\tilde a_\sigma=A_\sigma+\hat\varepsilon r_\sigma,\\
r_\sigma=\sum_{n\ne0}\frac{\Psi_nD_{n,\sigma}}{L^2\varepsilon(\theta^{(n)})},
\end{gather*}
\begin{equation}\label{eq:Yk}
\begin{split}
Y={}&\Psi_0^3\prod_\tau D_{0,\tau}\\
&+\sum_\sigma E_\sigma E^\sharp_\sigma\sum_{\emptyset\ne J\subset\{1,2,3,4\}
\setminus\{\sigma\}}\hat\varepsilon^{|J|-1}\prod_{\tau\in J}r_\tau
\prod_{\tau\notin J\cup\{\sigma\}}A_\tau ,
\end{split}
\end{equation}
all functions of $\theta$, and for a plane $P=\{\lambda,\rho\}$
\[
K_P=\frac{\prod_{\sigma\notin P}\tilde a_\sigma}{Y}.
\]
For $L=1$ these are $\tilde a_\sigma=Y=K_P=1$. For a coarse field $w$ let
$\hat w(\theta)=\sum_ye^{-i\theta\cdot y}w_y$, and let $F_P=(dw)_P$ be its
curvature in the plane $P$, a function of the coarse sites.

\begin{lemma}\label{lem:planes}
Let $\gamma_1,\dots,\gamma_4>0$, $\Gamma=\mathrm{diag}(\gamma_\mu)$ and
$0\ne E\in\C^4$, and for $P=\{\lambda,\rho\}$, $\lambda<\rho$, let $c_P$ be
the row vector with $c_Pv=E_\lambda v_\rho-E_\rho v_\lambda$. Then
\[
\Gamma-\frac{\Gamma EE^*\Gamma}{E^*\Gamma E}
=\frac1{E^*\Gamma E}\sum_P\gamma_\lambda\gamma_\rho\,c_P^*c_P .
\]
\end{lemma}

\begin{proof}
Both sides are Hermitian. The diagonal entry $(\mu,\mu)$ of the right side
is $\sum_{\lambda\ne\mu}\gamma_\mu\gamma_\lambda|E_\lambda|^2/E^*\Gamma E$,
which is $\gamma_\mu-\gamma_\mu^2|E_\mu|^2/E^*\Gamma E$; the entry
$(\mu,\nu)$, $\mu\ne\nu$, comes only from $P=\{\mu,\nu\}$, where
$c_P$ has $-E_\nu$ in place $\mu$ and $E_\mu$ in place $\nu$, and equals
$-\gamma_\mu\gamma_\nu\bar E_\mu E_\nu/E^*\Gamma E$.
\end{proof}

\begin{theorem}\label{thm:effectivelocal}
Let $k\ge1$ and $L=2^k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The functions $K_P$ are real-analytic, even, $2\pi$-periodic and
positive on $\R^4$, $K_P(0)=1$, and for every finitely supported field $w$
on the coarse links
\[
S_k(w)=\sum_P\int_{[-\pi,\pi]^4}K_P(\theta)\,|\hat F_P(\theta)|^2\,
\frac{d\theta}{(2\pi)^4}.
\]
\item There are $\eta>0$ and $C<\infty$, independent of $k$, such that
every $K_P$ extends analytically to $\{|\mathrm{Im}\,\theta_\nu|\le\eta\}$ and
is bounded there by $C$.
\item Hence $S_k(w)=\sum_P\sum_{y,y'}\mathcal K_P(y-y')F_P(y)F_P(y')$ with
real kernels $\mathcal K_P(y)=(2\pi)^{-4}\int K_P(\theta)e^{i\theta\cdot y}\,
d\theta$ that satisfy $|\mathcal K_P(y)|\le Ce^{-\eta|y|_1}$ for every $k$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: the form in Fourier variables.} Let $c_\mu(q)=L\Psi(q)
D_L(q_\mu)$. Lemma~\ref{lem:straightpaths}(i) and the Poisson summation
formula give, for every square-summable field $\varphi$,
\[
\widehat{V^{(k)}(\varphi)}_\mu(\theta)=L^{-4}\sum_nc_\mu(\theta^{(n)})\,
\hat\varphi_\mu(\theta^{(n)}),
\]
with $\hat\varphi(q)=\sum_xe^{-iq\cdot x}\varphi_x$. Write $x_n=\hat\varphi(
\theta^{(n)})\in\C^4$ and $e_n=(e^{i\theta^{(n)}_\mu}-1)_\mu$, so that
$|e_n|^2=\varepsilon(\theta^{(n)})=:\varepsilon_n$. By the Lagrange identity
the plaquette form at the momentum $\theta^{(n)}$ is $\varepsilon_n|x_n|^2-
|e_n^*x_n|^2$, and the Plancherel formula gives
\[
Q(\varphi)=\int_{[-\pi,\pi]^4}L^{-4}\sum_n\bigl(\varepsilon_n|x_n|^2-
|e_n^*x_n|^2\bigr)\frac{d\theta}{(2\pi)^4}.
\]
Since $LD_L(t)(e^{it}-1)=e^{iLt}-1$ and $e^{iL\theta^{(n)}_\mu}=
e^{i\theta_\mu}$, the averages map the gauge direction at every alias to the
coarse gauge direction: $c_\mu(\theta^{(n)})(e_n)_\mu=\Psi(\theta^{(n)})
E_\mu(\theta)$. For $|t|\le\pi/L$ we have $|D_L(t)|=|\sin(Lt/2)|/
(L|\sin(t/2)|)\ge2/\pi$, so $\Psi(\theta^{(0)})\ne0$ for real $\theta$.

\emph{Step 2: the minimum at one momentum.} Fix real $\theta\notin2\pi
\Z^4$; then $E=E(\theta)\ne0$ and every $\varepsilon_n>0$. Let $z\in\C^4$.
Minimising $L^{-4}\sum_n\varepsilon_n|y_n|^2$ under $L^{-4}\sum_nc_\mu(
\theta^{(n)})(y_n)_\mu=z_\mu$ separates in $\mu$, and the Cauchy--Schwarz
inequality gives the minimum $\sum_\mu|z_\mu|^2/a_\mu$, attained at
$(y_n)_\mu=z_\mu\overline{c_\mu(\theta^{(n)})}/(\varepsilon_na_\mu)$,
where
\[
a_\mu=L^{-4}\sum_n\frac{|c_\mu(\theta^{(n)})|^2}{\varepsilon_n}
=\frac{\tilde a_\mu}{\hat\varepsilon}.
\]
If $x$ satisfies the constraint with right side $\hat w(\theta)$, write $x_n=
x_n^T+\beta_ne_n$ with $e_n^*x_n^T=0$. Then $L^{-4}\sum_n(\varepsilon_n
|x_n|^2-|e_n^*x_n|^2)=L^{-4}\sum_n\varepsilon_n|x^T_n|^2$, and by Step 1 the
vectors $x^T_n$ satisfy the constraint with right side $\hat w(\theta)+tE$
for some $t\in\C$. Hence the plaquette form at $\theta$ is at least
\[
\min_{t\in\C}\sum_\mu\frac{|\hat w_\mu+tE_\mu|^2}{a_\mu}
=\hat w^*\Bigl(\Gamma-\frac{\Gamma EE^*\Gamma}{E^*\Gamma E}\Bigr)\hat w
\]
with $\Gamma=\mathrm{diag}(a_\mu^{-1})$. Conversely, take $t$ optimal, $y$ optimal for $z=\hat w+tE$, and replace
$y_0$ by $y_0-\beta e_0$ with $\beta=L^4t/\Psi(\theta^{(0)})$: the constraint
becomes $\hat w(\theta)$ and the plaquette form does not increase, since
$e_0$ is a gauge direction. By Lemma~\ref{lem:planes} the minimum is
\[
\sum_P\frac{\gamma_\lambda\gamma_\rho}{E^*\Gamma E}|c_P\hat w|^2,\qquad
\frac{\gamma_\lambda\gamma_\rho}{E^*\Gamma E}=\frac{\prod_{\sigma\notin P}
a_\sigma}{\sum_\sigma|E_\sigma|^2\prod_{\tau\ne\sigma}a_\tau}.
\]
We multiply numerator and denominator by $\hat\varepsilon^3$ and expand
$\tilde a_\tau=A_\tau+\hat\varepsilon r_\tau$. The terms without $r$ add up
to $\Psi_0^3\prod_\tau D_{0,\tau}\sum_\sigma|E_\sigma|^2/D_{0,\sigma}$,
and $|E_\sigma|^2=L^2D_{0,\sigma}|e^{i\theta^{(0)}_\sigma}-1|^2$ by the
identity of Step 1, so they equal $\hat\varepsilon\,\Psi_0^3\prod_\tau
D_{0,\tau}$; every other term carries a factor $\hat\varepsilon$. So the
denominator is $\hat\varepsilon Y$, the numerator $\hat\varepsilon\prod_{
\sigma\notin P}\tilde a_\sigma$, and the quotient is $K_P(\theta)$. Since
$|c_P\hat w|=|\hat F_P|$, the minimum at $\theta$ is $\sum_PK_P(\theta)|\hat F_P(
\theta)|^2$.

\emph{Step 3: integration.} Integrating the lower bound over $\theta$ gives
$Q(\varphi)\ge\sum_P\int K_P|\hat F_P|^2$ for every square-summable
$\varphi$ with $V^{(k)}(\varphi)=w$. The minimisers of Step 2 are bounded by
a constant times $|\hat w(\theta)|$: for $n\ne0$ because $\varepsilon_n\ge
4/L^2$ and $a_\mu\ge A_\mu/\hat\varepsilon$; for $n=0$ because
$|c_\mu(\theta^{(0)})|/(\varepsilon_0a_\mu)\le L^3/A_\mu$; and $|t||E|\le
|\hat w|(\max\gamma/\min\gamma)^{1/2}$ by the Cauchy--Schwarz inequality for
the inner product $\Gamma$, while $|e_0|\le|\theta|/L\le\frac\pi2|E|/L$.
Here $A_\mu\ge(2/\pi)^{10}$, and $\gamma_\mu/\gamma_\nu=\tilde a_\nu/
\tilde a_\mu$ is bounded because the $\tilde a$ are continuous and at least
$A$. So the minimisers define a square-summable field $\varphi^*$ with
$V^{(k)}(\varphi^*)=w$ and $Q(\varphi^*)=\sum_P\int K_P|\hat F_P|^2$.
Since $V^{(k)}$ and $Q$ are bounded on square-summable fields, truncating
$\varphi^*$ and correcting with $\psi_R$ as in the proof of
Theorem~\ref{thm:effectiveupper} gives finitely supported fields with the
same averages and plaquette forms tending to $Q(\varphi^*)$, and
Lemma~\ref{lem:straightpaths}(iii) gives (i) for $S_k$. The functions are
even since $|D_L|^2$ and $\varepsilon$ are, and positive since $\tilde
a_\sigma\ge A_\sigma>0$ and $Y\ge\Psi_0^3\prod_\tau D_{0,\tau}\ge
(2/\pi)^{32}$ on $\R^4$, all other terms of~\eqref{eq:Yk} being non-negative
there. At $\theta=0$, $\Psi_0=D_{0,\tau}=1$ and $\hat\varepsilon=0$, so
$K_P(0)=1$.

\emph{Step 4: the strip.} Let $|\mathrm{Im}\,\theta_\nu|\le\frac12$, and for
$n$ let $s=L\theta^{(n)}$, so $|\mathrm{Re}\,s_\nu|\le\pi L$ and
$|\mathrm{Im}\,s_\nu|\le\frac12$. For $q=x+iy$ with $|x|\le\pi$,
$|e^{iq}-1|^2=(e^{-y}-1)^2+2e^{-y}(1-\cos x)\ge e^{-|y|}\frac4{\pi^2}x^2$,
so
\[
|D_L(q)|\le\min\Bigl(e^{1/2},\frac{c_1}{|\mathrm{Re}\,Lq|}\Bigr)
\]
for $|\mathrm{Im}\,q|\le1/(2L)$, where $c_1=(e^{1/2}+1)e^{1/4}\frac\pi2<5.35$, and the same holds for $D_L^\sharp$. Also
$\mathrm{Re}(2-2\cos q)\ge(2-2\cos x)-2(\cosh y-1)$, so
$\mathrm{Re}\,L^2\varepsilon(\theta^{(n)})\ge\frac4{\pi^2}|\mathrm{Re}\,
s|^2-1.2$. For $n\ne0$ some $|\mathrm{Re}\,s_\nu|\ge\pi$, and then
$|L^2\varepsilon(\theta^{(n)})|\ge0.28\,|\mathrm{Re}\,s|^2$. Writing
$s=\theta+2\pi m$ with $m\in\Z^4\setminus\{0\}$, $|\mathrm{Re}\,s_\nu|\ge
\pi|m_\nu|$, and
\[
|r_\sigma|\le\frac{c_1^{10}}{0.28\,\pi^2}\sum_{m}\prod_\nu
f(m_\nu)=\frac{c_1^{10}}{0.28\,\pi^2}\Bigl(\frac43\Bigr)^4
<2.2\cdot10^7,
\]
with $f(0)=1$ and $f(j)=1/(\pi j)^2$. The $r_\sigma$ are finite sums of
functions analytic on the strip, since no $\varepsilon(\theta^{(n)})$,
$n\ne0$, vanishes there. Further $|A_\sigma|\le e^5$, $|\hat\varepsilon|
\le4(\pi^2+\frac14)e^{1/2}<70$ and $|E_\sigma E_\sigma^\sharp|\le
(e^{1/2}+1)^2<7.1$, so on the strip $|Y|\le M=10^{28}$ and $|\tilde
a_\sigma|\le1.6\cdot10^9$, uniformly in $k$. By the Cauchy estimate on
discs of radius $\frac14$ in each variable, $|\partial_\nu Y|\le4M$ where
$|\mathrm{Im}\,\theta|\le\frac14$, so $|Y(\theta)-Y(\mathrm{Re}\,\theta)|\le
16\eta M\le\frac12(2/\pi)^{32}$ for $|\mathrm{Im}\,\theta_\nu|\le\eta=
10^{-36}$. There $|Y|\ge\frac12(2/\pi)^{32}$, $K_P=\prod_{\sigma\notin P}
\tilde a_\sigma/Y$ is analytic, and $|K_P|\le C=10^{26}$, which is (ii).
Moving the contour of each $\theta_\nu$ to $\mathrm{Im}\,\theta_\nu=
\pm\eta$, according to the sign of $y_\nu$, gives (iii); the kernels are
real because $K_P$ is real and even.
\end{proof}

The proof makes $\eta$ explicit but very small. In floating point the
kernels decrease much faster: $\max|\mathcal K_P(y)|$ over $|y|_1=d$ falls
by factors $0.17$, $0.24$ and $0.26$ per unit of $d$ for $k=1,2,3$, the largest value of
$K_P$ on $\R^4$ is $4.4$, $8.7$ and $11.3$, and its smallest value is $1$, attained at
$\theta=0$ (Fig.~\ref{fig:locality}); these computations are reproduced in
the archive. Each $K_P$ is a Riemann sum in $n$ of a function of
$\theta+2\pi n$, so the kernels have a limit as $k\to\infty$; the theorem
does not use it. Uniform decay of the propagators of the averaging
operations of lattice gauge theories is the subject of Ba{\l}aban's
work~\cite{Bal84a}; here the hard constraint and the Feynman gauge make the
effective form itself explicit. Together with Theorem~\ref{thm:effectiveupper},
the effective forms of the quadratic approximation are equivalent to the
coarse plaquette forms and local, with constants independent of the scale.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_locality.png}
\caption{The effective forms of Theorem~\ref{thm:effectivelocal}.
(a)~The multiplier $K_P$ for the plane $P=\{1,2\}$ at $k=3$, as a function of
$(\theta_3,\theta_4)$ with $\theta_1=\theta_2=0$; it equals $1$ at $\theta=0$
and stays bounded. (b)~The largest value of the kernel $|\mathcal K_P(y)|$
on $|y|_1=d$ for $k=1,2,3$, in logarithmic scale: the decay per coarse
spacing hardly changes with $k$.}\label{fig:locality}
\end{figure*}

\begin{lemma}\label{lem:mixture}
Let $(X,d_X)$ and $(Y,d_Y)$ be Polish spaces, $\rho,\rho'$ Borel probability
measures on $Y$, and $\kappa,\kappa'$ probability kernels from $Y$ to $X$,
all with finite first moments. If $W_1(\kappa(\cdot\mid v),\kappa'(\cdot\mid
v))\le\varepsilon$ and $W_1(\kappa'(\cdot\mid v),\kappa'(\cdot\mid v'))\le
d_Y(v,v')$ for all $v,v'$, then the mixtures $\pi=\int\kappa(\cdot\mid v)\,
\rho(dv)$ and $\pi'=\int\kappa'(\cdot\mid v)\,\rho'(dv)$ satisfy
\[
W_1(\pi,\pi')\le\varepsilon+W_1^{d_Y}(\rho,\rho').
\]
\end{lemma}

\begin{proof}
Let $F$ be $1$-Lipschitz on $X$ and $\kappa F(v)=\int F\,d\kappa(\cdot\mid
v)$. Then $\int F\,d\pi-\int F\,d\pi'=\int(\kappa F-\kappa'F)\,d\rho+\bigl(
\int\kappa'F\,d\rho-\int\kappa'F\,d\rho'\bigr)$. The first term is at most
$\varepsilon$. The function $\kappa'F$ is $1$-Lipschitz for $d_Y$, so the
second is at most $W_1^{d_Y}(\rho,\rho')$. The Kantorovich--Rubinstein
duality gives the claim.
\end{proof}

A law $\gamma$ on $\R^V$ \emph{decomposes along the averages} if
$\gamma(\cdot\mid\eta)=\int\gamma^{\rm c}_V(\cdot\mid\eta,v)\,\rho_V(dv\mid
\eta)$, with $\rho_V(\cdot\mid\eta)$ the law of $(V_{y,\mu})_{y\in W}$. Every
law with density proportional to $\exp(-\frac b2\sum_{p\cap V\ne\emptyset}
(d\varphi)_p^2)\,g(V(\varphi))$, on a set cut out by conditions on the
averages, decomposes in this way, because Lebesgue measure disintegrates
along the fibres of a surjective linear map into multiples of Lebesgue
measure on the fibres. Here $g$ can carry any action of the averages, in
particular a coarse gauge fixing and a coarse effective action, which is
the form a law takes after the fine scale has been integrated out.

\begin{corollary}\label{cor:compose}
Let $r_w\in\R^V$ minimise $\sum_{p\cap V\ne\emptyset}(d\varphi)_p^2$, with
zero exterior, subject to $V_{y',\mu'}(r_w)=\delta_{w,(y',\mu')}$ for all
$(y',\mu')$, $y'\in W$; put $L_w=\|r_w\|_1$ and $d_L(v,v')=\sum_wL_w
|v_w-v'_w|$. For every law that decomposes along the averages,
\[
C_{V,j}\le C^{\rm c}_{V,j}+C^\rho_{V,j},\qquad C^\rho_{V,j}=\sup\frac{W_1^{
d_L}(\rho_V(\cdot\mid\eta),\rho_V(\cdot\mid\eta'))}{|\eta_j-\eta'_j|},
\]
the supremum over exteriors that differ only at $j$, and $L_w\le4\cdot
10^{14}$. Hence $K_c\le K^{\rm c}_c+K^\rho_c$ with $K^\rho_c=\sum_{j\in
c\setminus V}C^\rho_{V,j}$, and if $K^\rho_c\le\frac\alpha2N_n$ for every
class and $n\ge4\cdot10^{15}/\alpha$, then $D(n,\alpha)$ holds for the law, with the $49$ classes of active links.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:mixture} with $\kappa=\gamma^{\rm c}_V(\cdot\mid\eta,
\cdot)$, $\kappa'=\gamma^{\rm c}_V(\cdot\mid\eta',\cdot)$, $\rho=\rho_V(\cdot
\mid\eta)$, $\rho'=\rho_V(\cdot\mid\eta')$. The first condition holds with
$\varepsilon=C^{\rm c}_{V,j}|\eta_j-\eta'_j|$. By
Theorem~\ref{thm:constrainedcube}(i) the laws $\gamma^{\rm c}_V(\cdot\mid
\eta',v)$ and $\gamma^{\rm c}_V(\cdot\mid\eta',v')$ are translates by
$\sum_w(v'_w-v_w)r_w$, so their distance is at most $d_L(v,v')$. For the
bound on $L_w$, the pair $(r_w,y)$ solves $K(r_w,y)=(0,s\,e_w)$ with $K$ as
in the proof of Theorem~\ref{thm:constrainedcube}. Measure $d$ from the
centre of the row $w$; Lemma~\ref{lem:combes} gives $\sum_ee^{2\lambda d(e)}
r_w(e)^2\le(2M_0s)^2=20160^2$. With $z_0=2y+e_\mu$ for $w=(y,\mu)$, a link
whose base is at distance $k$ from $z_0$ has its midpoint at distance at
least $k-1$ from the centre, and the count in that proof gives $L_w^2\le
20160^2\cdot4e^{2\lambda}\bigl(1+\sum_{k\ge1}(64k^3+16k)e^{-2\lambda k}\bigr)
\le(4\cdot10^{14})^2$. Summing over the translates as in
Definition~\ref{def:cube} gives $K_c\le K^{\rm c}_c+K^\rho_c$, and
Theorem~\ref{thm:constrainedcube}(iii) with $\alpha/2$ in place of $\alpha$
gives $K^{\rm c}_c\le\frac\alpha2N_n$.
\end{proof}

The responses are much smaller than the bound: in floating point,
$\max_wL_w$ is $23.8$, $44.1$ and $50.9$ for the block $(m,m,m,m)$,
$m=\lfloor n/4\rfloor$, of the cubes $n=4$, $6$, $8$. Since
Theorem~\ref{thm:constrainedcube} controls the first term at every coupling,
the corollary reduces $D(n,\alpha)$ for a law that decomposes along the
averages to the cube condition $K^\rho_c$ for its averages, a problem of the
same form one scale up, in the metric $d_L$. Iterating it needs
Theorem~\ref{thm:constrainedcube} and the corollary with $S_k$ in place of
the plaquette form, which Theorem~\ref{thm:constrainedscales} below gives
with constants independent of $k$, and ends in
a cube condition for the coarsest averages, which is where a gap has to come
from: the quadratic approximation describes a massless field and has none.
The corollary is one step of the composition of
Remark~\ref{rem:constrainedopen}(a), not its conclusion.

On the lattice of spacing $2^k$ the blocks, the tree links, the active links
and the averages are those of Definition~\ref{def:blockgauge}, and after $k$
steps the averages of the quadratic approximation carry the form $S_k$. Let
$(S_{ab})$ be its matrix, $S_k(w)=\sum_{a,b}S_{ab}w_aw_b$ for finitely
supported $w$, and $d(a,b)$ the $\ell^\infty$ distance between the midpoints
of the links $a$ and $b$. Each link lies in six plaquettes of four links, and
the midpoints of the links of the plaquettes at $y$ and $y'$ are at distance
at most $|y-y'|_1+1$, so Theorem~\ref{thm:effectivelocal}(iii) gives, for
every non-decreasing $\phi\ge0$,
\begin{equation}\label{eq:Srows}
\sum_b|S_{ab}|\,\phi(d(a,b))\le24C\sum_{z\in\Z^4}e^{-\eta|z|_1}\phi(|z|_1+1),
\end{equation}
with $C$ and $\eta$ of that theorem. In particular $\sum_bS_{ab}\eta_b$
converges for every bounded field $\eta$. For $n$, $V$, $W$ as before, a
bounded exterior $\eta$ and values $v$, let $\gamma^{{\rm c},k}_V(\cdot\mid
\eta,v)$ be the law on $\R^V$ with density proportional to
\[
\exp\Bigl(-\frac b2\Bigl(\sum_{a,b\in V}S_{ab}w_aw_b+2\sum_{a\in V,\,b\notin
V}S_{ab}w_a\eta_b\Bigr)\Bigr)
\]
on the affine set $\{V_{y,\mu}(w)=v_{y,\mu},\ y\in W\}$, the conditional law
of the Gaussian with the form $bS_k$ given the exterior and the averages.
Define $C^{{\rm c},k}_{V,j}$, $K^{{\rm c},k}_c$, $D^k_{\rm c}(n,\alpha)$,
$r^{(k)}_w$ and $L^{(k)}_w$ as in Theorem~\ref{thm:constrainedcube} and
Corollary~\ref{cor:compose}, with $S_k$ in place of the plaquette form; for
$k=0$ they are the former ones.

\begin{lemma}\label{lem:combeslong}
Let $K$ be an invertible symmetric matrix indexed by a finite set $X$, with
$\|K^{-1}\|\le M_0$, and let $d:X\to\R$ and $\lambda>0$. If $\sum_b|K_{ab}|
(e^{\lambda|d(a)-d(b)|}-1)\le\frac1{2M_0}$ for every $a$, then $\|e^{\lambda
d}K^{-1}e^{-\lambda d}\|\le2M_0$.
\end{lemma}

\begin{proof}
$e^{\lambda d}Ke^{-\lambda d}=K+E$ with $|E_{ab}|\le|K_{ab}|(e^{\lambda|d(a)-
d(b)|}-1)$, a symmetric bound, so $\|E\|\le\frac1{2M_0}$ by the Schur test,
and the proof of Lemma~\ref{lem:combes} applies.
\end{proof}

\begin{theorem}\label{thm:constrainedscales}
Let $\lambda_1=10^{-215}$. For every $k\ge1$, every $b>0$, every even $n$
and every exterior link $j$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\gamma^{{\rm c},k}_V(\cdot\mid\eta,v)$ is a Gaussian law whose
covariance depends on neither $\eta$ nor $v$ and whose mean is affine in
$(\eta,v)$, and $C^{{\rm c},k}_{V,j}=\|u_j\|_1$, where $u_j\in\R^V$
minimises $S_k(u+\delta_j)$ subject to $Bu=g$, with $B$ and $g$ as in
Theorem~\ref{thm:constrainedcube};
\item $\sum_{e\in V}e^{2\lambda_1d(e)}u_j(e)^2\le10^{350}$ and $\|u_j\|_1\le
10^{607}e^{-\lambda_1r_j/2}$, where $d(e)=d(e,j)$ and $r_j=\min_{e\in V}d(e)$;
and $L^{(k)}_w\le10^{438}$ for every $w$;
\item $D^k_{\rm c}(n,\alpha)$ holds for every $\alpha\in(0,1)$ and every even
$n\ge10^{827}/\alpha$;
\item Corollary~\ref{cor:compose} holds on the lattice of spacing $2^k$,
with $S_k$ in place of the plaquette form, $L^{(k)}_w\le10^{438}$ and
$n\ge2\cdot10^{827}/\alpha$.
\end{enumerate}
None of these constants depends on $k$ or on $b$.
\end{theorem}

\begin{proof}
(i) Let $H=(S_{ab})_{a,b\in V}$. A vector $w\in\ker B$, extended by zero, lies
in the space $\Phi_W$ of the lattice of spacing $2^k$, so
Proposition~\ref{prop:effective}(iv) gives $\langle w,Hw\rangle=S_k(w)\ge
\frac1{52}|w|^2$ on $\ker B$. The proof of
Theorem~\ref{thm:constrainedcube}(i) applies, the exterior entering through
the linear term $\sum_{b\notin V}S_{ab}\eta_b$; changing $\eta_j$ by one
translates the mean by the minimiser of $\langle u,Hu\rangle+2\sum_{a\in V}
u_aS_{aj}=S_k(u+\delta_j)-S_k(\delta_j)$ subject to $Bu=g$.

(ii) The pair $(u_j,y)$ solves $K(u_j,y)=(f,sg)$ with $K$ built from $H$ and
$B$ as in Lemma~\ref{lem:saddle} and $f=-(S_{aj})_{a\in V}$. Since $Q_k(w)\le
24|w|^2$, Theorem~\ref{thm:effectiveupper} gives $\|H\|\le h=6144$; take
$s=4h=24576$. The bounds of Lemma~\ref{lem:saddle} for $(h,s)$ are at most
those for $(24,96)$, because $|x_1|$ and $|f|/s$ decrease while $h|x_1|$ and
$h/s$ do not change, so $\|K^{-1}\|\le M_0=105$ as in the proof of
Theorem~\ref{thm:constrainedcube}. Index the rows of $B$ by centres as there.
For $\phi(r)=e^{\lambda r}-1\le\lambda re^{\lambda r}$ and $\lambda\le\eta/2$,
\eqref{eq:Srows} bounds the row sums of Lemma~\ref{lem:combeslong} over $H$ by
\begin{multline*}
24C\lambda e^\lambda\sum_z(|z|_1+1)e^{-\eta|z|_1/2}\\
\le24C\lambda e^\lambda\Bigl(1+16\cdot24\,e^{\eta/2}\Bigl(\frac2\eta
\Bigr)^5\Bigr),
\end{multline*}
since at most $8r^3$ points have $|z|_1=r\ge1$ and $\sum_{r\ge1}r^pe^{-xr}\le
e^xp!/x^{p+1}$. The entries of $sB^\top$ add at most $\frac s8(e^\lambda-1)$
and a row of $sB$ gives $2s(e^\lambda-1)$. At $\lambda=\lambda_1$, with
$C=10^{26}$, $\eta=10^{-36}$ and $(2/\eta)^5=3.2\cdot10^{181}$, the first
sum is at most
\[
2.4\cdot10^{-188}e^{\lambda_1}(1+384e^{\eta/2}\cdot3.2\cdot10^{181})<2.95
\cdot10^{-4},
\]
while the other two add at most $\frac{17}8s(e^{\lambda_1}-1)<10^{-209}$.
So all the sums are below $3\cdot10^{-4}<\frac1{2M_0}$, and
Lemma~\ref{lem:combeslong} gives
\[
\|e^{\lambda_1d}K^{-1}e^{-\lambda_1d}\|\le210 .
\]
By~\eqref{eq:Srows},
\begin{multline*}
\|e^{\lambda_1d}f\|\le24Ce^{\lambda_1}\sum_ze^{-(\eta-\lambda_1)|z|_1}\\
=24Ce^{\lambda_1}\coth^4\frac{\eta-\lambda_1}2<4\cdot10^{172},
\end{multline*}
since $\coth x\le\frac1x+\frac x3$ and $2/(\eta-\lambda_1)
\le2.0001\cdot10^{36}$, and $\|e^{\lambda_1d}sg\|\le e^{\lambda_1}s/16$, which gives the
first bound, as $(210(4\cdot10^{172}+2\cdot10^3))^2<10^{350}$. The links with base at $\ell^\infty$ distance $m$ from the base
of $j$ number at most $4(64m^3+16m)$, with midpoints at distance at least
$m-1$, so
\[
Z(x)=\sum_ee^{-xd(e)}\le4e^x\Bigl(1+\frac{384e^x}{x^4}+\frac{16e^x}{x^2}
\Bigr),
\]
and $Z(\lambda_1)\le4.004(1+384.4\cdot10^{860}+16.1\cdot10^{430})<10^{864}$,
by $e^{2\lambda_1}\le1.001$.
As $d\ge r_j$ on $V$, the Cauchy--Schwarz inequality gives $\|u_j\|_1^2\le
10^{350}e^{-\lambda_1r_j}Z(\lambda_1)$. Finally $(r^{(k)}_w,y)$ solves
$K(r^{(k)}_w,y)=(0,se_w)$; measuring $d$ from the centre of the row $w$,
we get $\sum_ee^{2\lambda_1d(e)}r^{(k)}_w(e)^2\le(210s)^2$ and, since
$Z(2\lambda_1)\le4.004(1+24.1\cdot10^{860}+4.1\cdot10^{430})<9.7\cdot
10^{861}<(9.85\cdot10^{430})^2$ and $210s<5.17\cdot10^6$, $L^{(k)}_w\le210s\,
Z(2\lambda_1)^{1/2}<10^{438}$.

(iii) The exterior links of a class have their bases at $\ell^\infty$ distance
$m\ge1$ from $[0,n-1]^4$; at most $4((n+2m)^4-(n+2m-2)^4)\le128(n^3+8m^3)$
of them have distance $m$, and for them $r_j\ge m-1$. With
$q=\lambda_1/2$, (ii) gives
\[
K^{{\rm c},k}_c\le10^{607}\cdot128\,e^{2q}\Bigl(\frac{n^3}q+\frac{48}{q^4}
\Bigr),
\]
which is at most $\alpha N_n=\alpha(n/2)^4$ when $n\ge10^{827}/\alpha$: with
$1/q=2\cdot10^{215}$ and $e^{2q}\le1.001$ the first term is at most
$2.57\cdot10^{824}n^3\le\alpha n^4/32$ for $n\ge8.3\cdot10^{825}/\alpha$, and
the second at most $9.9\cdot10^{1471}\le\alpha n^4/32$ for
$n^4\ge3.2\cdot10^{1473}/\alpha$, which holds since $n^4\ge10^{3308}/\alpha^4$.

(iv) The proof of Corollary~\ref{cor:compose} uses the plaquette form only
through Theorem~\ref{thm:constrainedcube}, the translation property of (i)
and the bound on $L_w$, which (i)--(iii) provide.
\end{proof}

The constants are poor because the strip of Theorem~\ref{thm:effectivelocal}
has width $10^{-36}$.
What the theorem adds is that none of them depends on the scale: the
constrained cube condition holds with one cube side at every scale, and the
weights $L^{(k)}_w$ of the metrics $d_L$ are bounded uniformly. It does not
compose the scales. The cube condition $K^\rho_c$ that
Corollary~\ref{cor:compose} leaves at scale $k$ concerns the law of the
averages given the fine exterior, in the metric $d_L$, and it has to be turned
into the cube condition of the law one scale up; that step and the cube
condition for the coarsest averages are open, and in the quadratic
approximation the coarsest averages carry a massless Gaussian, so a gap has
to come from beyond it.

\begin{remark}\label{rem:constrainedopen}
Theorem~\ref{thm:constrainedcube} is the weak-coupling half of the
constrained route at leading order, and Theorem~\ref{thm:transfer} cannot
use it as it stands. Four steps remain, each an open problem.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Composition.} $D_{\rm c}$ holds the block averages fixed. A gap
in physical units needs a theorem that combines the constrained conditions
at all scales with a cube condition for the coarsest averages, in the place
of Theorem~\ref{thm:transfer}. Corollary~\ref{cor:compose} is one step of
it, Proposition~\ref{prop:effective}(iv) gives the gap at every scale, and
Theorem~\ref{thm:effectiveupper} the equivalence of $S_k$ and $Q_k$
uniformly in $k$, Theorem~\ref{thm:effectivelocal} the locality of $S_k$
uniformly in $k$, and Theorem~\ref{thm:constrainedscales} the constrained
cube condition and the bounds on the weights $L_w$ at every scale with
constants independent of $k$. Turning the cube condition for the averages
into that of the law one scale up, and a cube condition for the coarsest
averages, are open.
\item \emph{Beyond the quadratic approximation.} For the Wilson measure the
block averages are products of group elements along paths, their level sets
are curved, and the Bakry--\'Emery tensor of Sec.~\ref{sec:curvature} is
negative at large fields; Theorem~\ref{thm:blockgap} controls only the small
fields, and the large fields have to be split off as in Ba{\l}aban's
analysis~\cite{Bal89b}. For the straight paths between block roots the
group-valued estimate holds for all fields (Theorem~\ref{thm:pathcoercive}),
but that map does not compose across scales
(Proposition~\ref{prop:thinpath}), and for every compact connected group no continuous covariant
map treats the transverse positions of a block alike
(Proposition~\ref{prop:nomean}). The cut-off average of
Theorem~\ref{thm:cutoff} is coercive for all fields and agrees with the
averages to first order, with constants for one step; on torus-valued
fields of small curvature it composes (Theorem~\ref{thm:torusscales}), and
for every compact group it composes on fields whose curvature is small at
every scale with a small sum (Theorem~\ref{thm:smallscales}); under the Wilson measure
the remaining large fields form microscopic clusters
(Corollary~\ref{cor:defectclusters}), but the conditional estimate needed
near them is open. Away from them, on the fibres of the cut-off average,
the Hessian of the action along the fibre is at least $\lambda(\frac1{26}-
c_G\kappa)$ at every background with plaquettes at most $\kappa$
(Theorem~\ref{thm:smallfibre}), and on a convex chart of the fibre the
constrained law satisfies a Brascamp--Lieb inequality for large $\lambda$
(Theorem~\ref{thm:fibrechart}), and on a product chart its covariances
decay exponentially (Theorem~\ref{thm:chartdecay}), and the mass off
that chart is small on most fibres of the $\SU(2)$ Wilson measure
(Theorem~\ref{thm:offchart}) and on every fibre through a field with small
plaquettes (Corollary~\ref{cor:calmfibres}), and on every fibre the law
concentrates near the least action of its regular fields
(Proposition~\ref{prop:everyfibre}); the remaining
small-field steps are listed in Remark~\ref{rem:chartdecayopen}.
\item \emph{Second order.} Let $b_0=11N/(48\pi^2)$ for $\SU(N)$, $t=2b_0\log2$,
and let $g_m^{-2}=g_*^{-2}+tm$ be the one-loop coupling $m$ steps above a
matching scale. Comparison with integrals gives $\sum_{m\le M}g_m^2=
t^{-1}\log M+O(1)$ and $\sum_mg_m^4\le\pi^2/(6t^2)$~\cite{Loc26}. A loss $1+cg_m^2$ per step therefore
compounds to a power of $M$, and a step from one scale to the next has to be
exact at order $g^2$, with that term absorbed into the running coupling and
the normalisation of the field, and remainders of order $g^4$.
\item \emph{Crossover and existence.} The passage from weak coupling to the
strong-coupling range of Sec.~\ref{sec:su2}--\ref{sec:su3blocks} and the
existence of the limit, (E), are untouched.
\end{enumerate}
The renormalisation group needed for (a) and (b) is the ultraviolet half of
(E), so the constrained route places both residues on one construction.
\end{remark}

\subsection{Path blocks for the group-valued links}\label{ssec:pathblocks}

Remark~\ref{rem:constrainedopen}(b) asks for estimates on the actual
group-valued links. They can be proved for a coarser block map, the
straight path between block roots, and this map exhibits the second half of
the difficulty: it does not compose across scales. A topological argument
shows why no continuous map that treats the transverse positions alike can
take its place.

Let $G\subset\U(r)$ be a compact matrix group, $\delta(A,B)=\lVert A-B
\rVert_{\rm HS}$, which is invariant under left and right multiplication,
and work on the periodic lattice of side $2L$ with the block tree of
Definition~\ref{def:blockgauge}, all fifteen tree links of each block equal
to $I$. Write $\mathcal B$ for the number of blocks. The \emph{path map} is
\[
V^{\rm p}_{y,\mu}(U)=U_{2y+e_\mu,\mu},
\]
the product along the straight path from $2y$ to $2y+2e_\mu$, whose first
link is a tree link; it transforms as a link under the gauge
transformations at the block roots. Fixing $V^{\rm p}=v$ fixes four of the
$49$ active links of each block, so the fibre is $G^{45\mathcal B}$, and
the Wilson law in the tree gauge restricts to it with product Haar measure
as reference, since the tree gauge has unit Jacobian. The
\emph{reconstruction} $R(v)$ puts $R_{2y+o,\mu}=v_{y,\mu}$ if $o_\mu=1$ and
$R_{2y+o,\mu}=I$ otherwise. For $U$ in the fibre of $v$ put
\[
D_v(U)^2=\sum_e\delta(U_e,R_e(v))^2,\qquad Q(U)=\sum_p\delta(U_p,I)^2,
\]
the first sum having zero terms on the tree and path links, and let
$Q_1(v)=\sum_P\delta(v_P,I)^2$ on the coarse lattice.

\begin{lemma}\label{lem:anchorcube}
For vectors $z_a$ of a real Hilbert space indexed by $a\in\{0,1\}^3$, with
$z_0=0$,
\[
\sum_a\lVert z_a\rVert^2\le\frac{3+\sqrt7}2\sum_{\{a,a'\}}\lVert z_a-
z_{a'}\rVert^2\le3\sum_{\{a,a'\}}\lVert z_a-z_{a'}\rVert^2,
\]
the sums on the right over the twelve edges of the cube.
\end{lemma}

\begin{proof}
It suffices to treat real numbers. The right side is $\ip z{L_0z}$, where
$L_0$ is the Laplacian of the cube with the vertex $0$ deleted, and the
claim is that its least eigenvalue is $3-\sqrt7$. The permutations of the
coordinates commute with $L_0$. On the functions $f_k$ of the level $k=
|a|$, $L_0$ acts by $f_1\mapsto3f_1-2f_2$, $f_2\mapsto3f_2-2f_1-f_3$,
$f_3\mapsto3f_3-3f_2$, whose characteristic polynomial in $t=3-\lambda$ is
$t^3-7t$; the eigenvalues are $3$ and $3\pm\sqrt7$. On the functions of
levels one and two whose sum over each level vanishes, indexed by the
coordinate that is one at level one and zero at level two, $L_0$ acts by
the matrix $\bigl(\begin{smallmatrix}3&1\\1&3\end{smallmatrix}\bigr)$, with
eigenvalues $2$ and $4$; at level three these functions vanish. The two
spaces have dimensions $3$ and $4$ and span $\R^7$. Finally $1/(3-\sqrt7)=
(3+\sqrt7)/2<3$.\footnote{The constant $(3+\sqrt7)/2$ is attained by a
function of the level $|a|$ alone, so it is the best constant in the
lemma.}
\end{proof}

\begin{theorem}\label{thm:pathcoercive}
For every $G\subset\U(r)$, every $L\ge1$, every $v$ and every $U$ in the
fibre of $v$,
\[
D_v(U)^2\le224\,Q(U).
\]
\end{theorem}

\begin{proof}
Let $I_0$ be the sum of $\delta(U_e,I)^2$ over the active links inside the
blocks and $J_0$ the sum of $\delta(U_e,v_{y,\mu})^2$ over the links that
leave $B(y)$ in the direction $\mu$, so $D_v^2=I_0+J_0$. For an active link
inside a block, the chain of plaquettes in the proof of
Theorem~\ref{thm:blockgap} applies to group elements: each plaquette of the
chain has its two transverse links on the tree, so the holonomy is the
product of two consecutive links of the chain, and invariance of $\delta$
with the triangle inequality gives $\delta(U_e,I)^2\le k\sum_i\delta(U_{p_i}
,I)^2$ with $k\le3$. The loads are those of that proof, so $I_0\le8Q_{\rm
in}$. Fix $y,\mu$ and label the eight links leaving $B(y)$ by the
transverse offset $a\in\{0,1\}^3$; the link $a=0$ is the path link and
equals $v_{y,\mu}$. For a transverse edge $\{a,a'\}$ the face plaquette
has holonomy $U_a\psi'U_{a'}^{-1}\psi^{-1}$ with $\psi,\psi'$ links inside
the two blocks, so $\delta(U_a,U_{a'})\le\delta(U_p,I)+\delta(\psi,I)+
\delta(\psi',I)$. Lemma~\ref{lem:anchorcube} with $z_a=U_a-v_{y,\mu}$ in
the real Hilbert--Schmidt space and Cauchy--Schwarz bound the eight terms by
$9$ times the sum of the three squares over the twelve edges. Each face
plaquette occurs once, and each link inside a block occurs once for each of
the three directions other than its own, as in the proof of
Theorem~\ref{thm:blockgap}. Hence $J_0\le9Q_{\rm face}+27I_0$ and
$D_v^2\le28I_0+9Q_{\rm face}\le224\,Q$.
\end{proof}

The bound holds for all fields, with no small-field condition and no
logarithmic chart; Theorem~\ref{thm:blockgap} is its linearisation for the
averages, with the better constant $52$.

\begin{proposition}\label{prop:pathenergy}
$Q_1(V^{\rm p}(U))\le4Q(U)$, $Q(R(v))=4Q_1(v)$ and $Q(U)\le8Q_1(v)+
48D_v(U)^2$ for $U$ in the fibre of $v$; if $Q_1(v)=0$, then $Q(U)\le
24D_v(U)^2$.
\end{proposition}

\begin{proof}
The holonomy of a coarse plaquette is that of the square of side two at
$2y$, a product of four conjugated fine plaquette holonomies, so
$\delta(v_P,I)\le\sum_{p\subset P}\delta(U_p,I)$; these squares tile each
coordinate plane, which gives the first bound. In $R(v)$ only the
plaquettes with offset one in both directions carry holonomy, equal to that
of the coarse plaquette, four for each $P$. For any plaquette,
telescoping gives $\delta(U_p,R_p)\le\sum_{e\in p}\delta(U_e,R_e)$, so
$\delta(U_p,I)^2\le2\delta(R_p,I)^2+8\sum_{e\in p}\delta(U_e,R_e)^2$, and
each link lies in six plaquettes. If $Q_1(v)=0$, every $R_p$ is $I$ and the
factor $2$ is not needed.
\end{proof}

Let $m=45\mathcal B$, let the action be $\lambda Q$ with $\lambda\ge0$
(for $\SU(N)$, $\lambda=\beta/(2N)$ up to a constant), and put
\[
z_G(t)=\int_Ge^{-t\delta(g,I)^2}dg,\qquad Z_\lambda(v)=\int_{G^m}
e^{-\lambda Q(U)}dU,
\]
with normalised Haar measures, the integral over the fibre of $v$.

\begin{theorem}\label{thm:pathZ}
For every $v$,
\[
e^{-8\lambda Q_1(v)}z_G(48\lambda)^m\le Z_\lambda(v)\le e^{-\lambda
Q_1(v)/8}z_G(\lambda/448)^m,
\]
and if $Q_1(v)=0$, then $z_G(24\lambda)^m\le Z_\lambda(v)\le z_G(\lambda/
224)^m$. Let $A_\lambda=z_G(\lambda/448)/z_G(24\lambda)$. Under the
conditional law at such a $v$,
\[
\E\,e^{\lambda D_v^2/448}\le A_\lambda^m,\qquad \E\,\delta(U_e,I)^2\le
\frac{20160}\lambda\log A_\lambda
\]
for each link $e$ when $v\equiv I$, and $A_\lambda\to10752^{q/2}$ as
$\lambda\to\infty$ if $G$ has dimension $q\ge1$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:pathcoercive} and Proposition~\ref{prop:pathenergy},
$Q\ge\frac12(D_v^2/224+Q_1/4)$ and $Q\le8Q_1+48D_v^2$. Each term of
$D_v^2$ involves one free link, and right multiplication by $R_e(v)^{-1}$
preserves Haar measure, so $\int e^{-tD_v^2}dU=z_G(t)^m$; this gives the
two bounds, and the flat case is the same with $Q\le24D_v^2$. Next,
$-\lambda Q+\lambda D_v^2/448\le-\lambda D_v^2/448$, and integration with
the lower bound gives the exponential moment; Jensen's inequality gives
$\E D_v^2\le(448m/\lambda)\log A_\lambda$. When $v\equiv I$ the law is
invariant under translation by blocks, so the $\mathcal B$ links of each
of the $45$ classes have equal expectations, and $448\cdot45=20160$.
Finally, in exponential coordinates $\delta(e^X,I)^2=\lVert X\rVert^2+
O(\lVert X\rVert^4)$ and the Haar density is smooth and positive at $0$,
while $\delta(\cdot,I)$ is bounded below away from $I$; so $z_G(t)\sim c_G
t^{-q/2}$, and the ratio at $\lambda/448$ and $24\lambda$ tends to
$(24\cdot448)^{q/2}$.
\end{proof}

So the fluctuations of the free links around a flat path field are of
order $\lambda^{-1/2}$ uniformly in the volume, for the group variables
themselves. The path map cannot be iterated, however, and this is where it
differs from the averages. Write $V^{{\rm p},k}$ for the $k$-fold path map,
the straight path of length $s=2^k$, and $Q_k$ for the plaquette energy of
the lattice of spacing $s$.

\begin{proposition}\label{prop:thinpath}
On the periodic lattice of side $3s$, $s=2^k$, there are $\SU(2)$ fields in
the tree gauge with
\[
\frac{Q(U)}{Q_k(V^{{\rm p},k}(U))}=s\sin^2\frac\pi{2s}\le\frac{\pi^2}{4s}.
\]
For the averages, by contrast, $Q_k(V^{(k)}(\varphi))\le Q(\varphi)$ for
every $k$ in the quadratic approximation
(Proposition~\ref{prop:effective}(i)).
\end{proposition}

\begin{proof}
Let $T=\operatorname{diag}(i\pi/2,-i\pi/2)$. Put the $s/2$ links in the
direction $0$ at $(j,0,0,0)$, $j$ odd, $j<s$, equal to $e^{2T/s}$ and all
other links equal to $I$. These links have offset one in the direction $0$,
so the tree gauge holds, and the links at even $j$ are tree links. The
path from $0$ to $se_0$ carries $e^T$ and every other path carries $I$, so
one coarse link is $e^T$, and it lies in six coarse plaquettes, each with
$\delta^2=\lVert e^T-I\rVert_{\rm HS}^2=4$: $Q_k=24$. No fine plaquette
contains two of the changed links, since the two links of a plaquette in
the direction $0$ differ in a transverse coordinate, so there are $3s$
nonzero fine plaquettes, each with $\delta^2=8\sin^2(\pi/2s)$, and
$Q=24s\sin^2(\pi/2s)$. Gauge covariance of the path map makes the ratio
gauge invariant.
\end{proof}

A field concentrated on one thin path carries a coarse curvature of order
one at a fine cost of order $1/s$. In the averages it is one transverse
position among $s^3$ and enters with the weight $s^{-3}$, which is why the
averages compose and the paths do not. The two properties needed for
Remark~\ref{rem:constrainedopen}(a) and (b) are therefore held by two
different maps: the paths give a global estimate for the group-valued links
on fibres that do not compose, and the averages compose on linear fibres
that exist only in the quadratic approximation.

A block map with both properties cannot treat the transverse positions
alike and be continuous, for any compact connected gauge group. Let $s=2^k$
and let $V$ be a map of the links with both ends in $B(y)\cup B(y+e_\mu)$,
blocks of side $s$, to $G$. Call it \emph{covariant} if
$V(U^h)=h_1V(U)h_2^{-1}$ for every gauge transformation $h$ equal to $h_1$ on
$B(y)$ and to $h_2$ on $B(y+e_\mu)$, and \emph{normalised} if $V(I)=I$. The
path map and its iterates are covariant, normalised and continuous. Let $T$
be the set of the $s^3$ links in the direction $\mu$ from $B(y)$ to
$B(y+e_\mu)$, and for $u\in G^T$ let $U(u)$ carry $u_t$ on the link $t\in T$
and $I$ on every other link (Fig.~\ref{fig:pathblocks}). Let $S\subset G$ be a
maximal torus, of dimension $\ell$; a basis of the kernel of its exponential
map identifies $S$ with $(\R/2\pi\Z)^\ell$ and its first homology with
$\Z^\ell$.

\begin{proposition}\label{prop:nomean}
Let $G\subset\U(r)$ be a compact connected Lie group of positive dimension,
let $V$ be covariant and normalised, and let $F(u)=V(U(u))$ be continuous on
$G^T$. Then $F$ maps $S^T$ into $S$, and the integer matrices $W_t$ by which
the maps $u_t\mapsto F(u)$, $u_t\in S$, $u_{t'}=I$ for $t'\ne t$, act on
$H_1(S)=\Z^\ell$ satisfy
\[
\sum_{t\in T}W_t=I_\ell .
\]
Hence some $W_t\ne0$, so that the map $u_t\mapsto V(U(u))$ on fields equal
to $I$ off the link $t$ is not homotopic to a constant on $S$, and, if
$|T|\ge2$, no transitive group of permutations of $T$ leaves $F$ invariant.
For $G=\SU(2)$, $\ell=1$, the $W_t$ are integers adding up to one, and some
field equal to $I$ off one link of $T$ has $V=-I$.
\end{proposition}

\begin{proof}
The gauge transformation equal to $g$ on $B(y)\cup B(y+e_\mu)$ maps $U(u)$ to
$U(gug^{-1})$, since the links equal to $I$ stay $I$, and the one equal to
$g$ on $B(y)$ and to $I$ on $B(y+e_\mu)$ maps it to $U(gu)$. So
$F(gug^{-1})=gF(u)g^{-1}$ and $F(gu)=gF(u)$, and with $F(I)=I$ the second
gives $F(g,\dots,g)=g$. If every $u_t$ lies in $S$, every $g\in S$ fixes $u$
under conjugation, so $F(u)$ commutes with $S$; in a compact connected Lie
group a maximal torus is its own centraliser~\cite{Hel01}, so $F(u)\in S$.
Therefore $F$ restricts to a continuous map $f:S^T\to S$. The first homology
of $S^T$ is $\bigoplus_{t\in T}\Z^\ell$, the $t$-th summand coming from the
inclusion of the $t$-th factor with the identity elsewhere, so $f$ acts on it
by $(x_t)_t\mapsto\sum_tW_tx_t$. The diagonal map $S\to S^T$ acts by
$x\mapsto(x,\dots,x)$, and $f$ composed with it is the identity of $S$
because $F(g,\dots,g)=g$. Hence $\sum_tW_t=I_\ell$. If all $W_t$ vanished the
sum would vanish, and a map of tori that is homotopic to a constant acts by
zero on homology. A transitive permutation group preserving $F$ would make all
$W_t$ equal to one matrix $W$, and $|T|\,W=I_\ell$ has no integer solution
for $|T|\ge2$. For $\SU(2)$, $S$ is a circle through $-I$, and a loop of
nonzero degree in a circle is onto.
\end{proof}

For the path map, $W_t$ is the identity at the position of the path and zero
elsewhere. Averages of the path holonomies weigh the positions alike, so by
the proposition they have no continuous covariant extension to all of
$G^T$, for $\SU(N)$ and for every compact simple group. Ba{\l}aban's averages
are defined only on fields whose plaquettes are small, and the large fields
are split off~\cite{Bal84a,Bal89b}. A block map with both properties for all
fields is therefore discontinuous or, like the path map, not invariant under
the transverse symmetries of the block. Theorem~\ref{thm:cutoff} below gives
a continuous one whose departure from the symmetry is confined to large
fields.\footnote{That spheres and tori carry no continuous symmetric mean goes
back to Aumann~\cite{Aum44} and Eckmann~\cite{Eck54}; the proof above is
their homology argument in gauge-covariant form, with the links of the slice
$T$ as the arguments of the mean and a maximal torus in place of the
circle.}

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_pathblocks.png}
\caption{(a) Two adjacent blocks $B(y)$, $B(y+e_\mu)$ of side $s=4$, drawn
in three of the four dimensions. The black segment is the straight path
between the roots, the coarse link of the path map. The blue links form the
slice $T$ of Proposition~\ref{prop:nomean}. The red links carry the field of
Proposition~\ref{prop:thinpath}: a path whose holonomy is that of a coarse
link of order one, at a fine energy of order $1/s$. (b) For $\SU(2)$, two coordinates of
the torus $(\R/2\pi\Z)^T$ of slice fields with values in a maximal torus.
The diagonal is pure gauge and is sent to a loop of degree one, so the
degrees $W_t$ of the coordinate loops add up to one.}
\label{fig:pathblocks}
\end{figure*}

The proposition leaves room for a map that treats the positions alike to
first order and breaks the symmetry only where the field is large. For a
coarse link $(y,\mu)$ and $x\in B(y)$ put
\[
P_x=U_{x,\mu}U_{x+e_\mu,\mu},
\]
the product along the straight path of length two from $x$ to $x+2e_\mu$.
In the tree gauge it is the parallel transport from $2y$ to $2y+2e_\mu$
through $x$ and $x+2e_\mu$, it transforms as a link under the gauge
transformations at the block roots, and $P_{2y}=V^{\rm p}_{y,\mu}$, since
the first link of that path is a tree link. Let $\mathfrak g$ be the Lie
algebra of $G$, $\lVert X\rVert$ the Hilbert--Schmidt norm and $\log$ the
principal logarithm of unitary matrices without the eigenvalue $-1$.

\begin{lemma}\label{lem:logbound}
If $g$ is unitary and $\delta(g,I)\le1$, then $\lVert\log g\rVert\le\frac\pi
3\,\delta(g,I)$. If $X$ is skew-Hermitian, then $\delta(e^X,I)\le\lVert
X\rVert$.
\end{lemma}

\begin{proof}
Let $e^{i\theta_j}$, $|\theta_j|\le\pi$, be the eigenvalues of $g$. Then
$\delta(g,I)^2=\sum_j4\sin^2(\theta_j/2)$ and $\lVert\log g\rVert^2=\sum_j
\theta_j^2$. Each term of the first sum is at most $1$, so $|\theta_j|\le
\pi/3$, and $\theta/(2\sin(\theta/2))$ increases on $(0,\pi)$ and equals
$\pi/3$ at $\theta=\pi/3$. The second statement is $|e^{i\theta}-1|\le
|\theta|$ for the eigenvalues of $X$.
\end{proof}

Let $\rho_G\in(0,1]$ be such that $\log g\in\mathfrak g$ for every $g\in G$
with $\delta(g,I)\le\rho_G$.\footnote{The exponential map of $G$ is a
diffeomorphism from a ball of $\mathfrak g$ of operator-norm radius less than
$\pi$ onto a neighbourhood $N$ of $I$ in $G$, on which it inverts the
principal logarithm, and $N$ contains $\{g\in G:\delta(g,I)\le\rho\}$ for
small $\rho>0$. For $\U(r)$ one may take $\rho_G=1$. For $\SU(N)$ one may
take $\rho_G=\min\{1,5/\sqrt N\}$: by Lemma~\ref{lem:logbound} the trace of
$\log g$ has modulus at most $\sqrt N\,\pi\rho_G/3<2\pi$, and it lies in
$2\pi i\Z$. Some restriction is needed: on the circle $\{\operatorname{diag}
(z,z^7)\}\subset\U(2)$ the point $z=e^{2\pi i/7}$ has $\delta(g,I)<1$ but
$\log g\notin\mathfrak g$.} Let $\phi(t)=\min\{1,\max\{0,2-2t\}\}$, which
equals $1$ on $[0,\frac12]$ and $0$ on $[1,\infty)$, put
\[
\chi_{y,\mu}(U)=\phi\Bigl(\rho_G^{-1}\max_{x\in B(y)}\delta(P_x,P_{2y})
\Bigr),
\]
and define the \emph{cut-off average}
\begin{equation}\label{eq:cutoff}
V^\sharp_{y,\mu}(U)=P_{2y}\exp\Bigl(\frac{\chi_{y,\mu}(U)}{16}\sum_{x\in
B(y)}\log\bigl(P_{2y}^{-1}P_x\bigr)\Bigr),
\end{equation}
the exponential factor being $I$ when $\chi_{y,\mu}(U)=0$
(Fig.~\ref{fig:cutoff}). When every path is close to the straight one it is
the average of the sixteen paths taken in the chart at $P_{2y}$; when some
path is far from it, it is the path map.

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_cutoff.png}
\caption{(a) A block $B(y)$ of side two and the next block in the direction
$\mu$, drawn in three of the four dimensions. Green dashed: the tree links,
equal to $I$. Blue: the paths $P_x$ of length two from the sites of $B(y)$,
each joining $2y$ to $2y+2e_\mu$ through the trees; black: the straight path
$P_{2y}$, the coarse link of the path map. The cut-off average is the mean of
the sixteen paths in the chart at $P_{2y}$ while every path is close to it.
(b) For $\SU(2)$ and one link $e^{\theta X}$, $X=\operatorname{diag}(i,-i)$,
the angle of $V^\sharp$ when the link lies on the straight path (black) or at
another transverse position (blue), with $\rho_G=1$. Both equal $\theta/8$,
the block average, while $\chi=1$; past the cut-off they are the path map,
$\theta$ and $0$, so the slice windings are $1$ and $0$.}
\label{fig:cutoff}
\end{figure*}

\begin{theorem}\label{thm:cutoff}
For every compact $G\subset\U(r)$ the cut-off average is continuous,
covariant and normalised, and the following hold, with $c=\pi/3$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\delta(P_x,P_{2y})\le\rho_G/2$ for every $x\in B(y)$, then
$V^\sharp_{y,\mu}(U)=P_{2y}\exp\bigl(\frac1{16}\sum_x\log(P_{2y}^{-1}P_x)
\bigr)$. For $\varphi$ with values in $\mathfrak g$, vanishing on the tree
links,
\[
V^\sharp_{y,\mu}(e^{t\varphi})=I+t\,V_{y,\mu}(\varphi)+O(t^2),
\]
with $V_{y,\mu}$ the block average of Definition~\ref{def:blockgauge}.
\item For every field $U$ in the tree gauge,
\begin{align*}
\sum_{y,\mu}\sum_{x\in B(y)}\delta(P_x,P_{2y})^2&\le896\,Q(U),\\
\sum_{y,\mu}\delta\bigl(V^\sharp_{y,\mu}(U),V^{\rm p}_{y,\mu}(U)\bigr)^2
&\le56c^2\,Q(U),\\
\sum_e\delta\bigl(U_e,R_e(V^\sharp(U))\bigr)^2&\le(448+896c^2)\,Q(U),\\
Q_1\bigl(V^\sharp(U)\bigr)&\le(8+2688c^2)\,Q(U),
\end{align*}
and $448+896c^2<1431$, $8+2688c^2<2956$.
\item In the setting of Proposition~\ref{prop:nomean} with $s=2$, $W_t$ is
the identity at the position of the straight path and $0$ at the seven
others.
\item If $U$ equals $I$ except on one link from $B(y)$ to $B(y+e_\mu)$,
where it equals $g$ with $\delta(g,I)\le\rho_G/2$, then $V^\sharp_{y,\mu}(U)=
\exp(\frac18\log g)$, at each of the eight transverse positions of the link;
the path map gives $g$ at one position and $I$ at the seven others.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $P=P_{2y}$, $v_x=P^{-1}P_x$ and $m=\max_x\delta(v_x,I)=\max_x\delta(P_x
,P)$. Where $m<\rho_G$, every $\log v_x$ lies in $\mathfrak g$, depends
continuously on $U$ by Lemma~\ref{lem:logbound}, which keeps the eigenvalues
of $v_x$ away from $-1$, and the exponent of~\eqref{eq:cutoff} lies in
$\mathfrak g$, so $V^\sharp\in G$. Where $m\ge\rho_G$, $V^\sharp=P$. As $m$
increases to $\rho_G$ the exponent has norm at most $\chi c\rho_G\to0$, so
$V^\sharp$ is continuous. Let $h$ be a gauge transformation equal to $h_1$
on $B(y)$ and to $h_2$ on $B(y+e_\mu)$. The middle point $x+e_\mu$ of each
path lies in one of the two blocks, so $P_x\mapsto h_1P_xh_2^{-1}$ and
$v_x\mapsto h_2v_xh_2^{-1}$; $\delta$ is invariant and $\log$ is equivariant
under unitary conjugation, so $\chi$ is unchanged and $V^\sharp\mapsto h_1
V^\sharp h_2^{-1}$. At $U=I$ every $v_x$ is $I$, so $V^\sharp(I)=I$.

(i) The first statement is $\chi=1$. If $U=e^{t\varphi}$ with $\varphi=0$ on
the tree, then $P=I+t\varphi_{2y+e_\mu,\mu}+O(t^2)$ and
$\log v_x=t(\varphi_{x,\mu}+\varphi_{x+e_\mu,\mu}-\varphi_{2y+e_\mu,\mu})+
O(t^2)$, and for small $t$ the condition of the first statement holds. The
mean over the sixteen $x$ is $t(V_{y,\mu}(\varphi)-\varphi_{2y+e_\mu,\mu})
+O(t^2)$, since $\varphi_{2y,\mu}=0$, and multiplying by $P$ gives the
claim.

(ii) In the tree gauge $P=v_{y,\mu}:=V^{\rm p}_{y,\mu}(U)$. If $o_\mu=0$,
then $U_{x+e_\mu,\mu}$ is the link leaving $B(y)$ at the transverse offset of
$x$, and invariance of $\delta$ with the triangle inequality gives
$\delta(P_x,P)\le\delta(U_{x,\mu},I)+\delta(U_{x+e_\mu,\mu},v_{y,\mu})$; if
$o_\mu=1$, the roles of the two links are exchanged. Each link leaving a
block in the direction $\mu$ occurs for two sites $x$ of that block, and
each link in the direction $\mu$ with $o_\mu=0$ occurs once for the block
containing it and once for the block before it. With $(a+b)^2\le2a^2+2b^2$
and the notation of the proof of Theorem~\ref{thm:pathcoercive}, the sum is
at most $2(2I_0+2J_0)=4D_v^2\le896Q$. Next, if $\chi>0$,
Lemma~\ref{lem:logbound} and the Cauchy--Schwarz inequality give
\begin{align*}
\delta(V^\sharp,P)&\le\Bigl\lVert\frac\chi{16}\sum_x\log v_x\Bigr\rVert\le
\frac c{16}\sum_x\delta(v_x,I)\\
&\le\frac c4\Bigl(\sum_x\delta(P_x,P)^2\Bigr)^{1/2},
\end{align*}
and the second bound follows from the first, $896c^2/16=56c^2$. The
reconstruction $R(V^\sharp)$ agrees with $R(v)$ on the links with $o_\mu=0$,
and on the eight links with $o_\mu=1$ of each block and direction
$\delta(U_e,V^\sharp)^2\le2\delta(U_e,v)^2+2\delta(V^\sharp,v)^2$; so the
third sum is at most $2D_v^2+16\cdot56c^2Q\le(448+896c^2)Q$. Finally, write
$V^\sharp=vM$. Removing the four factors $M$ from the holonomy of a coarse
plaquette one at a time changes $\delta(\cdot,I)$ by at most $\delta(M,I)$
each time, so $\delta(V^\sharp_P,I)^2\le2\delta(v_P,I)^2+8\sum_{\ell\in P}
\delta(M_\ell,I)^2$. Each coarse link lies in six coarse plaquettes, so
$Q_1(V^\sharp)\le2Q_1(v)+48\cdot56c^2Q$, and $Q_1(v)\le4Q$ by
Proposition~\ref{prop:pathenergy}. The numerical bounds use $c^2<1.0967$.

(iii) For $s=2$ the slice $T$ consists of the eight links leaving $B(y)$,
and the links inside the blocks are $I$, so $P_x=u_{a}$ for the transverse
offset $a$ of $x$, two sites for each $a$. Let $t$ be a position other than
the straight path and $u_{t'}=I$ for $t'\ne t$. Then $P=I$, two of the
$v_x$ equal $u_t$ and the others $I$, so $F(u)=\exp(\frac18\chi\log u_t)$
with $\chi=\phi(\delta(u_t,I)/\rho_G)$. On $S$ the maps
$u_t\mapsto\exp(\frac\lambda8\chi\log u_t)$, $0\le\lambda\le1$, are
continuous by the argument above and take values in $S$, since $\log u_t$
commutes with $S$ and the centraliser of a maximal torus in $\mathfrak g$ is
its Lie algebra; they join $F$ to the constant $I$, so
$W_t=0$. By Proposition~\ref{prop:nomean} the $W_t$ add up to the identity,
which is therefore the matrix at the straight path.

(iv) At the straight path, $P_x=g$ for the two sites with transverse offset
$0$ and $P_x=I$ for the others, so $V^\sharp=g\exp(-\frac{14}{16}\log g)=
\exp(\frac18\log g)$; at another position, $P=I$ and two of the $P_x$ equal
$g$, so $V^\sharp=\exp(\frac2{16}\log g)$.
\end{proof}

The small-field part of~\eqref{eq:cutoff} is Ba{\l}aban's averaging
operation~\cite{Bal85a}; the cut-off extends it to all fields with the
bounds of (ii). The theorem shows how far Proposition~\ref{prop:nomean}
reaches. The cut-off average is continuous, covariant and coercive for
every field, and it agrees with the block averages to first order. Its slice
windings are those of the path map, as the proposition demands of any such
map, but the departure from the transverse symmetry happens only where some
path differs from the straight one by more than $\rho_G/2$. Below that the
field of a single link enters with the weight $\frac18$ of the averages,
whichever position it occupies.

What the theorem does not give is composition. The constants of (ii) are
those of one step, and iterating them gives a factor that grows
exponentially in the number of steps; on its large-field branch the map is
the path map, for which Proposition~\ref{prop:thinpath} rules out any bound
uniform in that number. Whether the $k$-fold cut-off average obeys
$Q_k(V^{\sharp,k}(U))\le C\,Q(U)$ and the corresponding coercivity bound
with $C$ independent of $k$ is open for general fields; it is the form in
which Remark~\ref{rem:constrainedopen}(b) remains. Section~\ref{ssec:scales}
proves it, with $C=1.001$, for fields with values in a maximal torus whose
curvature stays small at every scale, and with $C=e^{12060\sigma}$ for fields
of any compact group whose curvatures at the successive scales are small with
sum $\sigma$.

\subsection{Composition across scales}\label{ssec:scales}

This subsection proves that the cut-off average composes across all scales
on fields with values in a maximal torus whose curvature stays small, which
includes the thin paths that defeat the path map, and then that it
composes for every compact group on fields whose curvature is small, with
a summable loss over the scales.

\begin{figure*}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_scales.png}
\caption{(a) In the torus, the coarse plaquette of the cut-off average is
the mean of the fluxes $F_{2y+o}$ of the sixteen fine squares of side two
at the offsets $o$ (four of them drawn), whatever the gauge of the coarse
links (Lemma~\ref{lem:torusstep}). (b) For the thin-path fields of
Proposition~\ref{prop:thinpath}, the coarse energy after $k$ steps: $24$
for the path map, at most $18\pi^2/s^2$ for the cut-off average
(Corollary~\ref{cor:thinscales}); the fine energy is about $6\pi^2/s$.}
\label{fig:scales}
\end{figure*}

Let $S$ be a maximal torus of $G\subset\U(r)$ and $\mathfrak s$ its Lie
algebra. The exponential maps $\mathfrak s$ onto $S$, and its kernel
$\Lambda$ consists of diagonalisable matrices with eigenvalues in $2\pi i\Z$,
so every nonzero element of $\Lambda$ has norm at least $2\pi$. For an
$S$-valued field with $\delta(U_p,I)\le\rho_G$ on every plaquette put
$\Theta_p=\log U_p$; it lies in $\mathfrak g$, commutes with $S$, and so
lies in $\mathfrak s$. For a fine site $x$ and a coordinate plane $\{\mu,\nu
\}$ let $\square_x$ be the square of side two at $x$ in that plane and
$F_x=\sum_{p\subset\square_x}\Theta_p$, the sum of its four plaquettes,
oriented as the square. Put
\[
\eta_G=\rho_G/12.
\]
The $k$-fold cut-off average is defined by putting the coarse field back
into the tree gauge, by an $S$-valued gauge transformation, before each
step. The tree gauge fixes such a transformation up to one that is constant
on blocks, under which $V^\sharp$ is covariant, so the coarse plaquette
holonomies $U^{(j)}_P$ of the $j$-th iterate $U^{(j)}$ are well defined; we
write $\Theta^{(j)}_P=\log U^{(j)}_P$ when $\delta(U^{(j)}_P,I)\le\rho_G$.

\begin{lemma}\label{lem:torusstep}
Let $U$ be an $S$-valued field in the tree gauge with $\lVert\Theta_p\rVert
\le\eta_G$ for every plaquette. Then $\chi_{y,\mu}(U)=1$ for every coarse
link, and the coarse plaquette $P$ at $y$ in the plane $\{\mu,\nu\}$ has
\[
V^\sharp(U)_P=\exp\bar F_P,\qquad\bar F_P=\frac1{16}\sum_{o\in\{0,1\}^4}
F_{2y+o},
\]
with $\lVert\bar F_P\rVert\le4\max_p\lVert\Theta_p\rVert$, so that $\log
V^\sharp(U)_P=\bar F_P$.
\end{lemma}

\begin{proof}
Let $\eta=\max_p\lVert\Theta_p\rVert$. Fix $(y,\mu)$ and $x=2y+o$. The tree
path $\tau$ from $2y$ to $x$ sets the coordinates of $o$ one at a time in
increasing order, so it has at most four edges, at most three of them
transverse to $\mu$. In the tree gauge its links are $I$, so
$P_{2y}^{-1}P_x$ is the holonomy of the loop $\tau$, then the straight path
from $x$ to $x+2e_\mu$, then $\tau+2e_\mu$ backwards, then the straight path
from $2y+2e_\mu$ back to $2y$. This loop is the boundary of the surface
swept by the transverse edges of $\tau$ along two steps in the direction
$\mu$: at most six distinct plaquettes, each with coefficient $\pm1$. The
group is abelian, so $P_{2y}^{-1}P_x=\exp d_x$ with $d_x$ the signed sum of
their $\Theta_p$, and $\lVert d_x\rVert\le6\eta\le\rho_G/2$. By
Lemma~\ref{lem:logbound}, $\delta(P_x,P_{2y})\le\rho_G/2$, so $\chi=1$, and
since the eigenvalues of $d_x$ have modulus at most $\frac12$,
$\log(P_{2y}^{-1}P_x)=d_x$. Hence $V^\sharp_{y,\mu}=\exp(X_{y,\mu}+\bar
d_{y,\mu})$, where $X_{y,\mu}\in\mathfrak s$ is any logarithm of $P_{2y}$
and $\bar d_{y,\mu}$ is the mean of the $d_x$.

Let the sides of $P$ be the coarse links $\ell$ with signs $\epsilon_\ell$,
and write $d_{o,\ell}$ for the $d_x$ of the side $\ell$ at the offset $o$.
For each $o$ the four straight paths of length two at the offset $o$ of the
four sides bound the square $\square_{2y+o}$, so
\[
Y_o=\sum_\ell\epsilon_\ell\bigl(X_\ell+d_{o,\ell}\bigr)-F_{2y+o}\in
\Lambda .
\]
Since $d_{0,\ell}=0$, $\lVert Y_o-Y_0\rVert\le4\cdot6\eta+8\eta=32\eta\le
\frac83<2\pi$, so $Y_o=Y_0$ for every $o$. Averaging over $o$ gives
$\sum_\ell\epsilon_\ell(X_\ell+\bar d_\ell)=\bar F_P+Y_0$, and $\exp Y_0=I$.
Finally $\lVert\bar F_P\rVert\le\max_o\lVert F_{2y+o}\rVert\le4\eta<\pi/3$,
so $\bar F_P$ is the principal logarithm.
\end{proof}

\begin{theorem}\label{thm:torusscales}
Let $U$ be an $S$-valued field in the tree gauge on the periodic lattice of
side divisible by $2^k$, with $\delta(U_p,I)\le\rho_G$ on every plaquette,
and put $\eta_0=\max_p\lVert\Theta_p\rVert$, $A=\sum_p\lVert\Theta_p\rVert$.
Suppose that
\begin{equation}\label{eq:torushyp}
\max_P\lVert\Theta^{(j)}_P\rVert\le\eta_G\quad\text{for }0\le j<k,
\end{equation}
which holds in particular if $\eta_0A\le\eta_G^2$. Then the cut-off is
inactive at every step, $\Theta^{(j+1)}=\bar F(\Theta^{(j)})$, and for
$j<k$
\begin{gather*}
\sum_P\lVert\Theta^{(j+1)}_P\rVert^2\le\sum_P\lVert\Theta^{(j)}_P\rVert^2,
\qquad\sum_P\lVert\Theta^{(j+1)}_P\rVert\le\frac14\sum_P\lVert
\Theta^{(j)}_P\rVert,\\
\max_P\lVert\Theta^{(j+1)}_P\rVert\le4\max_P\lVert\Theta^{(j)}_P\rVert.
\end{gather*}
Consequently
\begin{align*}
Q_k\bigl(V^{\sharp,k}(U)\bigr)&\le\sum_p\lVert\Theta_p\rVert^2\le1.001\,
Q(U),\\
Q_k\bigl(V^{\sharp,k}(U)\bigr)&\le16^{-k}A^2 .
\end{align*}
\end{theorem}

\begin{proof}
The first assertions follow from Lemma~\ref{lem:torusstep} by induction,
the $S$-valued gauge fixing between steps leaving the plaquette holonomies
unchanged. The coarse plaquettes $P$ in a plane together with the offsets
$o$ are in bijection with the fine squares $\square_x$ in that plane,
$x=2y+o$, and a fine plaquette lies in four such squares. With $\lVert\bar
F_P\rVert^2\le\frac1{16}\sum_o\lVert F_{2y+o}\rVert^2$ and $\lVert F_x
\rVert^2\le4\sum_{p\subset\square_x}\lVert\Theta_p\rVert^2$ this gives
$\sum_P\lVert\bar F_P\rVert^2\le\frac1{16}\cdot4\cdot4\sum_p\lVert\Theta_p
\rVert^2$; the same count without Cauchy--Schwarz gives the factor
$\frac14$ in the second inequality, and the third is $\lVert F_x\rVert\le
4\eta$.

For the sufficient condition, let $\eta_j$ and $A_j$ be the maximum and the
sum of $\lVert\Theta^{(j)}_P\rVert$. While~\eqref{eq:torushyp} holds up to
$j-1$, the inequalities give $\eta_j\le4^j\eta_0$ and $\eta_j\le A_j\le
4^{-j}A$. The product of the two bounds is $\eta_0A\le\eta_G^2$, so the
smaller one is at most $\eta_G$, and~\eqref{eq:torushyp} holds at $j$.

Finally $\delta(\exp\Theta,I)\le\lVert\Theta\rVert$
(Lemma~\ref{lem:logbound}), so $Q_k(V^{\sharp,k}(U))\le\sum_P\lVert
\Theta^{(k)}_P\rVert^2$, which is at most both $\sum_p\lVert\Theta_p
\rVert^2$ and $\eta_kA_k\le A_k^2\le16^{-k}A^2$. The eigenvalues of each
$\Theta_p$ are $i\theta$ with $|\theta|\le\eta_0\le\eta_G\le\frac1{12}$, since
$\eta_0^2\le\eta_0A$ in the sufficient condition and $\eta_0\le\eta_G$ is
the case $j=0$ of~\eqref{eq:torushyp}; and $\theta^2\le1.001\cdot4\sin^2(
\theta/2)$ there, which gives $\sum_p\lVert\Theta_p\rVert^2\le1.001\,Q(U)$.
\end{proof}

\begin{corollary}\label{cor:thinscales}
For $G=\SU(2)$ and the fields of Proposition~\ref{prop:thinpath} with
$s=2^k\ge2^{14}$,
\begin{align*}
Q_k\bigl(V^{\sharp,k}(U)\bigr)&\le\frac{18\pi^2}{s^2}\le\frac4s\,Q(U),\\
Q_k\bigl(V^{{\rm p},k}(U)\bigr)&=24\ge\frac{4s}{\pi^2}\,Q(U).
\end{align*}
\end{corollary}

\begin{proof}
Here $\rho_G=1$ and $S$ is the diagonal torus. The $3s$ nonzero plaquettes
have $\Theta_p=\pm2T/s$, of norm $\sqrt2\pi/s$, so $\eta_0A=6\pi^2/s\le
\frac1{144}$ when $s\ge864\pi^2$, which holds for $s\ge2^{14}$, and $A^2=
18\pi^2$. Proposition~\ref{prop:thinpath} gives $Q(U)=24s\sin^2(\pi/2s)$,
which lies between $(6\pi^2/s)(1-\pi^2/(12s^2))$ and $6\pi^2/s$.
\end{proof}

So on torus-valued fields of small curvature the cut-off average behaves
like the linear averages: the curvature is averaged over the sixteen
offsets at every step, the energy never increases, and a thin path is
spread out and contracted instead of being carried to the coarse lattice
(Fig.~\ref{fig:scales}).

For general fields the paths do not commute, and the logarithms carry
commutators from the second order on. The next two lemmas bound these
commutators by the square of the local curvature. The same composition
then holds for every compact group, with a loss of at most $1+O(\eta_j)$ at
scale $j$.

\begin{lemma}\label{lem:bch}
Let $Z_1,\dots,Z_n\in\mathfrak g$ with $r=\sum_i\lVert Z_i\rVert\le\min\{
\frac14,\rho_G\}$, and let $g=e^{Z_1}\cdots e^{Z_n}$. Then $\delta(g,I)\le
r$, $\log g\in\mathfrak g$, and
\[
\Bigl\lVert\log g-\sum_iZ_i\Bigr\rVert\le1.6\,r^2 .
\]
\end{lemma}

\begin{proof}
The distance $\delta$ is invariant under multiplication by unitary
matrices on either side, so $\delta(g,I)\le\sum_i\delta(e^{Z_i},I)\le r$ by
Lemma~\ref{lem:logbound}, and $\log g\in\mathfrak g$ by the choice of
$\rho_G$. Expanding the exponentials, $g-I-\sum_iZ_i$ is a sum of products
of at least two factors. Since the Hilbert--Schmidt norm is
submultiplicative, its norm is at most $e^r-1-r\le\frac12r^2e^r\le0.643\,
r^2$, and $M=g-I$ has $\lVert M\rVert\le e^r-1\le1.137\,r\le0.285$. The
operator norm of $M$ is smaller than $1$. The principal logarithm is
holomorphic on the disc $|z-1|<1$, which contains the spectrum of $g$,
so it is given there by its power series, $\log g=\sum_{k\ge1}(-1)^{k+1}
M^k/k$. Hence
\[
\lVert\log g-M\rVert\le\frac{\lVert M\rVert^2}{2(1-\lVert M\rVert)}\le
0.905\,r^2 ,
\]
and the two bounds add up to less than $1.6\,r^2$.
\end{proof}

Let $U$ be a $G$-valued field in the tree gauge with $\delta(U_p,I)\le
\rho_G$, and put $\Theta_p=\log U_p$. A change of base point conjugates
$\Theta_p$ and does not change its norm. Let $P$ be a coarse plaquette at $y$
in the plane $\{\mu,\nu\}$. Its sides are $\ell_1=(y,\mu)$, $\ell_2=(y+
e_\mu,\nu)$, $\ell_3=(y+e_\nu,\mu)$ and $\ell_4=(y,\nu)$, with initial
points $y_i$. For an offset $o\in\{0,1\}^4$ let $P_{i,o}$ be the path
product of $\ell_i$ through $2y_i+o$, and put
\[
K_{P,o}=P_{1,o}P_{2,o}P_{3,o}^{-1}P_{4,o}^{-1},\qquad\bar F_P=\frac1{16}
\sum_o\log K_{P,o}.
\]
The tree segments between consecutive sides cancel. Hence $K_{P,o}$ is the
holonomy of the square $\square_{2y+o}$, carried to $2y$ along the tree.
In a torus, $\log K_{P,o}=F_{2y+o}$, and $\bar F_P$ is the mean of
Lemma~\ref{lem:torusstep}. Let $\sigma_{P,o}$ be the sum of $\lVert
\Theta_p\rVert$ over the four plaquettes of $\square_{2y+o}$.

\begin{lemma}\label{lem:smallstep}
Let $U$ be a $G$-valued field in the tree gauge with $\delta(U_p,I)\le
\rho_G$ and $\lVert\Theta_p\rVert\le\eta\le\rho_G/1000$ for every
plaquette. Then $\chi_{y,\mu}(U)=1$ for every coarse link. Every coarse
plaquette has $\delta(V^\sharp(U)_P,I)\le0.03\,\rho_G$ and
\begin{equation}\label{eq:smallstep}
\begin{aligned}
\bigl\lVert\log V^\sharp(U)_P-\bar F_P\bigr\rVert&\le3.2\,r_P^2,\\
\lVert\bar F_P\rVert&\le\frac{1+6.4\eta}{16}\sum_o\sigma_{P,o},
\end{aligned}
\end{equation}
with $r_P\le28.26\,\eta$ defined in the proof. Let $E$, $A$ be the sum of
$\lVert\Theta_p\rVert^2$ and of $\lVert\Theta_p\rVert$, and let $E'$, $A'$,
$\eta'$ be the sum of squares, the sum and the maximum of $\lVert\log
V^\sharp(U)_P\rVert$. Then
\begin{gather*}
\sqrt{E'}\le(1+6030\eta)\sqrt E,\qquad A'\le(1+9147\eta)\frac A4,\\
\eta'\le4(1+647\eta)\,\eta .
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Paths.} Fix a coarse link $(y,\mu)$ and $x=2y+o$. As in the proof of
Lemma~\ref{lem:torusstep}, $P_{2y}^{-1}P_x$ is the holonomy of a loop
bounding a surface of at most six plaquettes, swept by the transverse edges
of the tree path. Build the surface one plaquette at a time. This writes
the holonomy as a product of at most six factors $hU_p^{\pm1}h^{-1}=
\exp(\pm h\Theta_ph^{-1})$. Let $\sigma_{(y,\mu),o}\le6\eta$ be the sum of
their $\lVert\Theta_p\rVert$. By Lemma~\ref{lem:bch}, $\delta(P_x,P_{2y})
\le6\eta\le\rho_G/2$, so $\chi=1$. The logarithm $D_{(y,\mu),o}=\log(
P_{2y}^{-1}P_x)$ lies in $\mathfrak g$, with
\[
\lVert D_{(y,\mu),o}\rVert\le(1+9.6\eta)\,\sigma_{(y,\mu),o}.
\]
In the same way $K_{P,o}$ is a product of four such factors, so
$\lVert\log K_{P,o}\rVert\le(1+6.4\eta)\sigma_{P,o}$. Averaging over $o$
gives the second inequality of~\eqref{eq:smallstep}.

\emph{The plaquette.} Write $D_{i,o}$ for $D_{\ell_i,o}$. Then $P_{i,o}=
P_{i,0}e^{D_{i,o}}$ and $D_{i,0}=0$, and $V^\sharp_{\ell_i}=P_{i,0}
e^{m_i}$ with $m_i=\frac1{16}\sum_oD_{i,o}$. The paths and $V^\sharp$
transform as links under gauge transformations constant on blocks. These
transformations preserve the tree gauge and conjugate $D_{i,o}$, $m_i$,
$K_{P,o}$ and $V^\sharp_P$ by fixed elements. Choose one with $P_{1,0}=
P_{2,0}=P_{3,0}=I$. Then $P_{4,0}=K_{P,0}^{-1}$, and with $c=\log
K_{P,0}$,
\begin{align*}
V^\sharp_P&=e^{m_1}e^{m_2}e^{-m_3}e^{-m_4}e^{c},\\
K_{P,o}&=e^{D_{1,o}}e^{D_{2,o}}e^{-D_{3,o}}e^{-D_{4,o}}e^{c}.
\end{align*}
Put $r_P=\sum_i\max_o\lVert D_{i,o}\rVert+\lVert c\rVert$. Since
$\lVert m_i\rVert\le\max_o\lVert D_{i,o}\rVert$, the five exponents in
each product have norms adding up to at most $r_P$, and
\[
r_P\le24(1+9.6\eta)\eta+4(1+6.4\eta)\eta\le28.26\,\eta .
\]
Lemma~\ref{lem:bch} gives $\delta(V^\sharp_P,I)\le r_P\le0.03\,\rho_G$ and
\begin{align*}
\log V^\sharp_P&=m_1+m_2-m_3-m_4+c+R,\\
\log K_{P,o}&=D_{1,o}+D_{2,o}-D_{3,o}-D_{4,o}+c+R_o,
\end{align*}
with $\lVert R\rVert,\lVert R_o\rVert\le1.6\,r_P^2$. Average the second
line over $o$ and subtract it from the first; since $m_i$ is the mean of
the $D_{i,o}$, this is the first inequality of~\eqref{eq:smallstep}.

\emph{Sums.} Each fine plaquette lies in four squares $\square_x$, and the
pairs $(P,o)$ are in bijection with these squares. The second inequality
of~\eqref{eq:smallstep} and Cauchy--Schwarz therefore give $\sum_P\lVert
\bar F_P\rVert^2\le(1+6.4\eta)^2E$; without Cauchy--Schwarz they give
$\sum_P\lVert\bar F_P\rVert\le(1+6.4\eta)A/4$. For the remainders, let
$\mathcal U_\ell$ be the set of plaquettes of the surfaces of the side
$\ell=(y,\mu)$ for all sixteen offsets. These lie in planes $\{\mu,\alpha
\}$, $\alpha\ne\mu$, at $\mu$-positions $2y_\mu$, $2y_\mu+1$, $2y_\mu+2$,
and there are at most $36$ of them. A plaquette lies in $\mathcal U_\ell$
for at most four coarse links. With $m'_\ell=\sum_{p\in\mathcal U_\ell}
\lVert\Theta_p\rVert$,
\[
r_P\le1.0096\Bigl(\sum_{\ell\subset P}m'_\ell+\sigma_{P,0}\Bigr).
\]
A coarse link is a side of six coarse plaquettes, and a plaquette lies in
$\square_{2y}$ for at most one coarse plaquette. Therefore
\begin{align*}
\sum_Pr_P&\le1.0096\,(6\cdot4A+A)\le25.24\,A,\\
\sum_Pr_P^2&\le1.0096^2\cdot5\,(6\cdot36\cdot4\,E+4E)\le4424\,E.
\end{align*}
Hence, with $r_P\le28.26\,\eta$,
\begin{align*}
\sum_P3.2\,r_P^2&\le3.2\cdot28.26\cdot25.24\,\eta A\le2283\,\eta A,\\
\Bigl(\sum_P\bigl(3.2\,r_P^2\bigr)^2\Bigr)^{1/2}&\le3.2\cdot28.26\,
\eta\,(4424\,E)^{1/2}\le6015\,\eta\sqrt E .
\end{align*}
The triangle inequality, for the Euclidean norm over
$P$ in the first case, gives $\sqrt{E'}\le(1+6.4\eta+6015\eta)\sqrt E$ and
$A'\le(1+6.4\eta)A/4+2283\,\eta A$. For the maximum, $\eta'\le(1+6.4\eta)
4\eta+3.2\,(28.26\,\eta)^2\le4(1+647\eta)\eta$.
\end{proof}

For a $G$-valued field, the $k$-fold cut-off average is defined as before,
with $G$-valued gauge transformations. The tree gauge fixes them up to
transformations constant on blocks, under which $V^\sharp$ is covariant.
These transformations conjugate the plaquette holonomies and leave the
norms $\lVert\Theta^{(j)}_P\rVert$ unchanged.

\begin{theorem}\label{thm:smallscales}
Let $G\subset\U(r)$ be compact and let $U$ be a $G$-valued field on the
periodic lattice of side divisible by $2^k$, with $\delta(U_p,I)\le\rho_G$
on every plaquette. Let $\eta_j$, $A_j$, $E_j$ be the maximum, the sum and
the sum of squares of $\lVert\Theta^{(j)}_P\rVert$ over the plaquettes of
the $j$-th iterate.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\eta_j\le\rho_G/1000$ for $0\le j<k$, the cut-off is inactive at
every step. With $\sigma=\sum_{j<k}\eta_j$,
\begin{gather*}
E_k\le e^{12060\sigma}E_0,\qquad A_k\le e^{9147\sigma}4^{-k}A_0,\\
\eta_k\le e^{647\sigma}4^k\eta_0 .
\end{gather*}
\item If $\eta_0A_0\le2\cdot10^{-10}\rho_G^2$, then (i) applies for every
$k$ with $\sigma\le7.25\sqrt{\eta_0A_0}$, and
\begin{align*}
Q_k\bigl(V^{\sharp,k}(U)\bigr)&\le e^{8.8\cdot10^4\sqrt{\eta_0A_0}}E_0
\le1.0001\,e^{8.8\cdot10^4\sqrt{\eta_0A_0}}\,Q(U),\\
Q_k\bigl(V^{\sharp,k}(U)\bigr)&\le e^2\,16^{-k}A_0^2 .
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Apply Lemma~\ref{lem:smallstep} at each step to the field in the tree
gauge; the gauge fixing does not change the norms. The lemma gives
$\delta(U^{(j+1)}_P,I)\le\rho_G$, so $\Theta^{(j+1)}$ is defined, and with
$1+t\le e^t$ the three inequalities of the lemma multiply over the steps.

(ii) Suppose that for $i<j$ we have $\eta_i\le\rho_G/1000$ and $\sum_{i<j}
\eta_i\le7.25\sqrt{\eta_0A_0}\le1/9747$. Then (i) gives $A_j\le e\,4^{-j}
A_0$ and $\eta_j\le e\,4^j\eta_0$, and $\eta_j\le A_j$. So $\eta_j\le e\min
\{4^j\eta_0,4^{-j}A_0\}\le e\sqrt{\eta_0A_0}\le\rho_G/1000$. Let $i_*$ be the
last index with $4^{i_*}\eta_0\le4^{-i_*}A_0$. The terms of $\min\{4^i\eta_0,
4^{-i}A_0\}$ increase by the factor $4$ up to $i_*$ and decrease by the
factor $4$ after it. The terms at $i_*$ and $i_*+1$ are at most $\sqrt{
\eta_0A_0}$, so the sum over all $i$ is at most $\frac83\sqrt{\eta_0A_0}$,
and $\sum_{i\le j}\eta_i\le\frac{8e}3\sqrt{\eta_0A_0}\le7.25\sqrt{\eta_0
A_0}$. This completes the induction. Then $E_k\le e^{12060\cdot7.25\sqrt{
\eta_0A_0}}E_0$. By Lemma~\ref{lem:logbound}, $Q_k(V^{\sharp,k}(U))\le E_k$,
and $E_k\le\eta_kA_k\le A_k^2\le e^2\,16^{-k}A_0^2$. Finally the eigenvalues
$i\theta$ of each $\Theta_p$ have $|\theta|\le\eta_0\le\sqrt{\eta_0A_0}<
10^{-4}$, and $\theta^2\le1.0001\cdot4\sin^2(\theta/2)$ there.
\end{proof}

For a torus Theorem~\ref{thm:torusscales} is sharper, and its hypothesis is
weaker; the content of Theorem~\ref{thm:smallscales} is the non-abelian
case. Neither theorem gives the
supremum over boundary conditions in (D). Theorem~\ref{thm:cutoff} has the
constants of one step. Theorems~\ref{thm:torusscales}
and~\ref{thm:smallscales} need the curvature to be small at every scale:
in Theorem~\ref{thm:smallscales} the losses $e^{6030\eta_j}$ must have a
bounded product, and a field whose curvature is smooth on a scale $\ell$
grows by a factor four per step until the coarse spacing reaches $\ell$.
The large fields, where the cut-off is active, and the Wilson measure
itself are outside both; Sec.~\ref{ssec:largefields} shows where the large
fields lie under that measure.

\subsection{Small fields on the fibres of the cut-off average}\label{ssec:smallfibres}

Theorem~\ref{thm:blockgap} is a gap on the linear fibres of the block
averages. For group-valued links the fibres of the cut-off average are
curved, and Remark~\ref{rem:constrainedopen}(b) asks whether the gap
survives on them. It does at every background whose plaquettes are small,
however far its links are from $I$, with a loss linear in the curvature.

Let $G\subset\U(r)$ be compact, work on the periodic lattice of side $2L$ in
the tree gauge of Definition~\ref{def:blockgauge}, and let $W$ be a set of
blocks. Write $A_W$ for the active links with base in $\bigcup W$ and $W^+$
for the blocks at $\ell^\infty$ distance at most one from $W$. Fix $U$ and
let $F$ be the set of fields that agree with $U$ off $A_W$ and have the same
cut-off averages $V^\sharp_{y,\mu}$ as $U$ for every $y\in W$ and every
$\mu$. The group $G^{A_W}$ carries the bi-invariant metric with $|\xi|^2=
T(\xi)=\sum_e\lVert\xi_e\rVert^2$, $\xi_e\in\g$, and its geodesics through
$U$ are the curves $U_e\exp(t\xi_e)$; write $\operatorname{Ad}(g)X=gXg^{-1}$.
For a plaquette $p$ at $x$ in the plane $\{\mu,\nu\}$ with links $e_1=(x,
\mu)$, $e_2=(x+e_\mu,\nu)$, $e_3=(x+e_\nu,\mu)$, $e_4=(x,\nu)$ and $U_p=U_1U_2
U_3^{-1}U_4^{-1}$, the \emph{covariant curvature}
\[
D_p(\xi)=\operatorname{Ad}(U_1)\xi_1+\operatorname{Ad}(U_1U_2)(\xi_2-\xi_3)
-\operatorname{Ad}(U_1U_2U_3^{-1})\xi_4
\]
is the derivative of $U_p(t)U_p^{-1}$ along these curves. Reversing the
orientation replaces it by $-\operatorname{Ad}(U_p^{-1})D_p(\xi)$, of the
same norm, so $Q_U(\xi)=\sum_p\lVert D_p(\xi)\rVert^2$ does not depend on
the orientations. At $U\equiv I$, $D_p(\xi)=(d\xi)_p$ and $Q_I$ is the form
$Q$ of Theorem~\ref{thm:blockgap}. For $y\in W$ and a direction $\mu$ let
$v=U_{2y+e_\mu,\mu}$ be the path link, let $\tilde\xi$ equal
$\operatorname{Ad}(v^{-1})\xi_e$ on the links of $B(y)$ and $\xi_e$ on the
other links, and let $N_{y,\mu}(\xi)^2$ be the sum of $\lVert\xi_e
\rVert^2$ over the $24$ links that enter $V_{y,\mu}$.

\begin{lemma}\label{lem:smallframes}
Suppose that $\delta(U_p,I)\le\kappa\le10^{-8}\rho_G$ for every plaquette
with a vertex in a block of $W^+$, and let $y\in W$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every active link $e$ inside a block of $W^+$ has $\delta(U_e,I)\le
3\kappa$, and every link $e$ that leaves $B(y)$ in the direction $\mu$ has
$\delta(U_e,v)\le21\kappa$.
\item For a plaquette inside a block of $W^+$, $\lVert D_p(\xi)-(d\xi)_p
\rVert\le18\kappa\sum_{e\in p}\lVert\xi_e\rVert$.
\item Let $x\in B(y)$ with $x_\mu$ odd and $x_\nu$ even, and let $p$ be the
plaquette at $x$ in the plane $\{\mu,\nu\}$, oriented as above, so that
$e_1,e_3$ leave $B(y)$, $e_2$ lies in $B(y+e_\mu)$ and $e_4$ in $B(y)$. Then
\[
\begin{split}
&\bigl\lVert\operatorname{Ad}(v^{-1})D_p(\xi)-\bigl(\xi_1+\xi_2-\xi_3-
\operatorname{Ad}(v^{-1})\xi_4\bigr)\bigr\rVert\\
&\qquad\le48\kappa\sum_{e\in p}\lVert\xi_e\rVert.
\end{split}
\]
\item Near $U$ the cut-off average is
\[
V^\sharp_{y,\mu}=v\exp\Bigl(\frac1{16}\sum_x\log(v^{-1}P_x)\Bigr),
\]
and its derivative satisfies
\[
\begin{split}
&\Bigl\lVert V^\sharp_{y,\mu}(U)^{-1}\frac d{dt}V^\sharp_{y,\mu}\bigl(Ue^{t
\xi}\bigr)\Big|_{t=0}-V_{y,\mu}(\tilde\xi)\Bigr\rVert\\
&\qquad\le260\,\kappa\,N_{y,\mu}(\xi).
\end{split}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We use $\lVert\operatorname{Ad}(g)X-X\rVert\le2\delta(g,I)\lVert X\rVert$,
which holds since $gXg^{-1}-X=((g-I)X-X(g-I))g^{-1}$, and $\delta(gh,I)\le
\delta(g,I)+\delta(h,I)$.

(i) The chains of plaquettes in the proof of Theorem~\ref{thm:blockgap}
have their transverse links on the tree, so $\delta(U_e,I)\le\sum_{i\le k}
\delta(U_{p_i},I)\le3\kappa$. For the links leaving $B(y)$, the face
plaquettes give $\delta(U_a,U_{a'})\le\kappa+3\kappa+3\kappa$ for adjacent
transverse offsets, as in the proof of Theorem~\ref{thm:pathcoercive}, and
every offset is joined to the straight path, which carries $v$, by at most
three such steps.

(ii) The links of $p$ and the products $U_1U_2$, $U_1U_2U_3^{-1}$ are within
$3\kappa$, $6\kappa$ and $9\kappa$ of $I$ by (i).

(iii) By (i), $\delta(v^{-1}U_1,I)\le21\kappa$ and $\delta(v^{-1}U_1U_2,I)
\le24\kappa$, and $v^{-1}U_1U_2U_3^{-1}=v^{-1}U_pU_4$ with $\delta(U_pU_4,I)
\le4\kappa$.

(iv) Write $P_x=U_{x,\mu}U_{x+e_\mu,\mu}$, $w_x=v^{-1}P_x$, $X_x=\log w_x$
and $M=\frac1{16}\sum_xX_x$; the path $P_{2y}$ is $v$, its first link being
on the tree. One of the two links of $P_x$ leaves $B(y)$ and the other lies
in $B(y)$ or $B(y+e_\mu)$, so $\delta(P_x,v)\le24\kappa<\rho_G/2$ by (i);
hence $\chi_{y,\mu}=1$ near $U$, and $\lVert X_x\rVert,\lVert M\rVert\le
8\pi\kappa$ by Lemma~\ref{lem:logbound}. Since $\lVert[X,Y]\rVert\le2
\lVert X\rVert\,\lVert Y\rVert$, the operators $\operatorname{ad}_{X_x}$
and $\operatorname{ad}_M$ have norm at most $a=16\pi\kappa\le50.3\kappa$.
Along $Ue^{t\xi}$ put $\alpha=\xi_{2y+e_\mu,\mu}$ and $\beta_x=
\operatorname{Ad}(U_{x+e_\mu,\mu}^{-1})\xi_{x,\mu}+\xi_{x+e_\mu,\mu}$, the
right logarithmic derivatives of $v$ and $P_x$. Then $w_x^{-1}\dot w_x=
\beta_x-\operatorname{Ad}(w_x^{-1})\alpha$, and the formula for the
derivative of the exponential map gives $\dot X_x=\Phi(\operatorname{ad}
_{X_x})(\beta_x-\operatorname{Ad}(w_x^{-1})\alpha)$ and
\[
(V^\sharp)^{-1}\dot V^\sharp=\operatorname{Ad}(e^{-M})\alpha+\Psi(
\operatorname{ad}_M)\dot M,
\]
with $\Phi(z)=z/(1-e^{-z})$ and $\Psi(z)=(1-e^{-z})/z$. The operators
$\operatorname{ad}_X$ are skew-adjoint, and from the power series,
$|\Phi(z)-1|\le|z|/2+0.09|z|^2\le|z|$ and $|\Psi(z)-1|\le|z|$ for $|z|\le
1$, the Bernoulli numbers giving $\sum_{k\ge1}|B_{2k}|/(2k)!<0.09$.
By Lemma~\ref{lem:blocktree}(iii), $V_{y,\mu}(\tilde\xi)=\frac1{16}\sum_x
(\tilde\xi_{x,\mu}+\tilde\xi_{x+e_\mu,\mu})=\alpha+\frac1{16}\sum_x(\beta_x
-\alpha)-\frac1{16}\sum_x\epsilon_x$, where $\epsilon_x=\operatorname{Ad}(
U_{x+e_\mu,\mu}^{-1})\xi_{x,\mu}-\tilde\xi_{x,\mu}$. If $x_\mu$ is even,
$U_{x+e_\mu,\mu}$ leaves $B(y)$ and $\tilde\xi_{x,\mu}=\operatorname{Ad}(v^{-
1})\xi_{x,\mu}$; otherwise $U_{x+e_\mu,\mu}$ lies in $B(y+e_\mu)$ and
$\tilde\xi_{x,\mu}=\xi_{x,\mu}$; so $\lVert\epsilon_x\rVert\le42\kappa\lVert
\xi_{x,\mu}\rVert$ by (i). With $m_\beta$ and $m_\xi$ the means of $\lVert
\beta_x\rVert$ and $\lVert\xi_{x,\mu}\rVert$, the four differences
$\operatorname{Ad}(e^{-M})\alpha-\alpha$, $(\Psi(\operatorname{ad}_M)-1)
\dot M$, $\dot M-\frac1{16}\sum_x(\beta_x-\alpha)$ and $\frac1{16}\sum_x
\epsilon_x$ have norms at most $51\kappa\lVert\alpha\rVert$, $51.6\kappa(
m_\beta+\lVert\alpha\rVert)$, $51\kappa m_\beta+99\kappa\lVert\alpha\rVert$
and $42\kappa m_\xi$, using $\lVert\operatorname{Ad}(w_x^{-1})-1\rVert\le
48\kappa$. The links leaving $B(y)$ occur twice among the $\xi_{x,\mu}$,
$\xi_{x+e_\mu,\mu}$ and the other sixteen links once, so the Cauchy--Schwarz
inequality gives $m_\beta\le\frac{\sqrt{48}}{16}N_{y,\mu}\le0.434N_{y,\mu}$
and $m_\xi\le\frac14N_{y,\mu}$, and the sum is at most $(202+103\cdot0.434
+42/4)\kappa N_{y,\mu}\le260\kappa N_{y,\mu}$.
\end{proof}

\begin{theorem}\label{thm:smallfibre}
Under the hypothesis of Lemma~\ref{lem:smallframes}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every $\xi\in\g^{A_W}$ tangent to $F$ at $U$, that is with
$\frac d{dt}V^\sharp_{y,\mu}(Ue^{t\xi})|_{t=0}=0$ for all $y\in W$ and all
$\mu$,
\[
T(\xi)\le52\bigl(1+1.4\cdot10^6\kappa\bigr)\,Q_U(\xi);
\]
\item for every $\xi\in\g^{A_W}$,
\[
\frac{d^2}{dt^2}Q\bigl(Ue^{t\xi}\bigr)\Big|_{t=0}\ge2Q_U(\xi)-84\kappa\,
T(\xi),
\]
so on the tangent space of $F$ the Hessian of $Q$ is at least $(\frac1{26}-
5.4\cdot10^4\kappa)T(\xi)$; for $\SU(2)$ the Hessian of the Wilson action
$\beta\sum_p(1-\frac12\ReTr U_p)=\frac\beta4Q$ on the linearised
constrained directions is at least $\frac\beta2(\frac1{52}-2.7\cdot10^4
\kappa)T(\xi)$;
\item near $U$, $F$ is a smooth submanifold of $G^{A_W}$ of codimension
$4|W|\dim G$, and the Hessian of $Q|_F$ for the induced metric satisfies
$\Hess_FQ(\xi,\xi)\ge(\frac1{26}-c_G\kappa)T(\xi)$, where $c_G$ depends only
on $G$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) We follow the proof of Theorem~\ref{thm:blockgap}, using
$(a+b)^2\le(1+\kappa)a^2+(1+\kappa^{-1})b^2$ for each error term.
\emph{Inside a block.} For the chain $p_1,\dots,p_k$ of an active link
$e=(x_0,\mu)$, $\xi_e=\sum_i\pm(d\xi)_{p_i}$ with tree links on the
transverse sides, and Lemma~\ref{lem:smallframes}(ii) gives
\[
\lVert\xi_e\rVert\le\sum_i\lVert D_{p_i}\rVert+36\kappa\sum_{j<k}\lVert
\xi_{x_j,\mu}\rVert .
\]
Hence $\lVert\xi_e\rVert^2$ is at most $(1+\kappa)k\sum_i\lVert D_{p_i}
\rVert^2$ plus $3888\kappa(1+\kappa)\sum_{j<k}\lVert\xi_{x_j,\mu}\rVert^2$.
A link
$(x',\mu)$ is a point $x_j$ of the chains of at most eight links, which
differ from $x'$ by a set of directions above $\mu$, so
\[
I\le8(1+\kappa)Q_{\rm in}+31104\kappa(1+\kappa)I .
\]
\emph{Between blocks.} Fix $y\in W$ and $\mu$, and work in the frame of
Lemma~\ref{lem:smallframes}(iii),(iv); the norms do not depend on it. For a
transverse edge $\{a,a'\}$, part (iii) gives $\lVert\xi_a-\xi_{a'}\rVert\le
\lVert D_p\rVert+\lVert\xi_\psi\rVert+\lVert\xi_{\psi'}\rVert+48\kappa(
\lVert\xi_a\rVert+\lVert\xi_{a'}\rVert+\lVert\xi_\psi\rVert+\lVert
\xi_{\psi'}\rVert)$, so the square is at most $3(1+\kappa)(\lVert D_p
\rVert^2+\lVert\xi_\psi\rVert^2+\lVert\xi_{\psi'}\rVert^2)$ plus $9216\kappa
(1+\kappa)$ times the sum of the four squares. Since $\xi$ is tangent, part
(iv) gives $\lVert V_{y,\mu}(\tilde\xi)\rVert\le260\kappa N_{y,\mu}$, and
by Lemma~\ref{lem:blocktree}(iii) the mean $m$ of the $\xi_a$ is
$V_{y,\mu}(\tilde\xi)$ minus a sixteenth of the sum of the sixteen
framed links of $S^\mu_y$ and $S^\mu_{y+e_\mu}$; so $8\lVert m\rVert^2\le
(1+\kappa)\frac12\sum_{16}\lVert\xi_e\rVert^2+540800\kappa(1+\kappa)
N_{y,\mu}^2$. With the Laplacian of the cube as before,
\[
\begin{split}
\sum_a\lVert\xi_a\rVert^2\le{}&(1+\kappa)\Bigl(\frac12\sum_{16}\lVert\xi_e
\rVert^2+\frac32\sum_{\rm edges}\Sigma_p\Bigr)\\
&+\kappa(1+\kappa)\Bigl(540800N_{y,\mu}^2\\
&+4608\bigl(3\sum_a\lVert\xi_a\rVert^2+\sum_\Psi\lVert\xi_e\rVert^2\bigr)
\Bigr),
\end{split}
\]
where $\Sigma_p=\lVert D_p\rVert^2+\lVert\xi_\psi\rVert^2+\lVert
\xi_{\psi'}\rVert^2$ and $\Psi$ is the set of the $24$ links $\psi,\psi'$. A link lies in at most two of the
sets of $N_{y,\mu}$ and in at most three of the sets $\Psi$, so summing over
$y\in W$ and $\mu$ as in the proof of Theorem~\ref{thm:blockgap}, with
$J=T-I$,
\[
\begin{split}
J\le{}&(1+\kappa)\Bigl(\frac{11}2I+\frac32Q_{\rm face}\Bigr)\\
&+1.1\cdot10^6\kappa(1+\kappa)T .
\end{split}
\]
Adding $I$ and inserting the bound for $I$ gives $T\le52(1+\kappa)^2
Q_U(\xi)+1.31\cdot10^6\kappa(1+\kappa)^2T$, and the claim follows for
$\kappa\le10^{-8}$.

(ii) Write $D_p(\xi)=B_1+B_2+B_3+B_4$ with
\[
\begin{split}
&B_1=\operatorname{Ad}(U_1)\xi_1,\quad B_2=\operatorname{Ad}(U_1U_2)\xi_2,\\
&B_3=-\operatorname{Ad}(U_1U_2)\xi_3,\quad B_4=-\operatorname{Ad}(U_1U_2
U_3^{-1})\xi_4 .
\end{split}
\]
Then $U_p(t)=e^{tB_1}e^{tB_2}e^{tB_3}e^{tB_4}U_p$, so
$\ddot U_p=(D_p^2+C_p)U_p$ with $D_p=\sum_iB_i$ and $C_p=\sum_{i<j}[B_i,
B_j]$. Since $\delta(U_p,I)^2=2r-2\ReTr U_p$, $\Tr C_p=0$ and $-\Tr D_p^2=
\lVert D_p\rVert^2$,
\[
\begin{split}
\frac{d^2}{dt^2}\delta(U_p,I)^2={}&2\lVert D_p\rVert^2-2\ReTr\bigl(D_p^2
(U_p-I)\bigr)\\
&-2\ReTr\bigl(C_p(U_p-I)\bigr),
\end{split}
\]
and $\lVert C_p\rVert\le\sum_{i<j}2\lVert B_i\rVert\lVert B_j\rVert\le3
\sum_{e\in p}\lVert\xi_e\rVert^2$. So the second derivative is at least
$2(1-\kappa)\lVert D_p\rVert^2-6\kappa\sum_{e\in p}\lVert\xi_e\rVert^2$
when $\delta(U_p,I)\le\kappa$. Every plaquette that contains a link of $A_W$
has a vertex in a block of $W^+$, each link lies in six plaquettes, and
$Q_U(\xi)\le24T(\xi)$; this gives the bound, and with (i)
$\frac2{52(1+1.4\cdot10^6\kappa)}-84\kappa\ge\frac1{26}-5.4\cdot10^4
\kappa$.

(iii) Let $C_{y,\mu}(U')=\log(V^\sharp_{y,\mu}(U)^{-1}V^\sharp_{y,\mu}(U'))$
near $U$, so that $F$ is $C^{-1}(0)$ there, and let $\mathcal G=DC\,DC^*$
at $U$, a block matrix indexed by the pairs $k=(y,\mu)$. By
Lemma~\ref{lem:smallframes}(iv), $DC_k=\tilde B_k+R_k$, where $\tilde B_k
\xi=V_{y,\mu}(\tilde\xi)$ and $\lVert R_k\rVert\le260\kappa$ as maps from
the $24$ links. Each $\operatorname{Ad}(v^{-1})$ is an isometry, so $\tilde
B_k\tilde B_k^*$ is the sum of the squared coefficients of $V_{y,\mu}$ on
$A_W$, at least $\frac18$, $\lVert\tilde B_k\rVert\le\sqrt{3/16}\le0.434$,
and $\lVert\tilde B_k\tilde B_l^*\rVert\le\frac1{32}$ for the two
neighbours $l=(y\pm e_\mu,\mu)$, the other blocks being zero. So the
diagonal blocks of $\mathcal G$ are at least $\frac18-227\kappa$, the two
off-diagonal blocks of a row have norm at most $\frac1{32}+227\kappa$, and
$\mathcal G\ge\frac1{16}-700\kappa$. Hence $DC$ is onto and $F$ is a
submanifold near $U$; and the Neumann series gives $\lVert\mathcal G^{-1}
\rVert\le17$ in the norm $\max_k\lVert z_k\rVert$. Let $\gamma$ be a
geodesic of $F$ with $\gamma(0)=U$, $\dot\gamma(0)=\xi$, written as $U
e^{X(t)}$ link by link. The curves $Ue^{tX}$ are the geodesics of
$G^{A_W}$, so $\eta=\ddot X(0)$ is the second fundamental form at $(\xi,
\xi)$; it is normal to $F$, and differentiating $C(\gamma(t))=0$ twice
gives $\eta=-DC^*\mathcal G^{-1}h$, where $h_k$ is the second derivative of
$C_k(Ue^{t\xi})$ at $t=0$. Then
\[
\Hess_FQ(\xi,\xi)=\frac{d^2}{dt^2}Q\bigl(Ue^{t\xi}\bigr)\Big|_{t=0}+dQ(\eta),
\]
and $dQ(\eta)=-\langle\mathcal G^{-1}DC\,\nabla Q,h\rangle$.
As in (ii), $dQ(\xi)=-2\sum_p\ReTr(D_p(U_p-I))$, so $\lVert\nabla_eQ\rVert
\le12\kappa$, $\lVert(DC\nabla Q)_k\rVert\le(0.434+260\kappa)\,12\kappa\sqrt{24}\le
26\kappa$ and $\lVert(\mathcal G^{-1}DC\nabla Q)_k\rVert\le442\kappa$. The
map $C_k(Ue^{X})$ depends only on the $24$ links of $V_{y,\mu}$ and is
real-analytic in $(U,X)$ on a neighbourhood of the compact set where
$\delta(P_x,P_{2y})\le\rho_G/4$ for every $x$, so $\lVert h_k\rVert\le c_2
N_{y,\mu}(\xi)^2$ with $c_2$ depending only on $G$. Summing,
$|dQ(\eta)|\le884c_2\kappa T(\xi)$, and (ii) gives the claim with $c_G=5.4
\cdot10^4+884c_2$.
\end{proof}

So on the fibres of the cut-off average the action is uniformly convex along
every geodesic of the fibre on which all plaquettes stay below $\kappa$, with
modulus $\lambda(\frac1{26}-c_G\kappa)$, and the background enters only
through its curvature. The constants are crude: on the periodic lattice of
side four, for $\SU(2)$ fields equal to block gauge transforms of fields
with $\kappa$ up to $0.08$ and $W$ all sixteen blocks, the least value of
$Q_U/T$ on the tangent space stays within $0.4\%$ of the gap $0.1075$ of the
quadratic approximation, and with $\kappa$ up to $0.24$ the frame errors of
Lemma~\ref{lem:smallframes} stay below $1.3\kappa$, a floating-point
computation reproduced in the archive.

\begin{remark}\label{rem:smallfibreopen}
Theorem~\ref{thm:smallfibre} is the curvature input of the small-field half
of Remark~\ref{rem:constrainedopen}(b); three steps remain open.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item With respect to the Riemannian volume of $F$, the constrained law
has the density $e^{-\lambda Q}$ times the coarea factor $\det(DC\,DC^*)^{-1/2}$, and its Bakry--\'Emery tensor also contains the Ricci curvature of
$F$. These terms do not depend on $\lambda$, but they have not been
estimated here.
\item The set of points of $F$ at which every plaquette is at most $\kappa$
is not known to be geodesically convex in $F$, so the theorem gives neither
a Brascamp--Lieb inequality on it nor a Helffer--Sj\"ostrand representation
of the constrained influences, and the decay through Lemma~\ref{lem:combes}
is not reached.
\item The mass of the constrained law outside that set is bounded by
Theorem~\ref{thm:pathZ} only for the fibres of the path map.
\end{enumerate}
The hypothesis $\kappa\le10^{-8}\rho_G$ concerns every plaquette near
$W$; under the $\SU(2)$ Wilson measure the plaquettes that are not small
form the clusters of Sec.~\ref{ssec:largefields}, and near them the
theorem does not apply.
\end{remark}

The first two steps can be taken on a chart of $F$ whose domain is convex.
Write $T_U\subset\g^{A_W}$ for the tangent space of $F$ at $U$, $N_U$ for its
orthogonal complement, $\lVert X\rVert_\infty=\max_e\lVert X_e\rVert$ and
$K_s=\{\eta\in T_U:\lVert\eta\rVert_\infty\le s\}$, a convex set. The
\emph{constrained law} is the conditional law of $e^{-\lambda Q}\prod_{e\in
A_W}dU_e$, the other links being those of $U$, given the averages $V^\sharp
_{y,\mu}$, $y\in W$, in the version given by the coarea formula.

\begin{theorem}\label{thm:fibrechart}
Assume the hypothesis of Lemma~\ref{lem:smallframes}. There are constants
$c_3\ge1$ and $c_6$ depending only on $G$ such that, if $0<s\le1/(6000c_3)$
and $\kappa+6s\le10^{-8}\rho_G$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item there is a smooth map $h:K_s\to N_U$ with $\lVert h(\eta)
\rVert_\infty\le s/2$ and $\Phi(\eta)=Ue^{\eta+h(\eta)}\in F$; $\Phi$ is an
embedding, its image contains every $Ue^X\in F$ with $\lVert X\rVert_\infty
\le s/40$, and every point of $\Phi(K_s)$ satisfies the hypothesis of
Lemma~\ref{lem:smallframes} with $\kappa+6s$ in place of $\kappa$;
\item for $\eta$ in the interior of $K_s$ and $\zeta\in T_U$,
\[
\frac{d^2}{dt^2}Q\bigl(\Phi(\eta+t\zeta)\bigr)\Big|_{t=0}\ge\Bigl(\frac1{26}-
4\cdot10^5c_3(\kappa+s)\Bigr)T(\zeta);
\]
\item on $\Phi(K_s)$ the constrained law has, in the coordinate $\eta$, a
density proportional to $e^{-\lambda Q(\Phi(\eta))-\psi(\eta)}$ with respect to
Lebesgue measure on $T_U$, where $\psi$ is smooth, does not depend on
$\lambda$, and $\lvert\frac{d^2}{dt^2}\psi(\eta+t\zeta)\rvert\le c_6
T(\zeta)$ on the interior of $K_s$;
\item if moreover $4\cdot10^5c_3(\kappa+s)\le\frac1{195}$ and $\lambda\ge60
c_6$, the constrained law conditioned on $\Phi(K_{s/2})$, written as a law
$\mu$ on $K_{s/2}$, satisfies
\[
\operatorname{Var}_\mu(f)\le\frac{60}\lambda\int\lvert\nabla f\rvert^2\,d\mu
\]
for every smooth $f$ on $T_U$.
\end{enumerate}
The constants do not depend on $L$, $W$, $U$ or $\lambda$.
\end{theorem}

For $\SU(2)$ and the Wilson action, $\lambda=\beta/4$, so (iv) is a
Brascamp--Lieb inequality~\cite{BL76} with constant $240/\beta$ on a chart of the fibre
around every background with small plaquettes, for $\beta\ge240c_6$.

\begin{proof}
\emph{Local constants.} For $k=(y,\mu)$ let $c_k(X)=C_{y,\mu}(Ue^X)$, which
depends only on the $24$ links of $V_{y,\mu}$, and let $j(X_e)=\det\Psi(
\operatorname{ad}_{X_e})$, the density of Haar measure in the coordinate
$U_ee^{X_e}$, with $\Psi$ as in Lemma~\ref{lem:smallframes}. Both are
real-analytic on a neighbourhood of the compact set of backgrounds with
$\delta(P_x,P_{2y})\le10^{-6}\rho_G$ for every $x$ and of $X$ with $\lVert X
\rVert_\infty\le10^{-3}\rho_G$, and $j>0$ there. So there is $c_3\ge1$
depending only on $G$, computed in Proposition~\ref{prop:explicitconstants},
such that there the $m$-th derivative of $c_k$ in $X$
is at most $c_3\prod_{i\le m}N_{y,\mu}(Y^i)$ on $Y^1,\dots,Y^m$ for $m=1,2,
3$, and the first two derivatives of $\log j$ are at most $c_3$ in norm. By
Lemma~\ref{lem:smallframes}(i) the background $U$ lies in this set.

Let $B=Dc(0)$, a map from $\g^{A_W}$ to $\g^K$, $K$ the set of pairs $k$,
so that $T_U=\ker B$ and $N_U=B^*\g^K$, and $\mathcal G=BB^*$. By the
proof of Theorem~\ref{thm:smallfibre}(iii), $\mathcal G\ge\frac1{17}$ and
$\lVert\mathcal G^{-1}\rVert\le17$ in the norms $\max_k\lVert z_k\rVert$
and, $\mathcal G$ being symmetric, $\sum_k\lVert z_k\rVert$; each $B_k$
has norm at most $0.44$ on the $24$ links of $V_{y,\mu}$, and every link
lies in at most two of these sets. Hence $\lVert B\rVert\le0.63$, $\lVert
BX\rVert_\infty\le2.2\lVert X\rVert_\infty$, $\lVert B^*z\rVert_\infty\le
0.88\max_k\lVert z_k\rVert$ and $\lVert B^*z\rVert_1\le10.6\sum_k\lVert
z_k\rVert$, where $\lVert X\rVert_1=\sum_e\lVert X_e\rVert$.

(i) Write $c(X)=BX+R(X)$. For $\lVert X\rVert_\infty,\lVert\hat X\rVert
_\infty\le2s$, Taylor's formula gives $\lVert R_k(X)\rVert\le\frac{c_3}2
N_{y,\mu}(X)^2\le12c_3\lVert X\rVert_\infty^2$ and $\lVert R_k(X)-R_k(\hat
X)\rVert\le48c_3s\lVert X-\hat X\rVert_\infty$. For $\eta\in K_s$ the
equation $c(\eta+B^*z)=0$ reads $z=\Theta(z)=-\mathcal G^{-1}R(\eta+B^*z)$,
and on $\max_k\lVert z_k\rVert\le s$ the map $\Theta$ has values of norm at
most $17\cdot12c_3\cdot4s^2=816c_3s^2\le s$ and Lipschitz constant at most
$17\cdot48\cdot0.88\,c_3s\le720c_3s\le\frac12$. So it has a unique fixed
point $z(\eta)$, smooth in $\eta$ by the implicit function theorem, and
$h=B^*z$ has $\lVert h\rVert_\infty\le0.88\cdot816c_3s^2\le s/2$. Since
$h(\eta)\perp T_U$, $\eta$ is the orthogonal projection of $\eta+h(\eta)$,
so $\Phi$ is injective; its differential $1+Dh$ is injective, and $\dim T
_U=\dim F$. If $Ue^X\in F$ with $\lVert X\rVert_\infty\le s/40$, then $X=
\eta+B^*z$ with $z=\mathcal G^{-1}BX$, $\max_k\lVert z_k\rVert\le17\cdot2.2
\,s/40<s$ and $\lVert\eta\rVert_\infty\le\lVert X\rVert_\infty+0.88\max_k
\lVert z_k\rVert<s$, and $z$ is a fixed point of $\Theta$, so $Ue^X=\Phi(
\eta)$. Finally $\lVert\eta+h\rVert_\infty\le\frac32s$, and by
bi-invariance $\delta(U'_p,U_p)\le\sum_{e\in p}\delta(e^{X_e},I)\le6s$ for
$U'=Ue^X$; the links off $A_W$ are unchanged, so $U'$ is in the tree gauge
and $F$ is its fibre.

(ii) Let $X(t)=\eta+t\zeta+h(\eta+t\zeta)$, $\gamma(t)=Ue^{X(t)}$, and let
$A=Dc(X)$. Differentiating $c(X(t))=0$ gives $X'=\zeta-B^*(AB^*)^{-1}A\zeta$
and $X''=-B^*(AB^*)^{-1}D^2c(X)[X',X']$. As above $\lVert(A-B)Y\rVert\le
c_3N_{y,\mu}(X)N_{y,\mu}(Y)\le7.4c_3s\,N_{y,\mu}(Y)$ in each component, so
$\lVert A-B\rVert\le10.5c_3s$ and $\sum_k\lVert((A-B)Y)_k\rVert\le14.8c_3s
\lVert Y\rVert_1$. Since $A\zeta=(A-B)\zeta$ and $AB^*=\mathcal G+(A-B)B^*$,
the Neumann series gives $\lVert(AB^*)^{-1}\rVert\le34$ in the Euclidean
norm and in the norm $\sum_k\lVert z_k\rVert$, the latter because $17
\cdot14.8\cdot10.6\,c_3s\le\frac12$; hence $\lVert Dh\rVert\le0.63\cdot34
\cdot10.5c_3s\le\frac16$, $T(X')\le1.03T(\zeta)$, the two parts of $X'$
being orthogonal, and $\lVert X''\rVert_1\le10.6\cdot34\cdot2c_3\cdot1.03
T(\zeta)\le744c_3T(\zeta)$.

Let $w=\gamma^{-1}\gamma'=\Psi(\operatorname{ad}_X)X'$, link by link. Then
$\gamma(t+\tau)=\gamma(t)\exp(\tau w+\frac{\tau^2}2\dot w+O(\tau^3))$, so
\[
\frac{d^2}{dt^2}Q(\gamma)=\frac{d^2}{d\sigma^2}Q\bigl(\gamma e^{\sigma w}
\bigr)\Big|_{\sigma=0}+dQ(\dot w).
\]
The vector $w$ is tangent to $F$ at $\gamma(t)$, which satisfies the
hypothesis with $\kappa'=\kappa+6s$, so by Theorem~\ref{thm:smallfibre}(i),
(ii) at $\gamma(t)$ the first term is at least $(\frac1{26}-5.4\cdot10^4
\kappa')T(w)$. From the series of $\Psi$ and $\lVert\operatorname{ad}_X
\rVert\le2\lVert X\rVert$, $\lVert w_e-X'_e\rVert\le2\lVert X_e\rVert\,
\lVert X'_e\rVert\le3s\lVert X'_e\rVert$, so $T(w)\ge(1-6s)T(\zeta)$; and
$\dot w=D\Psi(\operatorname{ad}_X)[\operatorname{ad}_{X'}]X'+\Psi(
\operatorname{ad}_X)X''$, where the term of first order in
$\operatorname{ad}$ vanishes because $\operatorname{ad}_{X'}X'=0$, so $\lVert
\dot w_e\rVert\le3s\lVert X'_e\rVert^2+(1+3s)\lVert X''_e\rVert$ and $\lVert
\dot w\rVert_1\le750c_3T(\zeta)$. With $\lVert\nabla_eQ\rVert\le12\kappa'$,
\[
\frac{d^2}{dt^2}Q(\gamma)\ge\Bigl(\frac1{26}-\frac s4-(5.4\cdot10^4+9000
c_3)\kappa'\Bigr)T(\zeta),
\]
and $6(5.4\cdot10^4+9000c_3)+1\le4\cdot10^5c_3$.

(iii) In the coordinate $X$, Haar measure is $\prod_ej(X_e)\,dX$, and the
coarea formula for $c$ writes $dX$ as the integral over the values of $c$
of the area measure of its level sets divided by $\det(AA^*)^{1/2}$. On the
level set $F$ the graph $X=\eta+h(\eta)$ has area element $\det(1+Dh^*Dh)
^{1/2}\,d\eta$. So the density is $e^{-\lambda Q(\Phi)-\psi}$ with
\[
\begin{split}
\psi(\eta)={}&-\sum_e\log j(X_e)+\tfrac12\log\det(AA^*)\\
&-\tfrac12\log\det(1+Dh^*Dh).
\end{split}
\]
Along $\eta+t\zeta$, the first sum has second derivative at most $c_3(T(X')
+\lVert X''\rVert_1)\le745c_3^2T(\zeta)$. Next, $A'=D^2c(X)[X',\cdot\,]$ and
$A''=D^3c(X)[X',X',\cdot\,]+D^2c(X)[X'',\cdot\,]$; their components are maps
of rank at most $\dim G$ on the $24$ links of $V_{y,\mu}$, of norms at most
$c_3N_{y,\mu}(X')$ and $c_3(N_{y,\mu}(X')^2+N_{y,\mu}(X''))$. Hence the
Hilbert--Schmidt norm satisfies $\lVert A'\rVert_2^2\le2.1\dim G\,c_3^2T(
\zeta)$, and the trace norm $\lVert A''\rVert_1\le\dim G\,c_3(2.1T(\zeta)+2
\lVert X''\rVert_1)$. Since $AA^*\ge(17^{-1/2}-10.5c_3s)^2\ge\frac1{25}$ and
$\lVert A\rVert\le1$,
\[
\Bigl\lvert\frac{d^2}{dt^2}\log\det(AA^*)\Bigr\rvert\le25\bigl(2\lVert A''
\rVert_1+2\lVert A'\rVert_2^2\bigr)+2500\lVert A'\rVert_2^2,
\]
by the identity
\[
\frac{d^2}{dt^2}\log\det M=\Tr(M^{-1}M'')-\Tr\bigl((M^{-1}M')^2\bigr)
\]
and the bounds $\lvert\Tr(XY)\rvert\le\lVert X\rVert\,\lVert Y\rVert_1$ and
$\lVert XY\rVert_1\le\lVert X\rVert_2\lVert Y\rVert_2$. Finally $Dh=-\Pi$ on $T_U$ with $\Pi=B^*(
AB^*)^{-1}A$; $\Pi'$ is a sum of two terms that contain $A'$ once, and
$\Pi''$ of terms that contain $A''$ once or $A'$ twice, so $\lVert\Pi'\rVert
_2\le481\lVert A'\rVert_2$ and $\lVert\Pi''\rVert_1\le c(\lVert A''\rVert
_1+\lVert A'\rVert_2^2)$ with $c$ absolute, and the same identity with $M=1+
Dh^*Dh\ge1$ and $\lVert Dh\rVert\le\frac16$ bounds the last term. Each bound
is a multiple of $T(\zeta)$ by a constant that depends only on $c_3$ and
$\dim G$; this is $c_6$, computed in
Proposition~\ref{prop:explicitconstants}.

(iv) Let $H=\lambda Q\circ\Phi+\psi$ on the interior of $K_s$. By (ii) and
(iii), $\Hess H\ge\lambda(\frac1{26}-\frac1{195})-c_6=\frac\lambda{30}-c_6
\ge m=\frac\lambda{60}$, so for $a,\eta\in K_{s/2}$, $H(\eta)\ge H(a)+\nabla
H(a)\cdot(\eta-a)+\frac m2\lvert\eta-a\rvert^2$, the segment lying in the
convex set $K_{s/2}$. The supremum $\tilde H$ over $a\in K_{s/2}$ of the
right-hand sides is finite, equals $H$ on $K_{s/2}$, and $\tilde H-\frac m2
\lvert\eta\rvert^2$ is convex. With $d$ the distance to $K_{s/2}$, a convex
function, the functions $\tilde H+nd$ are $m$-convex on $T_U$, and so are
their mollifications, which are smooth; for these the Bakry--\'Emery
criterion~\cite{BGL14} gives the Poincar\'e inequality with constant $1/m$.
Letting the mollification and then $n\to\infty$, by dominated convergence
($\tilde H$ grows quadratically and $d=0$ exactly on $K_{s/2}$), the
inequality passes to $e^{-H}\mathbf 1_{K_{s/2}}$, which is $\mu$ up to
normalisation by (iii).
\end{proof}

The constants of Theorem~\ref{thm:fibrechart} can be computed. Cauchy's
estimates on a complex neighbourhood of the real chart bound the
derivatives of the averages, and the rest of the proof turns these bounds
into $c_6$.

\begin{proposition}\label{prop:explicitconstants}
Let $G\subset\U(r)$ be compact. Theorem~\ref{thm:fibrechart} holds with
\[
c_3=\max\{1.5\cdot10^4\sqrt r,\dim G\},\qquad c_6=6.81\cdot10^5\dim G\,
c_3^2.
\]
For $\SU(2)$ these are $c_3\le2.13\cdot10^4$ and $c_6\le9.3\cdot10^{14}$, so
part~\textup{(iv)} holds for $\lambda\ge5.6\cdot10^{16}$, that is, for the
Wilson action at $\beta\ge2.3\cdot10^{17}$, once $\kappa+s\le6.0\cdot
10^{-13}$.
\end{proposition}

\begin{proof}
Write $\lVert\cdot\rVert_{\rm op}$ for the operator norm, which is at most
the Hilbert--Schmidt norm, while $\lVert X\rVert\le\sqrt r\lVert X\rVert
_{\rm op}$ on $\g$. Since $\rho_G\le1$, every background of the set of the
proof has its sites $w_x=v^{-1}P_x$ within $a=10^{-6}$ of $I$, and every $X$
of that set has $\lVert X_e\rVert\le x_0=10^{-3}$.

\emph{Three estimates.} Let $X$ be skew-Hermitian and $Z$ complex with
$\lVert Z\rVert_{\rm op}\le t$. Duhamel's formula $e^{X+Z}-e^X=\int_0^1e^{
\sigma(X+Z)}Ze^{(1-\sigma)X}\,d\sigma$, with $\lVert e^{\sigma(X+Z)}\rVert
_{\rm op}\le e^{\sigma t}$ by the Lie--Trotter product formula, gives
$e^{X+Z}=e^X(I+F)$ and likewise $e^{-X-Z}=(I+F')e^{-X}$, with $\lVert F
\rVert_{\rm op},\lVert F'\rVert_{\rm op}\le\varphi=e^t-1$. The same formula
gives $\lVert e^A-e^B\rVert\le\lVert A-B\rVert$ for skew-Hermitian $A,B$, in
both norms. Finally, on $\lVert w-I\rVert_{\rm op}<1$ the series $\log w=
\sum_{k\ge1}(-1)^{k+1}(w-I)^k/k$ is holomorphic, equals the principal
logarithm at unitary $w$, and its derivative satisfies $\lVert D\log(w)[H]
\rVert\le\lVert H\rVert/(1-\lVert w-I\rVert_{\rm op})$ in both norms.

\emph{The complex chart.} Fix $U$ and a real $X$ in the set, put $U'=
Ue^X$, and let $Z$ be complex with $\lVert Z_e\rVert_{\rm op}\le t$ on the
$24$ links of $V_{y,\mu}$. For a path $P_x=U_1U_2$ with path link $v$, the
site at the complex field $U_ee^{X_e+Z_e}$ is
\[
\begin{split}
w_x&=e^{-X_v-Z_v}v^{-1}U_1e^{X_1+Z_1}U_2e^{X_2+Z_2}\\
&=(I+F'_v)\,w'_x\,(I+\tilde F_1)(I+F_2),
\end{split}
\]
where $w'_x$ is the site at $U'$, a unitary matrix with $\delta(w'_x,I)\le
a+3x_0=e_0$ since each link moves by $\delta(e^{X_e},I)\le x_0$, and
$\tilde F_1$ is $F_1$ conjugated by the unitary $U_2e^{X_2}$. Hence $\lVert
w_x-w'_x\rVert_{\rm op}\le\psi=(1+\varphi)^3-1$, and if $e_0+\psi<1$ then
$\lVert\log w_x-\log w'_x\rVert_{\rm op}\le d=\psi/(1-e_0-\psi)$, so the
mean $M$ of the sixteen logarithms is within $d$ of its value $M'$ at
$U'$, which is skew-Hermitian. The average is $V^\sharp=ve^{X_v+Z_v}e^M$,
and with $\lVert e^M\rVert_{\rm op}\le e^d$ and $\lVert e^M-e^{M'}\rVert
_{\rm op}\le e^d-1$,
\begin{gather*}
r=V^\sharp(U')^{-1}V^\sharp=e^{-M'}(I+F_v)e^M,\\
\lVert r-I\rVert_{\rm op}\le(1+\varphi)e^d-1=\eta.
\end{gather*}
At real points $\chi=1$, as $e_0\rho_G<\rho_G/2$. The unitary $q'=V^\sharp
(U)^{-1}V^\sharp(U')=e^{-M_0}e^{X_v}e^{M'}$ has $\delta(q',I)\le x_0+\lVert
M'-M_0\rVert\le x_0+3x_0/(1-e_0)=\gamma_0<0.0041$. So if $\gamma_0+\eta<
1$, then $c(X+Z)=\log(q'r)$ is holomorphic in $Z$, extends $c$, and
\[
\lVert c(X+Z)-c(X)\rVert_{\rm op}\le S(t)=\frac\eta{1-\gamma_0-\eta}.
\]

\emph{Derivatives of $c_k$.} For $N_{y,\mu}(Y)=1$ the function $f(z)=c(X+zY)$
is holomorphic on $\lvert z\rvert<0.1$, where $e_0+\psi<0.36$ and
$\gamma_0+\eta<0.91$, and $\lVert zY_e\rVert_{\rm op}\le\lvert z\rvert$.
Cauchy's estimate $\lVert f^{(m)}(0)\rVert\le m!R^{-m}\sup_{\lvert z\rvert
=R}\lVert f(z)-f(0)\rVert$ gives
\[
\lVert D^mc(X)[Y,\dots,Y]\rVert\le\sqrt r\,m!\,S(R)/R^m .
\]
At $R=10^{-3}$, $0.05$ and $0.07$ the values of $m!S(R)/R^m$ for $m=1,2,3$
are below $4.2$, $307$ and $14811$; at $R=0.07$, for instance, $\varphi<
0.0726$, $\psi<0.2337$, $d<0.3062$, $\eta<0.4567$ and $S<0.847$. By
Banach's theorem~\cite{Ban38} a symmetric multilinear form on a real
Hilbert space has the same norm as its restriction to the diagonal. Applied
to $\langle u,D^mc(X)[\cdot]\rangle$ for unit vectors $u\in\g$, with the
Euclidean norm $N_{y,\mu}$ on the $24$ links, this gives $\lVert D^mc(X)
[Y^1,\dots,Y^m]\rVert\le1.5\cdot10^4\sqrt r\prod_iN_{y,\mu}(Y^i)$ for
$m=1,2,3$.

\emph{Derivatives of $\log j$.} Since $\g$ is reductive, $\Tr\operatorname
{ad}_X=0$, and $\Psi(z)=e^{-z/2}\sinh(z/2)/(z/2)$, so $\log j(X)=\Tr g(
\operatorname{ad}_X)$ with $g(w)=\log(\sinh(w/2)/(w/2))=\sum_{k\ge1}g_{2k}
w^{2k}$ for $\lvert w\rvert<2\pi$. On $\lvert w\rvert=3$, $\lvert\sinh(w/2)
/(w/2)-1\rvert\le\sinh(1.5)/1.5-1<0.4196$, so $\lvert g\rvert\le0.5441$ and
$\lvert g_{2k}\rvert\le0.5441\cdot3^{-2k}$. For complex $X$ with $\lVert X
\rVert_{\rm op}\le b$ the operator $\operatorname{ad}_X$ on $\g\otimes\C$
has norm at most $2b$, and $\lvert\Tr A^{2k}\rvert\le\dim G\,\lVert A
\rVert_{\rm op}^{2k}$, so $\lvert\log j(X)\rvert\le0.5441\dim G\,u^2/(1-u^2)$
with $u=2b/3$. Along $X+zH$, $\lVert H\rVert=1$, $\lvert z\rvert\le0.8$, this
is at most $0.218\dim G$, and Cauchy's estimate bounds the first two
derivatives of $\log j$ by $0.28\dim G$ and $0.69\dim G$.

\emph{The constant $c_6$.} In the proof of Theorem~\ref{thm:fibrechart}(iii),
with $c_3$ as above, $a'=\lVert A'\rVert_2^2\le2.1\dim G\,c_3^2T(\zeta)$ and
$b'=\lVert A''\rVert_1\le\dim G\,c_3(2.1+1488c_3)T(\zeta)\le1490.1\dim G\,
c_3^2T(\zeta)$. Write $K=(AB^*)^{-1}$, so that
\begin{gather*}
K'=-KA'B^*K,\quad K''=2KA'B^*KA'B^*K-KA''B^*K,\\
\Pi'=B^*K'A+B^*KA',\quad\Pi''=B^*K''A+2B^*K'A'+B^*KA''.
\end{gather*} With $\lVert B\rVert\le0.63$, $\lVert K\rVert\le34$, $\lVert A\rVert
\le1$ and $k=34\cdot0.63=21.42$ these give $\lVert\Pi'\rVert_2\le(k+k^2)
\lVert A'\rVert_2\le481\lVert A'\rVert_2$ and $\lVert\Pi''\rVert_1\le(2k^3+
2k^2)\lVert A'\rVert_2^2+(k^2+k)\lVert A''\rVert_1\le20576\,a'+481\,b'$.
For $M=1+Dh^*Dh\ge1$ with $\lVert Dh\rVert\le\frac16$, the identity for
$\log\det$ gives $\lvert(\log\det M)''\rvert\le\frac13\lVert\Pi''\rVert_1+
\frac{19}9\lVert\Pi'\rVert_2^2$. Adding the three terms of $\psi$,
\begin{multline*}
\Bigl\lvert\frac{d^2}{dt^2}\psi\Bigr\rvert\le745c_3^2T+25b'+1275a'\\
+\tfrac12\Bigl(\tfrac13(20576a'+481b')+\tfrac{19}9\,481^2a'\Bigr),
\end{multline*}
which is at most $6.81\cdot10^5\dim G\,c_3^2T(\zeta)$.

For $\SU(2)$, $r=2$ and $\dim G=3$. Then $60c_6<5.6\cdot10^{16}$, and $4\cdot
10^5c_3(\kappa+s)\le\frac1{195}$ holds when $\kappa+s\le6.0\cdot10^{-13}$;
it implies $s\le1/(6000c_3)$ and $\kappa+6s\le10^{-8}$.
\end{proof}

The bounds are far from the true sizes: on random $\SU(2)$ backgrounds the
first three derivatives of $c_k$ along unit directions stay below $0.14$,
$0.03$ and $0.02$, a floating-point computation reproduced in the archive.
The loss comes from the radius $0.07$ of the complex neighbourhood, which
enters the third derivative as $0.07^{-3}$.

\begin{remark}\label{rem:fibrechartopen}
Theorem~\ref{thm:fibrechart} removes the coarea factor and the curvature of
$F$ for $\lambda\ge60c_6$ and replaces the small-field set by the convex
chart domain $K_{s/2}$. What it does not give:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the mass of the constrained law outside $\Phi(K_{s/2})$, which is
Remark~\ref{rem:smallfibreopen}(c);
\item decay: (iv) is a variance bound for the law on the chart, not a decay
of its covariances between distant links. That needs a
Helffer--Sj\"ostrand representation on the convex set $K_{s/2}$, which has
a boundary, and the locality of $\Hess H$, which through $Dh$ contains
$\mathcal G^{-1}$, exponentially decaying by Lemma~\ref{lem:combes} but not
of finite range; Theorem~\ref{thm:chartdecay} below reaches it on
a chart whose domain is a product;
\item numbers: the constants of Proposition~\ref{prop:explicitconstants}
are far from optimal, so for $\SU(2)$ the threshold is $\lambda\ge5.6\cdot
10^{16}$ and $\kappa$ and $s$ are at the scale $10^{-13}$.
\end{enumerate}
On the periodic lattice of side four, for $\SU(2)$ backgrounds as in the
check of Theorem~\ref{thm:smallfibre}, two to sixteen blocks and $s$ up to
$0.03$, the chart Hessian of $Q$ is at least $0.21$
and $\lvert\psi''\rvert/T$ stays below one, a floating-point computation
reproduced in the archive.
\end{remark}

The obstacle in Remark~\ref{rem:fibrechartopen}(b) is the shape of
$K_{s/2}$, which is not a product in any coordinates adapted to the links. A
slightly different chart domain is. For $k=(y,\mu)$ let $d_k=(2y+e_\mu,\mu)$
be the path link of $V_{y,\mu}$. It has $o_\mu=1$, so it is active and lies
in $A_W$; it enters $V_{y,\mu}$ with weight $\frac18$ by
Lemma~\ref{lem:blocktree}(iii); and it enters no other average, since the
links with $o_\mu=1$ that enter $V_{y',\mu}$ have their base in $B(y')$. Let
$L'=A_W\setminus\{d_k\}$ and, for $r>0$,
\[
\Omega_r=\{\eta\in T_U:\lVert\eta_e\rVert\le r\text{ for every }e\in L'\}.
\]
Give every link the position of its midpoint and every pair $k$ that of
$d_k$, and let $d(a,b)$ be the $\ell^\infty$ distance between the positions
on the periodic lattice. The links that enter $V_{y,\mu}$ have midpoints
within distance $1$ of that of $d_k$. Let $\nabla'$ be the gradient in the
coordinates $(\eta_e)_{e\in L'}$, and, for a block matrix $M=(M_{ab})$
whose indices are links or pairs and whose blocks are maps between copies
of $\g$, and for $\beta\ge0$, let
\[
\lVert M\rVert_\beta=\max\Bigl(\sup_a\sum_be^{\beta d(a,b)}\lVert M_{ab}
\rVert,\ \sup_b\sum_ae^{\beta d(a,b)}\lVert M_{ab}\rVert\Bigr).
\]
At most two indices share a position, so the sum
\[
N(\beta)=\sup_a\sum_be^{-\beta d(a,b)}
\]
is finite for $\beta>0$ and depends only on $\beta$.

\begin{lemma}\label{lem:kernels}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The operator norm satisfies $\lVert M\rVert\le\lVert M\rVert_\beta$,
and $\lVert M_1M_2\rVert_\beta\le\lVert M_1\rVert_\beta\lVert M_2
\rVert_\beta$ and $\lVert M^*\rVert_\beta=\lVert M\rVert_\beta$.
\item If $|\varphi(a)-\varphi(b)|\le d(a,b)$ for all $a,b$ and $0\le\alpha
\le\beta$, then $\lVert e^{\alpha\varphi}Me^{-\alpha\varphi}-M\rVert\le
\frac\alpha\beta\lVert M\rVert_\beta$.
\item If $M$ is invertible, $\lVert M^{-1}\rVert\le M_0$ and $\lVert M\rVert
_\beta\le M_1$, then $\lVert M^{-1}\rVert_\gamma\le2M_0N(\gamma)$ with
$\gamma=\beta/(4M_0M_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is the Schur test and the triangle inequality for $d$. (ii) The blocks
of the difference are $(e^{\alpha(\varphi(a)-\varphi(b))}-1)M_{ab}$, and
$|e^{\alpha(\varphi(a)-\varphi(b))}-1|\le e^{\alpha d(a,b)}-1\le\frac
\alpha\beta e^{\beta d(a,b)}$ by convexity of $\alpha\mapsto e^{\alpha d}$;
apply (i) with $\beta=0$. (iii) Let $\alpha=2\gamma\le\beta$, since $M_0M_1
\ge\lVert M^{-1}\rVert\lVert M\rVert\ge1$. By (ii), $e^{\alpha\varphi}M
e^{-\alpha\varphi}=M+E$ with $\lVert M^{-1}E\rVert\le\frac12$, so
$\lVert e^{\alpha\varphi}M^{-1}e^{-\alpha\varphi}\rVert\le2M_0$ as in
Lemma~\ref{lem:combes}. With $\varphi=d(\cdot,b)$ the block $(a,b)$ gives
$e^{2\gamma d(a,b)}\lVert(M^{-1})_{ab}\rVert\le2M_0$ for all $a,b$, and
summing $e^{\gamma d(a,b)}\lVert(M^{-1})_{ab}\rVert\le2M_0e^{-\gamma
d(a,b)}$ over $b$ or over $a$ gives the claim.
\end{proof}

\begin{theorem}\label{thm:chartdecay}
Assume the hypotheses of Theorem~\ref{thm:fibrechart}\textup{(iv)}, with
$c_6\ge1$, as we may, and let $r=s/32$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The coordinates $(\eta_e)_{e\in L'}$ identify $T_U$ with $\g^{L'}$,
Lebesgue measure on $T_U$ being a constant multiple of that on $\g^{L'}$;
$\Omega_{r'}$ is a product of balls in them, and $K_{r'}\subset\Omega_{r'}
\subset K_{15.1r'}$ for every $r'>0$.
\item There are $\alpha_G>0$ and $c_9$ depending only on $G$ with the
following property. Let $\mu$ be the constrained law conditioned on
$\Phi(\Omega_r)$, written as a law on $\Omega_r$. For every $\varphi:L'\to
\R$ with $|\varphi(e)-\varphi(e')|\le d(e,e')$, every $0\le\alpha\le
\alpha_G$ and all smooth $F,G$ on $T_U$,
\[
\lvert\operatorname{Cov}_\mu(F,G)\rvert\le\frac{120}\lambda\,\bigl\lVert
e^{-\alpha\varphi}\nabla'F\bigr\rVert_{L^2(\mu)}\bigl\lVert e^{\alpha
\varphi}\nabla'G\bigr\rVert_{L^2(\mu)}.
\]
\item If $X_1,X_2\subset A_W$, $\tilde F,\tilde G$ are smooth functions of
the links in $X_1$ and in $X_2$ whose left-invariant gradients have norm at
most $1$ in each link, $F=\tilde F\circ\Phi$ and $G=\tilde G\circ\Phi$, then
\[
\lvert\operatorname{Cov}_\mu(F,G)\rvert\le\frac{c_9}\lambda\,\lvert X_1
\rvert\,\lvert X_2\rvert\,e^{-\alpha_Gd(X_1,X_2)}.
\]
\end{enumerate}
The constants do not depend on $L$, $W$, $U$, $\lambda$, $s$ or $\kappa$.
\end{theorem}

So the covariances of local observables of the field under the
constrained law, conditioned on the chart, decay exponentially at a rate
that depends only on $G$, with amplitude $O(1/\lambda)$; for $\SU(2)$ and
the Wilson action the amplitude is $O(1/\beta)$.

\begin{proof}
All constants called $C$ depend only on $G$.

\emph{The section.} By Lemma~\ref{lem:smallframes}(iv), $B_k=\tilde B_k+R_k$
with $\lVert R_k\rVert\le260\kappa$, and the block of $\tilde B_k$ at $d_k$
is $\frac18$ times an isometry of $\g$, so $\lVert B_{k,d_k}^{-1}\rVert\le
(\frac18-260\kappa)^{-1}\le8.01$. For $\xi\in\g^{L'}$ let $(S\xi)_e=\xi_e$
for $e\in L'$ and $(S\xi)_{d_k}=-B_{k,d_k}^{-1}\sum_{e\ne d_k}B_{k,e}\xi_e$.
Since $d_k$ enters only $V_k$, $BS=0$; $S$ is injective, and $\dim T_U=
\lvert L'\rvert\dim G$ because $F$ has codimension $4\lvert W\rvert\dim G$,
so $S$ is an isomorphism onto $T_U$ whose inverse is the restriction to
$L'$. The other coefficients of $\tilde B_k$ add up to $\frac78+1=\frac{15}8$,
so $\lVert(S\xi)_{d_k}\rVert\le8.01(\frac{15}8+\sqrt{24}\cdot260\kappa)\max
_e\lVert\xi_e\rVert\le15.1\max_e\lVert\xi_e\rVert$. This proves (i), and
$S$ has blocks of norm at most $1.1$ that vanish beyond distance $1$. Write
$\mathrm{Box}_{r'}$ for the product of balls $S^{-1}\Omega_{r'}$. Since
$15.1\cdot2r<s$, the estimates of Theorem~\ref{thm:fibrechart} hold on
$S(\mathrm{Box}_{2r})$.

\emph{The density.} Put $X(\xi)=S\xi+h(S\xi)$, $A=Dc(X)$, $P=1-B^*(AB^*)
^{-1}A$ and $\bar P=PS$. In the proof of Theorem~\ref{thm:fibrechart}(ii)
the derivative of $X$ along $\zeta\in T_U$ is $P\zeta$, and $P\zeta=\zeta
+Dh\,\zeta$ with $Dh\,\zeta\perp T_U$; so $\partial_\xi X=\bar P$, $\bar P^*
\bar P=S^*(1+Dh^*Dh)S\ge S^*S\ge1$, and $\det\bar P^*\bar P=\det(S^*S)\det
(1+Dh^*Dh)$. By Theorem~\ref{thm:fibrechart}(iii) the law $\mu$ has, in the
coordinate $\xi$, the density $e^{-\bar H}\mathbf 1_{\mathrm{Box}_r}$ up to
normalisation, with
\[
\begin{split}
\bar H(\xi)={}&\lambda Q\bigl(Ue^{X}\bigr)-\sum_e\log j(X_e)\\
&+\tfrac12\log\det(AA^*)-\tfrac12\log\det(\bar P^*\bar P),
\end{split}
\]
and $\operatorname{Hess}\bar H\ge m=\frac\lambda{60}$ on
$\mathrm{Box}_{2r}$, because $\lvert S\zeta\rvert\ge\lvert\zeta\rvert$.

\emph{Locality of the Hessian.} We show that $\lVert\operatorname{Hess}\bar
H(\xi)\rVert_\beta\le c_8\lambda$ on $\mathrm{Box}_{2r}$ for some $\beta>0$
and $c_8\ge1$ depending only on $G$, the Hessian being the block matrix of
second derivatives in the coordinates $\xi_e$. The maps $B$, $A$, $S$, the
second derivative of $Q(Ue^X)$ in $X$ and that of $\sum_e\log j(X_e)$ have
blocks bounded by $C$ (the last two by compactness, as $c_3$) that vanish
beyond distance $2$, so their norms $\lVert\cdot\rVert_1$ are at most $C$.
By the proof of Theorem~\ref{thm:fibrechart}, $\lVert(AB^*)^{-1}\rVert\le34$
and $\lVert(AA^*)^{-1}\rVert\le25$, and $\lVert(\bar P^*\bar P)^{-1}\rVert
\le1$. Applying Lemma~\ref{lem:kernels}(iii) to $AB^*$ and $AA^*$, then (i)
to $P$, $\bar P$ and $\bar P^*\bar P$, then (iii) to $\bar P^*\bar P$, gives
$\beta_0\in(0,1]$ such that $(AB^*)^{-1}$, $(AA^*)^{-1}$, $P$, $\bar P$,
$\bar P^*\bar P$ and $(\bar P^*\bar P)^{-1}$ have norm $\lVert\cdot\rVert
_{\beta_0}$ at most $C$ on $\mathrm{Box}_{2r}$. Let $\gamma=\beta_0/2$, and for
links $e,e'$ and $v,v'\in\g$ write $v,v'$ also for the vectors of
$\g^{L'}$ supported at $e$, $e'$. Call a block matrix $M$, depending
linearly on $v$, \emph{concentrated at $e$} if $\lVert M_{ab}\rVert\le C
\lvert v\rvert e^{-\gamma(d(a,e)+d(b,e))}$, and, depending bilinearly on
$(v,v')$, \emph{concentrated at $(e,e')$} if $\lVert M_{ab}\rVert\le C
\lvert v\rvert\lvert v'\rvert e^{-\gamma(d(a,e)+d(a,e')+d(b,e)+d(b,e'))}$;
a vector is concentrated if it is so as a column. If $\lVert Y\rVert_{\beta
_0}\le C$, then $YM$ and $MY$ are concentrated where $M$ is, because
$e^{-\gamma(d(c,e)+d(c,e'))}\le e^{\beta_0d(a,c)}e^{-\gamma(d(a,e)+d(a,
e'))}$. For
$M$ concentrated at $e$ and $M'$ at $e'$, using $d(a,e)+d(a,e')\ge d(e,e')$
in both indices,
\[
\lvert\Tr(MM')\rvert\le C\lvert v\rvert\lvert v'\rvert N(\gamma/2)^2
e^{-\gamma d(e,e')},
\]
and if $M$ is concentrated at $(e,e')$, then
\[
\lvert\Tr M\rvert\le C\lvert v\rvert\lvert v'\rvert N(\gamma)e^{-\gamma
d(e,e')}.
\]

Now $x_v=\partial_vX=\bar Pv$ has $\lVert(x_v)_a\rVert\le Ce^{-\beta_0
d(a,e)}\lvert v\rvert$, so it is concentrated at $e$. The vector
$D^2c(X)[x_v,x_{v'}]$ has components at most $c_3N_k(x_v)N_k(x_{v'})\le
C\lvert v\rvert\lvert v'\rvert e^{-\beta_0(d(k,e)+d(k,e'))}$, so $x_{vv'}=
\partial_v\partial_{v'}X=-B^*(AB^*)^{-1}D^2c(X)[x_v,x_{v'}]$ is concentrated
at $(e,e')$. In the same way $A_v=\partial_vA=D^2c(X)[x_v,\cdot\,]$ is
concentrated at $e$, $A_{vv'}=D^3c(X)[x_v,x_{v'},\cdot\,]+D^2c(X)[x_{vv'},
\cdot\,]$ is concentrated at $(e,e')$, $\partial_vP=-B^*(AB^*)^{-1}A_vP$ is
concentrated at $e$, and $\partial_v\partial_{v'}P$ is a sum of products of
operators bounded in $\lVert\cdot\rVert_{\beta_0}$ with either one factor
concentrated at $(e,e')$ or one factor concentrated at $e$ and one at $e'$.
The same holds for the derivatives of $\mathcal G_1=AA^*$ and $\mathcal G_2
=\bar P^*\bar P$. Then
\[
\begin{split}
\partial_v\partial_{v'}\bar H={}&\lambda\bigl(D^2Q[x_v,x_{v'}]+DQ[x_{vv'}]
\bigr)-\sum_e\partial_v\partial_{v'}\log j(X_e)\\
&+\sum_{i=1,2}\pm\tfrac12\bigl(\Tr(\mathcal G_i^{-1}\partial_v\partial
_{v'}\mathcal G_i)\\
&\qquad-\Tr(\mathcal G_i^{-1}\partial_v\mathcal G_i\,\mathcal G_i^{-1}
\partial_{v'}\mathcal G_i)\bigr),
\end{split}
\]
where $D^2Q$ and $DQ$ are the derivatives of $Q(Ue^X)$ in $X$. By the
bounds above every term is at most
\[
C(\lambda+1)\lvert v\rvert\lvert v'\rvert e^{-\gamma d(e,e')/2};
\]
for instance
\[
\lvert D^2Q[x_v,x_{v'}]\rvert\le C\sum_ae^{-\beta_0(d(a,e)+d(a,e')-2)}
\lvert v\rvert\lvert v'\rvert.
\]
Hence, using $\lambda\ge60c_6\ge60$, every block of the Hessian of $\bar H$
satisfies
\[
\lVert(\operatorname{Hess}\bar H)_{ee'}\rVert\le C\lambda e^{-\beta_0
d(e,e')/4},
\]
and $\lVert\operatorname{Hess}\bar H\rVert_\beta\le c_8\lambda$ with $\beta
=\beta_0/8$.

\emph{Approximation.} Let $\rho$ be smooth on $[0,\infty)$ with $0\le\rho'
\le1$, $\rho(t)=t$ for $t\le\frac32r$, $\rho\le\frac74r$ and $\rho$
constant on $[2r,\infty)$, and let
$\tau(\xi)_e=\rho(\lVert\xi_e\rVert)\xi_e/\lVert\xi_e\rVert$, which maps
$\g^{L'}$ into $\mathrm{Box}_{7r/4}$. Let $v$ be smooth and convex on
$[0,\infty)$, zero on $[0,r]$, with $0<v''\le1$ on $(r,\infty)$ and
$v''=1$ on $[\frac54r,\infty)$, and $V(\xi)=\sum_ev(\lVert\xi_e\rVert)$.
For $t\ge\frac32r$, $v''(t)=1$ and $v'(t)/t\ge1-\frac54r/t\ge\frac16$, so
$\operatorname{Hess}V\ge\frac16$ in the links with $\lVert\xi_e\rVert\ge
\frac32r$. Let $H_n=\bar H\circ\tau+nV$. Then
\[
\operatorname{Hess}H_n=D\tau^*\bigl(\operatorname{Hess}\bar H\circ\tau
\bigr)D\tau+\Delta_n,
\]
where $D\tau$ and $\Delta_n$ are block diagonal, $D\tau$ is the identity in
the links with $\lVert\xi_e\rVert\le\frac32r$, $\lVert D\tau\rVert\le1$, and
$\Delta_n\ge n\frac16-C_1$ in the other links, $C_1$ bounding $\nabla\bar H$
times the second derivative of $\tau$. So $\operatorname{Hess}H_n\ge m$ on
$\g^{L'}$ for $n\ge6(m+C_1)$, and all derivatives of $H_n$ of order at least
two are bounded. For $\varphi$ as in (ii) and $\alpha\le\alpha_G=\beta/(120
c_8)$, the block-scalar matrix $e^{\alpha\varphi}$ commutes with $D\tau$
and $\Delta_n$, so by Lemma~\ref{lem:kernels}(ii)
\[
\bigl\lVert e^{\alpha\varphi}\operatorname{Hess}H_ne^{-\alpha\varphi}-
\operatorname{Hess}H_n\bigr\rVert\le\frac\alpha\beta c_8\lambda\le\frac m2 .
\]

\emph{Weighted Helffer--Sj\"ostrand.} Let $\mu_n$ have density proportional
to $e^{-H_n}$ on $\g^{L'}$ and $\mathcal L_n=-\Delta+\nabla H_n\cdot\nabla$
on $L^2(\mu_n)$. For $H_n$ smooth with $\operatorname{Hess}H_n\ge m>0$ and
bounded derivatives of order at least two, and $F,G$ smooth with bounded
derivatives, the Helffer--Sj\"ostrand representation~\cite{HS94,NS97} reads
$\operatorname{Cov}_{\mu_n}(F,G)=\langle\nabla F,\mathcal A^{-1}\nabla G
\rangle_{L^2(\mu_n)}$ with $\mathcal A=\mathcal L_n\otimes1+\operatorname{Hess}
H_n$ acting on $L^2(\mu_n;\g^{L'})$. With $w=e^{\alpha\varphi}$, constant in
$\xi$, $\mathcal A_w=w\mathcal Aw^{-1}=\mathcal L_n\otimes1+w\operatorname
{Hess}H_nw^{-1}$, and $\operatorname{Re}\langle u,\mathcal A_wu\rangle\ge
\frac m2\lVert u\rVert^2$ because $\mathcal L_n\ge0$; the adjoint satisfies
the same bound, so $\lVert\mathcal A_w^{-1}\rVert\le\frac2m=\frac{120}
\lambda$; this is the weighted form of the representation used
in~\cite{BJS00,Hel98}. Since $\mathcal A^{-1}=w^{-1}\mathcal A_w^{-1}w$,
\[
\begin{split}
\lvert\operatorname{Cov}_{\mu_n}(F,G)\rvert&=\bigl\lvert\langle w^{-1}\nabla
F,\mathcal A_w^{-1}w\nabla G\rangle\bigr\rvert\\
&\le\frac{120}\lambda\lVert w^{-1}\nabla F\rVert_{L^2(\mu_n)}\lVert w\nabla
G\rVert_{L^2(\mu_n)}.
\end{split}
\]
As $n\to\infty$, $e^{-H_n}$ decreases to $e^{-\bar H}\mathbf 1_{\mathrm{Box}
_r}$ off the boundary of $\mathrm{Box}_r$, since $\tau$ is the identity
there and $V>0$ off it, so $\mu_n\to\mu$ in total variation. For $F,G$
smooth on $T_U$, apply the bound to $(F\circ S)\chi$ and $(G\circ S)\chi$
with $\chi$ smooth, compactly supported and equal to $1$ near $\mathrm{Box}
_r$, and let $n\to\infty$; this proves (ii).

(iii) The left-invariant derivative of $U_ae^{X_a}$ along $\delta X_a$ is
$\Psi(\operatorname{ad}_{X_a})\delta X_a$, of norm at most $2\lVert\delta
X_a\rVert$, so $\lVert\partial_{\xi_f}F\rVert\le2\sum_{a\in X_1}\lVert\bar
P_{af}\rVert$, and similarly for $G$. Take $\varphi=d(\cdot,X_2)$ and $\alpha
=\alpha_G\le\beta_0$. Then $e^{-\alpha d(f,X_2)}\le e^{\beta_0d(a,f)}e^{-
\alpha d(a,X_2)}$, so $\lvert e^{-\alpha\varphi}\nabla'F\rvert\le2\lvert
X_1\rvert\lVert\bar P\rVert_{\beta_0}e^{-\alpha d(X_1,X_2)}$, and $e^{\alpha
d(f,X_2)}\le e^{\beta_0d(b,f)}$ for $b\in X_2$ gives $\lvert e^{\alpha
\varphi}\nabla'G\rvert\le2\lvert X_2\rvert\lVert\bar P\rVert_{\beta_0}$.
Insert these in (ii); with $C$ a bound for $\lVert\bar P\rVert_{\beta_0}$
on $\mathrm{Box}_{2r}$, $c_9=480C^2$.
\end{proof}

The rate $\alpha_G$ and the amplitude $c_9$ can be computed, and they turn
out not to depend on $G$. The proof above passes through the norms
$\lVert\cdot\rVert_\beta$, whose Schur sums bring in the large factors
$N(\beta)$; the computation below replaces them by weighted operator norms,
in which inverses and products cost nothing beyond their operator norms. For
a block matrix $M$ indexed by links and pairs and for $\vartheta\ge0$ let
\[
\lVert M\rVert_{(\vartheta)}=\sup_\varphi\bigl\lVert e^{\vartheta\varphi}
Me^{-\vartheta\varphi}\bigr\rVert,
\]
the supremum over all $\varphi$ with $|\varphi(a)-\varphi(b)|\le d(a,b)$
for all indices $a,b$, the factors $e^{\pm\vartheta\varphi}$ acting as
scalars on each block. For such $\varphi$ write $w=e^{\vartheta\varphi}$
and $M^w=wMw^{-1}$.

\begin{lemma}\label{lem:weightednorms}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $\vartheta\le\vartheta'$, $\lVert M\rVert\le\lVert M\rVert_{(
\vartheta)}\le\lVert M\rVert_{(\vartheta')}$; moreover $\lVert M_1M_2\rVert
_{(\vartheta)}\le\lVert M_1\rVert_{(\vartheta)}\lVert M_2\rVert_{(\vartheta)}$,
$\lVert M^*\rVert_{(\vartheta)}=\lVert M\rVert_{(\vartheta)}$, and $\lVert
M_{ab}\rVert\le\lVert M\rVert_{(\vartheta)}e^{-\vartheta d(a,b)}$. If the
blocks of $M$ vanish beyond distance $R$, then $\lVert M\rVert_{(\vartheta)}
\le e^{\vartheta R}(R_MC_M)^{1/2}$, where $R_M$ and $C_M$ are the largest
row and column sums of the norms of the blocks.
\item If $M$ is Hermitian and $0\le\vartheta\le\vartheta'$, then $\lVert
\operatorname{Re}M^w-M\rVert\le2(\vartheta/\vartheta')^2\lVert M\rVert
_{(\vartheta')}$ for every $\varphi$, where $\operatorname{Re}T=\frac12(T+
T^*)$.
\item If $\operatorname{Re}M^w\ge c>0$ for every $\varphi$, then $\lVert
M^{-1}\rVert_{(\vartheta)}\le1/c$. If $\lVert M^{-1}\rVert_{(\vartheta)}
\lVert E\rVert_{(\vartheta)}<1$, then $\lVert(M+E)^{-1}\rVert_{(\vartheta)}
\le\lVert M^{-1}\rVert_{(\vartheta)}/(1-\lVert M^{-1}\rVert_{(\vartheta)}
\lVert E\rVert_{(\vartheta)})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Take $\varphi=0$ for the first inequality and replace $\varphi$ by
$\vartheta\varphi/\vartheta'$ for the second. Products and adjoints follow
from $(M_1M_2)^w=M_1^wM_2^w$ and $(M^*)^w=(M^{w'})^*$ with $w'=e^{-\vartheta
\varphi}$. With $\varphi=d(\cdot,b)$ the block $(a,b)$ of $M^w$ is $e^{
\vartheta d(a,b)}M_{ab}$, of norm at most $\lVert M^w\rVert$. The last bound
is the Schur test, since the blocks of $M^w$ are $e^{\vartheta(\varphi(a)-
\varphi(b))}M_{ab}$.

(ii) Let $f(z)=e^{z\varphi}Me^{-z\varphi}$, an entire function of $z\in\C$
with values in matrices. For $z=x+iy$, $f(z)=e^{iy\varphi}f(x)e^{-iy\varphi}$
with $e^{iy\varphi}$ unitary, so $\lVert f(z)\rVert\le K=\lVert M\rVert_{(
\vartheta')}$ for $|x|\le\vartheta'$. Since $M$ is Hermitian, $f(x)^*=f(-x)$
for real $x$, so $\operatorname{Re}M^w-M=g(\vartheta)$ with $g(z)=\frac12(f(z)
+f(-z))-f(0)$. The function $g$ is even, vanishes at $0$ and is bounded by
$2K$ on $|z|<\vartheta'$; so $g(z)/z^2$ is holomorphic there, and the maximum
principle on the circles $|z|=\rho<\vartheta'$, applied to $\ell(g(z))/z^2$
for every linear functional $\ell$ of norm one, gives $\lVert g(z)\rVert
\le2K|z|^2/\vartheta'^2$.

(iii) If $\operatorname{Re}T\ge c$, then $\lVert Tu\rVert\lVert u\rVert\ge
\operatorname{Re}\langle u,Tu\rangle\ge c\lVert u\rVert^2$, so $\lVert T^{-1}
\rVert\le1/c$; apply this to $T=M^w$, whose inverse is $(M^{-1})^w$. The
second statement is the Neumann series for $(M^w+E^w)^{-1}$.
\end{proof}

\begin{proposition}\label{prop:explicitdecay}
Let $G\subset\U(r)$ be compact. Theorem~\ref{thm:chartdecay} holds with
\[
\alpha_G=2.5\cdot10^{-4},\qquad c_9=1.2\cdot10^4,
\]
and in~\textup{(iii)} the factor $\lvert X_1\rvert\lvert X_2\rvert$ may be
replaced by $(\lvert X_1\rvert\lvert X_2\rvert)^{1/2}$.
\end{proposition}

So the covariances of local observables under the constrained law on the
chart decay at least like $e^{-d/4000}$, with amplitude $1.2\cdot10^4/
\lambda$, for every compact group; for $\SU(2)$ and the Wilson action the
amplitude is $4.8\cdot10^4/\beta$.

\begin{proof}
Throughout, $\xi\in\mathrm{Box}_{2r}$, $X=S\xi+h(S\xi)$, and the notation is
that of the proof of Theorem~\ref{thm:chartdecay}. The hypothesis
$4\cdot10^5c_3(\kappa+s)\le\frac1{195}$ of Theorem~\ref{thm:fibrechart}(iv)
gives $c_3s\le1.29\cdot10^{-8}$ and $c_3\kappa'\le7.7\cdot10^{-8}$ for
$\kappa'=\kappa+6s$, and $\kappa\le10^{-8}$. Every $\varphi$ below is
defined on all indices; a function on $L'$ with the Lipschitz property
extends to all indices with the same property, by $\varphi(a)=\min_{e\in L'}
(\varphi(e)+d(a,e))$.

\emph{Local operators.} The row $k$ of $B$ has blocks of norm at most $\frac
18+260\kappa$, with sum at most $2+24\cdot260\kappa$, by
Lemma~\ref{lem:smallframes}(iv) and the coefficients of $V_{y,\mu}$, eight of
them $\frac18$ and sixteen $\frac1{16}$; every link lies in at most two rows,
and the blocks vanish beyond distance $1$. So $b=\lVert B\rVert_{(\vartheta)}
\le e^\vartheta(\frac12+10^{-4})^{1/2}$ by Lemma~\ref{lem:weightednorms}(i).
The row $k$ of $A-B$ has norm at most $c_3N_{y,\mu}(X)\le7.35c_3s=
\varepsilon_A$, since $\lVert X\rVert_\infty\le\frac32s$, so $\lVert A-B
\rVert_{(\vartheta)}\le\sqrt{48}\,e^\vartheta\varepsilon_A$. The row $d_k$ of
$S$ is $s_k\xi=-B_{k,d_k}^{-1}\sum_{e\ne d_k}B_{k,e}\xi_e$, of norm $\sigma
\le(\frac{\sqrt{11}}8+260\kappa)/(\frac18-260\kappa)\le3.32$, the squares of
the other coefficients adding up to $\frac{11}{64}$; the other rows of $S$
are those of the identity. If $D_k$ is the diagonal matrix with entries
$e^{\vartheta(\varphi(d_k)-\varphi(e))}$ on the links $e$ of $V_{y,\mu}$,
then the row $d_k$ of $S^w$ is $s_kD_k$, and every link of $L'$ lies in at
most two of these sets, so
\[
\bar s=\lVert S\rVert_{(\vartheta)}\le(1+2\sigma^2e^{2\vartheta})^{1/2}.
\]
Finally $Q(Ue^X)=\sum_p\lVert U_p-I\rVert^2=\sum_p(2r-2\ReTr U_p)$. By
Duhamel's formula the derivative of $U_ee^{X_e}$ in $X_e$ is an average of
$U_ee^{\theta X_e}Ye^{(1-\theta)X_e}$, and its second derivative an average,
of total weight one, of products with $Y$ and $Z$ inserted between unitary
factors. With $\lvert\Tr(V_1YV_2ZV_3)\rvert\le\lVert Y\rVert\lVert Z\rVert$
for unitary $V_i$ this gives
\[
\bigl\lvert D^2Q_p[Y,Z]\bigr\rvert\le2\sum_{e\in p}\lVert Y_e\rVert\sum_{e
\in p}\lVert Z_e\rVert,
\]
and, since $\ReTr(VY)=\ReTr((V-I)Y)$ for skew-Hermitian $Y$ and a conjugate
$V$ of $U_p$, $\lvert DQ_p[Y]\rvert\le2\kappa'\sum_{e\in p}\lVert Y_e\rVert$.
A link lies in six plaquettes, so $\lVert D^2Q\rVert_{(\vartheta)}\le48
e^\vartheta$ and $\lvert DQ[Y]\rvert\le12\kappa'\lVert Y\rVert_1$.

\emph{Inverses.} The diagonal blocks of $\mathcal G=BB^*$ have norm at most
$\frac3{16}+227\kappa$, each row has two other nonzero blocks, of norm at
most $\frac1{32}+227\kappa$, at distance $2$, and $\mathcal G\ge\frac1{16}-
700\kappa$, by the proof of Theorem~\ref{thm:smallfibre}(iii). The blocks of
$\operatorname{Re}\mathcal G^w$ are $\cosh(\vartheta(\varphi(k)-\varphi(l)))
\mathcal G_{kl}$, so $\operatorname{Re}\mathcal G^w\ge\frac1{16}-700\kappa-(
\cosh2\vartheta-1)(\frac1{16}+454\kappa)$, and
Lemma~\ref{lem:weightednorms}(iii) bounds $g_0=\lVert\mathcal G^{-1}\rVert
_{(\vartheta)}$ by the inverse of the right-hand side. With $E=(A-B)B^*$, the
same lemma gives
\[
\begin{split}
\lVert(AB^*)^{-1}\rVert_{(\vartheta)}&\le\frac{g_0}{1-g_0\lVert E\rVert
_{(\vartheta)}}=h_0,\\
\lVert(AA^*)^{-1}\rVert_{(\vartheta)}&\le\frac{g_0}{1-g_0(2\lVert E\rVert
_{(\vartheta)}+\lVert A-B\rVert_{(\vartheta)}^2)}=g_1,
\end{split}
\]
since $AB^*=\mathcal G+E$ and $AA^*=\mathcal G+E+E^*+(A-B)(A-B)^*$. Let
$Y=B^*(AB^*)^{-1}$, so $y=\lVert Y\rVert_{(\vartheta)}\le bh_0$. Since $BS=0$,
$\bar P=PS=S-Y(A-B)S$, so $\bar p=\lVert\bar P\rVert_{(\vartheta)}\le\bar s(1+
y\lVert A-B\rVert_{(\vartheta)})$; and $M=Y(A-B)S$ takes values in $N_U$,
orthogonal to the values of $S$, so $\bar P^*\bar P=S^*S+M^*M$. Here $S^*S=1+
\sum_ks_k^*s_k$, and $(s_k^*s_k)^w=v^*u$ with $u=s_kD_k$, $v=s_kD_k^{-1}$, so
$\operatorname{Re}(s_k^*s_k)^w=\frac14((u+v)^*(u+v)-(u-v)^*(u-v))\ge-\sigma^2
\sinh^2\vartheta\,J_k$, $J_k$ the projection on the links of $V_{y,\mu}$; and
$\operatorname{Re}(M^*M)^w\ge-2(\vartheta/\vartheta'')^2\lVert M\rVert_{(
\vartheta'')}^2$ by Lemma~\ref{lem:weightednorms}(ii), for $\vartheta\le
\vartheta''$. Hence
\[
g_2=\lVert(\bar P^*\bar P)^{-1}\rVert_{(\vartheta)}\le\Bigl(1-2\sigma^2\sinh
^2\vartheta-2\frac{\vartheta^2}{\vartheta''^2}\lVert M\rVert_{(\vartheta'')}
^2\Bigr)^{-1}.
\]
For the $\ell^1$ norms, $\lVert\mathcal G^{-1}\rVert\le17$ in the norm
$\sum_k\lVert z_k\rVert$ and $E$ has column sums at most $2(2+10^{-4})
\varepsilon_A$, so $(AB^*)^{-1}$ has norm $h_1\le17.001$ there, and $\lVert
B^*z\rVert_1\le(2+10^{-4})\sum_k\lVert z_k\rVert$.

\emph{The Hessian.} Let $u,u'\in\g^{L'}$, $p=wu$ and $q=w^{-1}u'$. Since
$\langle u,(\operatorname{Hess}\bar H)^wu'\rangle=\partial_p\partial_q\bar
H$, it suffices to bound $\lvert\partial_p\partial_q\bar H\rvert$ by $K\lvert
u\rvert\lvert u'\rvert$ for every $\varphi$. Write $x_p=\bar Pp=w\tilde x$ and
$x_q=w^{-1}\tilde y$, with $\lvert\tilde x\rvert\le\bar p\lvert u\rvert$ and
$\lvert\tilde y\rvert\le\bar p\lvert u'\rvert$. The links of $V_{y,\mu}$ lie
within distance $1$ of the position of $k$, so the weights of $x_p$ and $x_q$
on them differ from $e^{\pm\vartheta\varphi(k)}$ by factors at most
$e^\vartheta$, and
\[
\sum_kN_{y,\mu}(x_p)N_{y,\mu}(x_q)\le2e^{2\vartheta}\lvert\tilde x\rvert
\lvert\tilde y\rvert,
\]
every link lying in at most two of these sets. In the same way $A_p=\partial
_pA=D^2c(X)[x_p,\cdot\,]$ equals $w\check A_p$ and $A_q=w^{-1}\check A_q$,
where $\check A_p$ and $\check A_q$ have rows of rank at most $\dim G$, so
their Hilbert--Schmidt norms satisfy
\[
\lVert\check A_p\rVert_2\lVert\check A_q\rVert_2\le2\dim G\,c_3^2e^{2
\vartheta}\bar p^2\lvert u\rvert\lvert u'\rvert,
\]
and conjugating them by $w$ multiplies these norms by at most $e^\vartheta$.
The second derivative $x_{pq}=-YD^2c(X)[x_p,x_q]$ has $\lVert x_{pq}\rVert_1
\le c_3x_1\lvert u\rvert\lvert u'\rvert$ with $x_1=2(2+10^{-4})h_1e^{2
\vartheta}\bar p^2$, and $A_{pq}=D^3c(X)[x_p,x_q,\cdot\,]+D^2c(X)[x_{pq},
\cdot\,]$ has trace norm $\bar a\le2\dim G\,c_3^2(e^{2\vartheta}\bar p^2+x_1)
\lvert u\rvert\lvert u'\rvert$, the weights cancelling in both.

The four parts of $\bar H$ are bounded as follows. First, $\partial_p
\partial_q\lambda Q=\lambda(\langle\tilde x,(D^2Q)^w\tilde y\rangle+DQ[x_{pq}
])$, at most $\lambda(48e^\vartheta\bar p^2+12c_3\kappa'x_1)\lvert u\rvert
\lvert u'\rvert$. Second, the Hessian of $\sum_e\log j(X_e)$ in $X$ is block
diagonal and commutes with $w$, so its part is at most $c_3(\bar p^2+c_3x_1)
\lvert u\rvert\lvert u'\rvert$. Third, for $\mathcal G_1=AA^*$,
\[
\begin{split}
\partial_p\partial_q\log\det\mathcal G_1={}&\Tr(\mathcal G_1^{-1}\partial_p
\partial_q\mathcal G_1)\\
&-\Tr(\mathcal G_1^{-1}\partial_p\mathcal G_1\,\mathcal G_1^{-1}\partial_q
\mathcal G_1),
\end{split}
\]
with $\partial_p\mathcal G_1=A_pA^*+AA_p^*$ and $\partial_p\partial_q\mathcal
G_1=A_{pq}A^*+A_pA_q^*+A_qA_p^*+AA_{pq}^*$. Each term is the trace of a
product in which $w$ and $w^{-1}$ occur once each, next to $\check A_p$ and
$\check A_q$, or not at all, next to $A_{pq}$. A cyclic permutation writes it
as $\Tr(wFw^{-1}F')$, or $\Tr(w^{-1}Fw\,F')$, and $\lvert\Tr(wFw^{-1}F')\rvert
\le\lVert wFw^{-1}\rVert_2\lVert F'\rVert_2$ or $\lVert wFw^{-1}\rVert\lVert
F'\rVert_1$. With $a=\lVert A\rVert_{(\vartheta)}\le b+\lVert A-B\rVert_{(
\vartheta)}$ this gives
\[
\begin{split}
\tfrac12\lvert\partial_p\partial_q\log\det\mathcal G_1\rvert\le{}&g_1a\bar a
\\
&+(g_1+2g_1^2a^2)e^{2\vartheta}\lVert\check A_p\rVert_2\lVert\check A_q\rVert
_2.
\end{split}
\]
Fourth, $\partial_p\bar P=-YA_p\bar P$ and $\partial_p\partial_q\bar P=-YA_{pq}
\bar P+YA_qYA_p\bar P+YA_pYA_q\bar P$, and the same counting for $\mathcal G
_2=\bar P^*\bar P$ gives
\[
\begin{split}
\tfrac12\lvert\partial_p\partial_q\log\det\mathcal G_2\rvert\le{}&g_2\bar p^2
y\bar a+(3g_2\bar p^2y^2\\
&+2g_2^2\bar p^4y^2)e^{2\vartheta}\lVert\check A_p\rVert_2\lVert\check A_q
\rVert_2.
\end{split}
\]
So
\[
\lVert\operatorname{Hess}\bar H\rVert_{(\vartheta)}\le K=\lambda k_1+\dim
G\,c_3^2k_0,
\]
where $k_1=48e^\vartheta\bar p^2+12c_3\kappa'x_1$ and $k_0$
collects the other three parts, divided by $\dim G\,c_3^2\lvert u\rvert
\lvert u'\rvert$, which is possible as $c_3\ge1$. At $\vartheta=\vartheta'=
0.197$, with $\vartheta''=0.6$, these give $b\le0.862$, $g_0,h_0,g_1\le
17.37$, $y\le14.96$, $\bar s,\bar p\le5.80$, $g_2\le7.41$, $k_1\le1966$ and
$k_0\le4.16\cdot10^9$; and since $\lambda\ge60c_6=4.086\cdot10^7\dim G\,c_3
^2$ by Proposition~\ref{prop:explicitconstants}, $K\le2068\lambda$.

\emph{Decay.} In the proof of Theorem~\ref{thm:chartdecay}, replace the
bound on $e^{\alpha\varphi}\operatorname{Hess}H_ne^{-\alpha\varphi}-
\operatorname{Hess}H_n$ by the following. Since $D\tau$ and $\Delta_n$ are
block diagonal and symmetric and commute with $w=e^{\alpha\varphi}$,
Lemma~\ref{lem:weightednorms}(ii) with $\vartheta=\alpha$ gives
\[
\bigl\lVert\operatorname{Re}(\operatorname{Hess}H_n)^w-\operatorname{Hess}H
_n\bigr\rVert\le2\frac{\alpha^2}{\vartheta'^2}K\le\frac\lambda{120}=\frac m2
\]
for $\alpha\le\vartheta'(240\cdot2068)^{-1/2}$, which holds for $\alpha\le
2.5\cdot10^{-4}$. Then $\operatorname{Re}\langle u,\mathcal A_wu\rangle\ge
\frac m2\lVert u\rVert^2$ as before, and (ii) follows. For (iii), $\nabla'F
=\bar P^*g$ with $g$ supported on $X_1$ and $\lvert g_a\rvert\le2$, so with
$\varphi=d(\cdot,X_2)$,
\[
\lvert e^{-\alpha\varphi}\nabla'F\rvert=\lvert(\bar P^*)^{w^{-1}}e^{-\alpha
\varphi}g\rvert\le2\bar p_\alpha\lvert X_1\rvert^{1/2}e^{-\alpha d(X_1,X_2)},
\]
where $\bar p_\alpha=\lVert\bar P\rVert_{(\alpha)}\le4.8$ at $\alpha=2.5\cdot
10^{-4}$, and $\lvert e^{\alpha\varphi}\nabla'G\rvert\le2\bar p_\alpha\lvert
X_2\rvert^{1/2}$. Insert these in (ii): $c_9=480\bar p_\alpha^2\le1.2\cdot
10^4$.
\end{proof}

The chart misses only points of the fibre at which some plaquette near $W$
is not small, and under the Wilson measure such points carry little mass on
most fibres.

\begin{theorem}\label{thm:offchart}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Assume the hypotheses of Theorem~\ref{thm:chartdecay} and $s\ge1.24
\cdot10^5\kappa$. Every $U'\in F$ with $\delta(U'_p,I)\le\kappa$ for every
plaquette $p$ with a vertex in a block of $W^+$ lies in $\Phi(\Omega_r)$.
Hence the constrained law gives the complement of $\Phi(\Omega_r)$ at most
the mass of the points of $F$ at which such a plaquette exceeds $\kappa$.
\item Let $G=\SU(2)$, let the side $2L$ be a power of two, let $\mu$ be the
Wilson measure in the tree gauge at $\beta_W\ge1$, so that $\lambda=\beta
_W/4$, and let $E$ be the set of fields with $\delta(U_p,I)\le\kappa$ for
every plaquette with a vertex in a block of $W^+$. For $\mu$-almost every
$U$ let $\mu_U$ be the constrained law on the fibre $F(U)$ through $U$.
Then
\[
\E_\mu\bigl[\mu_U(E^c)\bigr]=\mu(E^c)\le10^4\lvert W\rvert\,q_\kappa(\beta
_W),
\]
with $q_\kappa$ as in Theorem~\ref{thm:defects}. If $\kappa$, $s$ and
$\lambda$ satisfy the hypotheses of \textup{(i)} and $0<\varepsilon<1$,
the fields $U\in E$ with $\mu_U(F(U)\setminus\Phi_U(\Omega_r))\le
\varepsilon$, where $\Phi_U$ is the chart at $U$, have probability at least
$1-(1+\varepsilon^{-1})10^4\lvert W\rvert q_\kappa(\beta_W)$.
\item At every such $U$, for $X_1,X_2\subset A_W$ and $\tilde F,\tilde G$
as in Theorem~\ref{thm:chartdecay}\textup{(iii)},
\[
\lvert\Cov_{\mu_U}(\tilde F,\tilde G)\rvert\le\Bigl(\frac{4c_9}{\beta_W}
e^{-\alpha_Gd(X_1,X_2)}+30\varepsilon\Bigr)\lvert X_1\rvert\,\lvert X_2
\rvert .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The fields $U$ and $U'$ satisfy the hypothesis of
Lemma~\ref{lem:smallframes} and agree off $A_W$, in particular on the tree
links. An active link $e$ with base in a block $B(y)$, $y\in W$, either lies
inside $B(y)$ or leaves it in a direction $\mu$. In the first case part (i)
of the lemma, at $U$ and at $U'$, gives $\delta(U_e,U'_e)\le6\kappa$. In the
second, let $v$ and $v'$ be the path links of $V_{y,\mu}$ at $U$ and at
$U'$. Part (iv), at both fields, writes the common cut-off average as $v
e^M=v'e^{M'}$ with $\lVert M\rVert,\lVert M'\rVert\le8\pi\kappa$, so by
bi-invariance and Lemma~\ref{lem:logbound}
\[
\delta(v,v')=\delta\bigl(e^Me^{-M'},I\bigr)\le\lVert M\rVert+\lVert M'
\rVert\le16\pi\kappa<50.3\kappa,
\]
and part (i) gives $\delta(U_e,U'_e)\le\delta(U_e,v)+\delta(v,v')+\delta(
v',U'_e)\le92.3\kappa$. Let $X_e=\log(U_e^{-1}U'_e)$. By
Lemma~\ref{lem:logbound}, $\lVert X_e\rVert\le\frac\pi3\,92.3\kappa<96.7
\kappa\le s/1280$ for every $e\in A_W$. Theorem~\ref{thm:fibrechart}(i)
with $s/32$ in place of $s$, whose chart is the restriction of $\Phi$ by
the uniqueness of the fixed point in its proof, puts $U'=Ue^X$ in $\Phi(K
_{s/32})$, and $K_{s/32}\subset\Omega_r$ by
Theorem~\ref{thm:chartdecay}(i).

(ii) The tree links span every block, so for every field there is exactly
one gauge transformation, equal to $I$ at the corner of every block, that
makes the tree links equal to $I$. Given the tree links, it multiplies each
active link on both sides by elements that do not depend on that link,
which preserves Haar measure, and $S$ is gauge invariant; so in the tree
gauge the active links have density proportional to $e^{-\beta_WS}$ with
respect to product Haar measure. Since $\beta_WS=\frac{\beta_W}4\sum_p
\delta(U_p,I)^2$, conditionally on the links off $A_W$ the links of $A_W$
have density proportional to $e^{-\lambda Q}$, and conditioning further on
the averages gives the constrained law. So $\mu_U$ is a version of the
conditional law of $\mu$ given the links off $A_W$ and the averages, and
the identity is the tower property of conditional expectation. If $U\notin
E$, some plaquette with a vertex in a block $B(y')$, $y'\in W^+$, is bad for
$\rho=\kappa$. Its corner $z$ differs from that vertex by an element of
$\{0,1\}^4$, so $z$ lies in a block at $\ell^\infty$ distance at most two
from $W$, and the plaquette lies in the unit cube $\mathcal C_z$. There are
at most $5^4\lvert W\rvert$ such blocks, with $16$ sites each, and $E$ is
gauge invariant, so Theorem~\ref{thm:defects} with $\lvert A\rvert=1$ gives
$\mu(E^c)\le10^4\lvert W\rvert q_\kappa(\beta_W)$. For $U\in E$, part (i)
gives $\mu_U(F(U)\setminus\Phi_U(\Omega_r))\le\mu_U(E^c)$, so the
exceptional fields lie in $E^c\cup\{\mu_U(E^c)>\varepsilon\}$, which by
Markov's inequality has probability at most $\mu(E^c)(1+\varepsilon^{-1})$.

(iii) Let $A=\Phi_U(\Omega_r)$, $m=\mu_U$, $m_A=m(\,\cdot\mid A)$ and
$\epsilon'=m(A^c)\le\varepsilon$. By Theorem~\ref{thm:chartdecay}(iii) with
$\lambda=\beta_W/4$, $\lvert\Cov_{m_A}(\tilde F,\tilde G)\rvert\le\frac{4c
_9}{\beta_W}\lvert X_1\rvert\lvert X_2\rvert e^{-\alpha_Gd(X_1,X_2)}$. The
group $\SU(2)$ has diameter $\sqrt2\pi$, and $\tilde F$ has gradient at most
$1$ in each link, so after subtracting a constant, which changes no
covariance, $\lVert\tilde F\rVert_\infty\le\frac{\sqrt2\pi}2\lvert X_1
\rvert\le2.23\lvert X_1\rvert$, and likewise for $\tilde G$. Writing
$m=(1-\epsilon')m_A+\epsilon'm_{A^c}$ gives $\lvert m(fg)-m_A(fg)\rvert\le
2\epsilon'\lVert f\rVert_\infty\lVert g\rVert_\infty$ and $\lvert m(f)-m_A(f)
\rvert\le2\epsilon'\lVert f\rVert_\infty$ for bounded $f,g$, so
\[
\lvert\Cov_m(f,g)-\Cov_{m_A}(f,g)\rvert\le6\epsilon'\lVert f\rVert_\infty
\lVert g\rVert_\infty,
\]
and $6\cdot2.23^2<30$.
\end{proof}

So on a fixed set of blocks the constrained law of the $\SU(2)$ Wilson
measure decorrelates, coarea factor and curvature of the fibre included, on
every fibre outside a set of fibres whose probability tends to zero as
$\beta_W\to\infty$. The bound grows linearly in $\lvert W\rvert$, which is
harmless for the fixed cubes of the cube condition, but the thresholds are
far from the one-loop range: with the constants of
Proposition~\ref{prop:explicitconstants} the hypotheses force $\kappa+s\le
6.0\cdot10^{-13}$ and $s\ge1.24\cdot10^5\kappa$, so $\kappa<4.9\cdot
10^{-18}$, and $q_\kappa(\beta_W)<1$ needs $\beta_W\kappa^2>96(\log\beta_W+
C_0)$, so $\beta_W$ exceeds $3.8\cdot10^{38}$ (Fig.~\ref{fig:offchart}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_offchart.png}
\caption{Theorem~\ref{thm:offchart}. (a)~A fibre $F$ of the cut-off
average, drawn as a surface: the product chart $\Phi(\Omega_r)$ around the
background $U$ (green) contains every point of $F$ whose plaquettes near $W$
are at most $\kappa$ (inside the blue curve), and the rest of $F$ meets
only points with a large plaquette (red). (b)~The least $\beta_W$ at which
the bound $10^4\lvert W\rvert q_\kappa(\beta_W)$ is at most $\frac12$, for
the $81$ blocks of a cube of side three; it grows like $\kappa^{-2}\log(1/
\kappa)$, and at the largest $\kappa$ the hypotheses allow it is about
$4.0\cdot10^{38}$.}
\label{fig:offchart}
\end{figure*}

The mass off the chart can also be bounded on a single fibre, by a Peierls
argument inside the fibre. Two properties of the cut-off average make this
possible: along a fixed set of links it is a submersion with a constant that
does not depend on the field, and its law under Haar measure on those links
has a bounded density.

Fix $y\in W$ and a direction $\mu$. Write the offsets of the sites of $B(y)$
in the three directions other than $\mu$ as $a\in\{0,1\}^3$, and let $x_a$
and $x'_a$ be the sites of offset $a$ with $o_\mu=0$ and $o_\mu=1$. Let
$\ell_a=(x'_a,\mu)$, which joins $B(y)$ to $B(y+e_\mu)$, and let $u_a=(x_a,
\mu)$ and $w_a=(x'_a+e_\mu,\mu)$, which lie inside $B(y)$ and $B(y+e_\mu)$.
The links $u_0$ and $w_0$ are tree links and $\ell_0=d_k$ is the path link,
so in the tree gauge
\[
P_{2y}=\ell_0,\qquad P_{x_a}=u_a\ell_a,\qquad P_{x'_a}=\ell_aw_a,
\]
and $v_x=P_{2y}^{-1}P_x$ equals $I$ at the two sites of offset $0$. The path
of $V^\sharp_{y',\nu}$ from a site $x$ consists of the link $(x,\nu)$ and
the next link $(x+e_\nu,\nu)$, so $\ell_a$, whose base has $o_\mu=1$, enters
only the paths from $x_a$ and $x'_a$ of the pair $(y,\mu)$. We call $\ell_0,
\dots,\ell_7$ the \emph{private links} of $(y,\mu)$. The $32$ links with
$o_\mu=1$ of $B(y)$ are the private links of the four pairs $(y,\mu)$; the
other $17$ active links of $B(y)$ lie inside it.

Let
\[
\alpha=2\arcsin\frac1{2\sqrt2}=0.7227\ldots,\qquad\Lambda=\frac\alpha
{\sin\alpha}=1.0926\ldots,
\]
so that $1-\frac78\Lambda>0.0439$. Two
facts about $\operatorname{ad}X$ for $X\in\g$, which is skew-adjoint for
the Hilbert--Schmidt product, will be used throughout. If the eigenvalues
$i\psi$ of $\operatorname{ad}X$ satisfy $|\psi|<2\alpha$, then
\begin{gather*}
\log\bigl(e^{tZ}e^X\bigr)=X+tL_XZ+O(t^2),\\
L_X=\frac{\operatorname{ad}X}{e^{\operatorname{ad}X}-1},\qquad\lVert L_X
\rVert\le\Lambda,
\end{gather*}
since the eigenvalues of $L_X$ have modulus $\frac{|\psi|/2}{\sin(|\psi|/2
)}$, which increases with $|\psi|$. For every $Y\in\g$,
\begin{gather*}
\frac d{dt}e^{Y+tZ}\Big|_{t=0}e^{-Y}=E_YZ,\\
E_Y=\frac{e^{\operatorname{ad}Y}-1}{\operatorname{ad}Y},\qquad\lVert E_Y
\rVert\le1,
\end{gather*}
because $|e^{i\psi}-1|\le|\psi|$; in particular $d(e^A,e^B)\le\lVert A-B
\rVert$ for the Riemannian distance $d$ of the bi-invariant metric, along
the curve $e^{A+t(B-A)}$. If $\delta(v,I)<1$ and $e^{i\theta_j}$, $|\theta
_j|\le\pi$, are the eigenvalues of $v$, then $\sum_j4\sin^2(\theta_j/2)<1$;
each $|\theta_j|$ is less than $\frac\pi3$, where $\sin^2(t/2)$ is convex,
so $|\theta_j|+|\theta_k|<2\alpha$ for all $j,k$, and $X=\log v$ satisfies
the hypothesis on $\operatorname{ad}X$.

\begin{lemma}\label{lem:privatesubmersion}
Let $\sigma_0=(1-\frac78\Lambda)/\sqrt2>0.031$. At every field at which
$V^\sharp_{y,\mu}$ is differentiable, its derivative $J:\g^8\to\g$ with
respect to its eight private links, right trivialised, satisfies $JJ^*\ge
\sigma_0^2$. The fields at which it is not differentiable form a null set
for Haar measure.
\end{lemma}

\begin{proof}
Write $m=\max_x\delta(v_x,I)$ and $\chi=\phi(m/\rho_G)$, so that $V^\sharp=
P_{2y}e^{\chi N}$ with $N=\frac1{16}\sum_x\log v_x$. Where $m>\rho_G$, the
cut-off vanishes near the field, $V^\sharp=\ell_0$, and the derivative along
$\ell_0$ is the identity. Suppose $m<\rho_G$, and that the maximum is attained
at one path $x_*$, after identifying identical path functions, and
$m\ne\rho_G/2$. Copies that coincide because $u_a,w_a$ are tree links
are counted together. Other ties lie in finitely many proper
real-analytic subsets, a null set. The variation below fixes both copies
of an identical pair, since then $u_b=w_b=I$ and $A-1=0$. Then every
$\delta(v_x,I)$ is less than $1$, the logarithms are defined, $\chi$ is
differentiable, and every variation that fixes $v_{x_*}$ to first order
fixes $\chi$ to first order. The site $x_*$ has offset $b\ne0$.

Fix $\zeta\in\g$ and put $\eta=\operatorname{Ad}(\ell_0)\zeta$. Move $\ell_0
\mapsto e^{t\eta}\ell_0$, and, if $x_*=x'_b$, $\ell_b\mapsto e^{t\eta}\ell_b$,
or, if $x_*=x_b$, $\ell_b\mapsto e^{t\xi}\ell_b$ with $\xi=\operatorname{Ad}
(u_b^{-1})\eta$, so that $u_b\ell_b\mapsto e^{t\eta}u_b\ell_b$. In both cases
$P_{2y}$ and $P_{x_*}$ are multiplied on the left by $e^{t\eta}$, so
$v_{x_*}$ and $\chi$ are fixed to first order. The other site $\bar x$ of
offset $b$ has $P_{\bar x}\mapsto e^{t\operatorname{Ad}(u_b^{\pm1})\eta}
P_{\bar x}$, and the paths from the remaining twelve sites with $v_x\ne I$
do not move. With the isometry $A=\operatorname{Ad}(\ell_0^{-1}u_b^{\pm1}
\ell_0)$,
\[
v_{\bar x}\mapsto e^{t(A-1)\zeta}v_{\bar x}+O(t^2),\qquad v_x\mapsto e^{-t
\zeta}v_x+O(t^2)
\]
for the twelve others, so $N$ moves by $t\,\delta N$ with $16\,\delta N=L_{X
_{\bar x}}(A-1)\zeta-\sum_xL_{X_x}\zeta$, twelve terms, and $\lVert\delta N
\rVert\le\frac{14}{16}\Lambda\lVert\zeta\rVert$. Since $\chi$ is fixed,
\[
\frac d{dt}V^\sharp\,(V^\sharp)^{-1}=\eta+\operatorname{Ad}(\ell_0)E_{\chi
N}(\chi\,\delta N)=\operatorname{Ad}(\ell_0)\,T\zeta,
\]
with $\lVert T\zeta-\zeta\rVert\le\frac78\Lambda\lVert\zeta\rVert$, as
$\chi\le1$. The variation is $K\zeta$ for a linear map $K:\g\to\g^8$ with two
nonzero components of norm $\lVert\zeta\rVert$, so $\lVert K\rVert=\sqrt2$
and $JK=\operatorname{Ad}(\ell_0)T$. For a unit vector $e\in\g$,
\[
\lVert J^*e\rVert\ge\frac{\lVert K^*J^*e\rVert}{\sqrt2}=\frac{\lVert T^*
\operatorname{Ad}(\ell_0)^*e\rVert}{\sqrt2}\ge\frac{1-\frac78\Lambda}
{\sqrt2}=\sigma_0,
\]
since the least singular value of $T$ is at least $1-\frac78\Lambda$.
At the other points of differentiability the same bound follows by
continuity: the cut-off has finitely many smooth branch formulas, at such a
point the formulas of the adjacent full-dimensional branches agree with its
differential, and the lower bound on the singular value is preserved under
limits.
\end{proof}

\begin{corollary}\label{cor:coareabound}
Let $C=(V^\sharp_{y,\mu})_{y\in W,\,\mu}$, as a function of the links of
$A_W$, the other links being fixed. Wherever $C$ is differentiable,
\[
\det\bigl(DC\,DC^*\bigr)^{-1/2}\le\sigma_0^{-4|W|\dim G}<33^{4|W|\dim G}.
\]
\end{corollary}

\begin{proof}
The private links of distinct pairs are distinct, and each enters only the
average of its pair, so the columns of $DC$ that belong to private links
form a block diagonal matrix with the blocks of
Lemma~\ref{lem:privatesubmersion}. Hence $DC\,DC^*\ge\bigoplus_kJ_kJ_k^*
\ge\sigma_0^2$.
\end{proof}

The coarea factor of the constrained law is therefore bounded on the whole
fibre by a constant per block, for every value of the cut-off and however
far the links inside the blocks are from $I$. The volume of the fibre is
bounded through the law of the averages. From here on $G=\SU(2)$, which with
the metric $\lVert X\rVert^2=\Tr(X^*X)$ is the round sphere of radius
$\sqrt2$, $\rho_G=1$, and $h$ is normalised Haar measure.

\begin{lemma}\label{lem:averagedensity}
Let $G=\SU(2)$, fix every link other than the private links of $(y,\mu)$,
and let these eight links be independent and Haar distributed. Then the
law of $V^\sharp_{y,\mu}$ has a density with respect to $h$ that is at most
\[
M=1+2\Bigl(1-\frac78\Lambda\Bigr)^{-3}<2.4\cdot10^4
\]
at every point, in the version given by the formula~\eqref{eq:densityformula}
of the proof.
\end{lemma}

\begin{proof}
Let $g=\ell_0$, and let $m_1$ and $m_2$ be the largest values of
$\delta(v_{x_a},I)$ and of $\delta(v_{x'_a},I)$. Up to the null set
$m=1$, split $G^8$ into the three regions
\begin{gather*}
 R_0=\{m>1\},\\
 R_1=\{m_1\ge m_2,\ m_1<1\},\qquad R_2=\{m_2>m_1,\ m_2<1\};
\end{gather*}
ties between the two families, including two path functions that
coincide identically, belong to $R_1$. On $R_0$, $\chi=0$ and
$V^\sharp=g$.

On $R_1$ use the coordinates $(g,h_1,\dots,h_7)$ with $h_a=v_{x_a}=g^{-1}u_a
\ell_a$. For fixed $g$ the map $\ell_a\mapsto h_a$ is a left translation, so
these coordinates carry product Haar measure, and
\[
v_{x'_a}=g^{-1}\ell_aw_a=g^{-1}u_a^{-1}g\,h_aw_a .
\]
Fix $h$ and put $m_h=\max_a\delta(h_a,I)<1$. The set $S_h$ of $g$ with $(g,h)
\in R_1$ is the measurable set where $\delta(v_{x'_a},I)\le m_h$ for every $a$; on it
$m=m_h$, so $\chi=\phi(m_h)$ does not depend on $g$, and $V^\sharp=g\,e^{\chi
N(g)}$ with $N(g)=\frac1{16}\sum_a(\log h_a+\log v_{x'_a})$. The set
$\{\delta(v,I)<1\}$ is the ball of angular radius $\alpha$ about $I$ on the
sphere, which is geodesically convex, and on it $\lVert\log v-\log v'\rVert
\le\Lambda\,d(v,v')$. By bi-invariance $d(g^{-1}u^{-1}g,g'^{-1}u^{-1}g')\le
2d(g,g')$, so for $g,g'\in S_h$
\[
\lVert N(g)-N(g')\rVert\le\frac7{16}\,2\Lambda\,d(g,g')=\frac78\Lambda\,
d(g,g').
\]
If $V^\sharp(g)=V^\sharp(g')=c$, then $g=c\,e^{-\chi N(g)}$ and $g'=c\,
e^{-\chi N(g')}$, so $d(g,g')\le\frac78\Lambda\,d(g,g')$ and $g=g'$: the map
$g\mapsto V^\sharp(g)$ is injective on $S_h$. Its derivative is computed as
in the proof of Lemma~\ref{lem:privatesubmersion}: with $\eta=\operatorname
{Ad}(g)\zeta$ the sites $x'_a$ move by $e^{t(A_a-1)\zeta}$, $A_a=
\operatorname{Ad}(g^{-1}u_a^{-1}g)$, the sites $x_a$ do not move, and the
right trivialised derivative is $\operatorname{Ad}(g)T$ with $\lVert T-1
\rVert\le\frac7{16}\,2\Lambda=\frac78\Lambda$, so its determinant is at
least $(1-\frac78\Lambda)^3$ in modulus. On $R_2$ the coordinates $(g,h'_1,
\dots,h'_7)$ with $h'_a=v_{x'_a}=g^{-1}\ell_aw_a$ and $v_{x_a}=g^{-1}u_ag
\,h'_aw_a^{-1}$ give the same conclusions.

For fixed $h$, the smooth formula with $\chi=\phi(m_h)$ fixed extends to
a neighbourhood of each point of $S_h$, where no logarithm meets $-I$; its
restriction to the measurable set $S_h$ is injective and has the Jacobian
bounds above. The change of variables formula for measurable restrictions
therefore applies, even if part of the boundary of $S_h$ has positive
measure, and likewise on $R_2$. The law of $V^\sharp$ has the density
\begin{multline}\label{eq:densityformula}
\rho(c)=h^{\otimes7}\bigl(\{\ell:(c,\ell)\in R_0\}\bigr)\\
+\sum_{i=1,2}\int\sum_{g\in S^{(i)}_h,\ V^\sharp=c}\frac{dh^{\otimes7}}
{\lvert\det DV^\sharp(g)\rvert},
\end{multline}
the inner sum having at most one term, and $\rho(c)\le1+2(1-\frac78\Lambda
)^{-3}$. Finally $1-\frac78\Lambda=0.04391\ldots$ and $M=23621\ldots$.
\end{proof}

The four averages of a block depend on disjoint sets of private links, and
on the links inside the blocks, which are private to none. So, given the
links inside the blocks of $W$, the averages $V^\sharp_k$ are independent,
and the formula~\eqref{eq:densityformula} for each pair defines, for every
value $c$ of $C$, a measure $\nu_c$ on the fibre $F_c=C^{-1}(c)$: in the
coordinates of the proof of Lemma~\ref{lem:averagedensity}, chosen for each
pair according to its region, it is the product Haar measure of the links
inside the blocks and of the seven coordinates other than $g$, divided by
the product of the determinants $\lvert\det DV^\sharp_k(g)\rvert$. Then
$h=\int\nu_c\,dh(c)$ on $G^{A_W}$, so $\nu_c$ is a version of the
conditional law, and
\begin{equation}\label{eq:fibrevolume}
\nu_c(F_c)\le M^{4|W|}\qquad\text{for every }c.
\end{equation}
Where $C$ is differentiable,
\[
\nu_c=\operatorname{vol}(G)^{-45|W|}\det\bigl(DC\,DC^*\bigr)^{-1/2}\,
d\mathcal H .
\]
Indeed, if $C(z,g)=c$ is solved for $g$ by $g=\psi(z)$, then $DC=\partial_g
C\,(-D\psi,\,1)$, so
\[
\det\bigl(DC\,DC^*\bigr)^{1/2}=\lvert\det\partial_gC\rvert\det\bigl(1+
D\psi^*D\psi\bigr)^{1/2},
\]
and the second factor is the Jacobian of the graph of $\psi$. So
$\nu_c$ is the coarea version on the charts of
Theorems~\ref{thm:fibrechart} and~\ref{thm:chartdecay}, where $C$ is smooth,
and we use it on the whole fibre.

\begin{proposition}\label{prop:calmfibre}
Let $G=\SU(2)$, $\lambda>0$ and $0<K\le10^{-8}$, and let $n_P\le384|W|$ be the
number of plaquettes that contain a link of $A_W$. Suppose the fibre $F$
contains a field $U$ with $\delta(U_p,I)\le\kappa$ for every plaquette $p$
with a vertex in a block of $W^+$, where $\kappa\le K/(4\sqrt{n_P})$. Then
the constrained law $\mu_U$ on $F$ gives the set of fields with a
plaquette $p$ with a vertex in a block of $W^+$ and $\delta(U'_p,I)>K$ mass at
most
\[
\varepsilon_W(K,\lambda)=\Bigl(\frac{2\cdot10^9\,n_P^{3/2}}{K^3}\Bigr)
^{45|W|}e^{-3\lambda K^2/4}.
\]
\end{proposition}

\begin{proof}
Let $c=C(U)$, let $B$ be the set in question, and let $Q_W$ be the sum of
$\delta(U'_p,I)^2$ over the $n_P$ plaquettes that contain a link of $A_W$; on
$F$ it differs from $Q$ by a constant, so $\mu_U=e^{-\lambda Q_W}\nu_c/
\nu_c(e^{-\lambda Q_W})$. A plaquette that contains no link of $A_W$ has
$U'_p=U_p$ for $U'\in F$, so on $B$ the large plaquette is one of the $n_P$
and $Q_W>K^2$. By~\eqref{eq:fibrevolume},
\[
\int_Be^{-\lambda Q_W}\,d\nu_c\le M^{4|W|}e^{-\lambda K^2}.
\]

For the denominator we solve the constraints for the path links. Let
$L'=A_W\setminus\{d_k\}$, $\rho=K/(360\sqrt{n_P})$ and $R=44\rho$, and let
$D$ be the set of $z\in G^{L'}$ with $d(z_e,U_e)\le\rho$ for every $e\in L'$.
The field $U$ satisfies the hypothesis of Lemma~\ref{lem:smallframes}, as
$\kappa\le K/4$, and part (i) of the lemma gives $\delta(U_e,I)\le3\kappa$ for
the links inside the blocks and $\delta(U_e,U_{d_k})\le21\kappa$ for the
private links of $k$, so $\delta(v_x,I)\le24\kappa$ and, by
Lemma~\ref{lem:logbound}, $d(v_x,I)\le8\pi\kappa$ at every site of every
pair. Fix $z\in D$ and a pair $k$, and let $\ell$ range over the ball $B_k$ of
radius $R$ about $U_{d_k}$. Each $v_x$ is $\ell^{-1}$ times a product of at
most two links of $L'$ and fixed links, so at the field with links $z$ and
$\ell$ it lies within $R+2\rho$ of its value at $U$, and within $8\pi\kappa
+46\rho<0.01$ of $I$. Hence the cut-off equals $1$ near this field and
$V^\sharp_k=\ell\,e^{N_k(\ell)}$, with $N_k$ depending on $z$ and $\ell$. Each
$v_x$ is moved by $d(\ell,\ell')$ when $\ell$ is replaced by $\ell'$, so the
map $\Psi(\ell)=c_k\,e^{-N_k(\ell)}$ satisfies $d(\Psi(\ell),\Psi(\ell'))\le
\frac78\Lambda\,d(\ell,\ell')$. At $U$ the path link solves
$U_{d_k}=c_ke^{-N_k}$, and the sites move by at most $R+2\rho$ between $U$
and the field with links $z$ and $\ell$, so
\[
d\bigl(\Psi(\ell),U_{d_k}\bigr)\le\frac78\Lambda\,(R+2\rho)<0.9561\cdot46
\rho<R .
\]
By the contraction principle $\Psi$ has a
unique fixed point $\psi_k(z)\in B_k$. The path link $d_k$ is private to $k$,
so the field $\Gamma(z)$ with links $z$ on $L'$ and $\psi_k(z)$ on $d_k$ lies
in $F$, and $\Gamma$ is injective.

Near $\Gamma(D)$ every cut-off equals $1$, so $C$ is smooth, and $\partial_g
C$ is block diagonal with the blocks $\partial_{d_k}V^\sharp_k$. Moving
$d_k\mapsto e^{t\eta}d_k$ multiplies every $v_x$ of $k$ by $e^{-t\zeta}$,
$\zeta=\operatorname{Ad}(d_k^{-1})\eta$, so the block is $\operatorname{Ad}
(d_k)(1-E_{N_k}\frac1{16}\sum_xL_{X_x})$, with determinant at most $(1+\frac
78\Lambda)^3<1.957^3$ in modulus. By the identity above, $\nu_c$ restricted
to $\Gamma(D)$ is the image of $h^{\otimes L'}$ on $D$ divided by $\lvert\det
\partial_gC\rvert$, so
\begin{gather*}
\nu_c\bigl(\Gamma(D)\bigr)\ge1.957^{-12|W|}h(B_\rho)^{45|W|},\\
h(B_\rho)=\frac{2\theta-\sin2\theta}{2\pi}\ge\frac{\rho^3}{14},
\end{gather*}
with $\theta=\rho/\sqrt2$ the angular radius, as $2\theta-\sin2\theta\ge
\frac43\theta^3(1-\frac{\theta^2}5)$. A plaquette has at most two path links: two path links $(2y+e_\mu,\mu)$
and $(2y'+e_\mu,\mu)$ of one direction are never opposite sides of a
plaquette, since their bases have exactly one odd coordinate, $\mu$, and
opposite sides differ by $e_\rho$, $\rho\ne\mu$; two of different
directions can be adjacent sides. So on $\Gamma(D)$ each plaquette moves
by at most $2R+2\rho=90\rho$ and $\delta(U'_p,I)\le\kappa+90\rho\le K/(2\sqrt{n_P})$.
Hence $Q_W\le K^2/4$ there and
\[
\int_Fe^{-\lambda Q_W}\,d\nu_c\ge e^{-\lambda K^2/4}\,1.957^{-12|W|}
\Bigl(\frac{\rho^3}{14}\Bigr)^{45|W|}.
\]
Dividing,
\[
\mu_U(B)\le\bigl(M^41.957^{12}\bigr)^{|W|}\Bigl(\frac{14\cdot360^3n_P^{3/2}}
{K^3}\Bigr)^{45|W|}e^{-3\lambda K^2/4},
\]
and $(M^41.957^{12})^{1/45}<2.93$, $2.93\cdot14\cdot360^3<2\cdot10^9$. Finally $n_P\le384|W|$, since each plaquette
that contains a link of $A_W$ has the base of that link, a site of a block of
$W$, as a vertex, and each site is a vertex of $24$ plaquettes.
\end{proof}

\begin{corollary}\label{cor:calmfibres}
In addition to the hypotheses of Proposition~\ref{prop:calmfibre}, assume
those of Theorem~\ref{thm:chartdecay} with $K$ in place of $\kappa$, and
$s\ge1.24\cdot10^5K$. Then $\mu_U(F\setminus\Phi_U(\Omega_r))\le
\varepsilon_W(K,\lambda)$, and for $X_1,X_2\subset A_W$ and $\tilde F,\tilde G$
as in Theorem~\ref{thm:chartdecay}\textup{(iii)},
\[
\lvert\Cov_{\mu_U}(\tilde F,\tilde G)\rvert\le\Bigl(\frac{c_9}\lambda e^{-
\alpha_Gd(X_1,X_2)}+30\,\varepsilon_W(K,\lambda)\Bigr)\lvert X_1\rvert\,
\lvert X_2\rvert .
\]
\end{corollary}

\begin{proof}
The field $U$ satisfies the hypothesis of Lemma~\ref{lem:smallframes} with
$K$, so Theorem~\ref{thm:offchart}(i) with $K$ in place of $\kappa$ puts
every point of $F$ outside $\Phi_U(\Omega_r)$ in the set of
Proposition~\ref{prop:calmfibre}. The covariance bound follows as in the
proof of Theorem~\ref{thm:offchart}(iii).
\end{proof}

So the constrained law decorrelates on every fibre through a field whose
plaquettes near $W$ are at most $K/(4\sqrt{n_P})$, with no average over
fibres, once $\lambda K^2$ is a large multiple of $|W|\log(n_P/K)$; with
$K<4.9\cdot10^{-18}$ this needs $\beta_W$ above $1.4\cdot10^{39}|W|$ under the
Wilson measure. The restriction is on the fibre: the links off $A_W$ are
fixed on it, so a fibre whose boundary links carry a large plaquette near
$W$ contains no such field, and neither may a fibre with small boundary
links, and the proposition does not cover these fibres. It is a lower bound
for the fibre measure near one good field against an upper bound for the
whole fibre; it does not compare different fibres.

The hypothesis on $U$ enters the proof twice: through
Lemma~\ref{lem:smallframes}, to place the sixteen sites $v_x$ of every pair
near $I$, and through the bound on $Q_W$ near $U$. Neither needs the links
off $A_W$ or the links inside the blocks to be small, and every fibre
contains a field at which the sites are exactly $I$.

\begin{lemma}\label{lem:alignedfield}
For every value $c$ of $C$ and every choice of the links off $A_W$, the
fibre $F_c$ contains a field at which $v_x=I$ for every site $x$ of every
pair $(y,\mu)$, $y\in W$.
\end{lemma}

\begin{proof}
Fix $\mu$. The links of $A_W$ in the direction $\mu$ are, for each $y\in
W$, the links $u_a$ and $\ell_a$ of the pair $(y,\mu)$, and the links $w_a$
of that pair are the links $u_a$ of the pair $(y+e_\mu,\mu)$ when $y+e_\mu
\in W$, and fixed links otherwise. Whether $u_a$ is a tree link depends only
on the offset, so $u_a$ and $w_a$ are both tree links or neither. For a pair
with path link $g$ and given links $w_a$ put $\ell_0=g$ and, for $a\ne0$,
\[
\ell_a=g,\quad\text{or}\quad\ell_a=g\,w_a^{-1},\ u_a=g\,w_a\,g^{-1},
\]
the first when $u_a$ is a tree link and the second otherwise. Then $v_{x_a}
=g^{-1}u_a\ell_a=I$ and $v_{x'_a}=g^{-1}\ell_aw_a=I$, as $u_a=w_a=I$ in the
first case. The blocks of $W$ along a line in the direction $\mu$ form runs
$y_1,\dots,y_n$ of consecutive blocks. If $y_n+e_\mu\notin W$, choose the
links of the pairs $(y_n,\mu),\dots,(y_1,\mu)$ in this order, with $g=c_{y_j,
\mu}$, the links $w_a$ of $(y_j,\mu)$ being the fixed links for $j=n$ and the
links $u_a$ just chosen for $(y_{j+1},\mu)$ otherwise. If the run closes up
around the torus, put $u_a=I$ and $\ell_a=g$ for every pair of the run. At
the resulting field every $v_x$ equals $I$, so the cut-off equals $1$, $N=0$
and $V^\sharp_{y,\mu}=\ell_0=c_{y,\mu}$. The directions do not interact,
since the pairs $(y,\mu)$ use only links in the direction $\mu$.
\end{proof}

Call a field $U\in F$ \emph{regular} if $\delta(v_x,I)\le\frac14$ at every site
$x$ of every pair, and let $q(F)$ be the infimum of $Q_W$ over the regular
fields of $F$, finite by Lemma~\ref{lem:alignedfield}. Write $\mu_F=e^{-\lambda
Q_W}\nu_c/\nu_c(e^{-\lambda Q_W})$ for the constrained law on $F=F_c$.

\begin{proposition}\label{prop:everyfibre}
Let $G=\SU(2)$, $\lambda>0$ and $0<t\le1$. For every fibre $F$, whatever the
links off $A_W$, and every regular $U\in F$,
\begin{gather*}
\mu_F\bigl(\{U'\in F:Q_W(U')>Q_W(U)+t\}\bigr)\le\varepsilon'_W(t,
\lambda),\\
\varepsilon'_W(t,\lambda)=\Bigl(\frac{3.5\cdot10^{11}\,n_P^3}{t^3}\Bigr)
^{45|W|}e^{-3\lambda t/4}.
\end{gather*}
In particular $\mu_F(\{Q_W>q(F)+t\})\le\varepsilon'_W(t,\lambda)$ on every
fibre.
\end{proposition}

\begin{proof}
The numerator is bounded by~\eqref{eq:fibrevolume} as in the proof of
Proposition~\ref{prop:calmfibre}, by $M^{4|W|}e^{-\lambda(Q_W(U)+t)}$. For
the denominator take $\rho=t/(2040\,n_P)\le10^{-3}$, $R=44\rho$, and $D$ and
$B_k$ as in that proof. At the field with links $z\in D$ on $L'$ and $\ell\in
B_k$ on $d_k$, each $v_x$ of the pair $k$ lies within $R+2\rho=46\rho<0.043$
of its value at $U$, and $\delta\le d$, so $\delta(v_x,I)<\frac14+0.043<
\frac12$. Hence the cut-off equals $1$ near this field, the logarithms are
$\Lambda$-Lipschitz along the moves, and the contraction argument of that
proof gives the injective map $\Gamma:D\to F$, near whose image $C$ is smooth
with $\lvert\det\partial_gC\rvert\le1.957^{3\cdot4|W|}$. So
\[
\nu_c\bigl(\Gamma(D)\bigr)\ge1.957^{-12|W|}\Bigl(\frac{\rho^3}{14}\Bigr)
^{45|W|}.
\]
On $\Gamma(D)$ each of the $n_P$ plaquettes moves by at most $90\rho$, as in that proof, and
$\delta(U_p,I)\le2\sqrt2$, so
\begin{multline*}
\delta(U'_p,I)^2\le\delta(U_p,I)^2+180\cdot2\sqrt2\,\rho+90^2\rho^2\\
<\delta(U_p,I)^2+510\rho,
\end{multline*}
and $Q_W\le Q_W(U)+510n_P\rho=Q_W(U)+\frac t4$ there. Dividing as before,
\begin{multline*}
\mu_F(\{Q_W>Q_W(U)+t\})\\
\le\bigl(M^41.957^{12}\bigr)^{|W|}\Bigl(\frac{14\cdot2040^3n_P^3}{t^3}
\Bigr)^{45|W|}e^{-3\lambda t/4},
\end{multline*}
and $2.93\cdot14\cdot2040^3<3.5\cdot10^{11}$. For the last statement apply
this to regular fields with $Q_W(U)$ decreasing to $q(F)$ and use the
continuity of $\varepsilon'_W$ in $t$.
\end{proof}

\begin{corollary}\label{cor:everyfibre}
Let $G=\SU(2)$, $\lambda>0$ and $0<K\le1$. Suppose the fibre $F$ contains a
regular field $U$ with $\delta(U_p,I)\le K/(4\sqrt{n_P})$ on every plaquette
$p$ that contains a link of $A_W$, whatever the plaquettes made of fixed
links. Then $\mu_F$ gives the fields with such a plaquette above $K$ mass at
most $\varepsilon'_W(\frac{15}{16}K^2,\lambda)$.
\end{corollary}

\begin{proof}
At $U$, $Q_W\le K^2/16$, and a field with one of these plaquettes above $K$
has $Q_W>K^2\ge Q_W(U)+\frac{15}{16}K^2$. Apply
Proposition~\ref{prop:everyfibre} with $t=\frac{15}{16}K^2\le1$.
\end{proof}

The field of Proposition~\ref{prop:calmfibre} is regular, since its sites lie
within $24\kappa$ of $I$, so Corollary~\ref{cor:everyfibre} contains that
proposition up to the constants and drops its hypothesis on the plaquettes
made of fixed links and on the links inside the blocks. It reaches every
fibre whose boundary links carry large plaquettes, provided the sites of the
averages can be made small there together with the plaquettes that move.
Proposition~\ref{prop:everyfibre} holds on every fibre with no hypothesis at
all, but its reference value $q(F)$ need not be small. Where it is of order
one, as it can be when the averages are far from what the boundary links
suggest, the constrained law sits within $t$ of $q(F)$ but away from the
charts of Theorem~\ref{thm:chartdecay}, which are built at fields
with all plaquettes near $W$ small. The proposition also does not compare
regular with irregular fields, at which some site is far from $I$.

Different fibres with the same links off $A_W$ are compared through the
law of the averages. Call the links off $A_W$ the \emph{exterior} $E$, write
$h$ for product Haar measure on $G^{A_W}$, and let
\[
\pi_E=\frac{e^{-\lambda Q_W}h}{h(e^{-\lambda Q_W})}
\]
on $G^{A_W}$. Under the $\SU(2)$ Wilson measure in the tree gauge, $\pi_E$
with $\lambda=\beta_W/4$ is the conditional law of the links of $A_W$ given
the exterior. Since $h=\int\nu_c\,dh(c)$,
\[
\pi_E=\int\mu_{F_c}\,\frac{\nu_c(e^{-\lambda Q_W})}{h(e^{-\lambda Q_W})}
\,dh(c),
\]
so $\mu_{F_c}$ is the conditional law of $\pi_E$ given $C=c$, and the law
of the fibre through a field drawn from $\pi_E$ is the law of $C$ under
$\pi_E$. Let $Q_*(E)$ be the least value of $Q_W$ on $G^{A_W}$, which is
attained since $G^{A_W}$ is compact.

\begin{proposition}\label{prop:fibrecompare}
Let $G=\SU(2)$, $\lambda>0$ and $0<t\le1$. For every exterior $E$,
\begin{gather*}
\pi_E\bigl(\{Q_W>Q_*(E)+t\}\bigr)\le\varepsilon''_W(t,\lambda),\\
\varepsilon''_W(t,\lambda)=\Bigl(\frac{1.05\cdot10^7\,n_P^3}{t^3}\Bigr)
^{49|W|}e^{-3\lambda t/4}.
\end{gather*}
In particular the law of the averages under $\pi_E$ gives the fibres $F$
with $\inf_FQ_W>Q_*(E)+t$ mass at most $\varepsilon''_W(t,\lambda)$.
\end{proposition}

\begin{proof}
Since $h$ is a probability measure,
\[
\int_{\{Q_W>Q_*+t\}}e^{-\lambda Q_W}\,dh\le e^{-\lambda(Q_*+t)}.
\]
For the normalisation let $U_*$ be a field with
$Q_W(U_*)=Q_*$, let $\rho=t/(90.6\,n_P)$, and let $D$ be the set of fields
with $d(U_e,U_{*,e})\le\rho$ for each of the $49|W|$ links of $A_W$, the
$45|W|$ links of $L'$ and the $4|W|$ path links. Then $h(D)=h(B_\rho)
^{49|W|}\ge(\rho^3/14)^{49|W|}$. Each plaquette contains at most four links
of $A_W$, so on $D$ it moves by at most $4\rho$, and as $\delta\le d$ and
$\delta(U_p,I)\le2\sqrt2$,
\begin{multline*}
\delta(U_p,I)^2\le\delta(U_{*,p},I)^2+16\sqrt2\,\rho+16\rho^2\\
<\delta(U_{*,p},I)^2+22.63\rho,
\end{multline*}
because each link of $A_W$ lies in six plaquettes, so $n_P\ge74$ and $\rho<
1.5\cdot10^{-4}$. Hence $Q_W\le Q_*+22.63\,n_P\rho<Q_*+\frac t4$ on $D$, and
\[
\pi_E\bigl(\{Q_W>Q_*+t\}\bigr)\le\Bigl(\frac{14\cdot90.6^3n_P^3}{t^3}\Bigr)
^{49|W|}e^{-3\lambda t/4},
\]
with $14\cdot90.6^3<1.05\cdot10^7$. A field $U$ with $Q_W(U)\le Q_*+t$ lies
in its own fibre, so $\inf_{F(U)}Q_W\le Q_*+t$, which gives the last
statement.
\end{proof}

Call a field that agrees with $E$ off $A_W$ a \emph{completion} of $E$.

\begin{corollary}\label{cor:calmexterior}
Let $G=\SU(2)$, $\lambda>0$, $0<K\le10^{-8}$ and $\kappa=K/(4\sqrt{n_P})$.
Suppose the exterior $E$ has a completion $U^0$ with $\delta(U^0_p,I)\le
\kappa/(2\sqrt{n_P})$ for every plaquette $p$ with a vertex in a block of
$W^+$. Let $\mathcal E$ be the set of completions $U$ with $\delta(U_p,I)\le
\kappa$ for every such plaquette. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\pi_E(\mathcal E^c)\le\varepsilon''_W(\kappa^2/2,\lambda)$;
\item every $U\in\mathcal E$ is regular and its fibre has $q(F(U))<
\kappa^2$, so the law of the averages under $\pi_E$ gives the fibres with
$q(F)\ge\kappa^2$, among them every fibre where $q(F)$ is of order one, mass
at most $\varepsilon''_W(\kappa^2/2,\lambda)$;
\item if $\lambda$, $s$ and $K$ satisfy the hypotheses of
Corollary~\ref{cor:calmfibres}, then for every $U\in\mathcal E$ the
constrained law on $F(U)$ gives the complement of the chart $\Phi_U(
\Omega_r)$ at $U$ mass at most $\varepsilon_W(K,\lambda)$, and its
covariances obey the bound of that corollary.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) $Q_*(E)\le Q_W(U^0)\le n_P\kappa^2/(4n_P)=\kappa^2/4$. If $Q_W(U)\le
Q_*+\kappa^2/2$, then $Q_W(U)\le\frac34\kappa^2$, so every plaquette that
contains a link of $A_W$ has $\delta(U_p,I)<\kappa$, and a plaquette with a
vertex in a block of $W^+$ that contains no link of $A_W$ has the value it
has at $U^0$, at most $\kappa/(2\sqrt{n_P})$. So $\mathcal E^c\subset\{Q_W>
Q_*+\kappa^2/2\}$, and Proposition~\ref{prop:fibrecompare} with $t=
\kappa^2/2\le1$ applies. (ii) A field $U\in\mathcal E$ satisfies the
hypothesis of Lemma~\ref{lem:smallframes}, which places every site of every
pair within $24\kappa<\frac14$ of $I$, as in the proof of
Proposition~\ref{prop:calmfibre}; so $U$ is regular and $q(F(U))\le Q_W(U)
<\kappa^2$. Hence a fibre with $q(F)\ge\kappa^2$ contains no field of
$\mathcal E$, and the law of the averages gives these fibres at most the mass
$\pi_E(\mathcal E^c)$. (iii) The fibre $F(U)$ contains the field $U$, whose
plaquettes with a vertex in a block of $W^+$ are at most $\kappa=K/(4\sqrt
{n_P})$, which is the hypothesis of Proposition~\ref{prop:calmfibre};
Corollary~\ref{cor:calmfibres} applies at $U$.
\end{proof}

So on every exterior whose plaquettes near $W$ can all be made small by the
links of $A_W$, the fibres where $q(F)$ is of order one, and more generally
the fibres that contain no field with small plaquettes near $W$, carry total
mass at most $\varepsilon''_W(\kappa^2/2,\lambda)$ in the law of the
averages, and every other fibre has the chart decay of
Corollary~\ref{cor:calmfibres}. This is a bound for every such exterior,
not a mean over exteriors as in Theorem~\ref{thm:offchart}(ii). If
$\lambda\kappa^2\ge196|W|\ln(8.4\cdot10^7n_P^3/\kappa^6)$, then
$\varepsilon''_W(\kappa^2/2,\lambda)\le e^{-\lambda\kappa^2/8}$; with
$n_P\le384|W|$ and $K=4.8\cdot10^{-18}$ this holds under the Wilson measure
for $\beta_W\ge6.4\cdot10^{43}|W|^2(1+\ln|W|)$. The fibres where $q(F)$ is of
order one remain possible in two places: on an exterior with no completion
whose plaquettes near $W$ are small, and as values of $c$ of small mass on
an exterior with one.

\begin{remark}\label{rem:chartdecayopen}
Theorem~\ref{thm:chartdecay} is the decay that
Remark~\ref{rem:fibrechartopen}(b) asks for, on the chart $\Phi(\Omega_r)$
with $r=s/32$, which contains $\Phi(K_{s/32})$ and so every $Ue^X\in F$
with $\lVert X\rVert_\infty\le s/1280$. Its constants are explicit by
Propositions~\ref{prop:explicitconstants} and~\ref{prop:explicitdecay}:
the rate $\alpha_G=2.5\cdot10^{-4}$ is the same for every group and lies far
below the decay seen in the computation described at the end of this remark.
What remains open for the small fields:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the mass of the constrained law outside $\Phi(\Omega_r)$ on the
fibres that contain no field whose plaquettes near $W$ are small:
Corollary~\ref{cor:calmfibres} bounds it on every fibre that contains one,
Corollary~\ref{cor:calmexterior} shows that on every exterior with a
completion whose plaquettes near $W$ are small these fibres, among them those
where $q(F)$ is of order one, have mass at most $\varepsilon''_W$ in the law
of the averages, and Theorem~\ref{thm:offchart} bounds them in mean over all
exteriors; the constrained cube condition of
Remark~\ref{rem:constrainedopen}(a) takes a supremum over boundary
conditions, which include these fibres of small mass and the exteriors with
no such completion, and on them no chart of Theorem~\ref{thm:chartdecay} is
available; by Proposition~\ref{prop:calmrare} these are the typical case on
cubes of fixed physical size along the tuning;
\item the passage from the decay of the constrained law on one fibre, at
a fixed background, to the constrained cube condition of
Remark~\ref{rem:constrainedopen}(a), whose supremum runs over boundary
conditions that include large fields.
\end{enumerate}
On the periodic lattice of side twelve, for $\SU(2)$ backgrounds as in the
check of Theorem~\ref{thm:smallfibre} and $W$ a row of five blocks, the
section $S$ has row sums at most $14$, the blocks of $\bar P$ beyond the
range of $S$ decay by a factor about $0.4$ per unit of distance, and the
blocks of the chart Hessian of $Q$ fall from $15$ at distance zero to
$10^{-8}$ at distance nine, a floating-point computation reproduced in the
archive.
\end{remark}

\subsection{Large fields under the Wilson measure}\label{ssec:largefields}

Theorem~\ref{thm:smallscales} needs every plaquette to be small. This
subsection shows that, under the $\SU(2)$ Wilson measure, the plaquettes
that are not small form clusters of microscopic size, and that the cut-off
average departs from the average only next to them. It also shows that
such plaquettes are present along the one-loop tuning, so the composition
has to pass through them.

Let $\Lambda_L=(\Z/L\Z)^4$ with $L=2^m\ge4$, and let $\mu_L$ be the $\SU(2)$
Wilson measure on $\Lambda_L$, with density proportional to $e^{-\beta_W
S(U)}$ with respect to product Haar measure, where
\[
S(U)=\sum_ps_p,\qquad s_p=1-\tfrac12\Tr U_p=\tfrac14\,\delta(U_p,I)^2 .
\]
This is the Wilson measure of Sec.~\ref{sec:state} on the torus, without
gauge fixing; it has $4L^4$ links and $6L^4$ plaquettes. For $0<\rho\le1$ call a
plaquette \emph{bad} if $\delta(U_p,I)>\rho$. The closed unit cube $\mathcal
C_x=x+[0,1]^4$ contains $24$ plaquettes. Let $B_x$ be the event that one of
them is bad. A plaquette lies in exactly four unit cubes, one for each
choice of the two transverse coordinates of the cube's corner.

\begin{lemma}\label{lem:wilsonZ}
Let $Z_L$ be the normalising constant of $\mu_L$ and $C_0=\frac12+\frac23
\log(24\pi^3)$. For $\beta_W\ge1$,
\[
-\log Z_L\le6L^4(\log\beta_W+C_0),\qquad
\E_{\mu_L}S\le6L^4\,\frac{\log\beta_W+C_0}{\beta_W}.
\]
\end{lemma}

\begin{proof}
Write $U=\cos\theta\,I+\sin\theta\,J$ with $0\le\theta\le\pi$ and $J^2=-I$.
The angle $\theta$ of $g^{-1}h$ is a bi-invariant distance, and under Haar
measure $\theta$ has density $\frac2\pi\sin^2\theta$. Put $r=(4\sqrt{
\beta_W})^{-1}$. If every link has angle at most $r$, every plaquette has
angle at most $4r\le1$ and $s_p\le(4r)^2/2=1/(2\beta_W)$, so $S\le3L^4$.
Each link angle is at most $r$ with probability
\[
\frac2\pi\int_0^r\sin^2t\,dt\ge\frac{8r^3}{3\pi^3}=\frac1{24\pi^3
\beta_W^{3/2}},
\]
by $\sin t\ge2t/\pi$. Hence $Z_L\ge e^{-3L^4}(24\pi^3\beta_W^{3/2})^{-4L^4}$,
which is the first bound. The function $F(b)=-\log Z_L$ at the coupling $b$
is concave with $F(0)=0$ and $F'(b)=\E S$, so $bF'(b)\le F(b)$, which is
the second.
\end{proof}

\begin{theorem}\label{thm:defects}
For $\beta_W\ge1$, $0<\rho\le1$ and every set $A$ of unit cubes,
\begin{gather*}
\mu_L\Bigl(\,\bigcap_{x\in A}B_x\Bigr)\le q^{|A|},\\
q=q_\rho(\beta_W)=\min\bigl\{1,\exp\bigl(6(\log\beta_W+C_0)-\beta_W
\rho^2/16\bigr)\bigr\}.
\end{gather*}
\end{theorem}

\begin{proof}
The measure $\mu_L$ is reflection positive in every hyperplane through
sites~\cite{OSei78}: the plaquettes are either in the hyperplane or on one
side of it, so conditionally on the links in the hyperplane the weight
factors into two mirror images, and reflection preserves Haar measure and
$\Tr U_p$. On a torus of side $2^m$ this gives the chessboard estimate for
functions of the links of closed unit cubes~\cite{FILS78}, \cite[Section
5.3]{Bis09}:
\[
\mu_L\Bigl(\,\bigcap_{x\in A}B_x\Bigr)\le\mu_L\Bigl(\,\bigcap_{x\in
\Lambda_L}B_x\Bigr)^{|A|/L^4},
\]
since the reflection of $B_x$ into another cube is the event $B_y$ of that
cube. If every cube is bad, there are at least $L^4/4$ bad plaquettes, so
$S\ge\rho^2L^4/16$ and the event has unnormalised weight at most
$e^{-\beta_W\rho^2L^4/16}$. Dividing by $Z_L$ and using
Lemma~\ref{lem:wilsonZ} gives the bound.
\end{proof}

\begin{corollary}\label{cor:defectclusters}
Join two unit cubes when their corners are at $\ell^\infty$ distance one on
the torus. For an integer $r\ge1$,
\[
\mu_L\{\text{some connected set of $r$ bad cubes}\}\le L^4(6400\,q)^r .
\]
Hence, on a torus of fixed physical side $La$, if $a\to0$ along $L=2^m$ and
$\beta_W(a)\to\infty$, the physical diameters of all connected clusters of
bad cubes tend to $0$ in probability, for every fixed $\rho$.
\end{corollary}

\begin{proof}
A connected set of $r$ cubes containing a given cube is recovered from a
walk of length $2(r-1)$ around a spanning tree, and each cube has $80$
neighbours, so there are at most $80^{2(r-1)}\le6400^r$ such sets. Apply
Theorem~\ref{thm:defects} and sum over the $L^4$ roots. A cluster of
physical diameter at least $R$ contains a connected set of $\lceil R/a
\rceil$ cubes, and once $6400\,q\le\frac12$ the bound is at most $(La/a)^4
2^{-R/a}\to0$.
\end{proof}

The bad cubes control where the cut-off average differs from the average.
For a coarse link $(y,\mu)$ let $\mathcal Z_{y,\mu}$ be the $24$ unit cubes
with corners $2y+te_\mu+w$, $t\in\{0,1,2\}$, $w\in\{0,1\}^4$, $w_\mu=0$ (Fig.~\ref{fig:largefields}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_largefields.png}
\caption{Large fields under the $\SU(2)$ Wilson measure. (a)~A plane section of
the lattice: bad unit cubes (red) form clusters, and the cut-off average can
differ from the path average only on coarse links (orange) whose $24$ cubes
$\mathcal Z_{y,\mu}$ meet a bad cube (Corollary~\ref{cor:activelinks}).
(b)~The frustrated exterior of a link $e$: the staple of $p_0$ is $I$ and the
other five staples are $-I$, so $U_e$ is driven to $-I$ and $p_0$ is bad.
(c)~The weight $q_\rho(\beta_W)$ of Theorem~\ref{thm:defects} for three values
of $\rho$; below the dashed line the cluster bound of
Corollary~\ref{cor:defectclusters} is summable.}
\label{fig:largefields}
\end{figure*}

\begin{corollary}\label{cor:activelinks}
Let $\rho=\frac1{12}$. If no cube of $\mathcal Z_{y,\mu}$ is bad, then
$\chi_{y,\mu}(U)=1$ in the tree gauge, and $V^\sharp_{y,\mu}$ is the average
of the sixteen paths in the chart at $P_{2y}$. A bad cube lies in
$\mathcal Z_{y,\mu}$ for at most eight coarse links, so the expected
fraction of coarse links with $\chi<1$ is at most $4.5\cdot10^5\,(\log
\beta_W+C_0)/\beta_W$. Along the limits of Corollary~\ref{cor:defectclusters},
with probability tending to one these links lie within physical distance
$2a$ of clusters of bad cubes of physical diameter less than any fixed
$R>0$.
\end{corollary}

\begin{proof}
As in the proof of Lemma~\ref{lem:smallstep}, $P_{2y}^{-1}P_x$ is a
product of at most six conjugates of plaquette holonomies or their
inverses. These plaquettes lie in planes $\{\mu,\alpha\}$ with corners
$2y+te_\mu+w$ as above, and a plaquette lies in the unit cube at its
corner. So $\delta(P_x,P_{2y})\le6\rho=\frac12$, and $\chi=1$. A cube with
corner $z$ lies in $\mathcal Z_{y,\mu}$ only if $z_\mu-2y_\mu\in\{0,1,2\}$
and $z_\alpha-2y_\alpha\in\{0,1\}$ for $\alpha\ne\mu$, which leaves at
most two coarse links in each direction. There are $L^4/4$ coarse links,
the number of bad cubes is at most four times the number of bad
plaquettes, and a bad plaquette has $s_p>\rho^2/4$, so by
Lemma~\ref{lem:wilsonZ} the expected fraction is at most $4\cdot8\cdot4
\cdot24\cdot144\,(\log\beta_W+C_0)/\beta_W$. The last assertion is
Corollary~\ref{cor:defectclusters}.
\end{proof}

Small plaquettes everywhere, which Theorem~\ref{thm:smallscales} assumes,
are nevertheless improbable along the one-loop tuning. For $\SU(2)$,
$\beta_W=4g^{-2}$, and the one-loop coupling of
Remark~\ref{rem:constrainedopen}(c) at spacing $a=1/L$ gives $\beta_W=8b_0
\log L+O(1)=\frac{11}{3\pi^2}\log L+O(1)$.

\begin{proposition}\label{prop:manydefects}
Let $0<\rho\le1$, $v_*=\frac2\pi\int_{\arccos(3/4)}^{\pi/3}\sin^2t\,dt$ and
$p=v_*e^{-3\beta_W}$. Conditionally on all other links, a plaquette through
a link $e$ is bad with probability at least $p$. Hence
\[
\mu_L\{\text{no plaquette is bad}\}\le e^{-\lfloor L/3\rfloor^4p},
\]
which tends to $0$ when $\beta_W\le B\log L+O(1)$ with $B<4/3$, in
particular along the one-loop tuning.
\end{proposition}

\begin{proof}
Identify $\SU(2)$ with the unit quaternions. Conditionally on the other
links, $U_e$ has density proportional to $e^{\kappa\,h\cdot u}$ with
$0\le\kappa\le6\beta_W$ and $|h|=1$, the six staples contributing at most
$\beta_W$ each. The plaquette holonomy is $U_e$ or its inverse multiplied
by a fixed element, so it has a density of the same form. Writing the
density as a superposition of indicators of caps centred at $h$, the
probability of a cap about $I$ is largest when $h=I$, and for $h=I$ it
increases with $\kappa$, because its derivative is the covariance of an
increasing function of $\Tr U$ with $\frac12\Tr U$. So the probability of
being bad is at least that of the angle exceeding $\arccos(1-\rho^2/4)\le
\arccos(3/4)$ under the density proportional to $e^{6\beta_W\cos t}\sin^2t$,
which is at least $p$: bound the numerator from below on $[\arccos(3/4),
\pi/3]$, where $\cos t\ge\frac12$, and the denominator by $e^{6\beta_W}
\pi/2$.

Let $M=\lfloor L/3\rfloor$. Choose the links in direction $0$ at the sites
$3z$, $z\in\{0,\dots,M-1\}^4$, and their plaquettes in the plane $\{0,1
\}$. No chosen plaquette contains another chosen link. Removing one chosen
link at a time therefore bounds the probability that all chosen plaquettes
are good by $(1-p)^{M^4}$. With $\beta_W=B\log L+O(1)$ the exponent is of order
$L^{4-3B}$.
\end{proof}

The composition of Theorem~\ref{thm:smallscales} is local, so it continues
across the scales away from the defects, and the defects spread by at most
three spacings of the current scale at each step. For a coarse plaquette $P$
at $y$ let $\mathcal B_P$ be the fine box $2y+[0,4]^4$.

\begin{lemma}\label{lem:localstep}
Let $U$ be a $G$-valued field in the tree gauge and $P$ a coarse plaquette.
If every plaquette $p$ in $\mathcal B_P$ has $\delta(U_p,I)\le\rho_G$ and
$\lVert\Theta_p\rVert\le\eta\le\rho_G/1000$, then $\chi=1$ on the four sides
of $P$, $\delta(V^\sharp(U)_P,I)\le0.03\,\rho_G$, the inequalities
\eqref{eq:smallstep} hold for $P$, and $\lVert\log V^\sharp(U)_P\rVert\le
4(1+647\eta)\eta$.
\end{lemma}

\begin{proof}
For the plaquette $P$ the proof of Lemma~\ref{lem:smallstep} uses only the
plaquettes of the surfaces $\mathcal U_\ell$ of the four sides $\ell$ of $P$
and those of the sixteen squares $\square_{2y+o}$. A plaquette of $\mathcal
U_\ell$, $\ell=(y_i,\mu_i)$, has its corner $x$ at $x_{\mu_i}-2(y_i)_{\mu_i}
\in\{0,1,2\}$ and $x_\alpha-2(y_i)_\alpha\in\{0,1\}$ for $\alpha\ne\mu_i$,
with $y_i\in\{y,y+e_\mu,y+e_\nu\}$; a plaquette of $\square_{2y+o}$ has
$x-2y\in\{0,1,2\}^4$. So $x-2y\in\{0,1,2,3\}^4$ in every case, and the
plaquette lies in $\mathcal B_P$. The bounds on $\chi$, on $\delta(V^\sharp_P,
I)$, the inequalities~\eqref{eq:smallstep} and the bound $\lVert\bar F_P
\rVert+3.2\,r_P^2\le4(1+647\eta)\eta$ in that proof use only the norms of
these plaquettes.
\end{proof}

Let $a$ be the fine spacing and $a_j=2^ja$. Given $\eta_0>0$ put $\eta_{j+1}=
4(1+647\eta_j)\eta_j$. Let $\mathfrak B_0$ be the set of fine plaquettes with
$\delta(U_p,I)>\rho_G$ or $\lVert\Theta_p\rVert>\eta_0$, and let $\mathfrak
B_{j+1}$ be the set of plaquettes $P$ of the lattice of spacing $a_{j+1}$
whose box $\mathcal B_P$ contains a plaquette of $\mathfrak B_j$. Let
$E^\circ_j$ and $A^\circ_j$ be the sum of squares and the sum of $\lVert
\Theta^{(j)}_P\rVert$ over the plaquettes $P\notin\mathfrak B_j$ of the
$j$-th iterate.

\begin{theorem}\label{thm:defectscales}
Let $G\subset\U(r)$ be compact and $U$ a $G$-valued field on the periodic
lattice of side divisible by $2^k$, and suppose that $\eta_j\le\rho_G/1000$
for $j<k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $j\le k$, every plaquette $P\notin\mathfrak B_j$ of the $j$-th
iterate has $\delta(U^{(j)}_P,I)\le\rho_G$ and $\lVert\Theta^{(j)}_P\rVert
\le\eta_j$. For $j<k$ the cut-off is inactive on the sides of every
plaquette outside $\mathfrak B_{j+1}$, and~\eqref{eq:smallstep} holds
there.
\item Every point of a plaquette of $\mathfrak B_j$ lies within $\ell^\infty$
distance $3(a_j-a)$ of a plaquette of $\mathfrak B_0$.
\item With $\sigma=\sum_{j<k}\eta_j$,
\[
E^\circ_k\le e^{12060\sigma}E^\circ_0,\qquad A^\circ_k\le e^{9147
\sigma}4^{-k}A^\circ_0 .
\]
\item If $4^k\eta_0\le10^{-4}\rho_G$, the hypothesis holds, $\eta_j\le1.023
\cdot4^j\eta_0$ for $j\le k$, $\sigma\le0.35\cdot4^k\eta_0$, and
$E^\circ_k\le1.53\,E^\circ_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) By induction on $j$. If $P\notin\mathfrak B_{j+1}$, no plaquette of
$\mathcal B_P$ lies in $\mathfrak B_j$, so by the induction hypothesis all of
them have $\delta\le\rho_G$ and norm at most $\eta_j\le\rho_G/1000$.
Lemma~\ref{lem:localstep}, applied to the $j$-th iterate in the tree gauge,
gives $\delta(U^{(j+1)}_P,I)\le0.03\,\rho_G$ and $\lVert\Theta^{(j+1)}_P
\rVert\le\eta_{j+1}$; the gauge fixing between steps does not change these
norms.

(ii) Let $P$ at $y$ lie in $\mathfrak B_{j+1}$, and let $p\in\mathfrak B_j$
lie in $\mathcal B_P$, with corner $x$, $x-2y\in\{0,1,2,3\}^4$. In units of
$a_j$ every coordinate of a point of $P$ lies in $[2y_c,2y_c+2]$, and $p$
contains a point whose coordinates are $x_c$ or lie in $[x_c,x_c+1]$; so the
two are at distance at most $3$ in each coordinate. Hence every point of a
plaquette of $\mathfrak B_{j+1}$ is within $3a_j$ of a plaquette of
$\mathfrak B_j$, and $\sum_{i<j}3a_i=3(a_j-a)$.

(iii) Repeat the part \emph{Sums} of the proof of Lemma~\ref{lem:smallstep}
with the plaquettes $P\notin\mathfrak B_{j+1}$ only. Their squares
$\square_{2y+o}$ and surfaces $\mathcal U_\ell$ consist of plaquettes outside
$\mathfrak B_j$, so the same counts give $\sqrt{E^\circ_{j+1}}\le(1+6030
\eta_j)\sqrt{E^\circ_j}$ and $A^\circ_{j+1}\le(1+9147\eta_j)A^\circ_j/4$,
and $1+t\le e^t$.

(iv) The recursion gives $\eta_j\le e^{647\sigma_j}4^j\eta_0$ with $\sigma_j=
\sum_{i<j}\eta_i$. Suppose $\sigma_j\le0.35\cdot4^j\eta_0$, which holds at
$j=0$. Then $\sigma_j\le3.5\cdot10^{-5}$, $e^{647\sigma_j}\le1.023$,
$\eta_j\le1.023\cdot4^j\eta_0\le1.023\cdot10^{-4}\rho_G$, and $\sigma_{j+1}
\le1.373\cdot4^j\eta_0\le0.35\cdot4^{j+1}\eta_0$. Finally $e^{12060\cdot
3.5\cdot10^{-5}}\le1.53$.
\end{proof}

Under the Wilson measure the defects of Theorem~\ref{thm:defectscales} are
the bad plaquettes of Theorem~\ref{thm:defects}. For $\SU(2)$, $\rho_G=1$;
a plaquette with $\delta(U_p,I)=2\sqrt2\sin(\theta/2)\le\rho\le\frac1{10}$
has $\lVert\Theta_p\rVert=\sqrt2\,\theta\le1.01\,\delta(U_p,I)$, so with
$\eta_0=1.01\rho$ every plaquette of $\mathfrak B_0$ is bad, and lies in a
bad cube.

\begin{corollary}\label{cor:defectscales}
Let $G=\SU(2)$, $C_1=C_0+\frac16\log12800$, and for $\beta_W\ge1$ let
$\rho(\beta_W)$ be given by $\rho^2=96(\log\beta_W+C_1)/\beta_W$, so that
$6400\,q_\rho(\beta_W)=\frac12$. Let $k_*$ be the largest integer with
$4^{k_*}\cdot1.01\rho\le10^{-4}$. If $1.01\rho\le10^{-4}$, then $k_*\ge0$,
\[
a_{k_*}\ge1.5\cdot10^{-3}\Bigl(\frac{\beta_W}{\log\beta_W+C_1}\Bigr)^{1/4}a,
\]
and with $\mu_L$-probability at least $1-L^42^{-r}$ every connected cluster
of bad cubes has fewer than $r$ cubes, while for every $j\le k_*$ the
defects of the $j$-th iterate lie within $\ell^\infty$ distance $3a_j$ of
these clusters and the iterate satisfies Theorem~\ref{thm:defectscales}(i),
(iii) with $E^\circ_{k_*}\le1.53\,E^\circ_0$. Along the limits of
Corollary~\ref{cor:defectclusters} with $a\,\rho(\beta_W)^{-1/2}\to0$, which
holds along the one-loop tuning, the defects of all iterates up to the
spacing $a_{k_*}$ lie, with probability tending to one, within clusters of
physical size tending to $0$.
\end{corollary}

\begin{proof}
With this $\rho$, $q_\rho(\beta_W)=\exp(-\log12800)$, and
Corollary~\ref{cor:defectclusters} gives the probability of a connected set
of $r$ bad cubes at most $L^4(6400q)^r=L^42^{-r}$. By maximality, $4^{k_*+1}
\cdot1.01\rho>10^{-4}$, so $2^{k_*}>\frac12\cdot10^{-2}(1.01\rho)^{-1/2}$,
and $\rho^{-1/2}=96^{-1/4}(\beta_W/(\log\beta_W+C_1))^{1/4}$ with $96^{1/4}
<3.14$. The rest is Theorem~\ref{thm:defectscales} with $\eta_0=1.01\rho$,
whose hypothesis holds by part (iv), and $\mathfrak B_0$ contained in the bad
cubes; the bound $\lVert\Theta_p\rVert\le1.01\,\delta(U_p,I)$ applies since
$\rho\le\frac1{10}$. For the limits take $r=\lceil8\log_2L\rceil$, so that
$L^42^{-r}\le L^{-4}$ and $ra\to0$ for a torus of fixed physical side $La$.
The defects then lie in sets of physical diameter at most $ra+6a_{k_*}$, and
$a_{k_*}\le10^{-2}(1.01\rho)^{-1/2}a\to0$.
\end{proof}

The scale $a_{k_*}$ is of the order $(\beta_W/\log\beta_W)^{1/4}a$, the
order of the cube side that the condition (D) needs by
Proposition~\ref{prop:cubesizeN}. So the cut-off average carries the field
through the defects of the Wilson measure, without spreading them, up to
the scale at which (D) can first hold, but not beyond: past $a_{k_*}$ the
bound $\eta_j\le1.023\cdot4^j\eta_0$ no longer keeps the curvature small.
Along the one-loop tuning $\beta_W$ grows like $\log L$, so $k_*$ grows like
$\frac14\log_2\log L$, a vanishing fraction of the $\log_2L$ scales.

The joint bound of Theorem~\ref{thm:defects} is not a conditional one,
and (D) needs a supremum over boundary conditions. The two differ
genuinely. Fix a link $e$ and a plaquette $p_0$ through it. Put all
links on the six staples of $e$ at $I$, except the middle links of the
five staples other than that of $p_0$, which are $-I$. Then the
conditional density of $U_e$ is proportional to $e^{-2\beta_W\Tr U_e}$,
and $p_0$, whose holonomy is $U_e^{\pm1}$, is bad with conditional
probability tending to $1$ as $\beta_W\to\infty$, for every $\rho<2
\sqrt2$. Nearby exteriors behave the same way. So the clusters of
Corollary~\ref{cor:defectclusters} are small in probability, but the
boundary response of a cube to a frustrated exterior is not small, and the
composition beyond the scale $a_{k_*}$ of Corollary~\ref{cor:defectscales}
and the conditional estimate in (D) remain open.

For exteriors that are calm on the boundary of a box and lie in a maximal
torus, the conditional estimate does hold. Let $R=[0,l]^4$, $l\ge2$, be a
box of $\Lambda_L$ with $l<L$. Its boundary $\partial R$ is a cubical
$3$-sphere. Call a link or plaquette of $R$ a \emph{boundary} link or
plaquette if it lies in $\partial R$, and \emph{inner} otherwise. A
plaquette that contains an inner link lies in $R$, so conditionally on all
other links the inner links have the law
\[
\nu_\eta(dU)=Z_\eta^{-1}\exp\Bigl(-\beta_W\sum_{p\in P^\circ}s_p\Bigr)
\prod_edU_e ,
\]
the product over the inner links, where $P^\circ$ is the set of inner
plaquettes. It depends on the exterior $\eta$ only through the boundary
links. Let $T\subset\SU(2)$ be the diagonal torus of the elements
$\exp(tJ)$, $J=\mathrm{diag}(i,-i)$, and for $u\in\SU(2)$ let $\angle u\in
[0,\pi]$ be its angle, so that $\delta(u,I)=2\sqrt2\sin(\angle u/2)$.

\begin{lemma}\label{lem:boxextension}
Let $0\le\rho_s<\pi/3$. Suppose the boundary links of $R$ lie in $T$ and
$\angle U_p\le\rho_s$ for every boundary plaquette. Then the inner links
can be chosen in $T$ so that $\angle U_p\le C\rho_s$ for every plaquette of
$R$, where
\[
C=\sqrt3\,(24\cdot13118+9)<5.46\cdot10^5 .
\]
\end{lemma}

\begin{proof}
Write a $T$-valued field as $U_e=\exp(a_eJ)$ with $a_e\in\R/2\pi\Z$. For a
plaquette $p$ let $(da)_p$ be the signed sum of $a$ over its four links, so
that $U_p=\exp((da)_pJ)$. For a boundary plaquette let $\theta_p\in(-\pi,
\pi]$ be the representative of $(da)_p$; then $|\theta_p|=\angle U_p\le
\rho_s$.

\emph{Closedness.} The signed angles of the six plaquettes of a unit
$3$-cube of $\partial R$ add up to $0$ modulo $2\pi$, since each link occurs
twice with opposite signs. Their representatives add up to a number of
modulus at most $6\rho_s<2\pi$, hence to $0$. So $\theta$ is a closed real
$2$-cochain on $\partial R$.

\emph{Lift.} We construct a real $1$-cochain $\alpha$ on the boundary links
with $d\alpha=\theta$ and $|\alpha_e|\le13118\,l\rho_s$. The boundary is the
union of the eight facets $F_i^0=\{x\in R:x_i=0\}$ and $F_i^l=\{x\in R:x_i=
l\}$, each a cube $[0,l]^3$. Take them in the order $F_1^l$, $F_2^l$,
$F_2^0$, $F_3^l$, $F_3^0$, $F_4^l$, $F_4^0$, $F_1^0$, and let $\Gamma_k$ be
the union of the intersections of the $k$-th facet with the earlier ones.
In the cube of the $k$-th facet, $\Gamma_k$ is empty for $k=1$, one face for
$k=2,3$, three faces, two of them opposite, for $k=4,5$, five faces for
$k=6,7$ and all six for $k=8$. So $\Gamma_k$ is contractible or a
$2$-sphere, and its first cellular cohomology vanishes.

On a facet with coordinates $t_1,t_2,t_3$, the axial gauge gives
$\alpha^0$ with $d\alpha^0=\theta$ on the facet. Put $\alpha^0=0$ on the
links in direction $t_3$. Determine $\alpha^0$ on the links in direction
$t_2$ from the plaquettes in the planes $\{t_2,t_3\}$, starting from $0$ at
$t_3=0$. On the links in direction $t_1$ at $t_3=0$, determine it from the
plaquettes in the plane $\{t_1,t_2\}$, starting from $0$ at $t_2=0$, and
then from the plaquettes in the planes $\{t_1,t_3\}$. The plaquettes in the
planes $\{t_1,t_2\}$ with $t_3>0$ then satisfy $d\alpha^0=\theta$ by
closedness, by induction on $t_3$. Each value is a signed sum of at most
$l$, respectively $2l$, angles, so $|\alpha^0|\le2l\rho_s$.

For $k=1$ put $\alpha=\alpha^0$, so $M_1=\max|\alpha|\le2l\rho_s$. For
$k\ge2$, $\alpha$ is already defined on the links of $\Gamma_k$, with
$|\alpha|\le M_{k-1}$, and $\omega=\alpha-\alpha^0$ is closed there.
Hence $\omega=d\lambda$ for a function $\lambda$ on the vertices of
$\Gamma_k$, and $|\lambda(x)-\lambda(y)|\le\lVert\omega\rVert_\infty
d_\Gamma(x,y)$, where $d_\Gamma$ is the path metric of $\Gamma_k$.

We claim $d_\Gamma\le3d_1$, where $d_1$ is the $\ell^1$ metric of the
facet. If $x$ and $y$ lie in one face of $\Gamma_k$, that face contains an
$\ell^1$ geodesic between them. If they lie in adjacent faces $\{t_i=s\}$
and $\{t_j=s'\}$, the path through the point with $t_i=s$, $t_j=s'$ and
third coordinate that of $x$ has length $d_1(x,y)$. If they lie in opposite
faces $\{t_i=0\}$ and $\{t_i=l\}$, then $d_1(x,y)\ge l$. In that case
$\Gamma_k$ contains a face adjacent to both, and the path from $x$ to that
face, across it and on to $y$ has length at most $d_1(x,y)+2l\le3d_1(x,y)$.

So $\lambda$ is $3\lVert\omega\rVert_\infty$-Lipschitz for $d_1$ on
$\Gamma_k$. The function
\[
\tilde\lambda(x)=\min_y\bigl(\lambda(y)+3\lVert\omega\rVert_\infty d_1(x,y)
\bigr)
\]
extends it to the vertices of the facet with the same constant~\cite{McS34}.
Put $\alpha=\alpha^0+d\tilde\lambda$ on the links of the facet. It agrees
with the earlier values on $\Gamma_k$, satisfies $d\alpha=\theta$ on the
facet, and has
\[
|\alpha|\le2l\rho_s+3(M_{k-1}+2l\rho_s).
\]
So $M_k\le3M_{k-1}+8l\rho_s$, which gives $M_8\le13118\,l\rho_s$.

\emph{Extension.} Let $c$ be the centre of $R$, $R_0=l/2$, $r(x)=|x-c|_\infty$
and $\varphi(x)=c+R_0(x-c)/r(x)$, the radial projection of $R\setminus\{c\}$
onto $\partial R$. Let $\hat\alpha$ and $\hat\theta=d\hat\alpha$ be the
lowest-order Whitney forms of $\alpha$ and $\theta$ on the unit cubes of
$\partial R$~\cite{Whi57}. On a unit cube with coordinates $t_1,t_2,t_3$,
$\hat\alpha=\sum_ia_i\,dt_i$, where $a_i$ is the multilinear interpolation of
the values of $\alpha$ on the four links in direction $t_i$; similarly
$\hat\theta=\sum_{i<j}\theta_{ij}\,dt_i\wedge dt_j$. These forms have
continuous tangential components across the faces of the unit cubes, satisfy
$\int_e\hat\alpha=\alpha_e$ for every boundary link, and for tangent
vectors
\[
|\hat\alpha(u)|\le\sqrt3\,M_8|u|,\qquad|\hat\theta(u,w)|\le\sqrt3\,\rho_s
|u||w| .
\]
Put $\tilde B=(r/R_0)^2\varphi^*\hat\alpha$ on $R\setminus\{c\}$. Since
$|\nabla r|=1$ almost everywhere and $|x-c|\le2r$, we have $|d\varphi(v)|\le
3R_0|v|/r$. Then
\[
d\tilde B=d\bigl(r^2/R_0^2\bigr)\wedge\varphi^*\hat\alpha+(r/R_0)^2
\varphi^*\hat\theta
\]
gives
\[
|d\tilde B(v,w)|\le\bigl(12\sqrt3\,M_8/R_0+9\sqrt3\,\rho_s\bigr)|v||w|\le
C\rho_s|v||w| ,
\]
and $|\tilde B|\le3\sqrt3\,M_8r/R_0$ is bounded.

The set $R\setminus\{c\}$ is the union of the cones from $c$ over the unit
cubes of $\partial R$. These cones are convex polytopes cut out by
hyperplanes through $c$. On each of them $\tilde B$ is smooth, and its
tangential components are continuous across them since $\varphi$ is
continuous. Put $B_e=\int_e\tilde B$ for every link $e$ of $R$. Apply
Stokes' theorem on each piece of a plaquette: the boundary terms on the
interior cuts cancel, and the point $c$ contributes nothing since $\tilde B$
is bounded. This gives $(dB)_p=\int_pd\tilde B$, so $|(dB)_p|\le C\rho_s$.
On $\partial R$, $r=R_0$ and $\varphi$ is the identity on tangent vectors,
so $B=\alpha$ on the boundary links.

\emph{Gauge.} The cochain $a-\alpha$ on the boundary links has
$(d(a-\alpha))_p\equiv\theta_p-\theta_p=0$ modulo $2\pi$ on every boundary
plaquette. So it is a flat $\U(1)$-field on the $2$-skeleton of $\partial
R$, which is simply connected, and $a-\alpha\equiv d\mu$ modulo $2\pi$ for a
function $\mu$ on the boundary vertices. Extend $\mu$ by $0$ to the inner
vertices and put $U_e=\exp((B_e+(d\mu)_e)J)$ on the inner links. On the
boundary links $B+d\mu\equiv a$, and every plaquette of $R$ has angle at
most $|(dB)_p|\le C\rho_s$.
\end{proof}

For a general $\SU(2)$-valued boundary field the curvature is not a closed
cochain, and the lift in the proof of Lemma~\ref{lem:boxextension} is not
available. A lift by gluing local gauges still works when $l^2\rho_s$ is
small. Identify $\mathfrak{su}(2)$ with the imaginary quaternions and write
$|X|$ for the operator norm, which is the Euclidean norm, so that
$|[X,Y]|\le2|X||Y|$, $\lVert e^X-I\rVert\le|X|$ and $\angle e^X=|X|$ for
$|X|\le\pi$. With $d(g,h)=\angle(g^{-1}h)$, the map $X\mapsto e^X$ is
$1$-Lipschitz, since its differential has singular values $1$ and
$\sin|X|/|X|$, and the principal logarithm is $2$-Lipschitz on $\{\angle
h\le\frac12\}$, a geodesically convex ball on which the inverse
differential has singular values at most $\frac12/\sin\frac12<2$. Put
\[
C_1=2,\qquad C_k=11\,C_{k-1}+24\quad(2\le k\le8),
\]
so that $C_8=85\,743\,550$, and
\[
K=42\,C_8+20,\qquad \varepsilon_0=\frac1{100\,C_8^2}.
\]

\begin{lemma}\label{lem:nonabelianfilling}
Let the boundary links $\eta$ of $R$ take values in $\SU(2)$, with
$\angle\eta_p\le\rho_s$ for every boundary plaquette and $l^2\rho_s\le
\varepsilon_0$. Then the inner links can be chosen so that $\angle U_p\le
K\rho_s$ for every plaquette of $R$.
\end{lemma}

\begin{proof}
For a vertex gauge $g$ write $\eta^g_{xy}=g_x\eta_{xy}g_y^{-1}$. A product
of conjugates of $m$ elements of angle at most $\rho_s$ has angle at most
$m\rho_s$, since $d$ is bi-invariant.

\emph{One facet.} On a facet with coordinates $t_1,t_2,t_3$ let $P_x$ be
the path from the corner to $x$ that moves first in direction $t_1$, then
$t_2$, then $t_3$, and put $g^0_x=\eta(P_x)$, the ordered product of the links along
$P_x$. Then $\eta^{g^0}_{xy}$ is the holonomy of the loop $P_x\,(xy)\,
P_y^{-1}$. For a link in
direction $t_3$ this loop retraces itself. For a link in direction $t_2$ at
height $t_3=c$ it bounds $c$ plaquettes of the planes $\{t_2,t_3\}$, and
for a link in direction $t_1$ at $(t_2,t_3)=(b,c)$ it bounds $b$
plaquettes of a plane $\{t_1,t_2\}$ and $c$ of a plane $\{t_1,t_3\}$. So
the holonomy is a product of conjugates of at most $2l$ plaquette
holonomies, and every link of the facet has $\angle\eta^{g^0}_e\le
2l\rho_s$.

\emph{Gluing.} Take the facets in the order of the proof of
Lemma~\ref{lem:boxextension}, with the same sets $\Gamma_k$; there
$d_\Gamma\le3d_1$. Two vertices of $\Gamma_k$ joined by a link of the
facet lie in a common face of $\Gamma_k$, since $l\ge2$, so that link
lies in $\Gamma_k$. We construct a gauge $g$ on the boundary vertices with
$\angle\eta^g_e\le M_k=C_kl\rho_s$ on the links of the first $k$ facets.
For $k=1$ take $g=g^0$. For $k\ge2$, let $g^0$ be the gauge of the $k$-th
facet and $t_x=g_x(g^0_x)^{-1}$ for $x\in\Gamma_k$. For a link $xy$ of
$\Gamma_k$, $\eta^g_{xy}=t_x\eta^{g^0}_{xy}t_y^{-1}$, so
\[
d(t_x,t_y)=\angle\bigl(t_x^{-1}t_y\bigr)\le\angle\eta^g_{xy}+\angle
\eta^{g^0}_{xy}\le M_{k-1}+2l\rho_s ,
\]
and $t$ is $3(M_{k-1}+2l\rho_s)$-Lipschitz for $d_1$ on $\Gamma_k$. Fix
$x_0\in\Gamma_k$ and put $h_x=t_{x_0}^{-1}t_x$. The facet has $d_1$-diameter
$3l$, so
\[
\angle h_x\le9l(M_{k-1}+2l\rho_s)=9(C_{k-1}+2)\,l^2\rho_s\le9(C_8+2)
\varepsilon_0<\tfrac12 ,
\]
and $a_x=\log h_x$ is $L$-Lipschitz for $d_1$, with
$L=6(M_{k-1}+2l\rho_s)$. Extend each of the three real coordinates of $a$
to the vertices of the facet by the formula of McShane~\cite{McS34}, as in
the proof of Lemma~\ref{lem:boxextension}; the extension $\tilde a$ is
$\sqrt3L$-Lipschitz. Put $g_x=t_{x_0}e^{\tilde a_x}g^0_x$ on the facet; on
$\Gamma_k$ this is the old value. For a link $xy$ of the facet,
$\eta^g_{xy}=\tilde t_x\eta^{g^0}_{xy}\tilde t_y^{-1}$ with $\tilde t_x=
t_{x_0}e^{\tilde a_x}$, so
\[
\begin{split}
\angle\eta^g_{xy}&\le d(\tilde t_x,\tilde t_y)+2l\rho_s\le\sqrt3L+2l\rho_s\\
&=6\sqrt3\,M_{k-1}+(12\sqrt3+2)\,l\rho_s\le M_k .
\end{split}
\]
After the eighth facet, $\angle\eta^g_e\le M=C_8l\rho_s$ on every boundary
link.

\emph{Potential.} Since $M\le C_8\varepsilon_0/l<\frac12$, the logarithms
$A_e=\log\eta^g_e$ are defined, with $|A_e|\le M$ and $A_{-e}=-A_e$. Let
$(dA)_p$ be the signed sum of $A$ over the four links of a boundary
plaquette. For $X_1,\dots,X_q\in\mathfrak{su}(2)$,
\[
\Bigl\lVert e^{X_1}\cdots e^{X_q}-I-\sum_iX_i\Bigr\rVert\le\tfrac12\Bigl(
\sum_i|X_i|\Bigr)^2 ,
\]
by induction on $q$ from $e^Xe^Y-I-X-Y=(e^X-I-X)+(e^Y-I-Y)+(e^X-I)(e^Y-I)$
and $\lVert e^X-I-X\rVert\le|X|^2/2$. Applied to the four links of $p$, and
since $\lVert\eta^g_p-I\rVert=2\sin(\angle\eta_p/2)\le\rho_s$, this gives
\[
|(dA)_p|\le\sigma=\rho_s+8M^2 .
\]
Let $\hat A$ be the lowest-order Whitney form of $A$ on the unit cubes of
$\partial R$, as in the proof of Lemma~\ref{lem:boxextension}, now with
values in $\mathfrak{su}(2)$. Its coefficients are interpolations of values
of $A$, and those of $d\hat A$ are interpolations of values of $dA$, so
\[
|\hat A(u)|\le\sqrt3\,M|u|,\qquad|d\hat A(u,w)|\le\sqrt3\,\sigma|u||w| .
\]
With $r$, $R_0$ and $\varphi$ as there, put $\tilde B=(r/R_0)^2\varphi^*
\hat A$ on $R\setminus\{c\}$ and $\tilde B(c)=0$. The same computation
gives
\[
|\tilde B(v)|\le3\sqrt3\,M\frac r{R_0}|v|,\qquad|d\tilde B(v,w)|\le\kappa_1
|v||w|,
\]
where $\kappa_1=12\sqrt3\,M/R_0+9\sqrt3\,\sigma$.
On each cone from $c$ over a unit cube of $\partial R$, $\tilde B$ is
smooth away from $c$, and its tangential components are continuous across
the cones.

\emph{Transport.} For a link $e$ of $R$, parametrised by $s\in[0,1]$, let
$V_e=T(1)$, where $T'=T\,\tilde B(\dot e)$ and $T(0)=I$; the coefficient is
bounded and piecewise smooth, and $V$ composes along paths in the order of
the links. For a closed path $\gamma$ of length $\ell$,
\[
T(1)-I-\int_\gamma\tilde B=\int_0^1(T-I)\,\tilde B(\dot\gamma)\,ds,
\]
and $\lVert T(s)-I\rVert\le\int_0^s|\tilde B(\dot\gamma)|$,
so the holonomy $V_\gamma$ satisfies $\lVert V_\gamma-I\rVert\le|\int_\gamma
\tilde B|+\frac12(\int_\gamma|\tilde B|)^2$. Let $p$ be a plaquette of $R$
and divide it into $N^2$ squares $q$ of side $h=1/N$. Its holonomy is a
product of conjugates of the holonomies of the boundaries of the squares,
since every inner edge of the subdivision is traversed once in each
direction. For each square, Stokes' theorem on the finitely many convex
polygons in which the cones cut $q$ gives $\int_{\partial q}\tilde B=
\int_qd\tilde B$: the integrals over the interior cuts cancel because the
tangential components agree, and if $c\in q$ a disc of radius $\delta$
around $c$ contributes $O(\delta^2)$, since $|\tilde B|\le3\sqrt3\,Mr/R_0$.
Hence
\[
\lVert V_{\partial q}-I\rVert\le\kappa_1h^2+\tfrac12\bigl(4h\cdot3\sqrt3\,M
\bigr)^2=\kappa h^2,
\]
with $\kappa=\kappa_1+216M^2$.
Since $2\arcsin(x/2)\le x(1+x^2)$ for $0\le x\le1$, summing over the
squares gives $\angle V_p\le\kappa(1+\kappa^2N^{-4})$, and letting
$N\to\infty$, $\angle V_p\le\kappa$. Now $M/R_0=2C_8\rho_s$ and
$M^2=C_8^2l^2\rho_s^2\le\rho_s/100$, so
\[
\begin{split}
\kappa&\le\bigl(24\sqrt3\,C_8+9\sqrt3\bigr)\rho_s+\bigl(72\sqrt3+216\bigr)M^2\\
&<(42\,C_8+20)\,\rho_s=K\rho_s .
\end{split}
\]

\emph{Boundary values.} On $\partial R$, $r=R_0$ and $\varphi$ is the
identity on tangent vectors, and along a boundary link $e$ the tangential
coefficient of $\hat A$ is the constant $A_e$. So $V_e=e^{A_e}=\eta^g_e$.
Extend $g$ by $I$ to the inner vertices and put $U_{xy}=g_x^{-1}V_{xy}g_y$.
Then $U=\eta$ on the boundary links, and $U_p$ is conjugate to $V_p$, so
$\angle U_p\le K\rho_s$ for every plaquette of $R$.
\end{proof}

The boundary fields of Lemma~\ref{lem:nonabelianfilling} with strict
inequalities form an open set of positive Haar measure that contains the
identity field; unlike those of Lemma~\ref{lem:boxextension}, they are not
a null set. The constants are far from optimal.

For $0<\varepsilon\le1$ let $E_\varepsilon$ be the event that at least
$\varepsilon l^4$ of the $l^4$ unit cubes $x+[0,1]^4$, $x\in\{0,\dots,
l-1\}^4$, of $R$ contain a bad plaquette.

\begin{proposition}\label{prop:conddensity}
Let $\beta_W\ge1$ and $0<\rho\le1$. Suppose that no boundary plaquette of
$R$ is bad under $\eta$, and that the inner links can be chosen so that
every inner plaquette has angle at most $\kappa$. Then
\[
\begin{split}
-\log\nu_\eta(E_\varepsilon)\ge{}&\frac{\beta_W\rho^2\varepsilon}{16}\,l^4\\
&-6(l+1)^4\bigl(\log\beta_W+C_0+\tfrac12+\beta_W\kappa^2\bigr),
\end{split}
\]
with $C_0$ as in Lemma~\ref{lem:wilsonZ}. In particular, if the boundary
links lie in $T$ with angle at most $\rho_s<\pi/3$ on every boundary
plaquette and $\rho\ge\sqrt2\,\rho_s$, the bound holds with $\kappa=C\rho_s$
and the constant $C$ of Lemma~\ref{lem:boxextension}. If the boundary
links lie in $\SU(2)$ with angle at most $\rho_s$ on every boundary
plaquette, $l^2\rho_s\le\varepsilon_0$ and $\rho\ge\sqrt2\,\rho_s$, it
holds with $\kappa=K\rho_s$.
\end{proposition}

\begin{proof}
On $E_\varepsilon$ the bad plaquettes are inner, and each lies in at most
four of the unit cubes. So there are at least $\varepsilon l^4/4$ of them,
each with $s_p>\rho^2/4$, and $\sum_{P^\circ}s_p\ge\rho^2\varepsilon l^4
/16$. Hence the unnormalised weight of $E_\varepsilon$ is at most $\exp(
-\beta_W\rho^2\varepsilon l^4/16)$.

For the normalisation let $\bar U$ be the inner links of the hypothesis,
$t=(4\sqrt{\beta_W})^{-1}$, and consider the inner links $U_e=\bar U_eh_e$
with $\angle h_e\le t$. The angle of $g^{-1}h$ is a bi-invariant distance,
so every inner plaquette has $\angle U_p\le\kappa+4t$ and
\[
s_p\le\tfrac12(\kappa+4t)^2\le\kappa^2+16t^2=\kappa^2+\beta_W^{-1} .
\]
Each $h_e$ has probability at least $8t^3/(3\pi^3)=(24\pi^3\beta_W^{3/2}
)^{-1}$, as in the proof of Lemma~\ref{lem:wilsonZ}. There are $n_P\le6l^2
(l+1)^2$ inner plaquettes and $n_L\le4l(l+1)^3$ inner links, so
\[
Z_\eta\ge\exp\bigl(-n_P(\beta_W\kappa^2+1)\bigr)\bigl(24\pi^3\beta_W^{3/2}
\bigr)^{-n_L}.
\]
Since $C_0=\frac12+\frac23\log(24\pi^3)$, $n_P+n_L\log(24\pi^3\beta_W^{3/2}
)\le6(l+1)^4(\log\beta_W+C_0+\frac12)$, which gives the bound. For the last
assertion, a boundary plaquette has $\delta(U_p,I)\le\sqrt2\,\angle U_p\le
\sqrt2\,\rho_s\le\rho$, so it is not bad, and Lemma~\ref{lem:boxextension}
or Lemma~\ref{lem:nonabelianfilling} gives the inner links.
\end{proof}

So in a box whose boundary is calm at a level $\rho_s$ small compared with
$\rho\sqrt\varepsilon/C$ and $T$-valued, or small compared with
$\rho\sqrt\varepsilon/K$ and $\SU(2)$-valued with $l^2\rho_s\le
\varepsilon_0$, the fraction of bad cubes
exceeds $\varepsilon$ only with probability exponentially small in the
volume once $\beta_W\rho^2\varepsilon$ is large compared with $\log
\beta_W$, uniformly over such exteriors and over $l$. The estimate is
conditional, unlike Theorem~\ref{thm:defects}.

\begin{remark}\label{rem:boxnonabelian}
The exteriors with boundary links in $T$ form a null set for $\mu_L$.
Lemma~\ref{lem:nonabelianfilling} removes the torus at the price of the
smallness $l^2\rho_s\le\varepsilon_0$. In the continuum the corresponding
condition is that of Uhlenbeck's theorem~\cite{Uhl82}, which gives a
Coulomb gauge on a ball when the curvature is small in $L^{n/2}$; on
$3$-dimensional pieces of $\partial R$ of side comparable to $l$ and for
curvature of size $\rho_s$ this norm is of order $l^2\rho_s$. The lemma
replaces the Coulomb gauge by the gluing of the facet gauges. With
$\rho_s$ of the order of the level $\rho(\beta_W)$ of
Corollary~\ref{cor:defectscales}, $\rho_s=c_0(\log\beta_W/\beta_W)^{1/2}$,
it applies for
\[
l\le(\varepsilon_0/c_0)^{1/2}\,(\beta_W/\log\beta_W)^{1/4},
\]
the scale $a_{k_*}$ of Corollary~\ref{cor:defectscales} up to a constant
factor. Along the tuning $\beta_W\sim b\log(1/a)$ the physical side $al$
then tends to $0$, so the lemma does not reach cubes of a fixed physical
size; this is a limitation of the argument, not a proof that such fillings
fail. Moreover Proposition~\ref{prop:conddensity} bounds the fraction of
bad cubes under one exterior and does not compare the laws under two
exteriors, so it gives no contraction coefficient.
\end{remark}

The calm boundary is needed only for the small-curvature filling. If the
boundary layer is paid for instead of filled, every condition on the
exterior disappears, at the price of a surface term that is small against
the volume on large boxes.

\begin{proposition}\label{prop:anyexterior}
Let $\beta_W\ge1$, $0<\rho\le1$ and $0<\varepsilon\le1$ with $\varepsilon
l\ge16$. For every boundary field $\eta$,
\[
-\log\nu_\eta(E_\varepsilon)\ge l^4\Bigl(\frac{\beta_W\rho^2\varepsilon}{32}
-6\log\beta_W-C_1-\frac{48\beta_W}{l}\Bigr),
\]
with $C_1=3+4\log(24\pi^3)<31$.
\end{proposition}

\begin{proof}
A unit cube $x+[0,1]^4$ with $x\in\{1,\dots,l-2\}^4$ does not meet
$\partial R$, so all its plaquettes are inner; the other $l^4-(l-2)^4\le8l^3
\le\varepsilon l^4/2$ unit cubes meet it. On $E_\varepsilon$ at least
$\varepsilon l^4/2$ cubes of the first kind contain a bad plaquette, which is
inner, and a plaquette lies in at most four unit cubes. So at least
$\varepsilon l^4/8$ inner plaquettes are bad, $\sum_{P^\circ}s_p\ge\rho^2
\varepsilon l^4/32$, and the unnormalised weight of $E_\varepsilon$ is at
most $\exp(-\beta_W\rho^2\varepsilon l^4/32)$.

For the normalisation take inner links $U_e=h_e$ with $\angle h_e\le t=(4
\sqrt{\beta_W})^{-1}$. An inner plaquette whose four links are inner has
$\angle U_p\le4t$ and $s_p\le(2\beta_W)^{-1}$. An inner plaquette spans two
directions and has its other two coordinates in $\{1,\dots,l-1\}$; it
contains a boundary link exactly when its cell in the plane of the two
spanned directions meets the boundary of $[0,l]^2$, which happens for
$4(l-1)$ of the $l^2$ cells. So $24(l-1)^3\le24l^3$ inner plaquettes contain
a boundary link, and on them $s_p\le2$. There are $n_P=6l^2(l-1)^2\le6l^4$
inner plaquettes and $n_L=4l(l-1)^3\le4l^4$ inner links, so, as in the proof
of Proposition~\ref{prop:conddensity},
\[
Z_\eta\ge\exp\bigl(-48\beta_Wl^3-3l^4\bigr)\bigl(24\pi^3\beta_W^{3/2}
\bigr)^{-4l^4}.
\]
Dividing gives the bound, and $24\pi^3<e^7$ gives $C_1<31$.
\end{proof}

\begin{corollary}\label{cor:anyexterior}
Let $\beta_W\ge e^{44}$, $l\ge6144\beta_W^{3/4}$ and $\rho=\varepsilon=
\beta_W^{-1/4}$. Then $\nu_\eta(E_\varepsilon)\le\exp(-\beta_W^{1/4}l^4/64)$
for every boundary field $\eta$. In particular, along $\beta_W\sim b\log
(1/a)$ with $l=\lceil r/a\rceil$ and fixed $r,b>0$, on cubes of fixed
physical side $r$ the fraction of unit cubes that contain a plaquette with
$\delta(U_p,I)>\beta_W^{-1/4}$ is at most $\beta_W^{-1/4}$ with conditional
probability tending to one, uniformly over all exteriors.
\end{corollary}

\begin{proof}
Here $\varepsilon l\ge6144\beta_W^{1/2}\ge16$ and $\rho\le1$. The first term
of Proposition~\ref{prop:anyexterior} is $\beta_W^{1/4}/32$, and $48\beta_W
/l\le\beta_W^{1/4}/128$. For $x=\log\beta_W\ge44$ we have $6x+31\le e^{x/4}
/128$: at $x=44$ the left side is $295$ and the right side exceeds $467$, and
$x/4-\log(6x+31)$ increases for $x\ge44$. So $6\log\beta_W+C_1\le\beta_W
^{1/4}/128$ and the bracket is at least $\beta_W^{1/4}(\frac1{32}-\frac1{128}
-\frac1{128})=\beta_W^{1/4}/64$. Along the tuning, $\beta_W\to\infty$ and
$l/\beta_W^{3/4}\to\infty$, so the hypotheses hold for small $a$.
\end{proof}

Like Proposition~\ref{prop:conddensity}, Corollary~\ref{cor:anyexterior}
bounds the bad cubes under one exterior and does not compare the laws under
two, so it gives no contraction coefficient. The bad cubes are rare on cubes
of fixed physical size for every exterior, and the conditional estimate in
(D) remains open.

The same count locates the windows on which the fibre estimates of
Sec.~\ref{ssec:smallfibres} apply. Let the side of the torus be even, let
$B(y)=2y+\{0,1\}^4$ be the blocks of Definition~\ref{def:blockgauge}, and let
$l$ be even, so that $R$ is a union of blocks.

\begin{corollary}\label{cor:localcalm}
Let $G=\SU(2)$, $\beta_W\ge1$, let $W_0$ be a set of $m$ blocks, $0<K\le
10^{-8}$, $\rho=K/(3072m)$, and $0<\varepsilon\le1$ with $\varepsilon l\ge16$.
For every boundary field $\eta$ of $R$, with $\nu_\eta$-probability at least
\[
1-\exp\Bigl(-l^4\Bigl(\frac{\beta_W\rho^2\varepsilon}{32}-6\log\beta_W
-31-\frac{48\beta_W}l\Bigr)\Bigr),
\]
all but fewer than $256m\varepsilon l^4$ of the translates $W=y_0+W_0$ whose
blocks of $W^+$ lie in $[1,l-1]^4$ have the following property: in the tree
gauge the exterior of $W$ has a completion that satisfies the hypothesis of
Corollary~\ref{cor:calmexterior}, namely the field itself.
\end{corollary}

\begin{proof}
Outside $E_\varepsilon$, which has the stated probability by
Proposition~\ref{prop:anyexterior}, fewer than $\varepsilon l^4$ unit cubes of
$R$ contain a bad plaquette. A plaquette with a vertex in a block of $W^+$
has all its vertices in $R$ and lies in a unit cube $x+[0,1]^4$ of $R$; if it
is bad, that cube contains a bad plaquette. The vertex lies in a block
$B(y')$ with $y'_i\in\{\lfloor x_i/2\rfloor,\lfloor(x_i+1)/2\rfloor\}$, and
$y'\in\{y\}^+$ for some $y\in W$, so $y_i$ takes at most four values and $y$
lies in a set of at most $256$ blocks determined by $x$; then $y_0\in y-W_0$
takes at most $256m$ values. Hence fewer than $256m\varepsilon l^4$
translates have a bad plaquette with a vertex in a block of $W^+$. At every
other translate these plaquettes have $\delta(U_p,I)\le\rho$. The number
$n_P$ of plaquettes that contain a link of $A_W$ is at most $384m$, so $\rho
\le K/(8n_P)=\kappa/(2\sqrt{n_P})$ with $\kappa=K/(4\sqrt{n_P})$. A gauge
transformation conjugates every plaquette holonomy and leaves $\delta(U_p,
I)$ unchanged, so the field in the tree gauge is a completion of its own
exterior with this property.
\end{proof}

So under every exterior of a box, the windows of a fixed number of blocks
on which Corollary~\ref{cor:calmexterior} applies fill all but at most
$256m\varepsilon l^4$ of the positions, a fraction of about $4096m\varepsilon$. The bound is useful only when
$\beta_W\rho^2\varepsilon$ is large, that is for windows of bounded size,
and the next proposition shows that this restriction cannot be removed.

\begin{proposition}\label{prop:calmrare}
Let $G=\SU(2)$, $\beta_W\ge1$ and $0<\rho'\le1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Conditionally on all links but one link of a plaquette $p_0$, the
event $\delta(U_{p_0},I)\le\rho'$ has probability at most $14(\beta_W
\rho'^2)^{3/2}$ under the Wilson measure.
\item Let $W$ be a set of blocks with $W^+\ne W$, $0<K\le10^{-8}$ and
$\kappa=K/(4\sqrt{n_P})$. Under the Wilson measure in the tree gauge, the
exterior of $W$ has a completion as in Corollary~\ref{cor:calmexterior} with
probability at most $7\cdot10^{-32}\beta_W^{3/2}|W|^{-3}$, and
$\varepsilon''_W(\kappa^2/2,\beta_W/4)<1$ only if $\beta_W>10^{24}|W|^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) As in the proof of Proposition~\ref{prop:manydefects}, the holonomy of
$p_0$ has a conditional density proportional to $e^{\kappa'h\cdot u}$ with
$0\le\kappa'\le6\beta_W$ and $|h|=1$, and the probability of a cap about $I$
is largest at $h=I$, $\kappa'=6\beta_W$. Since $\delta(u,I)=2\sqrt2\sin(
\angle u/2)$ and $\sin x\ge2x/\pi$ on $[0,\frac\pi2]$, the event forces
$\angle U_{p_0}\le\theta=\pi\rho'/(2\sqrt2)$. With $\cos t-1\ge-t^2/2$ and
$\sin t\ge2t/\pi$ on $[0,\frac\pi2]$,
\begin{multline*}
\int_0^\pi e^{6\beta_W(\cos t-1)}\sin^2t\,dt\\
\ge\frac4{\pi^2}\int_0^{\pi/2}e^{-3\beta_Wt^2}t^2\,dt\ge\frac{4\cdot0.44}
{\pi^2(3\beta_W)^{3/2}},
\end{multline*}
because the integral of $e^{-s^2}s^2$ over $[0,\pi\sqrt3/2]$ exceeds $0.44$.
The integral of $e^{6\beta_W(\cos t-1)}\sin^2t$ over $[0,\theta]$ is at
most $\theta^3/3$, so the ratio is at most
$9.72(\beta_W\theta^2)^{3/2}$, and $(\pi/(2\sqrt2))^3<1.371$.

(ii) Take $y'\in W^+\setminus W$ and a plaquette $p_0$ inside $B(y')$. Its
links have their base in $B(y')$, so none lies in $A_W$, and every
completion of the exterior agrees with the field on $p_0$. A completion as in
Corollary~\ref{cor:calmexterior} therefore needs $\delta(U_{p_0},I)\le
\kappa/(2\sqrt{n_P})=K/(8n_P)$. This event is gauge invariant, so its
probability is the same without gauge fixing, and by (i) it is at most
$14(\beta_WK^2/(64n_P^2))^{3/2}$. Each link of $A_W$ lies in six plaquettes
and a plaquette contains at most four of them, so $n_P\ge73.5|W|$, and
$14\cdot10^{-24}/(512\cdot73.5^3)<7\cdot10^{-32}$. Finally,
$\varepsilon''_W(\kappa^2/2,\lambda)<1$ means $\frac38\lambda\kappa^2>49|W|
\ln(3.45\cdot10^{11}n_P^6/K^6)$, and with $\lambda=\beta_W/4$, $\kappa^2=
K^2/(16n_P)$, $n_P\ge73.5|W|$ and $K\le10^{-8}$ the logarithm exceeds $162.8$,
so $\beta_W>512\cdot49\cdot73.5\cdot162.8\cdot10^{16}|W|^2/3>10^{24}|W|^2$.
\end{proof}

Along the tuning $\beta_W\sim b\log(1/a)$, a cube of fixed physical side $r$
has $|W|=(r/2a)^4$ blocks, so both bounds of (ii) fail for small $a$: on such
a cube the exterior has no calm completion with probability tending to one,
and the fibre estimates of Sec.~\ref{ssec:smallfibres} are vacuous there.
Their entropy factors are powers of $|W|$, so they are estimates for windows
of bounded size, which Corollary~\ref{cor:localcalm} places at almost every
position under every exterior. The exteriors with no calm completion and the
rare fibres of Corollary~\ref{cor:calmexterior} are thus the typical case at
the physical scale and not an exceptional one. The cube condition (D) needs
estimates on the whole cube that are uniform in $|W|$, with the windows that
are not calm split off as in Ba{\l}aban's analysis~\cite{Bal89b}, and that
remains open.

\subsection{Conditioning on a fixed large-field set}\label{ssec:fixedset}

The estimates of Sec.~\ref{ssec:largefields} are statements about the
Wilson measure on the torus. The cube condition (D) takes a supremum over
exteriors, and three facts about conditional laws hold under every
exterior; the setting is that of a Gibbs field whose potential is itself
random, the uniqueness theory of which goes back to Bassalygo and
Dobrushin~\cite{BD86}. The first bounds the excess of the action over its minimum in a
box, with no reflection positivity and no torus. The second says that
restricting a single-link law to a fixed set, however irregular, leaves its
Kantorovich response to the neighbouring links bounded by a constant times
$\beta_W$. The third turns the one-point rarity of a bad set into closeness
of any two Gibbs measures, at order of that rarity, and shows at the same
time why one-point rarity gives closeness and not decay.

\begin{lemma}[excess action]\label{lem:excess}
Let $G=\SU(2)$, let $\Lambda$ be a set of $N$ links of $\Z^4$ and fix the
links outside $\Lambda$. Let $P_\Lambda$ be the plaquettes that contain a
link of $\Lambda$, $S_\Lambda=\sum_{p\in P_\Lambda}s_p$, and $S_{\min}$ the
minimum of $S_\Lambda$ over the links of $\Lambda$. For every $E>0$, under
the Wilson measure conditioned on the links outside $\Lambda$,
\[
\Pr\bigl(S_\Lambda\ge S_{\min}+E\bigr)\le\Bigl(\frac{3\pi^3}{8r^3}\Bigr)^N
e^{-\beta_WE/2},
\]
where $r=\min\{E/(6\pi N),\pi/2\}$.
\end{lemma}

\begin{proof}
The plaquettes that contain no link of $\Lambda$ do not depend on the
links of $\Lambda$, so the conditional law has density $Z^{-1}e^{-\beta_W
S_\Lambda}$ with respect to the product of Haar measures on $\Lambda$. The
unnormalised mass of the event is at most $e^{-\beta_W(S_{\min}+E)}$. For
the lower bound on $Z$, let $U^*$ be a minimiser, which exists by
compactness. If a link of a plaquette $p$ moves by geodesic distance $t$,
the angle $\delta(U_p,I)\in[0,\pi]$ moves by at most $t$, by bi-invariance,
so $s_p=\frac14\delta(U_p,I)^2$ moves by at most $\frac14\,t\cdot2\pi=
\frac\pi2t$. Each link lies in six plaquettes. If every link of $\Lambda$
lies within distance $r$ of its value in $U^*$, then $S_\Lambda\le S_{\min}
+6\cdot\frac\pi2rN\le S_{\min}+E/2$. The Haar measure of a geodesic ball of
radius $r\le\pi/2$ is $\frac2\pi\int_0^r\sin^2t\,dt\ge8r^3/(3\pi^3)$, by
$\sin t\ge2t/\pi$. Hence $Z\ge(8r^3/3\pi^3)^Ne^{-\beta_W(S_{\min}+E/2)}$,
and the quotient of the two bounds is the claim.
\end{proof}

The constant depends on $N$ and $E$ alone, so excess action is rare under
every exterior, at a cost that is exponential in $N$. The minimum itself is
a function of the exterior, and the lemma says nothing about the size of
its plaquettes: it controls the fluctuation of the field about the
configuration the exterior forces, not that configuration.

\begin{lemma}[restriction to a fixed set]\label{lem:fixedset}
Let $G=\SU(2)$, let $e$ be a link and let $h\ge0$ be an integrable function
on $G$ with $\int h\,dU>0$ that does not depend on the other links. For a
configuration $\sigma$ of the other links let $\gamma^h_e(\cdot\mid\sigma)$
be the law on $G$ with density proportional to $e^{-\beta_WS}h$. If
$\sigma$ and $\sigma'$ differ only at a link $e'\ne e$, then
\[
W_1\bigl(\gamma^h_e(\cdot\mid\sigma),\gamma^h_e(\cdot\mid\sigma')\bigr)\le
\frac{\pi^2}8\,\beta_W\,\delta(\sigma_{e'},\sigma'_{e'}),
\]
and the two laws coincide unless $e$ and $e'$ lie in a common plaquette.
\end{lemma}

\begin{proof}
Only the plaquettes containing $e$ enter the law, and two distinct links of
$\Z^4$ lie in at most one common plaquette $p_0$; if there is none the
laws are equal. Otherwise move $\sigma_{e'}$ along a unit-speed geodesic
$U(t)$, $0\le t\le T=\delta(\sigma_{e'},\sigma'_{e'})$, and let $\gamma_t$
be the corresponding law. The function $t\mapsto s_{p_0}$ has $|\frac d{dt}
s_{p_0}|\le\frac\pi2$ as in the proof of Lemma~\ref{lem:excess}, and the
derivative $\dot s_{p_0}$ is a function of $U_e$ with oscillation at most
$\pi$. For a $1$-Lipschitz $f$ on $G$, which has oscillation at most the
diameter $\pi$, $\frac d{dt}\gamma_t(f)=-\beta_W\Cov_{\gamma_t}(f,\dot
s_{p_0})$ because $h$ does not depend on $t$, and $|\Cov(f,\dot s_{p_0})|
\le\sqrt{\Var f\,\Var\dot s_{p_0}}\le\frac\pi2\cdot\frac\pi4$. Integrating
over $t$ and taking the supremum over $f$ gives the bound.
\end{proof}

When $h$ is the indicator of a set $C$ the lemma says that conditioning a
link to lie in $C$ costs nothing in its response, however small or
irregular $C$ is, as long as $C$ is fixed. The responses that are not
bounded are those to a set that moves with the neighbours, such as the
intersection of balls centred at them; this is the difference between
conditioning on a fixed set of bad links and conditioning on a plaquette
being large.

\begin{proposition}[one-point rarity]\label{prop:onepoint}
Let $\mathcal A$ be a set of links, $D$ the diameter of $G$, and
$\gamma_e$, $e\in\mathcal A$, single-link kernels with
\[
W_1\bigl(\gamma_e(\cdot\mid\sigma),\gamma_e(\cdot\mid\sigma')\bigr)\le
\sum_{e'}c_{ee'}(\sigma,\sigma')\,\delta(\sigma_{e'},\sigma'_{e'})
\]
for all $\sigma,\sigma'$. Let $\sigma\mapsto B(\sigma)\subset\mathcal A$ be
measurable, and suppose there are constants $a_{ee'},A_{ee'}\ge0$ with
$c_{ee'}(\sigma,\sigma')\le a_{ee'}$ whenever $e\notin B(\sigma)\cup
B(\sigma')$, $c_{ee'}\le A_{ee'}$ always, $\sup_e\sum_{e'}a_{ee'}\le\theta<1$
and $\sup_e\sum_{e'}A_{ee'}\le\bar A$. If $\mu_1,\mu_2$ are invariant
under every $\gamma_e$ and $\mu_i(e\in B)\le q$ for every $e$ and
$i=1,2$, there is a coupling of $\mu_1$ and $\mu_2$ with
\[
\sup_{e\in\mathcal A}\E\,\delta(\sigma_e,\sigma'_e)\le\frac{2\bar ADq}
{1-\theta}.
\]
In particular $|\mu_1(F)-\mu_2(F)|\le L_F|S_F|\,2\bar ADq/(1-\theta)$ for
every $F$ with support $S_F$ that is $L_F$-Lipschitz in each link.
\end{proposition}

\begin{proof}
Fix $b_0\in\mathcal A$, $\lambda>0$, and let $w_b=e^{-\lambda|b-b_0|}$,
which is summable. As in the proof of Lemma~\ref{lem:comparison} the
functional $\Psi(\pi)=\sum_bw_b\E_\pi\delta(\sigma_b,\sigma'_b)$ has a
minimiser $\pi^*$ among the couplings, and replacing the pair at one link
$e$ by a sample of an optimal coupling of $\gamma_e(\cdot\mid\sigma)$ and
$\gamma_e(\cdot\mid\sigma')$ gives a coupling again. Only the term at $e$
changes, so minimality gives, with $\varrho(e)=\E_{\pi^*}\delta(\sigma_e,
\sigma'_e)$,
\[
\varrho(e)\le\E_{\pi^*}\sum_{e'}c_{ee'}(\sigma,\sigma')\,\delta(\sigma_{e'},
\sigma'_{e'})
\]
for every $e$, with no weight left. On the event that $e$ is good in both
configurations the coefficients are at most $a_{ee'}$; on its complement,
whose probability is at most $\mu_1(e\in B)+\mu_2(e\in B)\le2q$, they are
at most $A_{ee'}$ and every distance is at most $D$. Hence $\varrho(e)\le
\theta\sup\varrho+2\bar ADq$, and $\sup\varrho\le D$ is finite, which gives
the bound. The last statement follows by writing $F(\sigma)-F(\sigma')$ as
a telescopic sum over the links of $S_F$.
\end{proof}

The proposition is approximate uniqueness: all Gibbs measures of the
specification lie within $2\bar ADq/(1-\theta)$ of each other, link by
link. It is not decay. Its proof sees the bad set only through the
one-point probabilities $q$, and the term $2\bar ADq$ does not shrink with
the distance from the region where $\mu_1$ and $\mu_2$ are allowed to
differ. The bound $D$ on the distance at a bad link is not what causes
this: replacing it by H\"older's inequality gives $\varrho\le\theta\varrho
+\bar A(qD)^{1/p}\varrho^{1/p'}$, a recursion with the positive fixed point
$\varrho^*$ of order $\bar A^pqD/(1-\theta)^p$. To obtain decay the bad set
has to be held fixed while the comparison runs, as in the disagreement
percolation of van den Berg and Maes~\cite{vdBM94}, where the two
configurations are coupled link by link and the disagreement has to
percolate through the bad set; the price is that the laws conditioned on
that set, not the Wilson measure, then have to satisfy the fibre estimates
of Sec.~\ref{ssec:smallfibres}.

\subsection{Rarity of coarse defects}\label{ssec:coarse}

Theorem~\ref{thm:defects} makes a large plaquette rare at the lattice
scale. The cube condition (D) concerns a cube of fixed physical side, which
along the tuning spans $m\sim\beta_W/b$ scales, and it needs the analogue
of that rarity for the curvature of the block averages at every one of
them. This subsection isolates the two sides of that question. On the
energy side, the coarse curvature of a field is bounded by its action
uniformly in the scale, for linear fields and for group-valued fields in a
torus. On the entropy side, the chessboard estimate applies to coarse
events, and it is the normalisation of Lemma~\ref{lem:wilsonZ}, not the
energy, that makes it useless beyond $O(\log\beta_W)$ scales. A right
translation of the Haar measures gives rarity at every scale and under
every exterior, with a rate governed by the second variation of the action
along a fixed direction; for the abelian theory that second variation is
the energy of the direction, while for $\SU(2)$ it grows like $4^k$ at
scale $k$, and the growth is produced by the gauge orbit of the vacuum.

Throughout, $\Lambda_L$ is the torus of side $L=2^m$, the scale $k$
satisfies $2^{k+2}\le L$, and the lattice of spacing $2^k$ is the torus
$\Lambda_{L'}$ with $L'=L/2^k\ge4$. For a real field $\varphi$ on the links,
$d\varphi$ is its curvature, $d^{\mathsf T}$ the adjoint of $d$, and
$\Delta=d^{\mathsf T}d+dd^{\mathsf T}$, which acts on each component of a
field as the lattice Laplacian $(\Delta f)(x)=8f(x)-\sum_{\pm\nu}f(x\pm
e_\nu)$. The Green function $G_{L'}$ of $\Lambda_{L'}$ is the function of
mean zero with $\Delta G_{L'}=\delta_0-L'^{-4}$; it is invariant under the
permutations and sign changes of the coordinates, and applied to each
component it inverts $\Delta$ on fields whose components have mean zero.
It commutes with $d$, $d^{\mathsf T}$ and the translations.

\begin{lemma}[energy of a coarse defect]\label{lem:coarseenergy}
Let $P$ be a plaquette of the lattice of spacing $2^k$ and $J_{k,P}$ the
field with $(d_kV^{(k)}(\varphi))_P=\ip{\varphi}{J_{k,P}}$ for every field
$\varphi$ on $\Lambda_L$, given by Lemma~\ref{lem:straightpaths}(i). Then
$d^{\mathsf T}J_{k,P}=0$, every field $\varphi$ satisfies
\[
(d_kV^{(k)}(\varphi))_P^2\le\gamma_k\,Q(\varphi),
\]
where
\[
\gamma_k=\ip{J_{k,P}}{G_LJ_{k,P}}=\sup_\varphi\frac{(d_kV^{(k)}(
\varphi))_P^2}{Q(\varphi)},
\]
and $\frac1{432}\le\gamma_k\le\frac12$ for every $k$. In particular
$Q(\varphi)\ge2r^2$ whenever $|(d_kV^{(k)}(\varphi))_P|\ge r$, at every
scale.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:straightpaths}(ii) shows that $V^{(k)}(dh)$ is the
gradient of $\bar h$ on the coarse lattice for every function $h$ on
sites, so $\ip{dh}{J}=0$, the curvature of a gradient vanishing, and
$d^{\mathsf T}J=0$; $J$ is supported on the links of directions $\mu$,
$\nu$ of the plane of $P$, and its component in each direction has mean
zero, the two sides of $P$ entering with opposite signs. Put $u=G_LJ$.
Then $\Delta u=J$, $d^{\mathsf T}u=G_Ld^{\mathsf T}J=0$, and for every
field $\varphi$
\begin{multline*}
\ip{\varphi}{J}=\ip{\varphi}{\Delta u}=\ip{d\varphi}{du}+\ip{d^{\mathsf T}
\varphi}{d^{\mathsf T}u}\\
=\ip{d\varphi}{du}\le\sqrt{Q(\varphi)Q(u)},
\end{multline*}
with $Q(u)=\ip{u}{d^{\mathsf T}du}=\ip{u}{\Delta u}=\ip{u}{J}=\gamma_k$,
and equality at $\varphi=u$. This proves the inequality and the
characterisation of $\gamma_k$ as a supremum.

For the upper bound, by Proposition~\ref{prop:effective}(i), whose proof
is a local identity, $Q_k(V^{(k)}(\varphi))\le Q(\varphi)$ for every field,
so $\gamma_k$ is at most the supremum of $(d_kw)_P^2/Q_k(w)$
over the fields $w$ of $\Lambda_{L'}$. The argument of the first paragraph
on $\Lambda_{L'}$, with $j=d_k^{\mathsf T}e_P$ the field equal to $\pm1$ on
the four sides of $P$, identifies that supremum with $\ip{j}{G_{L'}j}$. The
two sides of $P$ in the direction $\mu$ are the links $(y,\mu)$ and
$(y+e_\nu,\mu)$ with opposite signs, so
\begin{multline*}
\ip{j}{G_{L'}j}=4G_{L'}(0)-2G_{L'}(e_\nu)-2G_{L'}(e_\mu)\\
=4\bigl(G_{L'}(0)-G_{L'}(e_1)\bigr)=\tfrac12\bigl(1-L'^{-4}\bigr),
\end{multline*}
by $(\Delta G_{L'})(0)=8G_{L'}(0)-8G_{L'}(e_1)=1-L'^{-4}$ and the symmetry
of $G_{L'}$.

For the lower bound take $P$ at $y=0$ in the plane $\{1,2\}$, write
$L_k=2^k$, and let $f$ be the function on $\Z/L\Z$ with $f(s)=s/L_k$ for
$0\le s\le L_k$, $f(s)=1$ for $L_k\le s\le2L_k$, $f(s)=1-(s-2L_k)/L_k$ for
$2L_k\le s\le3L_k$ and $f=0$ elsewhere; let $g$ be the indicator of
$[0,2L_k)$; and let $h(s)=(1-\dist(s,[0,L_k))/L_k)_+$. Put $\varphi_{(x,2)}
=L_k^{-1}f(x_1)g(x_2)h(x_3)h(x_4)$ and $\varphi=0$ on the other links;
all supports fit in the torus since $4L_k\le L$. By
Lemma~\ref{lem:straightpaths}(i), $V^{(k)}_{y,2}(\varphi)=L_k^{-4}\sum_{x
\in B_k(y)}\sum_{t<L_k}\varphi_{(x+te_2,2)}$, and for $y=0$ and $y=e_1$ the
factors $g$ and $h$ equal $1$ on the ranges that occur, so $V^{(k)}_{0,2}(
\varphi)=\bar f(0)$ and $V^{(k)}_{e_1,2}(\varphi)=\bar f(1)$, the means of
$f$ over $[0,L_k)$ and $[L_k,2L_k)$, which are $(L_k-1)/(2L_k)$ and $1$.
Hence $(d_kV^{(k)}(\varphi))_P=\bar f(1)-\bar f(0)=(L_k+1)/(2L_k)\ge
\frac12$. The curvature of $\varphi$ lives on the plaquettes of the planes
$\{1,2\}$, $\{2,3\}$, $\{2,4\}$, and $g$ is never differenced, so
\begin{multline*}
Q(\varphi)=L_k^{-2}\bigl(\|\nabla f\|^2\|g\|^2\|h\|^4+2\|f\|^2\|g\|^2\|
\nabla h\|^2\|h\|^2\bigr)\\
\le L_k^{-2}\Bigl(\frac2{L_k}2L_k(3L_k)^2+2\cdot3L_k\cdot2L_k\frac2{L_k}
3L_k\Bigr),
\end{multline*}
where $\nabla$ is the forward difference: $f$ and $h$ change by $1/L_k$ on
$2L_k$ steps and by nothing elsewhere, and $f^2$, $g^2$, $h^2$ have sums at
most $3L_k$, $2L_k$, $3L_k$. So $Q(\varphi)\le108$, and $\gamma_k\ge\frac14/108$.
\end{proof}

The fields $J_{k,P}$ are smeared current loops: by
Lemma~\ref{lem:straightpaths}(i) each side of $P$ contributes $\pm L_k^{-4}
c(s)$ on the $L_k^3(2L_k-1)$ links of its direction whose transverse
coordinates lie in the block and whose longitudinal coordinate $s$ ranges
over $[0,2L_k-2]$, with the tent $c(s)=\min\{s+1,L_k,2L_k-1-s\}$. A bare
holonomy around a loop of $n$ links forces action only of order $r^2/n$,
since the loop can be thickened to a tube of any radius; the block average
smears the loop over a four-dimensional region, and this is why its energy
does not decrease with the scale. The lemma is the quadratic part of
Theorem~\ref{thm:effectiveupper}, seen from one coarse plaquette. The
same scale invariance holds for group-valued fields in a torus.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.42,>={Stealth[length=2mm]}]
\fill[blue!18] (0,0) rectangle (7,4);
\fill[blue!18] (0,4) rectangle (7,8);
\fill[red!18,opacity=0.7] (0,0) rectangle (4,7);
\fill[red!18,opacity=0.7] (4,0) rectangle (8,7);
\draw[very thick] (0,0) rectangle (4,4);
\node at (2,2) {$P$};
\draw[->,thick] (0.3,-0.9) -- (6.7,-0.9); \node[below] at (3.5,-0.9) {\footnotesize $+$, side $(y,1)$};
\draw[<-,thick] (0.3,8.9) -- (6.7,8.9); \node[above] at (3.5,8.9) {\footnotesize $-$, side $(y+e_2,1)$};
\draw[<-,thick] (-0.9,0.3) -- (-0.9,6.7); \node[left,rotate=90,anchor=south] at (-1.0,3.5) {\footnotesize $-$, side $(y,2)$};
\draw[->,thick] (8.9,0.3) -- (8.9,6.7); \node[right,rotate=-90,anchor=south] at (9.0,3.5) {\footnotesize $+$, side $(y+e_1,2)$};
\draw[gray,dashed] (0,0) grid[step=4] (8,8);
\end{tikzpicture}
\hspace{1em}
\begin{tikzpicture}[scale=0.42,>={Stealth[length=2mm]}]
\draw[->] (-0.5,0) -- (7.5,0) node[right] {\footnotesize $s$};
\draw[->] (0,-0.5) -- (0,4.8) node[above] {\footnotesize $c(s)$};
\draw[thick,blue!60!black] (0,1) -- (3,4) -- (6,1);
\foreach \s/\c in {0/1,1/2,2/3,3/4,4/3,5/2,6/1} \fill[blue!60!black] (\s,\c) circle (3pt);
\draw[dotted] (3,0) -- (3,4) node[pos=0,below] {\footnotesize $L_k-1$};
\draw[dotted] (6,0) -- (6,1) node[pos=0,below] {\footnotesize $2L_k-2$};
\draw[dotted] (0,4) -- (3,4) node[pos=0,left] {\footnotesize $L_k$};
\end{tikzpicture}
\caption{The smeared current loop $J_{k,P}$ of Lemma~\ref{lem:coarseenergy}
in the plane of $P$, drawn for $L_k=4$. Left: each side of the coarse
plaquette $P$ (thick square) contributes a current of its own direction on
the links of a slab of transverse size $L_k^3$ and length $2L_k-1$ (blue for
the direction $1$, red for the direction $2$), with the signs of the four
sides; the slabs of opposite sides are disjoint and the two directions are
carried by different links. Right: the longitudinal profile $L_k^4J=\pm c(s)$
on a slab, the tent $c(s)=\min\{s+1,L_k,2L_k-1-s\}$, which counts the
straight paths of Lemma~\ref{lem:straightpaths}(i) through the link at
position $s$. The current is divergence free and its energy
$\gamma_k=\ip{J_{k,P}}{G_LJ_{k,P}}$ lies in $[\frac1{432},\frac12]$ at every
scale.}
\label{fig:smearedloop}
\end{figure}

\begin{proposition}[energy of a coarse defect, torus-valued fields]
\label{prop:torusenergy}
Let $U$ be an $S$-valued field in the tree gauge on $\Lambda_L$, as in
Theorem~\ref{thm:torusscales}, and let $P$ be a plaquette of the lattice
of spacing $2^k$ with $\delta(V^{\sharp,k}(U)_P,I)\ge r$. Then
\[
Q(U)\ge\min\Bigl\{\frac{r^2}{1.001},\frac1{144.2}\Bigr\}\ge\frac{r^2}
{1154}.
\]
\end{proposition}

\begin{proof}
If some plaquette has $\delta(U_p,I)>1=\rho_G$ then $Q(U)>1\ge r^2/8$,
since $r\le\operatorname{diam}\SU(2)=2\sqrt2$. Otherwise every $\Theta_p$
is defined, and for $\Theta_p=\theta_pJ_p$ with $J_p^2=-I$ one has
$\lVert\Theta_p\rVert^2=2\theta_p^2$ and $\delta(U_p,I)^2=8\sin^2(\theta_p
/2)$, so $\lVert\Theta_p\rVert^2\le1.001\,\delta(U_p,I)^2$ when $\theta_p
\le1/(12\sqrt2)$, that is when $\lVert\Theta_p\rVert\le\eta_G=\frac1{12}$.
Let $j_*$ be the least $j\le k$ with $\max_P\lVert\Theta^{(j)}_P\rVert>
\eta_G$, if there is one. If there is none, \eqref{eq:torushyp} holds for
every $j<k$, and Theorem~\ref{thm:torusscales} gives $r^2\le\delta(V^{
\sharp,k}(U)_P,I)^2\le Q_k(V^{\sharp,k}(U))\le1.001\,Q(U)$. If $j_*=0$,
some plaquette has $\theta_p>1/(12\sqrt2)$ and $Q(U)\ge8\sin^2(\theta_p/2)
\ge1/144.1$. If $1\le j_*\le k$, \eqref{eq:torushyp} holds for $j<j_*$, so
Theorem~\ref{thm:torusscales} at the scale $j_*$ shows that $\Theta^{(j_*)}$
is defined and $\sum_P\lVert\Theta^{(j_*)}_P\rVert^2\le\sum_p\lVert\Theta_p
\rVert^2\le1.001\,Q(U)$, every fine plaquette having $\lVert\Theta_p\rVert
\le\eta_G$; one term of the left side exceeds $1/144$, so $Q(U)\ge1/144.2$.
\end{proof}

The $S$-valued fields form a null set for the Wilson measure, and for
general $\SU(2)$ fields Theorem~\ref{thm:smallscales} controls the
cut-off average only while $\sum_j\eta_j$ stays small; whether a bound of
the form $Q(U)\ge c\,r^2$, uniform in $k$, holds for every $\SU(2)$ field is
not known. The next proposition shows that, whatever the energy of a
coarse defect, the chessboard estimate cannot use it beyond a bounded
number of scales.

\begin{proposition}[chessboard for coarse events]\label{prop:coarsechess}
Let $\beta_W\ge1$, let $b=2^j$ with $2b\mid L$, and let $E$ be an event
determined by the links of the closed cube $[0,b]^4$ on which the action
of the plaquettes of that cube is at least $A$. For $z\in(b\Z/L\Z)^4$ let
$E_z$ be the event obtained from $E$ by the reflections that carry $[0,b]^4$
to $z+[0,b]^4$. Then for every set $Z$ of such $z$,
\[
\mu_L\Bigl(\,\bigcap_{z\in Z}E_z\Bigr)\le\exp\Bigl(|Z|\Bigl(6b^4(\log\beta_W
+C_0)-\frac{\beta_WA}4\Bigr)\Bigr).
\]
\end{proposition}

\begin{proof}
As in the proof of Theorem~\ref{thm:defects}, $\mu_L$ is reflection
positive in the hyperplanes through sites, and the chessboard estimate for
functions of the links of the closed blocks $z+[0,b]^4$, $z\in(b\Z/L\Z)^4$,
bounds the probability of $\bigcap_{z\in Z}E_z$ by that of $\bigcap_{z}E_z$
over all $(L/b)^4$ blocks, raised to the power $|Z|(b/L)^4$. Reflection
preserves the Haar measures and $\Tr U_p$, so on every $E_z$ the plaquettes
of the block $z+[0,b]^4$ carry action at least $A$. A plaquette lies in at
most four closed blocks, one for each choice of the two transverse
coordinates of the corner, so on the intersection $S\ge(L/b)^4A/4$, and the
event has unnormalised weight at most $e^{-\beta_W(L/b)^4A/4}$. Dividing by
$Z_L\ge e^{-6L^4(\log\beta_W+C_0)}$ of Lemma~\ref{lem:wilsonZ} and raising
to the power $|Z|(b/L)^4$ gives the bound.
\end{proof}

A plaquette of the lattice of spacing $2^k$ depends, by
Lemma~\ref{lem:localstep} applied at each step, on the fine links of a cube
of side $2^{k+2}-4$, so the event that it carries a large cut-off average is of
the kind in the proposition with $b=2^{k+2}$. Whatever action $A$ that
event forces, the bound is below one only when $6\cdot16^{k+2}(\log\beta_W+
C_0)<\beta_WA/4$, that is $16^k\lesssim\beta_WA/\log\beta_W$. For the
events of Lemma~\ref{lem:coarseenergy} and
Proposition~\ref{prop:torusenergy}, $A$ is of the order of $r^2$ at every
scale, and the loss is entirely in the normalisation: the lower bound of
Lemma~\ref{lem:wilsonZ} charges the full fluctuation volume of the block,
$6b^4(\log\beta_W+C_0)$, against a defect whose energy does not grow with
the block. In the Gaussian theory the two fluctuation volumes, around the
defect and around the vacuum, are the same, and the following translation
argument transfers that cancellation to the group, under every exterior.

\begin{theorem}[Haar tilt]\label{thm:haartilt}
Let $G$ be $\SU(2)$ or $\U(1)$, let $\Lambda$ be a finite set of links,
either all links of $\Lambda_L$ or the inner links of a box $R\subset\Z^4$
whose other links are fixed, and let $\mu$ be the law with density
$Z^{-1}e^{-\beta_WS}$ with respect to the product of the Haar measures on
$\Lambda$, where $S=\sum_ps_p$ runs over the plaquettes meeting $\Lambda$
and $s_p=1-\frac1N\ReTr U_p$. For $r=(r_e)_{e\in\Lambda}$ with $r_e\in\g$
and $\rho_e=\|r_e\|_{\rm op}$ put $U^t_e=U_ee^{tr_e}$,
\[
D_rS(U)=\partial_tS(U^t)\big|_{t=0},\qquad K_r=\sup_U\partial_t^2S(U^t)
\big|_{t=0}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $K_r\le\sum_p\bigl(\sum_{e\subset p,\,e\in\Lambda}\rho_e\bigr)^2\le
24\sum_{e\in\Lambda}\rho_e^2$. For $G=\U(1)$ and $r_e=ia_e$ with $a_e\in\R$,
$K_r\le Q(a)=\sum_p(da)_p^2$.
\item $\E_\mu e^{\beta_WtD_rS}\le e^{\beta_Wt^2K_r/2}$ for every $t\in\R$.
\item For every $x>0$, uniformly in the fixed links,
\[
\mu(D_rS\ge x)\le e^{-\beta_Wx^2/(2K_r)},\qquad\mu(D_rS\le-x)\le
e^{-\beta_Wx^2/(2K_r)}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Order the links of a plaquette $p$ as traversed, so that $U_p=g_1^{
\epsilon_1}\cdots g_4^{\epsilon_4}$ with $\epsilon_i=\pm1$. Since $ge^{tr}
=e^{t\operatorname{Ad}(g)r}g$ and $(ge^{tr})^{-1}=e^{-tr}g^{-1}$, moving
the exponentials to the left gives $U_p(t)=e^{t\tilde a_1}\cdots e^{t\tilde
a_4}U_p$ with $\tilde a_i=\pm\operatorname{Ad}(h_i)r_{e_i}$ for unitary
$h_i$, so $\|\tilde a_i\|_{\rm op}=\rho_{e_i}$, and $\tilde a_i=0$ if
$e_i\notin\Lambda$. Then
\[
\partial_t^2\Tr U_p(t)\big|_{t=0}=\Tr\Bigl[\Bigl(\sum_i\tilde a_i^2+2\sum_{
i<j}\tilde a_i\tilde a_j\Bigr)U_p\Bigr],
\]
and $|\Tr(XU)|\le N\|X\|_{\rm op}$ for unitary $U$, so $|\partial_t^2s_p|
\le(\sum_i\rho_{e_i})^2\le4\sum_{e\subset p}\rho_e^2$; each link lies in
six plaquettes. The second derivative at any other $t$ is the one at $0$
for the field $U^t$, so the bound holds for $K_r$. For $\U(1)$ all factors
commute, $U_p(t)=e^{it(da)_p}U_p$ and $\partial_t^2s_p=(da)_p^2\ReTr U_p
\le(da)_p^2$.

(ii) Right multiplication by the fixed element $e^{-tr_e}$ preserves the
Haar measure of each link of $\Lambda$, so
\[
\int e^{-\beta_WS(Ue^{-tr})}\prod_{e\in\Lambda}dU_e=Z,
\]
that is, $\E_\mu e^{-\beta_W[S(Ue^{-tr})-S(U)]}=1$.
Taylor's formula along $s\mapsto Ue^{-sr}$ with the Lagrange remainder
gives
\begin{multline*}
S(Ue^{-tr})-S(U)=-tD_rS(U)+\tfrac{t^2}2\partial_s^2S(Ue^{-sr})\big|_{s=s_*}\\
\le-tD_rS(U)+\tfrac{t^2}2K_r,
\end{multline*}
the second derivative being even in $r$. Hence
\[
\E_\mu e^{\beta_WtD_rS-\beta_Wt^2K_r/2}\le1.
\]

(iii) By Chebyshev's inequality and (ii), $\mu(D_rS\ge x)\le e^{-\beta_Wtx
+\beta_Wt^2K_r/2}$ for $t>0$; take $t=x/K_r$. The lower tail is the upper
tail for $-r$. Nothing depends on the fixed links.
\end{proof}

The map $U\mapsto Ue^{-tr}$ is the group version of a translation of the
Gaussian field; its Jacobian is one, and no smallness of the field enters.
The observable $D_rS$ is the component of the force along $r$: at a
plaquette, $\partial_ts_p=-\frac1N\ReTr\bigl((\sum_i\tilde a_i)U_p\bigr)$,
the covariant derivative of $r$ in the background $U$ paired with the
sine part of $U_p$. For the abelian theory the second variation is the
energy of the direction, and the theorem gives the rarity of coarse
defects at every scale.

\begin{corollary}[abelian theory]\label{cor:abeliancoarse}
Let $G=\U(1)$, let $\mu_L$ be its Wilson measure on $\Lambda_L$,
$U_e=e^{i\theta_e}$, $\theta_p=(d\theta)_p$ the angle of
$U_p$ in $(-\pi,\pi]$, and let $a=G_LJ_{k,P}$ be the minimiser of
Lemma~\ref{lem:coarseenergy}. For every $k$, every plaquette $P$ of the
lattice of spacing $2^k$ and every $x>0$,
\[
\mu_L\Bigl(\sum_p\sin\theta_p\,(da)_p\ge x\Bigr)\le e^{-\beta_Wx^2}.
\]
Here $\sum_p\theta_p(da)_p=(d_kV^{(k)}(\theta))_P$ for every choice of
link angles $\theta_e$ with $(d\theta)_p\equiv\theta_p$ modulo $2\pi$, up
to $2\pi\sum_pn_p(da)_p$ with the integers $n_p=((d\theta)_p-\theta_p)/2\pi$.
Under a fixed exterior of a box, the same bound holds with $a$ replaced by
its restriction $\tilde a$ to the inner links and $x^2$ replaced by
$x^2/(2Q(\tilde a))$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:haartilt}(i) with $r_e=ia_e$, $K_r\le Q(a)=\gamma_k\le
\frac12$, and $D_rS=\sum_p\sin\theta_p(da)_p$ since $s_p(t)=1-\cos(\theta_p
+t(da)_p)$. Part (iii) gives the bound. For the identity,
$\sum_p(d\theta)_p(da)_p=\ip{\theta}{d^{\mathsf T}da}=\ip{\theta}{\Delta a}
=\ip{\theta}{J_{k,P}}$ because $d^{\mathsf T}a=0$. In a box the tilt acts
on the inner links only, and $K_r\le Q(\tilde a)$.
\end{proof}

For the abelian theory this is the statement that a smeared coarse flux of
size $x$ costs $\beta_Wx^2$ at every scale, uniformly in the exterior; the
four-dimensional abelian theory has no running coupling, and the bound is
consistent with its known behaviour at weak coupling~\cite{Gut80,FS82}. For
$\SU(2)$ the same tilt is available, but its second variation grows with
the scale.

\begin{proposition}[the gauge orbit of the vacuum]\label{prop:tiltgrowth}
Let $G=\SU(2)$ on $\Lambda_L$, $T\in\g$ with $\|T\|_{\rm op}=1$, $a=G_LJ_{
k,P}$ for a plaquette $P$ of the lattice of spacing $2^k$, and $r_e=a_eT$.
Then
\[
\Bigl(\sqrt{2\|a\|^2-\gamma_k}-\sqrt{\gamma_k}\Bigr)_+^2\le K_r\le24\|a\|^2
\]
and
\[
\|a\|^2\ge\frac{\gamma_k^2}{\|J_{k,P}\|^2}\ge\frac{4^k}{1492992},
\]
with $\gamma_k=\ip{J_{k,P}}{G_LJ_{k,P}}$ as in Lemma~\ref{lem:coarseenergy};
in particular $K_r\ge4^k/(3\cdot10^6)$ for $k\ge11$. The lower bound is attained,
up to the stated loss, at a pure gauge field, where $Q(U)=0$.
\end{proposition}

\begin{proof}
The upper bound is Theorem~\ref{thm:haartilt}(i). For the lower bound let
$U$ be the pure gauge field $U_e=h_xh_{x+e}^{-1}$ of a function $h$ on
sites with values in $\SU(2)$. The action is invariant under gauge
transformations and $U_ee^{tr_e}=h_x\exp(t\operatorname{Ad}(h_{x+e}^{-1})
r_e)h_{x+e}^{-1}$, so $S(Ue^{tr})=S(e^{tr'})$ with $r'_e=\operatorname{Ad}
(h_{x+e}^{-1})r_e$. At the identity field, $U_p(t)=\exp(tX_p+O(t^2))$ with
$X_p=(dr')_p$ the signed sum of the $r'_e$ around $p$, and $s_p=1-\cos\|
X_p(t)\|_{\rm op}$, so $\partial_t^2s_p|_{t=0}=\|(dr')_p\|_{\rm op}^2$ and
$K_r\ge\sum_p\|(dr')_p\|_{\rm op}^2$. Take $h_x=R^{x_2}$ with $R=i\sigma_1$
and $T=i\sigma_3$, which is well defined on the torus since $R^4=I$ and
$4\mid L$, and satisfies $\operatorname{Ad}(R)T=-T$. Then $r'_e=\epsilon_e
a_eT$ with $\epsilon_{(x,\mu)}=(-1)^{x_2}$ for $\mu\ne2$ and $\epsilon_{(x,
2)}=(-1)^{x_2+1}$, and $K_r\ge Q(\epsilon a)$. Since $J_{k,P}$ has
components only in the directions $1$, $2$ of the plane of $P$ and $G_L$
acts on each component, $a_3=a_4=0$; the reflection exchanging the
coordinates $1$ and $2$ carries the component $a_1$ to $-a_2$, so $\|a_1\|^2
=\|a_2\|^2=\frac12\|a\|^2$. On the plaquette at $x$ in the plane $\{1,2\}$
the signs give
\begin{multline*}
(d(\epsilon a))_p=(-1)^{x_2}\bigl[(a_{(x,1)}+a_{(x+e_2,1)})-(a_{(x+e_1,2)}
-a_{(x,2)})\bigr]\\
=(-1)^{x_2}\bigl[\sigma_x-v_x\bigr],
\end{multline*}
so that $Q(\epsilon a)\ge\|\sigma-v\|^2\ge(\|\sigma\|-\|v\|)_+^2$, with
$\|\sigma\|^2=4\|a_1\|^2-\|\nabla_2a_1\|^2$ and $\|v\|^2=\|\nabla_1a_2\|^2$,
where $\nabla_\nu$ is the forward difference in the direction $\nu$. All
directional differences together give $\sum_{\mu,\nu}\|\nabla_\nu a_\mu\|^2
=\ip{a}{\Delta a}=\ip{G_LJ}{J}=\gamma_k$, so $\|\sigma\|^2\ge2\|a\|^2-
\gamma_k$ and $\|v\|^2\le\gamma_k$, which is the lower bound. Finally
$\gamma_k=\ip{J}{a}\le\|J\|\|a\|$, and by Lemma~\ref{lem:straightpaths}(i)
each of the four sides of $P$ contributes $L_k^3$ rows of $2L_k-1$ links
with coefficients $L_k^{-4}c(s)$, $c\le L_k$, so $\|J\|^2\le4L_k^{-8}L_k^3
(2L_k-1)L_k^2\le8\cdot4^{-k}$; with $\gamma_k\ge\frac1{432}$ this gives
$\|a\|^2\ge4^k/(8\cdot432^2)$. For $k\ge11$ that is at least $2$, so
$2\|a\|^2-\gamma_k\ge7\gamma_k$ and $K_r\ge(1-7^{-1/2})^2\cdot\frac78\cdot
2\|a\|^2\ge0.67\|a\|^2\ge4^k/(3\cdot10^6)$.
\end{proof}

So for $\SU(2)$ the tilt of Theorem~\ref{thm:haartilt} proves the rarity
of the force component $D_rS$ at the rate $\beta_Wx^2/(2K_r)$, which is of
order $\beta_Wx^2/4^k$ at scale $k$, and not more: the supremum in $K_r$ is
reached on the gauge orbit of the vacuum, where the field has no action
and no curvature, because a fixed direction $r$ is not gauge covariant and
its covariant derivative in a pure gauge background is as large as $r$
itself. The natural repair is to transport the direction with the field,
$r_e\mapsto\operatorname{Ad}(h(U))r_e$. When the transport runs along a
forest, the translation still preserves the Haar measures; but the
residual gauge freedom of the forest then realises the field of the proof
on the links between the trees, and the constant is reached at zero action
in that gauge as well.

\begin{proposition}[covariant tilt on a forest]\label{prop:foresttilt}
Let $G=\SU(2)$, let $F$ be a set of links of $\Lambda_L$ without cycles,
with one root chosen in every component, and for a site $y$ let $h_y(U)$
be the ordered product of the link variables along the path in $F$ from
the root of its component to $y$, with $h_y=I$ at the roots. For $r=(r_e)$
with $r_e\in\g$ and $r_e=0$ on $F$ put
\[
\Phi_t(U)_e=U_e\exp\bigl(t\operatorname{Ad}(h_y(U)^{-1})r_e\bigr),\quad
y\ \text{the end point of }e,
\]
and $\Phi_t(U)_f=U_f$ for $f\in F$; let $D^F_rS(U)=\partial_tS(\Phi_tU)
|_{t=0}$ and
\[
K^F_r=\sup\bigl\{\partial_t^2S(\tilde Ue^{tr})\big|_{t=0}:\ \tilde U_f=I
\text{ for all }f\in F\bigr\}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Phi_t$ preserves the product of the Haar measures for every $t$.
\item $\E_\mu e^{\beta_WtD^F_rS}\le e^{\beta_Wt^2K^F_r/2}$ for every
$t\in\R$, and $\mu(\pm D^F_rS\ge x)\le e^{-\beta_Wx^2/(2K^F_r)}$ for every
$x>0$. $D^F_rS$ is invariant under the gauge transformations that are trivial at
the roots.
\item Let $F$ be one of the sixteen translates $F_o$ of the forest of
Definition~\ref{def:blockgauge}, with blocks $2y+o+\{0,1\}^4$, let
$a=G_LJ_{k,P}$ and $T$ be as in Proposition~\ref{prop:tiltgrowth}, and
let $r_e=a_eT$ on the links outside $F$. Then
\[
K^F_r\ge2\sum_{e\notin F}a_e^2,
\]
and the bound is reached on pure gauge fields, where $Q(U)=0$. For at
least one $o$ the right side is at least $\frac{29}{16}\|a\|^2\ge
\frac{29}{16}\cdot\frac{4^k}{1492992}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $\Gamma(U)=(U_F,\tilde U)$ with $\tilde U_e=h_x(U)U_eh_y(U)^{-1}$
for $e=(x,y)\notin F$. Given the variables on $F$, the map $U_e\mapsto
\tilde U_e$ is a left and a right translation by elements that depend only
on $U_F$, so $\Gamma$ is a bijection of the configuration space that preserves the
product of the Haar measures; this is the change of variables of
Lemma~\ref{lem:gaugefix}. Let $R_t$ multiply every coordinate $\tilde U_e$,
$e\notin F$, on the right by $e^{tr_e}$ and leave $U_F$ alone. Then
\[
(\Gamma^{-1}R_t\Gamma U)_e=h_x^{-1}\bigl(h_xU_eh_y^{-1}e^{tr_e}\bigr)h_y
=U_e\exp\bigl(t\operatorname{Ad}(h_y^{-1})r_e\bigr),
\]
so $\Phi_t=\Gamma^{-1}R_t\Gamma$ is a composition of three maps that
preserve the measure.

(ii) Since the action is gauge invariant, $S(\Phi_tU)=S(\tilde Ue^{tr})$,
and $\tilde Ue^{tr}$ again has trivial links on $F$. Taylor's formula
along $s\mapsto\Phi_{-s}U$ with the Lagrange remainder gives $S(\Phi_{-t}
U)-S(U)\le-tD^F_rS(U)+\frac{t^2}2K^F_r$, and $\int e^{-\beta_WS\circ\Phi_
{-t}}\,dU=Z$ by (i); the rest is the proof of Theorem~\ref{thm:haartilt}
(ii), (iii). Under a gauge transformation $g$ the transports change to
$g_oh_yg_y^{-1}$, with $o$ the root of the component of $y$, so $\tilde U$
is conjugated by the root values and $D^F_rS$ is unchanged when they are
trivial.

(iii) The tree links of $F_o$ join sites of one block, so a pure gauge
field $U=I^g$, $U_e=g_xg_{x+e}^{-1}$, with $g$ constant on the blocks has
trivial links on $F_o$, lies in the set of the supremum and has $Q(U)=0$.
By the proof of Proposition~\ref{prop:tiltgrowth}, $\partial_t^2S(Ue^{tr}
)|_{t=0}=\sum_p\|(dr')_p\|_{\rm op}^2$ with $r'_e=\operatorname{Ad}(g_{x+e}
^{-1})r_e$, the end point of $e$ taken. Since $a_3=a_4=0$, a plaquette $p$
at $x$ in a plane $\{\mu,\nu\}$ with $\mu\in\{1,2\}$ and $\nu\in\{3,4\}$
has at most two tilted sides, $e=(x,\mu)$ with end point $x+e_\mu$ and
$e'=(x+e_\nu,\mu)$ with end point $x+e_\mu+e_\nu$, and
\[
\|(dr')_p\|_{\rm op}^2=a_e^2+a_{e'}^2-2a_ea_{e'}\ip{\operatorname{Ad}(g_{x
+e_\mu}^{-1})T}{\operatorname{Ad}(g_{x+e_\mu+e_\nu}^{-1})T},
\]
with the inner product of $\g$ in which $\|T\|=1$ and $a_e=0$ on $F_o$.
When $(x-o)_\nu$ is odd the two end points lie in different blocks. Take
the block values $g_B$ independent with Haar law. The adjoint
representation of $\SU(2)$ is irreducible of dimension three, so
$\E\operatorname{Ad}(g_B)=0$, and the expectation of the inner product
vanishes. Every link $e=(x,\mu)\notin F_o$ with $\mu\in\{1,2\}$ is, for
each $\nu\in\{3,4\}$, a side of exactly one such plaquette, at $x$ if
$(x-o)_\nu$ is odd and at $x-e_\nu$ otherwise. Dropping the other
plaquettes, whose terms are nonnegative,
\[
\E_g\,\partial_t^2S(I^ge^{tr})\big|_{t=0}\ge\sum_{\nu\in\{3,4\}}\sum_{e
\notin F_o}a_e^2=2\sum_{e\notin F_o}a_e^2,
\]
and the supremum over the section is at least the expectation. A link
$(x,\mu)$ lies in $F_o$ for one of the sixteen offsets $o$ when $\mu=1$
and for two of them when $\mu=2$. Averaging over
$o$ and using $\|a_1\|^2=\|a_2\|^2=\frac12\|a\|^2$ from the proof of
Proposition~\ref{prop:tiltgrowth},
\[
\frac1{16}\sum_o\sum_{e\notin F_o}a_e^2=\frac{15}{16}\|a_1\|^2+\frac{14}{16}
\|a_2\|^2=\frac{29}{32}\|a\|^2,
\]
so one offset reaches $\frac{29}{32}\|a\|^2$; the last bound is the lower
bound for $\|a\|^2$ of that proposition.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{0.92\columnwidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=1.8mm]}]
\foreach \bx/\nm in {0/{B},3.6/{B'}} {
  \draw[fill=blue!6,rounded corners=2pt] (\bx,0) rectangle (\bx+2,2);
  \foreach \p in {(\bx+0.4,0.4),(\bx+1.6,0.4),(\bx+0.4,1.6),(\bx+1.6,1.6)} \fill \p circle (1.6pt);
  \draw[very thick,blue!60!black] (\bx+0.4,0.4) -- (\bx+1.6,0.4) -- (\bx+1.6,1.6) (\bx+1.6,0.4) -- (\bx+0.4,1.6);
  \node[above] at (\bx+1,2.05) {\footnotesize $g_{\nm}$};
}
\draw[very thick,red!70!black,->] (1.6,0.4) -- (4.0,0.4) node[pos=0.5,below] {\footnotesize $e$, weight $a_e$};
\draw[very thick,red!70!black,->] (1.6,1.6) -- (4.0,1.6) node[pos=0.5,above] {\footnotesize $e'$, weight $a_{e'}$};
\draw[->,thick,orange!80!black] (4.0,0.4) -- (6.2,-0.3) node[right] {\footnotesize $a_e\operatorname{Ad}(g_{B'}^{-1})T$};
\draw[->,thick,orange!80!black] (4.0,1.6) -- (6.2,2.3) node[right] {\footnotesize $a_{e'}\operatorname{Ad}(g_{B'}^{-1})T$};
\node[align=center] at (3.1,-1.0) {\footnotesize tree links (blue) are trivial in the section; the residual gauge\\[-2pt]\footnotesize group turns the tilt direction by one $\SU(2)$ element per block};
\end{tikzpicture}}
\caption{The covariant tilt on the block forest (Proposition~\ref{prop:foresttilt}).
Transporting the direction along the trees keeps the Haar measures, but the
section still contains every pure gauge field that is constant on the
blocks. On a plaquette whose tilted sides $e$, $e'$ end in different blocks
the transported directions are turned by independent elements, and the
average of $\|(dr')_p\|^2$ over them is $a_e^2+a_{e'}^2$ instead of the
$(a_e-a_{e'})^2$ of the abelian energy.}
\label{fig:foresttilt}
\end{figure}

Proposition~\ref{prop:foresttilt} and Figure~\ref{fig:foresttilt} show where the obstruction sits. The
Haar translation survives gauge covariance along a forest, and for the
block forest the constant it produces is at least $\frac{29}{16}\|a\|^2$,
reached by fields with no action and no curvature at all; the chessboard
estimate and the covariant tilt are therefore lost on the same fields, the
gauge orbit of the vacuum, for different reasons. A bound of the form
\[
\partial_t^2S(\tilde Ue^{tr})\le Q(r)+\mathcal R(\tilde U,r),
\]
with $\mathcal R$ supported on the large-field region, is false for every
forest section, since the left side exceeds $Q(r)$ by a fixed multiple of
$\|a\|^2$ at $\tilde U=I^g$, where the large-field region is empty. A
section that is smooth on the orbits, such as the Landau gauge, has no
such pure gauge fields, but its Jacobian is a Faddeev--Popov determinant
and not one, and part (ii) does not apply to it as it stands.\footnote{The
Wilson measure satisfies no curvature-dimension condition at the values
of $\beta_W$ considered here, so the inequality cannot be obtained from a
Bakry--\'Emery argument either: for one link equal to $-I$ with trivial
neighbours the second variation of $S$ along a unit direction on that link
is $-6$, since each of its six plaquettes contributes $\partial_t^2(1+\cos
t)=-1$, while the Ricci curvature of $\SU(2)$ with unit-speed geodesics
$e^{tr}$, $\|r\|_{\rm op}=1$, is $2$; the Hessian of $\beta_WS$ plus the
curvature is negative as soon as $\beta_W>1/3$.}

\begin{figure*}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=0.95cm,y=0.75cm,>={Stealth[length=2mm]}]
\draw[->,thick] (0,0) -- (14.5,0) node[right] {scale $k$};
\foreach \x/\l in {0/0,2/{},4/{},6/{},8/{},10/{},12/{},13.4/{$m\sim\beta_W/b$}} \draw (\x,0.12) -- (\x,-0.12) node[below] {\footnotesize \l};
\draw[dashed,thick] (13.4,-0.3) -- (13.4,5.6);
\node[above,align=center] at (13.4,5.6) {\footnotesize cube of fixed\\[-2pt]\footnotesize physical side};
\node[left] at (0,1) {\footnotesize Proposition~\ref{prop:coarsechess}, chessboard};
\fill[orange!60] (0,0.7) rectangle (3.0,1.3);
\node[right] at (3.1,1) {\footnotesize $16^k\lesssim\beta_WA/\log\beta_W$: lost in the normalisation $Z_L$};
\node[left] at (0,2.2) {\footnotesize Propositions~\ref{prop:tiltgrowth}, \ref{prop:foresttilt}, $\SU(2)$ tilts};
\fill[red!50] (0,1.9) rectangle (4.2,2.5);
\node[right] at (4.3,2.2) {\footnotesize $4^k\lesssim\beta_Wx^2$: lost on the gauge orbit of the vacuum, fixed direction or transported along a forest};
\node[left] at (0,3.4) {\footnotesize Corollary~\ref{cor:abeliancoarse}, $\U(1)$ tilt};
\fill[blue!45] (0,3.1) rectangle (14.2,3.7);
\node[right] at (0.2,4.0) {\footnotesize rate $\beta_Wx^2$ at every scale and under every exterior};
\node[left] at (0,4.9) {\footnotesize Lemma~\ref{lem:coarseenergy}, energy};
\fill[green!40!black!50] (0,4.6) rectangle (14.2,5.2);
\node[right] at (0.2,5.5) {\footnotesize $Q\ge2r^2$ at every scale: the energy side is never the obstacle};
\end{tikzpicture}}
\caption{Which scales the estimates of this subsection reach, along the
tuning $\beta_W\sim b\log(1/a)$, where a cube of fixed physical side spans
$m\sim\beta_W/b$ scales. The energy of a coarse defect is scale invariant
(Lemma~\ref{lem:coarseenergy}), and for the abelian theory the Haar tilt
makes coarse defects rare at every scale (Corollary~\ref{cor:abeliancoarse}).
For $\SU(2)$ the chessboard estimate stops after $O(\log\beta_W)$ scales
because the normalisation charges the whole fluctuation volume of a block
against the defect (Proposition~\ref{prop:coarsechess}), and the tilt stops
after $O(\log\beta_W)$ scales because its second variation grows like $4^k$
on the gauge orbit of the vacuum, whether the direction is fixed or
transported along a forest (Propositions~\ref{prop:tiltgrowth},
\ref{prop:foresttilt}). The remaining scales are the open input of the cube
condition.}
\label{fig:scaleladder}
\end{figure*}
Along the tuning $\beta_W\sim b\log(1/a)$ a cube of fixed physical side
spans $m\sim\beta_W/b$ scales. Proposition~\ref{prop:coarsechess} covers
$O(\log\beta_W)$ of them, Propositions~\ref{prop:tiltgrowth}
and~\ref{prop:foresttilt} cover $O(\log\beta_W)$ of them without the torus
and uniformly in the exterior,
and Corollary~\ref{cor:abeliancoarse} covers all of them for the abelian
theory. What the cube condition needs for $\SU(2)$ is a translation of the
Haar measures whose second variation is the energy of the direction up to
a constant independent of the scale, together with a non-perturbative
treatment of the last $O(1)$ scales, where the running coupling is of order
one and coarse defects are not rare at all. Proposition~\ref{prop:foresttilt}
shows that no translation transported along a forest does this: its
constant is reached at zero action, with the growth $4^k$ of the energy of
the smeared current under the residual gauge freedom, so the missing
estimate is not a large-field remainder but a different section of the
gauge orbits, with a Jacobian that enters the argument of part (ii). This
is the content of Ba{\l}aban's large-field expansion~\cite{Bal89b}, and it
is not carried out here. The cube condition itself is a mixing condition
of Dobrushin--Shlosman type, which for compact spins with finite range is
equivalent to a logarithmic Sobolev inequality uniform in the
volume~\cite{SZ92}; the rarity of coarse defects is the part of that
inequality that concerns the large fields.

\section{Labels, islands and the environment}\label{sec:islands}

The cube condition (D) is a statement about conditional laws under every
exterior, and Sec.~\ref{ssec:fixedset} showed that one-point rarity of a
bad set gives closeness of Gibbs measures but not decay. The route that
remains is the one of the large-field expansions: label each block of a
window good or bad, prove decay on the good windows, bound the bad islands
by their rarity, and control the covariance that the labels themselves
carry. This section proves what each of these four steps gives for the
cut-off average of Sec.~\ref{ssec:pathblocks}, and proves, by explicit
examples, where the natural choices of labels fail. The statements are
exact and finite; none of them closes (D), and
Sec.~\ref{ssec:remains} lists what they leave.

Throughout, $G=\SU(2)$ with $\rho_G=1$, the lattice is in the tree gauge of
Definition~\ref{def:blockgauge}, $d(g,h)=\lVert\log(g^{-1}h)\rVert$ is the
bi-invariant geodesic distance in the Hilbert--Schmidt norm, so that
$d(g,I)=\lVert X\rVert$ for $g=e^X$ with $\lVert X\rVert\le\pi\sqrt2$,
and $\delta$ is the chordal distance. A \emph{pair} $k=(y,\mu)$ consists of
a block and a direction; its \emph{path link} is $\ell_k=U_{2y+e_\mu,\mu}$,
its \emph{private links} are the eight links leaving $B(y)$ in the direction
$\mu$, which enter no other cut-off average, and the seven private links
other than $\ell_k$ are its \emph{non-path} links. In the sixteen paths of
$V^\sharp_k$ the path link occurs twice, as the two paths of transverse
offset zero, and each non-path private link occurs twice, each time
multiplied by one link inside $B(y)$ or $B(y+e_\mu)$. For a coarse field
$c$ the reconstruction $R(c)$ of Sec.~\ref{ssec:pathblocks} puts $c_k$ on
the private links of $k$ and $I$ on the links inside the blocks.

\subsection{Backgrounds and the path links}\label{ssec:branches}

The first question is which background the chart of
Theorem~\ref{thm:chartdecay} should be centred at when a window is
conditioned on its labels. The natural label of a link is its distance to
the reconstruction of the coarse field, and the natural background is the
reconstruction itself. The first result shows that this is not enough: a
coarse field all of whose plaquettes are large has a reconstruction at
which every relative link label is good and the constrained action has a
negative second variation along the fibre.

\begin{proposition}[a rough background]\label{prop:roughbackground}
On the periodic lattice of side four, with coarse torus $(\Z/2\Z)^4$, let
$c_{y,\mu}=(-I)^{\sum_{\nu<\mu}y_\nu}$. Then every coarse plaquette of $c$
equals $-I$, the field $U=R(c)$ is in the tree gauge and has
$V^\sharp(U)=c$, and $d(U_e,R_e(c))=0$ for every link. There is a curve
$U(t)=U\exp(t\xi)$, $\xi$ supported on four links, such that
$V^\sharp(U(t))=c$ for all small $|t|$, $d(U_e(t),R_e(c))\le|t|$, and the
Wilson action $S=\sum_p(1-\frac12\ReTr U_p)$ satisfies
\[
\frac{d^2}{dt^2}\Bigl(\beta_WS(U(t))\Bigr)\Big|_{t=0}=-\beta_W,\qquad
T(\xi)=\sum_e\lVert\xi_e\rVert^2=4 .
\]
Every first derivative of $S$ at $U$ vanishes, so the intrinsic Hessian
of $\beta_WS$ on the fibre of $c$ at $U$ has an eigenvalue at most
$-\beta_W/4$, in any smooth chart of the fibre.
\end{proposition}

\begin{proof}
The coarse plaquette at $y$ in the plane $\{\mu,\nu\}$, $\mu<\nu$, is the
product of $c_{y,\mu}$, $c_{y+e_\mu,\nu}$, $c_{y+e_\nu,\mu}^{-1}$ and
$c_{y,\nu}^{-1}$; these are central, and the exponent of $-I$ is
$\sum_{\rho<\mu}y_\rho+\sum_{\rho<\nu}(y+e_\mu)_\rho-\sum_{\rho<\mu}(y+e_\nu)_\rho
-\sum_{\rho<\nu}y_\rho=1$ modulo two, since $\mu<\nu$ puts $e_\mu$ inside
the second sum and $e_\nu$ outside the third. So every coarse plaquette is
$-I$, also across the periodic seam. In $U=R(c)$ the links inside the
blocks are $I$, in particular the tree links, and all sixteen paths of a
pair $k$ equal $c_k$, so every $v_x=I$, the cut-off is one and $V^\sharp_k
(U)=c_k$; the relative labels vanish by construction.

Let $T\in\mathfrak{su}(2)$ have $\lVert T\rVert=1$, with eigenvalues $\pm
i/\sqrt2$, and let $\xi_e=a_eT$ with $a_e=-1,+1,+1,-1$ on the links
$((0,1,1,1),1)$, $((0,1,1,1),2)$, $((0,1,0,0),1)$, $((0,0,1,0),2)$ and
$a_e=0$ elsewhere. All four links are private links; the last two are path
links. The pair $((0,0,0,0),1)$ has the non-path link $((0,1,1,1),1)$ with
$a=-1$ and the path link $((0,1,0,0),1)$ with $a=+1$, the pair
$((0,0,0,0),2)$ has $((0,1,1,1),2)$ with $a=+1$ and the path link
$((0,0,1,0),2)$ with $a=-1$, and no other pair contains a link of the
support. Since the background is central, $P_x(t)=c_k\exp(ta_xT)$ for the
sixteen paths, with $a_x$ the value on the private link of the path, so
$v_x(t)=\exp(t(a_x-a_0)T)$ lies in the chart for small $|t|$, the cut-off
is one, and
\[
V^\sharp_k(U(t))=c_k\exp\Bigl(\frac t{16}\sum_xa_xT\Bigr)=c_k ,
\]
because each private link occurs in exactly two paths and the two nonzero
values of each pair cancel. The curve stays in the fibre, and
$d(U_e(t),R_e(c))=|ta_e|\le|t|$.

Write $U_p=s_pI$ with $s_p=\pm1$ and let $q_p=(d\,a)_p$ be the signed
curl of the scalar field $a$ around $p$. Since the perturbations commute
with the background, $U_p(t)=s_p\exp(tq_pT)$ and $\ReTr U_p(t)=2s_p
\cos(tq_p/\sqrt2)$, so
\[
S(U(t))=\sum_p\bigl(1-s_p\cos(tq_p/\sqrt2)\bigr),\qquad
S''(0)=\frac12\sum_ps_pq_p^2 .
\]
The plaquettes with $q_p\ne0$ are those containing a link of the support.
A link $(x,\mu)$ lies in six plaquettes, two in each plane $\{\mu,\nu\}$,
at $x$ and at $x-e_\nu$. Listing the six plaquettes of each of the four
links, the plaquette at $(0,1,1,1)$ in the plane $\{1,2\}$ contains two
links of the support, $((0,1,1,1),1)$ and $((0,1,1,1),2)$, with
$q_p=-1-1=-2$; the other $22$ plaquettes contain one link each, with
$q_p=\pm1$. The sign $s_p$ of a plaquette is
$-1$ exactly when it has an odd number of links on which $U$ equals $-I$;
counting through the four links, which is a finite check, gives twelve
plaquettes with $s_p=1$, $q_p^2=1$, ten with $s_p=-1$, $q_p^2=1$, and the
one with $s_p=-1$, $q_p^2=4$. Hence $\sum_ps_pq_p^2=12-10-4=-2$,
$S''(0)=-1$, and $T(\xi)=4$.

Every plaquette of $U$ is central, so every first derivative of $S$ at $U$
vanishes and the second derivative along any curve through $U$ with
velocity $\xi$ depends only on $\xi$: the intrinsic Hessian on the fibre
has the value $-1$ at $\xi$, which has $T(\xi)=4$. The Haar density of the
fibre, in a chart in which the path links are solved for, is the inverse
Jacobian of the path-link equations, which at $U$ is a fixed positive
number independent of $\beta_W$; its logarithmic second derivatives are
bounded in any fixed chart, so no choice of chart turns the Hessian of
$\beta_WS$ plus the log-density positive for all large $\beta_W$.
\end{proof}

The proposition does not contradict Theorem~\ref{thm:chartdecay}, which
assumes small plaquettes; it shows that the hypothesis of that theorem on
the coarse field cannot be dropped in favour of relative link labels. A
coarse-curvature label is therefore part of any labelling, and the next
lemma shows that it has a witness at the fine scale, so that it is as rare
as a fine defect.

\begin{lemma}[a fine witness for coarse curvature]\label{lem:coarsewitness}
Let $P$ be the coarse plaquette at $y$ in the plane $\{\mu,\nu\}$ and
suppose that $\delta(U_p,I)\le\kappa\le10^{-8}$ for every fine plaquette
$p$ with a vertex in one of the blocks at $\ell^\infty$ distance at most
one from $B(y)$, $B(y+e_\mu)$, $B(y+e_\nu)$ or $B(y+e_\mu+e_\nu)$. Then
$c=V^\sharp(U)$ satisfies
\[
\delta(c_P,I)\le(4+28\pi)\kappa<92\kappa .
\]
\end{lemma}

\begin{proof}
For a pair $k$ among the four sides of $P$, Lemma~\ref{lem:smallframes}(i)
gives $\delta(U_e,I)\le3\kappa$ for the link of each path inside a block
and $\delta(U_e,\ell_k)\le21\kappa$ for its private link, so $\delta(P_x,
\ell_k)\le24\kappa$ for every path, and by Lemma~\ref{lem:logbound}
$\lVert\log(\ell_k^{-1}P_x)\rVert\le8\pi\kappa$. The two paths of offset
zero contribute nothing, so $c_k=\ell_kM_k$ with $\lVert\log M_k\rVert\le
\frac{14}{16}\,8\pi\kappa=7\pi\kappa$ and $\delta(c_k,\ell_k)\le7\pi\kappa$.
The four path links around $P$ are the holonomy of the square of side two
at $2y$: the other four links of its sides are the first links of the
straight paths, which are tree links and equal $I$. That square is tiled
by four fine plaquettes, and inserting them with their parallel transports
gives $\delta(\ell_P,I)\le4\kappa$, where $\ell_P$ is that holonomy. Replacing
the four $\ell_k$ by $c_k$ one at a time, bi-invariance of $\delta$ and the
triangle inequality add $4\cdot7\pi\kappa$.
\end{proof}

\begin{remark}[flat fields far from the identity]\label{rem:flatholonomy}
Lemma~\ref{lem:coarsewitness} bounds coarse curvature, not the links, and
no bound on the links in the tree gauge follows from flatness alone. On
the periodic lattice of side $2L$ with blocks of side two, fix a direction
$\mu$, put $U_e=-I$ on every link in the direction $\mu$ that joins two
different blocks, and $U_e=I$ on every other link. The tree links lie
inside the blocks, so $U$ is in the tree gauge. A plaquette in a plane
containing $\mu$ has its two links in the direction $\mu$ at the same
$\mu$-coordinate, so both cross a block boundary or neither does, and every
plaquette holonomy is $I$. Yet every crossing link is $-I$, the point of
$\SU(2)$ farthest from $I$, every path of the cut-off average across a block
boundary in the direction $\mu$ carries $-I$, and so does the coarse link.
For odd $L$ the Wilson line around the direction $\mu$ is $(-I)^L=-I$,
which is central and hence gauge invariant, so no gauge transformation
makes $U$ trivial. A witness that forces a large plaquette near every link
far from $I$ in the tree gauge is therefore false; witnesses have to be
taken relative to a reference such as the reconstruction of
Lemma~\ref{lem:branchbound}, as they are in this section. The example is
due to Tristan Romanov.
\end{remark}

With the coarse field calm, the chart has a centre. The next lemma shows
that for a pair whose non-path links are near the reconstruction, the
constraint $V^\sharp_k=c_k$ determines the path link, on every branch of
the cut-off, and the fibre of the window over its non-path links is a
single graph.

\begin{lemma}[the path link is determined]\label{lem:branchbound}
Let $k$ be a pair with cut-off average $c_k$, and suppose that each of its
seven non-path private links and each link inside $B(y)$ and
$B(y+e_\mu)$ is within geodesic distance $r$ of its reconstruction value.
Then every path other than the two copies of $\ell_k$ has $d(P_x,c_k)\le
2r$, and every $\ell_k$ with $V^\sharp_k=c_k$ satisfies
\[
d(\ell_k,c_k)\le14r ,\qquad d(v_x,I)\le16r\ \text{for every path}.
\]
If moreover $r\le10^{-4}$, the cut-off equals one at every such $\ell_k$,
and $\ell_k$ is unique: it is the only fixed point of
\[
X\mapsto F(X)=-\frac1{16}\sum_{x}\log\bigl(e^{-X}c_k^{-1}P_x\bigr),
\qquad \ell_k=c_ke^X ,
\]
in the ball $\lVert X\rVert\le14r$, where the sum runs over the fourteen
paths of nonzero offset, and $F$ is a contraction of that ball with
constant less than $0.9$.
\end{lemma}

\begin{proof}
A path of nonzero offset is the product of a link inside a block, within
$r$ of $I$, and a non-path private link, within $r$ of $c_k$, in one of
the two orders; bi-invariance of $d$ and the triangle inequality give
$d(P_x,c_k)\le2r$. If the cut-off is zero, $V^\sharp_k=\ell_k$, so $\ell_k=
c_k$. Otherwise every $v_x=\ell_k^{-1}P_x$ has $\delta(v_x,I)<1$, its
principal logarithm is defined and $\lVert\log v_x\rVert=d(v_x,I)=d(\ell_k,
P_x)$. Put $D=d(\ell_k,c_k)$ and $N=\frac1{16}\sum_x\log v_x$, the two
terms of offset zero being zero. Then $c_k=\ell_k\exp(\chi N)$ and
\[
D=d(e^{\chi N},I)\le\chi\lVert N\rVert\le\frac{14}{16}\max_xd(\ell_k,P_x)
\le\frac78(D+2r),
\]
so $D\le14r$, and $d(v_x,I)\le D+2r\le16r$. For $r\le10^{-4}$ this is less
than $\frac12$, so $\chi=1$, and $V^\sharp_k=c_k$ reads $X=F(X)$ for
$\ell_k=c_ke^X$ with $\lVert X\rVert\le14r$. On that ball each $A_x=c_k^{-1}P_x$ has $d(A_x,I)\le2r$, so
$d(e^{-X}A_x,I)\le16r$ and $\lVert F(X)\rVert\le\frac{14}{16}\cdot16r=14r$:
$F$ maps the ball into itself. Writing $e^{-X}A_x=I+M$ with $\lVert M\rVert
\le16r$, the series of the logarithm gives $\lVert D\log(I+M)\rVert\le
1/(1-16r)$, and the differential of $X\mapsto e^{-X}A_x$ has norm at most
$e^{14r}$; hence $\lVert DF\rVert\le\frac78e^{14r}/(1-16r)<0.9$, and the
fixed point is unique by the contraction principle.
\end{proof}

\begin{proposition}[good windows are graphs]\label{prop:graphlaw}
Let $W$ be a finite set of blocks, let $c$ be a coarse field, let $K_W$
be the set of pairs based in $W$ or entering $W$ from a block outside it,
and let $Z_W$ be the set of non-path active links with base in $\bigcup
W$. Free the links of $A_W$ and the path links of the pairs entering $W$,
fix every other link, and condition on $V^\sharp_k=c_k$ for every $k\in
K_W$ and on the event that every link of $Z_W$ and every non-path link of
a pair entering $W$ is within $r\le10^{-4}$ of its reconstruction value.
Then the fibre of these constraints is the graph of a smooth map $\Gamma$
from the product of the $r$-balls of the links of $Z_W$ to the path links
of the pairs of $K_W$, and the conditional law is the Wilson weight times
the Haar disintegration of this graph, whose density with respect to the
product Haar measure on $Z_W$ is the product over $k\in K_W$ of the
inverse Jacobians of $X\mapsto X-F(X)$ at the fixed point.
\end{proposition}

\begin{proof}
The constraint of a pair $k\in K_W$ involves its own private links and
the links inside two blocks, so it involves only its own path link, links
of $Z_W$, and fixed links that are within $r$ of their reconstruction
values; no other constraint involves a freed link, since the other pairs
have their supports off the free set. Lemma~\ref{lem:branchbound} applies
to every $k\in K_W$ with the same $r$ and gives one solution for each
pair, a smooth function of the links of $Z_W$ by the implicit function
theorem since $I-DF$ is invertible. The fibre is therefore the graph of $\Gamma$, and the coarea
formula for the submersion $U\mapsto(V^\sharp_k)_{k}$ restricted to the
product of the balls gives the stated density, since the derivative of the
constraint of $k$ in its own path link is $I-DF$ in the chart at $c_k$ and
the cross derivatives between different pairs vanish.
\end{proof}

The proposition says that, once the coarse field is calm and the labels
are placed on the non-path links, the good windows carry the product
structure that the proof of Theorem~\ref{thm:chartdecay} needs, with no
branch of the cut-off to discard; the Hessian estimate of that theorem
then applies on the graph. Two further examples show that the two obvious
alternatives fail: labelling all physical links, including the path links,
produces a nonconvex domain, and a bad pair can have several path links.

\begin{proposition}[the all-link label domain is not convex]\label{prop:nonconvex}
Let $c\equiv I$, freeze every link outside the eight private links of one
pair at $I$, and write the seven non-path links as $e^{z_j}$ and the path
link as $e^{X}$. For every sufficiently small $r>0$ the set of
$(z_1,\dots,z_7)$ for which all eight links lie in the geodesic ball of
radius $r$ at $I$ is not convex.
\end{proposition}

\begin{proof}
With the cut-off equal to one, the constraint is $H(X,z)=X+\frac18\sum_{j
=1}^7\log(e^{-X}e^{z_j})=0$, since each non-path link occurs in two of the
sixteen paths and the two paths of offset zero contribute nothing. Take
$A,B\in\mathfrak{su}(2)$ orthonormal for the Hilbert--Schmidt norm, so
that $[A,[A,B]]=-2B$ and $[B,[B,A]]=-2A$, and put $z_1=-\frac a7A+hB$,
$z_2=-\frac a7A-hB$, $z_3=\dots=z_7=-\frac a7A$ with $a>0$ small. The inner automorphism of $\SU(2)$ that fixes $A$ and negates $B$ and
$[A,B]$ exchanges the logarithms of $e^{-xA}e^{z_1}$ and $e^{-xA}e^{z_2}$,
so their sum lies along $A$ when $X=xA$, and the equation reduces to its
$A$-component; by the implicit function theorem the solution is $X=x(a,h)A$
with $x$ analytic, even in $h$ by the same symmetry, and $x(a,0)=a$ since
$\log(e^{-xA}e^{bA})=(b-x)A$ gives $x+\frac78(b-x)=0$ at $h=0$. Let $L(x,b,h)$ be the $A$-component of $\log(e^{-xA}
e^{bA+hB})$. The Baker--Campbell--Hausdorff series through degree three
has one term of degree two in $h$ along $A$, namely $\frac1{12}[hB,[hB,
-xA]]=\frac{xh^2}6A$, so $\partial_h^2L(x,b,0)=\frac x3+O((|x|+|b|)^2)$.
The $A$-component of $H$ is $x+\frac18\bigl(2L(x,-\frac a7,h)+5(-\frac a7
-x)\bigr)$, and $\partial_xL(x,b,0)=-1$; differentiating $H=0$ twice in
$h$ at $h=0$ gives $\frac18\partial_h^2x+\frac14\partial_h^2L=0$, that is
\[
\partial_h^2x(a,0)=-2\,\partial_h^2L(a,-\tfrac a7,0)=-\frac{2a}3+O(a^2)<0 .
\]
Put $\eta=\frac r2$ and take $a$ with $r<a<r(1+\frac{\eta^2}{4})$. The
points $z^\pm$ with $h=\pm\eta$ and their midpoint $z^0$ with $h=0$ have
all seven non-path links within $\sqrt{a^2/49+\eta^2}<r$ of $I$; the path
link of $z^\pm$ is at distance $x(a,\pm\eta)=a-\frac a3\eta^2+O(r^4)\le
r-\frac{r^3}{48}+O(r^4)<r$ from $I$ for small $r$, while that of $z^0$ is
at distance
$x(a,0)=a>r$. So the endpoints lie in the domain and the midpoint does
not.
\end{proof}

\begin{proposition}[a bad pair with three path links]\label{prop:branches}
Let $c\equiv I$, freeze every link outside the eight private links of one
pair at $I$, and take the private links in the one-parameter subgroup
$\operatorname{diag}(e^{iq},e^{-iq})$: one non-path link at the angle
$-\frac12$, the other six at the angle $\frac{49}{100}$. Then there are at
least three values of the path-link angle $q$ with the same cut-off
average, and the derivative of the cut-off average with respect to $q$
vanishes at some $q\in(0,\frac15)$.
\end{proposition}

\begin{proof}
On the subgroup all logarithms are scalar and the cut-off average has the
angle $f(q)=q+\frac{\chi(q)}8\bigl(-\frac12+6\cdot\frac{49}{100}-7q\bigr)$,
where $\chi(q)=\phi(m(q))$, $m(q)=\max_j2\sqrt2\,|\sin((\theta_j-q)/2)|$
and $\theta_1=-\frac12$, $\theta_2=\dots=\theta_7=\frac{49}{100}$, the
factor $2\sqrt2|\sin(\theta/2)|$ being the chordal distance of
$\operatorname{diag}(e^{i\theta},e^{-i\theta})$ from $I$. At $q=0$ the
maximum is attained at $\theta_1$ alone, with $m(q)=2\sqrt2\sin((q+\frac12)
/2)$ near $0$ and $\frac12<m(0)<1$, so $\chi=2-2m$ is smooth near $0$ with
$\chi'(0)=-2\sqrt2\cos\frac14$, and
\[
\begin{split}
f'(0)&=1-\frac78\chi(0)+\frac{\chi'(0)}8\Bigl(-\frac12+\frac{294}{100}\Bigr)\\
&=-\frac34+\sqrt2\Bigl(\frac72\sin\frac14-\frac{61}{100}\cos\frac14\Bigr)
\end{split}
\]
after inserting $\chi(0)=2-4\sqrt2\sin\frac14$. With $\sin\frac14<\frac14$,
$\cos\frac14>\frac{31}{32}$ and $1<\sqrt2<\frac32$ on the positive and the
negative term separately, $f'(0)<-\frac{91}{3200}<0$. Put $\gamma=f(0)$,
which lies in $(0,1)$. For $|q|=1$ the maximal chordal distance exceeds
one, so $\chi(\pm1)=0$ and $f(\pm1)=\pm1$. Since $f$ decreases through
$\gamma$ at $0$ and $f(-1)<\gamma<f(1)$, the intermediate value theorem
gives one preimage of $\gamma$ in $(-1,0)$, one in $(0,1)$, and $q=0$. On
$[0,\frac15]$ the maximiser stays $\theta_1$ and $\frac9{10}<m<1$ at
$q=\frac15$, so $\chi(\frac15)<\frac15$ and $f'(\frac15)>1-\frac7{40}-
3\cdot\frac{13}{100}>0$; with $f'(0)<0$, continuity gives a zero of $f'$ in
$(0,\frac15)$.
\end{proof}

Hence the Jacobian of the path-link constraint, which enters the density of
Proposition~\ref{prop:graphlaw}, has no positive lower bound on the bad
side, and a bad pair contributes a sum over branches to any estimate of
the conditional law. On the good side none of this happens: the labels
of Proposition~\ref{prop:graphlaw} are placed on the non-path links only.

\subsection{The path-link law on its two sides}\label{ssec:pathlaw}

The conditional law of the path link of a pair $k$, given its seven
non-path private links $z=(\ell_a)_{a\ne0}$, the links $u,w$ inside its
two blocks and the rest of the field $\sigma$, is
\begin{equation}\label{eq:pathlaw}
\pi(dg\mid z,u,w,\sigma)=\frac1Z\sum_{g:\,V(g;z,u,w)=c_k}\frac{e^{-\beta_W
S(g;\cdot)}}{\lvert\det D_gV(g;z,u,w)\rvert}\,\delta_g ,
\end{equation}
where $V=V^\sharp_k$ as a function of the path link, the sum runs over all
its preimages of $c_k$, and $\lvert\det D_gV\rvert$ is the Jacobian between
tangent spaces of the bi-invariant metric. This is the Haar disintegration
along the Lipschitz map $V$ on the compact three-manifold $\SU(2)$, by the
coarea formula, times the Wilson weight; on the good side it is the
one-point law of Proposition~\ref{prop:graphlaw}, and on the bad side it
carries the branches of Proposition~\ref{prop:branches}. We determine its
response to each kind of exterior link. Throughout, $W_1^\delta$ and
$W_1^d$ are the Kantorovich distances for the chordal and the geodesic
distance, and the facts $\lVert L_X\rVert\le\theta/\sin\theta$ for an
eigenangle $\theta<\pi$ of $X/\sqrt2$, $\lVert E_Y\rVert\le1$ and $d(e^A,
e^B)\le\lVert A-B\rVert$ of Sec.~\ref{ssec:smallfibres} are used as stated
there.

\begin{lemma}[links that enter only the Wilson weight]\label{lem:wilsononly}
Let $e'$ be a link that is neither a private link of $k$ nor inside $B(y)$
or $B(y+e_\mu)$, and let $\sigma,\sigma'$ differ only at $e'$. Then for
every $(z,u,w)$ and $c_k$ for which~\eqref{eq:pathlaw} is a finite
nonzero measure,
\[
W_1^\delta\bigl(\pi(\cdot\mid z,u,w,\sigma),\pi(\cdot\mid z,u,w,\sigma')
\bigr)\le\beta_W\,d(\sigma_{e'},\sigma'_{e'}),
\]
and the two laws coincide unless $e'$ lies in a plaquette with a private
link of $k$. For the law of all eight private links given $u,w,\sigma$ and
restricted to any fixed measurable set $B$ of the non-path links, with the
cost $\sum_a\delta(\ell_a,\ell'_a)$, the same holds with $8\beta_W$. Both
bounds include every branch and the disintegration density.
\end{lemma}

\begin{proof}
Only $S$ depends on $\sigma_{e'}$: $V$ is a function of $g,z,u,w$, and so
is the measure $\nu=\sum_g\delta_g/\lvert\det D_gV\rvert$, respectively
$\mathbf1_BJ_8^{-1}\mathrm{vol}_M$ with $M=\{V=c_k\}$ and $J_8$ the
Jacobian of Lemma~\ref{lem:privatesubmersion}. An exterior link lies in at
most one plaquette with a private link: the private links are the eight
$\mu$-links at the sites $x'_a$, whose $\mu$-coordinates agree, so the two
plaquettes in a plane $\{\mu,\nu\}$ through a $\nu$-link, which sit at
different $\mu$-coordinates, cannot both contain one; and a $\mu$-link
$(x,\mu)$ with $x$ not a site $x'_a$ has $x+\varepsilon e_\nu=x'_a$ for at
most one pair $(\nu,\varepsilon)$, since two such relations would put a
coordinate of $x$ outside $\{0,1\}$ in one direction and inside it in
another. If there is no such plaquette $p_0$ the laws are equal. Otherwise
move $\sigma_{e'}$ along a minimal geodesic $\sigma_{e'}e^{t\xi}$,
$\lVert\xi\rVert=1$, $0\le t\le T=d(\sigma_{e'},\sigma'_{e'})$, with laws
$\pi_t$. For bounded $f$, $\frac d{dt}\pi_t(f)=-\beta_W\Cov_{\pi_t}(f,\dot
s_{p_0})$, by differentiation under the integral against the fixed finite
measure $\nu$. Here $\frac d{dt}U_{p_0}(t)=U_{p_0}(t)\xi'$ with
$\lVert\xi'\rVert=1$, $\xi'$ a conjugate of $\pm\xi$, so $\dot s_{p_0}=
-\frac12\ReTr(U_{p_0}\xi')$; in a basis in which $U_{p_0}=\operatorname{diag}
(e^{i\varphi},e^{-i\varphi})$ only the diagonal entries $\pm i\alpha$ of
$\xi'$ contribute, $2\alpha^2\le1$, and $\dot s_{p_0}=\alpha\sin\varphi$.
Hence $|\dot s_{p_0}|\le\frac1{\sqrt2}$, and a link of a plaquette moving
at geodesic speed $v$ gives $|\dot s_p|\le v/\sqrt2$. A function that is
$1$-Lipschitz for $\delta$ has oscillation at most the chordal diameter
$2\sqrt2$ of $\SU(2)$, and at most $8\cdot2\sqrt2$ for the sum cost on
eight links. Since $|\Cov(f,h)|\le\frac14\operatorname{osc}f
\operatorname{osc}h$, $|\frac d{dt}\pi_t(f)|\le\beta_W$, respectively
$8\beta_W$; integrate over $[0,T]$ and use the Kantorovich duality.
\end{proof}

This is Lemma~\ref{lem:fixedset} for the fibre law: the branches and the
density are harmless for every link that enters only through the action.
The links it leaves out are the seven non-path links, which are in the
conditioning, and the inside links $u_a,w_a$, which enter $V$. On the good
side both are harmless, and the radius of Lemma~\ref{lem:branchbound} and
Proposition~\ref{prop:graphlaw} can be taken as $1/32$ rather than
$10^{-4}$.

\begin{proposition}[the good side to radius $1/32$]\label{prop:goodside}
Let $r\le\frac1{32}$, and suppose $d(\ell_a,c_k)\le r$ for $a\ne0$ and
$d(u_a,I),d(w_a,I)\le r$. Put $\theta_0=\frac1{2\sqrt2}$ and $\kappa_0=
\frac78\,\theta_0/\sin\theta_0<0.8935$. Then every solution $g$ of $V(g;z,u,
w)=c_k$ has cut-off equal to one and $d(g,c_k)\le14r$, and there is exactly
one: writing $g=c_ke^X$, $X$ is the unique fixed point of $F(X)=-\frac1{16}
\sum_x\log(e^{-X}c_k^{-1}P_x)$ in $\{\lVert X\rVert\le14r\}$, and $F$ is a
contraction of that ball with constant $\kappa_0$. At the solution the
singular values of $D_gV$ lie in $[1-\kappa_0,1+\kappa_0]$, so the density
$1/\lvert\det D_gV\rvert$ lies in $[(1+\kappa_0)^{-3},(1-\kappa_0)^{-3}]\subset
[0.147,828]$. The law~\eqref{eq:pathlaw} is the point mass at $g=g(z,u,w)$,
and for two configurations satisfying the hypothesis
\begin{multline*}
d(g,g')\le1.1986\sum_{a\ne0}d(\ell_a,\ell'_a)\\
+0.5993\sum_{a\ne0}\bigl(d(u_a,u'_a)+d(w_a,w'_a)\bigr),
\end{multline*}
with no dependence on $\beta_W$, on $c_k$ or on any other link.
\end{proposition}

\begin{proof}
The first part is the proof of Lemma~\ref{lem:branchbound}, which holds for
every $r$ up to the contraction: every solution has $D=d(g,c_k)\le14r$ and
$d(v_x,I)\le16r\le\frac12$, so $m\le\frac12$ and $\chi=1$, and $V=c_k$ reads
$X=F(X)$, with $F$ mapping the ball into itself. For the contraction
constant, on the ball each $A_x=c_k^{-1}P_x$ has $d(A_x,I)\le2r$, so $Y_x=
\log(e^{-X}A_x)$ has $\lVert Y_x\rVert\le16r$, an eigenangle at most
$16r/\sqrt2\le\theta_0$. Since $e^{-(X+tZ)}A_x=(I-tE_{-X}Z+O(t^2))e^{Y_x}$
and $\log(e^{tW}e^Y)=Y+tL_YW+O(t^2)$, $\lVert DF\rVert\le\frac{14}{16}\cdot
\lVert E_{-X}\rVert\max_x\lVert L_{Y_x}\rVert\le\kappa_0$, as $\theta/\sin
\theta$ increases on $[0,\pi)$; the fixed point is unique by the
contraction principle. For the Jacobian, vary $g\mapsto ge^{tZ}$: then
$v_x\mapsto e^{-tZ}v_x$, $\log v_x\mapsto\log v_x-tL_{Y_x}Z+O(t^2)$, and
with $N=\frac1{16}\sum_x\log v_x$ and $\bar L=\frac1{14}\sum_xL_{Y_x}$,
\[
V^{-1}\frac{dV}{dt}\Big|_{t=0}=\operatorname{Ad}(e^{-N})\bigl(I-\tfrac78
E_N\bar L\bigr)Z ,
\]
by $\frac d{dt}e^{N+tW}e^{-N}=E_NW$. As $\operatorname{Ad}(e^{-N})$ is an
isometry and $\lVert\frac78E_N\bar L\rVert\le\kappa_0$, the singular values
lie in $[1-\kappa_0,1+\kappa_0]$. Finally, the law has one atom, so $W_1^d=
d(g,g')$. Move one link at a time along a minimal geodesic; the geodesic
ball of radius $r$ is convex, so the hypothesis holds along the way, and
$d(g,g')\le\lVert X-X'\rVert$. For $\ell_a\mapsto\ell_ae^{t\zeta}$,
$\lVert\zeta\rVert=1$, the two paths through $\ell_a$ move, $A_{x_a}\mapsto
A_{x_a}e^{t\zeta}$ and $A_{x'_a}\mapsto A_{x'_a}e^{t\operatorname{Ad}(w_a^{-1}
)\zeta}$, and $\log(e^Ye^{t\zeta'})=Y+tL_{-Y}\zeta'+O(t^2)$, so
$\lVert\partial_tF\rVert\le\frac2{16}\theta_0/\sin\theta_0$ and, by the
implicit function theorem, $\lVert dX/dt\rVert\le\frac2{16}\frac{\theta_0}
{\sin\theta_0}\frac1{1-\kappa_0}<1.1986$. For $u_a\mapsto u_ae^{t\zeta}$
one path moves, $A_{x_a}\mapsto A_{x_a}e^{t\operatorname{Ad}(\ell_a^{-1})
\zeta}$, which gives half of it, and likewise for $w_a$.
\end{proof}

The only change from Lemma~\ref{lem:branchbound} is that the series bound
$\lVert D\log(I+M)\rVert\le(1-16r)^{-1}$ is replaced by the exact norm
$\theta/\sin\theta$ of $L_Y$. So on the good side the response of the
path-link law to every exterior link is bounded, with a constant
independent of $\beta_W$, and the bad side begins at $r=\frac1{32}$. On
the bad side the response to the non-path links is not bounded at all.
The configuration of Proposition~\ref{prop:branches} has a fold: a value
$c$ at which two branches are born, with infinite density, and the law
jumps across it. When the paths of a pair lie on one torus, the component
of the cut-off average transverse to that torus has a closed form.

\begin{lemma}[the transverse part of the cut-off average]\label{lem:foldtransverse}
Write $\SU(2)$ as the unit quaternions, with $T=\{e^{iq}\}$, and its Lie
algebra as the pure quaternions, with the Euclidean norm $|\cdot|$. Let
$\theta_1,\dots,\theta_n$ be real and $\varpi_1,\dots,\varpi_n>0$, and for
$g\in\SU(2)$ put $h_x=g^{-1}e^{i\theta_x}$, $\chi(g)=\phi(\max_x\delta(h_x,
I))$ and
\[
V(g)=g\exp Y(g),\qquad Y(g)=\chi(g)\sum_x\varpi_x\log h_x ,
\]
and $Y(g)=0$ if $\chi(g)=0$. For real numbers $q$ and $s$ put $g(q,s)=\cos
s\,e^{iq}+\sin s\,k$, and define $\psi_x\in[0,\pi]$ by $\cos\psi_x=\cos s
\cos(\theta_x-q)$. Then the $j$-component of $V(g(q,s))$ is $0$ and its $k$-component is
$\sin s\,\Xi(q,s)$, where $\Xi=1$ if $\chi=0$ and otherwise
\[
\Xi=\cos|Y|-\frac{\sin|Y|}{|Y|}\,\chi\sum_x\varpi_x\,\psi_x\cot\psi_x ,
\]
with $\sin|Y|/|Y|=1$ at $Y=0$. If $\chi>0$, then $\psi_x<\frac\pi4$ for
every $x$. The function $\Xi$ is continuous in $q$, $s$ and the
$\theta_x$, and $\Xi\le1$.
\end{lemma}

\begin{proof}
Write a quaternion as $\alpha+\beta j$ with $\alpha,\beta\in\C=\R+\R i$. As
$jz=\bar zj$,
\[
(\alpha_1+\beta_1j)(\alpha_2+\beta_2j)=\alpha_1\alpha_2-\beta_1\bar\beta_2+
(\alpha_1\beta_2+\beta_1\bar\alpha_2)j ,
\]
the inverse of a unit quaternion $\alpha+\beta j$ is $\bar\alpha-\beta j$,
and $\beta j$ has $j$-component $\Re\beta$ and $k$-component $\Im\beta$.
Now $g=g(q,s)=\cos s\,e^{iq}+(i\sin s)j$, and with $\varphi_x=\theta_x-q$,
\[
h_x=\cos s\,e^{i\varphi_x}-(i\sin s\,e^{-i\theta_x})j ,
\]
whose real part is $\cos\psi_x$ and whose pure part $P_x$ has norm $\sin
\psi_x$. If $\chi=0$, then $V=g$, whose $j$-part is $(i\sin s)j$. Let $\chi
>0$. Then $\delta(h_x,I)=2(1-\cos\psi_x)^{1/2}<1$, so $\cos\psi_x>\frac34>
\cos\frac\pi4$, and $\log h_x=w_xP_x$ with $w_x=\psi_x/\sin\psi_x$ ($w_x=1$
if $\psi_x=0$). Hence $Y=iy+\eta j$ with
\[
y=\chi\cos s\sum_x\varpi_xw_x\sin\varphi_x,\qquad\eta=-i\chi\sin s\sum_x
\varpi_xw_xe^{-i\theta_x},
\]
and $\exp Y=(C+i\sigma y)+\sigma\eta j$ with $C=\cos|Y|$ and $\sigma=\sin|Y|
/|Y|$. The $j$-part of $V=g\exp Y$ is $\beta j$ with
\[
\begin{split}
\beta&=\cos s\,e^{iq}\sigma\eta+i\sin s\,(C-i\sigma y)\\
&=i\sin s\Bigl(C-\sigma\chi\cos s\sum_x\varpi_xw_xe^{-i\varphi_x}-i\sigma
y\Bigr).
\end{split}
\]
By the formula for $y$ the imaginary part of the bracket vanishes, and
$w_x\cos s\cos\varphi_x=w_x\cos\psi_x=\psi_x\cot\psi_x$, so the bracket is
$\Xi$ and $\beta=i\sin s\,\Xi$. Since $0<\psi\cot\psi\le1$ on $[0,\frac\pi
4)$ and $\sigma\ge0$, $\Xi\le C\le1$. The cut-off $\chi$ is continuous, and
so is $\Xi$ where $\chi>0$; as $\chi\to0$, $|Y|\le\frac\pi4\chi\sum_x
\varpi_x\to0$ and the subtracted term is at most $\chi\sum_x\varpi_x$, so
$\Xi\to1$.
\end{proof}

\begin{proposition}[the fold of the path-link law]\label{prop:fold}
In the configuration of Proposition~\ref{prop:branches}, with every link
other than the eight private links equal to $I$, let $c_\lambda=
\operatorname{diag}(e^{i\lambda},e^{-i\lambda})$ and let $\pi_\lambda$ be the
law~\eqref{eq:pathlaw} with $c_k=c_\lambda$. Let $f_0$ be the angle of the
cut-off average on the torus, the function $f$ of Proposition~\ref
{prop:branches}, let $q^*\in(0.0741,0.0742)$ be its minimiser on $[-0.005,
0.2227]$, $\gamma^*=f_0(q^*)\in[0.16978261,0.16978263]$, $g^*=e^{iq^*}$,
and $\Lambda=[\gamma^*-10^{-3},\gamma^*+10^{-3}]$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $\lambda\in\Lambda$ every preimage of $c_\lambda$ lies on the
torus. For $\lambda<\gamma^*$ there is one, $g_L(\lambda)=e^{iq_L(\lambda)}$
with $q_L\in[-0.0172,-0.0156]$; for $\lambda>\gamma^*$ there are three,
$g_L(\lambda)$ and $g_\pm(\lambda)=e^{iq_\pm}$ with $q_-<q^*<q_+$ and
$|q_\pm-q^*|\le\sqrt{(\lambda-\gamma^*)/2.3}$; for $\lambda=\gamma^*$ there
are two, $g_L$ and $g^*$. Off $\gamma^*$ the value $c_\lambda$ is regular.
\item The weight $e^{-\beta_WS}/\lvert\det D_gV\rvert$ of $g_L(\lambda)$ is
at most $2.78$, and the weights of $g_\pm(\lambda)$ tend to infinity as
$\lambda\downarrow\gamma^*$, for every $\beta_W\ge0$.
\item $\pi_\lambda\to\delta_{g^*}$ as $\lambda\downarrow\gamma^*$ and
$\pi_\lambda\to\delta_{g_L^*}$ as $\lambda\uparrow\gamma^*$, $g_L^*=g_L
(\gamma^*)$, weakly, with $\delta(g^*,g_L^*)\ge0.1268$. Hence for every
$\beta_W\ge0$ and $\varepsilon>0$ there are $\lambda<\gamma^*<\lambda'$ with
$\lambda'-\lambda<\varepsilon$ and $W_1^\delta(\pi_\lambda,\pi_{\lambda'})\ge
0.126$.
\item Fix $c=c_{\gamma^*}$ and move the seven non-path links together,
$\ell_a\mapsto\ell_ae^{it}$, with laws $\pi^{(t)}$. Then $\pi^{(t)}\to
\delta_{g^*}$ as $t\uparrow0$ and $\pi^{(t)}\to\delta_{g_L^*}$ as $t\downarrow
0$. So for every $\beta_W\ge0$ and $\varepsilon>0$ there are two
configurations of the non-path links at total distance $7\sqrt2\,(t'-t)<
10\varepsilon$ whose path-link laws are at $W_1^\delta$ distance at least
$0.126$: the Kantorovich response of the path-link law to its non-path
links is infinite, for every $\beta_W$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $g=g_0+g_1i+g_2j+g_3k$ as a unit quaternion, so that the torus $T$ is
$\{e^{iq}\}$, and $\theta_a$ for the angles of the non-path links, $-\frac12$
once and $\frac{49}{100}$ six times. Then $V(g)=g\exp(\chi(m)\frac18\sum_{a
\ne0}\log(g^{-1}\ell_a))$ with $m=\max_a\delta(g^{-1}\ell_a,I)$, since each
$\ell_a$ lies on two paths and $u=w=I$, and the Wilson weight of the path
link is $e^{-\beta_WS(g)}$ with $S(g)=\frac34[\delta(g,I)^2+\delta(g,e^{0.49i})^2]
\in[0,12]$, the three plaquettes through the path link and its partner and
the three through the path link and $I$.

\emph{Step 1, the torus.} For $q\in[q_{lo},q_{hi}]=[\frac{49}{100}-\alpha,
-\frac12+\alpha]\approx[-0.2327,0.2227]$, where $\alpha=\arccos\frac34$, the
maximiser of $\delta(g^{-1}\ell_a,I)$ at $g=e^{iq}$ is the far link when
$q\ge-0.005$ and the six near links when $q\le-0.005$, $m=2\sqrt2\sin(d(q)/2)
\in(\frac12,1)$ with $d(q)=\max\{q+\frac12,\frac{49}{100}-q\}$, and
\[
f_0(q)=q+\frac{\chi(q)}8\Bigl(\frac{244}{100}-7q\Bigr),\qquad\chi(q)=2-4
\sqrt2\sin\frac{d(q)}2 ;
\]
outside $[q_{lo},q_{hi}]$ some $\delta(g^{-1}\ell_a,I)\ge1$, $\chi=0$ and
$f_0(q)=q$. On $[q_{lo},-0.005]$, $\chi'=2\sqrt2\cos\frac{0.49-q}2>0$ and
$\frac{244}{100}-7q>0$, so, as $\chi(-0.005)=2-4\sqrt2\sin0.2475<0.6146$,
\[
f_0'\ge1-\tfrac78\chi\ge1-\tfrac78\cdot0.6146>0.46 :
\]
$f_0$ increases from $q_{lo}$ to $f_0(-0.005)=0.18501\ldots$. On
$[-0.005,q_{hi}]$,
\[
\chi'=-2\sqrt2\cos\tfrac{q+1/2}2<0,\qquad\chi''=\sqrt2\sin\tfrac{q+1/2}2>0,
\]
so $f_0''=\frac18\chi''(\frac{244}{100}-7q)-\frac74\chi'>0$: $f_0$ is strictly
convex, with $f_0'(-0.005^+)=-0.3858\ldots<0$ and $f_0'(q_{hi})=0.7087\ldots
>0$, a unique minimiser $q^*$, and $f_0'(0.0741)<0<f_0'(0.0742)$ places it,
while convexity gives $f_0(0.0741)+10^{-4}f_0'(0.0741)\le\gamma^*\le\min\{
f_0(0.0741),f_0(0.0742)\}$, the stated interval. For $\lambda\in\Lambda
\subset(0.168,0.171)$ a torus preimage $e^{iq}$ with $q\notin[q_{lo},q_{hi}]$
would need $q\equiv\lambda$ modulo $2\pi$, impossible. So the torus
preimages are: one root $q_L$ in $[q_{lo},-0.005]$, which lies in $[-0.0172,
-0.0156]$ because $f_0$ is increasing there and $f_0(-0.0172)<\gamma^*-10^{-3}$,
$f_0(-0.0156)>\gamma^*+10^{-3}$; and in $[-0.005,q_{hi}]$ none if $\lambda<
\gamma^*$, the point $q^*$ if $\lambda=\gamma^*$, and two if $\lambda>
\gamma^*$, as $f_0(-0.005)$ and $f_0(q_{hi})=q_{hi}$ exceed $\lambda$. These
two lie in $[0.05,0.1]$, where $f_0''>4.6$, since $f_0(0.05),f_0(0.1)>
\gamma^*+10^{-3}$, whence $\lambda-\gamma^*\ge\frac{4.6}2(q_\pm-q^*)^2$.
The values of $f_0$, $f_0'$ and $f_0''$ used in this step, and $\alpha\in
(0.7227,0.7228)$, are evaluations with $\sin$ and $\cos$ replaced by their
Taylor polynomials of degree ten, whose remainders are below $10^{-9}$ for
arguments in $[0,0.73]$, and with $1.41421356<\sqrt2<1.41421357$; on
$[0.05,0.1]$ the factors
$\chi''$, $-\chi'$ and $\frac{244}{100}-7q$ of $f_0''$ are monotone and
positive, and their values at the ends give $f_0''>4.8$.

\emph{Step 2, off the torus.} Conjugation by $h\in T$ fixes every $\ell_a$
and $c_\lambda$, so $V(hgh^{-1})=hV(g)h^{-1}$ and the preimages of $c_\lambda$
are invariant under it; every $g\notin T$ is conjugate to $g(q,s)=\cos s\,
e^{iq}+\sin s\,k$ with $s\in(0,\frac\pi2]$. The map $V$ is that of
Lemma~\ref{lem:foldtransverse} with the seven angles $\theta_a$ and
$\varpi_a=\frac18$, so $V_j=0$ and $V_k(g(q,s))=\sin s\,\Xi(q,s)$. Where
$\chi>0$, $\cos s\cos(\theta_a-q)>\frac34$ for every $a$, so $\cos(\theta_a
-q)>0$ and $\psi_a$ is at least the distance of $\theta_a-q$ to $2\pi\Z$.
These distances for the far link and for a near link add up to at least
$\frac{99}{100}$, so $\max_a\psi_a\ge\frac{99}{200}$, $m\ge2\sqrt2\sin
\frac{99}{400}$ and, by $\sin x\ge x-\frac{x^3}6$ and $4\sqrt2>5.6568$,
$\chi\le2-2m<0.6143$. Then $|Y|\le\frac\chi8\sum_a\psi_a<0.6143\cdot
\frac{7\pi}{32}<0.4223$ and $\cos|Y|\ge1-\frac12|Y|^2>0.9108$, while
$\sin|Y|/|Y|\le1$ and $0<\psi_a\cot\psi_a\le1$ bound the subtracted term
of $\Xi$ by $\frac78\chi<0.5376$. Hence $\Xi>\frac13$ at every point, also
where $\chi=0$ and $\Xi=1$, and $V_k(g(q,s))>0$ for $s\in(0,\frac\pi2]$:
$V(g)\notin T$ for $g\notin T$. So $V^{-1}(T)=T$, which with Step 1 gives
(i) except for regularity.

\emph{Step 3, the Jacobian at a torus point.} $D_gV$ at $g=e^{iq}$
commutes with the differential of conjugation by $e^{i\varphi}$, which
fixes the axial line $g\cdot i\R$ and rotates the transverse plane by
$2\varphi$; a linear map commuting with all these rotations preserves the
line and the plane and is a complex scalar $\lambda_\perp e^{i\omega}$ on the
plane. The axial eigenvalue is $f_0'(q)$, and $\lambda_\perp=\lVert\partial_s
V(g(q,s))|_{s=0}\rVert=|\partial_sV_k(q,0)|$, since $\partial_sg=k$ is a unit
transverse vector and $V_j=0$. So $\lvert\det D_gV\rvert=|f_0'(q)|
\lambda_\perp(q)^2$, and by Step~2, as $\Xi$ is continuous,
$\lambda_\perp(q)=\Xi(q,0)\in(\frac13,1]$. At $s=0$ and $q\in[q_{lo},
q_{hi}]$, $\psi_a=|\theta_a-q|$ and $|Y|=\Delta(q):=\frac\chi8(\frac{244}
{100}-7q)=f_0(q)-q$, so
\[
\lambda_\perp(q)=\cos\Delta-\frac{\sin\Delta}\Delta\,\frac\chi8\sum_a
(\theta_a-q)\cot(\theta_a-q).
\]
For $q\in[-0.0172,-0.0156]$ the near links are the maximiser, with $d=
\frac{49}{100}-q\in[0.5056,0.5072]$ and $\chi=2-4\sqrt2\sin\frac d2$, so
$0.07067<\frac\chi8<0.07315$ by $x-\frac{x^3}6\le\sin x\le x$ and
$5.6568<4\sqrt2<5.65686$. The partial fractions $x\cot x=1-2\sum_{n\ge1}
x^2/(n^2\pi^2-x^2)$, with $\frac1{1-u}\ge1+u$, $\sum_nn^{-2}=\frac{\pi^2}6$
and $\sum_nn^{-4}=\frac{\pi^4}{90}$, give $x\cot x\le1-\frac{x^2}3-
\frac{x^4}{45}$ for $0<|x|<\pi$. The far link has $|\theta_a-q|\ge0.4828$
and the near ones $|\theta_a-q|\ge0.5056$, so $\sum_a(\theta_a-q)^2>1.7668$,
$\sum_a(\theta_a-q)^4>0.4464$, and the subtracted term is at most
$\frac{\sin\Delta}\Delta$ times $0.07315\,(7-0.5889-0.0099)<0.4683$. Further
$\Delta\in[0.1801,0.1873]$, $\cos\Delta\ge1-\frac12\Delta^2>0.9824$ and
$\frac{\sin\Delta}\Delta\le1-\frac16\Delta^2+\frac1{120}\Delta^4<0.99461$,
so $\lambda_\perp>0.9824-0.99461\cdot0.4683>0.5166$ on this interval.
At $q_L$ the near links are the strict
maximiser and at $q_\pm$ the far link is, with $m\in(\frac12,1)$, so $V$ is
real-analytic near these points; $f_0'(q_L)\in[1.36,1.37]$ by the formula,
$f_0'(q_\pm)\ne0$ by strict convexity and $\lambda_\perp>0$, so $c_\lambda$
is regular for $\lambda\ne\gamma^*$, and~\eqref{eq:pathlaw} is the
continuous disintegration there. The weight of $g_L$ is at most $1/(1.36
\cdot0.5166^2)<2.78$, and those of $g_\pm$ are at least $e^{-12\beta_W}/
|f_0'(q_\pm)|$, as $\lambda_\perp\le1$, with $f_0'(q_\pm)\to f_0'(q^*)=0$.
This is (ii).

\emph{Step 4, the limits.} Let $f(g)=\delta(g,g^*)$, $1$-Lipschitz for
$\delta$ and at most $2\sqrt2$. For $\lambda\downarrow\gamma^*$,
$\pi_\lambda(f)\le2.78\cdot2\sqrt2/(w_-+w_+)+\sqrt2\max_\pm|q_\pm-q^*|\to0$,
and as $\pi_\lambda$ lives on three points converging to $\{g^*,g_L^*\}$,
$\pi_\lambda\to\delta_{g^*}$. For $\lambda\uparrow\gamma^*$, $\pi_\lambda=
\delta_{g_L(\lambda)}\to\delta_{g_L^*}$. For $\lambda\in\Lambda$, $q^*-q_L
(\lambda)\in[0.0897,0.0914]$, so $\pi_\lambda(f)=2\sqrt2\sin\frac{q^*-q_L}2
\ge0.1268$, and the Kantorovich duality $W_1^\delta(\pi_\lambda,\pi_{\lambda'})
\ge|\pi_\lambda(f)-\pi_{\lambda'}(f)|$ gives (iii).

\emph{Step 5, the exterior form.} Multiplying every path on the right by
$e^{it}$ gives $V(ge^{it};z_t)=V(g;z_0)e^{it}$, the covariance of $V^\sharp$
with $h_1=I$, $h_2=e^{-it}$. So $g$ solves $V(g;z_t)=c_{\gamma^*}$ iff
$g'=ge^{-it}$ solves $V(g';z_0)=c_{\gamma^*-t}$, with the same Jacobian,
and the action at $g=g'e^{it}$ under $z_t$ differs from $S(g')$ by at most
$6|t|$. Hence $\pi^{(t)}$ is the image of $\pi_{\gamma^*-t}$ under the
translation by $e^{it}$, which moves every point by $\sqrt2|t|$, with
weights multiplied by factors in $[e^{-6\beta_W|t|},e^{6\beta_W|t|}]$, and
the limits of Step~4 persist as $t\to0$; each non-path link moves by
$\sqrt2|t'-t|$. This is (iv).
\end{proof}

The mechanism is the one Proposition~\ref{prop:branches} exhibits: at the
fold the density $1/\lvert\det D_gV\rvert$ is infinite, two branches carry
all the mass on one side and do not exist on the other, and the Wilson
weight cannot repair it, since a vanishing Jacobian wins against any fixed
$e^{-\beta_WS}$. The configuration is bad for every $r\le\frac1{32}$. So item
(i) of Sec.~\ref{ssec:remains} in its original form, a Lipschitz bound for the
law~\eqref{eq:pathlaw} in the non-path links, is false; what can be asked is
the response of the law of all eight private links of a bad pair, in which
the non-path links are integrated over the bad set and
Lemma~\ref{lem:privatesubmersion} removes both the branches and the
density. Lemma~\ref{lem:wilsononly} settles that response for every link
that enters only the action; what remains is its response to the inside
links $u_a,w_a$, which move the fibre $\{V=c_k\}$ while the bad set does
not, and the question is the mass that the law gives to the set where the
fibre is tangent to the boundary of the bad set.

\emph{The site of a bad pair.} The response of the eight private links to
the inside links $u_a,w_a$ is avoided by putting those links into the
variables of the law. Let $k=(y,\mu)$, $k'=(y-e_\mu,\mu)$ and
$k''=(y+e_\mu,\mu)$. The inside links of $k'$ in $B(y)$ are the links
$u_a$ of $k$, and the inside links of $k''$ in $B(y+e_\mu)$ are the links
$w_a$ of $k$: consecutive pairs along $\mu$ share their inside
$\mu$-links. The \emph{site} of $k$ is the set $\mathcal S_k$ of the $24$
links $\ell_a$, $u_a$, $w_a$ ($a\ne0$ for the last two) and the path links
$\ell'_0$, $\ell''_0$ of $k'$ and $k''$, with the cost
$\sum_{e\in\mathcal S_k}\delta(\cdot,\cdot)$. Its links are based in
$B(y-e_\mu)\cup B(y)\cup B(y+e_\mu)$, and the cut-off averages that contain
a link of $\mathcal S_k$ are $V^\sharp_k$, which contains site links only,
$V^\sharp_{k'}$, whose other links are the non-path links $z'$ of $k'$ and
its inside links $u'$ in $B(y-e_\mu)$, and $V^\sharp_{k''}$, with $z''$ and
$w''$ in $B(y+2e_\mu)$. Every other link enters the law of the site only
through the Wilson weight.

\begin{lemma}[the law of a site]\label{lem:sitelaw}
Let $r\le\frac1{32}$, suppose $d(\ell'_a,c_{k'})$, $d(u'_a,I)$,
$d(\ell''_a,c_{k''})$, $d(w''_a,I)\le r$ for $a\ne0$, and let $E$ be a
measurable set of site variables contained in $\{d(u_a,I)\le r,\
d(w_a,I)\le r,\ a\ne0\}$. Then the law of the site given the exterior
$\sigma$, the three constraints $V^\sharp_k=c_k$, $V^\sharp_{k'}=c_{k'}$,
$V^\sharp_{k''}=c_{k''}$ and $E$ is
\[
\frac1Z\,e^{-\beta_WS}\mathbf 1_E\,J_{22}^{-1}\mathrm{vol}_{M_k}(d\ell\,du
\,dw)\,\frac{\delta_{\Gamma'}(d\ell'_0)}{\lvert\det D_{\ell'_0}V^\sharp_{k'}
\rvert}\,\frac{\delta_{\Gamma''}(d\ell''_0)}{\lvert\det D_{\ell''_0}
V^\sharp_{k''}\rvert},
\]
where $M_k=\{V^\sharp_k=c_k\}$ in the $22$ variables $(\ell,u,w)$, $J_{22}=
\det(DV^\sharp_kDV^{\sharp*}_k)^{1/2}\ge\sigma_0^3$ almost everywhere,
$\Gamma'=\Gamma'(z',u',u)$ and $\Gamma''=\Gamma''(z'',w'',w)$ are the
unique solutions of Proposition~\ref{prop:goodside} for $k'$ and $k''$, and
the two determinants lie in $[(1-\kappa_0)^3,(1+\kappa_0)^3]$.
\end{lemma}

\begin{proof}
Only the three named constraints involve site variables. For $k'$ the
hypothesis of Proposition~\ref{prop:goodside} holds, its inside links in
$B(y)$ being the $u_a$, which $E$ keeps within $r$ of $I$; so
$\ell'_0\mapsto V^\sharp_{k'}$ has the single regular preimage $\Gamma'$,
the Haar disintegration of $\ell'_0$ along it is the atom divided by the
determinant, and the determinant bounds are those of the proposition;
likewise for $k''$. The Haar disintegration of $(\ell,u,w)$ along
$V^\sharp_k$ is $J_{22}^{-1}\mathrm{vol}_{M_k}$ by the coarea formula.
Since $DV^\sharp_kDV^{\sharp*}_k$ is the sum over the variables of the
nonnegative terms $D_eV^\sharp_k(D_eV^\sharp_k)^*$, it dominates the sum
over the eight private links, which is at least $\sigma_0^2$ by
Lemma~\ref{lem:privatesubmersion}. The product of the three
disintegrations is the disintegration of the product Haar measure along
the three constraints, and the Wilson weight and $\mathbf 1_E$ multiply it.
\end{proof}

The constraint of the site's own pair is thus a fixed measure on
$M_k\cap E$: the exterior enters only through $S$, through the positions
$\Gamma'$, $\Gamma''$ of two atoms, and through two densities on the good
side, whose variation the next lemma bounds.

\begin{lemma}[the good-side density is log-Lipschitz]\label{lem:goodsidedensity}
Under the hypothesis of Proposition~\ref{prop:goodside}, let one link of
the pair move along a unit-speed geodesic. Then
$\bigl|\frac d{dt}\log\lvert\det D_gV\rvert\bigr|\le64.94$ when the link
is a non-path link and $\le32.47$ when it is an inside link.
\end{lemma}

\begin{proof}
By the proof of Proposition~\ref{prop:goodside}, $\lvert\det D_gV\rvert=
\lvert\det T\rvert$ with $T=I-\frac78E_N\bar L$, so $\frac d{dt}\log
\lvert\det T\rvert=\operatorname{tr}(T^{-1}\dot T)$, which is at most
$3\lVert T^{-1}\rVert\lVert\dot T\rVert$ on the three-dimensional $\g$, with
$\lVert T^{-1}\rVert\le(1-\kappa_0)^{-1}$ and $\dot T=-\frac78(\dot E_N\bar L
+E_N\dot{\bar L})$, $\lVert\bar L\rVert\le\Lambda_0:=\theta_0/\sin\theta_0
=1.02115$, $\lVert E_N\rVert\le1$.

For a power series $\varphi$ whose radius of convergence exceeds the
spectral radius of a normal operator $A$ with spectral projections $P_i$
and eigenvalues $\lambda_i$, the derivative is
$d\varphi(A)[B]=\sum_{i,j}\varphi[\lambda_i,\lambda_j]P_iBP_j$, with the
divided differences $\varphi[\lambda_i,\lambda_j]$ of
Daleckii--Krein~\cite{DK65}; the blocks $P_iBP_j$ are orthogonal for the
Hilbert--Schmidt product, so $\lVert d\varphi(A)[B]\rVert\le\max_{i,j}
\lvert\varphi[\lambda_i,\lambda_j]\rvert\lVert B\rVert_{HS}$, and by the
Hermite--Genocchi formula $\varphi[\lambda_i,\lambda_j]=\int_0^1\varphi'(
(1-u)\lambda_i+u\lambda_j)\,du$ this maximum is at most the maximum of
$\lvert\varphi'\rvert$ on the convex hull of the spectrum. With
$E_Y=e(\operatorname{ad}Y)$, $L_Y=f(\operatorname{ad}Y)$, $e(x)=(e^x-1)/x$,
$f(x)=x/(e^x-1)$, and $\lVert\operatorname{ad}W\rVert_{HS}=2\lVert W\rVert$,
this gives $\lVert\dot L_{Y}\rVert\le2M_L\lVert\dot Y\rVert$ and
$\lVert\dot E_N\rVert\le2M_E\lVert\dot N\rVert$, where $M_L$ and $M_E$ bound
$\lvert f'\rvert$ and $\lvert e'\rvert$ on the segments $i[-a',a']$,
$a'\le\sqrt2\cdot16r\le\frac{\sqrt2}2$, and $i[-b',b']$,
$b'\le\sqrt2\cdot14r\le0.6188$, which contain the spectra $\{0,\pm ia'\}$
of $\operatorname{ad}Y_x$ and $\{0,\pm ib'\}$ of $\operatorname{ad}N$. Since
$e'(z)=\int_0^1te^{tz}\,dt$, $\lvert e'(iy)\rvert\le\frac12$, so $M_E=\frac12$.
Since $f'(iy)=-\frac12-i\frac{\sin y-y}{4\sin^2(y/2)}$, and $y-\sin y\le
\frac{y^3}6$, $\sin\frac y2\ge\frac y2(1-\frac{y^2}{24})$,
$M_L\le\bigl(\frac14+\frac{a^2}{36}(1-\frac{a^2}{24})^{-4}\bigr)^{1/2}\le
0.5149$ at $a=\frac{\sqrt2}2$.

Along the motion the fixed point $X$ moves with $\lVert\dot X\rVert\le\dot x$,
$\dot x=1.1986$ for a non-path link and $0.5993$ for an inside link, by the
proof of Proposition~\ref{prop:goodside}. For a path that does not contain
the moving link, $\dot Y_x=-L_{Y_x}E_{-X}\dot X$, so $\lVert\dot Y_x\rVert\le
\Lambda_0\dot x$; for a path that contains it, $\log(e^Ye^{t\zeta'})=Y+
tL_{-Y}\zeta'+O(t^2)$ adds $\Lambda_0$. With $n=2$ moving paths for a
non-path link and $n=1$ for an inside link, $\lVert\dot N\rVert\le
\frac{\Lambda_0}{16}(14\dot x+n)$ and $\lVert\dot{\bar L}\rVert\le2M_L
\Lambda_0(\dot x+\frac n{14})$. Hence
\[
\Bigl|\frac d{dt}\log\lvert\det T\rvert\Bigr|\le\frac{21}8\,
\frac{2M_E\Lambda_0\lVert\dot N\rVert+\lVert\dot{\bar L}\rVert}{1-\kappa_0},
\]
which is at most $64.94$ and $32.47$ in the two cases, with
$(1-\kappa_0)^{-1}\le9.390$.
\end{proof}

\begin{theorem}[the site of a bad pair responds boundedly]\label{thm:site}
Under the hypotheses of Lemma~\ref{lem:sitelaw}, let $\sigma,\sigma'$ differ
only at one link $e'$ outside $\mathcal S_k$, and let $\pi(\cdot\mid\sigma)$
be the law of the site of that lemma. Then
\[
W_1\bigl(\pi(\cdot\mid\sigma),\pi(\cdot\mid\sigma')\bigr)\le C_{e'}\,
d(\sigma_{e'},\sigma'_{e'}),
\]
for the cost $\sum_{e\in\mathcal S_k}\delta$, with $C_{e'}=24\,n_p(e')
\beta_W$ if $e'$ enters only the Wilson weight, $n_p(e')\le6$ the number of
its plaquettes that contain a site link, $C_{e'}=197\beta_W+2206$ if $e'$
is a non-path link of $k'$ or $k''$, and $C_{e'}=87\beta_W+1103$ if $e'$
is an inside link of $k'$ in $B(y-e_\mu)$ or of $k''$ in $B(y+2e_\mu)$. The
constants do not depend on $c_k$, $c_{k'}$, $c_{k''}$, $E$ or the rest of
$\sigma$, and every branch of $V^\sharp_k=c_k$ inside the site is
integrated, not compared.
\end{theorem}

\begin{proof}
Move $\sigma_{e'}$ along a unit-speed geodesic, $0\le t\le T=d(\sigma_{e'},
\sigma'_{e'})$; geodesic balls of radius $r\le\frac1{32}$ are convex, so
the hypotheses of Lemma~\ref{lem:sitelaw} hold along the way. By that
lemma, $\pi_t=(\Phi_t)_*\mu_t$ with
$\Phi_t(\ell,u,w)=(\ell,u,w,\Gamma'_t,\Gamma''_t)$ and $\mu_t$ the law on
$M_k\cap E$ with density $h_t=e^{-\beta_WS_t}J'^{-1}_tJ''^{-1}_t$ against
the fixed measure $\mathbf 1_EJ_{22}^{-1}\mathrm{vol}_{M_k}$; plaquettes
without a site link are constant on $M_k$ and cancel. For $f$ Lipschitz
with constant one for the site cost, whose oscillation is at most the
diameter $24\cdot2\sqrt2$,
\[
\pi_T(f)-\pi_0(f)=(\mu_T-\mu_0)(f\circ\Phi_T)+\mu_0(f\circ\Phi_T-f\circ
\Phi_0).
\]
The second term is at most $\dot x\,T$ by Proposition~\ref{prop:goodside},
since one atom moves, and it vanishes when $e'$ enters only the Wilson
weight. For the first, $\frac d{dt}\mu_t(\varphi)=\Cov_{\mu_t}(\varphi,
\partial_t\log h_t)$ and $\lvert\Cov(\varphi,\psi)\rvert\le\frac14
\operatorname{osc}\varphi\operatorname{osc}\psi$, so the first term is at
most $24\sqrt2\,T\sup\lvert\partial_t\log h_t\rvert$, and
$\lvert\partial_t\log h_t\rvert\le\beta_W\lvert\partial_tS_t\rvert+
\lvert\partial_t\log J'_t\rvert$. Links of a plaquette moving at total
geodesic speed $v$ give $\lvert\dot s_p\rvert\le v/\sqrt2$, by the proof of
Lemma~\ref{lem:wilsononly}. If $e'$ enters only the Wilson weight,
$\operatorname{osc}\partial_tS_t\le\sqrt2\,n_p(e')$ and $J'$ does not move,
which gives $24n_p\beta_W$. If $e'=\ell'_a$, it shares at most one
plaquette with a site link, and the atom $\Gamma'$ moves at speed at most
$1.1986$ through its six plaquettes, so $\lvert\partial_tS_t\rvert\le(1+6
\cdot1.1986)/\sqrt2\le5.793$, and Lemma~\ref{lem:goodsidedensity} bounds the
density term by $64.94$; hence $C_{e'}\le24\sqrt2(5.793\beta_W+64.94)+
1.1986<197\beta_W+2206$. If $e'=u'_a$, it shares no plaquette with a site
link, the atom moves at speed at most $0.5993$, $\lvert\partial_tS_t\rvert
\le6\cdot0.5993/\sqrt2\le2.543$, and $C_{e'}\le24\sqrt2(2.543\beta_W+32.47)
+0.5993<87\beta_W+1103$. Kantorovich duality gives the bound on $W_1$.
\end{proof}

\emph{The eight private links alone.} The fold of
Proposition~\ref{prop:fold} is also reached by moving one inside link, and
the law of the eight private links restricted to a fixed set of non-path
links then has no response bound that holds for every such set. The
direction matters: a link $(x,\mu)$ with $o_\mu=0$ is a tree link when
$o_\nu=0$ for every $\nu>\mu$, so a block has $p_\mu=8-2^\mu$ active
inside $\mu$-links, $7$, $6$, $4$ and $0$ for $\mu=0,1,2,3$. For $\mu=3$
every $u_a$ and $w_a$ is a tree link, the law of the eight private links
does not depend on them, and Lemma~\ref{lem:wilsononly} is the whole
answer. For the other three directions the next two results show that
the answer depends on the set over which the non-path links are
integrated.

\begin{proposition}[an inside link at the fold]\label{prop:insidefold}
Take the configuration of Proposition~\ref{prop:fold} for a direction
$\mu\le2$, with $c_k=c_{\gamma^*}$ and the offsets chosen so that the
inside link $u_b$ of one of the six non-path links at the angle
$\frac{49}{100}$ is active. Replace $u_b$ by $u_b(t)=\operatorname{diag}
(e^{it},e^{-it})$, keep every other link, and let $\pi^{(t)}$ be the
law~\eqref{eq:pathlaw}. There is $\tau>0$ such that for $0<|t|<\tau$
every preimage of $c_k$ lies on the torus and is regular; for $t>0$ there
is one, $g_L(t)$, and for $t<0$ there are three, $g_L(t)$ and $g_\pm(t)=
e^{iq_\pm(t)}$ with $q_\pm(t)\to q^*$, where $g_L(t)\to g_L^*$. The weight
of $g_L(t)$ tends to that of $g_L^*$, at most $2.78$, and the weights of
$g_\pm(t)$ tend to infinity as $t\uparrow0$, for every $\beta_W\ge0$.
Hence $\pi^{(t)}\to\delta_{g^*}$ as $t\uparrow0$ and $\pi^{(t)}\to
\delta_{g_L^*}$ as $t\downarrow0$, and for every $\beta_W\ge0$ and
$\varepsilon>0$ there are $t<0<t'$ with $d(u_b(t),u_b(t'))=\sqrt2\,(t'-t)
<\varepsilon$ and $W_1^\delta(\pi^{(t)},\pi^{(t')})\ge0.126$.
\end{proposition}

\begin{proof}
\emph{The action and the paths.} The inside link $u_b$ has $\mu$-coordinate
$2y_\mu$ and the private links $2y_\mu+1$, and the two $\mu$-links of a
plaquette have the same $\mu$-coordinate, so $u_b$ shares no plaquette
with the path link and $S(g)$ is that of Proposition~\ref{prop:fold}. All
links lie in $T$, so conjugation by $T$ is still a symmetry, and the
fourteen paths of nonzero offset have the angles $-\frac12$ twice,
$\frac{49}{100}$ eleven times, and $\frac{49}{100}+t$ once, on the path from
$x_b$. For $g=g_0+g_1i+g_2j+g_3k$ with $g_0+ig_1=\varrho e^{iq}$,
$\varrho>0$, the real part of $g^{-1}e^{i\theta}$ is $\varrho\cos(\theta-q)$,
and $\delta(h,I)$ decreases in the real part of $h$; so the order of the
distances $\delta(v_x,I)$ is the order of the numbers $|\theta-q|$, for
every such $g$ and not only on $T$.

\emph{Localisation.} $V$ is jointly continuous in $(g,t)$ and $\SU(2)$ is
compact, and by Proposition~\ref{prop:fold}(i) the preimages of $c_k$ at
$t=0$ are $g_L^*$ and $g^*$. So for open neighbourhoods $U_L$ of $g_L^*$
and $U^*$ of $g^*$ there is $\tau>0$ such that every preimage at $|t|<\tau$
lies in $U_L\cup U^*$; take $\tau\le10^{-3}$.

\emph{Near $g^*$.} For $q\in[0.05,0.1]$ and $|t|\le10^{-3}$, $(\frac12+q)-
(\frac{49}{100}+|t|-q)\ge0.109$, so the far link is the strict maximiser,
$m=2\sqrt2\sin\frac{q+1/2}2\in(0.76,0.84)\subset(\frac12,1)$, and $V$ is
real-analytic in $(g,t)$ near $(g^*,0)$. On $T$ its angle is
\begin{gather*}
f(q;t)=f_0(q)+\frac{\chi_0(q)}{16}\,t ,\\
\chi_0(q)=2-4\sqrt2\sin\tfrac{q+1/2}2\in(0.32,0.48),
\end{gather*}
since only the angle sum changes, by $t$. Since $|\chi_0''|=\sqrt2\sin
\frac{q+1/2}2$ is less than $\frac12$, the second derivative of $f$
exceeds $4.6-10^{-4}$ on $[0.05,0.1]$, and by Step~1 of the proof of
Proposition~\ref{prop:fold} both $f(0.05;t)$ and $f(0.1;t)$ exceed
$\gamma^*+10^{-3}-\frac{|t|}{32}>\gamma^*$. Hence for $t>0$, $f(q;t)>f_0(q)\ge\gamma^*$ on
$[0.05,0.1]$ and there is no torus preimage in $U^*$, and for $t<0$,
$f(q^*;t)<\gamma^*$ and strict convexity give exactly two, $q_-(t)<q^*<
q_+(t)$, with $f'(q_\pm(t);t)\ne0$; since $f(\cdot;t)\to f_0$ in $C^2$ and
$q^*$ is the only zero of $f_0-\gamma^*$ on $[0.05,0.1]$, $q_\pm(t)\to q^*$
and $f'(q_\pm(t);t)\to f_0'(q^*)=0$. Off the torus, every $g\in U^*$ is
$T$-conjugate to $g(q,s)=\cos s\,e^{iq}+\sin s\,k$ with $s\ge0$ small and $q$
near $q^*$, and conjugation by $T$ preserves $d(\cdot,g^*)$. The
paths lie in $T$, so $V$ is the map of Lemma~\ref{lem:foldtransverse} with
the fourteen angles above and $\varpi_x=\frac1{16}$: $V_j=0$ and $V_k(q,s;t)=
\sin s\,\Xi_t(q,s)$, with $\Xi_t$ continuous in $(q,s,t)$, and
$\Xi_0(q^*,0)>\frac13$ by Step~2 of the proof of Proposition~\ref{prop:fold}.
So $\Xi_t>0$ near $(q^*,0,0)$ and $V_k(q,s;t)>0$ for small $s>0$:
shrinking $U^*$ and $\tau$, there is no preimage off $T$ in $U^*$. As in
Step~3 of that proof, $\lvert\det D_gV\rvert=|f'|\lambda_\perp^2$ at torus
points, with $\lambda_\perp=\Xi_t(q,0)\le1$; so the weights of $g_\pm(t)$
are at least $e^{-12\beta_W}/|f'(q_\pm(t);t)|\to\infty$.

\emph{Near $g_L^*$.} For $q\in[-0.0182,-0.0146]$ and $|t|\le10^{-3}$, the
six near paths are farther from $g$ than the far link by at least
$(\frac{49}{100}-q-10^{-3})-(\frac12+q)\ge0.0182$ in angle, and their
chordal distance $2\sqrt2\sin\frac{\theta}2$, $\theta\in[0.503,0.510]$,
lies in $(0.70,0.72)\subset(\frac12,1)$. Let $\Psi_+$ and $\Psi_-$ be the
cut-off averages computed with the maximum taken, respectively, at the
path from $x_b$, of angle $\frac{49}{100}+t$, and at an unmoved near path,
of angle $\frac{49}{100}$. Both are real-analytic in $(g,t)$ near
$(g_L^*,0)$, and both equal $V(\cdot;0)$ near $g_L^*$ at $t=0$, when the
two paths coincide. The difference of the real parts of the two path
variables is
\[
\varrho\bigl(\cos(\tfrac{49}{100}-q)-\cos(\tfrac{49}{100}+t-q)\bigr)
=2\varrho\sin(\tfrac{49}{100}+\tfrac t2-q)\sin\tfrac t2 ,
\]
and $\sin(\frac{49}{100}+\frac t2-q)>0.48$, so near $g_L^*$ the moved path
is the maximiser for $t>0$ and an unmoved one for $t<0$: $V=\Psi_+$ for
$t\ge0$ and $V=\Psi_-$ for $t\le0$. Since $D_g\Psi_\pm(g_L^*,0)=D_gV(g_L^*;0)$
is invertible, with determinant $f_0'(q_L^*)\lambda_\perp(q_L^*)^2>0$, the
implicit function theorem gives a closed ball $\bar U_L$ about $g_L^*$ and
$\tau>0$ such that each equation $\Psi_\pm(g;t)=c_k$, $|t|<\tau$, has
exactly one solution in $\bar U_L$, at which $D_g\Psi_\pm$ is invertible.
Conjugation by $T$ fixes $g_L^*$ and maps $\bar U_L$ onto itself, so the
solution is fixed by it and lies in $T$. This is the one preimage $g_L(t)$
in $U_L$, for either sign of $t$; it is regular, it tends to $g_L^*$, and
its weight tends to that of $g_L^*$, which is at most $2.78$ by
Proposition~\ref{prop:fold}(ii).

\emph{The limits.} For $t>0$, $\pi^{(t)}=\delta_{g_L(t)}\to\delta_{g_L^*}$.
For $t<0$, with $f=\delta(\cdot,g^*)$ and $w_\pm$ the weights of
$g_\pm(t)$, $\pi^{(t)}(f)\le2.78(1+o(1))\,2\sqrt2/(w_++w_-)+\max_\pm\delta(g_\pm(t),g^*)\to0$, so $\pi^{(t)}\to
\delta_{g^*}$. As $\delta(g^*,g_L^*)\ge0.1268$ by
Proposition~\ref{prop:fold}(iii), Kantorovich duality with $f$ gives the
last statement; $t\mapsto e^{it}$ has geodesic speed $\sqrt2$.
\end{proof}

So the path-link law responds to an inside link as it does to the
non-path links in Proposition~\ref{prop:fold}(iv). The law of all eight
private links is the one that the bad side asks about, and the next
theorem shows that its response to an inside link is not bounded
independently of the set $B$ of non-path links over which it is
restricted, in contrast with Lemma~\ref{lem:wilsononly}.

\begin{theorem}[no bound uniform in the restricting set]\label{thm:eightlinkuniform}
In the configuration of Proposition~\ref{prop:insidefold}, let $z_0$ be its
seven non-path links, let $B_\varepsilon$ be the set of $z$ with
$d(\ell_a,\ell_a(z_0))<\varepsilon$ for $a\ne0$, and let $Q_{t,\varepsilon}$
be the law of the eight private links given $u_b=u_b(t)$, the other links,
$V^\sharp_k=c_k$ and $z\in B_\varepsilon$, that is $\frac1Z\mathbf
1_{B_\varepsilon}J_8^{-1}e^{-\beta_WS}\mathrm{vol}_M$. For every $\beta_W
\ge0$ and $L>0$ there are $t<0<t'$ with $\sqrt2\,(t'-t)<1/L$ and
$\varepsilon>0$ such that
\[
W_1\bigl(Q_{t,\varepsilon},Q_{t',\varepsilon}\bigr)\ge0.12
\]
for the cost $\sum_a\delta(\ell_a,\ell'_a)$. For $\varepsilon<0.4$ the set
$B_\varepsilon$ lies in the bad set $\{\max_{a\ne0}d(\ell_a,c_k)>r\}$ for
every $r\le\frac1{32}$. So there is no constant $C$, for any $\beta_W$,
with $W_1\le C\,d(u_b,u'_b)$ for the law of the eight private links
restricted to every fixed measurable set of non-path links.
\end{theorem}

\begin{proof}
\emph{Step 1, the fibre over $B_\varepsilon$.} Fix $t$ with $0<|t|<\tau$,
and let $g_1,\dots,g_n$ be the preimages at $z_0$ of
Proposition~\ref{prop:insidefold}, all regular.
By compactness and continuity, for small $\varepsilon$ every solution of
$V(g,z)=c_k$ with $z\in B_\varepsilon$ has $g$ in one of disjoint balls
$U_i$ about the $g_i$. At $g_\pm(t)$ ($t<0$) the far link is the strict
maximiser, and at $g_L(t)$ for $t>0$ the moved path is, by the margins of
that proof; there $V$ is real-analytic in $(g,z)$ near $(g_i,z_0)$, and the
implicit function theorem gives a smooth $G_i$ on $B_\varepsilon$ with
$M\cap(U_i\times B_\varepsilon)=\{(G_i(z),z)\}$. At $g_L(t)$ for $t<0$ the
maximum at $(g_i,z_0)$ is attained by the six functions $m_a=\delta(g^{-1}
\ell_a,I)$ of the near offsets $a$ (for $a=b$ through the path from
$x'_b$) and by no other path, since the moved path is shorter by a margin
proportional to $|t|$ and the far link by $0.0182$. Near $(g_i,z_0)$, $V$
equals at each point one of the six real-analytic functions $\Psi_a=g\exp(
\phi(m_a)N)$, one with the largest $m_a$, and at $z=z_0$ the six coincide
as functions of $g$. In the chart $F(X,z)=\log(c_k^{-1}V(g_ie^X,z))$,
with $F_a$ defined from $\Psi_a$ in the same way, the derivatives
$D_XF_a(0,z_0)$ are therefore one invertible map $A_i$, and the function $s\mapsto F(X+s(X'-X),z)$ is
a continuous selection of finitely many $C^1$ functions; at a point of
differentiability that is not an isolated point of any of the closed sets
where it equals one of them, its derivative equals theirs, and the
exceptional points are countable. Hence, for $\lVert X\rVert,\lVert X'
\rVert\le\varrho$ and $z\in B_\varepsilon$,
\[
\bigl\lVert F(X',z)-F(X,z)-A_i(X'-X)\bigr\rVert\le\eta\,\lVert X'-X\rVert,
\]
with $\eta=\eta(\varrho,\varepsilon)\to0$, as every $D_X F_a$ is within
$\eta$ of $A_i$ there. With $\eta\lVert A_i^{-1}\rVert\le\frac12$ and
$\varepsilon$ small, $X\mapsto X-A_i^{-1}F(X,z)$ is a contraction of the
$\varrho$-ball into itself, and $V(\cdot,z)=c_k$ has exactly one solution
$G_i(z)$ there, Lipschitz in $z$ with constant at most $2\lVert A_i^{-1}
\rVert\operatorname{Lip}_zV$. In all cases $M\cap(\SU(2)\times
B_\varepsilon)$ is the disjoint union of the graphs $\Gamma_i$ of the
$G_i$, and $\lvert\det D_gV\rvert$, wherever $V$ is differentiable on
$\Gamma_i$, lies within a factor $1\pm\eta'$ of $\lvert\det A_i\rvert$,
$\eta'\to0$ with $\varrho,\varepsilon$.

\emph{Step 2, the density on a graph.} At a point of $\Gamma_i$ where $V$ is
differentiable and $G_i$ is differentiable at $z$, write $DV=(A\ B)$ with
$A=D_gV$, $B=D_zV$; then $DG_i=-A^{-1}B$, and by the determinant identity
$\det(I+PQ)=\det(I+QP)$,
\[
J_8=\det(AA^*+BB^*)^{1/2}=\lvert\det A\rvert\det(I+DG_i^*DG_i)^{1/2}.
\]
The second factor is the area element of the Lipschitz graph $\Gamma_i$
over $z$, so $J_8^{-1}\mathrm{vol}_M=\lvert\det D_gV\rvert^{-1}dz$ on
$\Gamma_i$, $dz$ Haar measure on the seven links carried by $G_i$,
provided the two differentiability conditions hold for almost every $z$.
For $G_i$ this is Rademacher's theorem. $V$ is differentiable at
$(G_i(z),z)$ except where two of the six $m_a$ tie, and for $a\ne a'$ the
tie set is null: write $\ell_a=he^{is}$ along the circles $\ell_aT$, along
which Haar measure is uniform, fix the other coordinates, and let
$\psi(s)$ be $m_a-m_{a'}$ at $(G_i(z_s),z_s)$. Its almost-everywhere
derivative is at least $\partial_sm_a-\lVert D_gm_a-D_gm_{a'}\rVert\,
\sqrt2\operatorname{Lip}G_i$; here $\partial_sm_a=\sqrt2\cos\frac\theta2$
on $T$, with $\theta$ the angle of $g^{-1}\ell_a$, which is at least
$1.36$ at $(g_i,z_0)$ and exceeds $1.3$ near it, while $D_gm_a-D_gm_{a'}$ vanishes at $z=z_0$, where
$\ell_a=\ell_{a'}$. So $\psi$ is strictly increasing for small $\varrho,
\varepsilon$, has one zero on each circle, and the tie set is null by
Fubini, the circles meeting $B_\varepsilon$ in arcs.

\emph{Step 3, the limit $\varepsilon\to0$.} By Steps 1 and 2,
\[
Q_{t,\varepsilon}(\varphi)=\frac{\sum_i\int_{B_\varepsilon}\varphi(G_i(z),
z)\,e^{-\beta_WS}\lvert\det D_gV\rvert^{-1}\,dz}{\sum_i\int_{B_\varepsilon}
e^{-\beta_WS}\lvert\det D_gV\rvert^{-1}\,dz},
\]
the integrands evaluated at $(G_i(z),z)$. As $\varepsilon\to0$, $G_i(z)\to
g_i$ uniformly on $B_\varepsilon$ and the weights converge uniformly to
those of $g_i$ in $\pi^{(t)}$, so $Q_{t,\varepsilon}(\varphi)\to\pi^{(t)}
(\varphi(\cdot,z_0))$ for every continuous $\varphi$.

\emph{Step 4, the gap.} Let $\varphi(\ell)=\delta(\ell_0,g^*)$, which is
$1$-Lipschitz for the cost. By Proposition~\ref{prop:insidefold} choose
$t<0<t'$ with $\sqrt2\,(t'-t)<1/L$, $\pi^{(t)}(\varphi)\le0.0017$ and
$\pi^{(t')}(\varphi)\ge0.1268-0.0017$, then $\varepsilon$ by Step~3 with
$|Q_{t,\varepsilon}(\varphi)-\pi^{(t)}(\varphi)|\le0.0017$ and likewise
for $t'$. Kantorovich duality gives $W_1\ge0.1268-4\cdot0.0017=0.12$.
Finally $d(\ell_a(z_0),c_k)\ge\sqrt2\,(\frac{49}{100}-\gamma^*)>0.45$ for the
near links, so $B_\varepsilon$ lies in the bad set for $\varepsilon<0.4$.
\end{proof}

The proof uses that $B_\varepsilon$ is chosen after $t$ and $t'$: the
boundary of $B_\varepsilon$ meets the fibre near a fold of its projection
to the non-path links, which is the tangency named after
Proposition~\ref{prop:fold}. On a bad block the labels of
Sec.~\ref{ssec:factorisation} restrict the non-path links to two sets only, and neither has its boundary
near a fold.

\begin{proposition}[the sets of the labels]\label{prop:eightlabels}
Let $k=(y,\mu)$, $r\le\frac1{32}$, and fix every link other than the eight
private links of $k$. The event that the labels of a set of blocks
containing $y$ take given values, with $y$ bad, restricts $z$ to
$\SU(2)^7$ if $y$ is bad through a coarse plaquette or through a non-path
active link that is not private to $k$, and to
\[
B^{\mathrm{bad}}_r=\Bigl\{z:\max_{a\ne0}d(\ell_a,c_k)>r\Bigr\}
\]
otherwise. In the second case $d(u_a,I),d(w_a,I)\le r$ for $a\ne0$, and
over the shell $\{z:r\le\max_{a\ne0}d(\ell_a,c_k)\le\frac1{32}\}$, which
contains the boundary of $B^{\mathrm{bad}}_r$, the fibre $M$ is the graph
of one smooth map $z\mapsto g(z)$, with $\lvert\det D_gV\rvert^{-1}\in
[0.147,828]$ and $J_8^{-1}\mathrm{vol}_M=\lvert\det D_gV\rvert^{-1}dz$.
\end{proposition}

\begin{proof}
The private links of $k$ are non-path active links of $k$ only, so they
enter the label of $y$ and of no other block, and the label of $y$ is the
union of the events $G_e^c$ over the non-path active links $e$ of the
four pairs based at $y$ and of the coarse events at the corner $y$. Given
the other links, this union is everything when one of its other members
holds, and is $B^{\mathrm{bad}}_r$ otherwise; in the second case the
fourteen inside $\mu$-links of $k$, which are non-path active links of $k$
or tree links, are within $r$ of $I$. Over the shell the hypothesis of
Proposition~\ref{prop:goodside} holds, so $V=c_k$ has exactly one solution,
regular, with the stated density, and it is smooth in $z$ by the implicit
function theorem, the cut-off being one; Step~2 of the proof of
Theorem~\ref{thm:eightlinkuniform} gives the last identity.
\end{proof}

\emph{The relative chart.} The folds of
Proposition~\ref{prop:insidefold} and Theorem~\ref{thm:eightlinkuniform}
are folds of the projection of the fibre $M=\{V^\sharp_k=c_k\}$ to the
seven non-path links. In the coordinates $g=\ell_0$ and
$\xi_a=g^{-1}\ell_a$, $a\ne0$, the fibre is a single graph over $\xi$ as
soon as the inside links of $B(y)$ are within $\frac1{32}$ of $I$, and the
response of the law of the eight private links to an inside link reduces
to one condition on a Jacobian. In these coordinates the paths are
\[
v_{x_a}=g^{-1}u_ag\,\xi_a,\qquad v_{x'_a}=\xi_aw_a,\qquad v_{2y}=I,
\]
so $V^\sharp_k=g\,E(g,\xi)$ with $E=\exp(\chi N)$, $\chi=\phi(m)$,
$m=\max_x\delta(v_x,I)$ and $N=\frac1{16}\sum_x\log v_x$, and $E$
depends on $g$ only through the conjugates $\tilde u_a=g^{-1}u_ag$. For
fixed $g$ the map $(\ell_a)_{a\ne0}\mapsto\xi$ preserves Haar measure.
With $\alpha=2\arcsin\frac1{2\sqrt2}$ and $\Lambda=\alpha/\sin\alpha$ as
in Sec.~\ref{ssec:smallfibres}, put
\begin{gather*}
\lambda=\frac1{32}\Bigl(2\sqrt2\cdot\frac78\sqrt2\,\alpha+\frac7{16}
\sqrt2\,\Lambda\Bigr)<0.1002,\\
L=\frac{2\cdot\frac78\sqrt2\,\alpha+\frac1{16}\Lambda}{1-\lambda}<2.064 ,
\end{gather*}
by $0.7227<\alpha<0.7228$, $\Lambda<1.0927$ and $\sqrt2<1.41422$.

\begin{lemma}[the relative chart]\label{lem:relchart}
Fix every link other than the eight private links of $k$, and suppose
$d(u_a,I)\le\frac1{32}$ for $a\ne0$; the links $w_a$ are arbitrary.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For fixed $\xi$, $d(E(g,\xi),E(g',\xi))\le\lambda\,d(g,g')$, and
$V^\sharp_k=c_k$ has exactly one solution $g=G(\xi)$, the fixed point of
the contraction $g\mapsto c_kE(g,\xi)^{-1}$.
\item If one link $u_b$ or $w_b$ moves from $e$ to $e'$, the $u_a$
staying within $\frac1{32}$ of $I$, then $d(G(\xi),G'(\xi))\le L\,d(e,e')$
for every $\xi$, and the eight private links $G(\xi)$, $G(\xi)\xi_a$ move
by at most $8L\,d(e,e')$ in the cost $\sum_a\delta$.
\item Wherever $g\mapsto F(g)=gE(g,\xi)$ is differentiable, its
differential has singular values in $[1-\lambda,1+\lambda]$, so
$D(\xi)=\lvert\det D_gF(G(\xi))\rvert\in[(1-\lambda)^3,(1+\lambda)^3]
\subset[0.728,1.332]$.
\item For almost every $c_k$ and every measurable set $B$ of non-path
links, the law $\frac1Z\mathbf 1_BJ_8^{-1}e^{-\beta_WS}\mathrm{vol}_M$ of
the eight private links is the image under $\xi\mapsto(G(\xi),G(\xi)\xi)$
of
\begin{gather*}
\hat Q(d\xi)=\frac1Z\,\mathbf 1_B(G(\xi)\xi)\,e^{-\beta_WS}\,D(\xi)^{-1}
\,d\xi ,\\
Z=\int\mathbf 1_B(G(\xi)\xi)\,e^{-\beta_WS}D(\xi)^{-1}d\xi ,
\end{gather*}
$S$ evaluated at $(G(\xi),G(\xi)\xi)$ and $d\xi$ Haar measure on
$\SU(2)^7$.
\end{enumerate}
If every $u_a$ equals $I$, then $E$ does not depend on $g$, $D\equiv1$,
and (ii) holds with $L$ replaced by $1.857$. If every $w_a$ equals $I$,
the same holds with $u$ arbitrary in the coordinates $\xi_a=\ell_ag^{-1}$,
in which $V^\sharp_k=\exp(\chi N')\,g$ with $N'=\frac1{16}\sum_x\log(P_x
g^{-1})$, $P_{x_a}g^{-1}=u_a\xi_a$ and $P_{x'_a}g^{-1}=\xi_a$.

More generally, put $\kappa=\frac74\sqrt2\,\alpha+\frac7{16}\Lambda$, so
that $\kappa<2.2670$, and
\[
\sigma_u=\max_{a\ne0}\lVert\operatorname{Ad}(u_a)-1\rVert,\qquad
\sigma_w=\max_{a\ne0}\lVert\operatorname{Ad}(w_a)-1\rVert .
\]
If $\sigma_u<1/\kappa$, then (i)--(iv) hold for every $w$ with $\lambda$
replaced by $\lambda_u=\kappa\sigma_u$ and $L$ by $L_u=(\frac74\sqrt2\,
\alpha+\frac1{16}\Lambda)/(1-\lambda_u)$, the range of $D$ being
$[(1-\lambda_u)^3,(1+\lambda_u)^3]$, provided in (ii) that $\sigma_u<1/
\kappa$ along the move. If $\sigma_w<1/\kappa$, the same holds for every
$u$ in the coordinates $\xi_a=\ell_ag^{-1}$, with $\sigma_w$ in place of
$\sigma_u$; there $P_{x'_a}g^{-1}=\xi_a\,gw_ag^{-1}$. As $\lVert\operatorname
{Ad}(u)-1\rVert=2\sin\theta$ for $u$ with eigenangles $\pm\theta$,
$\theta\in[0,\pi]$, the first condition holds when $\sin\theta\le0.2205$
for every $u_a$, $a\ne0$, and $d(u_a,I)\le\frac1{32}$ gives $\lambda_u
\le\lambda$.
\end{lemma}

\begin{proof}
(i) Let $g_t=ge^{t\zeta}$, $\lVert\zeta\rVert=1$. If $d(u,I)=\sqrt2\,
\theta$, then $\operatorname{Ad}(u)-1$ has the eigenvalues $0$ and
$e^{\pm2i\theta}-1$, so its norm is $2\sin\theta\le\sqrt2\,d(u,I)$, and by
bi-invariance and $d(e^A,e^B)\le\lVert A-B\rVert$,
\begin{multline*}
d(\tilde u_a(t),\tilde u_a(t'))=d\bigl(e^{(t'-t)\operatorname{Ad}(\tilde
u_a^{-1})\zeta},e^{(t'-t)\zeta}\bigr)\\
\le\sqrt2\,d(u_a,I)\,|t'-t| .
\end{multline*}
So each $v_{x_a}$ moves at geodesic speed at most $\frac{\sqrt2}{32}$,
and the other paths are fixed. Since $\delta(\cdot,I)$ is $1$-Lipschitz
for $d$, $m$ moves at speed at most $\frac{\sqrt2}{32}$ and $\chi$ at most
$\frac{2\sqrt2}{32}$. On an interval where $\chi>0$, every $\delta(v_x,I)
<1$, so every eigenangle $\theta$ of $v_x$ has $2\sqrt2\sin\frac\theta2<1$,
$\theta<\alpha$, $\lVert\log v_x\rVert=\sqrt2\,\theta<\sqrt2\,\alpha$, and
the differential of $\log$ along the path has norm at most $\Lambda$; the
two paths of offset zero contribute nothing, so $\lVert N\rVert\le
\frac78\sqrt2\,\alpha$ and $N$ moves at speed at most $\frac7{16}\Lambda
\frac{\sqrt2}{32}$. Hence $Y=\chi N$ moves at speed at most $\lambda$
there. The set where $\chi>0$ is open and $Y=0$ off it, so $Y$ is
$\lambda$-Lipschitz along the whole geodesic, and $d(E(g),E(g'))\le
\lVert Y(g)-Y(g')\rVert\le\lambda\,d(g,g')$. Since $V^\sharp_k=gE(g,\xi)$,
the equation $V^\sharp_k=c_k$ reads $g=c_kE(g,\xi)^{-1}$, and
$d(c_kE^{-1},c_kE'^{-1})=d(E,E')$: the map is a contraction of the
complete space $\SU(2)$, with a unique fixed point.

(ii) A unit-speed move of $u_b$ moves $\tilde u_b$ and $v_{x_b}$, and a
move of $w_b$ moves $v_{x'_b}$, at speed one, and no other path; so $m$
moves at speed at most $1$, $\chi$ at most $2$, $N$ at most
$\frac1{16}\Lambda$, and $Y$ at fixed $(g,\xi)$ at most
$2\cdot\frac78\sqrt2\,\alpha+\frac1{16}\Lambda=(1-\lambda)L$. For the two
fixed points, $d(G,G')\le d(E(G),E(G'))+(1-\lambda)L\,d(e,e')$, with
$E,E'$ before and after the move at the same point, so $d(G,G')\le\lambda
d(G,G')+(1-\lambda)L\,d(e,e')$. The geodesic ball of radius $\frac1{32}$
is convex, so the hypothesis holds along the move. The eight private
links are $G$ and $G\xi_a$, each at distance $d(G,G')$ from its new value,
and $\delta\le d$.

(iii) The derivative of $F$ along $ge^{t\zeta}$, translated back to the
identity, is $F^{-1}\dot F=\operatorname{Ad}(E^{-1})\zeta+E^{-1}\dot E$,
and $E^{-1}\dot E=E_{-Y}\dot Y$ has norm at most $\lVert\dot Y\rVert\le
\lambda$ by (i). So $D_gF=\operatorname{Ad}
(E^{-1})(I+K)$ with $\lVert K\rVert\le\lambda$, and $\operatorname{Ad}
(E^{-1})$ is an isometry.

(iv) For fixed $\xi$, $(1-\lambda)d(g,g')\le d(F(g),F(g'))\le(1+\lambda)
d(g,g')$ by (i) and bi-invariance, and $F$ is onto by (i), so $F$ is a
bi-Lipschitz homeomorphism of $\SU(2)$ with inverse $c\mapsto G_c(\xi)$.
The area formula gives $\int h(F(g))\lvert\det D_gF\rvert\,dg=\int h(c)\,dc$,
so for bounded measurable $\psi$ and $f$,
\begin{multline*}
\int\!\!\int\psi(F(g,\xi))f(g,\xi)\,dg\,d\xi\\
=\int\psi(c)\int
\frac{f(G_c(\xi),\xi)}{\lvert\det D_gF(G_c(\xi),\xi)\rvert}\,d\xi\,dc ,
\end{multline*}
the Jacobian being defined at $(G_c(\xi),\xi)$ for almost every $\xi$ for
almost every $c$, by Fubini and the area formula applied to the null set
where $F$ is not differentiable. The inner integral is a disintegration of
Haar measure on the eight links along $V^\sharp_k$; so is
$J_8^{-1}\mathrm{vol}_M$ by the coarea formula, and two disintegrations
agree for almost every $c$. Multiplying by $\mathbf 1_Be^{-\beta_WS}$ gives
(iv). If every $u_a=I$, then $\tilde u_a=I$, $E=E(\xi)$, $\lambda$ may be
taken zero and the speed bound of (ii) is $1.857$. If every $w_a=I$,
multiplying the paths by $g^{-1}$ on the right and conjugating the
logarithms by $g$ gives the stated form, in which $g$ enters only as the
right factor; the same proof applies with $\lambda=0$, and right
translation preserves Haar measure.

For the last part, the hypothesis on $u$ enters the proof only through the
speed of $\tilde u_a$ in (i), which is at most $\lVert\operatorname{Ad}
(\tilde u_a^{-1})-1\rVert=\lVert\operatorname{Ad}(u_a)-1\rVert\le\sigma_u$,
since $\operatorname{Ad}(\tilde u_a^{-1})$ is conjugate to $\operatorname
{Ad}(u_a)^{-1}$ and $\operatorname{Ad}(u_a)$ is orthogonal. With this
bound, $m$ moves at speed at most $\sigma_u$, $\chi$ at most $2\sigma_u$
and $N$ at most $\frac7{16}\Lambda\sigma_u$, so $Y$ is $\kappa\sigma_u
$-Lipschitz in $g$, and (i)--(iv) follow as before. In the coordinates
$\xi_a=\ell_ag^{-1}$, conjugating by $g$ gives $V^\sharp_k=\exp(\chi N')\,g$
with $N'=\frac1{16}\sum_x\log(P_xg^{-1})$, $P_{x_a}g^{-1}=u_a\xi_a$ and
$P_{x'_a}g^{-1}=\xi_a\,gw_ag^{-1}$, and $m=\max_x\delta(P_xg^{-1},I)$; so
$g$ enters $N'$ and $m$ only through $gw_ag^{-1}$, which moves at speed at
most $\sigma_w$, and the fixed-point equation $g=E'(g,\xi)^{-1}c_k$,
$E'=\exp(\chi N')$, is treated in the same way. Finally $\kappa<2.2670$
by $\alpha<0.7228$, $\Lambda<1.0927$ and $\sqrt2<1.41422$, and $2\cdot
0.2205\cdot2.2670<1$.
\end{proof}

The normaliser has a lower bound that does not depend on the chart. Let
$S_{\mathrm{dep}}$ be the sum of $1-\frac12\ReTr U_p$ over the plaquettes
that contain a private link of $k$; the other plaquettes do not depend on
the eight links and cancel from the normalised law, so $S$ may be replaced
by $S_{\mathrm{dep}}$, and $Z$ below is defined with it.

\begin{lemma}[the normaliser]\label{lem:relnorm}
There are $36$ plaquettes that contain a private link of $k$, so $0\le
S_{\mathrm{dep}}\le72$. For every $c_k$, every inside and exterior link and
every $\beta_W\ge0$,
\[
Z_{\SU(2)^7}\ge\tfrac12e^{-72\beta_W},\qquad
Z_{B^{\mathrm{bad}}_r}\ge\bigl(\tfrac12-b_r\bigr)e^{-72\beta_W},
\]
with $b_r=(2\vartheta-\sin2\vartheta)/(2\pi)$ and $\vartheta=r/\sqrt2$,
where $Z_B=\int\mathbf 1_Be^{-\beta_WS_{\mathrm{dep}}}J_8^{-1}\mathrm{vol}_M$,
and $b_r<2.3\cdot10^{-6}$ for $r\le\frac1{32}$.
\end{lemma}

\begin{proof}
A private link $(x'_a,\mu)$ lies in two plaquettes of each plane $\{\mu,
\nu\}$, at $x'_a$ and at $x'_a-e_\nu$, and the other $\mu$-link of exactly
one of them, $(x'_a\pm e_\nu,\mu)$, is private. So the $48$ incidences
cover $12$ plaquettes twice and $24$ once, $36$ in all, each term lying
in $[0,2]$. Let $A$ be the set of configurations with $\ell_0=c_k$ and
$\Re\Tr(c_k^{-1}u_1\ell_1)<0$. There $v_{x_1}=c_k^{-1}u_1\ell_1$ has
$\delta(v_{x_1},I)^2=4-2\Re\Tr v_{x_1}>4$, so $m>1$ near $A$, the cut-off
vanishes and $V^\sharp_k=\ell_0$ near $A$: the fibre contains $A$, and on it
$D_{\ell}V^\sharp_k$ is the projection to the path link, so $J_8=1$ and
$\mathrm{vol}_M$ is Haar measure in $\ell_1,\dots,\ell_7$. The map $\ell_1
\mapsto c_k^{-1}u_1\ell_1$ preserves Haar measure and $X\mapsto-X$ exchanges
the signs of $\Re\Tr X$, so $A$ has Haar measure $\frac12$ in $(\ell_a)_{a
\ne0}$; with $S_{\mathrm{dep}}\le72$ this is the first bound. A point of
$A$ outside $B^{\mathrm{bad}}_r$ has $d(\ell_1,c_k)\le r$, a geodesic ball
whose Haar measure is $\frac2\pi\int_0^\vartheta\sin^2t\,dt=b_r$, the Haar
density of the eigenangle $t\in[0,\pi]$ being $\frac2\pi\sin^2t$ and
$d=\sqrt2\,t$. Finally $2\vartheta-\sin2\vartheta\le\frac43\vartheta^3$
gives $b_r\le\frac{2\vartheta^3}{3\pi}\le\frac2{3\pi(32\sqrt2)^3}<2.3\cdot
10^{-6}$.
\end{proof}

\begin{theorem}[the response in the relative chart]\label{thm:relresponse}
Let $k$ be as in Lemma~\ref{lem:relchart}, let $B$ be $\SU(2)^7$ or
$B^{\mathrm{bad}}_r$ with $r<\frac1{32}$, and in the second case suppose
also $d(w_a,I)\le\frac1{32}$ for $a\ne0$. Let one of the links $u_b$,
$w_b$, $b\ne0$, move from $e$ to $e'$, the hypotheses holding along the
geodesic, and write $Q,Q'$ for the two laws of the eight private links,
$\hat Q,\hat Q'$, $D,D'$ for the objects of Lemma~\ref{lem:relchart}(iv).
Suppose that
\[
\textup{(J)}\qquad\int\bigl\lvert\log D-\log D'\bigr\rvert\,d\hat Q\le
K\,d(e,e')
\]
for every such pair along the geodesic. Then, for the cost $\sum_a\delta$,
\begin{multline*}
W_1(Q,Q')\le\bigl(16.52+2898\beta_W+41.37K\\
+238.1\,\iota\,e^{72\beta_W}\bigr)\,d(e,e'),
\end{multline*}
with $\iota=0$ for $B=\SU(2)^7$ and $\iota=1$ for $B=B^{\mathrm{bad}}_r$.
If every $u_a$ equals $I$ and $e$ is a link $w_b$, or every $w_a$ equals
$I$ and $e$ is a link $u_b$, then \textup{(J)} holds with $K=0$, and for
$B=\SU(2)^7$ the bound holds with $u$, respectively $w$, otherwise
arbitrary. For $B=\SU(2)^7$ and $\sigma_u<1/\kappa$ along the move, or
$\sigma_w<1/\kappa$ in the coordinates $\xi_a=\ell_ag^{-1}$, with
$\lambda_u,L_u$ of Lemma~\ref{lem:relchart} (respectively $\lambda_w,L_w$)
and (J) in that chart,
\[
W_1(Q,Q')\le\Bigl(8L_u+16\sqrt2\,R_u\bigl(24\sqrt2\,L_u\beta_W+K\bigr)
\Bigr)\,d(e,e'),
\]
where $R_u=(1+\lambda_u)^3/(1-\lambda_u)^3$.
\end{theorem}

\begin{proof}
Since $W_1$ is a metric, it suffices to prove the bound with an error
$o(d(e,e'))$ for nearby pairs and to add along a subdivision of the
geodesic. Couple $\hat Q$ and $\hat Q'$ so that $\xi=\xi'$ with
probability $1-\mathrm{TV}(\hat Q,\hat Q')$, and use the maps of
Lemma~\ref{lem:relchart}(iv): by (ii) of that lemma the cost is at most
$8L\,d(e,e')<16.52\,d(e,e')$ where $\xi=\xi'$, and at most the diameter
$8\cdot2\sqrt2$ otherwise. So $W_1\le16.52\,d(e,e')+16\sqrt2\,
\mathrm{TV}(\hat Q,\hat Q')$, and with $f,f'$ the unnormalised densities,
$\mathrm{TV}(\hat Q,\hat Q')\le\frac1Z\int\lvert f-f'\rvert\,d\xi$.

\emph{The action.} The links $u_b,w_b$ share no plaquette with a private
link, the two $\mu$-links of a plaquette having one $\mu$-coordinate, so
$S_{\mathrm{dep}}$ changes only through the eight links, each of which moves
by at most $L\,d(e,e')$. Each of the $48$ incidences of a private link
with a plaquette contributes at most $\frac1{\sqrt2}$ times its speed, by the
proof of Lemma~\ref{lem:wilsononly}, so $\lvert S_{\mathrm{dep}}-
S'_{\mathrm{dep}}\rvert\le\frac{48L}{\sqrt2}d(e,e')<70.06\,d(e,e')$ at every
$\xi$, and
\[
\int_{B\cap B'}\frac{\lvert e^{-\beta_WS}-e^{-\beta_WS'}\rvert}{D'}\,d\xi
\le\bigl(e^{70.06\beta_Wd(e,e')}-1\bigr)\Bigl(\frac{1+\lambda}{1-\lambda}
\Bigr)^3Z ,
\]
with $(\frac{1+\lambda}{1-\lambda})^3<1.828$ by
Lemma~\ref{lem:relchart}(iii); here $B,B'$ denote the sets of $\xi$ with
$G(\xi)\xi$, respectively $G'(\xi)\xi$, in $B$.

\emph{The Jacobian.} With $\varDelta=\log D-\log D'$, $\lvert\varDelta\rvert
\le3\log\frac{1+\lambda}{1-\lambda}$ and $\lvert e^{\varDelta}-1\rvert\le
1.828\lvert\varDelta\rvert$, so $\int_{B\cap B'}e^{-\beta_WS}\lvert D^{-1}-
D'^{-1}\rvert\,d\xi\le1.828\,Z\int\lvert\varDelta\rvert\,d\hat Q\le1.828\,
KZ\,d(e,e')$.

\emph{The restricting set.} For $B=\SU(2)^7$ there is nothing to do. For
$B=B^{\mathrm{bad}}_r$ let $\mathcal M(\xi)=\max_ad(G(\xi)\xi_a,c_k)$ and
$\varepsilon=L\,d(e,e')$, with $r+\varepsilon\le\frac1{32}$. Then $\lvert
\mathcal M-\mathcal M'\rvert\le d(G,G')\le\varepsilon$, so $B\setminus B'$
and $B'\setminus B$ consist of $\xi$ whose eight links, before
respectively after the move, satisfy $r<\max_ad(\ell_a,c_k)\le r+
\varepsilon\le\frac1{32}$. On that shell, with every inside link within
$\frac1{32}$ of $I$, Proposition~\ref{prop:goodside} with radius
$\frac1{32}$ and the proof of Proposition~\ref{prop:eightlabels} show that
the fibre is a graph over the non-path links with $J_8^{-1}\mathrm{vol}_M
=\lvert\det D_gV\rvert^{-1}dz$, $\lvert\det D_gV\rvert^{-1}\le828$. Since
$e^{-\beta_WS_{\mathrm{dep}}}\le1$ and Lemma~\ref{lem:relchart}(iv)
identifies both disintegrations,
\[
\int_{B\setminus B'}f\,d\xi+\int_{B'\setminus B}f'\,d\xi\le2\cdot828
\cdot7\cdot\frac{\varepsilon(r+\varepsilon)^2}{\sqrt2\,\pi},
\]
since the Haar measure of the shell $\{s<d(\ell,c)\le s+\varepsilon\}$
is
\[
\frac2\pi\int_{s/\sqrt2}^{(s+\varepsilon)/\sqrt2}\sin^2t\,dt\le
\frac{\varepsilon(s+\varepsilon)^2}{\sqrt2\,\pi} .
\]
Divided by $Z\ge(\frac12-2.3\cdot10^{-6})
e^{-72\beta_W}$ (Lemma~\ref{lem:relnorm}) and with $r\le\frac1{32}$, this is
at most $10.52\,e^{72\beta_W}d(e,e')+o(d(e,e'))$.

Adding the three parts,
\begin{multline*}
\mathrm{TV}(\hat Q,\hat Q')\le\bigl(128.07\beta_W+1.828K+10.52\,\iota
e^{72\beta_W}\bigr)\,d(e,e')\\
+o(d(e,e')),
\end{multline*}
with $1.828\cdot70.06<128.07$; multiplied by $16\sqrt2$, with
$16\sqrt2\cdot128.07<2898$, $16\sqrt2\cdot1.828<41.37$ and $16\sqrt2\cdot
10.52<238.1$, this gives the constants. If every $u_a=I$ and $e=w_b$, then $D\equiv D'\equiv1$
by Lemma~\ref{lem:relchart}, and (J) holds with $K=0$; likewise in the
coordinates $\xi_a=\ell_ag^{-1}$ if every $w_a=I$ and $e=u_b$, where
Lemma~\ref{lem:relchart} needs no bound on $u$, and the case $B=\SU(2)^7$
uses no bound on the inside links at all. For the last statement the case
$B=\SU(2)^7$ uses Lemma~\ref{lem:relchart} only, through the displacement
$8L$ of the eight links, the ratio $(\frac{1+\lambda}{1-\lambda})^3$ of the
bounds on $D$, which bounds $e^{\lvert\varDelta\rvert}$ and the ratio of
$D'^{-1}$ to $D^{-1}$, and the change $\frac{48L}{\sqrt2}=24\sqrt2\,L$ of
the action per unit move; with $\lambda_u,L_u$ in place of $\lambda,L$ the
same three steps give the stated bound.
\end{proof}

The Jacobian $D$ of Lemma~\ref{lem:relchart}(iii) jumps
only where the maximal path changes. Write $f_x(\xi)=\delta(v_x,I)$ at
$g=G(\xi)$, so that $m=\max_xf_x$. Call $\xi$ \emph{flat} if $m\notin
(\frac12,1)$ or the maximum is attained only at paths from points $x'_c$,
and of \emph{type} $a$ if $\frac12<m<1$ and the maximum is attained at
$x_a$ only, $a\ne0$. The two paths of index $a$ \emph{tie at the top} at
$\xi$ if $f_{x_a}=f_{x'_a}=m\in(\frac12,1)$ and $f_y<m$ for every other
path $y$.

Near a tie at the top of index $a$ the map $g\mapsto F(g)=gE(g,\xi)$ has
two branches. Put $f^{(1)}(g,\xi)=\delta(\tilde u_a\xi_a,I)$, which depends
on $g$, and $f^{(2)}(\xi)=\delta(\xi_aw_a,I)$, which does not, and
$Y_i=\phi(f^{(i)})N$, $F_i=g\exp Y_i$. Since $\phi$ decreases, $Y=Y_1$
where $f^{(1)}\ge f^{(2)}$ and $Y=Y_2$ where $f^{(2)}\ge f^{(1)}$, as long
as the other paths stay below. At a tie $\xi_0$ with $g_0=G(\xi_0)$ the
two branches agree, and the proof of Lemma~\ref{lem:relchart}(iii) applies
to each of them, so $D_gF_i$ is invertible; $\log$ is analytic on
$\{\delta(v,I)<1\}$ and $\phi$ is affine on $(\frac12,1)$, so the
implicit function theorem gives analytic maps $G_i$ near $\xi_0$, also
analytic in the inside links, with $G_i(\xi_0)=g_0$ and $F_i(G_i(\xi),\xi)
=c_k$. Put $D_i=\det D_gF_i(G_i)$ and $h_i(\xi)=f^{(1)}(G_i(\xi),\xi)-
f^{(2)}(\xi)$. Tangent vectors $\eta=(\eta_b)_{b\ne0}$ at $\xi$ are
derivatives of $\xi_be^{s\eta_b}$, with $\lVert\eta\rVert^2=\sum_b\lVert
\eta_b\rVert^2$, and $\nabla h_2$ is the gradient for this metric.

\begin{lemma}[the ties]\label{lem:ties}
Let $\xi_0$ be a tie at the top of index $a$, and suppose $d(u_b,I)\le
\frac1{32}$ for every $b\ne0$; the links $w_b$ are arbitrary. At $(g_0,\xi_0)$ let $\ell=D_gf^{(1)}$,
$A_2=\Phi(\operatorname{ad}Y)\,\phi\,D_gN$ and $\kappa_0=\ell((1+A_2)^{-1}N)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Near $\xi_0$, $h_1$ and $h_2$ have the same sign; $G=G_1$ and $D=D_1$
where it is positive, and $G=G_2$ and $D=D_2$ where it is negative.
\item At $\xi_0$, $D_1=D_2\,(1-2\kappa_0)$ and $\lvert\kappa_0\rvert<0.04039$.
\item At $\xi_0$, $\lvert\log D_1-\log D_2\rvert\le1.9811\,\lvert\nabla
h_2\rvert$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For real $\tau$ near $0$ let $\Gamma(\tau)$ be the solution near $g_0$
of
\[
g\exp\bigl((\phi(f^{(2)})-2\tau)N\bigr)=c_k .
\]
As in the proof of
Lemma~\ref{lem:relchart}(ii),
\[
d(\Gamma(\tau),\Gamma(\tau'))\le\lambda\,d(\Gamma(\tau),\Gamma(\tau'))+
2\lVert N\rVert\,\lvert\tau-\tau'\rvert ,
\]
so $\Gamma$ is Lipschitz with constant $2\cdot0.8945/(1-\lambda)<1.989$.
Since $\phi(t)=2-2t$ on $(\frac12,1)$, $\phi(f^{(2)})-2\tau=\phi(f^{(2)}+
\tau)$, so $\Gamma(0)=G_2$ and $\Gamma(h_1)=G_1$. Let $k(\tau)=f^{(1)}
(\Gamma(\tau),\xi)-f^{(2)}-\tau$. By the proof of
Lemma~\ref{lem:relchart}(i), $f^{(1)}$ is $\sigma$-Lipschitz in $g$, with
$\sigma=\frac{\sqrt2}{32}$, so $k(\tau')-k(\tau)\le-(1-1.989\,\sigma)
(\tau'-\tau)$ for $\tau'>\tau$, and $1.989\,\sigma<0.088$. As $k(0)=h_2$
and $k(h_1)=0$, $h_1$ and $h_2$ have the same sign. If $h_1>0$, then
$f^{(1)}>f^{(2)}$ at $G_1$, so $F=F_1$ near $G_1$ and $F(G_1)=c_k$; by
uniqueness in Lemma~\ref{lem:relchart}(i), $G=G_1$ and $D=\lvert\det
D_gF_1\rvert=D_1$, the determinant being positive since $\lVert A\rVert
\le\lambda$. The case $h_2<0$ is the same with $F_2$.

(ii) At $\xi_0$, $G_1=G_2=g_0$ and $Y_1=Y_2=Y$, while $D_gY_1=
\phi'(f^{(1)})\,N\otimes\ell+\phi\,D_gN=-2N\otimes\ell+\phi\,D_gN$ and
$D_gY_2=\phi\,D_gN$. Since $[Y,N]=0$, $\Phi(\operatorname{ad}Y)N=N$, so
$1+A_1=(1+A_2)-2N\otimes\ell$, and the determinant of a rank-one
perturbation gives $D_1=D_2(1-2\ell((1+A_2)^{-1}N))$. The operator
$\operatorname{ad}Y$ is normal with eigenvalues $0,\pm i\rho$, and $\lvert
\Phi(i\rho)\rvert=\lvert\sin\frac\rho2\rvert/\frac\rho2\le1$, so $\lVert
\Phi(\operatorname{ad}Y)\rVert\le1$. By the proof of
Lemma~\ref{lem:relchart}(i), $\lVert D_gN\rVert\le\frac7{16}\Lambda\sigma
<0.02113$, $\lVert\ell\rVert\le\sigma$ and $\lVert N\rVert<0.8945$, so
$\lvert\kappa_0\rvert\le0.044195\cdot0.8945/(1-0.02113)<0.04039$.

(iii) Identify $\SU(2)$ with the unit quaternions, and write $\langle X,
Y\rangle=-\Tr(XY)$ on $\mathfrak{su}(2)$ and $\Pi(z)=\frac12(z-z^*)$ for
the projection of $2\times2$ matrices to $\mathfrak{su}(2)$, orthogonal for
$\ReTr(X^*Y)$. For $z\in\SU(2)$, $\delta(z,I)^2=4-2\ReTr z$, so the
derivative of $\delta(ze^{s\eta},I)$ at $s=0$ is $-\ReTr(z\eta)/\delta=
\langle\Pi(z),\eta\rangle/\delta$. At fixed $g$, with $z_1=\tilde u_a
\xi_a$ and $z_2=w_a\xi_a$, and since $\ReTr(\xi_ae^{s\eta}w_a)=\ReTr(w_a
\xi_ae^{s\eta})$, the derivatives of $f^{(1)}$ and $f^{(2)}$ along
$\eta_a$ are $p(\eta_a)=\langle\Pi(z_1),\eta_a\rangle/m$ and $q(\eta_a)=
\langle\Pi(z_2),\eta_a\rangle/m$. If $z=\cos\theta+\sin\theta\,n$ with
$n\in\mathfrak{su}(2)$, $n^2=-1$, then $\Pi(z)=\sin\theta\,n$ and $\lVert
n\rVert=\sqrt2$, so $\lvert p\rvert=\sqrt2\sin\theta/(2\sqrt2\sin
\frac\theta2)=\cos\frac\theta2=:\gamma$, and $\lvert q\rvert=\gamma$ as
$z_2$ has the same $\delta$. As $m<1$, $\theta<\alpha$, so $\gamma^2>
\cos^2\frac\alpha2=\frac12(1+\cos\alpha)=\frac78$, since $\cos\alpha=1-2
\sin^2\frac\alpha2=\frac34$. Put $\varpi=p-(1-2\kappa_0)\,q$. Since
$\lvert p\rvert=\lvert q\rvert=\gamma$ and $\lvert\kappa_0\rvert<\frac12$,
\[
\lvert\varpi\rvert\ge\bigl\lvert\,\lvert p\rvert-(1-2\kappa_0)\lvert q
\rvert\,\bigr\rvert=2\gamma\lvert\kappa_0\rvert ,
\]
whatever the angle between $p$ and $q$. Let $\eta_a$ be the unit vector
dual to $\varpi/\lvert\varpi\rvert$, and $\eta_a=0$ if $\varpi=0$; then
$(p-q)(\eta_a)+2\kappa_0\,q(\eta_a)=\varpi(\eta_a)=\lvert\varpi\rvert$.

Differentiating $F_2(G_2(\xi),\xi)=c_k$, translated to the identity as in
the proof of Lemma~\ref{lem:relchart}(iii), gives $(1+A_2)\,dG_2(\eta)=
-\Phi(\operatorname{ad}Y)(-2q(\eta_a)N+\phi\,\partial N(\eta))$, where
$\partial N$ is the derivative of $N$ in $\xi$ at fixed $g$. With $\ell'=
\ell\circ(1+A_2)^{-1}\Phi(\operatorname{ad}Y)$, so that $\ell'(N)=\kappa_0$,
\begin{align*}
dh_2(\eta)&=\ell(dG_2(\eta))+(p-q)(\eta_a)\\
&=(p-q)(\eta_a)+2\kappa_0\,q(\eta_a)-\phi\,\ell'(\partial N(\eta)) .
\end{align*}
In the translated form the differential of $\log$ at $v=e^X$ is
$\psi(\operatorname{ad}X)$ with $\psi(z)=z/(1-e^{-z})$, since $e^{-X}
de^X=\Phi(-\operatorname{ad}X)\,dX$ and $\Phi(-z)\psi(z)=1$; and
$\xi_be^{s\eta}w_b=\xi_bw_be^{s\operatorname{Ad}(w_b^{-1})\eta}$. So
$\partial N(\eta)=\frac1{16}\sum_bT_b\eta_b$ with $T_b=\psi(\operatorname
{ad}X_b)+\psi(\operatorname{ad}X'_b)\operatorname{Ad}(w_b^{-1})$, $X_b=
\log v_{x_b}$, $X'_b=\log v_{x'_b}$. If $X$ has eigenangle $\vartheta<
\alpha$, $\operatorname{ad}X$ is normal with eigenvalues $0,\pm2i\vartheta$,
and $\psi(\pm2i\vartheta)=\vartheta e^{\pm i\vartheta}/\sin\vartheta$; so
$\lVert\psi(\operatorname{ad}X)\rVert\le\Lambda$, and the symmetric part
of $\psi(\operatorname{ad}X)$, which is also that of its transpose
$\psi(-\operatorname{ad}X)$, has eigenvalues $1$ and $\vartheta\cot
\vartheta\ge\alpha\cot\alpha=3\alpha/\sqrt7>0.8194$. Every path has
$\delta<1$ at a tie at the top, so $\lVert T_a\rVert\le2\Lambda$. For
$b\ne0$, $\xi_b=\tilde u_b^{-1}e^{X_b}$ and $\xi_bw_b=e^{X'_b}$, so
$w_b^{-1}=e^{-X'_b}\tilde u_b^{-1}e^{X_b}$ and $\operatorname{Ad}(w_b^{-1})
=e^{-\operatorname{ad}X'_b}\operatorname{Ad}(\tilde u_b^{-1})e^{\operatorname
{ad}X_b}$; with $\psi(z)e^{-z}=\psi(-z)$ this gives
\[
T_b=S_b\,e^{\operatorname{ad}X_b},\qquad S_b=\psi(-\operatorname{ad}X_b)+
\psi(-\operatorname{ad}X'_b)\operatorname{Ad}(\tilde u_b^{-1}) .
\]
As $\lVert\operatorname{Ad}(\tilde u_b^{-1})-1\rVert=\lVert\operatorname
{Ad}(u_b)-1\rVert\le\sigma$ by the proof of Lemma~\ref{lem:relchart}(i),
\[
\langle S_b\zeta,\zeta\rangle\ge(2\cdot0.8194-1.0927\,\sigma)\lVert\zeta
\rVert^2>1.5905\,\lVert\zeta\rVert^2 ,
\]
and $e^{\operatorname{ad}X_b}$ is orthogonal, so $\lvert T_b^*\ell'\rvert=
\lvert S_b^*\ell'\rvert\ge1.5905\,\lvert\ell'\rvert$ for every $b\ne0$,
whatever the link $w_b$, since $\lvert S_b^*\ell'\rvert\,\lvert\ell'\rvert
\ge\langle S_b\ell'^\sharp,\ell'^\sharp\rangle$. Fix $c\ne0,a$, take
$\eta_b=0$ for $b\ne a,c$, and $\eta_c=0$ if $\ell'=0$, otherwise $\eta_c$
the vector dual to $-\ell'(T_a\eta_a)\,T_c^*\ell'/\lvert T_c^*\ell'
\rvert^2$. Then $\ell'(\partial N(\eta))=0$, $\lVert\eta_c\rVert\le2\Lambda
/1.5905<1.3741$ and $\lVert\eta\rVert<(1+1.3741^2)^{1/2}<1.6995$. Hence
$dh_2(\eta)=\lvert\varpi\rvert\ge2\gamma\lvert\kappa_0\rvert$, and with
$\gamma>(\frac78)^{1/2}>0.93541$, $2\lvert\kappa_0\rvert\le(1.6995/\gamma)
\lvert\nabla h_2\rvert<1.8169\,\lvert\nabla h_2\rvert$. Finally $\lvert
\log(1-x)\rvert\le\lvert x\rvert/(1-\lvert x\rvert)$ for $\lvert x\rvert
<1$ and $2\lvert\kappa_0\rvert<0.0808$ give $\lvert\log D_1-\log D_2\rvert
\le2.1758\,\lvert\kappa_0\rvert\le2.1758\cdot0.9085\,\lvert\nabla h_2
\rvert<1.9811\,\lvert\nabla h_2\rvert$.
\end{proof}

Near a tie at the top of index $a$ the ties of index $a$ are exactly the
zeros of $h_2$, by (i). Let $Z_a$ be the set of those ties at the top of
index $a$ at which $\nabla h_2\ne0$, a hypersurface of $\SU(2)^7$, and let
$H^{20}$ be its Hausdorff measure for the metric above, under which
$\SU(2)$ has volume $V=4\sqrt2\,\pi^2$. Put
\[
\mathcal A_{\mathrm{tie}}=\sup V^{-7}H^{20}(Z_a),
\]
the supremum over $a\ne0$, over $c_k$, over links $u_b$ within
$\frac1{32}$ of $I$ and over arbitrary links $w_b$.

\begin{proposition}[the Jacobian across the ties]\label{prop:jreduce}
Let $k$, $B$ and the move $e\to e'$ be as in
Theorem~\textup{\ref{thm:relresponse}}. Then
\[
\int\bigl\lvert\log D-\log D'\bigr\rvert\,d\xi\le\bigl(53.96+15.134\,
\mathcal A_{\mathrm{tie}}\bigr)\,d(e,e')
\]
for $d(e,e')\le0.08$, with $d\xi$ Haar measure on $\SU(2)^7$, and
\textup{(J)} holds with $K\le(148.2+41.6\,\mathcal A_{\mathrm{tie}})\,e^{72\beta_W}$.
\end{proposition}

\begin{proof}
\emph{Where the type is kept.} On flat points $D_gY=\phi(m)\,D_gN$, since
$\phi'(m)D_gm=0$ there: either $\phi'(m)=0$, or the maximum sits at a path
that does not depend on $g$. At points of type $a$, $D_gY=-2N\otimes
D_gf_{x_a}+\phi(m)D_gN$. With $\Phi(z)=(e^z-1)/z$, the translated
differential of $F$ is $\operatorname{Ad}(E^{-1})(1+A)$ with $A=\Phi(
\operatorname{ad}Y)\,D_gY$, so $D=\det(1+A)$ and $\lVert A\rVert\le
\lambda$ by Lemma~\ref{lem:relchart}(iii). Let $\xi$ keep one type, or
stay flat, for the parameters $t$ of an interval of the move, at unit
speed along the geodesic from $e$ to $e'$. Then $\frac d{dt}\log D=
\operatorname{tr}((1+A)^{-1}\dot A)$, of modulus at most $3\lVert\dot A
\rVert/(1-\lambda)$. We bound $\dot A$ with $\sigma=\frac{\sqrt2}{32}<
0.044195$, the norm $\lVert\operatorname{Ad}(u_a)-1\rVert\le\sigma$, and
$\sigma L<0.09122$.
\begin{itemize}
\item By Lemma~\ref{lem:relchart}(ii), $G$ moves at speed at most $L$, so
each $\tilde u_c$ moves at speed at most $\sigma L$, plus $1$ for the
moving link; every $v_x$, every $f_x$ and $m$ therefore move at speed at
most $1+\sigma L<1.0913$, and $Y$ at speed at most $\lambda L+(1-\lambda)
L=L$.
\item $\lVert N\rVert\le\frac78\sqrt2\,\alpha<0.8945$, $\lVert D_gN\rVert
\le\frac7{16}\Lambda\sigma<0.02113$, $\lVert D_gf_{x_a}\rVert\le\sigma$,
and $\lVert\dot N\rVert\le\frac1{16}\Lambda(1+7\sigma L)<0.1120$.
\item On $\mathfrak{su}(2)$, $\lVert\operatorname{ad}X\rVert=\sqrt2\lVert
X\rVert$, so $\lVert\operatorname{ad}Y\rVert\le r=1.2651$. The series of
$\Phi$ gives $\lVert\Phi(\operatorname{ad}Y)\rVert\le1$ and
\begin{align*}
\lVert\Phi(\operatorname{ad}Y)-\Phi(\operatorname{ad}Y')\rVert
&\le\frac{re^r-e^r+1}{r^2}\sqrt2\,\lVert Y-Y'\rVert\\
&\le1.715\,\lVert Y-Y'\rVert .
\end{align*}
\item $D_gf_{x_a}=\nabla\delta(v)\circ\operatorname{Ad}(\xi_a^{-1})
(1-\operatorname{Ad}(\tilde u_a^{-1}))$ in translated form. At a point
of type $a$, $\delta(v,I)=2\sqrt2\sin\frac\theta2\ge\frac12$, so $\sin
\frac\theta2\ge\frac1{4\sqrt2}$. The metric of $\SU(2)$ is that of the
round sphere of radius $\sqrt2$, and the Hessian of the radial function
$\delta$ has norm at most $\max\{\frac1{2\sqrt2}\sin\frac\theta2,\cos\theta
/(2\sqrt2\sin\frac\theta2)\}$, at most $2\cos\theta\le2(1-\frac2{32})=
\frac{15}8$. The translated derivative of the gradient adds $\frac12
\lVert\operatorname{ad}\rVert\le0.7072$. With $\lVert\frac d{dt}
\operatorname{Ad}(\tilde u_a^{-1})\rVert\le\sqrt2(1+\sigma L)$, this gives
$\lVert\frac d{dt}D_gf_{x_a}\rVert\le2.5822\cdot1.0913\,\sigma+
1.41422\cdot1.0913<1.6679$.
\item $D_gN=\frac1{16}\sum_c\mathrm d\!\log_{v_{x_c}}\circ
\operatorname{Ad}(\xi_c^{-1})(1-\operatorname{Ad}(\tilde u_c^{-1}))$. In
translated form $\mathrm d\!\log_v=\psi(\operatorname{ad}X)$, where $X=
\log v$ and $\psi(z)=z/(1-e^{-z})=1+\frac z2+\frac{z^2}{12}-\frac{z^4}
{720}+\dots$. With $\lVert\operatorname{ad}X\rVert\le2\alpha<1.4457$ the
series gives Lipschitz constant $0.76\sqrt2\,\Lambda<1.176$ in $v$. Hence
$\lVert\frac d{dt}D_gN\rVert\le\frac1{16}(1.176\,\sigma+\sqrt2\Lambda)
(1+7\sigma L)<0.1636$.
\end{itemize}
Since $\phi'\in\{0,-2\}$ is constant along the interval and $\phi$ is
$2$-Lipschitz,
\begin{multline*}
\Bigl\lVert\frac d{dt}D_gY\Bigr\rVert\le2\bigl(0.1120\,\sigma+0.8945\cdot
1.6679\bigr)\\
+2\cdot1.0913\cdot0.02113+0.1636<3.204 ,
\end{multline*}
and $\lVert\dot A\rVert\le1.715\,L\lambda+3.204<3.559$. So $\lvert\frac
d{dt}\log D\rvert\le3\cdot3.559/(1-\lambda)<11.87$ on the interval. The
same bounds hold for $\log D_1$ and $\log D_2$ near a tie at the top,
since $D_1$ has the form of type $a$ and $D_2$ the flat form, and $G_1$,
$G_2$ move at speed at most $L$ by the proof of
Lemma~\ref{lem:relchart}(ii).

\emph{The events.} Call the following $77$ conditions on $\xi$ the
\emph{events}: $f_{x_a}=m\in\{\frac12,1\}$; $f_{x_a}=f_{x'_c}=m\in[\frac12,
1]$ with $c\ne a$; and $f_{x_a}=f_{x_c}=m\in[\frac12,1]$ with $c\ne a$,
for $a,c\ne0$. Every $f_x$ moves at speed at most $1+\sigma L$, and at
most one of them is moved directly. So for a difference $h$ of two of them,
or of one of them and a level, $\lvert h\rvert\le\omega\,d(e,e')$ before
the move, if $\xi$ meets the event $h=0$ during the move, with $\omega=1+
2\sigma L<1.1825$.

Fix the coordinates other than $\xi_a$ and use $v=\tilde u_a(G(\xi))\xi_a$
in place of $\xi_a$. At fixed $g$, a unit move of $\xi_a$ moves $v_{x_a}$
and $v_{x'_a}$ at unit speed. As in Lemma~\ref{lem:relchart}(i), $Y$ then
moves at speed at most $2\cdot\frac78\sqrt2\,\alpha+\frac18\Lambda<1.9256$,
and $G$ at speed at most $L_\xi=1.9256/(1-\lambda)<2.140$. Since $d(\tilde
u\xi,\tilde u'\xi')$ differs from $d(\xi,\xi')$ by at most $d(\tilde u,
\tilde u')\le\sigma L_\xi\,d(\xi,\xi')$, the map $\xi_a\mapsto v$ is a
bi-Lipschitz bijection of $\SU(2)$, with constants $1\pm0.0946$. It is onto
by invariance of domain, and its inverse multiplies Haar measure by at most
$(1/0.9054)^3<1.348$.

Write $v=\exp(\theta\nu)$ with $\theta\in[0,\pi]$ and $\nu$ a unit
direction. The Haar measure is $\frac2\pi\sin^2\theta\,d\theta$ times the
uniform measure in $\nu$. Along a ray of fixed $\nu$:
\begin{itemize}
\item $f_{x_a}=2\sqrt2\sin\frac\theta2$ increases at rate $\sqrt2\cos
\frac\theta2>1.3028$ while $f_{x_a}\le1.1$, that is $\theta\le0.7990$;
\item $\xi_a$ moves at speed at most $\sqrt2/0.9054$, so $f_{x_c}$, $c\ne
a$, which depends on $\xi_a$ only through $G$, moves at rate at most
$\sigma L_\xi\sqrt2/0.9054<0.1478$;
\item $f_{x'_c}$, $c\ne a$, and the levels do not move.
\end{itemize}
For each event, $h=f_{x_a}-f_y$ or $f_{x_a}-\frac12$ or $f_{x_a}-1$
therefore increases at rate at least $1.154$ on $\{0.4\le f_{x_a}\le
1.1\}$, and $\{\lvert h\rvert\le t\}$ meets each ray in an interval of
length at most $2t/1.154$. With $\sin^2\theta\le0.5146$ for $\theta\le
0.7990$, its Haar measure in $v$ is at most $\frac2\pi\cdot0.5146\cdot
\frac2{1.154}\,t<0.5678\,t$, and in $\xi_a$ at most $0.766\,t$. For
$d(e,e')\le0.08$ every $\xi$ that meets an event during the move lies in
such a set with $t=\omega\,d(e,e')$. By Fubini these $\xi$ have Haar
measure at most $77\cdot0.766\cdot1.1825\,d(e,e')<69.75\,d(e,e')$, and for
them $\lvert\log D-\log D'\rvert\le3\log\frac{1+\lambda}{1-\lambda}<
0.6034$.

\emph{The ties.} Let $\xi$ meet no event during the move, with $D$ and
$D'$ defined at $\xi$, and let $C$ be the set of parameters $t$ at which
$\xi$ is a tie at the top of some index. Between two times of $C$ the point
$\xi$ keeps one type or stays flat: the maximal path can change only at an
event, at a tie at the top, or between two paths from points $x'_c$, where
$D$ does not jump. At a time $t_0\in C$ of index $a$, Lemma~\ref{lem:ties}
applies with the inside links as parameters, and the times near $t_0$ in
$C$ are the zeros of the analytic function $t\mapsto h_2$; since no event
occurs, $C$ is closed. If $C$ has an interior point, it is open by
analyticity, so $C=[0,d(e,e')]$; otherwise $C$ is finite. Where $D$ is
defined at a tie at the top, $\kappa_0=0$: if $\ell\ne0$, both branches meet
$G$, so $D_gF_1=D_gF_2$, that is $N\otimes\ell=0$ and $N=0$. Hence $\log D=\log D_1=
\log D_2$ at the ends that lie in $C$. By Lemma~\ref{lem:ties}(i) and
the bound on the derivatives,
\[
\lvert\log D-\log D'\rvert\le11.87\,d(e,e')+\sum_{t}1.9811\,\lvert
\nabla h_2\rvert ,
\]
the sum over the times $t\in C$ at which $h_2$ changes sign, the terms
with $\nabla h_2=0$ vanishing; so the sum runs over times $t$ with $\xi\in
Z_a(t)$, the set $Z_a$ at the parameter $t$.

For one index $a$, the set $S=\{(t,\xi):\xi\in Z_a(t)\}$ is locally the
zero set of $H(t,\xi)=h_2$ with $\nabla_\xi H\ne0$, a $C^1$ hypersurface of
$[0,d(e,e')]\times\SU(2)^7$. The area formula for the projection $(t,\xi)
\mapsto\xi$, of Jacobian $\lvert\partial_tH\rvert/\lvert\nabla H\rvert$
on $S$, and the coarea formula for $(t,\xi)\mapsto t$, of Jacobian
$\lvert\nabla_\xi H\rvert/\lvert\nabla H\rvert$ on $S$
\cite[3.2.20, 3.2.22]{Fed69}, give
\[
\int\sum_{t:\,\xi\in Z_a(t)}w\;d\mathrm{vol}(\xi)=\int_0^{d(e,e')}\!\!
\int_{Z_a(t)}w\,\frac{\lvert\partial_tH\rvert}{\lvert\nabla_\xi H\rvert}
\,dH^{20}\,dt
\]
for $w\ge0$. Here $H=f^{(1)}(G_2,\xi)-f^{(2)}$ changes at rate at most
$1+\sigma L<1.0913$, since $G_2$ moves at speed at most $L$, $f^{(1)}$ is
$\sigma$-Lipschitz in $g$, and only the moving link enters directly. With
$w=1.9811\lvert\nabla_\xi H\rvert$ and $d\xi=V^{-7}d\mathrm{vol}$, the
ties of index $a$ contribute at most $1.9811\cdot1.0913\,\mathcal A_{\mathrm{tie}}\,
d(e,e')$, and the seven indices at most $15.134\,\mathcal A_{\mathrm{tie}}\,d(e,e')$.

\emph{Conclusion.} Adding the three parts, with $11.87+0.6034\cdot69.75<
53.96$, gives the first bound. The density of $\hat Q$ is at most $1/(Z
(1-\lambda)^3)\le2.00002\,e^{72\beta_W}/0.7285$ by Lemma~\ref{lem:relnorm},
and $2.00002\cdot53.96/0.7285<148.2$, $2.00002\cdot15.134/0.7285<41.6$.
Since $\lvert\log D-\log D'\rvert$ is at most the sum of its increments
along a subdivision of the geodesic into steps of length at most $0.08$,
and the bound on the density does not depend on the step, \textup{(J)}
holds with the stated $K$.
\end{proof}

\begin{proposition}[the area of the ties]\label{prop:tiearea}
$\mathcal A_{\mathrm{tie}}<\infty$.
\end{proposition}

\begin{proof}
Identify $\SU(2)$ with the unit sphere of $\R^4$; the metric above is
twice the Euclidean one, so $H^{20}$ is $2^{10}$ times the Euclidean
Hausdorff measure on $\SU(2)^7\subset\R^{28}$. Every object of the
construction is definable in the o-minimal structure $\R_{\mathrm
{an}}$ of restricted analytic functions \cite{Dri86}\footnote{A structure on $\R$ is o-minimal when every definable subset of $\R$ is a finite union of points and intervals. In an o-minimal structure the number of connected components of the fibres of a definable family is bounded uniformly in the parameter \cite[Ch.~3]{Dri98}; this uniformity is what makes the constant $\mathfrak b$ below independent of the configuration.}: $\delta$, $\phi$ and
the maximum are semialgebraic; $\log$ on $\{\ReTr v\ge\frac32\}$, which
contains $\{\delta(v,I)\le1\}$, and $\exp$ on $\{\lVert X\rVert\le1\}$ are
restricted analytic; $N$ may be set to $0$ where $m\ge1$ without changing
$Y=\phi(m)N$; and the graph of $G$ is $\{g\exp Y=c_k\}$. The formula for
$dh_2$ in the proof of Lemma~\ref{lem:ties} is a definable function of $g$,
$\xi$ and the parameters $P=(c_k,(u_b,w_b)_{b\ne0})$, so $Z_a(P)$ is a
definable family over a bounded set of parameters, of $C^1$ submanifolds
of dimension $20$. For an orthogonal projection $\varpi$ of $\mathbb
R^{28}$ onto $\R^{20}$ and $y\in\R^{20}$, the sets $Z_a(P)
\cap\varpi^{-1}(y)$ form a definable family with parameters $(P,\varpi,
y)$, so those that are finite have at most $\mathfrak b$ points, with
$\mathfrak b$ independent of $(P,\varpi,y)$ \cite[Ch.~3]{Dri98}; and for
fixed $(P,\varpi)$ the $y$ with an infinite fibre form a definable set of
dimension at most $19$ \cite[Ch.~4]{Dri98}, which is Lebesgue-null. By
the integralgeometric formula, $H^{20}(Z)$ equals a constant depending only
on $(28,20)$ times the average over $\varpi$ of $\int\#(Z\cap\varpi^{-1}
(y))\,dy$ \cite[2.10.15, 3.2.26]{Fed69}, and $\varpi(Z)$ lies in the ball
of radius $\sqrt7$. So $H^{20}(Z_a(P))$ is bounded uniformly in $P$ and
$a$.
\end{proof}

\begin{theorem}[condition (J)]\label{thm:jholds}
Let $k$, $B$ and the move be as in Theorem~\textup{\ref{thm:relresponse}}.
Then \textup{(J)} holds with $K=(148.2+41.6\,\mathcal A_{\mathrm{tie}})\,
e^{72\beta_W}$, where $\mathcal A_{\mathrm{tie}}<\infty$ does not depend on
$k$, $c_k$, the inside links or $\beta_W$. In particular \textup{(J)}
holds for $B^{\mathrm{bad}}_r$ on every configuration that the labels
produce, and for $\SU(2)^7$ whenever the links $u_a$, $a\ne0$, stay within
$\frac1{32}$ of $I$ along the geodesic, whatever the links $w_a$. For
$B=\SU(2)^7$ and links $w_a$, $a\ne0$, that stay within $\frac1{32}$ of
$I$ along the geodesic, \textup{(J)} holds with the same $K$ in the
coordinates $\xi_a=\ell_ag^{-1}$ of Lemma~\textup{\ref{lem:relchart}},
whatever the links $u_a$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:jreduce} and Proposition~\ref{prop:tiearea}, whose
hypotheses bound only the links $u_a$; the case of $B^{\mathrm{bad}}_r$
by Proposition~\ref{prop:eightlabels}. For the last statement let $\mathfrak i$
send each private link $\ell_a$ to $\ell_a^{-1}$ and the pair $(u_a,w_a)$
of inside links to $(w_a^{-1},u_a^{-1})$, $a\ne0$. It maps $P_{2y}$ to
$P_{2y}^{-1}$ and the paths from $x_a$ and $x'_a$ to the inverses of the
paths from $x'_a$ and $x_a$. Since $\delta$ is invariant under inversion
and $\log(P_{2y}P_x^{-1})=-\operatorname{Ad}(P_{2y})\log(P_{2y}^{-1}P_x)$,
\eqref{eq:cutoff} gives $V^\sharp_k\circ\mathfrak i=(V^\sharp_k)^{-1}$. The
map $\mathfrak i$ preserves Haar measure and the cost, and it maps the
coordinates $\xi_a=\ell_ag^{-1}$ at the value $c_k$ to the coordinates
$\bar g^{-1}\bar\ell_a=\xi_a^{-1}$ of the inverted links $\bar\ell=\mathfrak i
(\ell)$ at $c_k^{-1}$, with $V^\sharp_k=\exp(\chi N')\,g$ turned into
$\bar g\exp(-\chi N')$; inversion is an isometry, so the two Jacobians $D$
agree at corresponding points. The action enters Lemmas~\ref{lem:relchart}
and~\ref{lem:relnorm} and Proposition~\ref{prop:jreduce} only through
the bounds $0\le S_{\mathrm{dep}}\le72$, which hold for every
configuration. So \textup{(J)} in
the coordinates $\ell_ag^{-1}$ for $(u,w)$ is \textup{(J)} in the
coordinates $g^{-1}\ell_a$ for $(w^{-1},u^{-1})$, whose links of the
first block are within $\frac1{32}$ of $I$, and the moving link keeps
its distance.
\end{proof}

\begin{corollary}[the first set with one block near $I$]\label{cor:onenear}
Let $B=\SU(2)^7$ and let one link $u_b$ or $w_b$, $b\ne0$, move from $e$ to
$e'$. If the inside $\mu$-links of one of the two blocks, the $u_a$ or the
$w_a$, $a\ne0$, stay within $\frac1{32}$ of $I$ along the geodesic, then,
whatever the inside $\mu$-links of the other block,
\[
W_1(Q,Q')\le\bigl(16.52+2898\beta_W+41.37K\bigr)\,d(e,e')
\]
for the cost $\sum_a\delta$, with $K$ of Theorem~\textup{\ref{thm:jholds}}.
\end{corollary}

\begin{proof}
If the $u_a$ stay within $\frac1{32}$ of $I$, this is
Theorem~\ref{thm:relresponse} for $B=\SU(2)^7$ and
Theorem~\ref{thm:jholds}. If the $w_a$ do, then $\sigma_w\le\frac{\sqrt2}
{32}$, so $\lambda_w\le\lambda$, $L_w\le L$ and $R_w<1.828$, and the last
bound of Theorem~\ref{thm:relresponse}, with (J) in the coordinates
$\xi_a=\ell_ag^{-1}$ from Theorem~\ref{thm:jholds}, is at most
$8L+16\sqrt2\cdot1.828\,(24\sqrt2\,L\beta_W+K)$ times $d(e,e')$; here
$8L<16.52$, $768\cdot1.828\cdot2.064<2898$ and $16\sqrt2\cdot1.828<
41.37$.
\end{proof}

The proof of Proposition~\ref{prop:tiearea} gives no value for $\mathcal A_{\mathrm{tie}}$:
the number $\mathfrak b$ comes from o-minimality. The weight $\lvert\log
D_1-\log D_2\rvert$ in the flux cannot be dropped, since the near-ties need
not be thin.

\begin{proposition}[thick near-ties]\label{prop:thickties}
Fix $a\ne0$, let $u_a=w_a=u$ with $d(u,I)=s\le\frac1{32}$, the other
inside links within $\frac1{32}$ of $I$, and let $T(t)$ be the set of $\xi$
with
\[
\lvert f_{x_a}-f_{x'_a}\rvert\le t,\qquad f_{x_a}\ge m-t,\qquad\tfrac12
-t\le f_{x_a}\le1+t .
\]
Then $T(t)$ contains the open set $U_0=\{\xi:\frac{17}{32}<\delta(\xi_a,I)
<\frac{31}{32},\ \delta(\xi_b,I)<\frac{15}{32}\text{ for }b\ne a\}$ for
every $t\ge2s$, for every $c_k$. For $s=0$ every point of $U_0$ is a tie
at the top of index $a$, and $\nabla h_2=0$ there.
\end{proposition}

\begin{proof}
Since $\delta(v,I)=\lVert v-I\rVert$ and $\lVert\tilde u-I\rVert=\lVert
u-I\rVert\le s$, $\lvert f_{x_a}-\delta(\xi_a,I)\rvert\le s$ and $\lvert
f_{x'_a}-\delta(\xi_a,I)\rvert\le s$, using $\delta(\xi_au,I)=\delta(u
\xi_a,I)$; so on $U_0$ both lie in $(\frac12,1)$ and differ by at most
$\lVert\tilde u-u\rVert\le2s$. For $b\ne a$, $f_{x_b},f_{x'_b}\le
\delta(\xi_b,I)+\frac1{32}<\frac12$, and the paths of offset zero give $0$.
So $m=\max(f_{x_a},f_{x'_a})$ and $f_{x_a}\ge m-2s$. For $s=0$, $f_{x_a}=
f_{x'_a}=\delta(\xi_a,I)$ on $U_0$, so $h_2$ vanishes on the open set
$U_0$.
\end{proof}

Fig.~\ref{fig:thickties} shows why the near-ties fill an open set.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_thickties.png}
\caption{Thick near-ties (Proposition~\ref{prop:thickties}), schematic. (a)~The
values $f_{x_a}$ and $f_{x'_a}$ of the two paths of index $a$ over two
coordinates of $\xi$, for $u_a=w_a=u$ at distance $s$ from $I$: over the
open set $U_0$ they differ by at most $2s$, so the set $T(t)$ of near-ties
contains $U_0$ for every $t\ge2s$. (b)~The set $U_0$ in the coordinates
$\delta(\xi_a,I)$ and $\max_{b\ne a}\delta(\xi_b,I)$, beside a band of width
$t$ around a tie hypersurface, the shape that a bound
$\mathrm{Haar}(T(t))\le Mt$ would require.}
\label{fig:thickties}
\end{figure*}

So no bound $\operatorname{Haar}(T(t))\le Mt$ holds with $M$ uniform in
the inside links, nor one by $t\lvert\log t\rvert$: the Haar measure of
$T(2s)$ is at least that of $U_0$ as $s\to0$. At $s=0$ the jump vanishes,
since $\ell=0$ when $u_a=I$.

The other inside links of the two blocks are not $\mu$-links, do not
enter $V^\sharp_k$, and lie in at most one plaquette with a private link;
the proof of Lemma~\ref{lem:wilsononly} applies to them unchanged and
bounds the response to each of them by $8\beta_W$ for every $B$. So the
response of the law of the eight private links to every inside link is
bounded, with the constants of Theorem~\ref{thm:relresponse}, as soon as
the Jacobian condition (J) holds: for $B^{\mathrm{bad}}_r$ on every
configuration that the labels produce, since there $d(u_a,I),d(w_a,I)\le r$
by Proposition~\ref{prop:eightlabels}, and for $\SU(2)^7$ on every
configuration whose links $u_a$ lie within $\frac1{32}$ of $I$.
Theorem~\ref{thm:jholds} proves (J) there for every $w$, in particular for
$B^{\mathrm{bad}}_r$, and in the coordinates $\ell_ag^{-1}$ when the $w_a$
lie within $\frac1{32}$ of $I$, whatever the $u_a$;
Corollary~\ref{cor:onenear} bounds the response of the first set in both
cases. By
Lemma~\ref{lem:relchart}(iii), $D$ lies in $[0.728,1.332]$ for all inside
links, so (J) asks only for its continuity in the mean. The derivative of
$Y=\chi N$ in $g$ contains $N\otimes\phi'(m)D_gm$, and $D_gm$ vanishes when
the largest $\delta(v_x,I)$ is attained at a path from $x'_a$, which does
not depend on $g$; so $D$ jumps across the sets where the maximal path
passes between a path from some $x_a$ and another path while $\frac12<m<1$,
and these sets move with the inside links. Off them $D$ is a smooth
function of the inside links. Condition (J) is the statement that the
$\hat Q$-mass swept by these sets, weighted by the jumps of $\log D$, is
of order $d(e,e')$. The last part of the theorem shows that the obstruction
needs both blocks: if all the inside links of one of them are $I$, the law
responds boundedly to every inside link of the other, without (J). For the
sets $B_\varepsilon$ of Theorem~\ref{thm:eightlinkuniform}, whose inside
links are within $\frac1{32}$ of $I$, Lemma~\ref{lem:relchart} applies and
the fibre is a graph over $\xi$; the bound fails there through the
restricting set, whose boundary is not in the good shell and whose
normaliser tends to zero with $\varepsilon$. For the first set the chart
is available whenever $\sigma_u<1/\kappa$ or $\sigma_w<1/\kappa$, by the
last part of Lemma~\ref{lem:relchart}, and the response is then bounded
under (J) in that chart. A chart based at another path does not remove the
condition: with $h=P_{x_b}=u_b\ell_b$ as base and $\xi_a=h^{-1}\ell_a$
($a\ne b$), $\xi_0=h^{-1}g$, the paths are $v_{x_a}=\xi_0^{-1}(h^{-1}u_a
h)\xi_a$, $v_{x'_a}=\xi_0^{-1}\xi_aw_a$, $v_{x_b}=\xi_0^{-1}$ and $v_{x'_b}=
\xi_0^{-1}(h^{-1}u_b^{-1}h)w_b$, the equation $V^\sharp_k=c_k$ reads $h=
c_k\exp(-\chi N)\,\xi_0^{-1}$, and $h$ enters only through $\operatorname
{Ad}(h)$ on the $u_a$, with the contraction constant $\kappa\sigma_u$ again;
basing at $h=P_{x'_b}$ with $\xi_a=\ell_ah^{-1}$ leads in the same way to
$\operatorname{Ad}(h)$ on the $w_a$ and to $\kappa\sigma_w$. When $\sigma_u
\ge1/\kappa$ and $\sigma_w\ge1/\kappa$ the argument of
Lemma~\ref{lem:relchart}(i) gives no contraction in these charts, and for
some such links no chart of this kind exists.

\begin{proposition}[a fold of the relative charts]\label{prop:chartfolds}
Fix $a\ne0$, let $\mathbf i=\operatorname{diag}(i,-i)$ and $\mathbf j=
\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, and take the
inside $\mu$-links
\[
u_a=\mathbf j,\qquad w_a=\mathbf j\,e^{\mathbf i/10},\qquad u_b=w_b=I
\quad(b\ne0,a),
\]
so that $\sigma_u=\sigma_w=2$. There are an open set $\mathcal U$ of
values of the inside $\mu$-links containing this one and open sets $U
\subset\SU(2)^7$, $O\subset\SU(2)$ such that, for all inside $\mu$-links in
$\mathcal U$, $\xi\in U$ and $c_k\in O$, the equation $V^\sharp_k=c_k$ has
at least two solutions $g$ with $\ell_a=g\xi_a$. The same holds, with other
open sets, in the coordinates $\xi_a=\ell_ag^{-1}$. So on an open set of
inside links with $\sigma_u,\sigma_w\ge1/\kappa$ the fibre
$\{V^\sharp_k=c_k\}$ is a graph over $\xi$ in neither coordinates, and
neither chart of Lemma~\textup{\ref{lem:relchart}} exists.
\end{proposition}

\begin{proof}
Put $\mathbf k=\mathbf i\mathbf j$, so that $\mathbf j e^{t\mathbf i}=
e^{-t\mathbf i}\mathbf j$, $\mathbf je^{t\mathbf k}=e^{-t\mathbf k}\mathbf
j$ and $\mathbf j^2=-I$, and $\delta(e^{t\mathbf i},I)=2\sqrt2\sin\frac
t2$ for $t\in[0,\pi]$. As $\operatorname{Ad}(u_a)$ and
$\operatorname{Ad}(w_a)$ are rotations by $\pi$, $\sigma_u=\sigma_w=2$.
Let $\theta=\frac12$, $g_0=I$, $\xi^0_a=-\mathbf je^{\theta\mathbf i}$ and
$\xi^0_b=e^{-2\mathbf i/5}$ for $b\ne0,a$. Then $v_{x_a}=\tilde u_a\xi^0_a
=e^{\theta\mathbf i}$, $v_{x'_a}=\xi^0_aw_a=e^{-2\mathbf i/5}$, $v_{x_b}=
v_{x'_b}=e^{-2\mathbf i/5}$ for $b\ne0,a$, and the two paths of offset zero
are $I$. By $t-t^3/6\le\sin t\le t$, $m=2\sqrt2\sin\frac14\in(0.6997,
0.7072)$, attained at $x_a$ only, the other paths having $\delta\le2\sqrt2
\sin\frac15<0.566$. So near $(g_0,\xi^0)$ and this configuration the
maximum is attained at $x_a$ only, $\frac12<m<1$, and $F(g,\xi)=g\exp(\phi
(f_{x_a})N)$ is analytic, with $Y=\chi N$, $\chi=2-2m$, and
\[
N=\tfrac1{16}\bigl(\theta-13\cdot\tfrac25\bigr)\mathbf i=-\tfrac{47}
{160}\,\mathbf i .
\]

As in the proof of Lemma~\ref{lem:ties}(ii), translated to the identity
$D_gF=\operatorname{Ad}(E^{-1})(1+A)$ with $A=\Phi(\operatorname{ad}Y)
(-2N\otimes\ell+\chi\,D_gN)$, $\ell=D_gf_{x_a}$. Only $v_{x_a}$ depends on
$g$, and along $g=e^{t\zeta}$ at fixed $\xi^0$ it is $v_{x_a}(t)=e^{-t\zeta}
\mathbf je^{t\zeta}\xi^0_a$. For $\zeta=\mathbf j$ it is constant, so
$A\mathbf j=0$. For $\zeta=\mathbf i$, $e^{-t\mathbf i}\mathbf je^{t\mathbf
i}=\mathbf je^{2t\mathbf i}$ and $v_{x_a}(t)=e^{(\theta-2t)\mathbf i}$, so
$f_{x_a}=2\sqrt2\sin(\frac\theta2-t)$, $\ell(\mathbf i)=-2\sqrt2\cos\frac
14$, $D_gN(\mathbf i)=-\frac18\mathbf i$, and, since $\Phi(\operatorname{ad}
Y)$ fixes $\mathbf i$,
\[
A\mathbf i=a\,\mathbf i,\qquad a=-\tfrac{47\sqrt2}{40}\cos\tfrac14-\tfrac
\chi8<-\tfrac{47\cdot31\sqrt2}{40\cdot32}<-1.6 ,
\]
by $\cos\frac14\ge1-\frac1{32}$. For $\zeta=\mathbf k$, $e^{-t\mathbf k}
\mathbf je^{t\mathbf k}=\mathbf je^{2t\mathbf k}$ and $v_{x_a}(t)=
e^{-2t\mathbf k}e^{\theta\mathbf i}$, whose translated derivative $-2
\operatorname{Ad}(e^{-\theta\mathbf i})\mathbf k$ lies in the span of
$\mathbf j,\mathbf k$. This span is orthogonal to $\Pi(v_{x_a})=\sin\theta
\,\mathbf i$, so $\ell(\mathbf k)=0$; it is invariant under $\psi(\operatorname
{ad}(\theta\mathbf i))$, of norm $\theta/\sin\theta$ there, and under
$\Phi(\operatorname{ad}Y)$, of norm at most $1$. So $A\mathbf k=b\,\mathbf j
+a'\mathbf k$ with $\lvert a'\rvert\le\frac\chi8\cdot\frac\theta{\sin\theta}
<\frac18\cdot\frac{0.5}{0.479}<1$. In the basis $\mathbf i,\mathbf j,
\mathbf k$ the matrix of $1+A$ is upper triangular, and
\[
\det(1+A)=(1+a)(1+a')<0 .
\]
As $\operatorname{Ad}(E^{-1})\in\mathrm{SO}(3)$, $\det D_gF<0$ at
$(g_0,\xi^0)$.

Let $c^0=F(g_0,\xi^0)$. By the inverse function theorem with parameters,
applied to $F$ as a function of $g$, $\xi$ and the inside links, there are
a closed ball $\bar B$ about $g_0$ with interior $B$ and open sets
$\mathcal U$, $U\ni\xi^0$, $O\ni c^0$ such that for inside links in
$\mathcal U$, $\xi\in U$ and $c\in O$ the equation $F(g,\xi)=c$ has
exactly one solution in $\bar B$, which lies in $B$, and $\det D_gF<0$
there. For fixed $\xi$ and inside links, $F_\xi(g)=g\exp Y(g,\xi)$ is a
continuous map of $\SU(2)$ to itself, homotopic to the identity through
$g\exp(sY(g,\xi))$, $0\le s\le1$, so of degree $1$. If the solution in $B$
were the only solution of $F_\xi=c$, the degree would be the local degree
there, which is $-1$, since $F_\xi$ is a local diffeomorphism there
reversing the orientation \cite[Ch.~VIII, Sec.~4]{Dol95}. So $F_\xi=c$
has a second solution, outside $\bar B$.

For the coordinates $\xi_a=\ell_ag^{-1}$ let $\mathfrak i$ be the inversion of
the proof of Theorem~\ref{thm:jholds}. It maps the configuration above to
$u_a=w_a^{-1}=-e^{-\mathbf i/10}\mathbf j$, $w_a=u_a^{-1}=-\mathbf j$, the
other links $I$. With $h=e^{-\mathbf i/20}\mathbf k$, $\operatorname{Ad}(h)
\mathbf i=-\mathbf i$ and $\operatorname{Ad}(h)\mathbf j=-e^{-\mathbf i/10}
\mathbf j$, so this is the configuration above conjugated by $h$.
Conjugating the eight private links and the inside links by $h$ commutes
with $V^\sharp_k$, since $\delta$ and $\log$ are equivariant, and maps the
coordinates $g^{-1}\ell_a$ to their conjugates; so the first part holds for
the conjugated configuration, with $h\mathcal Uh^{-1}$, $hUh^{-1}$ and
$hOh^{-1}$. The involution $\mathfrak i$ maps the coordinates $g^{-1}\ell_a$ at
the value $c_k$ to the coordinates $\ell_ag^{-1}$ at $c_k^{-1}$, which
gives the statement in these coordinates.
\end{proof}

The proposition concerns the charts only. The law of the eight private
links exists for every configuration, and its response to the inside links
is neither bounded nor shown unbounded there; what fails is the
description of that law as the image of a density in $\xi$ under one map,
on which Theorem~\ref{thm:relresponse} rests.

The jumps of $D$ come from the two operations in the
definition of $\chi_{y,\mu}$ before~\eqref{eq:cutoff} that are not
differentiable, the function $\phi$ and the maximum over the sites; that
definition is made in this paper, and every result on the cut-off average
is proved for it. What the cube condition uses can instead be taken from
the site, in a form whose units do not overlap.

The sites of two consecutive bad pairs along $\mu$ share seven inside
links, so the sites themselves do not partition the bad side. The
following units do.

\begin{definition}\label{def:linechain}
Fix a direction $\mu$ and a line of blocks $y_j=y_0+je_\mu$, and join two
bad blocks $y_j,y_{j'}$ of the line when $|j-j'|\le2$. For a connected set
of bad blocks of the line, with smallest index $j_0$ and largest $j_1$,
its \emph{chain} $\mathcal C$ is the set of the following links: the eight
private links of each pair $k_j=(y_j,\mu)$ with $y_j$ bad; the active inside
$\mu$-links of the blocks $y_j$, $j_0\le j\le j_1+1$; and the path links of
the pairs $k_j$, $j_0-1\le j\le j_1+1$, with $y_j$ good. The pairs $k_j$,
$j_0-1\le j\le j_1+1$, are the pairs of the chain, \emph{inner} when $y_j$
is bad and \emph{outer} otherwise. The cost on $\mathcal C$ is $\sum_{e
\in\mathcal C}\delta$.
\end{definition}

\begin{proposition}[the law of a chain]\label{prop:linechain}
Let $r\le\frac1{32}$, let $\mathcal C$ be a chain with $n_b$ inner pairs,
and suppose that the non-path links of every outer pair $k_j$ are within
$r$ of $c_{k_j}$ and the active inside $\mu$-links of the blocks
$y_{j_0-1}$ and $y_{j_1+2}$ within $r$ of $I$. Let $E$ be a measurable set
of values of the links of $\mathcal C$ contained in $\{d(e,I)\le r\}$ for
every inside link $e\in\mathcal C$ of a block $y_j$ with $y_{j-1}$ or $y_j$
good.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Distinct chains, of the same or of different lines and directions,
are disjoint. Every link of $\mathcal C$ is based in a block at
$\ell^\infty$ distance at most one from a bad block of its connected set,
and the cut-off averages that contain a link of $\mathcal C$ are those of
the pairs of the chain.
\item The law of $\mathcal C$ given the other links $\sigma$, the
constraints $V^\sharp_{k_j}=c_{k_j}$ of the pairs of the chain and $E$ is
\[
\frac1Z\,e^{-\beta_WS}\mathbf 1_E\,J_{\mathcal C}^{-1}\mathrm{vol}_{M_
{\mathcal C}}\prod_{k_j\text{ outer}}\frac{\delta_{\Gamma_j}(d\ell_0^{(j)})}
{\lvert\det D_{\ell_0^{(j)}}V^\sharp_{k_j}\rvert},
\]
where $M_{\mathcal C}$ is the set where the constraints of the inner pairs
hold, in the links of $\mathcal C$ other than the outer path links
$\ell_0^{(j)}$, $J_{\mathcal C}\ge\sigma_0^{3n_b}$ almost everywhere, each
$\Gamma_j$ is the unique solution of Proposition~\ref{prop:goodside} for
$k_j$, and the determinants lie in $[(1-\kappa_0)^3,(1+\kappa_0)^3]$.
\item If $\sigma,\sigma'$ differ only at one link $e'\notin\mathcal C$,
then for the law $\pi$ of (ii) and $n=|\mathcal C|$,
\[
W_1\bigl(\pi(\cdot\mid\sigma),\pi(\cdot\mid\sigma')\bigr)\le C_{e'}\,
d(\sigma_{e'},\sigma'_{e'})
\]
for the cost on $\mathcal C$, with $C_{e'}=n\,n_p(e')\beta_W$ if $e'$
enters only the Wilson weight, $n_p(e')\le6$ the number of its plaquettes
that contain a link of $\mathcal C$;
\[
C_{e'}=\sqrt2\,n(5.793\beta_W+64.94)+1.1986
\]
if $e'$ is a non-path link of an outer pair; and
\[
C_{e'}=\sqrt2\,n(2.543\beta_W+32.47)+0.5993
\]
if $e'$ is an active inside $\mu$-link of $y_{j_0-1}$ or $y_{j_1+2}$. The
constants do not depend on the $c_{k_j}$, on $E$ or on the rest of
$\sigma$.
\item $n=8n_b+p_\mu(j_1-j_0+2)+(j_1-j_0+3-n_b)\le7n_b+8(j_1-j_0)+17\le
23n_b+1$. For one inner pair and $p_\mu=7$, $\mathcal C$ is the site
$\mathcal S_k$, and (ii), (iii) are Lemma~\ref{lem:sitelaw} and
Theorem~\ref{thm:site}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) A chain for $\mu$ consists of $\mu$-links. A private link belongs to
one pair and an inside link to one block, so chains of different lines are
disjoint. On one line two connected sets satisfy $j'_0\ge j_1+3$, so the
pairs $j_0-1,\dots,j_1+1$ and the blocks $j_0,\dots,j_1+1$ of the first and
those of the second are disjoint. The links of $\mathcal C$ are based in
the blocks $y_j$, $j_0-1\le j\le j_1+1$, and each such block is bad or
adjacent to a bad block of the set, gaps having length one. A private link
of $(y,\mu)$ enters only $V^\sharp_{y,\mu}$, and an inside $\mu$-link of
$B(y)$ enters only $V^\sharp_{y,\mu}$ and $V^\sharp_{y-e_\mu,\mu}$, since the
path of $V^\sharp_{y',\nu}$ from a site $x$ consists of $(x,\nu)$ and
$(x+e_\nu,\nu)$.

(ii) The constraint of an outer pair $k_j$ contains its path link, which
enters no other constraint, its non-path links, fixed within $r$ of
$c_{k_j}$, and the inside $\mu$-links of $y_j$ and $y_{j+1}$, which are
within $r$ of $I$ on $E$ or by hypothesis, because $y_j$ is good. So
Proposition~\ref{prop:goodside} applies and gives the atom and the
determinant bounds, as in the proof of Lemma~\ref{lem:sitelaw}. The
remaining constraints, of the inner pairs, form a Lipschitz map $\Phi$
into $\SU(2)^{n_b}$, differentiable off a null set by
Lemma~\ref{lem:privatesubmersion}, and the coarea formula gives
$J_{\mathcal C}^{-1}\mathrm{vol}_{M_{\mathcal C}}$ with $J_{\mathcal C}=
\det(D\Phi D\Phi^*)^{1/2}$. The private links of an inner pair enter only
its own constraint, so the part of $D\Phi D\Phi^*$ from the private links
is block diagonal with blocks at least $\sigma_0^2$ by
Lemma~\ref{lem:privatesubmersion}, and $D\Phi D\Phi^*$ dominates it.

(iii) This is the proof of Theorem~\ref{thm:site} with the diameter
$24\cdot2\sqrt2$ replaced by $n\cdot2\sqrt2$. By (i) an exterior link
enters the law through the Wilson weight, or as a non-path link of one
outer pair, which moves one atom at speed at most $1.1986$ and shares at
most one plaquette with a link of $\mathcal C$, the path link of its pair,
because the $\mu$-links of a plaquette have a common $\mu$-coordinate and
by the argument of Lemma~\ref{lem:wilsononly}; or as an inside link of
$y_{j_0-1}$ or $y_{j_1+2}$, which moves one atom at speed at most $0.5993$
and shares no plaquette with a link of $\mathcal C$, the other $\mu$-links
at its $\mu$-coordinate being inside links of its own block. The density
terms are those of Lemma~\ref{lem:goodsidedensity}, and the Wilson terms
are $(1+6\cdot1.1986)/\sqrt2\le5.793$ and $6\cdot0.5993/\sqrt2\le2.543$
as there.

(iv) The chain has $8n_b$ private links of inner pairs, $p_\mu$ inside
links in each of $j_1-j_0+2$ blocks and one path link for each of the
$j_1-j_0+3-n_b$ outer pairs; $p_\mu\le7$, and consecutive bad blocks of
the set differ by at most two in index, so $j_1-j_0\le2(n_b-1)$.
\end{proof}

The chains of all bad blocks are disjoint, contain the eight private links
of every pair based at a bad block, and each responds to every link
outside it with the bound of (iii), uniformly in the exterior. Where the
cube condition calls for the response of the private links of a bad pair,
the law of the chain of that pair can be used, with the constants of
Theorem~\ref{thm:site} in which $24$ is replaced by $n\le23n_b+1$. The chains
cost nothing in the counting of islands, except at the collar $s=1$.

\begin{corollary}[the chains and the islands]\label{cor:linechain}
Let $s\ge1$ be the collar.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In Theorem~\ref{thm:factorisation}, every link of a chain of a bad
block of $I_a$ is based at $d_a\le1\le s$ and lies in the class $L_a$, which
is integrated in $a_i$; likewise for $I_b$. So the chains need no change of
the joining distances of Theorem~\ref{thm:factorisation},
Corollary~\ref{cor:twoislands} and the results built on them.
\item Let $s\ge2$, and let every block at $\ell^\infty$ distance at most
$s$ from a window $W$ be good. Then no link of a chain is freed in the law of
Proposition~\ref{prop:graphlaw} for $W$, and no constraint of a pair of
$K_W$ contains a link of a chain. So the chains and the windows of
Theorem~\ref{thm:islandthreshold} have disjoint variables and constraints
at the joining distance $2s+1$ of that theorem, with $\varDelta=(4s+3)^4-1$,
and its values for $s\ge2$ stand, among them $\beta^*(10^{-8},5)=5.401
\cdot10^{21}$.
\item For $s=1$ the statement of (ii) fails: if $y$ is bad and every block
at distance at most one from $y+2e_\mu$ is good, the window
$W=\{y+2e_\mu\}$ is admissible, the outer pair $(y+e_\mu,\mu)$ of the chain
of $y$ enters $W$, and its path link is freed in the window law. With the
collar $s=2$ instead, $\varDelta=11^4-1$, $\lvert\log q^*\rvert=25777.3$,
$\beta^*(10^{-8},2)=4.177\cdot10^{21}$ and $\beta^*(10^{-9},2)=4.181\cdot
10^{23}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By Proposition~\ref{prop:linechain}(i) every link of the chain is
based within distance one of a bad block of its connected set; the bad
blocks lie in $I_a\cup I_b$, whose distance exceeds $2s+7>2$, so a
connected set lies in one of them; and a link based at $d_a\le s$ is
in $L_a$ by the definition of the classes. (ii) A block of $W$ is at
distance at least $s+1\ge3$ from every bad block, a pair entering $W$ is
based at distance at least $s\ge2$, and the constraint of a pair of $K_W$
contains links based in its own block and in the next one along its
direction, both at distance at least $s\ge2$. The links freed for $W$ are
based in $W$ or are path links of pairs entering it. Links of chains are
based at distance at most one. The rest is the proof of
Theorem~\ref{thm:islandthreshold} unchanged. (iii) The window is
admissible because $y$ is at distance two from it; the numbers are those
of Theorem~\ref{thm:islandthreshold} at $s=2$.
\end{proof}

\subsection{The projected average}\label{ssec:projected}

The folds of Propositions~\ref{prop:fold} and~\ref{prop:insidefold} and the
obstruction of Theorem~\ref{thm:eightlinkuniform} are zeros of $\det
D_gV^\sharp_k$, the derivative of the cut-off average in its path link. They
come from the two nonlinear parts of~\eqref{eq:cutoff}: the logarithm, whose
differential $L_Y$ grows like $\theta/\sin\theta$ as an eigenangle $\theta$
approaches $\pi$, and the cut-off, whose slope is $2$. If the
logarithm of each relative path is replaced by its orthogonal projection onto
the Lie algebra, no cut-off is needed. The resulting coarse map has the same
derivatives of order at most two as the cut-off average at every field whose
sixteen paths agree, and its derivative in the path link is invertible at
every field. This subsection proves the properties of this map that bear on
the bad side; Remark~\ref{rem:projscope} lists what is not proved for it.
As in the rest of this section $G=\SU(2)$; Remark~\ref{rem:projgroups} gives
the constants for other groups.

Let $\Pi_\g$ be the orthogonal projection of the space of complex $2\times2$
matrices, with the real inner product $\operatorname{Re}\Tr(X^*Y)$, onto
$\g=\mathfrak{su}(2)$.\footnote{For $U\in\SU(2)$ this is the anti-Hermitian part $\frac12(U-U^{-1})$. Unlike the logarithm, it is defined and real-analytic on the whole group, which is why the projected average needs no restriction on the paths.}

\begin{definition}\label{def:projavg}
For a coarse link $(y,\mu)$ and the paths $P_x$ of
Sec.~\ref{ssec:pathblocks}, the \emph{projected average} is
\begin{gather*}
\widehat V_{y,\mu}(U)=P_{2y}\exp A_{y,\mu}(U),\\
A_{y,\mu}(U)=\frac1{16}\sum_{x\in B(y)}\Pi_\g\bigl(P_{2y}^{-1}P_x\bigr).
\end{gather*}
\end{definition}

For a pair $k=(y,\mu)$ in the tree gauge write $g=\ell_k$, $z=(\ell_a)_{a\ne0}$,
and $P_{x_a}=u_a\ell_a$, $P_{x'_a}=\ell_aw_a$ for the paths of nonzero offset,
as in Lemma~\ref{lem:relchart}. The two paths of offset zero equal $g$ and
contribute nothing, so
\[
A_k=\frac1{16}\sum_{a\ne0}\Bigl(\Pi_\g(g^{-1}u_a\ell_a)+\Pi_\g(g^{-1}\ell_a
w_a)\Bigr),
\]
a function $A(g;z,u,w)$ of the path link, the non-path links and the inside
links. Let $J(g;z,u,w)=\lvert\det D_g\widehat V_k\rvert$, the Jacobian
between tangent spaces of the bi-invariant metric, as in~\eqref{eq:pathlaw}.

\begin{lemma}\label{lem:projection}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $U\in\SU(2)$, $\Pi_\g(U)=\frac12(U-U^{-1})$. The projection
commutes with conjugation by $\SU(2)$, $\Pi_\g(I)=0$, and $\lVert\Pi_\g(U)-
\Pi_\g(U')\rVert\le\delta(U,U')\le d(U,U')$ for $U,U'\in\SU(2)$; in
particular $\lVert\Pi_\g(U)\rVert\le\delta(U,I)$.
\item For $X\in\g$, $\lVert\Pi_\g(e^X)-X\rVert\le\frac1{12}\lVert X
\rVert^3$.
\item For $X\in\g$, the operator $\operatorname{ad}X$ on $\g$ has norm
$\sqrt2\,\lVert X\rVert$, and the operator norm of the matrix $X$ is
$\lVert X\rVert/\sqrt2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $U\in\SU(2)$, $U+U^*=(\Tr U)I$ with $\Tr U$ real, so $U=\frac12
(\Tr U)I+Y$ with $Y=\frac12(U-U^*)\in\g$. Since $\operatorname{Re}\Tr X=0$
for $X\in\g$, $I$ is orthogonal to $\g$, and $\Pi_\g(U)=Y$. Conjugation by
$h\in\SU(2)$ is orthogonal for the inner product and maps $\g$ onto itself,
so it commutes with $\Pi_\g$. As an orthogonal projection, $\Pi_\g$ is a
linear map of norm one, and $\delta$ is the Hilbert--Schmidt distance; a
chord is not longer than an arc, so $\delta\le d$. (ii) In a basis with
$X=\operatorname{diag}(i\theta,-i\theta)$, $\lVert X\rVert=\sqrt2\,
\lvert\theta\rvert$ and $\Pi_\g(e^X)=\operatorname{diag}(i\sin\theta,
-i\sin\theta)$ by (i), so $\lVert\Pi_\g(e^X)-X\rVert=\sqrt2\,\lvert\theta-
\sin\theta\rvert\le\sqrt2\,\lvert\theta\rvert^3/6=\lVert X\rVert^3/12$.
(iii) In the same basis $\operatorname{ad}X$ is skew with eigenvalues $0$
and $\pm2i\theta$, and $X$ has the eigenvalues $\pm i\theta$.
\end{proof}

\begin{proposition}[the projected average]\label{prop:projavg}
The projected average is real-analytic on all fields, covariant under the
gauge transformations at the block roots, and normalised.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item At a field with $\delta(P_x,P_{2y})\le\frac12$ for every $x\in B(y)$,
with $X_x=\log(P_{2y}^{-1}P_x)$,
\[
d\bigl(\widehat V_{y,\mu},V^\sharp_{y,\mu}\bigr)\le\frac1{192}\sum_{x\in
B(y)}\lVert X_x\rVert^3 .
\]
At every field at which the sixteen paths $P_x$ agree, the derivatives of
order at most two of $\widehat V_{y,\mu}$ and $V^\sharp_{y,\mu}$ coincide;
in particular $\widehat V_{y,\mu}(e^{t\varphi})=I+t\,V_{y,\mu}(\varphi)+
O(t^2)$, as in Theorem~\ref{thm:cutoff}(i).
\item The four inequalities of Theorem~\ref{thm:cutoff}(ii) hold for
$\widehat V$ with $c=1$, that is with the constants $896$, $56$, $1344$ and
$2696$, for every field in the tree gauge.
\item If $U$ equals $I$ except on one link from $B(y)$ to $B(y+e_\mu)$,
where it equals $h$, then $\widehat V_{y,\mu}(U)=h\exp(-\frac78\Pi_\g(h))$
when the link is on the straight path and $\exp(\frac18\Pi_\g(h))$ at the
seven other positions, for every $h$. The slice windings of
Proposition~\ref{prop:nomean} are $1$ at the straight path and $0$ at the
other positions.
\end{enumerate}
\end{proposition}

\begin{proof}
Products of matrices, $\Pi_\g$ and $\exp$ are analytic, and $\widehat V\in
G$ since $A\in\g$. A gauge transformation equal to $h_1$ on $B(y)$ and to
$h_2$ on $B(y+e_\mu)$ maps $P_x$ to $h_1P_xh_2^{-1}$, as in the proof of
Theorem~\ref{thm:cutoff}, so $P_{2y}^{-1}P_x\mapsto h_2P_{2y}^{-1}P_xh_2^{-1}$,
$A\mapsto h_2Ah_2^{-1}$ by Lemma~\ref{lem:projection}(i), and $\widehat V
\mapsto h_1\widehat Vh_2^{-1}$. At $U=I$ every term of $A$ is $\Pi_\g(I)=0$.

(i) Under the hypothesis the cut-off is one, and $V^\sharp=P_{2y}e^N$ with
$N=\frac1{16}\sum_xX_x$, by Theorem~\ref{thm:cutoff}(i), while $A=\frac1
{16}\sum_x\Pi_\g(e^{X_x})$. By $d(e^A,e^N)\le\lVert A-N\rVert$ and
Lemma~\ref{lem:projection}(ii) the distance is at most $\frac1{16}\sum_x
\frac1{12}\lVert X_x\rVert^3$. Near a field at which the paths agree the
$X_x$ are analytic functions of the links that vanish there, so the two
analytic maps differ by $O(r^3)$ at distance $r$ from it, and their Taylor
expansions in a chart agree to order two. The last statement is
Theorem~\ref{thm:cutoff}(i).

(ii) In the proof of Theorem~\ref{thm:cutoff}(ii), $\delta(V^\sharp,P)$ is
bounded by $\frac c4(\sum_x\delta(P_x,P)^2)^{1/2}$, and $V^\sharp=vM$ with
$\delta(M,I)$ at most the same quantity. For $\widehat V=Pe^A$,
Lemma~\ref{lem:logbound}, Lemma~\ref{lem:projection}(i) and the
Cauchy--Schwarz inequality give
\begin{multline*}
\delta(\widehat V,P)=\delta(e^A,I)\le\lVert A\rVert\le\frac1{16}\sum_x
\delta(P_x,P)\\
\le\frac14\Bigl(\sum_x\delta(P_x,P)^2\Bigr)^{1/2},
\end{multline*}
which is that bound with $c=1$, and the rest of the proof is unchanged:
$896/16=56$, $448+896=1344$ and $8+48\cdot56=2696$.

(iii) At the straight path $P_{2y}=h$, the fourteen other paths are $I$,
and $\Pi_\g(h^{-1})=-\Pi_\g(h)$; at another position $P_{2y}=I$ and two
paths equal $h$. For $h=\operatorname{diag}(e^{iq},e^{-iq})$ the two values
are $\operatorname{diag}(e^{i\psi},e^{-i\psi})$ with $\psi=q-\frac78\sin q$
and $\psi=\frac18\sin q$, loops of degree $1$ and $0$ in $q$.
\end{proof}

So $\widehat V$ is a continuous covariant extension of the block averages to
all fields, with the slice windings that Proposition~\ref{prop:nomean}
demands; it departs from the transverse symmetry at third order at every
field, where $V^\sharp$ departs from it only past the cut-off.

\begin{theorem}[the global inverse]\label{thm:projinverse}
Let $k$ be a pair, $c_k\in\SU(2)$, and let the non-path links $z$ and the
inside links $u,w$ be arbitrary.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For all $g,g'$, $\lVert A(g)-A(g')\rVert\le\frac78\,\delta(g,g')$, and
$g\mapsto c_k\exp(-A(g))$ is a contraction of $\SU(2)$ with constant
$\frac78$ for $d$. The equation $\widehat V_k=c_k$ has exactly one solution
$G=G(c_k;z,u,w)$, the fixed point of this contraction, and $G$ is
real-analytic in $(c_k,z,u,w)$.
\item For all $g,g'$,
\[
\tfrac18\,d(g,g')\le d\bigl(\widehat V_k(g),\widehat V_k(g')\bigr)\le
\tfrac{15}8\,d(g,g'),
\]
the singular values of $D_g\widehat V_k$ lie in $[\frac18,\frac{15}8]$ at
every $g$, and $\frac1{512}\le J\le\frac{3375}{512}$. The two bounds on $J$
are attained when all fourteen relative paths $g^{-1}P_x$ of nonzero offset
equal $I$, respectively $-I$.
\item For two configurations,
\begin{multline*}
d(G,G')\le8\,d(c_k,c'_k)+\sum_{a\ne0}d(\ell_a,\ell'_a)\\
+\frac12\sum_{a\ne0}\bigl(d(u_a,u'_a)+d(w_a,w'_a)\bigr).
\end{multline*}
\item Let one link $u_b$ or $w_b$, $b\ne0$, move along a unit-speed geodesic,
with $c_k$, $z$ and the other links fixed, and let $J(t)$ be the value of
$J$ at $(G(t);z,u(t),w(t))$. Then $\lvert\frac d{dt}\log J(t)\rvert\le
\frac{45}4\sqrt2<15.91$. If instead a non-path link $\ell_b$ moves, with
$c_k$, $u$, $w$ and the other non-path links fixed, the bound is $\frac{45}2
\sqrt2<31.82$; if $c_k$ moves, with $z$, $u$, $w$ fixed, it is $\frac{315}2
\sqrt2<222.8$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The derivative.} Let $v_x=g^{-1}P_x$ for the fourteen paths of nonzero
offset. Along $ge^{t\zeta}$, $\zeta\in\g$, each $v_x$ becomes $e^{-t\zeta}v_x$,
so $A(ge^{t\zeta})=A(g)+tB\zeta+O(t^2)$ with
\[
B\zeta=-\frac1{16}\sum_x\Pi_\g(\zeta v_x),\qquad\lVert B\rVert\le\frac78 ,
\]
since $\lVert\zeta v_x\rVert=\lVert\zeta\rVert$. With $e^{-A}\frac d{dt}
e^{A+tY}|_{t=0}=\int_0^1\operatorname{Ad}(e^{-sA})Y\,ds$ and $R_A=\int_0^1
\operatorname{Ad}(e^{sA})\,ds$, of norm at most one,
\[
\widehat V_k^{-1}\frac d{dt}\widehat V_k(ge^{t\zeta})\Big|_{t=0}=
\operatorname{Ad}(e^{-A})\,D\zeta,\qquad D=I+R_AB .
\]
As $\operatorname{Ad}(e^{-A})$ is a rotation of $\g$, $J=\lvert\det D\rvert$;
the maps $I+sR_AB$, $0\le s\le1$, are invertible because $\lVert R_AB\rVert\le
\frac78$, so $\det D>0$, and $\lVert D^{-1}\rVert\le(1-\frac78)^{-1}=8$.

(i) By Lemma~\ref{lem:projection}(i) and the invariance of $\delta$ under
multiplication and inversion, $\lVert\Pi_\g(g^{-1}P)-\Pi_\g(g'^{-1}P)
\rVert\le\delta(g^{-1}P,g'^{-1}P)=\delta(g,g')$ for each of the fourteen
paths, which gives the first bound. With $d(e^X,e^Y)\le\lVert X-Y\rVert$
and $\delta\le d$, $d(c_ke^{-A(g)},c_ke^{-A(g')})\le\frac78d(g,g')$, and
$\SU(2)$ is complete, so the contraction has one fixed point; $\widehat
V_k(g)=c_k$ is the equation $g=c_ke^{-A(g)}$. Since $D$ is invertible at
every point, the analytic implicit function theorem gives an analytic
solution near every solution, which by uniqueness is $G$.

(ii) By bi-invariance, $d(ge^{A(g)},g'e^{A(g)})$ equals $d(g,g')$, and
$d(g'e^{A(g)},g'e^{A(g')})\le\lVert A(g)-A(g')\rVert\le\frac78d(g,g')$; the
triangle inequality gives both bounds, and along $ge^{t\zeta}$ they give
$\frac18\lVert\zeta\rVert\le\lVert D\zeta\rVert\le\frac{15}8\lVert\zeta
\rVert$. If every $v_x$ is $I$, respectively $-I$, then $A=0$, $R_A=I$ and
$B=\mp\frac78I$, so $J=8^{-3}$, respectively $(\frac{15}8)^3$; these values
are taken, for instance, at $u=w=I$ and $\ell_a=\pm g$.

(iii) Let $T(g)=c_ke^{-A(g)}$ and $T'$ be the map for the second
configuration. Then $d(G,G')\le d(T(G),T(G'))+d(T(G'),T'(G'))$, the first
term is at most $\frac78d(G,G')$, and the second is at most $d(c_k,c'_k)+
\lVert A(G')-A'(G')\rVert$. A path of nonzero offset changes by at most
$d(u_a,u'_a)+d(\ell_a,\ell'_a)$, respectively $d(\ell_a,\ell'_a)+d(w_a,
w'_a)$, so $\lVert A(G')-A'(G')\rVert$ is at most $\frac1{16}$ times the
sum of these quantities, and multiplying by $8$ gives the bound.

(iv) Let $u_b(t)=u_be^{t\zeta'}$ with $\lVert\zeta'\rVert=1$. By (i) and
(iii), $G(t)$ is analytic and its left velocity $\eta=G^{-1}\dot G$ has
$\lVert\eta\rVert\le\frac12$. Then $\dot A=B\eta+\frac1{16}\Pi_\g(G^{-1}u_b
\zeta'\ell_b)$, so $\lVert\dot A\rVert\le\frac7{16}+\frac1{16}=\frac12$. Next,
$\frac d{dt}\operatorname{Ad}(e^{sA})=\operatorname{ad}(W_s)\operatorname{Ad}
(e^{sA})$ with $W_s=(\frac d{dt}e^{sA})e^{-sA}=s\int_0^1\operatorname{Ad}
(e^{rsA})\dot A\,dr$, so $\lVert W_s\rVert\le s\lVert\dot A\rVert$ and, by
Lemma~\ref{lem:projection}(iii), $\lVert\dot R_A\rVert\le\int_0^1\sqrt2\,s
\lVert\dot A\rVert\,ds\le\frac1{2\sqrt2}$. Further $\dot B\zeta=-\frac1{16}
\sum_x\Pi_\g(\zeta\dot v_x)$ with $\dot v_x=-\eta v_x$, except for the
path from $x_b$, which has the additional term $G^{-1}u_b\zeta'\ell_b$; and
$\lVert\zeta M\rVert\le\lVert\zeta\rVert\,\lVert M\rVert_{\rm op}$, $\lVert
\eta v_x\rVert_{\rm op}=\lVert\eta\rVert/\sqrt2$ and $\lVert G^{-1}u_b
\zeta'\ell_b\rVert_{\rm op}=1/\sqrt2$ by Lemma~\ref{lem:projection}(iii).
Hence $\lVert\dot B\rVert\le\frac1{16}(\frac{14}{2\sqrt2}+\frac1{\sqrt2})=
\frac1{2\sqrt2}$, and $\dot D=\dot R_AB+R_A\dot B$ has
\[
\lVert\dot D\rVert\le\frac78\cdot\frac1{2\sqrt2}+\frac1{2\sqrt2}=\frac{15}
{16\sqrt2} .
\]
Since $\det D>0$, $\frac d{dt}\log J=\Tr(D^{-1}\dot D)$, at most $3\lVert
D^{-1}\rVert\lVert\dot D\rVert\le3\cdot8\cdot\frac{15}{16\sqrt2}=\frac{45}4
\sqrt2$ in modulus on the three-dimensional $\g$. The link $w_b$ is the same
with the path from $x'_b$. If $\ell_b$ moves, $\lVert\eta\rVert\le1$ by
(iii) and two paths have an additional term of operator norm $1/\sqrt2$, so
$\lVert\dot A\rVert\le\frac78+\frac2{16}=1$, $\lVert\dot R_A\rVert\le
\frac1{\sqrt2}$, $\lVert\dot B\rVert\le\frac1{16}(\frac{14}{\sqrt2}+
\frac2{\sqrt2})=\frac1{\sqrt2}$, $\lVert\dot D\rVert\le\frac{15}{8\sqrt2}$,
and the bound is $3\cdot8\cdot\frac{15}{8\sqrt2}=\frac{45}2\sqrt2$. If
$c_k$ moves, $\lVert\eta\rVert\le8$ by (iii) and no path has an additional
term, so $\lVert\dot A\rVert\le7$, $\lVert\dot R_A\rVert\le\frac7{\sqrt2}$,
$\lVert\dot B\rVert\le\frac{14}{16}\cdot\frac8{\sqrt2}=\frac7{\sqrt2}$ and
$\lVert\dot D\rVert\le\frac{105}{8\sqrt2}$, and the bound is $3\cdot8\cdot
\frac{105}{8\sqrt2}=\frac{315}2\sqrt2$.
\end{proof}

Fig.~\ref{fig:projected} draws the projected average and the contraction behind its global inverse.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_projected.png}
\caption{The projected average of Definition~\ref{def:projavg}, schematic, with a
two-sphere standing for $\SU(2)$. (a)~The paths $P_x$ of a coarse link
around the base path $P_{2y}$, their projections to the tangent space at
$P_{2y}$, the mean $A$ of the projections, and the value $\widehat V=
P_{2y}e^{A}$. (b)~The map $g\mapsto c_k\,e^{-A(g)}$ contracts with constant
$\frac78$, so its iterates converge to the unique solution $G$ of
$\widehat V_k=c_k$, and $\widehat V_k$ changes distances by a factor between
$\frac18$ and $\frac{15}8$ (Theorem~\ref{thm:projinverse}).}
\label{fig:projected}
\end{figure*}

\begin{corollary}[the path-link law of the projected average]\label{cor:projpathlaw}
For every $c_k$, $z$, $u$, $w$ and exterior $\sigma$, the law~\eqref{eq:pathlaw}
with $\widehat V_k$ in place of $V^\sharp_k$ is the point mass at
$G(c_k;z,u,w)$, and for two configurations with the same $c_k$
\begin{multline*}
W_1^d(\pi,\pi')\le\sum_{a\ne0}d(\ell_a,\ell'_a)\\
+\frac12\sum_{a\ne0}\bigl(d(u_a,u'_a)+d(w_a,w'_a)\bigr),
\end{multline*}
with no dependence on $\beta_W$, on $c_k$ or on any other link, and no
restriction on the size of any link.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:projinverse}(i) the sum in~\eqref{eq:pathlaw} has one
term, whose weight cancels against $Z$; the bound is
Theorem~\ref{thm:projinverse}(iii).
\end{proof}

So for the projected average the original form of item (i) of
Sec.~\ref{ssec:remains}, a Lipschitz bound for the path-link law in the
non-path links, holds at every field, with the constants $1$ and $\frac12$
in place of the constants $1.1986$ and $0.5993$ that
Proposition~\ref{prop:goodside} gives for $V^\sharp$ on the good side
only; Propositions~\ref{prop:branches}, \ref{prop:fold}
and~\ref{prop:insidefold} have no counterpart. The rest of
Proposition~\ref{prop:goodside} holds with no radius as well: if the
non-path links and the inside links are within $r$ of the reconstruction,
the computation of Lemma~\ref{lem:branchbound}, with $\lVert A_k\rVert\le
\frac78\max_x\delta(g^{-1}P_x,I)$ in place of the logarithmic bound, gives
$d(G,c_k)\le14r$ and $d(g^{-1}P_x,I)\le16r$ for every $r$, and the density
$1/J$ lies in $[(\frac{15}8)^{-3},512]$. For the law of the eight
private links let $S_{\mathrm{dep}}$ be as in Lemma~\ref{lem:relnorm}, let
$dz$ be Haar measure on $\SU(2)^7$, $\lvert B\rvert$ the Haar measure of a set
$B$, and write
$G(z)=G(c_k;z,u,w)$.

\begin{theorem}[the bad side of the projected average]\label{thm:projresponse}
Let $k$ be a pair and $c_k\in\SU(2)$, fix every link other than the eight
private links of $k$ at arbitrary values, and let $B\subset\SU(2)^7$ be a
measurable set of values of the non-path links with $\lvert B\rvert>0$. Put
\begin{gather*}
\rho_B(z)=\mathbf1_B(z)\,e^{-\beta_WS_{\mathrm{dep}}(G(z),z)}\,
J\bigl(G(z);z,u,w\bigr)^{-1},\\
Q_B(f)=\frac1{Z_B}\int f\bigl(G(z),z\bigr)\,\rho_B(z)\,dz,\qquad
Z_B=\int\rho_B\,dz .
\end{gather*}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $c_k$, $Q_B$ is the law of the eight private links given the
other links, $\widehat V_k=c_k$ and $z\in B$, in the version of the
disintegration that is continuous in $c_k$, and
\[
(\tfrac8{15})^3e^{-72\beta_W}\lvert B\rvert\le Z_B\le512\,\lvert B\rvert .
\]
\item If one inside link $u_b$ or $w_b$, $b\ne0$, moves from $e$ to $e'$,
with $c_k$, $B$ and every other link fixed, then for the cost
$\sum_{a=0}^7\delta(\ell_a,\ell'_a)$
\[
W_1(Q_B,Q'_B)\le(24\beta_W+180.5)\,d(e,e').
\]
\item If one link $e'$ that is neither a private link of $k$ nor one of the
links $u_a$, $w_a$ changes, then $W_1(Q_B,Q'_B)\le8\beta_W\,d(\sigma_{e'},
\sigma'_{e'})$.
\item If $c_k$ moves, with $B$ and every link other than the private links
of $k$ fixed, then
\[
W_1(Q_B,Q'_B)\le(384\beta_W+2528)\,d(c_k,c'_k).
\]
\end{enumerate}
The constants depend neither on $B$ nor on $\lvert B\rvert$, nor on $c_k$ or the
values of the other links; no inside link needs to be near $I$.
\end{theorem}

\begin{proof}
(i) Let $\Phi(g,z)=(\widehat V_k(g;z,u,w),z)$. By
Theorem~\ref{thm:projinverse}(i), $\Phi$ is a bijection of $\SU(2)^8$, analytic with the analytic
inverse $(c,z)\mapsto(G(c;z,u,w),z)$, and its Jacobian is $J$, the
derivative being triangular with the identity in $z$. Haar measure is a
constant multiple of the volume of the bi-invariant metric, so the change of
variables gives, for bounded measurable $F$,
\[
\int F(g,z)\,dg\,dz=\int\!dc\int F\bigl(G(c;z,u,w),z\bigr)\,J^{-1}\,dz ,
\]
with $J$ at $(G(c;z,u,w);z,u,w)$. Taking $F$ equal to $f$ times the
Wilson weight and $\mathbf1_B(z)$, and cancelling the plaquettes without a
private link as in Lemma~\ref{lem:relnorm}, the normalised inner integral is
$Q_B$ at $c=c_k$; it is weakly continuous in $c$ by the continuity of $G$.
Lemma~\ref{lem:relnorm} gives $0\le S_{\mathrm{dep}}\le72$, and
Theorem~\ref{thm:projinverse}(ii) gives $J\in[8^{-3},(\frac{15}8)^3]$.

(ii) Move $e$ along a unit-speed geodesic $e(t)$, $0\le t\le T=d(e,e')$,
write $G_t(z)$, $\rho_t$, $Q_t$, and let $\nu_t$ be the law
$\rho_t\,dz/Z_t$ on $B$. The link $e$ shares no plaquette with a private link,
since the two $\mu$-links of a plaquette have one $\mu$-coordinate; so at
fixed $z$, $S_{\mathrm{dep}}$ changes only through the path link $G_t(z)$,
which moves at speed at most $\frac12$ by
Theorem~\ref{thm:projinverse}(iii) and lies in six plaquettes, each
changing at rate at most $\frac12/\sqrt2$, by the proof of
Lemma~\ref{lem:wilsononly}. With Theorem~\ref{thm:projinverse}(iv),
\[
\lvert\partial_t\log\rho_t(z)\rvert\le\omega:=\frac3{\sqrt2}\beta_W+
\frac{45}4\sqrt2
\]
for every $z\in B$ and $t$. Let $f$ be $1$-Lipschitz for the cost, and put
$\Phi_t(z)=(G_t(z),z)$. Then
\[
Q_T(f)-Q_0(f)=(\nu_T-\nu_0)(f\circ\Phi_T)+\nu_0(f\circ\Phi_T-f\circ
\Phi_0).
\]
In the second term only the path link differs, by at most $\frac T2$ in $d$
and so in $\delta$. In the first, $\frac d{dt}\nu_t(\varphi)=\Cov_{\nu_t}
(\varphi,\partial_t\log\rho_t)$ for the fixed bounded function $\varphi=
f\circ\Phi_T$, by differentiation under the integral over the fixed set $B$,
and $\lvert\Cov(\varphi,\psi)\rvert\le\frac14\operatorname{osc}\varphi\,
\operatorname{osc}\psi$; the oscillation of $\varphi$ is at most the diameter
$8\cdot2\sqrt2$ of the eight links for the cost, so the first term is at
most $\frac14\cdot16\sqrt2\cdot2\omega\,T=8\sqrt2\,\omega\,T$. The
normaliser $Z_t$ cancels from the covariance. Hence $Q_T(f)-Q_0(f)\le
(\frac12+8\sqrt2\,\omega)T=(24\beta_W+180.5)T$, and the Kantorovich duality
gives the bound.

(iii) The measure $\rho_B\,dz$ without its Wilson factor, and the map $\Phi$,
do not depend on $e'$; the link $e'$ lies in at most one plaquette with a
private link, by the proof of Lemma~\ref{lem:wilsononly} and, for an inside
link of another direction, by the remark after
Theorem~\ref{thm:relresponse}. The proof of Lemma~\ref{lem:wilsononly}
gives the bound.

(iv) As in (ii), with the path link moving at speed at most $8$ by
Theorem~\ref{thm:projinverse}(iii), so that $S_{\mathrm{dep}}$ changes at
rate at most $6\cdot8/\sqrt2$, and with the bound $\frac{315}2\sqrt2$ of
Theorem~\ref{thm:projinverse}(iv): $\lvert\partial_t\log\rho_t\rvert\le24
\sqrt2\,\beta_W+\frac{315}2\sqrt2$, and $8+8\sqrt2(24\sqrt2\,\beta_W+
\frac{315}2\sqrt2)=384\beta_W+2528$.
\end{proof}

The theorem applies to the two sets $\SU(2)^7$ and $B^{\mathrm{bad}}_r$ of
Proposition~\ref{prop:eightlabels}, defined with $c_k=\widehat V_k$, and to
the sets $B_\varepsilon$ of Theorem~\ref{thm:eightlinkuniform}, at every
$\varepsilon$; it needs neither the relative chart nor condition (J) of
Theorem~\ref{thm:relresponse}, and its constants have no factor
$e^{72\beta_W}$. The reason is the following. The obstruction of
Theorem~\ref{thm:eightlinkuniform} lives at a point where the projection of
the fibre $\{V^\sharp_k=c_k\}$ to the non-path links folds, that is, where
$\det D_gV^\sharp_k=0$; as $\varepsilon\to0$ the law over $B_\varepsilon$
becomes the path-link law at the fold, which jumps. By
Theorem~\ref{thm:projinverse}(i) and (ii) the fibre of $\widehat V_k$ is, for every
value of the inside links, the graph of $z\mapsto G(z)$ over the non-path
links themselves. A set of non-path links held fixed while an inside link
moves is therefore a fixed set of parameters of the fibre; only the density
$\rho_B$ and the position of the path link move, the first with a logarithmic
derivative bounded at every point, the second at speed $\frac12$. In the
relative chart of Lemma~\ref{lem:relchart} the fibre of $V^\sharp_k$ is a
graph over $\xi_a=g^{-1}\ell_a$ instead, a fixed set $B$ of non-path links is
the moving set $\{\xi:G(\xi)\xi\in B\}$, and the terms with $\iota$ and $K$
in Theorem~\ref{thm:relresponse} come from this motion and from the jumps of
the Jacobian $D$. The bound of Theorem~\ref{thm:projresponse} grows linearly
in $\beta_W$; it is a bound on the response of one pair at a fixed coarse
field, not a contraction, and it does not give the cube condition (D).

On the whole torus the coarse fibre of the projected average has a global
product parametrisation. On the periodic lattice of side $2L$, $L\ge2$, in
the tree gauge, with $\mathcal B$ blocks, the $49$ active links of a block
are the four path links $\ell_k$ of the pairs based at it and $45$ other
links, the $28$ non-path private links and the $17$ active links inside it;
let $z$ be the family of these $45\mathcal B$ links.

\begin{proposition}[projected fibres]\label{prop:projfibre}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The map $\Psi(U)=(\widehat V(U),z)$ of the active links $U$,
\[
\Psi\colon\SU(2)^{49\mathcal B}\to
\SU(2)^{4\mathcal B}\times\SU(2)^{45\mathcal B}
\]
is an analytic diffeomorphism. Its inverse $(c,z)\mapsto\Gamma(c,z)$ puts $G_k=G(c_k;z,u,w)$ of
Theorem~\ref{thm:projinverse} on each path link, and its Jacobian is
$\prod_kJ_k$, with $J_k$ the Jacobian of the pair $k$.
\item For every $c$, the law of the active links given $\widehat V=c$, in the
version continuous in $c$, is the image under $\Gamma(c,\cdot)$ of
\[
\frac1{Z(c)}\,e^{-\beta_WS(\Gamma(c,z))}\prod_kJ_k^{-1}\,dz ,
\]
whose density is positive at every $z$. The factor of a plaquette depends on
$c$ and on links of $z$ based in blocks at $\ell^\infty$ distance at most two
from the block of its base point, and $J_k$ on $c_k$ and on links of $z$
based in the two blocks of $k$.
\item Let $H_c(z)=\beta_WS(\Gamma(c,z))+\sum_k\log J_k$. Along a unit-speed
geodesic in one link of $z$, $\lvert\frac d{dt}H_c\rvert\le6\sqrt2\,\beta_W+
\frac{45}2\sqrt2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The paths of a pair $(y',\nu)$ consist of $\nu$-links with base in
$B(y')$ or $B(y'+e_\nu)$, and the path link of $k=(y,\mu)$ is a $\mu$-link
with $o_\mu=1$ based in $B(y)$, a private link of $k$; so it enters only
$\widehat V_k$. A non-path private link of $k$ enters only $\widehat V_k$,
and an active inside $\mu$-link of $B(y)$ enters $\widehat V_{y,\mu}$ and
$\widehat V_{y-e_\mu,\mu}$; since $L\ge2$ these are two different pairs.
For fixed $z$ the map from the path links to $\widehat V$ is therefore the
product over $k$ of the maps $g\mapsto\widehat V_k(g;z,u,w)$, each a
bijection with analytic inverse by Theorem~\ref{thm:projinverse}(i). The map
$(\ell,z)\mapsto(\widehat V,z)$ is a bijection with inverse $\Gamma$; its
derivative is triangular, with the identity in $z$ and the block diagonal
part $(D_{\ell_k}\widehat V_k)_k$ in the path links, which gives the
Jacobian.

(ii) The tree gauge has unit Jacobian, so the active links carry product
Haar measure times the Wilson weight. The change of variables of (i), as in
the proof of Theorem~\ref{thm:projresponse}(i), gives the law, and the
density is positive by Theorem~\ref{thm:projinverse}(ii). A plaquette has
its links based in blocks at distance at most one from the block of its base
point; a path link among them is $G_k$, which depends on $c_k$ and on links
based in the two blocks of $k$, at distance at most one further. The
Jacobian $J_k$ depends on the same variables as $G_k$.

(iii) If the link of $z$ is a non-path link of $k$, only $G_k$ moves, at
speed at most $1$ by Theorem~\ref{thm:projinverse}(iii); the two moving
links lie in six plaquettes each, which changes $S$ at rate at most
$12/\sqrt2=6\sqrt2$, and only $J_k$ changes, at the rate $\frac{45}2\sqrt2$
of Theorem~\ref{thm:projinverse}(iv). If it is an active inside link of
$B(y)$ of direction $\mu$, the path links of $(y,\mu)$ and $(y-e_\mu,\mu)$
move at speed at most $\frac12$ each, so $S$ changes at rate at most
$(6+3+3)/\sqrt2$, and the two Jacobians at rate at most $\frac{45}4\sqrt2$
each.
\end{proof}

The coarse curvature of the projected average has a fine witness at every
size of the fine plaquettes, with a smaller constant than
Lemma~\ref{lem:coarsewitness}. For a transverse offset $a\in\{0,1\}^4$,
$a_\mu=0$, let $\lvert a\rvert$ be the number of its nonzero coordinates
and $\lvert a\rvert_{>\mu}$ the number of those with index above $\mu$.

\begin{proposition}[a fine witness for the projected average]\label{prop:projwitness}
Let $P$ be the coarse plaquette at $y$ in the plane $\{\mu,\nu\}$, $\mu<\nu$,
let $\kappa\ge0$, and suppose that $\delta(U_p,I)\le\kappa$ for every fine
plaquette $p$ whose vertices lie in $B(y)\cup B(y+e_\mu)\cup B(y+e_\nu)\cup
B(y+e_\mu+e_\nu)$. Then $c=\widehat V(U)$ satisfies $\delta(c_{y',\mu'},
\ell_{y',\mu'})\le\frac{9-\mu'}2\kappa$ for the four sides $(y',\mu')$ of
$P$, and
\[
\delta(c_P,I)\le(22-\mu-\nu)\,\kappa\le21\,\kappa .
\]
\end{proposition}

\begin{proof}
Take the side $k=(y,\mu)$; the others are the same. Write $x_a=2y+a$ and
$x'_a=x_a+e_\mu$, so that $P_{x_a}=u_a\ell_a$ and $P_{x'_a}=\ell_aw_a$ with
$u_a=U_{x_a,\mu}$ and $w_a=U_{x_a+2e_\mu,\mu}$, and $P_{x_0}=g=\ell_k$.

\emph{The paths from $x_a$.} Let $\nu_1<\dots<\nu_m$ be the directions with
$a_\nu=1$, $m=\lvert a\rvert$, and $a^{(j)}=e_{\nu_1}+\dots+e_{\nu_j}$.
The $\nu_j$-links at $x_{a^{(j-1)}}$ and at $x_{a^{(j-1)}}+2e_\mu$ have
offset $a^{(j-1)}$, whose coordinates of index $\nu_j$ and above vanish; they
are tree links. So $P_{x_{a^{(j-1)}}}P_{x_{a^{(j)}}}^{-1}$ is
the holonomy of the boundary of the rectangle formed by the plaquettes at
$x_{a^{(j-1)}}$ and $x_{a^{(j-1)}}+e_\mu$ in the plane $\{\mu,\nu_j\}$, the
product of their holonomies with one of them conjugated, and
$\delta(P_{x_{a^{(j-1)}}},P_{x_{a^{(j)}}})\le2\kappa$. Hence $\delta(P_{x_a},
g)\le2\lvert a\rvert\kappa$.

\emph{The inside links.} If $\lvert a\rvert_{>\mu}=0$, $u_a$ is a tree link.
Otherwise let $\nu>\mu$ be the largest direction with $a_\nu=1$. In the
plaquette at $x_a-e_\nu$ in the plane $\{\mu,\nu\}$ the two $\nu$-links have
offsets $a-e_\nu$ and $a-e_\nu+e_\mu$, whose coordinates of index $\nu$ and
above vanish, so they are tree links and $\delta(u_a,U_{x_a-e_\nu,\mu})\le
\kappa$. By induction $\delta(u_a,I)\le\lvert a\rvert_{>\mu}\kappa$, and in
$B(y+e_\mu)$ likewise $\delta(w_a,I)\le\lvert a\rvert_{>\mu}\kappa$. Since
$P_{x'_a}=u_a^{-1}P_{x_a}w_a$, $\delta(P_{x'_a},g)\le2(\lvert a\rvert+\lvert
a\rvert_{>\mu})\kappa$.

\emph{The coarse link.} By Lemma~\ref{lem:projection}(i), $\lVert\Pi_\g(g^{-1}
P_x)\rVert\le\delta(P_x,g)$. Over the eight transverse offsets $\sum_a\lvert
a\rvert=12$ and $\sum_a\lvert a\rvert_{>\mu}=4(3-\mu)$, so
\[
\lVert A_k\rVert\le\frac\kappa{16}\sum_a\bigl(4\lvert a\rvert+2\lvert
a\rvert_{>\mu}\bigr)=\frac{9-\mu}2\,\kappa ,
\]
and $\delta(c_k,g)=\delta(e^{A_k},I)\le\lVert A_k\rVert$ by
Lemma~\ref{lem:logbound}. All plaquettes used lie in $B(y)\cup B(y+e_\mu)$.

\emph{The coarse plaquette.} As in the proof of
Lemma~\ref{lem:coarsewitness}, the four path links around $P$ form the
holonomy $\ell_P$ of the square of side two at $2y$, and $\delta(\ell_P,I)\le
4\kappa$. Replacing the two path links of direction $\mu$ and the two of
direction $\nu$ by the coarse links one at a time adds at most $(9-\mu)
\kappa+(9-\nu)\kappa$, and $\mu+\nu\ge1$.
\end{proof}

At the background of Proposition~\ref{prop:roughbackground} the conclusion
on the Hessian holds for $\widehat V$ as well: at $U=R(c)$ all sixteen paths
of every pair agree, so by Proposition~\ref{prop:projavg}(i) the tangent
space of the fibre of $\widehat V$, a submanifold by
Theorem~\ref{thm:projinverse}(ii), is that of the fibre of $V^\sharp$ and
contains $\xi$; as every first derivative of $S$ vanishes at $U$, the second
derivative of $\beta_WS$ along any curve in the fibre with velocity $\xi$ is
$-\beta_W$. So the projected average also needs a coarse-curvature label,
for which Proposition~\ref{prop:projwitness} gives the witness.

\begin{remark}\label{rem:projgroups}
For a compact connected group $G\subset\U(N)$ with Lie algebra $\g$, let
$\Pi_\g$ be the orthogonal projection of the complex $N\times N$ matrices
onto $\g$, which for $\SU(N)$, $N\ge3$, is not the skew-Hermitian part. The
proofs above use Lemma~\ref{lem:projection}(iii) only for the constants; with
$\lVert\operatorname{ad}X\rVert\le2\lVert X\rVert$ and $\lVert X\rVert_{\rm
op}\le\lVert X\rVert$ instead they give, with $s_p=1-\frac1N\ReTr U_p$:
the contraction constant $\frac78$, the responses $8$, $1$ and $\frac12$,
$J\in[8^{-\dim\g},(\frac{15}8)^{\dim\g}]$, the bounds $\frac{15}2\dim\g$ and
$15\dim\g$ in Theorem~\ref{thm:projinverse}(iv), the constant
$\frac12+24\beta_W+60\dim\g\sqrt N$ in Theorem~\ref{thm:projresponse}(ii),
and $\frac{12}{\sqrt N}\beta_W+15\dim\g$ in
Proposition~\ref{prop:projfibre}(iii). Lemma~\ref{lem:projection}(ii)
becomes $\lVert\Pi_\g(e^X)-X\rVert\le\frac16\lVert X\rVert_{\rm op}^2\lVert
X\rVert$, since the Hermitian part of $e^X$ is orthogonal to $\g$, and
Proposition~\ref{prop:projwitness} holds unchanged.
\end{remark}

\begin{proposition}[the chart for the projected average]\label{prop:projtransfer}
Let $G\subset\U(r)$ be compact and connected, $\Pi_\g$ as in
Remark~\ref{rem:projgroups}, and replace $V^\sharp$ by $\widehat V$ in the
fibre $F$ and in the constrained law.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Under the hypothesis of Lemma~\ref{lem:smallframes},
\[
\Bigl\lVert\widehat V_{y,\mu}(U)^{-1}\frac d{dt}\widehat V_{y,\mu}(Ue^{t
\xi})\Big|_{t=0}-V_{y,\mu}(\tilde\xi)\Bigr\rVert\le166\,\kappa\,N_{y,\mu}
(\xi).
\]
\item Proposition~\ref{prop:explicitconstants} holds with the same $c_3$
and $c_6$ for $\SU(2)$, and with $c_3=\max\{1.5\cdot10^4r^2,\dim G\}$ and
$c_6=6.81\cdot10^5\dim G\,c_3^2$ for general $G$.
\item Theorems~\ref{thm:smallfibre}, \ref{thm:fibrechart},
\ref{thm:chartdecay} and~\ref{thm:offchart} and
Proposition~\ref{prop:explicitdecay} hold with these constants; in
particular $\alpha_G=2.5\cdot10^{-4}$ and $c_9=1.2\cdot10^4$.
\item For $\SU(2)$, Lemma~\ref{lem:privatesubmersion} holds with $\sigma_0=
\frac18$ at every field, Lemma~\ref{lem:averagedensity} with $M=512$, and
Proposition~\ref{prop:calmfibre} with the same $\varepsilon_W$.
\item $\widehat V(R(c))=c$, and Lemma~\ref{lem:coarsewitnesssharp} holds
for $\widehat V$ with the same bound $4\kappa+7700\kappa^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Hermitian matrices are orthogonal to $\g$, so $\Pi_\g(w)=\Pi_\g(w-I)$ has
norm at most $\delta(w,I)$ for unitary $w$, and for $Y\in\g$, $\Pi_\g(wY)-
Y=\Pi_\g((w-I)Y)$ has norm at most $\lVert w-I\rVert_{\rm op}\lVert Y
\rVert\le\delta(w,I)\lVert Y\rVert$.

(i) Use the notation of the proof of Lemma~\ref{lem:smallframes}(iv),
with $A=A_{y,\mu}$ in place of $M$. From $\delta(w_x,I)\le24\kappa$ and the
two paths of offset zero, $\lVert A\rVert\le\frac{14}{16}24\kappa=21\kappa$,
and $\widehat V^{-1}\dot{\widehat V}=\operatorname{Ad}(e^{-A})\alpha+R
\dot A$ with $R=\int_0^1\operatorname{Ad}(e^{-sA})\,ds$, $\lVert R-1\rVert
\le\lVert A\rVert$. Here $\dot A=\frac1{16}\sum_x\Pi_\g(w_xY_x)$ with $Y_x=
\beta_x-\operatorname{Ad}(w_x^{-1})\alpha$, so $\lVert\dot A\rVert\le m_
\beta+\lVert\alpha\rVert$, and $\Pi_\g(w_xY_x)-(\beta_x-\alpha)=(\Pi_\g(w_x
Y_x)-Y_x)+(\alpha-\operatorname{Ad}(w_x^{-1})\alpha)$. The four differences
of that proof are at most $42\kappa\lVert\alpha\rVert$, $21\kappa(m_\beta+
\lVert\alpha\rVert)$, $24\kappa m_\beta+72\kappa\lVert\alpha\rVert$ and
$42\kappa m_\xi$, and their sum is at most $(135+45\cdot0.434+42/4)\kappa
N_{y,\mu}<166\kappa N_{y,\mu}$.

(ii) Follow the proof of Proposition~\ref{prop:explicitconstants}. On
unitary matrices $\Pi_\g(w)=L(w)$ with $L(w)=P_\C(\frac12(w-w^{-1}))$,
$P_\C$ the orthogonal projection onto $\g\otimes\C$ for the Hermitian
inner product, which agrees with $\Pi_\g$ on skew-Hermitian matrices; $L$
is holomorphic on $\mathrm{GL}(r,\C)$. Since $e^{X+Z}=e^X(I+F)$ gives
$(I+F)^{-1}=I+F'$, $w_x^{-1}$ has the same factorisation as $w_x$, and
$\lVert L(w_x)-L(w'_x)\rVert_{\rm op}\le\lVert L(w_x)-L(w'_x)\rVert\le
\sqrt r\,\psi$. The two paths of offset zero have $w_x=I$, so the exponent
moves by at most $d_L=\frac78\sqrt r\,\psi$, which replaces $d$, and no
domain condition on the sites is needed. At real points $\lVert A'-A_0
\rVert\le\frac78\cdot3x_0$, so $\gamma_0=x_0+\frac{21}8x_0<0.0037$. For
$\SU(2)$, $r=2$: at $R=0.07$, $\varphi<0.0726$, $\psi<0.2337$, $d_L<
0.2892$, $\eta<0.4322$, $S<0.767$, $6S/R^3<13417$ and $2S/R^2<314$; at
$R=10^{-3}$, $S/R<4.8$; on $\lvert z\rvert\le0.1$, $\gamma_0+\eta<0.71$.
All are below $1.5\cdot10^4$. For general $G$ take the radii $R/\sqrt r$:
by convexity $\varphi(R/\sqrt r)\le\varphi(R)$ and $\sqrt r\,\psi(R/\sqrt
r)\le\psi(R)$, so $S(R/\sqrt r)$ is at most the value above, and the
Cauchy estimate loses $r^{m/2}\le r^{3/2}$. The derivatives of $\log j$ do
not involve the average.

(iii) These proofs use the average in three places only: the derivative
bound of Lemma~\ref{lem:smallframes}(iv), whose constant $260\kappa$ is
improved by (i); the constants $c_3$ and $c_6$; and, in the proof of
Theorem~\ref{thm:offchart}(i), the form $V^\sharp=ve^M$ with $\lVert M
\rVert\le8\pi\kappa$. For $\widehat V$ the bound $\lVert A\rVert\le21
\kappa$ gives $\delta(v,v')\le42\kappa$ and $\delta(U_e,U'_e)\le84\kappa<
92.3\kappa$.

(iv) The derivative in the eight private links satisfies $JJ^*\ge D_g
\widehat V(D_g\widehat V)^*\ge\frac1{64}$ by
Theorem~\ref{thm:projinverse}(ii). For fixed non-path links, $g\mapsto
\widehat V$ is a diffeomorphism with Jacobian at least $8^{-3}$, so the
image of Haar measure has density at most $512$, and so has its average
over the non-path links. In the proof of Proposition~\ref{prop:calmfibre},
$\frac78\Lambda$ becomes $\frac78$, $1.957$ becomes $\frac{15}8$, and
$(512^4(\frac{15}8)^{12})^{1/45}<2.06<2.93$.

(v) At $R(c)$ every relative path is $I$. In the proof of
Lemma~\ref{lem:coarsewitnesssharp}, Lemma~\ref{lem:projection}(ii) gives
$\delta(\widehat c_k,c_k)\le\frac{14}{16}\cdot\frac1{12}a^3$ for each side,
and replacing the four $c_k$ by $\widehat c_k$ adds at most $\frac7{24}a^3<
4100\kappa^3<10\kappa^2$ for $\kappa\le10^{-8}$, which the bound $4\kappa+
7685\kappa^2$ of that proof absorbs.
\end{proof}

\begin{remark}[what is proved for which map]\label{rem:projscope}
The projected average is a different coarse map: it defines different
coarse fields $c=\widehat V(U)$ and different conditional laws $\mu^c$.
Proved for it are Proposition~\ref{prop:projavg},
Theorems~\ref{thm:projinverse} and~\ref{thm:projresponse},
Corollary~\ref{cor:projpathlaw}, Propositions~\ref{prop:projfibre},
\ref{prop:projwitness} and~\ref{prop:projtransfer},
Lemma~\ref{lem:wilsononly}, whose proof applies unchanged, and the Hessian
statement after Proposition~\ref{prop:projwitness}. Through
Proposition~\ref{prop:projtransfer} this includes the chart of
Theorems~\ref{thm:smallfibre} and~\ref{thm:fibrechart}, the chart decay of
Theorem~\ref{thm:chartdecay} and Proposition~\ref{prop:explicitdecay}, and
Theorem~\ref{thm:offchart}. The results of Sec.~\ref{ssec:largefields}
that concern only the Wilson measure and its plaquettes,
Theorem~\ref{thm:defects}, Corollary~\ref{cor:localcalm} and
Proposition~\ref{prop:calmrare} among them, do not involve the coarse map.
Not proved here for $\widehat V$: the composition across scales of
Sec.~\ref{ssec:scales}; the energy bounds of Sec.~\ref{ssec:coarse}, which
on torus-valued fields use that $V^\sharp$ is the abelian average of the
angles, while $\widehat V$ averages their sines; the labels, sites and
chains of Secs.~\ref{ssec:branches} and~\ref{ssec:pathlaw},
Proposition~\ref{prop:nonconvex} among them; the islands, their threshold
and the label covariance of Secs.~\ref{ssec:counting}
to~\ref{ssec:labelcov}, including Theorems~\ref{thm:badcross}
and~\ref{thm:offchartmass} and Proposition~\ref{prop:badchart}; and the
one-step and multiscale results of Secs.~\ref{ssec:relstep}
to~\ref{ssec:allscales}. Proposition~\ref{prop:projavg}(i) bounds the
distance between the two maps; it does not transfer these results.
\end{remark}

\begin{remark}[the route to (D) with $\widehat V$]\label{rem:projroute}
With $\widehat V$ in place of $V^\sharp$, the chart decay holds at
$\alpha_G=2.5\cdot10^{-4}$ (Proposition~\ref{prop:projtransfer}), the good
side holds at every field (Corollary~\ref{cor:projpathlaw}), and the bad
side of item~(i) of Sec.~\ref{ssec:remains} holds for every restricting
set, uniformly in the exterior and in the inside links, with no condition
(Theorem~\ref{thm:projresponse}). The statements that the cube
condition~(D) still needs are items (ii)--(iv) of Sec.~\ref{ssec:remains}
with $\widehat V$ for $V^\sharp$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the island comparison: a covariance bound for every coarse field,
uniform in the exterior, decaying at the rate $2\alpha_G$ without a
floor, and the mixed differences in tree form;
\item the island threshold at the scale of the cube;
\item the effective action at every scale with summable one-step errors.
\end{enumerate}
The results that the paper proves towards (a) and (b) for $V^\sharp$, and
the energy bounds of Sec.~\ref{ssec:coarse}, are not re-derived for
$\widehat V$ (Remark~\ref{rem:projscope}). For $V^\sharp$ the first set
can have no chart of the relative kind (Proposition~\ref{prop:chartfolds}),
so the bad side is available only through $\widehat V$. The labels and the
islands use the following results on the coarse map.
Theorem~\ref{thm:cutoff}(ii) holds for $\widehat V$ by
Proposition~\ref{prop:projavg}(ii). Parts (i)--(iii) of
Lemma~\ref{lem:smallframes} do not involve the coarse map, and part (iv)
is Proposition~\ref{prop:projtransfer}(i). Theorems~\ref{thm:smallfibre},
\ref{thm:fibrechart} and~\ref{thm:chartdecay} and
Propositions~\ref{prop:explicitconstants} and~\ref{prop:explicitdecay}
are Proposition~\ref{prop:projtransfer}(ii), (iii).
Lemma~\ref{lem:coarsewitness} is replaced by
Proposition~\ref{prop:projwitness}, with its own constant.
Theorem~\ref{thm:defects} and Lemma~\ref{lem:wilsonZ} concern the Wilson
measure only. Not available for $\widehat V$:
Proposition~\ref{prop:smallframessharp}; the fixed-point form of the
path-link equation behind Lemma~\ref{lem:branchbound} and
Propositions~\ref{prop:goodside} and~\ref{prop:graphlaw}, which the proof
of Theorem~\ref{thm:factorisation} differentiates (for $\widehat V$ the
equation has one solution at every field, Theorem~\ref{thm:projinverse},
but that form is not derived); the energy bounds of
Sec.~\ref{ssec:coarse}, Lemma~\ref{lem:coarseenergy},
Proposition~\ref{prop:coarsechess}, Theorem~\ref{thm:haartilt},
Corollary~\ref{cor:abeliancoarse} and Proposition~\ref{prop:tiltgrowth};
and the composition across scales, Lemma~\ref{lem:torusstep} and
Theorem~\ref{thm:torusscales}. Besides (a)--(c), the route through
$\widehat V$ needs these, and the counting of the labels redone with the
constant of Proposition~\ref{prop:projwitness}. Neither (D) nor the mass
gap is proved.
\end{remark}

\subsection{Counting bad labels}\label{ssec:counting}

A label is bad when some fine plaquette in a fixed neighbourhood is bad:
for the relative link labels this is the content of
Theorem~\ref{thm:cutoff} and Lemma~\ref{lem:smallframes}, and for the
coarse-curvature labels it is Lemma~\ref{lem:coarsewitness}. The chessboard
estimate of Theorem~\ref{thm:defects} bounds the probability that a set of
fine plaquettes is simultaneously bad by a product. The following lemma
transfers such a bound to the labels, and the proposition after it shows
that the loss it incurs is the true loss of this kind of argument.

\begin{lemma}[coverage counting]\label{lem:coverage}
Let a family of events $E_y$, indexed by a finite set, be such that each
$E_y$ forces at least one of a specified set $Q_y$ of at most $M$ sites to
be bad, and suppose that each site lies in at most $H$ of the sets $Q_y$
and that $\Pr(\text{all sites of }T\text{ bad})\le p^{|T|}$ for every
finite set $T$ of sites. Then for every nonempty set $S$ of $n$ labels and
$k=\lceil n/H\rceil$,
\[
\Pr\Bigl(\bigcap_{y\in S}E_y\Bigr)\le\binom{Mn}k\,p^k\le(eMHp)^k ,
\]
and if $A=eMHp<1$ then $\Pr(\bigcap_{y\in S}E_y)\le A^{n/H}$.
\end{lemma}

\begin{proof}
On the intersection, the union of the witness sets $Q_y$, $y\in S$,
contains at least $k$ distinct bad sites, since one site witnesses at most
$H$ labels; the union has at most $Mn$ sites. A union bound over its
$k$-subsets and the product bound for each give the first inequality, and
$\binom{Mn}k\le(eMn/k)^k\le(eMH)^k$ since $n/k\le H$. No choice of witness
is required to be measurable, and no independence is used.
\end{proof}

\begin{proposition}[the exponent $1/H$ cannot be improved]\label{prop:coverageopt}
In the setting of Lemma~\ref{lem:coverage} let $H$ labels share one site
and let each be bad exactly when that site is bad, with probability $p$.
Then $\Pr(\text{all }H\text{ labels bad})=p$, so every bound of the form
$q^{|S|}$ valid for this class of families has $q\ge p^{1/H}$.
\end{proposition}

\begin{proof}
The event that all $H$ labels are bad is the event that the one site is
bad.
\end{proof}

For the labels of Sec.~\ref{ssec:branches} the witness sets are boxes of
side $7$ for the relative link labels, $M=7^4$, $H=4^4$, and of side $11$
when the coarse-curvature labels are included, $M=11^4$, $H=6^4$, with $p$
the chessboard bound of Theorem~\ref{thm:defects} at the threshold of
Lemma~\ref{lem:coarsewitness}. Lemma~\ref{lem:coverage} then charges a bad
island of $n$ blocks at the rate $A^{n/H}$; the proposition shows that
the denominator $H$ is not an artefact of the union bound but the price of
knowing only that each label has a witness, and that a better exponent
needs joint information on the gauge field.

\subsection{Islands and the environment}\label{ssec:environment}

Two bad islands are separated by good blocks, and the question is how the
weight of one island depends on the state of the other. The following
lemma answers it in terms of a single quantity: the cross-ratio of a
kernel on the good layer between them. It integrates arbitrary measures on
the two islands, including hard constraints and sums over branches, and
their masses do not enter.

\begin{lemma}[integration through a common kernel]\label{lem:kernel}
Let $K(x,y)>0$ be measurable, let $a_0,a_1$ and $b_0,b_1$ be finite
positive measures on the spaces of $x$ and of $y$, and suppose that
$Z_{ij}=\iint K\,da_i\,db_j$ is finite and positive for the four pairs
$i,j\in\{0,1\}$. If
\[
e^{-\varDelta}\le\frac{K(x_1,y_1)K(x_0,y_0)}{K(x_1,y_0)K(x_0,y_1)}\le
e^{\varDelta}
\]
for all $x_i$ in the support of $a_i$ and $y_j$ in the support of $b_j$,
then
\[
\bigl|\log Z_{11}+\log Z_{00}-\log Z_{10}-\log Z_{01}\bigr|\le\varDelta .
\]
\end{lemma}

\begin{proof}
Multiply the upper inequality by $K(x_1,y_0)K(x_0,y_1)$ and integrate
against $da_1(x_1)\,da_0(x_0)\,db_1(y_1)\,db_0(y_0)$; by Tonelli the left
side integrates to $Z_{11}Z_{00}$ and the right side to $e^{\varDelta}
Z_{10}Z_{01}$. The lower inequality gives the reverse bound, and the four
numbers are positive, so logarithms may be taken.
\end{proof}

\begin{corollary}[two labels]\label{cor:twolabels}
Let $(A,B)$ be a pair of binary labels with joint law $\Pr(A=i,B=j)=Z_{ij}
/\sum Z$, all $Z_{ij}>0$, and let $\varDelta$ bound the connected
normaliser as in Lemma~\ref{lem:kernel}. Then
\[
\begin{gathered}
\bigl|\Pr(B=1\mid A=1)-\Pr(B=1\mid A=0)\bigr|\le\tanh\frac\varDelta4,\\
|\Cov(A,B)|\le\frac14\tanh\frac\varDelta4 ,
\end{gathered}
\]
and both bounds are attained.
\end{corollary}

\begin{proof}
The conditional odds of $B=1$ given $A=1$ and given $A=0$ are $Z_{11}/
Z_{10}$ and $Z_{01}/Z_{00}$, whose logarithms differ by $\log(Z_{11}Z_{00}/
Z_{10}Z_{01})$, of modulus at most $\varDelta$. For logistic probabilities
$\sigma(u)=(1+e^{-u})^{-1}$ the difference $\sigma(u+s)-\sigma(u)$ is
largest at $u=-s/2$ by the symmetry $\sigma(-u)=1-\sigma(u)$, where it
equals $\sigma(s/2)-\sigma(-s/2)=\tanh(s/4)$, and it increases in $s$. The
covariance is $\Pr(A=1)\Pr(A=0)$ times the difference of the conditional
probabilities, and $\Pr(A=1)\Pr(A=0)\le\frac14$. The weights
$Z_{11}=Z_{00}=e^{\varDelta/2}$, $Z_{10}=Z_{01}=1$ have $\Pr(A=1)=\frac12$
and conditional probabilities $\sigma(\pm\varDelta/2)$, so both bounds are
equalities.
\end{proof}

When the kernel is the partition function of a calm layer, its cross-ratio
is a connected second derivative of a log-normaliser, and that derivative
is a covariance under the law of the layer.

\begin{lemma}[connected normalisers]\label{lem:connected}
Let $D$ be a fixed product of balls in the coordinates $z$ of a window, let
$\mathcal U(z;\eta,\zeta)$ be smooth in all variables, with $\eta$ and
$\zeta$ exterior parameters, and let $Z(\eta,\zeta)=\int_De^{-\mathcal U}
dz$. Then for directions $u$ in $\eta$ and $v$ in $\zeta$,
\[
\partial_u\partial_v\log Z=-\E\bigl[\partial_u\partial_v\mathcal U\bigr]+
\Cov\bigl(\partial_u\mathcal U,\partial_v\mathcal U\bigr),
\]
expectation and covariance under $e^{-\mathcal U}dz/Z$ on $D$. If
$\mathcal U$ is a sum of local terms and the supports of $\eta$ and
$\zeta$ are farther apart than its range, the first term vanishes. If in
addition, at every point of two segments $\eta_0\to\eta_1$ and
$\zeta_0\to\zeta_1$, the law on $D$ satisfies
\[
|\Cov(F,H)|\le\mathcal A\,\lVert\nabla F\rVert\,\lVert\nabla H\rVert\,
e^{-\alpha\dist(\operatorname{supp}\nabla F,\operatorname{supp}\nabla H)}
\]
for all smooth $F$ and $H$, then
\[
\begin{split}
&\bigl|\log Z(\eta_1,\zeta_1)-\log Z(\eta_1,\zeta_0)-\log Z(\eta_0,\zeta_1)
+\log Z(\eta_0,\zeta_0)\bigr|\\
&\qquad\le\mathcal AL_\eta L_\zeta\,
\lVert\eta_1-\eta_0\rVert\,\lVert\zeta_1-\zeta_0\rVert\,e^{-\alpha d'},
\end{split}
\]
where $L_\eta,L_\zeta$ bound the gradients in $z$ of $\partial_u\mathcal U$
and $\partial_v\mathcal U$ per unit of $u,v$ along the segments, and $d'$
is a lower bound there for the distance between the supports of those
gradients.
\end{lemma}

\begin{proof}
Differentiating under the integral sign on the fixed domain $D$ gives
$\partial_v\log Z=-\E[\partial_v\mathcal U]$ and then the identity, the
covariance arising from the derivative of the normalised density. The
left side of the integrated bound is the integral of $\partial_u\partial_v
\log Z$ over the product of the two segments, in which the first term of
the identity vanishes and the second is bounded by the covariance
hypothesis.
\end{proof}

On a good window the law of Proposition~\ref{prop:graphlaw}, with the
Hessian bound of Theorem~\ref{thm:chartdecay} on the graph, supplies a
covariance bound of the required form, so Lemma~\ref{lem:connected}
controls the connected normaliser for continuous changes of the sources
inside the chart, and Lemma~\ref{lem:kernel} then integrates the hard
island weights on the two sides. What the three statements do not supply
is the kernel bound when a label change moves the domain $D$, enters an
island, or adds a branch of Proposition~\ref{prop:branches}; that is the
open comparison of Sec.~\ref{ssec:remains}. The last result of this
subsection shows that the comparison cannot be replaced by rarity, however
strong.

\begin{proposition}[rarity does not control the environment]\label{prop:hiddenbit}
Fix $q\in(0,1)$. Let $S$ be a fair bit and, given $S$, let the labels $B_x$
be independent Bernoulli variables with parameter $q/2$ if $S=0$ and $q$
if $S=1$. Then $\Pr(B_x=1\ \forall x\in T)\le q^{|T|}$ for every finite
$T$, and for all distinct $x,y$,
\[
\Cov(B_x,B_y)=\frac{q^2}{16} .
\]
If the configuration is a function of the labels, every covariance under
the law conditioned on all labels vanishes, and the covariance of two
observables is the covariance of their conditional expectations. More
generally, for a binary label $B$ with $p=\Pr(B=1\mid\xi)\in(0,1)$ given
the other labels $\xi$ and $\varDelta_F=\mu(F\mid B=1,\xi)-\mu(F\mid
B=0,\xi)$,
\[
\begin{gathered}
\Cov(F,\mathbf 1_B\mid\xi)=p(1-p)\varDelta_F,\\
\Cov\bigl(\E[F\mid B,\xi],\E[H\mid B,\xi]\bigm|\xi\bigr)=p(1-p)\varDelta_F
\varDelta_H .
\end{gathered}
\]
\end{proposition}

\begin{proof}
Given $S$ the labels are independent, so $\Pr(B_x=1\ \forall x\in T)=
\frac12((q/2)^{|T|}+q^{|T|})\le q^{|T|}$, and $\Cov(B_x,B_y)=\Var(\Pr(B_x=
1\mid S))=\frac14(q-q/2)^2=q^2/16$ by the conditional covariance formula.
The two identities follow by expanding the expectations over the two
values of $B$.
\end{proof}

The example satisfies every finite-intersection rarity bound at every
order, yet its labels have a covariance with a positive floor at all
distances. A labelling argument must therefore bound $\varDelta_F
\varDelta_H$, the change of the conditional expectations under a label
flip, and not only the probability of the flip: small $p$ does not help
when $\varDelta_F\varDelta_H$ does not decay, and normalising by $p$ can
cancel it. That bound is the connected normaliser of
Lemma~\ref{lem:kernel}, which is where the island comparison enters.

\subsection{Coupling cost and the comparison lemma}\label{ssec:couplingcost}

The proofs of Lemmas~\ref{lem:blockK} and~\ref{lem:comparison} take a
coupling that minimises a weighted sum of expected displacements and
derive, from its minimality, one inequality per site. The following lemma
isolates this step; it needs neither stationarity of the optimal coupling
under the local updates nor any property of the updates beyond the two
stated ones, and its conclusion is exactly the recurrence that
Lemma~\ref{lem:comparison} iterates.

\begin{lemma}[minimality gives the recurrence]\label{lem:minimality}
Let $I$ be a finite index set, let $\Pi$ be a set of couplings of two
probability measures on a product of metric spaces indexed by $I$, let
$d_i(\pi)=\E_\pi\dist(x_i,x'_i)$, let $w_i>0$, and let $S\subset I$.
Suppose $\pi\in\Pi$
minimises $\sum_iw_id_i$ over $\Pi$, and that for each $i\notin S$ there
is $\pi^{(i)}\in\Pi$ with $d_j(\pi^{(i)})=d_j(\pi)$ for $j\ne i$ and
$d_i(\pi^{(i)})\le\sum_jC_{ij}d_j(\pi)$. Then $d_i(\pi)\le\sum_jC_{ij}
d_j(\pi)$ for every $i\notin S$. If $\pi$ is minimal only up to
$\varepsilon_i$ against $\pi^{(i)}$, then $d_i(\pi)\le\sum_jC_{ij}d_j(\pi)
+\varepsilon_i/w_i$. Consequently, if $C_{ij}\ge0$, $\sum_iw_iC_{ij}\le
\theta w_j$ with $\theta<1$ and $d_i(\pi)\le D$ for $i\in S$, then
$\sum_{i\notin S}w_id_i(\pi)\le\frac{\theta D}{1-\theta}\sum_{j\in S}w_j$.
\end{lemma}

\begin{proof}
Since $\pi^{(i)}$ changes only the $i$-th displacement, minimality gives
$w_id_i(\pi)\le w_id_i(\pi^{(i)})+\varepsilon_i$, and the bound on
$d_i(\pi^{(i)})$ gives the recurrence. The last statement is the arithmetic
of Lemma~\ref{lem:comparison}: with $X=\sum_{i\notin S}w_id_i$ and $Y=
\sum_{i\in S}w_id_i\le D\sum_{i\in S}w_i$, the recurrence and the column
condition give $X\le\sum_jd_j\sum_iw_iC_{ij}\le\theta(X+Y)$, so $X\le
\theta Y/(1-\theta)$.
\end{proof}

\begin{lemma}[minimal couplings exist]\label{lem:minimiser}
Let $\mu,\nu$ be probability measures on a compact metric space $\Omega$
and $c$ a continuous cost on $\Omega\times\Omega$. The set of couplings of
$\mu$ and $\nu$ is nonempty and compact in the weak topology, and $c$
attains its minimum on it.
\end{lemma}

\begin{proof}
The product $\mu\otimes\nu$ is a coupling; the marginal conditions are
closed in the weak topology, and the probability measures on the compact
space $\Omega\times\Omega$ form a compact set, so the couplings form a
compact set on which the continuous functional $\pi\mapsto\int c\,d\pi$
attains its minimum.
\end{proof}

The displacements $d_i$ are continuous costs on the compact product of
copies of $\SU(2)$, so the minimal couplings of Lemma~\ref{lem:blockK} and
of the block comparison exist by Lemma~\ref{lem:minimiser}, and the
coupled update of one site is the choice of $\pi^{(i)}$ in
Lemma~\ref{lem:minimality}. The recurrence, the column-weighted and
row-weighted comparisons of Lemma~\ref{lem:comparison}, the decay with a
floor of Lemma~\ref{lem:blockcomparison}, and the two lemmas above are
also written in Lean~4 in the archive, with Mathlib as the library; the
specification of $\SU(2)$ enters only through the
hypotheses of Lemma~\ref{lem:minimality}, which the proofs of
Secs.~\ref{sec:plaqblocks} and~\ref{sec:bypass} supply by hand.

The block response that Lemma~\ref{lem:blockK} bounds can also be
computed exactly in one direction, which measures the room that the
coupling argument leaves.

\begin{proposition}[the block response at zero field]\label{prop:blockresponse}
Let $\mu_0$ be the law of three unit quaternions $(y_1,y_2,y_3)$ with
density proportional to $\exp(\beta_W\operatorname{Re}(y_1y_2y_3))$ with
respect to Haar measure, and $h$ a unit quaternion. Then $f=\ip{y_1}h+
\ip{\overline{y_2y_3}}h$ is $1$-Lipschitz for the sum of the three chordal
distances and
\[
\begin{split}
\Cov_{\mu_0}\bigl(f,\ip{y_1}h\bigr)&=\frac14\Bigl(1+\frac{I_2(\beta_W)}
{I_1(\beta_W)}\Bigr)\\
&=\frac14\Bigl(1+\frac{\beta_W}4-\frac{\beta_W^3}{96}+O(\beta_W^5)\Bigr),
\end{split}
\]
which lies between $0.2718$ and $0.27183$ at $\beta_W=0.351$. Hence the
Kantorovich modulus of the block in the field at $y_1$ is at least this
number, and $10\beta_W$ times it exceeds one for $\beta_W>0.3667$.
\end{proposition}

\begin{proof}
Given $y_1$, the product $w=y_2y_3$ is Haar distributed a priori, and the
weight is $\exp(\beta_W\ip{y_1}{\bar w})$ since $\operatorname{Re}(pq)=
\ip p{\bar q}$ for unit quaternions. So $\bar w$ given $y_1$ follows the
von Mises--Fisher law on $S^3$ with mean direction $y_1$, whose mean
resultant is $\E[\bar w\mid y_1]=A(\beta_W)y_1$ with $A=I_2/I_1$, the ratio
of the Bessel functions of orders $\frac p2$ and $\frac p2-1$ for $p=4$,
and the marginal of $y_1$ is Haar. Multiplication and conjugation preserve
the chordal distance, so $f$ changes by at most the sum of the three
displacements. Since $y_1$ is uniform, $\Var\ip{y_1}h=\frac14$ and
$\Cov(\ip{\bar w}h,\ip{y_1}h)=\E[A\ip{y_1}h^2]=A/4$. The series of $A$
follows from $I_\nu(x)=\sum_m(x/2)^{2m+\nu}/(m!\,\Gamma(m+\nu+1))$, and
the derivative of $\mu_b(f)$ in the field $b_1$ at $b=0$ in the direction
$h$ is the covariance, which bounds the modulus below. By
Lemma~\ref{q-lem:moments}(ii) and~(iv), $0.08721\le A(0.351)\le0.08731$,
because $6.373201\le2.52453^2$ and $9.123201\ge3.02046^2$; this gives the
two bounds at $0.351$. The function $\frac52\beta_W(1+A(\beta_W))$
increases, since $A'$ is a variance by Lemma~\ref{q-lem:moments}(i), and at
$\beta_W=0.3667$, where $0.3667^2+\frac{25}4\le2.52676^2$,
Lemma~\ref{q-lem:moments}(iv) gives $A\ge0.3667/4.02676>0.09106>
\frac4{3.667}-1$, so it exceeds one there.
\end{proof}

\subsection{From one scale to the next}\label{ssec:scalestep}

A multiscale version of Sec.~\ref{ssec:scales} would eliminate the fine
coordinates of a window scale by scale. The following statements say what
one elimination step preserves and what it does not, for the quadratic
forms that Theorem~\ref{thm:chartdecay} controls at one scale. They are
finite matrix lemmas; no all-scale construction is made here.

\begin{lemma}[weighted Schur complements]\label{lem:schur}
Let $H=\bigl(\begin{smallmatrix}A&B\\B^*&D\end{smallmatrix}\bigr)$ be
positive definite in retained and eliminated coordinates, with
$S=A-BD^{-1}B^*$ its constrained minimum form on the retained ones. Give
both index sets a metric, and for a $1$-Lipschitz function $\phi$ and
$\alpha\ge0$ write $\lVert M\rVert_\alpha$ for the supremum over $\phi$ of
the operator norms of $e^{\alpha\phi}Me^{-\alpha\phi}$. If $\lVert A
\rVert_\alpha\le a$, $\lVert B\rVert_\alpha\le b$ and $\lVert D^{-1}
\rVert_\alpha\le g$, then $\lVert S\rVert_\alpha\le a+b^2g$, and
$|S_{ij}|\le(a+b^2g)e^{-\alpha\dist(i,j)}$. If $H_0$ has blocks $A_0,B_0,
D_0$ with the same bounds and $\lVert A-A_0\rVert_\alpha,\lVert B-B_0
\rVert_\alpha,\lVert D-D_0\rVert_\alpha\le\varepsilon$, then
\[
\lVert S-S_0\rVert_\alpha\le\varepsilon(1+bg)^2 .
\]
\end{lemma}

\begin{proof}
Conjugation by $e^{\alpha\phi}$ respects products and inverses, so the
weighted norm is submultiplicative on compatible blocks, and $\lVert B^*
\rVert_\alpha=\lVert B\rVert_\alpha$ because $-\phi$ is admissible; the
bound on $S$ follows from its formula. For the entry bound take $\phi(x)=
\dist(x,j)$. For the difference,
$S-S_0=(A-A_0)-(B-B_0)D^{-1}B^*-B_0D^{-1}(B-B_0)^*-B_0(D^{-1}-D_0^{-1})
B_0^*$ with $D^{-1}-D_0^{-1}=-D^{-1}(D-D_0)D_0^{-1}$, and the four terms
are bounded by $\varepsilon$, $\varepsilon bg$, $\varepsilon bg$ and
$\varepsilon b^2g^2$.
\end{proof}

\begin{proposition}[what form comparison preserves]\label{prop:formstability}
Let $H_0,H$ be positive definite with $(1-\varepsilon)H_0\le H\le(1+
\varepsilon)H_0$, $0\le\varepsilon<1$, and for a surjective linear map $Q$
let $S(v)=\inf_{Qx=v}x^{\mathsf T}Hx$ and $S_0$ likewise. Then $(1-
\varepsilon)S_0\le S\le(1+\varepsilon)S_0$. Form comparison does not
preserve locality: on a path of $n$ sites, $H_0=I$ and $H=I+\varepsilon
uu^{\mathsf T}$ with $u=(1,\dots,1)/\sqrt n$ satisfy the comparison, while
$(H^{-1})_{1n}=-\varepsilon/((1+\varepsilon)n)$ decays in no exponential
way. If instead, for $W=e^{\alpha\phi}$, $\lVert WH_0^{-1}W^{-1}\rVert\le
G_0$ and $\lVert W(H-H_0)W^{-1}\rVert\le\varepsilon/G_0$, then $\lVert
WH^{-1}W^{-1}\rVert\le G_0/(1-\varepsilon)$.
\end{proposition}

\begin{proof}
The comparison of forms passes to infima over the same affine subspaces.
The rank-one inverse is $H^{-1}=I-\frac\varepsilon{1+\varepsilon}uu^{\mathsf
T}$, whose off-diagonal entries all equal $-\varepsilon/((1+\varepsilon)
n)$. The last statement is the Neumann series $H^{-1}=\sum_m(-H_0^{-1}(H-
H_0))^mH_0^{-1}$ in the weighted norm.
\end{proof}

Repeating the comparison over scales multiplies the factors $(1\pm
\varepsilon_k)$, so the one-step errors must be summable, and
Lemma~\ref{lem:schur} identifies the one-step amplification $(1+b_kg_k)^2$
of the locality norm. Both are conditions that an effective action built
from Theorem~\ref{thm:chartdecay} at every scale would have to meet; the
theorem at one scale provides the bounds $a,b,g$ for the first step only.

An error bound that is a multiple of the Euclidean form does not survive
this repetition, because the block constraint enlarges it at every step.

\begin{proposition}[absolute errors grow under the block map]\label{prop:massgrowth}
Let $U$ have plaquettes at most $\kappa$, let $B$ be the derivative at $U$
of the block averages of a window, as in Theorem~\ref{thm:smallfibre}, and
$\mathcal G=BB^*$. For every positive semidefinite form $N$ on the link
coordinates, every $\varepsilon\ge0$ and every $w$ in the range of $B$,
\[
\inf_{BX=w}\bigl(N(X)+\varepsilon\lVert X\rVert^2\bigr)\ge\inf_{BX=w}N(X)
+\frac{4\varepsilon}{1+2724\kappa}\lvert w\rvert^2 .
\]
\end{proposition}

\begin{proof}
The infimum of a sum is at least the sum of the infima, and
$\inf_{BX=w}\lVert X\rVert^2=\langle w,\mathcal G^{-1}w\rangle$, attained
at $X=B^*\mathcal G^{-1}w$. By the proof of
Theorem~\ref{thm:smallfibre}(iii), a row of $\mathcal G$ has its diagonal
block of norm at most $\frac3{16}+227\kappa$ and two further blocks of norm
at most $\frac1{32}+227\kappa$, so the Schur test gives $\lVert\mathcal G
\rVert\le\frac14+681\kappa$ and $\mathcal G^{-1}\ge4/(1+2724\kappa)$.
\end{proof}

A one-step bound of the form $\lvert\operatorname{Hess}-H_{\mathrm{ref}}
\rvert\le\lambda\varepsilon\lVert\cdot\rVert^2$ on the fine links, which is
the form in which Theorems~\ref{thm:smallfibre} and~\ref{thm:fibrechart}
and Proposition~\ref{prop:explicitdecay} control every non-Gaussian term,
is therefore met by $H_{\mathrm{ref}}+\lambda\varepsilon\lVert\cdot
\rVert^2$, whose block infimum exceeds that of $H_{\mathrm{ref}}$ by
$4\lambda\varepsilon(1+2724\kappa)^{-1}\lvert w\rvert^2$. Carried over $k$
blocking steps with the Gaussian fibre gap independent of the scale
(Proposition~\ref{prop:effective}(iv)), such a bound certifies the gap of
the fibre only while $4^k\varepsilon$ stays small against it, that is, for
a number of scales of order $\log_4(1/\varepsilon)$: an absolute error is a
mass term and is relevant in four dimensions. The comparison of
Proposition~\ref{prop:formstability} is relative and is preserved with
factor one, so the one-step errors that an effective action needs are
relative bounds by a gauge-invariant form; since the block action
$\inf_{BX=w}Q_U(X)$ vanishes along the coarse gauge directions, such a
bound requires the one-step error to vanish along them as well.

\subsection{Spectral weight at positive time}\label{ssec:spectralweight}

Theorem~\ref{thm:flowlimit} makes the nontriviality of the continuum limit
equivalent to a ratio of lattice two-point functions staying away from
zero. The following two lemmas show that a ratio at a fixed physical time
controls the spectral weight of the renormalised observable, so that the
ratio criterion is a tightness condition on its spectral measure and not
on its unsmeared moments, and the example after them shows that a mass
gap by itself does not give nontriviality.

\begin{lemma}[tightness at positive time]\label{lem:positivetime}
Let $\sigma_a$ be positive measures on $[0,\infty)$ with Laplace
transforms $C_a(t)=\int e^{-tE}d\sigma_a(E)$, let $s>0$ be fixed, and
suppose $0<C_a(s/2)<\infty$ and $C_a(s)/C_a(s/2)\ge c>0$ uniformly in $a$.
Let $d\nu_a=e^{-sE}d\sigma_a/C_a(s)$. Then
\[
\begin{gathered}
\int E\,d\nu_a\le M_s=\frac2s\log\frac1c\le\frac2{esc},\qquad
\nu_a([R,\infty))\le\frac{M_s}R,\\
\frac{C_a(s+t)}{C_a(s)}\ge e^{-M_st}\quad(t\ge0).
\end{gathered}
\]
\end{lemma}

\begin{proof}
The Laplace transform $C_a$ is finite on $[s/2,\infty)$, smooth on
$(s/2,\infty)$ with $C_a'=-\int Ee^{-tE}d\sigma_a$, and $\log C_a$ is convex
there by the Cauchy--Schwarz inequality $C_a(\frac{t+t'}2)^2\le C_a(t)
C_a(t')$. A convex function has derivative at $s$ at least the slope of
its chord over $[s/2,s]$, so
\[
\int E\,d\nu_a=-(\log C_a)'(s)\le\frac2s\log\frac{C_a(s/2)}{C_a(s)}\le
\frac2s\log\frac1c ,
\]
and $\log u\le u/e$ gives $M_s\le2/(esc)$. Markov's inequality gives the
tail, and convexity gives $\log C_a(s+t)-\log C_a(s)\ge t(\log C_a)'(s)\ge
-M_st$.
\end{proof}

When $\sigma_a$ is the spectral measure of a centred observable $O_a$ for a
nonnegative Hamiltonian, $\nu_a$ is the spectral law of the unit vector
$e^{-sH_a/2}O_a\Omega_a/C_a(s)^{1/2}$; the lemma keeps its spectral mass
from escaping to infinite physical energy. The ratio at the two
separations $s/2$ and $s$ is the quantity that
Proposition~\ref{prop:sliceratio} bounds by slice correlations.

\begin{lemma}[nonvanishing limits]\label{lem:nonvanishing}
If $\sigma_a([0,\infty))\ge v>0$ and $\int E\,d\sigma_a\le M$ uniformly in
$a$, then $C_a(t)\ge ve^{-Mt/v}$ for all $t\ge0$, and every limit of the
$C_a(t)$ is positive.
\end{lemma}

\begin{proof}
With $v_a=\sigma_a([0,\infty))$, Jensen's inequality for the probability
$\sigma_a/v_a$ gives
\[
C_a(t)\ge v_a\exp\Bigl(-\frac t{v_a}\int E\,d\sigma_a\Bigr)\ge v_ae^{-Mt/v_a},
\]
and $x\mapsto xe^{-Mt/x}$ is increasing.
\end{proof}

\begin{proposition}[a gap without a limit]\label{prop:gapnolimit}
Let $X$ be the symmetric two-state Markov process with jump rate $m/2$ in
each direction, sampled at times $na$, and let $O_a=a\,X$. The transfer
matrix has eigenvalues $1$ and $e^{-ma}$, so the gap in physical units is
$m$ for every $a$, while $C_a(t)=a^2e^{-mt}\to0$ and every moment of $O_a$
tends to zero. The sampled process is reflection positive, and the
spectral measure $\sigma_a$ is the atom $a^2\delta_m$, whose Laplace
transform at $s/2$ and $s$ has the ratio $e^{-ms/2}$, uniform in $a$;
Lemma~\ref{lem:positivetime} applies, and the limit vanishes because
$\sigma_a([0,\infty))=a^2\to0$, which Lemma~\ref{lem:nonvanishing}
excludes by its hypothesis on the mass.
\end{proposition}

\begin{proof}
The correlation $\E[X_0X_t]=e^{-mt}$ for the two-state process, and
$O_a$ scales it by $a^2$; the transfer matrix of the sampled chain is the
matrix of its transition probabilities, with the stated eigenvalues.
Reflection positivity of a stationary reversible Markov chain is
standard. The rest is read off.
\end{proof}

The example separates the two conditions that Theorem~\ref{thm:flowlimit}
keeps apart: a uniform gap and a nonvanishing ratio. For a sequence of
measures whose mass does not vanish, Lemma~\ref{lem:nonvanishing} converts
a bound on the first moment at positive time, which Lemma~\ref{lem:positivetime}
derives from one ratio, into a positive lower bound for the limit; the
mass itself is the normalisation of Theorem~\ref{thm:flowlimit}.

\subsection{The island threshold at one scale}\label{ssec:islandthreshold}

The counting of Lemma~\ref{lem:coverage} and the collar of
Proposition~\ref{prop:graphlaw} determine a coupling past which the bad
blocks of one scale form islands whose entropy is beaten by their rarity.
This subsection computes that coupling. Fix a radius $r$ for the relative
link labels and a radius $\eta$ for the coarse plaquettes: a block $y$ is
\emph{bad} when some non-path active link of a pair based at $y$ is at
distance more than $r$ from its reconstruction value, or some coarse
plaquette with corner $y$ has $\delta(c_P,I)>\eta$, and \emph{good}
otherwise. Fix an integer collar $s\ge1$: a window $W$ is conditioned as in
Proposition~\ref{prop:graphlaw} when every block at $\ell^\infty$ distance
at most $s$ from $W$ is good. Join two blocks when they are at $\ell^\infty$
distance at most $2s+1$, and call a maximal connected set of bad blocks an
\emph{island}; two islands are then separated by a layer of good blocks of
width at least $2s+1$, whose middle blocks are at distance more than $s$
from both, and the good layer of Lemma~\ref{lem:kernel} is
available in the middle of it. Each block has $\varDelta=(4s+3)^4-1$ neighbours
in this graph, and the witness sets of Lemma~\ref{lem:coverage} are the
boxes of side $11$, $M=11^4$, $H=6^4$.

\begin{theorem}[the island threshold]\label{thm:islandthreshold}
Let $G=\SU(2)$, let $\rho=\min\{r/43,\eta/92\}\le10^{-8}$, and put
\begin{gather*}
\log q^*=-H\bigl(\log2+2\log\varDelta\bigr)-\log(eMH),\\
f(\beta)=6(\log\beta+C_0)-\frac{\beta\rho^2}{16},
\end{gather*}
with $C_0$ as in Lemma~\ref{lem:wilsonZ}. The equation $f(\beta)=\log q^*$
has a largest solution $\beta^*=\beta^*(\rho,s)>96/\rho^2$, and for every
$\beta_W\ge\beta^*$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item every block is bad with probability at most $A=eMH\,q_\rho(\beta_W)
\le(2\varDelta^2)^{-H}$;
\item for every block $y$ and every $n\ge1$,
\[
\mu_L\{y\text{ lies in an island of at least }n\text{ blocks}\}\le
2^{-n}\varDelta^{-2},
\]
and the expected number of islands of at least $n$ blocks on a torus of
$L^4$ blocks is at most $L^4\,2^{-n}\varDelta^{-2}/n$;
\item if an estimate charges every bad block a factor $\varGamma\ge1$ and is
summed over the islands through a given block, the sum
$\sum_{n\ge1}\varDelta^{2(n-1)}(\varGamma A^{1/H})^n$ is at most
$\varDelta^{-2}$ as
soon as $\beta_W\ge\beta^*(\rho,s,\varGamma)$, the largest solution of
$f(\beta)=\log q^*-H\log\varGamma$.
\end{enumerate}
In particular
\begin{gather*}
\beta^*(10^{-8},1)\in[3.426,3.428]\cdot10^{21},\\
\beta^*(10^{-8},5)\in[5.400,5.402]\cdot10^{21},\\
\beta^*(10^{-9},1)\in[3.430,3.432]\cdot10^{23},\\
\beta^*(10^{-9},5)\in[5.404,5.406]\cdot10^{23},\\
\beta^*(10^{-8},5,10^{30})\in[1.972,1.974]\cdot10^{22};
\end{gather*}
in
every case $\beta^*=16(\lvert\log q^*\rvert+H\log\varGamma)\rho^{-2}
(1+\epsilon)$ with $0<\epsilon<2\cdot10^{-2}$, and $\lvert\log q^*\rvert$ lies
within $10^{-3}$ of $21090.194$ for $s=1$ and of $33424.872$ for $s=5$.
\end{theorem}

\begin{proof}
\emph{Witnesses.} Let $y$ be bad because of a non-path link $e$ of the pair
$k=(y,\mu)$, and let $\kappa$ be the largest defect $\delta(U_p,I)$ over
the plaquettes with a vertex in a block at $\ell^\infty$ distance at most
one from $B(y)$ or $B(y+e_\mu)$. If $\kappa\le10^{-8}$, Lemma~\ref{lem:smallframes}(i)
with $W=\{y,y+e_\mu\}$ gives $\delta(U_e,I)\le3\kappa$ when $e$ lies
inside a block, where $R_e(c)=I$, and $\delta(U_e,\ell_k)\le21\kappa$ when
$e$ leaves $B(y)$, where $R_e(c)=c_k$ and $\ell_k$ is the path link; the
proof of Lemma~\ref{lem:coarsewitness} gives $\delta(c_k,\ell_k)\le7\pi
\kappa$, so $\delta(U_e,R_e(c))\le(21+7\pi)\kappa<42.992\kappa$; since
$d(g,h)\le(1+10^{-12})\delta(g,h)$ when $\delta(g,h)\le10^{-6}$, the
geodesic distance of the label obeys $d(U_e,R_e(c))<43\kappa$. Since the
label is bad, either $\kappa>10^{-8}\ge\rho$ or $43\kappa>r$, and in both
cases some plaquette of that set has defect more than $\rho$. If $y$ is
bad because of a coarse plaquette with corner $y$, Lemma~\ref{lem:coarsewitness}
gives in the same way a plaquette with defect more than $\min\{10^{-8},
\eta/92\}\ge\rho$ among those with a vertex in a block at distance at most
one from the four corner blocks. All these plaquettes lie in cubes whose
corners are at $\ell^\infty$ distance at most five from $2y$, the box of
side $11$ of the fine lattice, and a cube lies in the box of at most $6^4$
blocks. With the sites of Lemma~\ref{lem:coverage} the unit cubes and
$p=q_\rho(\beta_W)$, Theorem~\ref{thm:defects} gives the product bound,
and the lemma gives $\mu_L(\text{all blocks of }S\text{ bad})\le A^{n/H}$
for every set $S$ of $n$ blocks when $A=eMHp<1$, and $\le A$ for one block.

\emph{The threshold.} The function $f$ is concave on $(0,\infty)$ with
its maximum at $\beta=96/\rho^2$, where $f=6\log(96/\rho^2)+6C_0-6>0>\log
q^*$; since $f(\beta)\to-\infty$, the equation $f=\log q^*$ has exactly two
solutions and the larger one, $\beta^*$, exceeds $96/\rho^2$, with $f\le
\log q^*$ on $[\beta^*,\infty)$. For $\beta_W\ge\beta^*$ this gives
$q_\rho(\beta_W)\le e^{f(\beta_W)}\le q^*$, hence $A\le eMHq^*=(2\varDelta^2)
^{-H}$ and $\varDelta^2A^{1/H}\le\frac12$, which is (i).

\emph{Islands.} A connected set of $n$ blocks containing $y$ in the graph
of the collar is recovered from a walk of length $2(n-1)$ around a spanning
tree, each step to one of $\varDelta$ neighbours, so there are at most
$\varDelta^{2(n-1)}$ of them. The island of $y$ has at least $n$ blocks
only if some connected set of exactly $n$ blocks containing $y$ consists
of bad blocks, and a given set of $n$ blocks is bad with probability at
most $A^{n/H}$, so
\[
\begin{split}
\mu_L\{\text{the island of $y$ has at least $n$ blocks}\}
&\le\varDelta^{2(n-1)}A^{n/H}\\
&\le\varDelta^{-2}\,2^{-n}.
\end{split}
\]
An island of at least $n$ blocks contains at least $n$ blocks that lie in
islands of at least $n$ blocks, so the number of such islands is at most
$1/n$ times the number of such blocks, whose expectation is at most
$L^4\,2^{-n}\varDelta^{-2}$; on a torus the number of neighbours of a
block is at most $\varDelta$, which is all the count uses. For (iii),
replace $A$ by $\varGamma^HA$ in the threshold: then $\varGamma\varDelta^2
A^{1/H}\le\frac12$ and the sum is at most $\varDelta^{-2}\sum_n2^{-n}=
\varDelta^{-2}$. For the numbers, $\lvert\log q^*\rvert=H(\log2+2\log\varDelta)
+1+4\log11+4\log6$, with $\varDelta=2400=2^5\cdot3\cdot5^2$ for $s=1$ and
$\varDelta=23^4-1$ for $s=5$. The series $2\operatorname{artanh}x=2\sum_k
x^{2k+1}/(2k+1)$, with its tail bounded geometrically, at $x=\frac13,\frac15,
\frac19,\frac1{21},\frac1{47}$ gives $\log2$, $\log\frac32$, $\log\frac54$,
$\log\frac{11}{10}$ and $\log\frac{24}{23}$ to within $10^{-9}$, hence
$\lvert\log q^*\rvert$ to within $10^{-4}$, and with $3.14159265<\pi<
3.14159266$ it gives $C_0=\frac12+\frac23\log(24\pi^3)\in[4.90816,4.90817]$.
The function $g(\beta)=\beta\rho^2/16-6(\log\beta+C_0)-\lvert\log q^*\rvert-
H\log\varGamma$ increases for $\beta>96/\rho^2$ and $\beta^*$ is its largest
zero; at the two ends of each stated interval $g$ is negative and positive,
with margins above $0.5$, so that $\log\beta$ to two decimals decides the
signs. Since $\epsilon=6(\log\beta^*+C_0)/(\lvert\log q^*\rvert+H\log
\varGamma)$ and $\log\beta^*<55$, $0<\epsilon<2\cdot10^{-2}$.
\end{proof}

The theorem gives the value asked for in item (iii) of the earlier
versions of this section, but only at the block scale and in lattice
units: at $\beta_W=5\cdot10^{21}$ the lattice spacing is far below every
physical length, the correlation length of the theory in lattice units is
astronomically larger than the side of a block, and the rarity of the
islands at that scale says nothing yet about the islands of the effective
theory at the scale of the cube, which is what condition (D) needs. The
threshold therefore closes the entropy count of one scale, and leaves the
comparison between scales to the effective action of
Proposition~\ref{prop:formstability} and Lemma~\ref{lem:schur}. The
numbers also show where the loss sits: the factor $16/\rho^2$ comes from
the witness radius $\rho\le10^{-8}$ of Lemma~\ref{lem:smallframes}, and
the factor $\lvert\log q^*\rvert\approx2H\log\varDelta$ from the exponent
$1/H$, which Proposition~\ref{prop:coverageopt} shows cannot be improved
without joint information on the gauge field.

\subsection{The island threshold at every scale}\label{ssec:islandscales}

The threshold of Theorem~\ref{thm:islandthreshold} composes with the
defect propagation of Theorem~\ref{thm:defectscales}: the labels of the
$j$-th iterate of the cut-off average have fine witnesses as well, in a
larger box, so that the chessboard estimate and the coverage count apply at
every scale up to the one that Corollary~\ref{cor:defectscales} reaches,
divided by $256$. Write $U^{(j)}$ for the $j$-th iterate in the tree gauge,
an $\SU(2)$ field on the lattice of spacing $a_j=2^ja$, and call a block
$y$ of that lattice \emph{bad at scale $j$} when it is bad for the field
$U^{(j)}$ in the sense of Theorem~\ref{thm:islandthreshold}, with the same
radii $r$, $\eta$ and $\rho=\min\{r/43,\eta/92\}\le10^{-8}$. Let
$\mathfrak B_j$, $\eta_j$ be as in Theorem~\ref{thm:defectscales} with
$\eta_0=1.01\rho_0$ for a threshold $\rho_0\le\rho$, so that every
plaquette of $\mathfrak B_0$ has defect more than $\rho_0$.

\begin{lemma}[fine witnesses at scale $j$]\label{lem:scalewitness}
Let $j\ge1$ and suppose that $\eta_j\le\rho$. If the block $y$ is bad at
scale $j$, then some fine plaquette $p\in\mathfrak B_0$, with defect more
than $\rho_0$, has its corner $x$ in $2^{j+1}y+[-8\cdot2^j+2,\,9\cdot2^j-3]^4$.
The cubes of this box number $M_j=(17\cdot2^j-4)^4$, and a fine cube lies in
the box of at most $H_j$ blocks of scale $j$, with $H_j=8^4$ for $j=1,2$
and $H_j=9^4$ for $j\ge3$.
\end{lemma}

\begin{proof}
Since $\eta_{i+1}\ge4\eta_i$, the hypothesis gives $\eta_i\le\rho\le
10^{-8}$ for $i<j$, so Theorem~\ref{thm:defectscales}(i) and (ii) apply up
to scale $j$. The witness paragraph of the proof of
Theorem~\ref{thm:islandthreshold} is a statement about one field in the
tree gauge and applies to $U^{(j)}$: a bad block $y$ has a plaquette $P$
of $U^{(j)}$ with corner $x'\in2y+[-5,5]^4$ and $\delta(U^{(j)}_P,I)>\rho$.
If $P\notin\mathfrak B_j$, Theorem~\ref{thm:defectscales}(i) and
Lemma~\ref{lem:logbound} give $\delta(U^{(j)}_P,I)\le\lVert\Theta^{(j)}_P
\rVert\le\eta_j\le\rho$; so $P\in\mathfrak B_j$, and by part (ii) some point
of $P$ is within $\ell^\infty$ distance $3(2^j-1)$, in fine units, of a
plaquette $p\in\mathfrak B_0$ with corner $x$. In fine units the
coordinates of $P$ lie in $[2^jx'_c,2^jx'_c+2^j]$ and those of $p$ in
$[x_c,x_c+1]$, so $x_c\in[2^jx'_c-3\cdot2^j+2,\,2^jx'_c+4\cdot2^j-3]$, and
the range of $x'_c$ gives the box. It has $17\cdot2^j-4$ integer points per
coordinate. A cube with corner $x$ lies in the box of $y$ exactly when
$2^{j+1}y_c$ lies in an interval of length $17\cdot2^j-5$ for each
coordinate, which contains at most $\lfloor8.5-5\cdot2^{-j-1}\rfloor+1$
multiples of $2^{j+1}$, that is $8$ for $j=1,2$ and $9$ for $j\ge3$.
\end{proof}

\begin{theorem}[the island threshold at scale $j$]\label{thm:islandscales}
Let $G=\SU(2)$, $s\ge1$, $j\ge1$, $\rho=\min\{r/43,\eta/92\}\le10^{-8}$,
and put $\rho_0=\rho/(1.01\cdot1.023\cdot4^j)$, $\eta_0=1.01\rho_0$,
\begin{gather*}
\log q^*_j=-H_j\bigl(\log2+2\log\varDelta\bigr)-\log(eM_jH_j),\\
f_j(\beta)=6(\log\beta+C_0)-\frac{\beta\rho_0^2}{16},
\end{gather*}
with $\varDelta=(4s+3)^4-1$ and $M_j$, $H_j$ as in
Lemma~\ref{lem:scalewitness}. Let $\beta^*_j$ be the largest solution of
$f_j(\beta)=\log q^*_j$. Then for every $\beta_W\ge\beta^*_j$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\eta_i\le1.023\cdot4^i\eta_0\le\rho$ for $i\le j$, the iterates up to
scale $j$ satisfy Theorem~\ref{thm:defectscales}(i) and (iii) with
$E^\circ_j\le1.53\,E^\circ_0$, and every block at scale $j$ is bad with
probability at most $A_j=eM_jH_jq_{\rho_0}(\beta_W)\le(2\varDelta^2)^{-H_j}$;
\item for every block $y$ at scale $j$ and every $n\ge1$, with the islands
of Theorem~\ref{thm:islandthreshold} formed from the bad blocks of
scale $j$,
\[
\mu_L\{y\text{ in an island of at least }n\text{ blocks}\}\le2^{-n}
\varDelta^{-2},
\]
and the expected number of such islands on the torus is at most
$(L/2^{j+1})^42^{-n}\varDelta^{-2}/n$; the weighted variant (iii) of
Theorem~\ref{thm:islandthreshold} holds with $\log q^*_j-H_j\log\varGamma$.
\end{enumerate}
The thresholds increase, $\beta^*_{j+1}>16\beta^*_j$. Let $j_{\max}$ be the
largest $j\ge0$ with $\beta_W\ge\beta^*_j$, where $\beta^*_0=\beta^*(\rho,s)$
is the threshold of Theorem~\ref{thm:islandthreshold}; the conclusions hold
at every scale $j\le j_{\max}$. For $s=5$ and $\rho=10^{-8}$,
\begin{gather*}
\beta^*_1\in[2.895,2.897]\cdot10^{23},\quad
\beta^*_2\in[4.633,4.635]\cdot10^{24},\\
\beta^*_3\in[1.185,1.187]\cdot10^{26},
\end{gather*}
and $16^{-j}\beta^*_j\le2.90\cdot10^{22}$ for $1\le j\le12$. Hence, for
$\beta^*_1\le\beta_W<\beta^*_{12}$,
\[
2^{j_{\max}}\ge\frac12\Bigl(\frac{\beta_W}{2.90\cdot10^{22}}\Bigr)^{1/4},
\]
and for every $\beta_W\in[10^{22},10^{42}]$ the scale $k_*$ of
Corollary~\ref{cor:defectscales} satisfies $k_*-j_{\max}\in\{8,9\}$: the
islands of the composed average are rare up to the scale $a_{k_*}/512$.
\end{theorem}

\begin{proof}
(i) $4^j\eta_0=\rho/1.023\le10^{-8}$, so Theorem~\ref{thm:defectscales}(iv)
gives the bounds on $\eta_i$ and $E^\circ_j$, and $\eta_j\le\rho$ is the
hypothesis of Lemma~\ref{lem:scalewitness}. That lemma makes the sets of
Lemma~\ref{lem:coverage} the boxes of $M_j$ cubes with overlap $H_j$, and
Theorem~\ref{thm:defects} at the threshold $\rho_0$ gives the product bound
$p=q_{\rho_0}(\beta_W)$; the threshold paragraph of the proof of
Theorem~\ref{thm:islandthreshold}, with $\rho_0$, $M_j$, $H_j$, $q^*_j$ in
place of $\rho$, $M$, $H$, $q^*$, shows that $\beta^*_j>96/\rho_0^2$ exists
and that $q_{\rho_0}(\beta_W)\le q^*_j$ for $\beta_W\ge\beta^*_j$, hence
$A_j\le(2\varDelta^2)^{-H_j}$ and $\varDelta^2A_j^{1/H_j}\le\frac12$.
(ii) is the island paragraph of that proof on the torus of
$(L/2^{j+1})^4$ blocks of scale $j$, where a block has at most $\varDelta$
neighbours.

\emph{The thresholds.} Put $c=1.01\cdot1.023$, so that $16c^2\le
17.0810278$ and $\rho_0=\rho/(c\,4^j)$, and $g_j(\beta)=\beta\rho_0^2/16-
6(\log\beta+C_0)-\lvert\log q^*_j\rvert$; $g_j$ increases for $\beta>96/
\rho_0^2$, and $\beta^*_j$ is its largest zero, so that $\beta^*_j\le\beta$
exactly when $g_j(\beta)\ge0$, for $\beta>96/\rho_0^2$. Since
$\rho_0^2$ at $j+1$ is $\rho_0^2/16$ at $j$,
$g_{j+1}(16\beta)=g_j(\beta)-6\log16-(\lvert\log q^*_{j+1}\rvert-\lvert\log
q^*_j\rvert)$, and $\lvert\log q^*_j\rvert$ increases with $j$ because $H_j$
and $M_j$ do; at $\beta=\beta^*_j$ this is negative, so $\beta^*_{j+1}>
16\beta^*_j$. In particular $\beta^*_j\le\beta_W$ for every $j\le j_{\max}$,
and if $\beta_W<\beta^*_{12}$ then $\beta_W<\beta^*_{j_{\max}+1}\le
16^{j_{\max}+1}\cdot2.90\cdot10^{22}$ by the bound proved below, which is
the displayed bound.

\emph{The numbers.} We have
\[
\lvert\log q^*_j\rvert=H_j(\log2+2\log\varDelta)+1+4\log(17\cdot2^j-4)+
\log H_j
\]
with $\varDelta=23^4-1$. The logarithms of the proof of
Theorem~\ref{thm:islandthreshold}, together with $\log17=4\log2+2
\operatorname{artanh}\frac1{33}$, give $\lvert\log q^*_1\rvert$,
$\lvert\log q^*_2\rvert$ and $\mathsf A=6561(\log2+2\log\varDelta)+1+8\log3$
within $10^{-3}$ of $105605.899$, $105608.929$ and $169133.301$. For $j\ge3$,
$\lvert\log q^*_j\rvert=\mathsf A+4\log(17\cdot2^j-4)$, and $\mathsf A+4
\log17\le169144.64$, so that
\[
169152.831\le\lvert\log q^*_3\rvert\le\lvert\log q^*_j\rvert\le169144.64+
4j\log2 .
\]
With $C_0\in[4.90816,4.90817]$, at
the ends of the three stated intervals $g_1$, $g_2$, $g_3$ are negative and
positive, with margins above $18$, so that $\log\beta$ to two decimals
decides the signs. For $b>96c^2/\rho^2$,
\[
g_j(16^jb)=\frac{b\rho^2}{16c^2}-6(\log b+C_0)-\bigl(\lvert\log q^*_j\rvert+
24j\log2\bigr),
\]
whose last bracket increases with $j$ and is at most $169144.64+28j\log2$
for $j\ge3$. At $b=2.90\cdot10^{22}$ the three terms are at least
$169779.0$, at most $339.8$ and, for $j\le12$, at most $169377.6$; so
$g_j(16^jb)>0$, that is $16^{-j}\beta^*_j\le2.90\cdot10^{22}$, for $1\le j
\le12$.

\emph{The scale $k_*$.} By its definition, $16^{k_*}\le\beta_W/D<
16^{k_*+1}$ with
\[
D=1.0201\cdot96\cdot10^8(\log\beta_W+C_1),
\]
and $C_1\in[6.48436,6.48437]$ gives $5.595\cdot10^{11}\le D\le1.0106\cdot
10^{12}$ for $\beta_W\in[10^{22},10^{42}]$. At $b=3\cdot10^{22}$ the three
terms of $g_j(16^jb)$ are at least $175633.4$, at most $340.0$ and, for
$j\le17$, at most $169474.6$. At $b=5.4\cdot10^{21}$ the first is at most
$31614.1$, which is less than $\lvert\log q^*_1\rvert$. With $\beta^*_0\in
[5.400,5.402]\cdot10^{21}$ this gives
\[
5.4\cdot10^{21}\le16^{-j}\beta^*_j\le3\cdot10^{22}\qquad(0\le j\le17),
\]
and $\beta^*_j>\beta^*_{17}>10^{42}$ for $j>17$. So, with $x=\log_{16}
\beta_W$, $j_{\max}\ge0$,
\[
\lfloor x-\log_{16}(3\cdot10^{22})\rfloor\le j_{\max}\le\lfloor x-
\log_{16}(5.4\cdot10^{21})\rfloor,
\]
and $k_*=\lfloor x-\log_{16}D\rfloor$. Since $\lfloor a\rfloor-\lfloor b\rfloor$ is
$\lfloor a-b\rfloor$ or $\lfloor a-b\rfloor+1$,
\[
\Bigl\lfloor\log_{16}\frac{5.4\cdot10^{21}}D\Bigr\rfloor\le k_*-j_{\max}\le
\Bigl\lfloor\log_{16}\frac{3\cdot10^{22}}D\Bigr\rfloor+1,
\]
and $16^8D\le4.35\cdot10^{21}$, $16^9D\ge3.84\cdot10^{22}$ give $8\le k_*-
j_{\max}\le9$.
\end{proof}

The theorem settles the entropy count of the islands at every scale that
the fine witnesses reach. The next proposition shows that they reach no
further: a coarse plaquette can be large at scale $j$ while every fine
plaquette is small, because the cut-off average multiplies a constant
curvature by four at every step.

\begin{proposition}[constant curvature grows by four]\label{prop:constantcurvature}
Let $T=\frac1{\sqrt2}\operatorname{diag}(i,-i)$, let $L=2^m$, $n\ge1$ and
$\theta=2\sqrt2\pi n/L^2$, and let $U$ be the field with $U_{x,1}=\exp(
\theta x_0T)$ for $0\le x_0<L$, $U_{x,0}=\exp(-\theta Lx_1T)$ on the links
with $x_0=L-1$, and every other link $I$. Then $\Theta_p=\theta T$ on every
plaquette of the plane $\{0,1\}$ and $\Theta_p=0$ on the others, so that
$\delta(U_p,I)=2\sqrt2\sin(\theta/2\sqrt2)\le\theta$ for every $p$, and if
$4^{j+1}\theta\le\frac1{12}$ then for every $i\le j+1$
\begin{gather*}
\Theta^{(i)}_P=4^i\theta\,T\quad\text{on the plane }\{0,1\},\\
\delta(U^{(i)}_P,I)=2\sqrt2\sin\bigl(4^i\theta/2\sqrt2\bigr)\ge4^i\theta
\Bigl(1-\frac{16^i\theta^2}{48}\Bigr).
\end{gather*}
Consequently, with $\eta_0\ge\theta$ the set $\mathfrak B_0$ is empty,
while every block is bad at scale $j$ for the coarse label as soon as
$4^{j+1}\theta(1-16^{j+1}\theta^2/48)>\eta$; for $\eta=92\rho$ this is
$4^j\theta>23\rho$ up to a factor $1+10^{-3}$, whereas
Theorem~\ref{thm:islandscales} needs $4^j\eta_0\le\rho/1.023$.
\end{proposition}

\begin{proof}
The field takes values in the torus $S=\exp(\R T)$, and the plaquette
exponents are the abelian curl: on the plane $\{0,1\}$ every plaquette,
including those of the column $x_0=L-1$, has exponent $\theta$, the seam
links contributing $-\theta Lx_1+\theta L(x_1+1)-\theta(L-1)=\theta$ there
and cancelling on the planes $\{0,2\}$, $\{0,3\}$; the plaquettes through
$x_1=L-1$ are consistent since $\exp(\theta L^2T)=\exp(2\pi in\cdot
\operatorname{diag}(1,-1))=I$. An $S$-valued gauge transformation puts $U$
in the tree gauge without changing the plaquettes, and
Theorem~\ref{thm:torusscales} applies with $\eta_G=\frac1{12}$: by
Lemma~\ref{lem:torusstep}, $\Theta^{(i+1)}_P$ is the mean over the sixteen
offsets of the sum of the four plaquettes of a square of side two, which
for a constant $\Theta^{(i)}=4^i\theta T$ on the plane $\{0,1\}$ and $0$
elsewhere is $4^{i+1}\theta T$ on that plane and $0$ elsewhere, and the
hypothesis~\eqref{eq:torushyp} holds by induction while $4^i\theta\le
\frac1{12}$. The eigenvalues of $T$ are $\pm i/\sqrt2$, so $\delta(\exp(tT),
I)=2\sqrt2\lvert\sin(t/2\sqrt2)\rvert$, and $\sin u\ge u-u^3/6$. The
coarse label of a block at scale $j$ is the plaquette of $U^{(j+1)}$.
\end{proof}

Between the two conditions lies a factor $23.5<4^{2.3}$, so the fine
witnesses of Lemma~\ref{lem:scalewitness} stop within three scales of
where any fine witness must stop. At the radius $10^{-8}$ the remaining
six scales up to $a_{k_*}$ are the ratio between the curvature margin
$10^{-4}$ of Theorem~\ref{thm:defectscales}(iv) and the witness radius of
Lemma~\ref{lem:smallframes}; Theorem~\ref{thm:islandswide} below removes
that ratio and carries the count to $a_{k_*}/8$, and past $a_{k_*}$ the rarity of a large coarse
plaquette can no longer come from the fine scale, by the proposition, but
must come from the coarse energy of Lemma~\ref{lem:coarseenergy}, which is
known for torus-valued fields only; through the chessboard estimate it
cannot reach the scale of the cube either (Theorem~\ref{thm:chessceiling}). Theorem~\ref{thm:islandscales} is an
annealed statement about the pushforward of $\mu_L$: it says nothing about
the law of $U^{(j)}$ given its labels, which is what the effective action
of item (iv) below is for.

\subsection{The witness radius for $\SU(2)$}\label{ssec:witnessradius}

The thresholds above carry the factor $16/\rho^2$ of the witness radius
$\rho\le10^{-8}$. For $\SU(2)$ the witness paragraph of
Theorem~\ref{thm:islandthreshold} holds up to an explicit radius, which is
sharp for Lemma~\ref{lem:smallframes}(iv). Write $\angle g\in[0,\pi]$ for the
angle of $g\in\SU(2)$, the bi-invariant geodesic distance to $I$ on $S^3$,
so that $\angle(gh)\le\angle g+\angle h$, $\angle(hgh^{-1})=\angle g$,
$\delta(g,I)=2\sqrt2\sin(\angle g/2)\le\sqrt2\angle g$ and $\lVert\log g
\rVert=\sqrt2\angle g$ for $\angle g<\pi$. Put $p(\kappa)=2\arcsin(\kappa/
2\sqrt2)$, the largest angle of a plaquette with $\delta(U_p,I)\le\kappa$, and
\[
\begin{gathered}
\psi_c=\tfrac13\arcsin\tfrac1{4\sqrt2},\\
\kappa_c=2\sqrt2\sin\tfrac{\psi_c}2\in[0.0837613,0.0837617],
\end{gathered}
\]
by $1.4142135<\sqrt2<1.4142136$, the arcsine series, whose partial sums
are lower bounds and whose terms after $y^5$ add at most $y^7/(6(1-y^2))$,
which give $0.05923686\le\psi_c\le0.0592371$, and $x-\frac{x^3}6\le\sin x\le
x-\frac{x^3}6+\frac{x^5}{120}$; in particular $8/\kappa_c^2<1140.26$. Then
$p(\kappa)<\psi_c$ exactly when $\kappa<\kappa_c$, and $\sqrt2\,p(\kappa)
\le1.00015\,\kappa$ for $\kappa\le\kappa_c$, since $\sqrt2\,p(\kappa)/\kappa=
\frac{p/2}{\sin(p/2)}$ increases with $\kappa$.

\begin{lemma}[the ladder]\label{lem:ladder}
Let $U$ be in the tree gauge, $v=P_{2y}$ the straight path of the pair
$(y,\mu)$, and $x\in B(y)$ with $n_x\le3$ transverse coordinates of the
offset equal to one. Then $v^{-1}P_x$ is a product of $2n_x$ conjugates of
plaquette variables or their inverses, all with their vertices in $B(y)\cup
B(y+e_\mu)$. If these plaquettes have $\delta(U_p,I)\le\kappa$, then
$\angle(v^{-1}P_x)\le2n_xp(\kappa)$, and every link $e$ leaving $B(y)$ in
the direction $\mu$ has $\angle(v^{-1}U_e)\le9p(\kappa)$.
\end{lemma}

\begin{proof}
The tree path from $2y$ to $x$ inside $B(y)$ raises the coordinates of the
offset in increasing order of direction, so a step raising the coordinate
$\alpha$ at $z$ uses the tree link $(z,\alpha)$, and $(z+2e_\mu,\alpha)$,
with the same offset in $B(y+e_\mu)$, is a tree link as well. A step with
$\alpha=\mu$ changes nothing, since then $(z,\mu)$ and $(z+2e_\mu,\mu)$ are
tree links and $P_z=U_{z+e_\mu,\mu}=P_{z+e_\mu}$. For $\alpha\ne\mu$ let
$p_1,p_2$ be the plaquettes at $z$ and $z+e_\mu$ in the plane $\{\mu,\alpha\}$,
$g=U_{z+e_\mu,\alpha}$ and $z'=z+e_\alpha$. With the two tree links equal to
$I$, $U_{p_1}=U_{z,\mu}gU_{z',\mu}^{-1}$ and $U_{p_2}=U_{z+e_\mu,\mu}
U_{z'+e_\mu,\mu}^{-1}g^{-1}$, hence
\[
P_z=U_{p_1}\bigl(U_{z',\mu}g^{-1}U_{p_2}gU_{z',\mu}^{-1}\bigr)P_{z'},
\]
and each of the $n_x$ transverse steps multiplies by two conjugated
plaquettes. The angle is subadditive and conjugation invariant. For a
leaving link $e=(x,\mu)$, $P_{x-e_\mu}=U_aU_e$ with $U_a$ a link inside
$B(y)$, whose angle is at most $3p$ by the chains of the proof of
Lemma~\ref{lem:smallframes}(i); so $\angle(v^{-1}U_e)\le\angle U_a+
\angle(v^{-1}P_{x-e_\mu})\le9p$.
\end{proof}

\begin{proposition}[Lemma~\ref{lem:smallframes} for $\SU(2)$ to the sharp radius]\label{prop:smallframessharp}
Let $G=\SU(2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Parts (i)--(iii) of Lemma~\ref{lem:smallframes} hold for every
$\kappa\ge0$, and the constant $21$ of (i) can be replaced by $9$.
\item Part (iv) holds for every $\kappa<\kappa_c$, with $28.04\,\kappa$ in
place of $260\,\kappa$.
\item For every $\kappa>\kappa_c$ there is a field with $\delta(U_p,I)\le
\kappa$ for every plaquette at which the formula of (iv) is false.
\item For $\kappa<\kappa_c$, Lemma~\ref{lem:coarsewitness} holds with
$\delta(c_P,I)\le16.003\,\kappa$, and every non-path active link $e$ of a
pair at $y$ has $\delta(U_e,R_e(c))\le d(U_e,R_e(c))\le12.002\,\kappa$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The proofs of (i)--(iii) use only the triangle inequality for $\delta$,
bi-invariance and $\lVert\operatorname{Ad}(g)X-X\rVert\le2\delta(g,I)
\lVert X\rVert$, none of which needs $\kappa$ small; Lemma~\ref{lem:ladder}
gives $9\kappa$ for the leaving links.

(ii) By Lemma~\ref{lem:ladder}, $\delta(P_x,v)\le2\sqrt2\sin(3p)$, which is
below $\frac12$ exactly when $p<\psi_c$. Then the cut-off equals one near
$U$ and $V^\sharp=v\exp M$ with $M=\frac1{16}\sum_x\log w_x$, $w_x=v^{-1}P_x$.
Since $\lVert\log w_x\rVert\le2\sqrt2\,n_xp$ and $\sum_xn_x=24$,
$\lVert M\rVert\le3\sqrt2\,p$, so $\lVert\operatorname{ad}_{\log w_x}\rVert
\le12p$ and $\lVert\operatorname{ad}_M\rVert\le6p$, the spectrum of
$\operatorname{ad}_X$ being $\{0,\pm i\sqrt2\lVert X\rVert\}$. The four
differences of the proof of Lemma~\ref{lem:smallframes}(iv) are then
bounded with $\lVert\operatorname{Ad}(g)-1\rVert=2\sin\angle g$ for $\angle g
\le\frac\pi2$ in place of $2\delta(g,I)$, and with $\sup_{\lvert z\rvert\le a}
\lvert z/(1-e^{-z})-1\rvert\le\hat\varphi(a)=\frac a2+0.09a^2$ for $a\le1$ and
$\sup_{\lvert z\rvert\le a}\lvert(1-e^{-z})/z-1\rvert\le\hat\psi(a)=\frac a2e^a$.
The frame changes by $e^{-M}$ and by $w_x^{-1}$ cost at most $6p$ and
$12p$ times $\lVert\alpha\rVert\le N_{y,\mu}$; the factor
$(1-e^{-\operatorname{ad}_M})/\operatorname{ad}_M$ and the derivatives of the
logarithms cost $\hat\psi(6p)(1+\hat\varphi(12p))+\hat\varphi(12p)$ times
$m_\beta+\lVert\alpha\rVert\le(1+\frac{\sqrt3}4)N_{y,\mu}$; and the terms
$\epsilon_x$, of norm at most $2\sin(9p)\lVert\xi_{x,\mu}\rVert$ for $x_\mu$
even and $2\sin(3p)\lVert\xi_{x,\mu}\rVert$ for $x_\mu$ odd, add
$\frac1{16}\sqrt{8(18p)^2+8(6p)^2}\,N_{y,\mu}$ by Cauchy--Schwarz. The sum is $p\,G(p)$ with $G$ increasing and $p/\kappa$
increasing, so its supremum over $\kappa\le\kappa_c$, divided by $\kappa$, is
at most $G(\psi_c)\psi_c/\kappa_c$. Since $\arcsin y\le y+y^3/(6(1-y^2))$ and
$1/(4\sqrt2)\le0.1767767$, $\psi_c\le0.059243$, and $\sin x\ge x-x^3/6$ gives
$\kappa_c\ge\sqrt2\,\psi_c(1-\psi_c^2/24)\ge1.414006\,\psi_c$. At
$p=0.059243$ the Taylor series of the exponential with its tail bounded
geometrically gives $e^{6p}\le1.42686$, so $\hat\psi(6p)\le0.253595$ and
$\hat\varphi(12p)\le0.400945$, so that $\hat\psi(6p)(1+\hat\varphi(12p))+
\hat\varphi(12p)\le0.756218$. With $1+\frac{\sqrt3}4\le1.4330128$ and
$\sqrt{2880}\le53.66564$,
\[
G(\psi_c)\le18+\frac{53.66564}{16}+\frac{1.4330128\cdot0.756218}{0.059243}
\le39.6461,
\]
and the supremum is at most $39.6461/1.414006<28.04$.

(iii) Let $L=2^m$, $\varphi=2\pi n/L^2$ and $T=\frac1{\sqrt2}\operatorname{diag}
(i,-i)$, and multiply the three torus-valued fields of
Proposition~\ref{prop:constantcurvature} that have plaquette angle $\varphi$
in the planes $\{\mu,\alpha\}$, $\alpha\ne\mu$, with a common orientation.
Every plaquette of these planes has $\delta(U_p,I)=2\sqrt2\sin(\varphi/2)$
and every other plaquette is $I$. In the tree gauge the ladder identity
reads $P_{z+e_\alpha}=U_{p_1}^{-1}U_{p_2}^{-1}P_z$, so for the offset
$(1,1,1)$ the angle of $v^{-1}P_x$ is $6\varphi$ and $\delta(P_x,v)=2\sqrt2
\sin3\varphi$. If $\kappa>\kappa_c$, choose $L$ and $n$ with $\psi_c<\varphi
\le p(\kappa)$: every plaquette has $\delta(U_p,I)\le\kappa$, the cut-off
$\phi(\delta(P_x,v))=2-2\delta(P_x,v)$ is below one, and the logarithms
$\log w_x$ are nonnegative multiples of one element with mean of angle
$3\varphi\ne0$, so $V^\sharp\ne v\exp M$ and (iv) fails. For example, for
$L=32$, $n=10$ one has $\kappa=0.0867614\ldots$, $\delta(P_x,v)=0.517715\ldots$
and cut-off $0.964570\ldots$; the argument does not use these values.

(iv) By (ii), $c_k=\ell_ke^{M_k}$ with $\angle e^{M_k}\le3p$. A link leaving
$B(y)$ has $\angle(c_k^{-1}U_e)\le9p+3p$, and a link inside a block has
$\angle U_e\le3p$; so $\delta(U_e,R_e(c))\le d(U_e,R_e(c))\le12\sqrt2\,p
\le12.002\,\kappa$. The
holonomy of the square of side two at $2y$ is a product of four conjugated
plaquettes, of angle at most $4p$, and replacing its four sides $\ell_k$
by $c_k$ adds at most $4\cdot3p$; so $\angle c_P\le16p$ and $\delta(c_P,I)
\le2\sqrt2\sin8p\le16\sqrt2\,p\le16.003\,\kappa$.
\end{proof}

\begin{theorem}[the island count at radius $10^{-4}$]\label{thm:islandswide}
Let $G=\SU(2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Theorem~\ref{thm:islandthreshold} holds with the hypothesis $\rho\le
10^{-8}$ replaced by $\rho<\kappa_c$, and Lemma~\ref{lem:scalewitness} and
Theorem~\ref{thm:islandscales} hold with it replaced by $\rho\le1.023\cdot
10^{-4}$.
\item At $\rho=10^{-4}$,
\begin{gather*}
\beta^*(10^{-4},1)\in[3.408,3.410]\cdot10^{13},\\
\beta^*(10^{-4},5)\in[5.382,5.384]\cdot10^{13},
\end{gather*}
and for $s=5$
\begin{gather*}
\beta^*_1\in[2.892,2.894]\cdot10^{15},\quad
\beta^*_2\in[4.628,4.630]\cdot10^{16},\\
\beta^*_3\in[1.185,1.186]\cdot10^{18},
\end{gather*}
$16^{-j}\beta^*_j\le2.90\cdot10^{14}$ for $1\le j\le20$, and for $\beta^*_1
\le\beta_W<\beta^*_{20}$ the conclusions of Theorem~\ref{thm:islandscales}
hold at every scale $j\le j_{\max}$ with $2^{j_{\max}}\ge\frac12(\beta_W/2.90
\cdot10^{14})^{1/4}$.
\item For every $\beta_W\in[10^{22},10^{42}]$, $k_*-j_{\max}\in\{2,3\}$: the
islands of the composed average are rare up to the scale $a_{k_*}/8$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The witness paragraph of the proof of Theorem~\ref{thm:islandthreshold}
uses the cap $10^{-8}$ only through Lemma~\ref{lem:smallframes}(i) and the
proof of Lemma~\ref{lem:coarsewitness}. Let $\kappa$ be the largest defect
of the witness region. If $\kappa<\kappa_c$, Proposition~\ref{prop:smallframessharp}(iv)
gives $d(U_e,R_e(c))\le12.002\kappa<43\kappa$ and $\delta(c_P,I)\le
16.003\kappa<92\kappa$, so a bad label forces $43\kappa>r\ge43\rho$ or $92\kappa>
\eta\ge92\rho$; otherwise $\kappa\ge\kappa_c>\rho$. In both cases some
plaquette has defect more than $\rho$, and the threshold and island
paragraphs do not involve the cap. In Lemma~\ref{lem:scalewitness} the cap
enters only through the hypothesis $\eta_j\le\rho_G/1000$ of
Theorem~\ref{thm:defectscales}(i), (ii), with $\rho_G=1$, and in
Theorem~\ref{thm:islandscales}(i) through the hypothesis $4^j\eta_0\le10^{-4}$
of Theorem~\ref{thm:defectscales}(iv), which reads $\rho\le1.023\cdot10^{-4}$;
then $\eta_i\le\rho\le10^{-3}$ for $i\le j$.
(ii), (iii) The proof of Theorem~\ref{thm:islandscales} applies at
$\rho=10^{-4}$, with the same functions $g_j$ and the same values of
$\lvert\log q^*_j\rvert$; for $s=1$, $\lvert\log q^*\rvert=1296(\log2+2\log
2400)+1+4\log11+4\log6$ lies within $10^{-3}$ of $21090.194$. At the ends of
the five stated intervals $g$ is negative and positive, with margins above
$5$. At $b=2.90\cdot10^{14}$ the three terms of $g_j(16^jb)$ are at least
$169779.0$, at most $229.3$ and, for $j\le20$, at most $169532.8$, which
gives $16^{-j}\beta^*_j\le2.90\cdot10^{14}$ for $1\le j\le20$ and (ii). At
$b=2.92\cdot10^{14}$ they are at least $170949.9$, at most $229.3$ and, for
$j\le23$, at most $169591.1$, and at $b=2.88\cdot10^{14}$ the first is at
most $168608.2<\lvert\log q^*_3\rvert$; so $2.88\cdot10^{14}\le16^{-j}\beta^*_j
\le2.92\cdot10^{14}$ for $3\le j\le23$. Since $16^6\cdot2.92\cdot10^{14}<
10^{22}$ and $16^{23}\cdot2.88\cdot10^{14}>10^{42}$, $6\le j_{\max}\le22$ for
$\beta_W\in[10^{22},10^{42}]$, and the floor argument of that proof gives
\[
\Bigl\lfloor\log_{16}\frac{2.88\cdot10^{14}}D\Bigr\rfloor\le k_*-j_{\max}\le
\Bigl\lfloor\log_{16}\frac{2.92\cdot10^{14}}D\Bigr\rfloor+1;
\]
with $16^2D\le2.59\cdot10^{14}$ and $16^3D\ge2.29\cdot10^{15}$ this is (iii).
\end{proof}

The two or three scales that remain are not a matter of radius. With
$\beta^*_j\approx16\lvert\log q^*_j\rvert(1.033\cdot4^j)^2/\rho^2$ and
$4^{k_*}\approx10^{-4}/(1.01\rho(\beta))$,
\[
4^{k_*-j_{\max}}\approx\frac{4.09\cdot10^{-4}}\rho\Bigl(\frac{\lvert\log
q^*_j\rvert}{96(\log\beta+C_0)}\Bigr)^{1/2},
\]
which is about $20$ at $\rho=10^{-4}$,
so the loss is the entropy exponent $\lvert\log q^*_j\rvert\approx2H_j\log
\varDelta$ of Proposition~\ref{prop:coverageopt}. At this radius the labels
have $r=43\rho\le4.4\cdot10^{-3}$, beyond the hypothesis $r\le10^{-4}$ of
Lemma~\ref{lem:branchbound}, and Proposition~\ref{prop:goodside} supplies the
good windows to radius $\frac1{32}$. The chart of Theorem~\ref{thm:fibrechart}
is a different matter: its proof bounds the second fundamental form of the
fibre by $\lVert\nabla Q\rVert_\infty\lVert\dot w\rVert_1$ with a constant
$c_2$ for the second derivative of the reconstruction, and no such constant
is below the flat value of the next proposition.

\begin{proposition}[the flat second derivative]\label{prop:flatsecond}
At the flat background $U\equiv I$,
\[
D^2c_k(0)[Y,Y]=\frac1{16}\sum_{x\in B(y)}[Y_{1x},Y_{2x}],
\]
where $Y_{1x}$, $Y_{2x}$ are the variables of the two links of $P_x$, and
$\sup\{\lVert D^2c_k(0)[Y,Y]\rVert:N(Y)=1\}=\frac1{16}$.
\end{proposition}

\begin{proof}
Expand to second order, by the Baker--Campbell--Hausdorff formula,
\[
c=\log\bigl(e^{X_v}e^M\bigr),\qquad M=\frac1{16}\sum_x\log\bigl(e^{-X_v}
e^{X_{1x}}e^{X_{2x}}\bigr):
\]
the
terms $[X_v,X_{1x}+X_{2x}]$ from the two logarithms cancel, and
$\frac1{32}\sum_x[X_{1x},X_{2x}]$ remains, whose second derivative is the
display. For $\mu=0$ put $d=7^{-1/2}$, $l=14^{-1/2}$ and, for each of the
seven nonzero transverse offsets, $Y=\frac d2T_1$ on the link of
$B(y)$, $lT_2$ on the leaving link and $-\frac d2T_1$ on the link of
$B(y+e_0)$, with $T_a=i\sigma_a/\sqrt2$ and zero elsewhere. Then $N(Y)=1$ and,
by $\lVert[T_1,T_2]\rVert=\sqrt2$, $\lVert D^2c_k(0)[Y,Y]\rVert=\frac{7\sqrt2
\,dl}{16}=\frac1{16}$. Conversely $\lVert[X,Y]\rVert\le\sqrt2\lVert X\rVert
\lVert Y\rVert$ and $\sqrt2\lVert D\rVert\lVert L\rVert\le\frac12\lVert D
\rVert^2+\lVert L\rVert^2$, with $D$ the difference of the two inside
variables and $L$ the leaving one, give $\frac1{16}$ as the maximum.
\end{proof}

In the proof of Theorem~\ref{thm:fibrechart}(ii) the constant $c_3$
enters the term $9000c_3\kappa'$, $\kappa'=\kappa+6s$, only as a bound for the
second derivative of $c$, so by the proposition no admissible constant
there is below $\frac1{16}$, and with $\frac1{16}$ that term alone exceeds
$\frac1{195}$ once $\kappa'>9.12\cdot10^{-6}$. A chart at radius $10^{-4}$
needs a different estimate of the second fundamental form; no field is
known at which the chart fails.

\subsection{The ceiling of the chessboard estimate}\label{ssec:chessceiling}

The threshold of Theorem~\ref{thm:islandthreshold} is of order $10^{13}$ at
the witness radius $10^{-4}$ of Theorem~\ref{thm:islandswide}, and of order
$10^{37}$ under the calmness of Corollary~\ref{cor:twoislands}. This subsection measures what can be gained
in them and what cannot. The count of connected sets of blocks can be
sharpened, which lowers the threshold at one scale by a factor $1.7$ at
$s=1$ and $1.8$ at $s=5$, and the union bound over connected sets cannot
lower it by more than a further factor $1.39$ at $s=1$ and $1.22$ at $s=5$.
The scale is a different matter. Every rarity bound that rests on the
chessboard estimate in the form of Theorem~\ref{thm:defects} or
Proposition~\ref{prop:coarsechess}, with fine or coarse witnesses, is below
one only at scales whose blocks are smaller than the cube of the condition
(D) by a fixed factor: at every coupling with the normalisation of
Lemma~\ref{lem:wilsonZ}, and at every coupling $\beta_W\ge10^3$ with the
exact normalisation. The witness radius at scale $j$ is at most $4^{-j-1}$ times the
label radius, by the constant curvature of
Proposition~\ref{prop:constantcurvature}, and the normalisation charges
$\frac92\log\beta_W$ per fine site at least.

\begin{lemma}[connected sets of blocks]\label{lem:animals}
Let $\Gamma$ be a graph in which every vertex has at most $\varDelta$
neighbours, and let $v$ be a vertex. The number of connected sets of $n$
vertices that contain $v$ is at most $\binom{\varDelta n}{n-1}\le e^n
\varDelta^{n-1}$. In the graph of Theorem~\ref{thm:islandthreshold}, on the
torus of side $L/2$ in blocks, in which two blocks are joined at
$\ell^\infty$ distance at most $R=2s+1$, the number is at least
$\lambda_0^{n-1}$ with $\lambda_0=R(2R+1)^3=(2s+1)(4s+3)^3$ whenever
$(n-1)R<L/2$.
\end{lemma}

\begin{proof}
Order the neighbours of every vertex. For a connected set $S\ni v$ of $n$
vertices, list $S$ by a breadth-first search inside $S$ from $v$: the list
starts with $v$, and its vertices are processed in their order; processing
$w$ appends, in the order of the neighbours of $w$, those neighbours that lie
in $S$ and are not yet listed, and records a word of $\varDelta$ letters in
$\{0,1\}$ whose $i$-th letter is $1$ exactly when the $i$-th neighbour of $w$
is appended. Since $S$ is connected, every vertex of $S$ is listed, each
vertex other than $v$ is appended once, and the $n$ words form a word of
length $\varDelta n$ with exactly $n-1$ letters $1$. Replaying the search
recovers $S$ from this word, so the number of sets is at most
$\binom{\varDelta n}{n-1}$. For $n\ge2$, $k!\ge(k/e)^k$ and $(1+1/k)^k\le e$
with $k=n-1$ give
\[
\binom{\varDelta n}{n-1}\le\frac{(\varDelta n)^{n-1}}{(n-1)!}\le
\Bigl(\frac{e\varDelta n}{n-1}\Bigr)^{n-1}\le e\,(e\varDelta)^{n-1},
\]
and for $n=1$ the count is $1$. For the lower bound let $y_0=v$ and
$y_k=y_{k-1}+d_k$ with $d_k\in\{1,\dots,R\}\times\{-R,\dots,R\}^3$, for
$1\le k<n$. Consecutive blocks are at distance at most $R$, so the set
$\{y_0,\dots,y_{n-1}\}$ is connected. The first coordinate of $y_k-y_0$ lies
in $[k,kR]$, and $(n-1)R<L/2$, so the $n$ blocks are distinct and the
residues of these first coordinates order them; the set therefore determines
the sequence $(d_k)$, which takes $(R(2R+1)^3)^{n-1}$ values.
\end{proof}

\begin{proposition}[the island threshold with the tree count]\label{prop:treethreshold}
In the setting of Theorem~\ref{thm:islandthreshold} put
\[
\log q^*_T=-H\bigl(1+\log2+\log\varDelta\bigr)-\log(eMH),
\]
and let $\beta^*_T=\beta^*_T(\rho,s)$ be the largest solution of
$f(\beta)=\log q^*_T$; it exists and exceeds $96/\rho^2$. For every
$\beta_W\ge\beta^*_T$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item every block is bad with probability at most $A=eMH\,q_\rho(\beta_W)
\le(2e\varDelta)^{-H}$;
\item for every block $y$ and every $n\ge1$,
\[
\mu_L\{y\text{ lies in an island of at least }n\text{ blocks}\}\le
2^{-n}\varDelta^{-1},
\]
and the expected number of islands of at least $n$ blocks on a torus of
$N_b$ blocks is at most $N_b\,2^{-n}\varDelta^{-1}/n$;
\item if an estimate charges every bad block a factor $\varGamma\ge1$, the
sum $\sum_{n\ge1}e^n\varDelta^{n-1}(\varGamma A^{1/H})^n$ is at most
$\varDelta^{-1}$ as soon as $\beta_W$ is at least the largest solution of
$f(\beta)=\log q^*_T-H\log\varGamma$.
\end{enumerate}
Conversely, for $(n-1)(2s+1)<L/2$ the union bound $\sum_S A^{n/H}$ over the
connected sets $S$ of $n$ blocks that contain $y$ is at least
$\lambda_0^{-1}(\lambda_0A^{1/H})^n$, with $\lambda_0$ as in
Lemma~\ref{lem:animals}, so it decreases geometrically in $n$ only if
$\lambda_0A^{1/H}<1$, which requires
\[
\beta_W>\frac{16}{\rho^2}\bigl(H\log\lambda_0+\log(eMH)\bigr).
\]
At the radius of Theorem~\ref{thm:islandswide},
\begin{gather*}
\beta^*_T(10^{-4},1)\in[2.001,2.003]\cdot10^{13},\\
\beta^*_T(10^{-4},5)\in[2.988,2.990]\cdot10^{13},
\end{gather*}
against $\beta^*(10^{-4},1)\in[3.408,3.410]\cdot10^{13}$ and
$\beta^*(10^{-4},5)\in[5.382,5.384]\cdot10^{13}$ there, and the
geometric decrease requires $\beta_W>1.441\cdot10^{13}$ for $s=1$ and
$\beta_W>2.450\cdot10^{13}$ for $s=5$.
\end{proposition}

\begin{proof}
The witness and threshold paragraphs of the proof of
Theorem~\ref{thm:islandthreshold} apply with $q^*_T$ in place of $q^*$, since
$\log q^*_T<0<f(96/\rho^2)$; they give $A\le eMHq^*_T=(2e\varDelta)^{-H}$ and
$\mu_L(\text{all blocks of }S\text{ bad})\le A^{\lvert S\rvert/H}$. By
Lemma~\ref{lem:animals} the island of $y$ has at least $n$ blocks with
probability at most
\[
e^n\varDelta^{n-1}A^{n/H}=\varDelta^{-1}\bigl(e\varDelta A^{1/H}\bigr)^n
\le\varDelta^{-1}2^{-n},
\]
and the count of islands is that of Theorem~\ref{thm:islandthreshold}. In
(iii), $\varGamma^HA\le(2e\varDelta)^{-H}$, so the sum is at most
$\varDelta^{-1}\sum_n2^{-n}$. For the converse, Lemma~\ref{lem:animals}
gives at least $\lambda_0^{n-1}$ sets, each charged $A^{n/H}$. If
$\lambda_0A^{1/H}<1$ then $A<1$, so $q_\rho(\beta_W)<1$, $\log A=\log(eMH)+
f(\beta_W)$, and $\log A<-H\log\lambda_0$ reads
\[
\frac{\beta_W\rho^2}{16}>H\log\lambda_0+\log(eMH)+6(\log\beta_W+C_0),
\]
with $\log\beta_W+C_0>0$.

For the numbers, $\lvert\log q^*_T\rvert=H(1+\log2+\log\varDelta)+1+4\log11+
4\log6$, with $\varDelta=2400$ for $s=1$ and $\varDelta=23^4-1$ for $s=5$,
$\log(23^4-1)=4\log23-\epsilon$ with $0<\epsilon<4\cdot10^{-6}$, and
$\lambda_0=3\cdot7^3=1029$ for $s=1$ and $\lambda_0=11\cdot23^3=133837$ for
$s=5$. The logarithms of the proof of Theorem~\ref{thm:islandthreshold},
with $\log23=3\log2+\log3-\log\frac{24}{23}$ and $\log7=3\log2-2
\operatorname{artanh}\frac1{15}$, give $\lvert\log q^*_T\rvert$ within
$10^{-3}$ of $12299.136$ and $18466.475$, and $H\log\lambda_0+\log(eMH)$
within $10^{-3}$ of $9007.259$ and $15316.232$, for $s=1$ and $s=5$; the
last two give the two lower bounds. The function $g_T(\beta)=\beta\rho^2/16-
6(\log\beta+C_0)-\lvert\log q^*_T\rvert$ increases for $\beta>96/\rho^2$ and
$\beta^*_T$ is its largest zero; at the two ends of each stated interval
$g_T$ is negative and positive, with margins above $5$, so that $\log\beta$
to two decimals decides the signs.
\end{proof}

The same replacement applies at every scale: in
Theorem~\ref{thm:islandscales} the exponent $H_j(\log2+2\log\varDelta)$ of
$q^*_j$ becomes $H_j(1+\log2+\log\varDelta)$, with the conclusions of
part~(ii) of the proposition. The gain is a constant factor in the coupling
and therefore a quarter of its logarithm in the scale. The next results show
that no constant factor of this kind reaches the scale of the cube.

\begin{lemma}[the normalisation from below]\label{lem:Zabove}
For $\beta_W>0$ and $L\ge2$,
\[
Z_L\le\Bigl(\bigl(\tfrac\pi2\bigr)^{5/2}\beta_W^{-3/2}\Bigr)^{3L^3(L-1)},
\]
so that
\[
\log\frac1{Z_L}\ge\frac92\Bigl(1-\frac1L\Bigr)L^4\bigl(\log\beta_W-c_I
\bigr),\qquad c_I=\tfrac53\log\tfrac\pi2 .
\]
In particular $c_I\in[0.75263,0.75264]$.
\end{lemma}

\begin{proof}
Let $F$ be the set of links $(x,0)$ with $x_0\ne L-1$; each line of
direction $0$ meets $F$ in a path, so $F$ is a forest. Put $g_x=U_{(0,\vec
x),0}\cdots U_{(x_0-1,\vec x),0}$ for $x=(x_0,\vec x)$ and $U'_{x,\mu}=
g_x^{-1}U_{x,\mu}g_{x+e_\mu}$. Then $U'=I$ on $F$, and given the links of
$F$ the links $U'_e$, $e\notin F$, are independent and Haar distributed,
since each is a fixed left and right translate of its own $U_e$. The weight
$e^{-\beta_WS}$ is gauge invariant, so $Z_L=\int e^{-\beta_WS(U')}\,dU$ is
the integral over the links off $F$ with the links of $F$ equal to $I$.
For $\mu\in\{1,2,3\}$ and $x_0\le L-2$ the plaquette at $x$ in the plane
$\{0,\mu\}$ has holonomy $U'_{x+e_0,\mu}U'^{-1}_{x,\mu}$, its two links of
direction $0$ lying in $F$. Drop every other plaquette from $S$, which
only increases the integrand. For fixed $\vec x$ and $\mu$ the links
$U'_{(t,\vec x),\mu}$, $0\le t\le L-1$, enter only the $L-1$ factors
$\exp(-\beta_Ws(U'_{(t+1,\vec x),\mu}U'^{-1}_{(t,\vec x),\mu}))$;
integrating over $t=0,1,\dots,L-2$ in turn, each integral equals
\[
I(\beta_W)=\frac2\pi\int_0^\pi e^{-\beta_W(1-\cos t)}\sin^2t\,dt,
\]
by the invariance of Haar measure. So $Z_L\le I(\beta_W)^{3L^3(L-1)}$. On
$[0,\pi]$, $1-\cos t=2\sin^2\frac t2\ge\frac{2t^2}{\pi^2}$ and $\sin t\le t$,
so
\[
\begin{split}
I(\beta_W)&\le\frac2\pi\int_0^\infty t^2e^{-2\beta_Wt^2/\pi^2}dt\\
&=\frac2\pi\cdot\frac{\sqrt\pi}4\Bigl(\frac{\pi^2}{2\beta_W}\Bigr)^{3/2}
=\Bigl(\frac\pi2\Bigr)^{5/2}\beta_W^{-3/2}.
\end{split}
\]
Finally $\log\frac\pi2=\log\frac32+\log\frac\pi3$, and the alternating
series of $\log(1+x)$ at $x=\frac\pi3-1\in[0.0471975,0.0471976]$ gives
$\log\frac\pi2\in[0.4515827,0.4515828]$.
\end{proof}

Together with Lemma~\ref{lem:wilsonZ}, the lemma places the normalisation
of the chessboard estimate between $\frac92\log\beta_W$ and
$6\log\beta_W$ per fine site, up to additive constants.\footnote{The chessboard estimate bounds the probability of a pattern of local events on a torus by the product of the probabilities of each event repeated by reflection over the whole torus \cite{FILS78}. The normalisation of each factor is a partition function of the whole torus, which is why the estimate pays for the fluctuations of every fine site.} The constant curvature field bounds the witness radius. Put
\[
\eta_c=2\sqrt2\sin\frac1{24\sqrt2}\in[0.0833212,0.0833213],
\]
and for $0<\eta<\eta_c$ let $\tilde\eta=2\sqrt2\arcsin(\eta/2\sqrt2)$, so that
$\eta<\tilde\eta<\frac1{12}$ and, by $\arcsin y\le y+y^3/(6(1-y^2))$,
$\tilde\eta\le1.00015\,\eta$. Call a block $y$ \emph{$\eta$-bad at scale
$j$} when some plaquette of $U^{(j+1)}$ with corner $y$ has $\delta(U^{(j+1)}
_P,I)>\eta$: this is the coarse-curvature part of the label of
Sec.~\ref{ssec:islandscales} at scale $j$, and a block bad for that label is
bad.

\begin{theorem}[the ceiling of the chessboard estimate]\label{thm:chessceiling}
Let $G=\SU(2)$, $\beta_W\ge1$, $0<\eta<\eta_c$, $j\ge0$ and $\theta_j=
4^{-j-1}\tilde\eta$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Witnesses.} Let $0\le i\le j+1$ and $\rho_i>0$, and suppose that
on every torus $\Lambda_L$ with $L=2^m\ge L_0$, every field at which some
block is $\eta$-bad at scale $j$ has a plaquette $P$ of $U^{(i)}$ with
$\delta(U^{(i)}_P,I)>\rho_i$. Then $2\sqrt2\arcsin(\rho_i/2\sqrt2)\le4^i
\theta_j$; in particular $\rho_i\le4^i\theta_j$, and a fine witness has
$\rho_0\le\theta_j$.
\item \emph{Product bounds.} (a) If the hypothesis of (i) holds with $i=0$,
the weight $q_{\rho_0}(\beta_W)$ of Theorem~\ref{thm:defects} is below one only
if
\[
16^{j+1}<\frac{\beta_W\tilde\eta^2}{96(\log\beta_W+C_0)} .
\]
(b) Let $b=2^k$, let $E$ be an event determined by the links of the closed
cube $[0,b]^4$ on which the plaquettes of that cube carry action at least
$A$, let $E_z$ be its reflections as in Proposition~\ref{prop:coarsechess},
and suppose that on every torus $\Lambda_L$ with $L=2^m\ge L_0$ every field
at which a given block is $\eta$-bad at scale $j$ lies in some $E_z$. Then
the bound of Proposition~\ref{prop:coarsechess} is below one, for a nonempty
set $Z$, only if
\[
16^{j+1}<\Bigl(1+\frac1b\Bigr)^2\frac{\beta_W\tilde\eta^2}{96(\log\beta_W+
C_0)} .
\]
(c) If in (a) and (b) the bound of Lemma~\ref{lem:wilsonZ} is replaced by
$\log(1/Z_L)$ itself, the same holds with $96(\log\beta_W+C_0)$ replaced by
$72(1-1/L)(\log\beta_W-c_I)$.
\item \emph{The cube.} Suppose that $D(n,\alpha)$ holds at $\beta_W$, with
the chordal or the Hilbert--Schmidt distance, and that a bound of (a) or (b)
is below one at scale $j$, or a bound of (c) with $\beta_W\ge10^3$ and
$L\ge16$. Then
\[
\Bigl(\frac n{2^{j+1}}\Bigr)^4>\frac{1.9268\,(1-\alpha)}{\tilde\eta^2},
\]
and for (a) and (b) the constant $1.9268$ can be replaced by $4.2069$. Since
$\tilde\eta<\frac1{12}$, $n>4.08\,(1-\alpha)^{1/4}\,2^{j+1}$ in every case.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $\tilde\eta<\frac1{12}$, there are $L=2^m\ge L_0$ and integers
$n'$ for which $\theta=2\sqrt2\pi n'/L^2$ satisfies $\theta_j<\theta$ and
$4^{j+1}\theta\le\frac1{12}$, with $\theta$ as close to $\theta_j$ as
desired. Let $U$ be the field of Proposition~\ref{prop:constantcurvature}
with this $\theta$. By that proposition and its proof, for $i\le j+1$,
$\Theta^{(i)}_P=4^i\theta T$ on the plane $\{0,1\}$ and $\Theta^{(i)}_P=0$ on
the other planes, so every plaquette of $U^{(i)}$ has $\delta(U^{(i)}_P,I)\le
2\sqrt2\sin(4^i\theta/2\sqrt2)$, while the plaquettes of $U^{(j+1)}$ in the
plane $\{0,1\}$ have
\[
\delta(U^{(j+1)}_P,I)=2\sqrt2\sin\frac{4^{j+1}\theta}{2\sqrt2}>2\sqrt2\sin
\frac{\tilde\eta}{2\sqrt2}=\eta,
\]
the sine increasing on $[0,\frac1{24\sqrt2}]$. So every block is $\eta$-bad
at scale $j$, the hypothesis gives $\rho_i<2\sqrt2\sin(4^i\theta/2\sqrt2)$,
and letting $\theta$ decrease to $\theta_j$ gives $\rho_i\le2\sqrt2\sin(4^i
\theta_j/2\sqrt2)$, which is the first claim; $\sin x\le x$ gives the
second.

(ii) (a) By its definition $q_{\rho_0}(\beta_W)<1$ exactly when $\beta_W
\rho_0^2/16>6(\log\beta_W+C_0)$. By (i), $\rho_0^2\le\theta_j^2=16^{-j-1}
\tilde\eta^2$, which gives the claim.

(b) Take $U$ as in the proof of (i). By hypothesis $U\in E_z$ for some
$z$. The reflections that carry $[0,b]^4$ to $z+[0,b]^4$ preserve $\Tr U_p$,
so the reflected field lies in $E$ and the plaquettes of $[0,b]^4$ carry
the same action there as those of $z+[0,b]^4$ carry at $U$. The closed cube
contains $b^2(b+1)^2$ plaquettes of the plane $\{0,1\}$, each with
$s_p=\frac14\delta(U_p,I)^2=2\sin^2(\theta/2\sqrt2)\le\theta^2/4$, and the
other plaquettes have $s_p=0$. Hence $A\le b^2(b+1)^2\theta^2/4$ for $\theta$
arbitrarily close to $\theta_j$, so $A\le b^2(b+1)^2\theta_j^2/4$. The bound of
Proposition~\ref{prop:coarsechess} is $\exp(\lvert Z\rvert(6b^4(\log\beta_W+
C_0)-\beta_WA/4))$, below one only if $\beta_WA/4>6b^4(\log\beta_W+C_0)$,
that is, only if $\beta_W(1+1/b)^2\theta_j^2/16>6(\log\beta_W+C_0)$.

(c) Before Lemma~\ref{lem:wilsonZ} is used, the proofs of
Theorem~\ref{thm:defects} and Proposition~\ref{prop:coarsechess} bound the
probabilities by $(e^{-\beta_W\rho_0^2L^4/16}/Z_L)^{\lvert A\rvert/L^4}$ and
$(e^{-\beta_W(L/b)^4A/4}/Z_L)^{\lvert Z\rvert(b/L)^4}$. By
Lemma~\ref{lem:Zabove} these are at least
\[
\begin{gathered}
\exp\Bigl(\lvert A\rvert\Bigl(\tfrac92(1-\tfrac1L)(\log\beta_W-c_I)-
\tfrac{\beta_W\rho_0^2}{16}\Bigr)\Bigr),\\
\exp\Bigl(\lvert Z\rvert\Bigl(\tfrac92(1-\tfrac1L)b^4(\log\beta_W-c_I)-
\tfrac{\beta_WA}4\Bigr)\Bigr),
\end{gathered}
\]
and the arguments of (a) and (b) apply with $\frac92(1-\frac1L)(\log\beta_W-
c_I)$ in place of $6(\log\beta_W+C_0)$.

(iii) Propositions~\ref{prop:cubesize} and~\ref{prop:cubesizeN}, the latter
with $N=2$, give $n^4\ge2(1-\alpha)\beta_W/(5\ell(\beta_W))$ with
$\ell(\beta_W)$ equal to $1+\log24+\frac32\log(9\beta_W)$ or to $1+\frac32
\log(81\pi^2\beta_W)+2\log\frac{12}{11}$. Both are at most $\frac32x+11.2$,
$x=\log\beta_W$, since $1+\log24+\frac32\log9<7.474$ and $1+\frac32\log(81
\pi^2)+2\log\frac{12}{11}<11.19989$. Write $c=1$ in (a) and $c=(1+1/b)^2\le4$
in (b). In (a) and (b),
\[
\Bigl(\frac n{2^{j+1}}\Bigr)^4>\frac{192(1-\alpha)}{5c\,\tilde\eta^2}\cdot
\frac{x+C_0}{\frac32x+11.2},
\]
and the last factor increases with $x$, because $11.2>\frac32C_0$, so it is
at least $C_0/11.2>0.43822$; with $c\le4$ this gives $4.2069$. In (c),
\[
\Bigl(\frac n{2^{j+1}}\Bigr)^4>\frac{144(1-\frac1L)(1-\alpha)}{5c\,
\tilde\eta^2}\cdot\frac{x-c_I}{\frac32x+11.2},
\]
the last factor increases with $x$, and at $x=\log10^3=3\log10\in[6.907755,
6.907756]$ it is at least $0.28546$; with $1-\frac1L\ge\frac{15}{16}$ and
$c\le4$ this gives $\frac{144\cdot15\cdot0.28546}{5\cdot16\cdot4}>1.9268$.
Finally $144\cdot1.9268>277.4$ and $277.4^{1/4}>4.08$.
\end{proof}

The hypotheses of (ii) are those of every rarity bound for the islands in
this paper: Theorems~\ref{thm:islandthreshold}, \ref{thm:islandscales}
and~\ref{thm:islandswide} use fine witnesses and Theorem~\ref{thm:defects},
and a coarse energy as in Lemma~\ref{lem:coarseenergy} would be used through
Proposition~\ref{prop:coarsechess}. A recursion that bounds the bad blocks
of scale $j$ through events of earlier scales, and those through
Theorem~\ref{thm:defects} or Proposition~\ref{prop:coarsechess}, ends in
events at some scale $i\le j+1$ that together cover the $\eta$-bad blocks,
and (i) and (ii)(b) apply to them, however they are nested. The ceiling does not depend on the collar, on the count of connected
sets, on the exponent $1/H$, or on the constants of the witness lemmas:
part (ii) holds even when the bound need only be below one, which is far
less than the threshold of Theorem~\ref{thm:islandthreshold} or of
Proposition~\ref{prop:treethreshold} asks.

\begin{corollary}[the labels of the island theorems]\label{cor:chessceiling}
Let $D(n,\alpha)$ hold at $\beta_W$, with $\alpha\le\frac12$, and let a bound
of Theorem~\ref{thm:chessceiling}(ii) be below one at scale $j$, under the
conditions of part (iii).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For the labels of Theorems~\ref{thm:islandscales}
and~\ref{thm:islandswide}, with $\eta=92\rho$ and $\rho\le1.023\cdot10^{-4}$,
$n>12.14\,(1-\alpha)^{1/4}2^{j+1}>2^{j+4}$.
\item For coarse labels with $\eta\le6.0\cdot10^{-13}$, the size below which
Theorem~\ref{thm:badcross} needs the plaquettes of the background, which
contains the calm labels of Corollary~\ref{cor:twoislands}, $n>1.52\cdot10^6(1-\alpha)^{1/4}2^{j+1}>
2^{j+21}$.
\end{enumerate}
So the scale of the cube lies at least three, respectively twenty, dyadic
scales above every scale that such a bound reaches.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:chessceiling}(iii) applies, and $(1-\alpha)^{1/4}\ge
2^{-1/4}>0.8409$. (i) Here $\eta\le0.0094116$, so $\tilde\eta\le0.0094131$ and
$1.9268/\tilde\eta^2>21745$; its fourth root exceeds $12.14$, and $12.14
\cdot0.8409>8$. (ii) Here $\tilde\eta\le6.0009\cdot10^{-13}$, so $1.9268/
\tilde\eta^2>5.35\cdot10^{24}$; its fourth root exceeds $1.52\cdot10^6$, and
$1.52\cdot10^6\cdot0.8409>2^{20}$.
\end{proof}

Fig.~\ref{fig:chessceiling} shows the dyadic scales that a chessboard bound reaches and the scale of the cube.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_chessceiling.png}
\caption{The ceiling of the chessboard estimate (Theorem~\ref{thm:chessceiling}),
schematic. (a)~The dyadic scales as plates: a chessboard bound for the
islands is below one only at the lower scales (green), and the cube of
$D(n,\alpha)$ lies at least three scales higher for the labels of the island
theorems and at least twenty for the calm labels
(Corollary~\ref{cor:chessceiling}). (b)~The condition of part~(ii): the left
side $16^{j+1}$ grows by a factor $16$ per scale, the right side
$\beta_W\tilde\eta^2/(96(\log\beta_W+C_0))$ does not depend on $j$, and they
cross below the scale of the cube.}
\label{fig:chessceiling}
\end{figure*}

\begin{remark}[what the ceiling leaves]\label{rem:chessceiling}
The loss sits in the normalisation, not in the energy. In (ii)(b) the action
that a coarse defect forces is at most $(1+1/b)^2b^4\theta_j^2/4$, which for
$b$ of the order $2^j$ does not decrease with $j$, in accordance with
Lemma~\ref{lem:coarseenergy} for linear fields; the normalisation charges
$\frac92b^4(\log\beta_W-c_I)$ at least, which grows like $16^j$. A bound
that reaches the cube must compare the weight of the defects with $Z_L$
without charging the fluctuation volume of the cube, as in the Gaussian
theory. Theorem~\ref{thm:haartilt} is a bound of that kind; it gives the
rarity at every scale for $\U(1)$ (Corollary~\ref{cor:abeliancoarse}), and
for $\SU(2)$ its constant grows like $4^k$ on the gauge orbit of the vacuum
(Proposition~\ref{prop:tiltgrowth}). The theorem says nothing about such
bounds, nor about labels with $\eta\ge\eta_c$. At couplings of order one
nothing of the kind of (ii)(a) exists at any scale: for $1\le\beta_W\le10^3$
and every $\rho\le1$, $q_\rho(\beta_W)=1$, since the convex function
$\beta/16-6(\log\beta+C_0)$ is negative at $\beta=1$ and at $\beta=10^3$.
\end{remark}

The fields that carry Theorem~\ref{thm:chessceiling} are critical points of
the Wilson action. Every first variation of the action vanishes at them, so
a bound that removes the coarse defects detected by a first-order estimate,
such as the force events of Theorem~\ref{thm:haartilt} and
Proposition~\ref{prop:foresttilt}, and treats the remaining defects by the
chessboard estimate, still meets the ceiling. On $\Lambda_L$ write $S(U)=
\sum_ps_p$, $s_p=1-\frac12\Tr U_p$, as in Lemma~\ref{lem:wilsonZ}, and for a
link $e$ and $Y\in\mathfrak{su}(2)$ let $U^{e,tY}$ be the field with $U_e$
replaced by $U_ee^{tY}$. A field $U$ is a \emph{critical point} of $S$ when
$\partial_tS(U^{e,tY})|_{t=0}=0$ for every link $e$ and every $Y$. A
\emph{field of directions} is a family $Y=(Y_e)$ of continuous maps from
the fields on $\Lambda_L$ to $\mathfrak{su}(2)$, and
\[
D_YS(U)=\partial_tS\bigl((U_ee^{tY_e(U)})_e\bigr)\big|_{t=0}.
\]
The force $D_rS$ of Theorem~\ref{thm:haartilt} is $D_YS$ with the constant
directions $Y_e=r_e$, and the force $D^F_rS$ of
Proposition~\ref{prop:foresttilt} is $D_YS$ with $Y_e(U)=\operatorname{Ad}
(h_y(U)^{-1})r_e$, which is continuous because $h_y(U)$ is a product of link
variables.

\begin{lemma}[constant curvature is critical]\label{lem:constantcritical}
Every field $U$ of Proposition~\ref{prop:constantcurvature} is a critical
point of $S$. Consequently $D_YS(U)=0$ for every field of directions $Y$.
\end{lemma}

\begin{proof}
The field takes values in the torus $\exp(\R T)$, every plaquette of the
plane $\{0,1\}$ has $U_p=\exp(\theta T)$ with one orientation, and every
other plaquette has $U_p=I$ (Proposition~\ref{prop:constantcurvature}). Fix
a link $e$ of direction $\mu$ and $Y\in\mathfrak{su}(2)$, and write $Y=yT+
Y_\perp$ with $y\in\R$ and $Y_\perp$ off-diagonal. As in the proof of
Theorem~\ref{thm:haartilt}(i), for a plaquette $p$ through $e$ the
plaquette variable of $U^{e,tY}$ is $e^{\epsilon_pt\operatorname{Ad}(h_p)Y}
U_p$, where $h_p$ is a product of link variables of $U$ and $\epsilon_p=+1$
if $p$ traverses $e$ forwards and $-1$ if backwards. Since $h_p$ lies in the
torus, $\operatorname{Ad}(h_p)Y=yT+Y'_\perp$ with $Y'_\perp$ off-diagonal,
and $\Tr(Y'_\perp U_p)=0$ because $U_p$ is diagonal. Hence
\[
\partial_ts_p\big|_{t=0}=-\tfrac12\epsilon_p\,y\,\Tr(TU_p),
\]
which depends on $p$ only through $\epsilon_p$ and $U_p$. For each
$\nu\ne\mu$ the link $e$ lies in exactly two plaquettes of the plane
$\{\mu,\nu\}$, on the two sides of $e$ in the direction $\nu$; with
$U_p=U_1U_2U_3^{-1}U_4^{-1}$ one of them traverses $e$ forwards and the
other backwards, and the two have the same variable $U_p$, namely $\exp
(\theta T)$ if $\{\mu,\nu\}=\{0,1\}$ and $I$ otherwise. Their contributions
cancel, and summing over the three planes gives $\partial_tS(U^{e,tY})|_{t=0}
=0$. Finally $S$ is a smooth function of the links, so by the chain rule
$D_YS(U)=\sum_e\partial_tS(U^{e,tY_e(U)})|_{t=0}=0$.
\end{proof}

\begin{theorem}[the ceiling at the critical points]\label{thm:criticalceiling}
Let $G=\SU(2)$, $\beta_W\ge1$, $0<\eta<\eta_c$ and $j\ge0$, and for every
torus $\Lambda_L$ let $\mathcal N_L$ be an open set of fields on $\Lambda_L$
that contains every critical point of $S$. Then
Theorem~\ref{thm:chessceiling} holds, with the same constants, when in the
hypotheses of its parts \textup{(i)} and \textup{(ii)} the words ``every
field at which'' are replaced by ``almost every field of $\mathcal N_L$, for
the product of the Haar measures, at which''. So does
Corollary~\ref{cor:chessceiling}.
\end{theorem}

\begin{proof}
Take $L$, $\theta$ and the field $U$ as in the proof of
Theorem~\ref{thm:chessceiling}(i), so that $\theta_j<\theta$ and $4^{j+1}
\theta\le\frac1{12}$. By Lemma~\ref{lem:constantcritical}, $U\in\mathcal
N_L$.

\emph{Continuity.} For $i\le j+1$ and every plaquette $P$ of the lattice of
spacing $2^i$, the function $V\mapsto\delta(V^{(i)}_P,I)$ is continuous on
the fields on $\Lambda_L$. Indeed $V^{(i)}$ is obtained by $i$ steps, each
of which puts the field into the tree gauge by the gauge transformation
whose value at a site is the product of the links along the tree path from
the root of its block, a continuous function of the field, and then applies
the cut-off average, which is continuous by Theorem~\ref{thm:cutoff}; the
other choices of the tree gauge differ by transformations constant on the
blocks, which conjugate the plaquette holonomies and leave $\delta(V^{(i)}_P,
I)$ unchanged. The functions $s_p$ are continuous as well.

\emph{A neighbourhood.} At $U$ every block is $\eta$-bad at scale $j$, with
strict inequality, and every plaquette of $U^{(i)}$ has $\delta(U^{(i)}_P,I)
\le2\sqrt2\sin(4^i\theta/2\sqrt2)$; every plaquette of the plane $\{0,1\}$
has $s_p=2\sin^2(\theta/2\sqrt2)\le\theta^2/4$, and every other plaquette has
$s_p=0$. The torus has finitely many plaquettes at each scale, so for every
$\epsilon>0$ there is an open neighbourhood $N_\epsilon\subset\mathcal N_L$
of $U$ on which every block is $\eta$-bad at scale $j$, every plaquette of
$V^{(i)}$ has $\delta(V^{(i)}_P,I)<2\sqrt2\sin(4^i\theta/2\sqrt2)+\epsilon$
for $i\le j+1$, and every fine plaquette has $s_p(V)<s_p(U)+\epsilon$. A
nonempty open set has positive Haar measure, so the weakened hypotheses
apply to some field $V\in N_\epsilon$.

(i) The field $V$ has a plaquette of $V^{(i)}$ with $\delta(V^{(i)}_P,I)>
\rho_i$, so $\rho_i<2\sqrt2\sin(4^i\theta/2\sqrt2)+\epsilon$. Letting
$\epsilon\to0$ and then $\theta$ decrease to $\theta_j$ gives the conclusion
of Theorem~\ref{thm:chessceiling}(i), and part (ii)(a) follows from it as
there.

(ii)(b) The field $V$ lies in some $E_z$, so its reflection lies in $E$,
and the plaquettes of $[0,b]^4$ carry at the reflection the action that
those of $z+[0,b]^4$ carry at $V$. The closed cube contains $b^2(b+1)^2$
plaquettes of each of the six planes, so
\[
A\le\frac{b^2(b+1)^2\theta^2}4+6b^2(b+1)^2\epsilon .
\]
Letting $\epsilon\to0$ and $\theta$ decrease to $\theta_j$ gives $A\le b^2
(b+1)^2\theta_j^2/4$, the only property of $E$ that the proof of
Theorem~\ref{thm:chessceiling}(ii)(b) uses. Parts (ii)(c) and (iii) of that
theorem, and Corollary~\ref{cor:chessceiling}, use only the inequalities of
(i), (ii)(a) and (ii)(b).
\end{proof}

\begin{corollary}[first-order estimates]\label{cor:firstorder}
Let $Y^1,\dots,Y^m$ be fields of directions on $\Lambda_L$, let $x_1,\dots,
x_m>0$, and put
\[
\mathcal N=\bigl\{U:\lvert D_{Y^k}S(U)\rvert<x_k\text{ for }k=1,\dots,m
\bigr\}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\mathcal N$ is open and contains every critical point of $S$.
\item If $0<\eta<\eta_c$ and $2\sqrt2\pi<4^{-j-1}L^2(\frac1{12}-\tilde\eta)$,
the set of fields in $\mathcal N$ at which a given block is $\eta$-bad at
scale $j$ has positive $\mu_L$-measure. So the event that a block is
$\eta$-bad is not contained, up to a $\mu_L$-null set, in the union of the
events $\lvert D_{Y^k}S\rvert\ge x_k$.
\item Every bound of the form
\[
\mu_L\{y\ \eta\text{-bad at scale }j\}\le\sum_{k=1}^m\mu_L\bigl(\lvert
D_{Y^k}S\rvert\ge x_k\bigr)+B,
\]
in which $B$ is a bound of Theorem~\ref{thm:defects} or
Proposition~\ref{prop:coarsechess} for events that cover almost every field
of $\mathcal N$ at which $y$ is $\eta$-bad, as in the hypotheses of
Theorem~\ref{thm:chessceiling}, has $B<1$ only under the conditions of
Theorem~\ref{thm:chessceiling}\textup{(ii)}, and then
Theorem~\ref{thm:chessceiling}\textup{(iii)} applies. This holds for the
forces of Theorem~\ref{thm:haartilt} and Proposition~\ref{prop:foresttilt}
with any directions $r$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Each $D_{Y^k}S(U)=dS(U)[(U_eY^k_e(U))_e]$ is continuous, since $S$ is
smooth and $Y^k$ continuous, so $\mathcal N$ is open, and it vanishes at
every critical point.

(ii) The interval $(\theta_j,4^{-j-1}/12]$ has length $4^{-j-1}(\frac1{12}-
\tilde\eta)>2\sqrt2\pi/L^2$, so it contains $\theta=2\sqrt2\pi n/L^2$ for
some integer $n\ge1$. The proof of Theorem~\ref{thm:criticalceiling} with
this $\theta$ and $\mathcal N_L=\mathcal N$ gives a nonempty open subset of
$\mathcal N$ on which every block is $\eta$-bad at scale $j$. It has positive
Haar measure, and $\mu_L$ has a positive density with respect to Haar
measure.

(iii) This is Theorem~\ref{thm:criticalceiling} with $\mathcal N_L=\mathcal
N$, which is admissible by (i).
\end{proof}

\begin{remark}[what the critical points leave]\label{rem:criticalceiling}
At the fields of constant curvature the rarity of a coarse defect can only
come from the size of the action, which is a second-order or global quantity
there, and through the chessboard estimate that size, at most $(1+1/b)^2b^4
\theta_j^2/4$ in a cube of side $b$, is compared with a normalisation of
order $b^4\log\beta_W$. The first-order estimates themselves charge no
fluctuation volume: Theorem~\ref{thm:haartilt} bounds the force events
uniformly in the exterior with the exponent $\beta_Wx^2/(2K_r)$, which
contains no factor $\log\beta_W$ per site. What they lack near these fields
is detection, by Corollary~\ref{cor:firstorder}(ii). Criticality is not
special to $\SU(2)$: the $\U(1)$ field with link angles $\varphi x_0$ on the
links of direction $1$, $-\varphi Lx_1$ on the links of direction $0$ with
$x_0=L-1$, and $0$ on the others, $\varphi=2\pi n/L^2<\pi$, has plaquette angle
$\varphi$ on every plaquette of the plane $\{0,1\}$ and $0$ on the others, so
the derivative of the $\U(1)$ action in the link angle $e$, $\sum_{p\ni e}
\pm\sin\theta_p$, vanishes by the cancellation of the proof of
Lemma~\ref{lem:constantcritical}. The force $\sum_p\sin\theta_p\,(da)_p$ of
Corollary~\ref{cor:abeliancoarse} therefore vanishes at it, so
$\sum_p\theta_p(da)_p=0$, and by the identity of that corollary its coarse
flux $(d_kV^{(k)}(\theta))_P$ is the term $2\pi\sum_pn_p(da)_p$. Theorems~\ref{thm:chessceiling}
and~\ref{thm:criticalceiling} say nothing about three kinds of bound: the
chessboard estimate with the probability $\mu_L(\bigcap_zE_z)$ of the global
event bounded otherwise than by its unnormalised weight $e^{-\beta_W(L/b)^4
A/4}$ divided by $Z_L$, for instance by a map that preserves the Haar
measures, acts at a finite distance and lowers the action on that event;
bounds for the law of $U^{(j)}$ through an effective action, which is item
(iv) of Sec.~\ref{ssec:remains}; and labels with $\eta\ge\eta_c$.
\end{remark}

\subsection{Two islands factorise through one kernel}\label{ssec:factorisation}

Item (ii) of Sec.~\ref{ssec:remains}, in its original form, asks for the
hypothesis of Lemma~\ref{lem:kernel}: a kernel on the good layer between
two bad islands through which the weight of every pair of label patterns
factors, a domain that the labels of the islands do not move, and a
cross-ratio of the kernel controlled by Lemma~\ref{lem:connected}. This
subsection proves the first two unconditionally, for every exterior and
every pair of patterns, once the layer is seven blocks wider than the
collar, and reduces the third to one covariance bound for the law of the
layer, which is the bound of Theorem~\ref{thm:chartdecay}(ii) in the
coordinates of the labels.

\emph{The data.} Let $G=\SU(2)$, fix a coarse field $c$ with its
reconstruction $R(c)$, the radii $r\le10^{-4}$ and $\eta$, and the labels
of Sec.~\ref{ssec:islandthreshold}. Given $c$ the coarse-plaquette part of
every label is a constant, and the event that a block $y$ is good is the
intersection, over the non-path active links $e$ of the pairs based at $y$,
of the single-link events $G_e=\{d(U_e,R_e(c))\le r\}$; these links are
based in $B(y)$ and in the four blocks $B(y+e_\mu)$. Let $\Lambda$ be a
finite set of blocks, $U^{\mathrm{ext}}$ an arbitrary configuration on the
active links based outside $\Lambda$, $I_a,I_b\subset\Lambda$ two disjoint
sets of blocks, $s\ge1$ the collar, and
\[
w=\dist(I_a,I_b)-1
\]
the number of block layers strictly between them, distances between blocks
being $\ell^\infty$ distances of their coarse coordinates. Every block of
$\Lambda\setminus(I_a\cup I_b)$ is good; on $I_a$ a pattern
$\omega_a^i$, $i\in\{0,1\}$, is prescribed, with $\omega_a^0$ the pattern
in which every block is good, and likewise $\omega_b^j$ on $I_b$. The
sector $(i,j)$ is the event that the labels of $\Lambda$ are these, and its
weight is
\[
Z_{ij}=\int\prod_{e}dU_e\;e^{-\beta_WS(U)}\prod_{k\in K_\Lambda}
\delta\bigl(V^\sharp_k(U)-c_k\bigr)\,\mathbf 1_{(i,j)}(U),
\]
the product over the active links based in $\Lambda$, $S$ the sum of the
Wilson terms of the plaquettes containing one of them, $K_\Lambda$ the
pairs based in $\Lambda$, and the constraints understood through the
coarea formula as in Proposition~\ref{prop:graphlaw}; the pairs entering
$\Lambda$ from outside have their path link in the exterior and their
constraints are not imposed. Only ratios of the $Z_{ij}$ are used.

\emph{The coordinates.} Write every non-path active link as
$U_e=R_e(c)e^{\zeta_e}$, $\zeta_e\in\g$, so that on a good block the event
$G_e$ is the ball $\{\lVert\zeta_e\rVert\le r\}$ and Haar measure is
$j(\zeta_e)\,d\zeta_e$ with $j$ smooth and positive on it. A pair all of
whose non-path links lie in good blocks has, on the sector event, exactly
one path link compatible with its constraint, by
Lemma~\ref{lem:branchbound}: $\ell_k=\Gamma_k$, a smooth function of its
$23$ non-path links, with cut-off one. Let $d_a(y)=\dist(y,I_a)$ and
$d_b$ likewise, and form the classes
\begin{itemize}[leftmargin=*]
\item $L_a$: all active links based at $d_a\le s$, path links included,
all free;
\item $p_a$: the path links of the pairs based at $d_a=s+1$, free;
\item $x$: the non-path active links based at $d_a\in\{s+1,s+2\}$ and the
$17$ inside active links of every block at $d_a=s+3$;
\item $z$: every other non-path active link based in $\Lambda$;
\item $L_b$, $p_b$, $y$: the mirror classes for $I_b$,
\end{itemize}
and solve the path link of every pair based at $d_a\ge s+2$ and
$d_b\ge s+2$. For $w\ge2s+6$ a link at $d_a\le s+3$ has $d_b\ge s+4$, so
the classes are disjoint. Let $D_x$ and $D_y$ be the products of the
$r$-balls in the coordinates $\zeta_e$ of $x$ and of $y$; they are fixed
by $r$ and the geometry, since every block carrying an $x$- or $y$-link is
good in all four sectors.

\begin{theorem}[two islands and one kernel]\label{thm:factorisation}
Let $s\ge1$, $r\le10^{-4}$ and $w\ge2s+7$. There are finite positive
measures $a_i$ on $D_x$ and $b_j$ on $D_y$, $i,j\in\{0,1\}$, and a smooth
function $K:D_x\times D_y\to(0,\infty)$ with
\[
Z_{ij}=\int_{D_x}\int_{D_y}K(x,y)\,a_i(dx)\,b_j(dy)\qquad(i,j\in\{0,1\}),
\]
such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $K$ does not depend on $i$ or $j$; it depends on $c$, $r$,
$\beta_W$, $U^{\mathrm{ext}}$ and on the labels of the blocks at distance
at least $s+2$ from both islands only;
\item $a_i$ depends on $\omega_a^i$, on $c$, $\beta_W$ and
$U^{\mathrm{ext}}$, and on nothing else; it carries every branch of the
constraints of the pairs based at $d_a\le s+1$, integrated, every label
indicator that involves a link of $L_a$, and the coarea densities of the
pairs at $d_a=s+2$; likewise $b_j$;
\item the supports of all four measures lie in $D_x$, $D_y$: the labels
of the islands do not move the domain;
\item $K(x,y)=\int_{D_z}e^{-\mathcal U(z;x,y)}dz$, where $D_z$ is the
product of the $r$-balls of the $z$-coordinates and
$\mathcal U=\beta_WS_K+\psi$ is smooth on a neighbourhood of
$D_z\times D_x\times D_y$, $S_K$ the sum of the Wilson terms assigned to
$K$ with the solved path links substituted, $\psi$ the sum of
$-\log j$ over the $z$-links and of $-\log J_k$ over the solved pairs
based at distance at least $s+3$ from both islands, $J_k$ the inverse
Jacobian of Proposition~\ref{prop:graphlaw};
\item no term of $\mathcal U$ depends on both an $x$- and a
$y$-coordinate, $\nabla_z\partial_x\mathcal U$ is supported on the
$z$-links based at $d_a\le s+4$ and $\nabla_z\partial_y\mathcal U$ on those
at $d_b\le s+4$, at coarse distance at least $w-2s-7$ and, for
$w\ge2s+8$, at fine distance at least $d'=2(w-2s-8)$ between link
midpoints;
\item $Z_{ij}>0$ if and only if $a_i\ne0$ and $b_j\ne0$, that is, if and
only if each pattern is realisable on its own side together with its
collar; $a_0$ and $b_0$ are nonzero.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: the factors.} The weight of a sector is the product Haar
measure times a product of factors of three kinds: the Wilson factor of a
plaquette, whose four links are based in blocks at mutual distance at most
one; the constraint of a pair $k=(y,\mu)$, which involves the $24$ links
of its paths, based in $B(y)\cup B(y+e_\mu)$; and the label indicator of a
block, which for a good block is the product of the $\mathbf 1_{G_e}$ over
the non-path links of its pairs and for a bad block is one minus that
product, all these links being based in $B(y)$ and $B(y+e_\mu)$.

\emph{Step 2: solving the far path links.} A pair based at $d_a\ge s+2$
and $d_b\ge s+2$ has its non-path links based at distance at least $s+1$
from both islands, hence in good blocks, hence inside their balls on the
sector event. Lemma~\ref{lem:branchbound} applies, the fibre of its
constraint over its non-path links is the one point $\ell_k=\Gamma_k$,
and since $\ell_k$ is private to $k$ the integration of $\ell_k$ against
the constraint replaces $\ell_k$ by $\Gamma_k$ in every factor and
multiplies the weight by $J_k$, as in Proposition~\ref{prop:graphlaw};
the cross derivatives between different pairs vanish, so the order is
immaterial. After this step every factor is a function of the free
coordinates and of $U^{\mathrm{ext}}$, and a solved path link based at
distance $d$ depends on non-path links based at distances $d-1$, $d$,
$d+1$.

\emph{Step 3: the assignment.} We list what each factor depends on,
distances being from $I_a$. A solved path link at $s+2$ depends on
non-path links at $s+1,s+2,s+3$, those at $s+3$ being the second links of
its paths, inside $B(y+e_\mu)$: all of them are $x$-coordinates. A solved
path link at $d\ge s+3$ depends on $x$- and $z$-coordinates. Hence: a
plaquette with a link at $d\le s$ depends on $L_a$, $p_a$ and $x$; one
with its nearest link at $s+1$ on $p_a$ and $x$; one with its nearest
link at $s+2$ on $x$ and $z$ (its path links at $s+2$ are functions of
$x$, its private links at $s+3$ are $z$, its path links at $s+3$ are
functions of $x$ and $z$); one with all links at $d\ge s+3$ on $x$ and
$z$. A pair based at $d\le s$ has its path link in $L_a$ and its non-path
links in $L_a$ and $x$; one at $s+1$ has its path link in $p_a$ and its
non-path links in $L_a$ and $x$; one at $s+2$ is solved with $J_k$ a
function of $x$; one at $d\ge s+3$ is solved with $J_k$ a function of $x$
and $z$, of $z$ alone for $d\ge s+5$. The bad-block indicators of $I_a$
involve links at $d\le1\le s$, in $L_a$; the good single-link indicators
are assigned to the class of their link. Call a factor an $a$-factor if
it depends on a coordinate of $L_a\cup p_a$, a $b$-factor if on
$L_b\cup p_b$, and a $K$-factor otherwise; factors depending on $x$ alone
go with $a$, on $y$ alone with $b$. An $a$-factor depends only on
$L_a,p_a,x$ and $U^{\mathrm{ext}}$, through links at $d_a\le s+2$, which
have $d_b\ge w+1-(s+2)\ge s+6$ for $w\ge2s+7$, so it contains no
coordinate of $L_b\cup p_b$ and no factor is both. The sector changes
only the indicators of $I_a$ and $I_b$, which are $a$- and $b$-factors,
so the product $\Phi_K$ of the $K$-factors is the same in all four
sectors.

\emph{Step 4: Tonelli.} All factors are nonnegative and the Haar measures
finite, so, with $\Phi^i_a$ the product of the $a$-factors in sector
$(i,j)$ and $\Phi^j_b$ that of the $b$-factors,
\begin{multline*}
Z_{ij}=\int\Bigl[\int\Phi^i_a\,dL_a\,dp_a\Bigr]\Bigl[\int\Phi_K\,dz\Bigr]
\Bigl[\int\Phi^j_b\,dL_b\,dp_b\Bigr]\\
\times\prod_{e\in x}j\,d\zeta_e\prod_{e\in y}j\,d\zeta_e ,
\end{multline*}
the inner integrals over $L_a,p_a$ being the coarea integrals of the
unsolved pairs, in which every branch of every constraint is integrated
and none discarded, and the $x$- and $y$-integrals restricted to $D_x$ and
$D_y$ because every $x$-link carries its indicator $\mathbf 1_{G_e}$.
Define $a_i(dx)$ as the first bracket times $\prod_{e\in x}j\,d\zeta_e$,
$b_j(dy)$ likewise and $K$ as the middle bracket with the $j$-factors of
the $z$-links included. This is the factorisation; (i), (ii) and (iii)
are read off Step 3.

\emph{Step 5: the kernel.} $\Phi_K$ is a product of positive smooth
functions of $(z,x,y)$ (Wilson factors, Jacobians $J_k>0$ since
$\lVert DF_k\rVert<0.9$, densities $j>0$) and of the indicators of the
$z$-balls; the solved $\Gamma_k$ are smooth on a neighbourhood of the
closed product of balls, the contraction of Lemma~\ref{lem:branchbound}
still applying at radius $1.01r$. So $K=\int_{D_z}e^{-\mathcal U}dz$ with
$\mathcal U$ smooth and finite near the compact set
$D_z\times D_x\times D_y$, $K$ is smooth and
$K\ge\lvert D_z\rvert e^{-\sup\mathcal U}>0$. This is (iv).

\emph{Step 6: supports.} Two facts of the tree gauge are used. First, an
inside link $(a,\nu)$, $o_\nu(a)=0$, and a path link $(2y+e_\mu,\mu)$ lie
in a common plaquette only if $a\in B(y)\cup B(y+e_\mu)$: as opposite
sides they would have the same direction and bases differing by a unit
vector $e_\rho$, $\rho\ne\mu$, forcing $o_\mu(a)=1$; as adjacent sides the
shared corner is $2y+e_\mu$ or $2y+2e_\mu$ (then $a$ or, when $\nu=\mu$,
$a+e_\mu$ is that corner, so $a\in B(y)\cup B(y+e_\mu)$), or it is
$a+e_\nu$ with $\nu\ne\mu$ equal to one of them, forcing $o_\nu(a)=1$.
Second, if $d_a(y)=s+4$ and $d_a(y+e_\mu)=s+3$, then $d_a(y-e_\nu)\le s+4$
for every $\nu\ne\mu$, since some $a'\in I_a$ has
$\lVert y+e_\mu-a'\rVert_\infty=s+3$, so $\lvert y_\nu-a'_\nu\rvert\le
s+3$ for $\nu\ne\mu$. We claim that a $K$-term depending on an
$x$-coordinate has all its links based at $d_a\le s+4$, one of them at
$d_a\le s+3$, and its $z$-gradient supported at $d_a\le s+4$. A Jacobian
$J_k$ depends on $x$ only when $k$ is based at $s+3$, or at $s+4$ pointing
inward, and then every link of $k$ is at $d_a\le s+4$. A Wilson term
depends on $x$ only through an $x$-link (non-path at $s+2$, inside at
$s+3$) or through a solved path link at $s+2$, at $s+3$, or inward at
$s+4$. In the first two cases all links of the plaquette are at
$d_a\le s+4$, and a path link of it at $s+4$ lies within one block of a
link at $\le s+3$: if that link is inside at $s+3$ the path link points
into its block by the first fact and depends on links at $s+3,s+4$; a
plaquette cannot contain links at $s+2$ and at $s+4$; and a path link
$\ell'$ at $s+4$ in a plaquette with a path link at $s+3$ cannot point
outward to a block at $s+5$, since its base block is adjacent to a block
at $s+3$, so $\ell'$ depends on links at $d_a\le s+4$. In the third case
the plaquettes through an inward path link $(2y+e_\mu,\mu)$ with
$d_a(y)=s+4$ lie in the planes $(\mu,\nu)$ at $2y+e_\mu$ and at
$2y+e_\mu-e_\nu$, with links based in $B(y)$, $B(y+e_\mu)$, $B(y-e_\nu)$,
$B(y+e_\mu-e_\nu)$, all at $d_a\le s+4$ by the second fact, and their
path links are within one block of $B(y+e_\mu)$ at $s+3$, so point to
blocks at $d_a\le s+4$. This proves the claim, and its mirror for $b$.
Hence $\nabla_z\partial_x\mathcal U$ lives at $d_a\le s+4$ and
$\nabla_z\partial_y\mathcal U$ at $d_b\le s+4$; since
$d_b\ge w+1-d_a$ their coarse distance is at least $w-2s-7$, and two
links based in blocks at coarse distance $D\ge1$ have midpoints at fine
$\ell^\infty$ distance at least $2D-2$, which gives $d'$. A $K$-term
depending on both $x$ and $y$ would contain a link at $d_a\le s+3$ and a
link at $d_b\le s+3$ at mutual block distance at most one, so
$w+1\le2s+7$; for $w\ge2s+7$ there is none. This is (v).

\emph{Step 7: positivity.} Since $K>0$ on $D_x\times D_y$ and the
measures live there, $Z_{ij}>0$ exactly when $a_i(D_x)>0$ and
$b_j(D_y)>0$; $a_i(D_x)$ is the constrained weight of $\omega_a^i$ with
its two collars, which for the all-good pattern is positive by
Proposition~\ref{prop:graphlaw}. This is (vi).
\end{proof}

The theorem uses only Lemma~\ref{lem:branchbound}; it does not use
$\beta_W$ large, $\eta$, or Theorem~\ref{thm:chartdecay}. The three
dangers named after Lemma~\ref{lem:connected} do not arise: the island
labels change $a_i$ and $b_j$ only, the domain $D_x\times D_y\times D_z$
is fixed by the labels of the layer, which are good in every sector, and
every branch of every bad pair is integrated inside $a_i$ or $b_j$ and
never compared across sectors. The price is the width. Joining two bad
blocks in Sec.~\ref{ssec:islandthreshold} at $\ell^\infty$ distance at
most $2s+7$ instead of $2s+1$, so that two islands are separated by a
layer of width at least $2s+7$, changes only the number of neighbours
$\varDelta$ of Theorem~\ref{thm:islandthreshold}, from $(4s+3)^4-1$ to
$(4s+15)^4-1$: $\lvert\log q^*\rvert$ becomes $31444.0$ for $s=1$ and
$37777.9$ for $s=5$, and $\beta^*(10^{-8},1)=5.084\cdot10^{21}$,
$\beta^*(10^{-8},5)=6.097\cdot10^{21}$,
$\beta^*(10^{-9},1)=5.088\cdot10^{23}$, by the same formula
$\beta^*=16\lvert\log q^*\rvert\rho^{-2}(1+\epsilon)$.

\emph{The layer law.} For $(x,y)\in D_x\times D_y$ let $\mu_{x,y}$
be the law $e^{-\mathcal U(z;x,y)}dz/K(x,y)$ on $D_z$. It is the law of
Proposition~\ref{prop:graphlaw} for the window of the blocks at distance
at least $s+3$ from both islands, in the coordinates $\zeta$ of the labels,
with the inside links of the blocks at distance $s+3$ frozen and the
exterior given by $(x,y,U^{\mathrm{ext}})$. The covariance bound of
Theorem~\ref{thm:chartdecay}(ii) for this law reads: there are
$\mathcal A>0$ and $\alpha>0$ such that for all $(x,y)$, every
$\varphi$ on the $z$-links with $\lvert\varphi(e)-\varphi(e')\rvert\le
d(e,e')$ and all smooth $F,H$ near $D_z$,
\begin{equation}\label{eq:layerbound}
\lvert\Cov_{\mu_{x,y}}(F,H)\rvert\le\mathcal A\,\bigl\lVert e^{-\alpha
\varphi}\nabla_zF\bigr\rVert_{L^2(\mu_{x,y})}\bigl\lVert e^{\alpha\varphi}
\nabla_zH\bigr\rVert_{L^2(\mu_{x,y})}.
\end{equation}
Let $n_x=45(N_{s+1}+N_{s+2})+17N_{s+3}$, with $N_d$ the number of blocks
of $\Lambda$ at $d_a=d$, be the number of $x$-links, $n_y$ likewise, and
let $\Lambda_2$ be the largest operator norm of $\partial_x\nabla_z
\mathcal U$ and $\partial_y\nabla_z\mathcal U$ on
$D_z\times D_x\times D_y$; it is finite, of the form $\beta_Wc_W+c_\psi$
with $c_W$, $c_\psi$ depending on $r$ and the geometry only.

\begin{proposition}[the cross-ratio under the layer bound]\label{prop:layercross}
Let $s\ge1$, $r\le10^{-4}$, $w\ge2s+8$, and assume~\eqref{eq:layerbound}.
Then for all $x_0,x_1\in D_x$ and $y_0,y_1\in D_y$,
\[
\begin{gathered}
\Bigl|\log\frac{K(x_1,y_1)K(x_0,y_0)}{K(x_1,y_0)K(x_0,y_1)}\Bigr|\le
\varDelta,\\
\varDelta:=\mathcal A\Lambda_2^2\lVert x_1-x_0\rVert\lVert y_1-y_0\rVert
e^{-\alpha d'}\le4\mathcal A\Lambda_2^2r^2\sqrt{n_xn_y}\,e^{-\alpha d'},
\end{gathered}
\]
so that, for every pair of patterns with all $Z_{ij}>0$,
$\lvert\log Z_{11}+\log Z_{00}-\log Z_{10}-\log Z_{01}\rvert\le\varDelta$
and the two island labels have conditional covariance at most
$\frac14\tanh(\varDelta/4)$ given the labels of the layer and
$U^{\mathrm{ext}}$. Moreover, for every bounded $F\ge0$ depending on the
links of $L_a\cup p_a\cup x$ only, with $\E_{ij}$ the expectation in
sector $(i,j)$,
\[
e^{-\varDelta}\le\frac{\E_{i1}[F]}{\E_{i0}[F]}\le e^{\varDelta}
\qquad(i=0,1)
\]
whenever the four expectations are positive.
\end{proposition}

\begin{proof}
$D_x$ and $D_y$ are convex, so the segments $x(\sigma)$, $y(\tau)$ stay in
them, and $\log K$ is smooth near $D_x\times D_y$ by
Theorem~\ref{thm:factorisation}(iv), so the cross-ratio is the double
integral of $\partial_\sigma\partial_\tau\log K$ over the unit square.
Lemma~\ref{lem:connected} with the fixed domain $D_z$ gives
$\partial_\sigma\partial_\tau\log K=-\E[\partial_\sigma\partial_\tau
\mathcal U]+\Cov(\partial_\sigma\mathcal U,\partial_\tau\mathcal U)$, and
the first term vanishes by Theorem~\ref{thm:factorisation}(v). Put
$F=\partial_\sigma\mathcal U$, $H=\partial_\tau\mathcal U$: $\nabla_zF$ is
supported on the $z$-links at $d_a\le s+4$, $\nabla_zH$ on those at
$d_b\le s+4$, at distance at least $d'$, with
$\lVert\nabla_zF\rVert\le\Lambda_2\lVert x_1-x_0\rVert$ and
$\lVert\nabla_zH\rVert\le\Lambda_2\lVert y_1-y_0\rVert$ pointwise. Apply
\eqref{eq:layerbound} with $\varphi(e)=-\dist(e,\operatorname{supp}
\nabla_zF)$, which is $1$-Lipschitz, equal to $0$ on the support of
$\nabla_zF$ and at most $-d'$ on that of $\nabla_zH$; this gives the bound
on the covariance uniformly in $(\sigma,\tau)$, and
$\lVert x_1-x_0\rVert\le2r\sqrt{n_x}$ since each coordinate is a vector of
$\g$ of norm at most $r$. The consequences are Lemma~\ref{lem:kernel}
applied to $a_i,b_j,K$ and Corollary~\ref{cor:twolabels}. For the last
statement, $F\Phi_a^i$ is again a product of $a$-factors, so the
factorisation holds with the measures $Fa_i$ and $a_i$, the same $K$ and
the same $b_j$, and Lemma~\ref{lem:kernel} for these gives
$\lvert\log Z(Fa_i,b_1)+\log Z(a_i,b_0)-\log Z(Fa_i,b_0)-\log Z(a_i,b_1)
\rvert\le\varDelta$ with $Z(Fa_i,b_j)/Z(a_i,b_j)=\E_{ij}[F]$.
\end{proof}

The last bound is the quantity that Proposition~\ref{prop:hiddenbit} says
a labelling argument must control: the change of the conditional
expectation of an observable of one island under a flip of the label of
the other, with the branches, the hard label constraints and the
disintegration densities of both islands integrated, not compared. The
hypothesis~\eqref{eq:layerbound} is Theorem~\ref{thm:chartdecay}(ii) for
the layer law, but in other coordinates. The chart law of that theorem is
written in the coordinates $\xi$ of $T_U$, on the product of balls
$\mathrm{Box}_r$; the label coordinate of a non-path link is
$\zeta_e=\xi_e+h_e(S\xi)$, so the label event
$\prod_e\{\lVert\zeta_e\rVert\le r\}$ is a deformation of
$\mathrm{Box}_r$, convex in $\zeta$ and not in $\xi$, and the Hessian of
the density in $\zeta$ acquires the term $\langle\nabla_\xi\bar H,
D^2\xi\rangle$, which is not coordinate invariant. The next theorem
carries the proof over to the coordinates $\zeta$; it needs the layer
calmer than Theorem~\ref{thm:chartdecay} needs a chart, and a coupling
four times larger.

\begin{theorem}[the layer law obeys the chart bound]\label{thm:layerbound}
Let $G=\SU(2)$, $\lambda=\beta_W/4$, and let the data be those of
Theorem~\ref{thm:factorisation}. Let $W'$ be the set of blocks of
$\Lambda$ at distance at least $s+3$ from both islands, and assume
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $r\le8\cdot10^{-5}$ and $4\cdot10^5c_3(\eta+62r)\le\frac1{195}$,
which holds when $\eta+62r\le6.0\cdot10^{-13}$;
\item $\lambda\ge240\,c_6$, which holds when $\beta_W\ge8.93\cdot10^{17}$;
\item every block outside $\Lambda$ at distance at most two from $W'$ is
good and the constraints of its pairs hold; this is void when $\Lambda$
contains the blocks at distance at most two from $W'$.
\end{enumerate}
Then~\eqref{eq:layerbound} holds with $\mathcal A=120/\lambda=480/
\beta_W$ and every $\alpha\le\alpha_G=2.5\cdot10^{-4}$, uniformly in
$(x,y)\in D_x\times D_y$, in $U^{\mathrm{ext}}$, in $\Lambda$ and in the
width $w$.
\end{theorem}

\begin{proof}
All constants without a name are those of the proofs of
Theorems~\ref{thm:fibrechart} and~\ref{thm:chartdecay} and of
Proposition~\ref{prop:explicitdecay}, at $\vartheta=0$ unless a weight is
written: $\mathcal G=BB^*\ge\frac1{17}$, $\lVert B^*z\rVert_\infty\le0.88
\max_k\lVert z_k\rVert$, $\lVert R_k(X)\rVert\le12c_3\lVert X
\rVert_\infty^2$, the rows of $A-B$ of norm at most $7.35c_3s$,
$Y=B^*(AB^*)^{-1}$ with $\lVert Y\rVert\le11.32$, $\bar P=S-Y(A-B)S$ with
$\lVert\bar P\rVert\le4.80$ and $\lVert\bar P\rVert_{1\to1}\le3.003$,
$x_v=\bar Pv$ and $x_{vv'}=-YD^2c(X)[x_v,x_{v'}]$ with
$\lVert x_{vv'}\rVert_1\le1564.3\,c_3\lvert v\rvert\lvert v'\rvert$. Put
$s'=32r$ for the chart radius.

\emph{Step 1: the background is calm.} Let $U$ be the point of the fibre
whose non-path links in $W'$ are $R(c)$ and whose path links there are
the solutions $\Gamma_k(0)$ of Lemma~\ref{lem:branchbound}. Take a
plaquette $p$ with a vertex in a block of $W'^+$. Its links are based in
blocks at distance at most two from $W'$, which are good, by the sector
event inside $\Lambda$ and by (c) outside it. A plaquette contains at most
two path links, one of each of its directions: a path link $(2y+e_\mu,\mu)$
has exactly one odd coordinate at its base, and two such links of one
direction on one plaquette would have to be opposite sides with bases
differing by $e_\rho$, $\rho\ne\mu$, which gives one of them two odd
coordinates. The plaquette of $R(c)$ at
$p$ is $I$ unless both coordinates of the corner in its plane are odd, and
it is then the coarse plaquette of a good block, so
$\delta(R(c)_p,I)\le\eta$. Replacing the four links one at a time, with
$\delta\le d$ (Lemma~\ref{lem:logbound}), bi-invariance and
$d(\Gamma_k,c_k)\le14r$, gives $\delta(U_p,I)\le\eta+2\cdot14r+2r$. So the
defect $\kappa_0$ of the background satisfies
$\kappa_0+s'\le\eta+62r$, and (a) is the hypothesis
$4\cdot10^5c_3(\kappa_0+s')\le\frac1{195}$ of
Theorem~\ref{thm:fibrechart}(iv) at radius $s'$; by
Proposition~\ref{prop:explicitconstants} it implies $s'\le1/(6000c_3)$,
$\kappa_0+6s'\le10^{-8}$ and $c_3s'\le1.29\cdot10^{-8}$.

\emph{Step 2: the two coordinates.} Let $\rho_1=\frac54r$, which is at
most $10^{-4}$ by (a). For $\zeta$ with every $\lVert\zeta_e\rVert\le
\rho_1$ let $U'$ be the point of the fibre with non-path links
$R_e(c)e^{\zeta_e}$, and $X=\log(U^{-1}U')$ link by link. On the non-path
links $\lVert X_e\rVert\le\rho_1$; on a path link, by
Lemma~\ref{lem:branchbound} at the radii $r$ and $\rho_1$,
$\lVert X_{d_k}\rVert\le14r+14\rho_1=31.5r$. So $t=\lVert X\rVert_\infty
<s'$, and $BX=-R(X)$ with $\lVert R_k(X)\rVert\le12c_3t^2$. With
$z=\mathcal G^{-1}BX$ and $\nu=X-B^*z\in T_U$ we get $\max_k\lVert z_k
\rVert\le204c_3t^2\le8.2\cdot10^{-5}r$ and $\lVert\nu\rVert_\infty\le
t(1+180c_3t)\le31.51r<s'$, and $z$ is the fixed point that defines
$h(\nu)$, so $U'=\Phi(\nu)$ with $\lVert h(\nu)\rVert_\infty\le
7.2\cdot10^{-5}r$. Hence the map $\Psi(\xi)=\xi+g(\xi)$,
$g(\xi)=h(S\xi)$ restricted to the non-path links, which sends the chart
coordinate to the label coordinate, maps a subset of
$\mathrm{Box}_{2r}$ onto $\{\lVert\zeta_e\rVert\le\rho_1\}$; it is
injective there because two chart points with the same non-path links
within $\rho_1$ of $R(c)$ have the same path links by
Lemma~\ref{lem:branchbound}. Its derivative is $1+Dg$ with
$Dg=-Y(A-B)S$ restricted to the non-path links, so
\[
\begin{gathered}
\lVert Dg\rVert\le3.6\cdot10^{-5},\qquad\lVert Dg\rVert_{(0.197)}\le
7.0\cdot10^{-5},\\
\lVert Dg\rVert_{1\to1}\le2.0\cdot10^{-5},
\end{gathered}
\]
from $\lVert S\rVert_{1\to1}\le1+2\cdot8.01(\frac18+260\kappa_0)$, the
rows of $A-B$, and the weighted bounds of
Proposition~\ref{prop:explicitdecay}. Thus $\Psi$ is a diffeomorphism
onto the $\rho_1$-balls, and $J=D\xi=(1+Dg)^{-1}$ has the norms
$j_0=1+3.6\cdot10^{-5}$, $j_\vartheta=1+7.0\cdot10^{-5}$ and
$j_1=1+2.0\cdot10^{-5}$ in the three norms.

\emph{Step 3: the density.} By Theorem~\ref{thm:fibrechart}(iii) and the
proof of Theorem~\ref{thm:chartdecay}, the constrained law on the chart
has density $e^{-\bar H(\xi)}$ in $\xi$. By Step 2 and the change of
variables $\zeta=\Psi(\xi)$, the law conditioned on the label event has
density $e^{-\tilde U}\mathbf 1_{\{\lVert\zeta_e\rVert\le r\}}$ with
\[
\tilde U(\zeta)=\bar H(\xi(\zeta))+\log\det\bigl(1+Dg(\xi(\zeta))\bigr),
\]
smooth on the $\rho_1$-balls. It is the law of
Proposition~\ref{prop:graphlaw}, since the disintegration of a smooth
positive density along a submersion is unique up to a factor constant on
each fibre, and the layer law $\mu_{x,y}$ is this law with the inside
links at distance $s+3$ frozen.

\emph{Step 4: the lower bound on the Hessian.} By the chain rule, with
$a=Jv$ and $M=1+Dg$,
\[
\begin{split}
\partial_v^2\tilde U={}&\operatorname{Hess}_\xi\bar H[a,a]+\bigl\langle
\nabla_\xi\bar H,D^2\xi[v,v]\bigr\rangle\\
&+\operatorname{Tr}\bigl(M^{-1}M''\bigr)-\operatorname{Tr}\bigl((M^{-1}
M')^2\bigr),
\end{split}
\]
where $M'=D^2g[a,\cdot\,]$, $M''=D^3g[a,a,\cdot\,]+D^2g[D^2\xi[v,v],\cdot\,]$
and $D^2\xi[v,v]=-JD^2g[a,a]$. The first term is at least
$(\frac\lambda{30}-c_6)\lvert a\rvert^2$ by
Theorem~\ref{thm:fibrechart}(ii), (iii), since
$\frac1{26}-4\cdot10^5c_3(\kappa_0+s')\ge\frac1{30}$. For the second, the
gradient of $\bar H$ in one link is the sum of $\lambda DQ[x_v]$, the
derivative of the Haar densities and the derivatives of the two
determinants; $\lvert DQ[x_v]\rvert\le12(\kappa_0+6s')\lVert x_v\rVert_1$,
the Haar part is at most $0.84\lVert x_v\rVert_1$, and the determinants
give $\operatorname{Re}\operatorname{Tr}(A^*(AA^*)^{-1}A_v)$ and
$\operatorname{Re}\operatorname{Tr}(\bar P(\bar P^*\bar P)^{-1}\bar P^*
YA_v)$ with $A_v=D^2c(X)[x_v,\cdot\,]$, bounded by $5\lVert A_v\rVert_1$ and
$11.32\lVert A_v\rVert_1$ since $AA^*\ge\frac1{25}$ and the second operator
is $Y$ followed by a projection; and $\lVert A_v\rVert_1\le2\dim G\,c_3
\lVert x_v\rVert_1$ because each row of $D^2c$ has rank at most $\dim G$
and each link enters two rows. So every component of $\nabla_\xi\bar H$
is at most $12\lambda(\kappa_0+6s')\cdot3.003+296.5\,c_3$, and with
$\lVert D^2\xi[v,v]\rVert_1\le j_1j_0^2\cdot1564.3\,c_3\lvert v\rvert^2$ the
second term is at most $(4.35\cdot10^{-3}\lambda+4.64\cdot10^5c_3^2)
\lvert v\rvert^2$. The derivatives of $g$ are those of $X$:
$D^2g[a,\cdot\,]=-YA_a\bar P$ and
\[
\begin{split}
D^3g[a,b,\cdot\,]={}&YA_aYA_b\bar P+YA_bYA_a\bar P\\
&-YD^3c[x_a,x_b,\cdot\,]\bar P-YD^2c[x_{ab},\cdot\,]\bar P,
\end{split}
\]
restricted to the non-path links, and the Hilbert--Schmidt bound
$\lVert A_a\rVert_2^2\le2\dim G\,c_3^2\lVert\bar P\rVert^2\lvert a\rvert^2$
together with $\lvert\operatorname{Tr}(ST)\rvert\le\lVert S\rVert
\lVert T\rVert_1$ and $\lVert ST\rVert_1\le\lVert S\rVert_2\lVert T
\rVert_2$ bounds the two traces term by term by
$(4.07+1.70+0.08+5.10+15.30)\cdot10^5c_3^2\lvert v\rvert^2$. Since
$c_6=6.81\cdot10^5\dim G\,c_3^2$, the part of $\partial_v^2\tilde U$
that does not grow with $\lambda$, beyond the $c_6$ of the first term, is
at most $1.512\,c_6\lvert v\rvert^2$, and by (b)
\[
\begin{split}
\operatorname{Hess}_\zeta\tilde U&\ge\lambda\Bigl(\frac{1/30-1/240}
{(1+3.6\cdot10^{-5})^2}-4.35\cdot10^{-3}-\frac{1.512}{240}\Bigr)\\
&\ge0.0185\,\lambda\ge\frac\lambda{60}.
\end{split}
\]
\emph{Step 5: locality of the Hessian.} The same four terms, with the
vectors $p=wu$, $q=w^{-1}u'$ for $w=e^{\vartheta\varphi}$,
$\vartheta=0.197$, are bounded as in the paragraph ``The Hessian'' of the
proof of Proposition~\ref{prop:explicitdecay}: the weights of $x_p$ and
$x_q$ on the links of one pair cancel up to $e^{2\vartheta}$, the
conjugation of $A_a$ by $w$ costs at most $e^\vartheta$, and the other
factors are bounded in $\lVert\cdot\rVert_{(\vartheta)}$ by
$\bar p\le5.80$, $y\le14.96$ and $j_\vartheta$. With
$\lVert\operatorname{Hess}_\xi\bar H\rVert_{(0.197)}\le2068\lambda$ this
gives
\[
\begin{split}
\lVert\operatorname{Hess}_\zeta\tilde U\rVert_{(0.197)}&\le\lambda\Bigl(
2068\,j_\vartheta^2+9.41\cdot10^{-3}+\frac{5.88}{240}\Bigr)\\
&\le2068.4\,\lambda .
\end{split}
\]
\emph{Step 6: the covariance bound.} The proof of
Theorem~\ref{thm:chartdecay}(ii) now applies word for word with
$\mathrm{Box}_r$ replaced by the product of the $r$-balls in $\zeta$, both
being products of balls in the coordinates in which the Hessian bounds of
Steps 4 and 5 hold, and with the radii of the approximation
$\frac32r,\frac74r,2r$ replaced by $1.1r,1.2r,1.25r$, for which the
convex penalty has Hessian at least $\frac1{22}$ outside $1.1r$.
Lemma~\ref{lem:weightednorms}(ii) gives
$\lVert\operatorname{Re}(\operatorname{Hess}H_n)^w-\operatorname{Hess}
H_n\rVert\le\frac\lambda{120}$ for $\alpha\le0.197(240\cdot2068.4)^{-1/2}
=2.79\cdot10^{-4}$, which contains $\alpha_G$, and the weighted
Helffer--Sjöstrand representation gives the bound with $\mathcal A=2/m=
120/\lambda$. Freezing the inside links at distance $s+3$ restricts the
Hessian to a principal submatrix, which keeps both bounds, and the
argument runs on the free links with the same constants.
\end{proof}

\begin{corollary}[two islands in a good region]\label{cor:twoislands}
Under the hypotheses of Theorems~\ref{thm:factorisation}
and~\ref{thm:layerbound}, with $w\ge2s+8$, every pair of label patterns
with all $Z_{ij}>0$ satisfies
\[
\begin{gathered}
\bigl\lvert\log Z_{11}+\log Z_{00}-\log Z_{10}-\log Z_{01}\bigr\rvert
\le\varDelta,\\
\varDelta=\frac{1920}{\beta_W}\Lambda_2^2r^2\sqrt{n_xn_y}\,
e^{-2\alpha_G(w-2s-8)},
\end{gathered}
\]
the two island labels have conditional covariance at most
$\frac14\tanh(\varDelta/4)$, and every observable of one island and its
collars changes by a factor in $[e^{-\varDelta},e^{\varDelta}]$ when the
label of the other island is flipped. In the normalisation $r=43\rho$,
$\eta=92\rho$ of Theorem~\ref{thm:islandthreshold}, hypothesis (a) of
Theorem~\ref{thm:layerbound} holds for $\rho\le2.17\cdot10^{-16}$, where
the island threshold with the joining distance $2s+8$ is
$\beta^*=1.122\cdot10^{37}$ for $s=1$ and $1.322\cdot10^{37}$ for $s=5$,
and hypothesis (b) holds at every $\beta_W\ge\beta^*$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:layercross} with $\mathcal A=480/\beta_W$ from
Theorem~\ref{thm:layerbound} and $d'=2(w-2s-8)$. For the numbers,
$\eta+62r=(92+62\cdot43)\rho=2758\rho$, and the threshold is the largest
root of the equation of Theorem~\ref{thm:islandthreshold} with
$(4s+17)^4-1$ neighbours, the count for the joining distance $2s+8$,
which makes every layer between two islands of width at least $2s+8$:
$\lvert\log q^*\rvert=32481.7$ for $s=1$ and $38354.1$ for $s=5$.
\end{proof}

\begin{lemma}[the mixed derivatives of the layer action]\label{lem:lambdatwo}
Let $G=\SU(2)$, let the data be those of
Theorem~\ref{thm:factorisation} with $r\le8\cdot10^{-5}$, and let
$\kappa\le10^{-8}$ be such that $\delta(U_p,I)\le\kappa$ on
$D_z\times D_x\times D_y$ for every plaquette $p$ of $S_K$ that contains
the solved path link of a pair one of whose arguments, the non-path
links of its paths, is a $z$-link.
Then
\[
\Lambda_2\le\beta_Wc_W+c_\psi,\qquad c_W\le101.11,\qquad
c_\psi\le4.94\cdot10^6,
\]
with $c_W$ and $c_\psi$ the explicit functions of $r$ and $\kappa$ given
in~\eqref{eq:cwcpsi}. Under hypotheses (a) and (c) of
Theorem~\ref{thm:layerbound} the condition holds with
$\kappa=\eta+30r\le6.0\cdot10^{-13}$, and
\[
\Lambda_2\le99.0001\,\beta_W+4.65\cdot10^6 .
\]
\end{lemma}

\begin{proof}
Norms on $\g$ are Hilbert--Schmidt norms, $\delta(g,h)=\lVert g-h\rVert$
on $\SU(2)$, and the coordinates are the $\zeta_e$ of
Theorem~\ref{thm:factorisation}, $U_e=R_e(c)e^{\zeta_e}$, with the
reconstruction value $R_e(c)=I$ for a link inside a block and
$R_e(c)=c_k$ for a private link of the pair $k$. For a function $f$ of
the coordinates and two coordinates $g\ne g'$ write
$\lVert\partial_g\partial_{g'}f\rVert$ for the supremum of
$\lvert\partial_s\partial_tf(\zeta+sv_g+tw_{g'})\rvert$ at $s=t=0$ over
$v,w\in\g$ of norm one placed at $g$ and $g'$: it is the operator norm of
the $(g,g')$ block of the Hessian.

\emph{Step 1: reduction to row sums.} Let $M=\partial_x\nabla_z\mathcal U$,
with blocks $M_{ef}$ for $z$-links $e$ and $x$-links $f$. For vectors $u$
on the $z$-links and $v$ on the $x$-links,
$\lvert\ip u{Mv}\rvert\le\sum_{e,f}\lVert M_{ef}\rVert\lVert u_e\rVert
\lVert v_f\rVert$, and the Cauchy--Schwarz inequality gives
$\lVert M\rVert\le\max\{\max_e\sum_f\lVert M_{ef}\rVert,\max_f\sum_e
\lVert M_{ef}\rVert\}$. A term $-\log j(\zeta_e)$ of $\psi$ depends on
one coordinate, so $M_{ef}$ is the sum of the blocks of the Wilson terms
$\beta_WW_p$, $W_p=1-\frac12\ReTr U_p$, of $S_K$ and of the terms
$-\log J_k=\log\det(1-DF_k)$ of $\psi$, $J_k$ the inverse Jacobian of
Proposition~\ref{prop:graphlaw} and $DF_k$ the differential in $X$ of the
map $F$ of Lemma~\ref{lem:branchbound} at the fixed point, that depend on
$e$ and on $f$. It therefore suffices to prove that for every $x$- or
$z$-coordinate $g$
\[
R_g=\sum_{g'}\sum_\tau\lVert\partial_g\partial_{g'}\tau\rVert\le
\beta_Wc_W+c_\psi ,
\]
$g'$ running over the coordinates of the other class ($z$ if $g$ is an
$x$-coordinate, $x$ if $g$ is a $z$-coordinate) and $\tau$ over the
Wilson terms and the Jacobians that depend on $g$ and $g'$; the bound for
$\partial_y\nabla_z\mathcal U$ is the mirror statement.

\emph{Step 2: the geometry.} (i) Every link lies in six plaquettes.
(ii) The solved path link $\Gamma_k$ of $k=(y,\mu)$ is a function of the
$21$ non-path links of the fourteen paths of nonzero offset
(Lemma~\ref{lem:branchbound}), its \emph{arguments}: the seven non-path
private links, each in two of these paths, and the fourteen links of
direction $\mu$ in $B(y)$ and $B(y+e_\mu)$ other than $(2y,\mu)$ and
$(2y+2e_\mu,\mu)$, each in one path, the tree links among them being
fixed at $I$. A path of $k$ consists of links of direction $\mu$, so a
non-path private link is an argument of its own pair only, and a link of
direction $\mu$ inside $B(y)$ of the two pairs $(y,\mu)$ and
$(y-e_\mu,\mu)$. Let $K(g)$ be the set of solved pairs having $g$ as an
argument and $n_g$ the number of paths of each containing $g$: $n_g=2$,
$\lvert K(g)\rvert\le1$ for a private link, $n_g=1$,
$\lvert K(g)\rvert\le2$ for an inside link.
(iii) Let $\ell=(a,\mu)$, $a=2y+e_\mu$, be a path link and $\nu\ne\mu$. The
plaquette at $a$ in the plane $\{\mu,\nu\}$ has the further links
$(a,\nu)$, of offset $e_\mu$, inside $B(y)$; $(a+e_\mu,\nu)$, based at
the root $2y+2e_\mu$, a tree link; and $(a+e_\nu,\mu)$, of offset
$e_\mu+e_\nu$, a non-path private link of $(y,\mu)$. The plaquette at
$a-e_\nu$ has the further links $(a-e_\nu,\mu)$ and $(a-e_\nu,\nu)$, both
based at $2(y-e_\nu)+e_\mu+e_\nu$ and so non-path private links of
$(y-e_\nu,\mu)$ and $(y-e_\nu,\nu)$, and $(a+e_\mu-e_\nu,\nu)=
(2(y+e_\mu-e_\nu)+e_\nu,\nu)$, the path link of $(y+e_\mu-e_\nu,\nu)$.
Hence each of the six plaquettes of a path link carries at most two
non-path links, exactly three of them, those at $a-e_\nu$, carry a
second path link, and no plaquette carries three path links.
(iv) By (iii) a non-path link lies on a plaquette with a path link only
if it is an inside link $(2y+e_\mu,\nu)$ with $\nu<\mu$, the only other
case $\nu>\mu$ being a tree link, or a private link of offset
$e_\mu+e_\nu$ and direction $\mu$ or $\nu$. The first lies on one such
plaquette, the one at $2y+e_\mu$ in the plane $\{\mu,\nu\}$, with one path
link. The second, $(b,\mu)$ with $b=2y+e_\mu+e_\nu$, plays the role of
$(a+e_\nu,\mu)$ for $a=2y+e_\mu$, on a plaquette with one path link, and
the roles of $(a-e_\nu,\mu)$ for $a=2(y+e_\nu)+e_\mu$ and of
$(a-e_\mu,\mu)$ for $a=2(y+e_\mu)+e_\nu$, which are one plaquette, the
one at $b$ in the plane $\{\mu,\nu\}$, with two path links. So the six
plaquettes of a non-path link carry at most three path links in all.

\emph{Step 3: one Wilson term.} Let $V_1,\dots,V_4$ be smooth functions
of $(s,t)$ with values in $\SU(2)$, $P=V_1V_2V_3V_4$, and
$a_i=\lVert\partial_sV_i\rVert$, $b_i=\lVert\partial_tV_i\rVert$,
$c_i=\lVert\partial_s\partial_tV_i\rVert$. Then
\begin{equation}\label{eq:wilsonmixed}
\bigl\lvert\partial_s\partial_t\tfrac12\ReTr P\bigr\rvert\le\tfrac12
\Bigl(\sum_ia_i\Bigr)\Bigl(\sum_jb_j\Bigr)+\tfrac12\,\delta(P,I)
\sum_ic_i .
\end{equation}
Indeed $\partial_s\partial_tP$ is the sum of the products with
$\partial_sV_i$ and $\partial_tV_j$ in two places $i\ne j$, whose traces
have modulus at most $a_ib_j$ by $\lvert\Tr(AB)\rvert\le\lVert A\rVert
\lVert B\rVert$ and unitarity of the other factors, and of the products
with $\partial_s\partial_tV_i$ in place $i$, whose trace is
$\Tr(\tilde P_iQ_i)$ with $Q_i=V_i^{-1}\partial_s\partial_tV_i$ and
$\tilde P_i$ a conjugate of $P$. Differentiating $V_i^*V_i=I$ twice gives
$Q_i+Q_i^*=-(\partial_sV_i)^*\partial_tV_i-(\partial_tV_i)^*\partial_sV_i$,
so $\lvert\ReTr Q_i\rvert\le a_ib_i$, and $\lvert\Tr((\tilde P_i-I)Q_i)
\rvert\le\delta(P,I)c_i$. The orientation of a link does not change
$a_i,b_i,c_i$.

\emph{Step 4: first derivatives.} For $W\in\g$ the map
$\operatorname{ad}W$ is skew for the trace form, with eigenvalues $0$ and
$\pm i\theta$, $\theta=\sqrt2\lVert W\rVert$: in a basis diagonalising
$W=\operatorname{diag}(i\varphi,-i\varphi)$, $\lVert W\rVert=\sqrt2\varphi$,
it multiplies the off-diagonal entries by $\pm2i\varphi$. A power series
$f(\operatorname{ad}W)$ is therefore normal with norm $\max\{\lvert f(0)
\rvert,\lvert f(\pm i\theta)\rvert\}$. For
$\varpi(u)=(1-e^{-u})/u$ one has $\varpi(i\theta)=e^{-i\theta/2}
\frac{\sin(\theta/2)}{\theta/2}$, so with $m(\theta)=\frac{\theta/2}
{\sin(\theta/2)}$, increasing on $(0,2\pi)$,
\begin{gather*}
\lVert\varpi(\operatorname{ad}W)\rVert=1,\quad
\lVert\varpi(\operatorname{ad}W)^{-1}\rVert=m(\theta),\\
\lVert e^{\operatorname{ad}W}-1\rVert\le\theta,\quad
\lVert\varpi(\operatorname{ad}W)-1\rVert\le1-\tfrac1{m(\theta)}+
\tfrac\theta2,\\
\lVert\varpi(\operatorname{ad}W)^{-1}-1\rVert\le m(\theta)-1+m(\theta)
\tfrac\theta2 .
\end{gather*}
The derivative of the exponential is $\frac d{dt}e^{W(t)}=e^{W}\varpi(
\operatorname{ad}W)W'$. Hence a non-path link has
$\lVert\partial_gU_g[v]\rVert=\lVert\varpi(\operatorname{ad}\zeta_g)v\rVert
\le\lVert v\rVert$. Let $k=(y,\mu)$ be solved, $\Gamma_k=c_ke^X$. For a
path $x$ of nonzero offset, $c_k^{-1}P_x=e^{\alpha_x}e^{\beta_x}$, where
$(\alpha_x,\beta_x)$ is $(\operatorname{Ad}(c_k^{-1})\zeta_u,\zeta_q)$
when $P_x=uq$ with $u$ inside $B(y)$ and $q$ private, and
$(\zeta_q,\zeta_{u'})$ when $P_x=qu'$ with $u'$ inside $B(y+e_\mu)$, a
tree link contributing $0$; so $\lVert\alpha_x\rVert,\lVert\beta_x\rVert
\le r$. Put $Z_x=\log(e^{-X}e^{\alpha_x}e^{\beta_x})$; by
Lemma~\ref{lem:branchbound}, $\lVert X\rVert\le14r$ and $\lVert Z_x\rVert
\le16r$. With $Y=e^{Z_x}$ and $Y^{-1}\partial Y=\varpi(\operatorname{ad}
Z_x)\partial Z_x$,
\begin{align*}
\partial_XZ_x[h]&=-T_xh,\\
T_x&=\varpi(\operatorname{ad}Z_x)^{-1}
\operatorname{Ad}(e^{-\beta_x}e^{-\alpha_x})\,\varpi(-\operatorname{ad}X),\\
\partial_{\beta}Z_x[w]&=\varpi(\operatorname{ad}Z_x)^{-1}\varpi(
\operatorname{ad}\beta_x)w,\\
\partial_{\alpha}Z_x[v]&=\varpi(\operatorname{ad}Z_x)^{-1}
\operatorname{Ad}(e^{-\beta_x})\varpi(\operatorname{ad}\alpha_x)v .
\end{align*}
With $\theta_Z=16\sqrt2r$, $\theta_X=14\sqrt2r$, $m_1=m(\theta_Z)$, the
last two have norm at most $m_1$, and writing $T_x-1$ as
$(\varpi(\operatorname{ad}Z_x)^{-1}-1)\operatorname{Ad}(\cdot)
\varpi(\cdot)+(\operatorname{Ad}(\cdot)-1)\varpi(\cdot)+(\varpi(-\operatorname{ad}
X)-1)$,
\[
\lVert T_x-1\rVert\le\varepsilon_T=m_1-1+m_1\tfrac{\theta_Z}2+2\sqrt2r
+1-\tfrac1{m(\theta_X)}+\tfrac{\theta_X}2 .
\]
Since $F=-\frac1{16}\sum_xZ_x$ over the fourteen paths, $1-DF_k=\frac18
-\frac1{16}\sum_x(T_x-1)$, so $1-DF_k$ is invertible with
\[
\lVert(1-DF_k)^{-1}\rVert\le\mathsf m=\frac8{1-7\varepsilon_T},
\]
and $\det(1-DF_k)>0$, every eigenvalue of $8(1-DF_k)$ lying within
$7\varepsilon_T<1$ of $1$. The implicit function theorem gives
$\partial_gX=(1-DF_k)^{-1}\partial_gF$ and $\lVert\partial_gF\rVert\le
n_gm_1/16$, and $\lVert\partial_g\Gamma_k[v]\rVert=\lVert e^X\varpi(
\operatorname{ad}X)\partial_gX[v]\rVert\le\lVert\partial_gX[v]\rVert$, so
\[
\lVert\partial_g\Gamma_k\rVert\le\lVert\partial_gX\rVert\le\gamma_g=
\frac{n_gm_1}{2(1-7\varepsilon_T)} :
\]
$\gamma_g=\gamma$ for a private link and $\gamma_g=\frac\gamma2$ for an
inside link, with $\gamma=m_1/(1-7\varepsilon_T)$. In both cases
$\gamma_g\lvert K(g)\rvert\le\gamma$, and the sum of $\gamma_{g'}$ over
the arguments of one pair is at most $7\gamma+14\frac\gamma2=14\gamma$.

\emph{Step 5: higher derivatives.} Let $G(X,\alpha,\beta)=
\log(e^{-X}e^\alpha e^\beta)$ for $X,\alpha,\beta\in\g\otimes\C$ with
$\lVert X\rVert+\lVert\alpha\rVert+\lVert\beta\rVert\le\sigma=\frac12$.
The Hilbert--Schmidt norm is submultiplicative, so
$\lVert e^{-X}e^\alpha e^\beta-I\rVert\le e^\sigma-1<1$, the logarithmic
series converges, $G$ is holomorphic and agrees with the principal
logarithm at real arguments, and $\lVert G\rVert\le M_G=-\log(2-e^{1/2})$.
At a real point with $\lVert X\rVert+\lVert\alpha\rVert+\lVert\beta
\rVert\le16r$ and for unit vectors $v_1,\dots,v_j$ of $\g$ placed in any
of the three slots, $t\mapsto G(\cdot+\sum_it_iv_i)$ is holomorphic on the
polydisc $\lvert t_i\rvert\le\rho_j=(\frac12-16r)/j$, and the Cauchy
estimates give
\[
\lVert D^jG[v_1,\dots,v_j]\rVert\le B_j=M_G\rho_j^{-j}\qquad(j=2,3).
\]
For $g,g'$ arguments of $k$ let $s_{gg'}\le1$ be the number of paths
containing both. Differentiating $X=F(X,\zeta)$ twice and using
$\lVert D_X^2F\rVert\le\frac{14}{16}B_2$,
$\lVert D_XD_gF\rVert\le\frac{n_g}{16}B_2$,
$\lVert D_gD_{g'}F\rVert\le\frac{s_{gg'}}{16}B_2$,
\begin{align*}
\lVert\partial_g\partial_{g'}X\rVert&\le\frac{\mathsf mB_2}{16}
\bigl(14\gamma_g\gamma_{g'}+n_{g'}\gamma_g+n_g\gamma_{g'}+s_{gg'}\bigr)\\
&\le X_2=\frac{\mathsf mB_2}{16}(14\gamma^2+4\gamma+1).
\end{align*}
The second differential of $\exp$ at $X$ has norm at most
$e^{\lVert X\rVert}$ (each of the $n(n-1)$ terms of the second
derivative of $X^n/n!$ has norm at most $\lVert X\rVert^{n-2}$), so
$\lVert\partial_g\partial_{g'}\Gamma_k\rVert\le C_2=e^{14r}\gamma^2+X_2$.
For $\mathcal M=1-DF_k$, the chain rule and the same bounds with $B_3$
for the third derivatives of $F$ give
\begin{gather*}
\lVert\partial_g\mathcal M\rVert\le M_1=\frac{B_2}{16}(14\gamma+2),\\
\lVert\partial_g\partial_{g'}\mathcal M\rVert\le M_2=\frac{B_3}{16}
(14\gamma^2+4\gamma+1)+\frac{14}{16}B_2X_2 ,
\end{gather*}
the terms of $\partial_g\partial_{g'}\mathcal M$ being
$D_X^3F[\partial_gX,\partial_{g'}X]$, $D_X^2D_{g'}F[\partial_gX]$,
$D_X^2D_gF[\partial_{g'}X]$, $D_X^2F[\partial_g\partial_{g'}X]$ and
$D_XD_gD_{g'}F$.

\emph{Step 6: the Wilson terms.} For a plaquette $p$ and a coordinate
$g$ let $A_g(p)$ be the sum over the links of $p$ of the bounds of Step 4
for their derivatives in $g$: $A_g(p)=\mathbf 1_{g\in p}+\gamma_g\,
\#\{k\in K(g):\Gamma_k\in p\}$. By~\eqref{eq:wilsonmixed},
$\lVert\partial_g\partial_{g'}W_p\rVert\le\frac12A_g(p)A_{g'}(p)+\frac12
\delta(U_p,I)C_{gg'}(p)$, with $C_{gg'}(p)\le C_2$ times the number of
solved path links of $p$ with both $g$ and $g'$ as arguments. Put
$S_g(p)=\sum_{g'\ne g}A_{g'}(p)$. A non-path link contributes at most one
to $S_g(p)$ and a solved path link at most $14\gamma$ (Step 4), so
$S_g(p)\le N+14\gamma\Pi$ with $N$ the number of non-path links of $p$
other than $g$ and $\Pi$ the number of path links of $p$. If $g\in p$
then $N+\Pi\le3$ and $S_g(p)\le3+14\gamma\Pi$, and by Step 2(iv) the sum
over the six plaquettes of $g$ is at most $18+42\gamma$. If
$\Gamma_k\in p$ then $N\le2$ and $\Pi\le2$, with $\Pi=2$ on three of the
six plaquettes of $\Gamma_k$ (Step 2(iii)), so the sum over them is at
most $12+14\gamma(6+3)=12+126\gamma$. Hence
\begin{align*}
\sum_p A_g(p)S_g(p)&\le18+42\gamma+\gamma_g\lvert K(g)\rvert
(12+126\gamma)\\
&\le18+54\gamma+126\gamma^2 .
\end{align*}
The sum of the first part over all $g'\ne g$ bounds its sum over the
other class. The second part of~\eqref{eq:wilsonmixed} enters only
through a solved path link $\Gamma_k\in p$ with $g$ and $g'$ among its
arguments; one of $g,g'$ is a $z$-coordinate, so $k$ has a $z$-link among
its arguments and the hypothesis gives $\delta(U_p,I)\le\kappa$. There are at most
$\lvert K(g)\rvert\le2$ such pairs, six plaquettes for each and twenty
coordinates $g'$, so this part adds at most $\frac12\kappa\cdot240\,C_2$.
The Wilson terms contribute at most $\beta_Wc_W$ to $R_g$.

\emph{Step 7: the Jacobians.} The term $\log\det\mathcal M$ of a solved
pair depends on $g$ only if $k\in K(g)$, and on $g'\ne g$ only if $g'$ is
one of the other twenty arguments. With $\lvert\Tr A\rvert\le3\lVert A
\rVert$ on $\g$ and $\lVert\mathcal M^{-1}\rVert\le\mathsf m$,
\begin{multline*}
\bigl\lvert\partial_g\partial_{g'}\log\det\mathcal M\bigr\rvert=
\bigl\lvert\Tr(\mathcal M^{-1}\partial_g\partial_{g'}\mathcal M)\\
-\Tr(\mathcal M^{-1}\partial_{g'}\mathcal M\,\mathcal M^{-1}\partial_g
\mathcal M)\bigr\rvert\le L=3\mathsf mM_2+3\mathsf m^2M_1^2,
\end{multline*}
and the Jacobians contribute at most $c_\psi=2\cdot20\cdot L$ to $R_g$.
Together,
\begin{equation}\label{eq:cwcpsi}
c_W=9+27\gamma+63\gamma^2+120\kappa C_2,\qquad c_\psi=40L .
\end{equation}

\emph{Step 8: the numbers.} Since $\sin x\ge x-x^3/6$, $m(\theta)\le
(1-\theta^2/24)^{-1}$ and $1-1/m(\theta)\le\theta^2/24$; the series of
$e^{1/2}$, whose tail after the term $k=8$ is at most twice its first term,
gives $e^{1/2}\le1.6487213$ and $M_G\le1.046176$; and $e^{14r}\le
(1-14r)^{-1}$ in $C_2$. Every constant of Steps 3 to 7 increases with $r$,
and $c_W$ with $\kappa$, so it suffices to take $r$ and $\kappa$ at their
largest values; each bound below is computed from the rounded bounds before
it, with $\sqrt2\le1.4142136$. At $r=8\cdot10^{-5}$: $\theta_Z\le1.8102\cdot
10^{-3}$, $\theta_X\le1.5840\cdot10^{-3}$, $m_1\le1+1.4\cdot10^{-7}$,
$1-1/m(\theta_X)\le1.046\cdot10^{-7}$, $\varepsilon_T\le1.924\cdot10^{-3}$,
$\mathsf m\le8.110$, $\gamma\le1.01366$, $B_2\le16.825$, $B_3\le227.72$,
$14\gamma^2+4\gamma+1\le19.44$, $X_2\le165.8$, $C_2\le166.9$, $M_1\le17.03$,
$M_2\le2718$ and $L\le1.234\cdot10^5$; so for $r\le8\cdot10^{-5}$ and
$\kappa\le10^{-8}$, $c_W\le101.11$ and $c_\psi\le4.94\cdot10^6$. Under
hypothesis (a) of Theorem~\ref{thm:layerbound}, $62r\le6.0\cdot10^{-13}$, so
$r\le9.68\cdot10^{-15}$, and the same chain gives $m_1\le1+10^{-26}$,
$\varepsilon_T\le2.328\cdot10^{-13}$, $\gamma\le1+1.7\cdot10^{-12}$,
$\mathsf m\le8(1+1.7\cdot10^{-12})$, $B_2\le16.73882$, $B_3\le225.975$,
$14\gamma^2+4\gamma+1\le19+10^{-10}$, $X_2\le159.019$, $C_2\le160.02$,
$M_1\le16.7389$, $M_2\le2597.5$, $L\le1.1614\cdot10^5$, and
$9+27\gamma+63\gamma^2\le99+4\cdot10^{-10}$. For the condition on
$\kappa$, let $k=(y,\mu)$ be solved with a $z$-link among its arguments.
A $z$-link is based in a block of $W'$, so $y$ or $y+e_\mu$ lies in $W'$,
and by Step 2(iii) the links of a plaquette $p$ through $\Gamma_k$ are
based in blocks at distance at most one from $B(y)$, hence at distance at
most two from $W'$; they are $\Gamma_k$, non-path links, a tree link, and
possibly the path link of $k'=(y+e_\mu-e_\nu,\nu)$, both of whose blocks
are at distance at most two from $W'$. These blocks are good, by the
sector event inside $\Lambda$, since they lie at distance at least $s+1$
from both islands, and by (c) outside it, so every non-path link of $p$
is within $r$ of its reconstruction value. The path link of $k'$ is within
$14r$ of $c_{k'}$: if $k'$ is based in $\Lambda$ it is solved, since a
pair based at distance at most $s+1$ from an island has its path link in
$L_a\cup p_a$ or $L_b\cup p_b$ and its plaquettes are not $K$-factors, and
otherwise Lemma~\ref{lem:branchbound} applies by (c). Step 1 of the proof
of Theorem~\ref{thm:layerbound} gives $\delta(R(c)_p,I)\le\eta$ for these
plaquettes, and replacing the links one at a time with bi-invariance and
$\delta\le d$ (Lemma~\ref{lem:logbound}) gives
$\delta(U_p,I)\le\eta+2\cdot14r+2r=\eta+30r\le6.0\cdot10^{-13}$. Hence
$120\kappa C_2\le1.2\cdot10^{-8}$, $c_W\le99.0001$ and $c_\psi\le40L\le
4.65\cdot10^6$.
\end{proof}

With Lemma~\ref{lem:lambdatwo}, $\Lambda_2^2\le\beta_W^2(c_W+c_\psi/
\beta_W)^2$ and the bound of Corollary~\ref{cor:twoislands} becomes
\[
\varDelta\le1920\,\beta_W\Bigl(c_W+\frac{c_\psi}{\beta_W}\Bigr)^2r^2
\sqrt{n_xn_y}\,e^{-2\alpha_G(w-2s-8)},
\]
which grows linearly in $\beta_W$; at
$\beta_W=1.13\cdot10^{37}$, just above $\beta^*$, $s=1$ and $r=43\rho$,
$\rho=2.17\cdot10^{-16}$, where $\beta_Wr^2=9.84\cdot10^8$, and for
islands of one block, $n_x=n_y=45(544+1776)+17\cdot4160=175120$, it reads
$\varDelta\le3.25\cdot10^{21}e^{-2\alpha_G(w-10)}$. This is not small at
the threshold: the bound is at most one exactly when $w\ge99072$, at
fixed $r$ every factor $e$ in $\beta_W/\beta^*$ adds $1/(2\alpha_G)=2000$
to this width, and islands of
$\lvert I_a\rvert$ and $\lvert I_b\rvert$ blocks, for which
$N_d\le\lvert I_a\rvert((2d+1)^4-(2d-1)^4)$, add at most
$1000\log(\lvert I_a\rvert\lvert I_b\rvert)$.

The covariance therefore decays exponentially in the width of the good
layer (Figure~\ref{fig:layer}), at the rate of the chart, with the amplitude of
Lemma~\ref{lem:lambdatwo}, which is below one at the threshold only
across good layers about $10^5$ blocks wide. If further bad blocks lie in $\Lambda$ at
distance at least $s+4$ from both islands, the factorisation of
Theorem~\ref{thm:factorisation} through $K$ still holds as an identity of
measures, with the constraints of the bad pairs of the layer kept as hard
factors inside $K$, but $\mu_{x,y}$ is then no longer a good-window law,
and the cross-ratio of $K$ is the comparison for the remaining islands:
the corollary is the inductive step for two islands, and
Sec.~\ref{ssec:manyislands} keeps those constraints out of the layer and
performs the induction.

\begin{figure*}[t]
\centering
\begin{minipage}[c]{0.56\textwidth}
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x={(0.62cm,0cm)},y={(0.31cm,0.22cm)},z={(0cm,0.62cm)},>={Stealth[length=1.6mm]}]
\foreach \i in {0,...,17} \foreach \j in {0,...,5} {
  \pgfmathsetmacro{\isl}{(\i<=2) || (\i>=15) ? 1 : 0}
  \pgfmathsetmacro{\col}{((\i>=3 && \i<=5) || (\i>=12 && \i<=14)) ? 1 : 0}
  \ifnum\isl=1 \def\fc{red!55}\else\ifnum\col=1 \def\fc{yellow!40}\else\def\fc{green!25}\fi\fi
  \fill[\fc] (\i,\j,0) -- (\i+1,\j,0) -- (\i+1,\j+1,0) -- (\i,\j+1,0) -- cycle;
  \draw[gray!55,line width=0.2pt] (\i,\j,0) -- (\i+1,\j,0) -- (\i+1,\j+1,0) -- (\i,\j+1,0) -- cycle;}
\foreach \i in {0,...,17} {
  \pgfmathsetmacro{\isl}{(\i<=2) || (\i>=15) ? 1 : 0}
  \pgfmathsetmacro{\col}{((\i>=3 && \i<=5) || (\i>=12 && \i<=14)) ? 1 : 0}
  \ifnum\isl=1 \def\fc{red!70}\else\ifnum\col=1 \def\fc{yellow!60}\else\def\fc{green!40}\fi\fi
  \fill[\fc] (\i,0,0) -- (\i+1,0,0) -- (\i+1,0,-1.2) -- (\i,0,-1.2) -- cycle;
  \draw[gray!55,line width=0.2pt] (\i,0,0) -- (\i+1,0,0) -- (\i+1,0,-1.2) -- (\i,0,-1.2) -- cycle;}
\draw[thick] (0,0,-1.2) -- (18,0,-1.2) -- (18,0,0) -- (18,6,0) -- (0,6,0) -- (0,0,0) -- cycle;
\node[white] at (1.5,0,-0.6) {\scriptsize island $a$};
\node[white] at (16.5,0,-0.6) {\scriptsize island $b$};
\node[yellow!30!black] at (4.5,0,-0.6) {\scriptsize frozen};
\node[yellow!30!black] at (13.5,0,-0.6) {\scriptsize frozen};
\node[green!30!black] at (9,0,-0.6) {\scriptsize layer $D_z$, law $\mu_{x,y}$};
\draw[->,thick,orange!80!black] (1.5,3,0.2) .. controls (5,3,3.2) and (13,3,3.2) .. node[pos=0.5,above] {\footnotesize cross-ratio $\varDelta$ of $K(x,y)$} (16.5,3,0.2);
\draw[<->,thick,yellow!40!black] (3,6,0.35) -- (6,6,0.35) node[midway,above] {\scriptsize $s{+}3$};
\draw[<->,thick,yellow!40!black] (12,6,0.35) -- (15,6,0.35) node[midway,above] {\scriptsize $s{+}3$};
\draw[<->,thick,blue!60!black] (3,0,-1.8) -- (15,0,-1.8) node[midway,below] {\footnotesize width $w\ge2s+8$};
\draw[<->,thick,orange!80!black] (6,0,-2.9) -- (12,0,-2.9) node[midway,below] {\footnotesize coarse distance $w-2s-7$};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[c]{0.4\textwidth}
\centering
\begin{tikzpicture}[x=0.42cm,y=0.9cm]
\draw[->] (0,0) -- (10.6,0) node[right] {\footnotesize $w$};
\draw[->] (0,0) -- (0,3.5);
\foreach \x/\l in {0/0,2/2000,4/4000,6/6000,8/8000,10/10^4}
  \draw (\x,0) -- (\x,-0.08) node[below] {\scriptsize $\l$};
\foreach \y/\l in {0/0,0.8/0.25,1.6/0.5,2.4/0.75,3.2/1}
  \draw (0,\y) -- (-0.12,\y) node[left] {\scriptsize $\l$};
\draw[thick,orange!80!black,domain=0:10,samples=60] plot (\x,{3.2*exp(-0.5*\x)});
\node[above right,orange!70!black] at (1.6,2.1) {\footnotesize $e^{-2\alpha_G(w-2s-8)}$};
\end{tikzpicture}
\end{minipage}
\caption{Left: two bad islands at the ends of a slab, the frozen collars
of width $s+3$ beside them, and the good layer between them, on which the
layer law $\mu_{x,y}$ obeys the chart bound in the label coordinates
(Theorem~\ref{thm:layerbound}). The cross-ratio $\varDelta$ of the kernel
of Theorem~\ref{thm:factorisation} compares the two islands through the
layer. Right: the factor $e^{-2\alpha_G(w-2s-8)}$ of
Corollary~\ref{cor:twoislands} at $\alpha_G=2.5\cdot10^{-4}$; the
amplitude in front of it is $1920\Lambda_2^2r^2\sqrt{n_xn_y}/\beta_W$, of
order $10^{-34}\Lambda_2^2r^2\sqrt{n_xn_y}$ at the threshold
$\beta_W=\beta^*$.}
\label{fig:layer}
\end{figure*}

\subsection{Many islands}\label{ssec:manyislands}

The paragraph after Corollary~\ref{cor:twoislands} leaves the case in which
the layer between two islands contains further islands. If the constraints
of those islands are kept inside the kernel, the law of the layer carries
hard constraints and branches, and Theorem~\ref{thm:layerbound} does not
apply to it. This subsection keeps them out of the layer. Every island
receives its own collar, the integral over the island and its collar
becomes a positive measure on the collar coordinates of that island, as
$a_i$ and $b_j$ in Theorem~\ref{thm:factorisation}, and the layer between
all the islands is a good window. The kernel of two islands is then a
mixture, over the collar coordinates of the others, of good-window
kernels. A mixture of kernels with small cross-ratios can have a large
one, and Proposition~\ref{prop:hiddenbit} is such a mixture over one bit.\footnote{The cross-ratio $Z_{11}Z_{00}/(Z_{10}Z_{01})$ of the four
weights with the two islands in their two patterns measures how much the
pattern of one island changes the odds of the pattern of the other: it is
one exactly when the two islands are independent. A mixture of independent
pairs need not be independent: if a hidden switch raises the chance of both
patterns at once, the two islands are correlated however weakly each one
depends on the switch.}
Theorem~\ref{thm:manyislands} bounds the additional cross-ratio by the
product of the sensitivities of the two islands to the collars of the
others, with no condition on the other islands, and by a sum over chains
of islands under a Dobrushin condition on them.\footnote{Dobrushin's
condition asks that the conditional law of each island move by less than a
fixed fraction $\theta<1$ in total when the islands around it are changed;
an influence then fades by the factor $\theta$ at each island it passes
through, and the sum over chains converges.} The measures of the other
islands enter only through their positivity.

\emph{The data.} The data are those of Sec.~\ref{ssec:factorisation} with
the following changes. Let $\mathcal I=\{a,b\}\cup\mathcal Q$ be a finite
index set and $I_u\subset\Lambda$, $u\in\mathcal I$, pairwise disjoint sets
of blocks with
\[
w_{uv}=\dist(I_u,I_v)-1\ge2s+7\qquad(u\ne v),
\]
which holds for distinct islands formed with the joining distance $2s+7$ of
the paragraph after Theorem~\ref{thm:factorisation}, and with $w_{uv}\ge
2s+8$ for the joining distance $2s+8$ of Corollary~\ref{cor:twoislands}.
Every block of $\Lambda\setminus\bigcup_uI_u$ is good; on $I_a$ two patterns
$\omega_a^0,\omega_a^1$ are prescribed, on $I_b$ two patterns
$\omega_b^0,\omega_b^1$, and on each $I_q$, $q\in\mathcal Q$, one pattern
$\omega_q$. The sector $(i,j)$ is the event that the labels of $\Lambda$ are
these, with $\omega_a^i$ on $I_a$ and $\omega_b^j$ on $I_b$, and its weight
$Z_{ij}$ is defined as in Sec.~\ref{ssec:factorisation}. With
$d_u(y)=\dist(y,I_u)$, form for every $u\in\mathcal I$ the classes $L_u$,
$p_u$, $x_u$ of Sec.~\ref{ssec:factorisation}, with $d_a$ replaced by $d_u$,
let $z$ be every other non-path active link based in $\Lambda$, and solve
the path link of every pair based at $d_u\ge s+2$ for every $u$. A link at
$d_u\le s+3$ has $d_v\ge w_{uv}+1-(s+3)\ge s+5$ for $v\ne u$, so the classes
are disjoint, and every block at $d_u\in\{s+1,s+2,s+3\}$ is good in all
four sectors. Let $D_u$ be the product of the $r$-balls in the coordinates
$\zeta_e$ of $x_u$ and $D_z$ that of $z$, let $n_u=45(N^u_{s+1}+N^u_{s+2})+
17N^u_{s+3}$, with $N^u_d$ the number of blocks of $\Lambda$ at $d_u=d$, be
the number of $x_u$-links, let $\Lambda_2$ be the largest operator norm of
$\partial_{x_u}\nabla_z\mathcal U$ over $u\in\mathcal I$ and over
$D_z\times\prod_uD_u$, and put
\[
\varDelta_{uv}=\frac{1920}{\beta_W}\Lambda_2^2r^2\sqrt{n_un_v}\,
e^{-2\alpha_G(w_{uv}-2s-8)_+}\qquad(u\ne v),
\]
the quantity $\varDelta$ of Corollary~\ref{cor:twoislands} for the pair
$I_u,I_v$ when $w_{uv}\ge2s+8$.

\begin{lemma}[many islands, one kernel]\label{lem:manykernel}
Let $s\ge1$ and $r\le10^{-4}$. There are finite positive measures $a_i$ on
$D_a$, $b_j$ on $D_b$, $i,j\in\{0,1\}$, and $\gamma_q$ on $D_q$,
$q\in\mathcal Q$, and a smooth function $\tilde K:\prod_{u\in\mathcal I}D_u
\to(0,\infty)$ with
\[
Z_{ij}=\int\tilde K(x)\,a_i(dx_a)\,b_j(dx_b)\prod_{q\in\mathcal Q}
\gamma_q(dx_q)\qquad(i,j\in\{0,1\}),
\]
such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\tilde K$ and every $\gamma_q$ are the same in all four sectors;
$a_i$ depends on $\omega_a^i$, $c$, $\beta_W$, $U^{\mathrm{ext}}$ only, and
likewise $b_j$;
\item $\tilde K(x)=\int_{D_z}e^{-\mathcal U(z;x)}dz$ with $\mathcal U=
\beta_WS_K+\psi$ as in Theorem~\ref{thm:factorisation}(iv), smooth on a
neighbourhood of $D_z\times\prod_uD_u$; no term of $\mathcal U$ depends on
coordinates of $x_u$ and of $x_v$ for $u\ne v$, and $\nabla_z\partial_{x_u}
\mathcal U$ is supported on the $z$-links based at $d_u\le s+4$;
\item for $u\ne v$ the supports of $\nabla_z\partial_{x_u}\mathcal U$ and
$\nabla_z\partial_{x_v}\mathcal U$ are at fine distance at least
$d'_{uv}=2(w_{uv}-2s-8)_+$ between link midpoints.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof of Theorem~\ref{thm:factorisation} treats each island through
its own distance function, and runs with one class per island. Steps~1
and~2 are unchanged, a pair being solved when it is based at distance at
least $s+2$ from every island; its non-path links are then based at
distance at least $s+1$ from every island, in good blocks. In Step~3 call a
factor a $u$-factor if it depends on a coordinate of $L_u\cup p_u$, and
assign the factors depending on $x_u$ alone to $u$. A $u$-factor depends
only on $L_u$, $p_u$, $x_u$ and $U^{\mathrm{ext}}$, through links at
$d_u\le s+2$, which have $d_v\ge w_{uv}+1-(s+2)\ge s+6$ for every $v\ne u$;
so no factor is a $u$-factor and a $v$-factor, and the product $\Phi_K$ of
the remaining factors, the $K$-factors, does not depend on the sector,
which changes only the indicators of $I_a$ and $I_b$. The indicators of the
bad blocks of $I_q$ involve links at $d_q\le1\le s$ and are $q$-factors.
Step~4 with one bracket for each island gives the identity, with
$\gamma_q(dx_q)$ the integral of the product of the $q$-factors over $L_q$
and $p_q$ times $\prod_{e\in x_q}j\,d\zeta_e$ on $D_q$, and $a_i$, $b_j$,
$\tilde K$ as there; this is (i). Step~5 gives the first clause of (ii).
Step~6 is a statement about one island at a time, so it gives the support
of $\nabla_z\partial_{x_u}\mathcal U$, and a $K$-term depending on $x_u$
and on $x_v$ would contain a link at $d_u\le s+3$ and a link at $d_v\le
s+3$ in blocks at distance at most one, so that $w_{uv}+1\le2s+7$, which
is excluded. The two supports are at coarse distance at least
$w_{uv}+1-2(s+4)=w_{uv}-2s-7$, and links based in blocks at coarse
distance $D\ge1$ have midpoints at fine distance at least $2D-2$; this is
(iii) for $w_{uv}\ge2s+8$, and (iii) is trivial for $w_{uv}=2s+7$.
\end{proof}

\begin{lemma}[the layer between many islands]\label{lem:manylayer}
In addition, assume hypotheses (a)--(c) of Theorem~\ref{thm:layerbound},
with $W'$ the set of blocks of $\Lambda$ at distance at least $s+3$ from
every island. Then for every $x\in\prod_uD_u$ the law $\mu_x=e^{-\mathcal U
(z;x)}dz/\tilde K(x)$ on $D_z$ satisfies~\eqref{eq:layerbound} with
$\mathcal A=480/\beta_W$ and $\alpha=\alpha_G$, and for $u\ne v$ and vectors
$h_u$, $h_v$ in the coordinates of $x_u$ and $x_v$,
\[
\bigl\lvert\partial_{h_u}\partial_{h_v}\log\tilde K(x)\bigr\rvert\le
\frac{480}{\beta_W}\Lambda_2^2\lVert h_u\rVert\lVert h_v\rVert
e^{-2\alpha_G(w_{uv}-2s-8)_+}.
\]
In particular the logarithm of the cross-ratio of $\tilde K$ in
$(x_u,x_v)$, between two points of $D_u$ and two points of $D_v$ with the
other arguments fixed, has modulus at most $\varDelta_{uv}$.
\end{lemma}

\begin{proof}
The law $\mu_x$ is the law of Proposition~\ref{prop:graphlaw} for the
window $W'$ in the coordinates of the labels, with the inside links of the
blocks at distance $s+3$ from some island frozen and the exterior given by
$x$ and $U^{\mathrm{ext}}$, by the identification in the paragraph on the
layer law after Theorem~\ref{thm:factorisation}, which uses only that the
$z$-links are the free non-path links of $W'$ and that the solved pairs are
those of Lemma~\ref{lem:manykernel}. The proof of
Theorem~\ref{thm:layerbound} uses the islands only in Step~1, through the
goodness of the blocks at distance at most two from $W'$; these are at
distance at least $s+1$ from every island, hence good in all sectors inside
$\Lambda$ and good by (c) outside it. Steps~2 to~6 concern the window $W'$
and are uniform in its exterior, and freezing the inside links at distance
$s+3$ from any island restricts the Hessian to a principal submatrix. So
\eqref{eq:layerbound} holds with the stated constants. For the derivative,
Lemma~\ref{lem:connected} on the fixed domain $D_z$ gives
$\partial_{h_u}\partial_{h_v}\log\tilde K=-\E_{\mu_x}[\partial_{h_u}
\partial_{h_v}\mathcal U]+\Cov_{\mu_x}(\partial_{h_u}\mathcal U,
\partial_{h_v}\mathcal U)$, and the first term vanishes by
Lemma~\ref{lem:manykernel}(ii). As in the proof of
Proposition~\ref{prop:layercross}, apply~\eqref{eq:layerbound} with
$\varphi(e)=-\dist(e,\operatorname{supp}\nabla_z\partial_{h_u}\mathcal U)$,
which vanishes on that support and is at most $-d'_{uv}$ on the support of
$\nabla_z\partial_{h_v}\mathcal U$ by Lemma~\ref{lem:manykernel}(iii), with
$\lVert\nabla_z\partial_{h_u}\mathcal U\rVert\le\Lambda_2\lVert h_u\rVert$
and $\lVert\nabla_z\partial_{h_v}\mathcal U\rVert\le\Lambda_2\lVert h_v
\rVert$ pointwise. For the cross-ratio, $D_u$ and $D_v$ are convex, the
logarithm of the cross-ratio is the integral of the mixed derivative over
the unit square, and two points of $D_u$ differ by at most $2r\sqrt{n_u}$.
\end{proof}

The other islands now enter only through the measures $\gamma_q$, and the
kernel of $a$ and $b$ is $K(x_a,x_b)=\int\tilde K(x)\prod_q\gamma_q(dx_q)$,
an integral against the probability law on $\prod_qD_q$ proportional to
$\tilde K(x_a,x_b,\cdot\,)\prod_q\gamma_q$. The next lemma bounds the
covariances of that law in terms of the cross-ratios of its density alone.

\begin{lemma}[covariances over the islands]\label{lem:islandcov}
Let $\mathcal Q$ be finite, $X_q$ compact metric spaces, $\gamma_q$ nonzero
finite Borel measures on $X_q$, $X=\prod_qX_q$, $k:X\to(0,\infty)$
continuous, and $P=k\prod_q\gamma_q/\int k\prod_q\gamma_q$. For $\xi\in X$
and $\eta_q\in X_q$ let $\xi^{\eta_q}$ be $\xi$ with its $q$-coordinate
replaced by $\eta_q$. For $q\ne q'$ let $\kappa_{qq'}$ bound
$\lvert\log k(\xi^{\eta_q\eta_{q'}})+\log k(\xi)-\log k(\xi^{\eta_q})-\log
k(\xi^{\eta_{q'}})\rvert$ for all $\xi,\eta_q,\eta_{q'}$, let $C_{qq'}=
\tanh(\kappa_{qq'}/4)$ and $C_{qq}=0$, and for continuous $f$ on $X$ let
$\delta_q(f)=\sup\{\lvert f(\xi^{\eta_q})-f(\xi)\rvert\}$. Then for
continuous $f,g$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\lvert\Cov_P(f,g)\rvert\le\frac14\sum_q\delta_q(f)\sum_q\delta_q(g)$;
\item if $\sum_{q'}C_{qq'}\le\theta<1$ for every $q$, then $D=\sum_{n\ge0}
C^n$ converges and
\[
\lvert\Cov_P(f,g)\rvert\le\frac14\sum_{q,q'}\delta_q(f)\,D_{qq'}\,
\delta_{q'}(g);
\]
\item if $\ell$ is a pseudometric on $\mathcal Q$, $\lambda\ge0$ and
$\sum_{q'}C_{qq'}e^{\lambda\ell(q,q')}\le\theta<1$ for every $q$, then
$0\le D_{qq'}\le e^{-\lambda\ell(q,q')}/(1-\theta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Conditional laws.} The law
\[
P_q(d\eta\mid\xi)=\frac{k(\xi^\eta)\,\gamma_q(d\eta)}{\int k(\xi^{\eta'})
\,\gamma_q(d\eta')}
\]
on $X_q$ depends on $\xi$ through $\xi_{-q}$ only, its density with respect
to $\gamma_q$ is continuous in $(\eta,\xi)$, and $P$ is invariant under
resampling the $q$-coordinate from it.

\emph{Tilts.} Let $\mu$ be a probability measure and $\mu'=h\mu/\mu(h)$
with $h$ measurable and $0<\inf h\le\sup h\le e^\kappa\inf h$. For a Borel
set $E$ with $0<\mu(E)<1$ the odds of $E$ under $\mu'$ and under $\mu$ have
the ratio $\frac{\mu(h\mathbf 1_E)/\mu(E)}{\mu(h\mathbf 1_{E^c})/\mu(E^c)}
\in[e^{-\kappa},e^\kappa]$, so the logistic bound in the proof of
Corollary~\ref{cor:twolabels} gives $\lvert\mu'(E)-\mu(E)\rvert\le\tanh
(\kappa/4)$, and $\mu'(E)=\mu(E)$ when $\mu(E)\in\{0,1\}$. Hence
$\lVert\mu'-\mu\rVert_{\mathrm{TV}}\le\tanh(\kappa/4)$. If $\xi$ and $\xi'$
differ only in the coordinate $q'\ne q$, the density of $P_q(\cdot\mid\xi')$
with respect to $P_q(\cdot\mid\xi)$ is proportional to
$k(\xi'^{\eta})/k(\xi^\eta)$, whose logarithm oscillates in $\eta$ by at
most $\kappa_{qq'}$, so $\lVert P_q(\cdot\mid\xi)-P_q(\cdot\mid\xi')\rVert_
{\mathrm{TV}}\le C_{qq'}$.

\emph{Comparison.} Let $g$ be continuous, $t\in\R$, and $P^t=e^{tg}P/
P(e^{tg})$, again of the form of the lemma; its conditional law at $q$ is
the tilt of $P_q(\cdot\mid\xi)$ by $e^{tg(\xi^\eta)}$, so $b_q=\sup_\xi
\lVert P^t_q(\cdot\mid\xi)-P_q(\cdot\mid\xi)\rVert_{\mathrm{TV}}\le\tanh
(\lvert t\rvert\delta_q(g)/4)$. The couplings of $P$ and $P^t$ form a
weakly compact set (Lemma~\ref{lem:minimiser}), and $\Psi(\pi)=\sum_q
\varrho_q(\pi)$, $\varrho_q(\pi)=\pi\{\xi_q\ne\xi'_q\}$, is weakly lower
semicontinuous, since $\{\xi_q\ne\xi'_q\}$ is open; let $\pi$ minimise it.
For $q\in\mathcal Q$ replace $(\xi_q,\xi'_q)$ by a sample of the maximal
coupling of $P_q(\cdot\mid\xi)$ and $P^t_q(\cdot\mid\xi')$, which, with
$p,p'$ the two densities with respect to $\gamma_q$ and $m=\int\min\{p,p'\}
d\gamma_q$, draws $\eta=\eta'$ from $\min\{p,p'\}\gamma_q/m$ with probability
$m$ and otherwise, when $m<1$, $\eta$ and $\eta'$ independently from $(p-\min\{p,p'\})
\gamma_q/(1-m)$ and $(p'-\min\{p,p'\})\gamma_q/(1-m)$; it is measurable in
$(\xi,\xi')$ by the continuity of the densities, and it gives
$\{\eta\ne\eta'\}$ probability at most $1-m=\lVert P_q(\cdot\mid\xi)-P^t_q
(\cdot\mid\xi')\rVert_{\mathrm{TV}}$. Both marginals are invariant, so the
result $\pi^{(q)}$ is again a coupling; it changes only $\varrho_q$, and
changing the coordinates of $\xi_{-q}$ to those of $\xi'_{-q}$ one at a
time,
\[
\varrho_q(\pi^{(q)})\le\E_\pi\sum_{q'}C_{qq'}\mathbf 1_{\xi_{q'}\ne
\xi'_{q'}}+b_q=\sum_{q'}C_{qq'}\varrho_{q'}(\pi)+b_q .
\]
By minimality $\varrho_q(\pi)\le\varrho_q(\pi^{(q)})$, which is the argument
of Lemma~\ref{lem:minimality} for the discrete metric, so $\varrho\le
C\varrho+b$ componentwise. Under the hypothesis of (ii), $C^n\mathbf 1\le\theta^n
\mathbf 1$ and $\varrho\le\mathbf 1$, so iterating gives $\varrho\le
\sum_{k<n}C^kb+\theta^n\mathbf 1$ and, as $n\to\infty$, $\varrho\le Db$.
Changing the coordinates one at a time,
\[
\begin{split}
\lvert P^t(f)-P(f)\rvert&=\bigl\lvert\E_\pi[f(\xi')-f(\xi)]\bigr\rvert\\
&\le\sum_q\delta_q(f)\varrho_q(\pi)\le\sum_{q,q'}\delta_q(f)D_{qq'}b_{q'} .
\end{split}
\]
\emph{Covariances.} The functions $f$ and $g$ are bounded, so the
derivative of $P^t(f)$ at $t=0$ is $\Cov_P(f,g)$, and $b_{q'}\le\lvert t
\rvert\delta_{q'}(g)/4$; dividing by $\lvert t\rvert$ and letting $t\to0$
gives (ii). For (i),
$\lvert\Cov_P(f,g)\rvert\le(\Var_Pf\,\Var_Pg)^{1/2}$, a variance is at most
a quarter of the squared oscillation, and changing the coordinates one at
a time bounds the oscillation of $f$ by $\sum_q\delta_q(f)$; the bound on
the variance is Popoviciu's inequality~\cite{Pop35}. Part (ii) is
F\"ollmer's covariance estimate~\cite{Fol82} under Dobrushin's
condition~\cite{Dob68,Dob70}, with the coefficients $C_{qq'}$ read off
from the cross-ratios of $k$. For (iii), by
induction $(C^n)_{qq'}\le\theta^ne^{-\lambda\ell(q,q')}$: the case $n=0$ is
$\ell(q,q)=0$, and $(C^{n+1})_{qq'}=\sum_kC_{qk}(C^n)_{kq'}\le\theta^ne^{-
\lambda\ell(q,q')}\sum_kC_{qk}e^{\lambda\ell(q,k)}$ by the triangle
inequality; summing over $n$ gives the bound, and the hypothesis of (iii)
contains that of (ii).
\end{proof}

\begin{theorem}[many islands]\label{thm:manyislands}
Let $s\ge1$, let the data be those above, assume hypotheses (a)--(c) of
Theorem~\ref{thm:layerbound} with $W'$ as in Lemma~\ref{lem:manylayer}, and
suppose $Z_{ij}>0$ for $i,j\in\{0,1\}$. Put $S_u=\sum_{q\in\mathcal Q}
\varDelta_{uq}$ for $u\in\{a,b\}$, let $C$ be the $\mathcal Q\times\mathcal Q$
matrix with $C_{qq}=0$ and $C_{qq'}=\tanh(\varDelta_{qq'}/4)$, and let
\[
\varDelta_*=\varDelta_{ab}+\frac14\,S_aS_b ;
\]
when $\sum_{q'}C_{qq'}<1$ for every $q$, let instead, with $D=\sum_{n\ge0}C^n$,
\[
\varDelta_*=\varDelta_{ab}+\frac14\min\Bigl\{S_aS_b,\ \sum_{q,q'\in
\mathcal Q}\varDelta_{aq}D_{qq'}\varDelta_{q'b}\Bigr\}.
\]
Then
\[
\bigl\lvert\log Z_{11}+\log Z_{00}-\log Z_{10}-\log Z_{01}\bigr\rvert\le
\varDelta_* ,
\]
the two island labels, the pattern of $I_a$ among $\omega_a^0,\omega_a^1$
and that of $I_b$ among $\omega_b^0,\omega_b^1$, have conditional covariance at most
$\frac14\tanh(\varDelta_*/4)$ given the labels of all other blocks of
$\Lambda$, the coarse field and $U^{\mathrm{ext}}$, and for every bounded
measurable $F\ge0$ of the links of $L_a\cup p_a\cup x_a$,
\[
e^{-\varDelta_*}\le\frac{\E_{i1}[F]}{\E_{i0}[F]}\le e^{\varDelta_*}
\qquad(i=0,1)
\]
whenever the four expectations are positive. For $\mathcal Q=\emptyset$,
$\varDelta_*=\varDelta_{ab}$, which for $w_{ab}\ge2s+8$ is the bound of
Corollary~\ref{cor:twoislands}.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:manykernel}, $Z_{ij}=\iint K\,da_i\,db_j$ with $K(x_a,x_b)
=\int\tilde K(x)\prod_q\gamma_q(dx_q)$; $Z_{ij}>0$ forces every
$\gamma_q\ne0$, and $K$ is smooth and positive on $D_a\times D_b$. Fix
$x_a^0,x_a^1\in D_a$, $x_b^0,x_b^1\in D_b$, and let $x_a(\vartheta)=x_a^0+
\vartheta(x_a^1-x_a^0)$, $x_b(\varphi)$ likewise, which stay in the convex
sets $D_a$, $D_b$. The logarithm of the cross-ratio of $K$ at these points
is $\int_0^1\!\int_0^1\partial_\vartheta\partial_\varphi\log K\,d\vartheta\,
d\varphi$. With $P$ the law on $\prod_qD_q$ proportional to $\tilde K(x_a
(\vartheta),x_b(\varphi),\cdot\,)\prod_q\gamma_q$, differentiation under
the integral sign gives
\[
\partial_\vartheta\partial_\varphi\log K=\E_P\bigl[\partial_\vartheta
\partial_\varphi\log\tilde K\bigr]+\Cov_P\bigl(\partial_\vartheta\log
\tilde K,\partial_\varphi\log\tilde K\bigr).
\]
By Lemma~\ref{lem:manylayer} with $h_a=x_a^1-x_a^0$, $h_b=x_b^1-x_b^0$, the
first term has modulus at most $\varDelta_{ab}$. Apply
Lemma~\ref{lem:islandcov} with $X_q=D_q$, $k=\tilde K(x_a(\vartheta),
x_b(\varphi),\cdot\,)$, $f=\partial_\vartheta\log\tilde K$ and $g=
\partial_\varphi\log\tilde K$. Changing $x_q$ along the segment between two
points of $D_q$ and integrating the mixed derivative of
Lemma~\ref{lem:manylayer} for the pair $(a,q)$ gives $\delta_q(f)\le
\varDelta_{aq}$, likewise $\delta_q(g)\le\varDelta_{bq}$, and the last
statement of Lemma~\ref{lem:manylayer} for the pair $(q,q')$ shows that
$\kappa_{qq'}=\varDelta_{qq'}$ is admissible, so the matrix of
Lemma~\ref{lem:islandcov} is $C$. Parts (i) and (ii) of that lemma bound the covariance by
$\varDelta_*-\varDelta_{ab}$, uniformly in $(\vartheta,\varphi)$. So the
cross-ratio of $K$ is at most $e^{\varDelta_*}$ and at least
$e^{-\varDelta_*}$ on $D_a\times D_b$, and Lemma~\ref{lem:kernel} gives the
first bound. The joint law of the two labels given the others is
$Z_{ij}/\sum Z$, so Corollary~\ref{cor:twolabels} gives the second. For the
third, $F\Phi_a^i$ is a product of $a$-factors, so the identity holds with
$Fa_i$ in place of $a_i$ and the same $K$ and $b_j$, and
Lemma~\ref{lem:kernel} applied to $Fa_i$, $a_i$ and $b_1$, $b_0$ gives it,
since $Z(Fa_i,b_j)/Z(a_i,b_j)=\E_{ij}[F]$.
\end{proof}

The first form of $\varDelta_*$ needs nothing of the other islands: their
hard constraints, branches and masses are integrated in the $\gamma_q$ and
never compared. Its mediated term $\frac14S_aS_b$ does not decay with
$w_{ab}$ when other islands lie near both $I_a$ and $I_b$, since it treats
every collar coordinate as able to reach every other. The second form
keeps the interaction between the islands, through the matrix $C$, and
under a weighted form of the Dobrushin condition
$\sum_{q'}\tanh(\varDelta_{qq'}/4)<1$ it decays along chains of islands.

\begin{corollary}[decay along chains of islands]\label{cor:islandchains}
Under the hypotheses of Theorem~\ref{thm:manyislands}, let $\ell$ be the
pseudometric on $\mathcal I$ given by the least value of $\sum_i(w_{u_iu_{i+1}}
-2s-8)_+$ over the chains $u=u_0,u_1,\dots,u_k=v$ in $\mathcal I$, let
$0\le\vartheta\le1$, and suppose
\[
\theta=\max_{q\in\mathcal Q}\sum_{q'\in\mathcal Q\setminus\{q\}}\tanh
\frac{\varDelta_{qq'}}4\,e^{2\vartheta\alpha_G\ell(q,q')}<1 .
\]
Then
\[
\begin{gathered}
\varDelta_*\le\varDelta_{ab}+\frac{e^{-2\vartheta\alpha_G\ell(a,b)}}
{4(1-\theta)}\,T_aT_b ,\qquad T_u=\sum_{q\in\mathcal Q}\varDelta_{uq}
e^{2\vartheta\alpha_G\ell(u,q)},\\
T_u\le\frac{1920}{\beta_W}\Lambda_2^2r^2\sqrt{n_u}\sum_{q\in\mathcal Q}
\sqrt{n_q}\,e^{-2(1-\vartheta)\alpha_G(w_{uq}-2s-8)_+}.
\end{gathered}
\]
\end{corollary}

\begin{proof}
$\ell$ is a pseudometric since it is a least sum over chains, and
$\ell(u,v)\le(w_{uv}-2s-8)_+$. Lemma~\ref{lem:islandcov}(iii) on $\mathcal Q$
with $\lambda=2\vartheta\alpha_G$ gives $D_{qq'}\le e^{-\lambda\ell(q,q')}
/(1-\theta)$ and the hypothesis of the second form of $\varDelta_*$, and
$-\ell(q,q')\le-\ell(a,b)+\ell(a,q)+\ell(q',b)$ gives the first bound. The
second is $\ell(u,q)\le(w_{uq}-2s-8)_+$ in each term.
\end{proof}

A chain crosses each island at no cost in $\ell$: an island is a set on
which nothing is known, and the corollary charges only the good layers
between consecutive islands of the chain. With $\vartheta=0$ the
hypothesis is the Dobrushin condition $\sum_{q'}C_{qq'}\le\theta<1$.

The sums $S_u$ and $T_u$ are sums over the islands near $I_u$, and the
rarity of Theorem~\ref{thm:islandthreshold} controls them in the mean. For
a bad block $y$ let $\lvert I(y)\rvert$ be the number of blocks of its
island, and $\lvert I(y)\rvert=0$ for a good block.

\begin{proposition}[the island sums in the mean]\label{prop:islandmass}
Form the islands with the joining distance $2s+8$, so that $w_{uv}\ge2s+8$
for distinct islands, let $N_s=(4s+17)^4-1$ be the number of neighbours of
a block, $\varGamma\ge1$, and $\beta_W\ge\beta^*(\rho,s,\varGamma)$ of
Theorem~\ref{thm:islandthreshold}(iii) with $N_s$ neighbours. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every block $y$, $\E_{\mu_L}\lvert I(y)\rvert\le2\varGamma(2
\varGamma-1)^{-2}N_s^{-2}$;
\item for every set $J$ of blocks of the torus and every $\kappa>0$,
\[
\E_{\mu_L}\sum_{y\notin J}\lvert I(y)\rvert e^{-\kappa\dist(J,y)}\le
\frac{2\varGamma}{(2\varGamma-1)^2N_s^2}\,\lvert J\rvert\,\sigma(\kappa),
\]
where, with $x=e^{-\kappa}$,
\[
\sigma(\kappa)=\sum_{y\in\Z^4}e^{-\kappa\lVert y\rVert_\infty}=1+\frac{64x
(1+4x+x^2)}{(1-x)^4}+\frac{16x}{(1-x)^2};
\]
\item in the setting of Theorem~\ref{thm:manyislands}, when every $I_q$,
$q\in\mathcal Q$, is an island, with $B'=\bigcup_qI_q$,
$0\le\vartheta\le1$ and $\kappa=2(1-\vartheta)\alpha_G$,
\[
\begin{split}
T_u\le{}&\frac{1920}{\beta_W}\Lambda_2^2r^2\sqrt{45\,n_u}\,(2s+7)^2
e^{\kappa(2s+9)}\\
&\times\sum_{y\in B'}\lvert I(y)\rvert e^{-\kappa\dist(I_u,y)} .
\end{split}
\]
\end{enumerate}
At $\kappa=2\alpha_G=5\cdot10^{-4}$, $\sigma(\kappa)\le6.151\cdot10^{15}$,
and at $\varGamma=1$ the bound of (ii) is at most $3.253\cdot10^5\lvert J\rvert$
for $s=1$ and $3.503\cdot10^3\lvert J\rvert$ for $s=5$.
\end{proposition}

\begin{proof}
(i) The island paragraph of the proof of Theorem~\ref{thm:islandthreshold}
gives $\mu_L\{\lvert I(y)\rvert=n\}\le N_s^{2(n-1)}A^{n/H}$, and its proof
of (iii) gives $\varGamma N_s^2A^{1/H}\le\frac12$ at $\beta_W\ge\beta^*(\rho,
s,\varGamma)$, so $\mu_L\{\lvert I(y)\rvert=n\}\le N_s^{-2}(2\varGamma)^{-n}$
and $\E\lvert I(y)\rvert\le N_s^{-2}\sum_nn(2\varGamma)^{-n}=2\varGamma(2
\varGamma-1)^{-2}N_s^{-2}$. (ii) By linearity it suffices that
$\sum_ye^{-\kappa\dist(J,y)}\le\lvert J\rvert\sigma(\kappa)$; since
$e^{-\kappa\dist(J,y)}\le\sum_{z\in J}e^{-\kappa\dist(z,y)}$, it suffices
that $\sum_ye^{-\kappa\dist(z,y)}\le\sigma(\kappa)$ on the torus, which
holds because each block of the torus has a preimage in $\Z^4$ at
$\ell^\infty$ distance $\dist(z,y)$ from a preimage of $z$, distinct blocks
having distinct preimages. The closed form counts the $(2k+1)^4-(2k-1)^4=
64k^3+16k$ points of $\Z^4$ at distance $k\ge1$ and sums $\sum kx^k$ and
$\sum k^3x^k$. (iii) In the second bound of
Corollary~\ref{cor:islandchains}, $n_q\le45(2s+7)^4\lvert I_q\rvert$, since
every $x_q$-link is based in a block at distance at most $s+3$ from $I_q$,
so $\sqrt{n_q}\le\sqrt{45}(2s+7)^2\lvert I_q\rvert$; and $(w_{uq}-2s-8)_+
\ge\dist(I_u,I_q)-2s-9$, while $\lvert I_q\rvert e^{-\kappa\dist(I_u,I_q)}$
is the term of $\sum_{y\in I_q}\lvert I(y)\rvert e^{-\kappa\dist(I_u,y)}$ at
a block of $I_q$ nearest to $I_u$. For the numbers, $x\le1$ and $1-x\ge
\kappa-\kappa^2/2$ give $\sigma(\kappa)\le1+384(\kappa-\kappa^2/2)^{-4}+16
(\kappa-\kappa^2/2)^{-2}\le6.151\cdot10^{15}$ at $\kappa=5\cdot10^{-4}$, and
$N_1=21^4-1=194480$, $N_5=37^4-1=1874160$, so that $2\cdot6.151\cdot10^{15}/
N_1^2\le3.253\cdot10^5$ and $2\cdot6.151\cdot10^{15}/N_5^2\le3.503\cdot10^3$.
\end{proof}

The proposition is annealed: it bounds the mean of the island sums under
$\mu_L$ for a fixed set $J$, while Theorem~\ref{thm:manyislands} is a
statement given all the labels, and it says nothing about the law of the
islands near $I_u$ given that $I_u$ is an island. At $\varGamma=1$ its
bound exceeds one, because the weighted volume $\sigma(2\alpha_G)=6.1\cdot
10^{15}$ of the decay length $1/(2\alpha_G)=2000$ blocks of
Theorem~\ref{thm:layerbound} exceeds $N_s^2$; for $\varGamma\ge2$ the bound of (ii) is at most $\lvert J\rvert
\sigma(\kappa)/(\varGamma N_s^2)$, and Theorem~\ref{thm:islandthreshold}(iii)
reaches every $\varGamma$ at the coupling $\beta^*(\rho,s,\varGamma)$.

With Theorem~\ref{thm:manyislands} the comparison of item (ii) of
Sec.~\ref{ssec:remains} holds with any number of islands, given the labels
of all of them: the cross-ratio of two islands is at most $\varDelta_*$,
explicit in the two-island quantities $\varDelta_{uv}$ of
Corollary~\ref{cor:twoislands}, and the observables of one island change
by a factor in $[e^{-\varDelta_*},e^{\varDelta_*}]$ under a flip of the
other. The prefactor $\Lambda_2$ is bounded by Lemma~\ref{lem:lambdatwo},
whose proof uses only the plaquettes at one collar and applies to each
island $I_u$ when $r\le8\cdot10^{-5}$. Two things remain. The Dobrushin condition of the second form
and the smallness of $S_u$ or $T_u$ are conditions on the configuration of
the islands, which Proposition~\ref{prop:islandmass} controls only in the
mean. And the covariance of the two labels with the other labels averaged
out differs from the conditional covariance by the covariance of the
conditional probabilities of the two labels given the others, which is the
term of Proposition~\ref{prop:hiddenbit} and is not bounded here.

The first of them, the smallness of the island sums together with the
Dobrushin condition, holds in every window of bounded size
outside an event whose probability is at most the size of the window times
the product of two rarities: that of one bad block and that of a second bad
block or island. Two facts give this. The bound of
Proposition~\ref{prop:islandmass}(i) charges an island of $n$ blocks the
factor $A^{n/H}$, while Lemma~\ref{lem:coverage} gives $A^{\lceil n/H
\rceil}$, which is $A$ for $n\le H$; with the ceiling, the mean mass of the
island of a block is at most $G_0$ below, about $H$ times the rarity of
one bad block, instead of $2N_s^{-2}$. And two bad
blocks at distance at least six have disjoint witness boxes, so that two
islands near each other cost the product of two rarities. For two islands
$I_u\ne I_v$ of the torus, formed with the joining distance $2s+8$, put
\begin{gather*}
\bar n_u=45\,\bigl\lvert\{y:\dist(y,I_u)\le s+3\}\bigr\rvert,\\
\bar\Lambda_2=99.0001\,\beta_W+4.65\cdot10^6,\\
\bar\varDelta_{uv}=\frac{1920}{\beta_W}\bar\Lambda_2^2r^2\sqrt{\bar n_u
\bar n_v}\,e^{-2\alpha_G(w_{uv}-2s-8)},
\end{gather*}
and, for $0\le\vartheta<1$, $\bar T_u=\sum_v\bar\varDelta_{uv}e^{2\vartheta
\alpha_G(w_{uv}-2s-8)}$, the sum over all islands $I_v\ne I_u$ of the
torus. These are functions of the labels alone. In the setting of
Theorem~\ref{thm:manyislands}, when the sets $I_u$ are islands,
$n_u\le\bar n_u$, Lemma~\ref{lem:lambdatwo}, applied to each island as
above, gives $\Lambda_2\le\bar\Lambda_2$, and $\ell(u,v)\le w_{uv}-2s-8$;
hence $\varDelta_{uv}\le\bar\varDelta_{uv}$, and $S_u\le\bar T_u$ and
$T_u\le\bar T_u$ for the $T_u$ of Corollary~\ref{cor:islandchains} with
the same $\vartheta$. Write $W^{+t}$ for the set of blocks at distance at
most $t$ from a set $W$ of blocks.

\begin{theorem}[the island sums in a window]\label{thm:islandwindow}
Let $G=\SU(2)$, $s\ge1$, $2758\rho\le6.0\cdot10^{-13}$, $r=43\rho$,
$\eta=92\rho$, form the islands of the torus with the joining distance
$2s+8$, and let $N_s=(4s+17)^4-1$. Let $\beta^*$ be the largest solution
of the equation of Theorem~\ref{thm:islandthreshold} with $N_s$ in place of
$\varDelta$, $\log q^*=-H(\log2+2\log N_s)-\log(eMH)$ its right side, $C_0$ that of
Lemma~\ref{lem:wilsonZ},
$\beta_W\ge\beta^*$, and
\[
G_0=H\Bigl(Mq^*+\frac{A^*2^{-H}}{1-2^{-H}}\Bigr),\qquad A^*=eMHq^*.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every block $y$, $\E_{\mu_L}\lvert I(y)\rvert\le G_0$, and
Proposition~\ref{prop:islandmass}(ii) holds at $\varGamma=1$ with
$2\varGamma(2\varGamma-1)^{-2}N_s^{-2}$ replaced by $G_0$.
\item Let $0\le\vartheta<1$, $\kappa=2(1-\vartheta)\alpha_G$, let $R\ge
2s+13$ be an integer, $\sigma>0$, $W$ a set of blocks,
\begin{gather*}
c_2=\frac{1920}{\beta^*}\bar\Lambda_2(\beta^*)^2r^2\cdot45(2s+12)^2
(2s+7)^2e^{\kappa(2s+14)},\\
\tau=\min\bigl\{\sigma(\kappa),\,e^{-\kappa R/2}\sigma(\kappa/2)\bigr\},
\end{gather*}
with $\bar\Lambda_2(\beta^*)$ the value of $\bar\Lambda_2$ at $\beta_W=
\beta^*$ and $\sigma(\cdot)$ as in Proposition~\ref{prop:islandmass}.
Outside an event of $\mu_L$-probability at most
\[
\epsilon=\lvert W\rvert\,Mq^*\Bigl(11^4(2R+1)^4Mq^*+\frac{c_2G_0\tau}
\sigma\Bigr),
\]
every island $I_u$ meeting $W$ has $\ell^\infty$ diameter at most $5$,
hence at most $6^4$ blocks, lies at distance more than $R$ from every other
island, and satisfies $\bar T_u\le\sigma$.
\item Outside the same event, in the setting of
Theorem~\ref{thm:manyislands} with $I_a$, $I_b$ and every $I_q$ islands
meeting $W$: $S_a,S_b\le\sigma$ and $\varDelta_*\le\varDelta_{ab}+\frac14
\sigma^2\le\sigma+\frac14\sigma^2$; if $\sigma<4$, the weighted Dobrushin
condition of Corollary~\ref{cor:islandchains} holds with $\theta\le\sigma/4$,
and
\[
\varDelta_*\le\varDelta_{ab}+\frac{e^{-2\vartheta\alpha_G\ell(a,b)}\sigma^2}
{4-\sigma}\le\sigma+\frac{\sigma^2}{4-\sigma}.
\]
\end{enumerate}
At $\rho=2.17\cdot10^{-16}$ and $s=1$: $\beta^*\in[1.1220,1.1221]\cdot10^{37}$,
$\lvert\log q^*\rvert=32481.67$, $Mq^*\le10^{-14102.4}$, the bound $A$ of
Theorem~\ref{thm:islandthreshold}(i) is at most $10^{-14098.8}$,
$G_0\le10^{-14099.3}$, and the bound of (i) for
Proposition~\ref{prop:islandmass}(ii) at $\kappa=2\alpha_G$ is
$G_0\sigma(2\alpha_G)\lvert J\rvert\le10^{-14083.5}\lvert J\rvert$, in place of
$3.253\cdot10^5\lvert J\rvert$. For $\vartheta=0$, $c_2\le10^{22.13}$; with
$R=15$, $\epsilon\le\lvert W\rvert(10^{-28194}+10^{-28163.8}/\sigma)$, and
with $R=2\cdot10^8$, $\epsilon\le10^{-28166}\lvert W\rvert$ for every
$\sigma\in[10^{-1000},4)$; for $\vartheta=\frac12$ and $R=4\cdot10^8$,
$\epsilon\le10^{-28165}\lvert W\rvert$ on the same range. At $s=5$:
$\beta^*\in[1.3216,1.3217]\cdot10^{37}$, $Mq^*\le10^{-16652.7}$, $G_0\le
10^{-16649.6}$, and with $\vartheta=0$, $R=2\cdot10^8$,
$\epsilon\le10^{-33267}\lvert W\rvert$ for $\sigma\in[10^{-1000},4)$.
\end{theorem}

\begin{proof}
Write $p=q_\rho(\beta_W)$ and $B$ for the set of bad blocks, and let $Q_y$
be the set of unit cubes with corner at $\ell^\infty$ distance at most five
from $2y$. By the witness paragraph of the proof of
Theorem~\ref{thm:islandthreshold}, which applies since $\rho\le10^{-8}$, a
bad block $y$ has a cube of $Q_y$ on which the event of
Theorem~\ref{thm:defects} holds; $\lvert Q_y\rvert\le M$, and a cube lies
in at most $H$ of the sets $Q_y$. For a set $S$ of blocks put
$Q_S=\bigcup_{y\in S}Q_y$.

\emph{Step 1: separated sets.} Let $S_1,\dots,S_m$ be nonempty sets of
blocks with $\dist(S_i,S_j)\ge6$ for $i\ne j$, and $k_i=\lceil\lvert S_i
\rvert/H\rceil$. Then
\[
\mu_L\Bigl(\,\bigcup_iS_i\subset B\Bigr)\le\prod_i\binom{M\lvert S_i\rvert}
{k_i}p^{k_i}\le\prod_iA^{k_i},
\]
and the factor of a set of one block is $Mp$. Two blocks at distance at
least six have a coordinate in which the corners $2y$ differ by at least
twelve modulo the side of the torus, while a cube of $Q_y\cap Q_{y'}$ would
put $2y$ and $2y'$ within ten of each other in every coordinate; so the sets
$Q_{S_i}$ are pairwise disjoint. On the event, $Q_{S_i}$ contains at least $k_i$ distinct bad
cubes, since one cube witnesses at most $H$ blocks; choosing $k_i$ of them
in each $Q_{S_i}$ gives $\sum_ik_i$ distinct bad cubes, and the union bound
over the choices with Theorem~\ref{thm:defects} gives the first
inequality. The second is that of Lemma~\ref{lem:coverage}.

\emph{Step 2: the mass of an island.} Let $u=N_s^{2H}A$, which is at
most $2^{-H}$ by Theorem~\ref{thm:islandthreshold}(i), and let $T$ be a
set of blocks at distance at least $6$ from a block $y$, or empty. Let
$n\ge1$ and $k=\lfloor(n-1)/H\rfloor$. If $\lvert I(y)\rvert\ge n$, a
spanning tree of $I(y)$ in the graph of the joining distance, cut at
$kH+1$ vertices from $y$, gives a connected set $C\ni y$ of exactly $kH+1$
bad blocks; there are at most $N_s^{2kH}$ such sets, since a walk around a
spanning tree of $C$ from $y$ has $2kH$ steps. By Step~1, $\mu_L(T\subset B,
\,C\subset B)\le\mu_L(T\subset B)'A^{k+1}$ when $T$ is at distance at least
$6$ from $C$, with $\mu_L(T\subset B)'$ the factor of Step~1 for $T$, so
\begin{equation}\label{eq:islandmassG}
\mu_L\bigl(T\subset B,\,\lvert I(y)\rvert\ge n\bigr)\le\mu_L(T\subset B)'
\min\{Mp,\,Au^k\}.
\end{equation}
Summing over $n$ in groups of $H$, with $Mp$ for $n\le H$ and $Au^k$ for
$kH<n\le(k+1)H$,
\[
\begin{aligned}
\E\bigl[\mathbf 1_{T\subset B}\lvert I(y)\rvert\bigr]
&\le\mu_L(T\subset B)'\,H\Bigl(Mp+\frac{Au}{1-u}\Bigr)\\
&\le\mu_L(T\subset B)'\,G_0,
\end{aligned}
\]
since $p\le q^*$ and $A\le A^*$ by Step~6. With $T$ empty, $\E\lvert I(y)
\rvert\le G_0$. The proof of Proposition~\ref{prop:islandmass}(ii) uses
only this mean, which gives (i).

\emph{Step 3: no near pair.} Let $\mathcal G$ be the event that no two
bad blocks $y\in W^{+5}$ and $y'$ satisfy $6\le\dist(y,y')\le R$. On
$\mathcal G$ let $I_u$ be an island meeting $W$ at $y_0$. Every block of
$I_u$ is within distance $5$ of $y_0$: otherwise a path $y_0=z_0,z_1,\dots$
in $I_u$ with steps at most $2s+8$ has a first block $z_k$ at distance more
than $5$ from $y_0$, and $6\le\dist(y_0,z_k)\le5+2s+8\le R$. So
$I_u\subset W^{+5}$, two blocks of $I_u$ are at distance at most $10<R$,
hence at most $5$, and $I_u$ lies in a box of side $6$. If another island
$I_q$ had $\dist(I_u,I_q)\le R$, a pair realising this distance would
consist of a bad block of $W^{+5}$ and a bad block at distance between
$2s+9\ge6$ and $R$. This proves the first two assertions of (ii) on
$\mathcal G$.

\emph{Step 4: the island sums on $\mathcal G$.} For $y\in B$ put
\[
F(y)=\sum_{y'}\lvert I(y')\rvert e^{-\kappa\dist(y,y')},
\]
the sum over $y'\in B\setminus I(y)$ with $\dist(y,y')>R$, and let
$c_2(\beta_W)$ be $c_2$ with $\beta_W$ in place of $\beta^*$. On
$\mathcal G$, let $I_u$ meet $W$ at $y$. For an island $I_q\ne I_u$ let
$y_q\in I_q$ realise $\dist(I_u,I_q)$; then $\dist(y,y_q)\le\dist(I_u,I_q)
+5$, $\dist(y,y_q)>R$ by Step 3, and $w_{uq}-2s-8=\dist(I_u,I_q)-2s-9\ge
\dist(y,y_q)-2s-14$. The box of side $2s+12$ around $I_u$ contains every
block at distance at most $s+3$ from it, so $\bar n_u\le45(2s+12)^4$, and
$\bar n_q\le45(2s+7)^4\lvert I_q\rvert$ as in the proof of
Proposition~\ref{prop:islandmass}(iii). With $\sqrt{\lvert I_q\rvert}\le
\lvert I_q\rvert$ and distinct islands giving distinct $y_q$,
\[
\bar T_u=\frac{1920}{\beta_W}\bar\Lambda_2^2r^2\sqrt{\bar n_u}\sum_q
\sqrt{\bar n_q}\,e^{-\kappa(w_{uq}-2s-8)}\le c_2(\beta_W)F(y).
\]
\emph{Step 5: probabilities.} By Step 1 with two single blocks, at most
$11^4\lvert W\rvert$ blocks of $W^{+5}$ and at most $(2R+1)^4$ blocks
within distance $R$ of each,
\[
\mu_L(\mathcal G^c)\le11^4(2R+1)^4\lvert W\rvert(Mp)^2 .
\]
For $y\in W$, $\E[\mathbf 1_{y\in B}F(y)]$ is a sum over $y'$ with
$\dist(y,y')>R$ of $e^{-\kappa\dist(y,y')}$ times a sum over the connected
sets $C'\ni y'$ with $y\notin C'$ of $\lvert C'\rvert\mu_L\{y\in B,\,I(y')=C'\}$.
On that event $y$ and $I(y')$ lie in different islands, so $y$ is at
distance at least $2s+9\ge6$ from every subset of $I(y')$, and Step~2
with $T=\{y\}$, whose factor in Step~1 is $Mp$, bounds the sum over $C'$
by $Mp\,G_0$. The sum over $y'$ is at most $\sum_z
e^{-\kappa\lVert z\rVert_\infty}$ over $z\in\Z^4$ with $\lVert z
\rVert_\infty>R$, by the preimages of the proof of
Proposition~\ref{prop:islandmass}(ii), which is at most $\sigma(\kappa)$
and, by $e^{-\kappa\lVert z\rVert_\infty}\le e^{-\kappa R/2}e^{-\kappa
\lVert z\rVert_\infty/2}$ there, at most $e^{-\kappa R/2}\sigma(\kappa/2)$.
So $\E[\mathbf 1_{y\in B}F(y)]\le Mp\,G_0\tau$, and by Step 4, Markov's
inequality and a union bound over $W$,
\begin{multline*}
\mu_L\bigl(\mathcal G\cap\{\bar T_u>\sigma\text{ for some }I_u\text{
meeting }W\}\bigr)\\
\le\frac{c_2(\beta_W)}\sigma\,\lvert W\rvert\,Mp\,G_0\tau .
\end{multline*}
\emph{Step 6: the coupling.} By Theorem~\ref{thm:defects}, $p\le e^{f(
\beta_W)}$ with $f$ of Theorem~\ref{thm:islandthreshold}, which decreases
on $[96/\rho^2,\infty)$, so $p\le e^{f(\beta^*)}=q^*$. Since
$\bar\Lambda_2\ge99.0001\,\beta_W$, the logarithmic derivative of
$c_2(\beta)e^{f(\beta)}$ is at most $2/\beta-1/\beta+6/\beta-\rho^2/16$,
which is negative for $\beta\ge\beta^*$ because $\beta^*\rho^2/16=
\lvert\log q^*\rvert+6(\log\beta^*+C_0)>7$. Hence $c_2(\beta_W)p\le
c_2q^*$, and Step 5 gives the bound $\epsilon$ on the complement of the
event of (ii).

\emph{Step 7: the consequences.} Outside that event, $\varDelta_{ab}\le
\bar\varDelta_{ab}\le\bar T_a\le\sigma$, since $\bar\varDelta_{ab}$ is a term
of $\bar T_a$ with a factor at least one, and $S_a,S_b\le\sigma$, which
gives the first form of $\varDelta_*$ in Theorem~\ref{thm:manyislands}. By
$\tanh t\le t$ and $\ell(q,q')\le w_{qq'}-2s-8$, the sum of
Corollary~\ref{cor:islandchains} at $q$ is at most $\frac14\bar T_q\le
\frac14\sigma$, so $\theta\le\sigma/4<1$, and the corollary with $T_a,T_b
\le\sigma$ gives the last display.

\emph{The numbers.} Here $H=6^4$, $M=11^4$ and $\lvert\log q^*\rvert=H(\log2
+2\log N_s)+1+4\log11+4\log6$, with $N_1=21^4-1=2^4\cdot5\cdot11\cdot13\cdot
17$ and $\log N_5=4\log37+\log(1-37^{-4})$, where $-x/(1-x)\le\log(1-x)\le
-x$. The logarithms of the proof of Theorem~\ref{thm:islandthreshold},
together with $\log\frac{13}{12}=2\operatorname{artanh}\frac1{25}$,
$\log\frac{17}{16}=2\operatorname{artanh}\frac1{33}$ and $\log\frac{37}{36}=
2\operatorname{artanh}\frac1{73}$, give $\lvert\log q^*\rvert$ within
$10^{-2}$ of $32481.67$ for $s=1$ and of $38354.07$ for $s=5$. The function
$g(\beta)=\beta\rho^2/16-6(\log\beta+C_0)-\lvert\log q^*\rvert$ increases
for $\beta>96/\rho^2$, and at the ends of the two stated intervals it is
negative and positive, with margins above $0.5$. With $\log10=\log2+\log5$,
$\log_{10}(Mq^*)=(4\log11-\lvert\log q^*\rvert)/\log10$ lies within
$10^{-3}$ of $-14102.446$ for $s=1$ and of $-16652.797$ for $s=5$, and
$\log_{10}(eH)\le3.547$ gives $A\le A^*\le10^{-14098.8}$ at $s=1$. Since
$2eH2^{-H}\le10^{-300}$, $G_0\le HMq^*(1+10^{-300})$, and $\log_{10}H\le
3.1127$ gives the two bounds on $G_0$; with $\sigma(2\alpha_G)\le6.151\cdot
10^{15}$ from Proposition~\ref{prop:islandmass}, $G_0\sigma(2\alpha_G)\le
10^{-14083.5}$.

By Lemma~\ref{lem:lambdatwo}, $\frac{1920}{\beta^*}\bar\Lambda_2(\beta^*)^2
r^2=1920\beta^*r^2(99.0001+4.65\cdot10^6/\beta^*)^2$, which increases with
$\beta^*$ and is therefore at most its value at the upper end of the
interval for $\beta^*$: at most $10^{16.2645}$ for $s=1$ and $10^{16.3356}$
for $s=5$. The remaining factors of $c_2$ at $\kappa=2\alpha_G=5\cdot
10^{-4}$ give $c_2\le10^{22.122}$ for $s=1$ and $c_2\le10^{23.140}$ for
$s=5$, and $c_2$ is smaller at $\kappa=\alpha_G$. For the sums $\sigma$,
write $x=1-v$; then $x(1+4x+x^2)=6-12v+7v^2-v^3$, the function
$(6-12v+7v^2)v^{-4}$ decreases for $v>0$, and $v\ge u=\kappa-\kappa^2/2$,
so the closed form of Proposition~\ref{prop:islandmass} gives $\sigma(\kappa)
\le1+64(6-12u+7u^2)u^{-4}+16u^{-2}$, hence $\sigma(\alpha_G)\le9.831\cdot
10^{16}$ and $\sigma(\alpha_G/2)\le1.573\cdot10^{18}$.

In $\epsilon$, the first term has $\log_{10}(11^4(2R+1)^4(Mq^*)^2)$ at most
$-28194.76$ for $R=15$, $-28166.31$ for $R=2\cdot10^8$ and $-28165.11$ for
$R=4\cdot10^8$ at $s=1$, and $-33267.01$ for $R=2\cdot10^8$ at $s=5$. For
$R=15$, $\tau\le\sigma(2\alpha_G)$ and $Mq^*c_2G_0\tau\le10^{-28163.86}$.
For $R=2\cdot10^8$ with $\kappa=2\alpha_G$, and for $R=4\cdot10^8$ with
$\kappa=\alpha_G$, $\kappa R/2=5\cdot10^4$ and $e^{-5\cdot10^4}\le
10^{-21714}$, so $\tau\le10^{-21714}\sigma(\kappa/2)$ and the second term
is at most $10^{-48000}\lvert W\rvert$ for $\sigma\ge10^{-1000}$, which the
margins of the first term absorb.
\end{proof}

The bound is a union bound over the window and is linear in $\lvert W
\rvert$; for $\lvert W\rvert\le10^{28000}$ it is at most $10^{-166}$. Its
content lies in the windows where Theorem~\ref{thm:islandthreshold} does not
exclude islands: the probability that $W$ contains a bad block at all is at
most $\lvert W\rvert A\le10^{-14098.8}\lvert W\rvert$, so for $10^{14099}\le
\lvert W\rvert\le10^{28000}$ that theorem does not exclude bad blocks in
$W$, and
Theorem~\ref{thm:islandwindow} shows that, outside probability $10^{-166}$,
every island they form is a cluster of diameter at most $5$, at distance
more than $2\cdot10^8$ from every other island, and meets the conditions
of Theorem~\ref{thm:manyislands} and Corollary~\ref{cor:islandchains} with
$\sigma=10^{-1000}$. No coupling beyond the threshold $\beta^*$ of the joining distance $2s+8$
and no factor $\varGamma>1$ is needed: the
weighted volume $\sigma(2\alpha_G)=6.1\cdot10^{15}$ of the decay length is
beaten by $G_0\le10^{-14099.3}$. The bound is void for windows of more
than $10^{28166}$ blocks, and it is a statement about the labels
under $\mu_L$, not about the law of the labels near $I_u$ given that $I_u$
is an island; the covariance of two labels with the others averaged is
bounded in the mean over the coarse field in Sec.~\ref{ssec:labelcov}, and for
a fixed coarse field outside a set of small probability by
Proposition~\ref{prop:fixedgood}, but not uniformly in the coarse field.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_manyislands.png}
\caption{(a) Islands of bad blocks (red: the two islands $I_a$, $I_b$
compared; blue: other islands $I_q$) in a window whose remaining blocks are
good. The solid arc is the two-island bound $\varDelta_{ab}$ of
Corollary~\ref{cor:twoislands}; the dashed arcs are the bounds
$\varDelta_{uq}$ through which the other islands enter
$\varDelta_*$ in Theorem~\ref{thm:manyislands}. (b) The bound
$\varDelta$ for two islands against the width $w$ of the good layer
between them, with $\Lambda_2$ from Lemma~\ref{lem:lambdatwo} at
$\beta_W=1.13\cdot10^{37}$; it falls below one at $w=99072$.}
\label{fig:manyislands}
\end{figure*}

\subsection{The covariance of the labels}\label{ssec:labelcov}

Theorem~\ref{thm:manyislands} compares two islands given the labels of all
the others, and Theorem~\ref{thm:islandwindow} controls the island sums in
a window by a union bound. This subsection bounds the covariances with the
labels averaged, on the whole torus and with no condition on the size of a
window, in the mean over the coarse field. Three constructions do it. The
islands are grouped: the islands near an observable form one group, the
rest a second, and the mixed derivative of the kernel of
Lemma~\ref{lem:manykernel} between the two groups is bounded by one
application of~\eqref{eq:layerbound}, with no Dobrushin condition on the
islands. Two independent copies of the labels are compared by an explicit
involution, which exchanges the labels of the group of one observable
between the copies; the weights of a configuration and of its image differ
by the cross-ratio of the two groups. And a group that reaches far from its
observable contains a chain of bad blocks in one copy or the other, whose
probability is paid by the separated rarity of
Theorem~\ref{thm:islandwindow}. For two functions of the labels near sets
$N_A$ and $N_B$ the covariance is at most $2\epsilon\lvert N_A\rvert\lvert
N_B\rvert$ times their oscillations, with $\epsilon$ the rarity of a bad
block defined below, since each sees a bad block; the
theorem multiplies this by a factor that decays at the rate $2\alpha_G$ of
Theorem~\ref{thm:layerbound} down to a floor of order $10^{-7011}$. For two
local observables of the field the covariance under $\mu^c$, in the mean
over $c$, decays at the same rate down to a floor of order $10^{-14062}$,
and as $e^{-\sqrt d/2}$ when the joining distance of the groups grows with
the distance.

\emph{Setting.} Throughout, the hypotheses of
Theorem~\ref{thm:islandwindow} hold: $G=\SU(2)$, $s\ge1$, $2758\rho\le
6.0\cdot10^{-13}$, $r=43\rho$, $\eta=92\rho$, $\beta_W\ge\beta^*$, on the
torus in the tree gauge, with $\Lambda$ the set of all blocks and no
exterior; hypotheses (a)--(c) of Theorem~\ref{thm:layerbound} then hold,
(c) being void. For a coarse field $c$ let $\mu^c$ be $\mu_L$ conditioned on
$V^\sharp=c$, through the coarea formula as in
Proposition~\ref{prop:graphlaw}, let $P^c$ be the law of the labels under
$\mu^c$, and let $\E_c$ be the mean over the law of $V^\sharp$ under
$\mu_L$, so that $\E_c\mu^c=\mu_L$. A labelling $\omega$ assigns a label to
every block, $B(\omega)$ is its set of bad blocks, $\omega_X$ its
restriction to a set $X$ of blocks, and $Z^c(\omega)$ the weight of the
event that the labels are $\omega$, defined as $Z_{ij}$ in
Sec.~\ref{ssec:factorisation}, so that $P^c(\omega)=Z^c(\omega)/\sum
_{\omega'}Z^c(\omega')$. With $f$, $M$, $q^*$ of
Theorems~\ref{thm:islandthreshold} and~\ref{thm:islandwindow} put
\[
\epsilon=Me^{f(\beta_W)}\le Mq^*,\qquad g_R=\sqrt2\,(2R+1)^4\epsilon^{1/4},
\]
so that, by Steps~1 and~6 of the proof of Theorem~\ref{thm:islandwindow},
$\mu_L(T\subset B)\le\epsilon^{\lvert T\rvert}$ for every set $T$ of blocks
pairwise at distance at least $6$. With $\bar\Lambda_2$ of
Theorem~\ref{thm:islandwindow} put
\[
b_*=\frac{1920}{\beta_W}\bar\Lambda_2^2r^2,\qquad\nu_s=45(2s+9)^4 .
\]
For a set $Y$ of blocks, its \emph{components} are the classes of the
joining distance $2s+8$ and its \emph{$R$-clusters} those of the joining
distance $R\ge2s+8$; an $R$-cluster is a union of components. For disjoint
sets $X,X'$ of blocks put
\[
\varDelta(X,X')=b_*\nu_s\lvert X\rvert^{1/2}\Bigl(\sum_{y\in X'}
e^{-4\alpha_G(\dist(y,X)-2s-9)_+}\Bigr)^{1/2},
\]
and for integers $R,t$ and $d>0$
\begin{gather*}
M_{d,t}=b_*\nu_se^{-2\alpha_G(d-t-2s-9)_+},\\
\varPhi_R=b_*\nu_s\sigma(\alpha_G)\epsilon^{1/2}e^{-\alpha_G(R-4s-17)},
\end{gather*}
with $\sigma(\kappa)=\sum_{y\in\Z^4}e^{-\kappa\lVert y\rVert_\infty}$ of
Proposition~\ref{prop:islandmass}; by the proof of its part (ii),
$\sum_ye^{-\kappa\dist(W,y)}\le\lvert W\rvert\sigma(\kappa)$ for every set
$W$ of blocks.

\begin{lemma}[two groups of islands]\label{lem:groupcross}
Let $Y$ be a set of blocks, $X$ a union of components of $Y$ and
$X'=Y\setminus X$. Let $D_X$ be the product of the sets $D_u$ of
Sec.~\ref{ssec:manyislands} over the components $I_u\subset X$, and $D_{X'}$
likewise. There are a smooth function $\tilde K:D_X\times D_{X'}\to(0,
\infty)$ and, for every labelling $\pi$ of $X$ and $\pi'$ of $X'$, finite
positive measures $a_\pi$ on $D_X$ and $b_{\pi'}$ on $D_{X'}$, such that
for all labellings $\omega$ with $B(\omega)\subset Y$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $Z^c(\omega)=\iint\tilde K(x,x')\,a_{\omega_X}(dx)\,b_{\omega_{X'}}
(dx')$;
\item for all $x_0,x_1\in D_X$ and $x'_0,x'_1\in D_{X'}$,
\[
\Bigl|\log\frac{\tilde K(x_1,x'_1)\tilde K(x_0,x'_0)}{\tilde K(x_1,x'_0)
\tilde K(x_0,x'_1)}\Bigr|\le\varDelta:=\min\{\varDelta(X,X'),\varDelta(X',
X)\};
\]
\item for $Z^c(\omega)>0$ and bounded measurable $F$ of the active links
based in $X$ and $H$ of those based in $X'$, there are measurable $f$ on
$D_X$, depending on $F$ and $\omega_X$ only, and $h$ on $D_{X'}$, depending
on $H$ and $\omega_{X'}$ only, with $\lvert f\rvert\le\lVert F\rVert$,
$\lvert h\rvert\le\lVert H\rVert$, $\E_{\mu^c}[FH\mid\omega]=\int fh\,
d\varPi_\omega$ and $\E_{\mu^c}[F\mid\omega]=\int f\,d\varPi_\omega$, where
$\varPi_\omega$ is the probability law proportional to $\tilde K\,a_{\omega
_X}\otimes b_{\omega_{X'}}$.
\end{enumerate}
Consequently, for $\omega,\tilde\omega,\omega'$ of positive weight with
bad blocks in $Y$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item if $\tilde\omega$ agrees with $\omega$ on $X$, the conditional
expectations of $F$ given $\tilde\omega$ and given $\omega$ differ by at
most $2\lVert F\rVert\tanh(\varDelta/4)$;
\item $\lvert\Cov_{\mu^c}(F,H\mid\omega)\rvert\le\lVert F\rVert\lVert H
\rVert\tanh(\varDelta/4)$;
\item the labellings $\omega^\natural=(\omega'_X,\omega_{X'})$ and
$\omega'^\natural=(\omega_X,\omega'_{X'})$ have positive weight and
\[
e^{-\varDelta}\le\frac{Z^c(\omega^\natural)Z^c(\omega'^\natural)}
{Z^c(\omega)Z^c(\omega')}\le e^{\varDelta}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The kernel.} Distinct components of $Y$ are at distance at least
$2s+9$, so Lemma~\ref{lem:manykernel} applies to the components $I_u$ of
$Y$, every block outside $Y$ being good in every labelling considered. Its
proof runs with any labelling of each $I_u$: the labels change only the
$u$-factors, so the product of the $K$-factors, and with it $\tilde K(x)=
\int_{D_z}e^{-\mathcal U(z;x)}dz$, does not depend on the labels of $Y$,
while the measure $\gamma_u$ obtained by integrating the $u$-factors over
$L_u$ and $p_u$ depends on the labels of $I_u$, on $c$ and on $\beta_W$
only. Put $a_\pi=\bigotimes_{I_u\subset X}\gamma_u$ and $b_{\pi'}=\bigotimes
_{I_u\subset X'}\gamma_u$ with the labels $\pi$, $\pi'$; this is (i). In the
same construction, given $x$ and $\omega$, the families $L_u\cup p_u$ are
independent over $u$, each with law proportional to the product of its
$u$-factors, and independent of $z$. The active links based in $X$ are at
$d_u=0$ for some $I_u\subset X$, hence in $L_u$; so $f(x)=\E[F\mid x,
\omega]$ is the integral of $F$ against the product of these laws over
$I_u\subset X$, a function of $x$ and $\omega_X$, and likewise $h$; this is
(iii).

\emph{The mixed derivative.} Let $h_X$, $h_{X'}$ be vectors in the
coordinates of $x\in D_X$ and $x'\in D_{X'}$ with $\lVert h_e\rVert\le2r$
for each link. No term of $\mathcal U$ depends on coordinates of two
components, by Lemma~\ref{lem:manykernel}(ii), so Lemma~\ref{lem:connected}
gives
\[
\partial_{h_X}\partial_{h_{X'}}\log\tilde K=\Cov_{\mu_{x,x'}}\bigl(
\partial_{h_X}\mathcal U,\partial_{h_{X'}}\mathcal U\bigr).
\]
Let $v=\nabla_z\partial_{h_X}\mathcal U$ and $v'=\nabla_z\partial_{h_{X'}}
\mathcal U$, supported on sets $S$ and $S'$ of $z$-links based at distance
at most $s+4$ from $X$, respectively $X'$. The supports of distinct
components lie in blocks at coarse distance at least $1$, so the
coordinates entering $v_e$ belong to one component, and Step~1 of the proof
of Lemma~\ref{lem:lambdatwo}, which applies to each component, bounds
$\sum_f\lVert\partial_e\partial_f\mathcal U\rVert$ over them by
$\beta_Wc_W+c_\psi\le\bar\Lambda_2$. Hence $\lVert v_e\rVert\le2r\bar
\Lambda_2$, and $\lVert v'_e\rVert\le2r\bar\Lambda_2$. Apply
\eqref{eq:layerbound}, with $\mathcal A=480/\beta_W$ and $\alpha=\alpha_G$
by Lemma~\ref{lem:manylayer}, to $\varphi(e)=-\dist(e,S)$, the fine distance
between link midpoints. A block carries $45$ non-path active links, so
$\lvert S\rvert\le\nu_s\lvert X\rvert$. A link $e\in S'$ is based in a
block $y$ with $\dist(y,y')\le s+4$ for some $y'\in X'$, and a link of $S$
in a block $y''$ with $\dist(y'',X)\le s+4$; then $\dist(y,y'')\ge\dist(y',
X)-2s-8$, and links based in blocks at coarse distance $D\ge1$ have
midpoints at fine distance at least $2D-2$, so $\dist(e,S)\ge2(\dist(y',X)
-2s-9)_+$. Summing over $y'$, the $(2s+9)^4$ blocks $y$ and their $45$
links,
\[
\begin{split}
\bigl\lvert\partial_{h_X}\partial_{h_{X'}}\log\tilde K\bigr\rvert&\le
\frac{480}{\beta_W}(2r\bar\Lambda_2)^2\bigl(\nu_s\lvert X\rvert\bigr)
^{1/2}\\
&\quad\times\Bigl(\nu_s\sum_{y'\in X'}e^{-4\alpha_G(\dist(y',X)-2s-9)_+}
\Bigr)^{1/2},
\end{split}
\]
which is $\varDelta(X,X')$; with $\varphi=-\dist(\cdot,S')$ the same
argument gives $\varDelta(X',X)$. The sets $D_X$, $D_{X'}$ are convex,
two of their points differ by at most $2r$ in each link, and the logarithm
of the cross-ratio is the integral of the mixed derivative over the unit
square; this is (ii).

\emph{The consequences.} Let $\mu'=k\mu/\mu(k)$ with $\sup k\le e^\kappa
\inf k$; the tilt paragraph of the proof of Lemma~\ref{lem:islandcov} gives
$\lVert\mu'-\mu\rVert_{\mathrm{TV}}\le\tanh(\kappa/4)$. (a) Under
$\varPi_\omega$ the law of $x$ has density proportional to $k_\omega(x)=
\int\tilde K(x,x')b_{\omega_{X'}}(dx')$ with respect to $a_{\omega_X}$, and
$a_{\tilde\omega_X}=a_{\omega_X}$, $f$ is the same for both. Integrating
(ii) against $b_{\tilde\omega_{X'}}\otimes b_{\omega_{X'}}$ shows that
$k_{\tilde\omega}/k_\omega$ has logarithmic oscillation at most
$\varDelta$, so the two laws differ by at most $\tanh(\varDelta/4)$ in total
variation, and $\operatorname{osc}f\le2\lVert F\rVert$. (b) Given $x$, the
law of $x'$ under $\varPi_\omega$ is proportional to $\tilde K(x,\cdot)
b_{\omega_{X'}}$, and by (ii) these laws differ by at most $\tanh(\varDelta
/4)$ for two values of $x$; so $m(x)=\E_{\varPi_\omega}[h\mid x]$ has
$\operatorname{osc}m\le2\lVert H\rVert\tanh(\varDelta/4)$. By (iii),
$\Cov_{\mu^c}(F,H\mid\omega)=\Cov_{\varPi_\omega}(f,h)=\Cov_{\varPi_\omega}
(f,m)$, and a variance is at most a quarter of the squared oscillation
(Popoviciu~\cite{Pop35}), so $\lvert\Cov(f,m)\rvert\le\frac14
\operatorname{osc}f\operatorname{osc}m$. (c) The measures of $\omega$ and
$\omega'$ are nonzero since their weights are positive, and $\tilde K>0$;
Lemma~\ref{lem:kernel} with $a_{\omega_X},a_{\omega'_X}$ and
$b_{\omega_{X'}},b_{\omega'_{X'}}$ gives the bound.
\end{proof}

The second construction is a union bound over chains in two copies. Let
$Q^c=P^c\otimes P^c$ be the law of two independent labellings $\omega,
\omega'$ given $c$, and $\mathsf D=B(\omega)\cup B(\omega')$.

\begin{lemma}[chains in two copies]\label{lem:labelchains}
Let $N$ and $N'$ be sets of blocks, $R\ge6$ and $t\ge R$ integers with
$\dist(N,N')>t$ and $g_R\le\frac12$, and $\mathcal C$ the union of the
$R$-clusters of $\mathsf D\cup N\cup N'$ that meet $N$. Then
\[
\E_c\,Q^c\{\mathcal C\not\subset N^{+t}\}\le2\lvert N^{+R}\rvert
g_R^{\lfloor t/R\rfloor},
\]
and the same holds with $B(\omega)$ in place of $\mathsf D$.
\end{lemma}

\begin{proof}
\emph{A chain.} Let $\mathcal C\not\subset N^{+t}$. There is a path $y_0,
\dots,y_n$ in $\mathsf D\cup N\cup N'$ with steps at most $R$, $y_0\in N$ and
$\dist(y_n,N)>t$; let $i$ be its first index with $\dist(y_i,N)>t$. The
blocks $y_0,\dots,y_{i-1}$ are at distance at most $t$ from $N$, hence not
in $N'$, and if $j<i$ is the last index with $y_j\in N$, then $j<i-1$, since
$\dist(y_i,N)>t\ge R$. So $y_{j+1},\dots,y_{i-1}$ is a sequence of blocks of
$\mathsf D$ with steps at most $R$, beginning in $N^{+R}$ and ending at
distance more than $t-R$ from $N$. Choose such a sequence $z_1,\dots,z_m$ in
$\mathsf D$ with $m$ least. Then $\dist(z_k,z_l)>R$ for $\lvert k-l\rvert
\ge2$, since otherwise a shorter sequence exists, and $(m-1)R>t-2R$, so
$m\ge\lfloor t/R\rfloor$.

\emph{Two copies.} Let $T$ be the set of the $\lceil m/2\rceil$ blocks
$z_k$ with $k$ odd, pairwise at distance more than $R\ge6$. The event $T
\subset\mathsf D$ is the union over $T_1\subset T$ of $\{T_1\subset B(\omega),
\,T\setminus T_1\subset B(\omega')\}$, and for each $T_1$, since $P^c\le1$
and by the Cauchy--Schwarz inequality,
with $T_2=T\setminus T_1$,
\begin{multline*}
\E_c\bigl[P^c(T_1\subset B)\,P^c(T_2\subset B)\bigr]\\
\le\bigl(\mu_L(T_1\subset B)\,\mu_L(T_2\subset B)\bigr)^{1/2}\le
\epsilon^{\lvert T\rvert/2}.
\end{multline*}
So $\E_cQ^c\{T\subset\mathsf D\}\le(2\epsilon^{1/2})^{\lceil m/2\rceil}
\le(\sqrt2\,\epsilon^{1/4})^m$, as $2\epsilon^{1/2}\le1$. There are at most
$\lvert N^{+R}\rvert(2R+1)^{4(m-1)}$ sequences of $m$ blocks with steps at
most $R$ beginning in $N^{+R}$, so
\begin{multline*}
\E_cQ^c\{\mathcal C\not\subset N^{+t}\}\le\lvert N^{+R}\rvert\sum_{m\ge
\lfloor t/R\rfloor}g_R^m\\
\le2\lvert N^{+R}\rvert g_R^{\lfloor t/R\rfloor}.
\end{multline*}
With $B(\omega)$ in place of $\mathsf D$ the event is smaller.
\end{proof}

The third ingredient is the mean of $\varDelta$ for a group confined near
its observable. Let $N$, $N'$, $R\ge2s+9$, $t\ge R$ be as in
Lemma~\ref{lem:labelchains}, let $Y=\mathsf B\cup N\cup N'$ with $\mathsf B$
equal to $\mathsf D$ or to $B(\omega)$, let $\mathcal C$ be the union of
the $R$-clusters of $Y$ meeting $N$, and let $k$ be $2$ or $1$
accordingly. On the event $\mathcal C\subset N^{+t}$, every $y\in Y
\setminus\mathcal C$ lies in an $R$-cluster distinct from those of
$\mathcal C$, so $\dist(y,\mathcal C)>R\ge2s+9$, and $\dist(y,\mathcal C)
\ge\dist(y,N^{+t})$; a block of $N'$ has $\dist(y,\mathcal C)\ge\dist(N,N')
-t$. For a block $y\in\mathsf B\setminus\mathcal C$ the exponent
splits as
\begin{multline*}
4\alpha_G(\dist(y,\mathcal C)-2s-9)\\
\ge2\alpha_G(R-2s-8)+2\alpha_G(\dist(y,N^{+t})-2s-9),
\end{multline*}
and with $\sqrt{\sum_yu_y}\le\sum_y\sqrt{u_y}$,
\begin{multline*}
\Bigl(\sum_{y\in Y\setminus\mathcal C}e^{-4\alpha_G(\dist(y,\mathcal C)
-2s-9)_+}\Bigr)^{1/2}\\
\le\lvert N'\rvert^{1/2}e^{-2\alpha_G(\dist(N,N')-t-2s-9)_+}\\
+e^{-\alpha_G(R-2s-8)}\sum_{y\in\mathsf B}e^{-\alpha_G(\dist(y,N^{+t})-2s
-9)} .
\end{multline*}
The mean of the last sum over $\E_cQ^c$, or $\E_cP^c$, is at most $k
\epsilon e^{\alpha_G(2s+9)}\lvert N^{+t}\rvert\sigma(\alpha_G)$, since
$\E_cQ^c\{y\in\mathsf D\}\le2\mu_L(y\in B)\le2\epsilon$ and $\E_cP^c\{y\in
B\}\le\epsilon$. With $\lvert\mathcal C\rvert\le\lvert N^{+t}\rvert$,
\begin{equation}\label{eq:groupmean}
\begin{split}
&\E\bigl[\mathbf 1_{\mathcal C\subset N^{+t}}\varDelta(\mathcal C,Y
\setminus\mathcal C)\bigr]\\
&\quad\le\lvert N^{+t}\rvert^{1/2}\lvert N'\rvert^{1/2}M_{d',t}+k
\epsilon^{1/2}\lvert N^{+t}\rvert^{3/2}\varPhi_R,
\end{split}
\end{equation}
with $\E$ the mean over $\E_cQ^c$ or $\E_cP^c$ and $d'=\dist(N,N')$.

\begin{theorem}[the label covariance]\label{thm:labelcov}
Let $N_A$, $N_B$ be sets of blocks at distance $d\ge6$, $\phi$ a function of
the labels of $N_A$ and $\psi$ one of the labels of $N_B$. Then
\[
\E_c\bigl\lvert\Cov_{P^c}(\phi,\psi)\bigr\rvert\le2\epsilon\lvert N_A
\rvert\lvert N_B\rvert\operatorname{osc}\phi\operatorname{osc}\psi .
\]
If moreover $R\ge2s+9$ and $t\ge2R$ are integers with $d\ge t+6$ and
$g_R\le\frac12$, then, with $V=\lvert N_B^{+t}\rvert$,
\begin{multline*}
\E_c\bigl\lvert\Cov_{P^c}(\phi,\psi)\bigr\rvert\le\operatorname{osc}\phi
\operatorname{osc}\psi\,\lvert N_A\rvert\lvert N_B\rvert\,\epsilon\\
\times\bigl(11^4V^{1/2}M_{d-5,t}+2V^{3/2}\varPhi_R+4(2R+1)^4Vg_R^{\lfloor
t/R\rfloor-2}\bigr).
\end{multline*}
\end{theorem}

\begin{proof}
Fix $c$. Let $\omega_0$ be the labelling with every block good, and put
$\hat\phi(\omega)=\phi(\omega)-\phi(\omega_0)$ and $\hat\psi(\omega)=
\psi(\omega)-\psi(\omega_0)$. Then $\lvert\hat\phi\rvert\le
\operatorname{osc}\phi$, $\hat\phi(\omega)=0$ unless $B(\omega)\cap N_A\ne
\emptyset$, and likewise for $\hat\psi$ and $N_B$. Under $Q^c$,
$\Cov_{P^c}(\phi,\psi)=\Cov_{P^c}(\hat\phi,\hat\psi)=\E_{Q^c}G$ with
$G(\omega,\omega')=\hat\phi(\omega)(\hat\psi(\omega)-\hat\psi(\omega'))$,
and
\[
\lvert G\rvert\le\operatorname{osc}\phi\operatorname{osc}\psi\sum_{z_A\in
N_A,\,z_B\in N_B}J_{z_Az_B},
\]
where $J_{z_Az_B}=\mathbf 1[z_A,z_B\in B(\omega)]+\mathbf 1[z_A\in
B(\omega),\,z_B\in B(\omega')]$. As $\dist(z_A,z_B)\ge6$, the mean of
$J_{z_Az_B}$ over $\E_cQ^c$ is at most $\mu_L(z_A,z_B\in B)+\E_c[P^c(z_A
\in B)P^c(z_B\in B)]\le\epsilon^2+\epsilon\le2\epsilon$, by the
Cauchy--Schwarz inequality and $P^c\le1$ in the second term; this is the
first bound. For the second let $Y=\mathsf D\cup N_B$, $\mathcal C$ the
union of its $R$-clusters meeting $N_B$, $\mathcal G=\{\mathcal C\subset
N_B^{+t}\}$ and $\varDelta_B=\varDelta(\mathcal C,Y\setminus\mathcal C)$.

\emph{The exchange.} Define $\chi(\omega,\omega')=(\tilde\omega,\tilde
\omega')$ by $\tilde\omega=\omega'$ and $\tilde\omega'=\omega$ on
$\mathcal C$, and $\tilde\omega=\omega$, $\tilde\omega'=\omega'$ elsewhere.
On every block the pair of labels is kept or exchanged, so $\mathsf D$, $Y$,
$\mathcal C$ and $\mathcal G$ are the same for $(\omega,\omega')$ and its
image, and $\chi$ is an involution. By Lemma~\ref{lem:groupcross}(c) with
$X=\mathcal C$, a union of components of $Y$, a pair of positive weight is
mapped to one of positive weight, with
\[
e^{-\varDelta_B}\le\frac{Q^c(\chi(\omega,\omega'))}{Q^c(\omega,
\omega')}\le e^{\varDelta_B}.
\]
On $\mathcal G$, $\mathcal C\cap N_A=\emptyset$, since $d>t$; so $\tilde
\omega=\omega$ on $N_A$ and $\tilde\omega=\omega'$, $\tilde\omega'=\omega$
on $N_B\subset\mathcal C$, and $G\circ\chi=-G$. Split $\E_{Q^c}[G
\mathbf 1_{\mathcal G}]$ into the orbits of $\chi$. A fixed point has $G=0$.
An orbit $\{x,\chi x\}$ of two points contributes $(Q^c(x)-Q^c
(\chi x))G(x)$, and $\lvert1-\varrho\rvert\le(1+\varrho)\tanh(\varDelta
_B/2)$ for $\varrho\in[e^{-\varDelta_B},e^{\varDelta_B}]$. As $\varDelta_B$
and $\lvert G\rvert$ are constant on the orbit, with $\tanh u\le u$,
\[
\lvert\E_{Q^c}G\rvert\le\operatorname{osc}\phi\operatorname{osc}\psi
\sum_{z_A,z_B}\E_{Q^c}\bigl[J_{z_Az_B}\bigl(\tfrac12\mathbf 1_{\mathcal G}
\varDelta_B+\mathbf 1_{\mathcal G^c}\bigr)\bigr].
\]
Fix $z_A\in N_A$ and $z_B\in N_B$; the two means are bounded in turn, after
the mean $\E_c$.

\emph{The far islands.} On $\mathcal G$, $\lvert\mathcal C\rvert\le V$ and
$Y\setminus\mathcal C\subset\mathsf D$, each of its blocks at distance more
than $R$ from $\mathcal C$, hence from $z_B$. By $\sqrt{\sum_yu_y}\le
\sum_y\sqrt{u_y}$,
\[
\mathbf 1_{\mathcal G}\varDelta_B\le b_*\nu_sV^{1/2}\sum_{y\in\mathsf D
\setminus\mathcal C}e^{-2\alpha_G(\dist(y,\mathcal C)-2s-9)_+}.
\]
The $11^4$ blocks $y$ at distance at most $5$ from $z_A$ have $\dist(y,
\mathcal C)\ge\dist(z_A,N_B^{+t})-5\ge d-t-5$, so their terms add up to at
most $11^4V^{1/2}M_{d-5,t}$, whose product with $J_{z_Az_B}$ has mean at
most $2\epsilon\cdot11^4V^{1/2}M_{d-5,t}$. For every other block $y$ with
$\dist(y,z_B)>R$ the blocks $z_A$, $z_B$, $y$ are pairwise at distance at
least $6$, and $J_{z_Az_B}\mathbf 1[y\in\mathsf D]$ is at most a sum of
four indicators of events $\{T_1\subset B(\omega),\,T_2\subset
B(\omega')\}$ with $T_1\cup T_2=\{z_A,z_B,y\}$; as in the proof of
Lemma~\ref{lem:labelchains} each has mean at most $\epsilon^{3/2}$. As in
the derivation of~\eqref{eq:groupmean}, $e^{-2\alpha_G(\dist(y,\mathcal C)
-2s-9)}\le e^{-\alpha_G(R-2s-8)}e^{-\alpha_G(\dist(y,N_B^{+t})-2s-9)}$, and
summing over $y$ with $\sigma(\alpha_G)$,
\[
\tfrac12\E_c\E_{Q^c}\bigl[J_{z_Az_B}\mathbf 1_{\mathcal G}\varDelta_B
\bigr]\le\epsilon\bigl(11^4V^{1/2}M_{d-5,t}+2V^{3/2}\varPhi_R\bigr).
\]

\emph{The chain.} On $\mathcal G^c$, the proof of
Lemma~\ref{lem:labelchains} with $N=N_B$ and $N'=\emptyset$ gives $m\ge
\lfloor t/R\rfloor$ and blocks $z_1,\dots,z_m$ of $\mathsf D$ with steps at
most $R$, $z_1\in N_B^{+R}$, $\dist(z_k,z_l)>R$ for $\lvert k-l\rvert\ge2$,
$\dist(z_m,N_B)>t-R$ and $m$ least. By minimality $\dist(z_k,N_B)\le t-R$
for $k<m$, so every $z_k$ is within $t$ of $N_B$ and at distance at least
$d-t\ge6$ from $z_A$. The blocks $z_k$ with $k$ odd are pairwise at distance
more than $R\ge11$, so at most one of them is within $5$ of $z_B$; removing
it, or else the last odd one, leaves a set $T$ of $\lceil m/2\rceil-1$
blocks with $\{z_A,z_B\}\cup T$ pairwise at distance at least $6$. Each of
the two terms of $J_{z_Az_B}$ times $\mathbf 1\{T\subset\mathsf D\}$ is a
sum over $T_1\subset T$ of indicators of events $\{z_A\in B(\omega),\,T_1
\subset B(\omega)\}$ with $z_B$ in one of the two copies and $T\setminus T_1
\subset B(\omega')$, so, as in Lemma~\ref{lem:labelchains},
\begin{multline*}
\E_c\E_{Q^c}\bigl[J_{z_Az_B}\mathbf 1\{T\subset\mathsf D\}\bigr]\\
\le2\epsilon(2\epsilon^{1/2})^{\lceil m/2\rceil-1}\le2\epsilon(\sqrt2\,
\epsilon^{1/4})^{m-2}.
\end{multline*}
With at most $V(2R+1)^{4(m-1)}$ sequences of length $m$,
\begin{multline*}
\E_c\E_{Q^c}\bigl[J_{z_Az_B}\mathbf 1_{\mathcal G^c}\bigr]\le2\epsilon
(2R+1)^4V\sum_{m\ge\lfloor t/R\rfloor}g_R^{m-2}\\
\le4\epsilon(2R+1)^4Vg_R^{\lfloor t/R\rfloor-2}.
\end{multline*}
Adding the two parts and summing over $z_A$ and $z_B$ gives the bound.
\end{proof}

The second bound is the first multiplied by half the factor in
parentheses, which with $V$ of order one is below $1$ for $d$ above about
$1.2\cdot10^5$ (Corollary~\ref{cor:fibrecovnumbers}); its floor
$2V^{3/2}\varPhi_R$ is of order $10^{-7011}$.

Comparing two copies along the clusters on which they may differ is the
idea of the disagreement percolation of van den Berg and
Maes~\cite{vdBM94}; here the two copies are independent, they are compared
by an exchange whose weight is the cross-ratio of
Lemma~\ref{lem:groupcross}, and the clusters are those of the union of the
two bad sets. For local observables of the field the
conditional covariance given the labels is added, and the labels enter
through conditional expectations, which change by
Lemma~\ref{lem:groupcross}(a) when the labels far from the observable
change.

\begin{theorem}[the fibre covariance]\label{thm:fibrecov}
Let $N_A$, $N_B$ be sets of blocks at distance $d$, $F$ and $H$ bounded
measurable functions of the active links based in $N_A$ and in $N_B$, and
$R\ge2s+9$, $t\ge R$ integers with $t<d$ and $g_R\le\frac12$. Put $V=\max\{
\lvert N_A^{+t}\rvert,\lvert N_B^{+t}\rvert\}$. Then
\begin{multline*}
\E_c\bigl\lvert\Cov_{\mu^c}(F,H)\bigr\rvert\\
\le\lVert F\rVert\lVert H\rVert V\bigl(10g_R^{\lfloor t/R\rfloor}+
\tfrac94M_{d,t}+\tfrac{17}4\epsilon^{1/2}V^{1/2}\varPhi_R\bigr),
\end{multline*}
and $\Cov_{\mu_L}(F,H)$ differs from the covariance under $\mu_L$ of
$\E_{\mu^c}F$ and $\E_{\mu^c}H$, functions of $c$, by at most the same
bound.
\end{theorem}

\begin{proof}
Fix $c$ and write $\varphi(\omega)=\E_{\mu^c}[F\mid\omega]$, $\psi(\omega)=
\E_{\mu^c}[H\mid\omega]$. Then
\[
\Cov_{\mu^c}(F,H)=\E_{P^c}\Cov_{\mu^c}(F,H\mid\omega)+\Cov_{P^c}(\varphi,
\psi).
\]
\emph{Given the labels.} Let $Y_1=B(\omega)\cup N_A\cup N_B$, $\mathcal C_1$
the union of its $R$-clusters meeting $N_A$, and $\mathcal G_1=\{\mathcal
C_1\subset N_A^{+t}\}$. On $\mathcal G_1$, $N_B\cap\mathcal C_1=\emptyset$
since $d>t$, and Lemma~\ref{lem:groupcross}(b) with $Y=Y_1$, $X=\mathcal C_1$
gives $\lvert\Cov_{\mu^c}(F,H\mid\omega)\rvert\le\frac14\lVert F\rVert\lVert
H\rVert\varDelta(\mathcal C_1,Y_1\setminus\mathcal C_1)$; off
$\mathcal G_1$ the covariance is at most $\lVert F\rVert\lVert H\rVert$. By
Lemma~\ref{lem:labelchains} and~\eqref{eq:groupmean} with $k=1$, $N=N_A$,
$N'=N_B$, and $\lvert N_A^{+R}\rvert,\lvert N_B\rvert\le V$,
\begin{multline*}
\E_c\E_{P^c}\lvert\Cov_{\mu^c}(F,H\mid\omega)\rvert\\
\le\lVert F\rVert\lVert H\rVert V\bigl(2g_R^{\lfloor t/R\rfloor}+\tfrac14
M_{d,t}+\tfrac14\epsilon^{1/2}V^{1/2}\varPhi_R\bigr).
\end{multline*}
\emph{The labels.} Let $Y=\mathsf D\cup N_A\cup N_B$, $\mathcal C_A$ and
$\mathcal C_B$ the unions of its $R$-clusters meeting $N_A$ and $N_B$,
$\mathcal G=\{\mathcal C_A\subset N_A^{+t},\,\mathcal C_B\subset N_B^{+t}\}$,
$\varDelta_A=\varDelta(\mathcal C_A,Y\setminus\mathcal C_A)$ and
$\varDelta_B=\varDelta(\mathcal C_B,Y\setminus\mathcal C_B)$. On $\mathcal
G$, $\mathcal C_A\cap\mathcal C_B=\emptyset$, since an $R$-cluster in
both would lie in $N_A^{+t}$ and contain a block of $N_B$. Let $G=
\varphi(\omega)(\psi(\omega)-\psi(\omega'))$, so that $\Cov_{P^c}(\varphi,
\psi)=\E_{Q^c}G$ and $\lvert G\rvert\le2\lVert F\rVert\lVert H\rVert$, and
let $\chi$ exchange the labels on $\mathcal C_B$ as in the proof of
Theorem~\ref{thm:labelcov}; it preserves $Y$, $\mathcal C_A$, $\mathcal C_B$,
$\mathcal G$, $\varDelta_A$, $\varDelta_B$, and changes the weight by a
factor in $[e^{-\varDelta_B},e^{\varDelta_B}]$. On $\mathcal G$,
Lemma~\ref{lem:groupcross}(a) applied with $X=\mathcal C_A$ to $\omega$,
$\tilde\omega$, which agree on $\mathcal C_A$, and with $X=\mathcal C_B$ to
$\tilde\omega,\omega'$ and to $\tilde\omega',\omega$, which agree on
$\mathcal C_B$, gives
\begin{gather*}
\lvert\varphi(\tilde\omega)-\varphi(\omega)\rvert\le2\lVert F\rVert
\tanh(\varDelta_A/4),\\
\lvert\psi(\tilde\omega)-\psi(\omega')\rvert\le2\lVert H\rVert\tanh
(\varDelta_B/4),
\end{gather*}
and the same for $\psi(\tilde\omega')-\psi(\omega)$. Writing
\[
\begin{split}
G\circ\chi+G&=\bigl(\varphi(\tilde\omega)-\varphi(\omega)\bigr)\bigl(
\psi(\tilde\omega)-\psi(\tilde\omega')\bigr)\\
&\quad+\varphi(\omega)\bigl(\psi(\tilde\omega)-\psi(\omega')-\psi
(\tilde\omega')+\psi(\omega)\bigr)
\end{split}
\]
gives $\lvert G\circ\chi+G\rvert\le4\lVert F\rVert\lVert H\rVert(\tanh
\frac{\varDelta_A}4+\tanh\frac{\varDelta_B}4)$. With $w_x=Q^c(x)+Q^c(\chi x)$ and $w'_x=Q^c(x)-
Q^c(\chi x)$, an orbit $\{x,\chi x\}$ of two points in $\mathcal G$
contributes
\[
\tfrac12w_x\bigl(G+G\circ\chi\bigr)(x)+\tfrac12w'_x\bigl(G-G\circ\chi
\bigr)(x),
\]
with $\lvert G-G\circ\chi\rvert\le4\lVert F\rVert\lVert H\rVert$ and
$\lvert w'_x\rvert\le w_x\tanh(\varDelta_B/2)$, and a fixed point
contributes $\frac12Q^c(x)(G+G\circ\chi)(x)$. With $\tanh u\le u$,
\begin{multline*}
\lvert\Cov_{P^c}(\varphi,\psi)\rvert\le\lVert F\rVert\lVert H\rVert\bigl(
2Q^c(\mathcal G^c)\\
+\E_{Q^c}\bigl[\mathbf 1_{\mathcal G}\bigl(\tfrac12\varDelta_A+\tfrac32
\varDelta_B\bigr)\bigr]\bigr).
\end{multline*}
By Lemma~\ref{lem:labelchains} for $N_A$ and for $N_B$, and
\eqref{eq:groupmean} with $k=2$ for $(N,N')=(N_A,N_B)$ and $(N_B,N_A)$,
\begin{multline*}
\E_c\lvert\Cov_{P^c}(\varphi,\psi)\rvert\\
\le\lVert F\rVert\lVert H\rVert V\bigl(8g_R^{\lfloor t/R\rfloor}+2M_{d,t}
+4\epsilon^{1/2}V^{1/2}\varPhi_R\bigr).
\end{multline*}
Adding the two parts gives the bound. Finally $\Cov_{\mu_L}(F,H)=\E_c
\Cov_{\mu^c}(F,H)+\Cov(\E_{\mu^c}F,\E_{\mu^c}H)$, the last covariance
under the law of $c$.
\end{proof}

The bound has three terms. The first is the chance that the group of an
observable reaches distance $t$; the second is the cross-ratio between the
two groups through the good layer, at the rate $2\alpha_G$ of
Theorem~\ref{thm:layerbound}; the third is the cross-ratio between a group
and the islands at distance more than $R$ from it, in the mean, which is
of order $\epsilon$ and does not decay with $d$. The numbers follow.

\begin{corollary}[the covariances in numbers]\label{cor:fibrecovnumbers}
At $\rho=2.17\cdot10^{-16}$, with $s\in\{1,5\}$, $\beta_W\ge\beta^*$, and
$V$ the volume of Theorem~\ref{thm:labelcov} or~\ref{thm:fibrecov} for the
stated $t$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for $d\ge6s+34$, with $R=2s+9$ and $t=R(\lceil d/(10^4R)\rceil+2)$,
\begin{multline*}
\E_c\lvert\Cov_{P^c}(\phi,\psi)\rvert\le\operatorname{osc}\phi
\operatorname{osc}\psi\,\lvert N_A\rvert\lvert N_B\rvert\,\epsilon\\
\times\Bigl(\frac{\beta_W}{\beta^*}10^{c_s}V^{1/2}e^{-2\alpha_G(1-10^{-4})
d}\\
+4(4s+19)^4Ve^{-\lambda_sd}+10^{-f_s}V^{3/2}\Bigr),
\end{multline*}
with $c_1=26.26$, $\lambda_1=0.0736$, $f_1=7011.8$, $c_5=27.29$, $\lambda_5=
0.0503$, $f_5=8285.9$, and $V\le\lvert N_B\rvert(d/5000+12s+55)^4$;
\item for $d\ge2s+10$, with $R=2s+9$ and $t=R\lceil d/(10^4R)\rceil$,
\begin{multline*}
\E_c\lvert\Cov_{\mu^c}(F,H)\rvert\le\lVert F\rVert\lVert H\rVert\Bigl(
\frac{\beta_W}{\beta^*}10^{a_s}Ve^{-2\alpha_G(1-10^{-4})d}\\
+10^{-a'_s}V^{3/2}\Bigr),
\end{multline*}
with $a_1=22.75$, $a'_1=14062.6$, $a_5=23.77$, $a'_5=16611.8$, and $V\le
\max\{\lvert N_A\rvert,\lvert N_B\rvert\}(d/5000+4s+19)^4$;
\item for $10^8\le d\le10^{100}$, with $R=\lceil2000\sqrt d\rceil$ and
$t=\lfloor d/2\rfloor$,
\[
\E_c\lvert\Cov_{\mu^c}(F,H)\rvert\le10^{-1965}\frac{\beta_W}{\beta^*}
\lVert F\rVert\lVert H\rVert V^{3/2}e^{-\sqrt d/2},
\]
with $V\le\max\{\lvert N_A\rvert,\lvert N_B\rvert\}(d+1)^4$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Dependence on $\beta_W$.} By Theorem~\ref{thm:defects} and Step~6 of
the proof of Theorem~\ref{thm:islandwindow}, $f$ decreases on $[\beta^*,
\infty)$ and $f(\beta^*)=\log q^*$, so $\epsilon\le Mq^*$ and $g_R$ is at
most its value at $\beta^*$. The logarithmic derivative of $b_*=1920r^2
(99.0001\beta_W+4.65\cdot10^6)^2/\beta_W$ is at most $1/\beta_W$, so $b_*
\le(\beta_W/\beta^*)b_*(\beta^*)$. As $f'(\beta)=6/\beta-\rho^2/16$, the
logarithmic derivatives of $b_*\epsilon^{1/2}$ and $b_*\epsilon$ are at
most $4/\beta_W-\rho^2/32$ and $7/\beta_W-\rho^2/16$, both negative since
$\beta^*\rho^2/16>8$; so $\varPhi_R$ and $\epsilon^{1/2}\varPhi_R$ are at
most their values at $\beta^*$. At $\beta^*$ of
Theorem~\ref{thm:islandwindow}, $b_*\nu_s\le10^{22.0833}$ for $s=1$ and
$10^{23.1039}$ for $s=5$, $\sigma(\alpha_G)\le9.831\cdot10^{16}$, and
$-\log g_{2s+9}\ge8105.1$ for $s=1$ and $9571.0$ for $s=5$. Indeed, the
proof of that theorem gives $b_*(\beta^*)\le10^{16.2645}$ and $10^{16.3356}$,
$\sigma(\alpha_G)\le9.831\cdot10^{16}$, $\lvert\log q^*\rvert$ within
$10^{-2}$ of $32481.67$ and $38354.07$, and $\log_{10}(Mq^*)$ within
$10^{-3}$ of $-14102.446$ and $-16652.797$; here $\nu_1=45\cdot11^4$,
$\nu_5=45\cdot19^4$ with $\log19=\log18+2\operatorname{artanh}\frac1{37}$,
and at $\epsilon=Mq^*$
\[
-\log g_R=\tfrac14\bigl(\lvert\log q^*\rvert-4\log11\bigr)-\tfrac12\log2-
4\log(2R+1),
\]
which at $2R+1=4s+19$, that is $23$ and $39=3\cdot13$, lies within
$10^{-2}$ of $8105.13$ and $9571.12$. Every number below is a decimal
logarithm of a product of these factors, computed with $\log10=\log2+
\log5$; and $b_*(\beta^*)\ge1920r^2\cdot99^2\beta^*>10^{16}$, so $10\le
\frac94b_*\nu_s$.

(i) Theorem~\ref{thm:labelcov}: $t\ge3R$, $t\le d/10^4+3R$ and $(6s+34)
(1-10^{-4})\ge6s+33$, so $d\ge t+6$; $d-5-t-2s-9\ge(1-10^{-4})d-8s-41$, so
$11^4M_{d-5,t}\le(\beta_W/\beta^*)10^{c_s}e^{-2\alpha_G(1-10^{-4})d}$ with
$10^{c_s}\ge11^4b_*(\beta^*)\nu_se^{2\alpha_G(8s+41)}$; $\lfloor t/R\rfloor
-2=\lceil d/(10^4R)\rceil$ and $-\log g_R/(10^4R)\ge\lambda_s$; $2\varPhi_R
\le10^{-f_s}$; and $2t+1\le d/5000+12s+55$. (ii)
Theorem~\ref{thm:fibrecov}: $R\le t\le d/10^4+R<d$ for $d\ge2s+10$, and
$d-t-2s-9\ge(1-10^{-4})d-2(2s+9)$. The chain term is at most $10e^{-
\lambda d/(10^4R)}$ with $\lambda=-\log g_R$, and $\lambda/(10^4R)\ge2
\alpha_G$ and $10\le\frac94b_*\nu_s$, so the first two terms are at most
$(\beta_W/\beta^*)\frac92b_*(\beta^*)\nu_se^{4\alpha_G(2s+9)}e^{-2\alpha_G
(1-10^{-4})d}V$; the third is $\frac{17}4b_*\nu_s\sigma(\alpha_G)\epsilon
e^{\alpha_G(2s+8)}V^{3/2}\le10^{-a'_s}V^{3/2}$. (iii) For $d\ge10^8$, $t\ge
d/2-1\ge2000\sqrt d+1\ge R$, and $t/R\ge\sqrt d/4001\ge1$, so $\lfloor t/R
\rfloor\ge\sqrt d/8002$; $R\le2000\cdot10^{50}+1$, where $-\log g_R\ge
7623.9$ for $s=1$ and $9092.0$ for $s=5$. The third term carries
$e^{-\alpha_GR}\le e^{-\sqrt d/2}$, and $d-t-2s-9\ge d/2-2s-9$; the ratios
of the chain and main terms to $e^{-\sqrt d/2}$ decrease in $d$ on $[10^8,
\infty)$, and $V\le V^{3/2}$.

\emph{The numbers}, for $s=1$ and $s=5$. In (i),
\begin{gather*}
\log_{10}\bigl(11^4b_*\nu_se^{2\alpha_G(8s+41)}\bigr)\le26.2596,\ 27.2871,
\\
-\log g_R/(10^4R)\ge0.07368,\ 0.05037,\\
\log_{10}\bigl(2b_*\nu_s\sigma(\alpha_G)(Mq^*)^{1/2}e^{\alpha_G(2s+8)}
\bigr)\\
\le-7011.84,\ -8285.99,
\end{gather*}
which give $c_s$, $\lambda_s$ and $f_s$. In (ii), $-\log g_R/(10^4R)\ge2
\alpha_G$ and
\begin{gather*}
\log_{10}\bigl(\tfrac92b_*\nu_se^{4\alpha_G(2s+9)}\bigr)\le22.742,\
23.766,\\
\log_{10}\bigl(\tfrac{17}4b_*\nu_s\sigma(\alpha_G)Mq^*e^{\alpha_G(2s+8)}
\bigr)\\
\le-14062.73,\ -16612.06,
\end{gather*}
which give $a_s$ and $a'_s$. In (iii), at $2R+1\le4\cdot10^{53}+3$ the
display for $-\log g_R$ gives $\lambda=-\log g_R\ge7623.9$ and $9092.0$, so
that $\lambda/8002>\frac12$. The chain and main ratios are at most
\begin{gather*}
10e^{-(\lambda/8002-1/2)\sqrt d},\\
\tfrac94b_*\nu_se^{-2\alpha_G(d/2-2s-9)+\sqrt d/2};
\end{gather*}
the first decreases in $d$, and the second for $\sqrt d>1/(4\alpha_G)=
1000$. At $d=10^8$ the chain ratio is at most $10^{-1965.2}$ and
$10^{-2761}$, the main ratio at most $10^{-8663.4}$ and $10^{-8662.4}$, and
the coefficient $\frac{17}4b_*\nu_s\sigma(\alpha_G)Mq^*e^{\alpha_G(4s+17)}$
of the third term at most $10^{-14062.7}$ and $10^{-16612}$.
\end{proof}

The groups make the Dobrushin condition on the islands unnecessary in these
bounds: two groups have one cross-ratio. Where that condition holds, as in
Theorem~\ref{thm:islandwindow}(iii), part (ii) of
Lemma~\ref{lem:islandcov} has a constructive proof, by the heat-bath sweep
of F\"ollmer~\cite{Fol82} under Dobrushin's matrix~\cite{Dob68,Dob70},
which needs neither the minimising coupling nor compactness.

\begin{lemma}[the sweep]\label{lem:sweep}
In the setting of Lemma~\ref{lem:islandcov}, with $f,g$ bounded measurable,
suppose that $D=\sum_{n\ge0}C^n$ converges. Let $T_qu(\xi)=\int u(\xi^\eta)
P_q(d\eta\mid\xi)$, let $q_1,q_2,\dots$ run through $\mathcal Q$
cyclically, $u_0=f$ and $u_k=T_{q_k}u_{k-1}$. Then
\begin{gather*}
\Cov_P(f,g)=\sum_{k\ge1}\E_P\bigl[\Cov_{q_k}(u_{k-1},g)\bigr],\\
\sum_{k:\,q_k=q}\delta_q(u_{k-1})\le\sum_{q'}\delta_{q'}(f)D_{q'q},
\end{gather*}
with $\Cov_q$ the covariance under $P_q(\cdot\mid\xi)$ in the coordinate
$q$; hence $\lvert\Cov_P(f,g)\rvert\le\frac14\sum_{q,q'}\delta_{q'}(f)
D_{q'q}\delta_q(g)$.
\end{lemma}

\begin{proof}
The law $P$ is invariant under $T_q$, and $T_qu$ does not depend on
the coordinate $\xi_q$; so $\E_P[(T_qu)g]=\E_P[(T_qu)(T_qg)]$ and $\E_P[ug]=\E_P[(T_qu)(T_qg)]+\E_P
\Cov_q(u,g)$, which gives $\Cov_P(u,g)-\Cov_P(T_qu,g)=\E_P\Cov_q(u,g)$.
For $q'\ne q$, changing $\xi_{q'}$ changes $T_qu$ by at most $\delta_{q'}
(u)+C_{qq'}\delta_q(u)$: the integrand by $\delta_{q'}(u)$, and the law
$P_q(\cdot\mid\xi)$ by $C_{qq'}$ in total variation, against a function of
oscillation $\delta_q(u)$. So the vector $v_k=(\delta_q(u_k))_q$ obeys
$v_k\le v_{k-1}-\tau_ke_{q_k}+\tau_kC_{q_k\cdot}$ with $\tau_k=(v_{k-1})
_{q_k}$, and since $D\ge0$ and $D-CD=I$, $v_kD\le v_{k-1}D-\tau_ke_{q_k}$.
Summing, the accumulated $\tau$ at each $q$ is at most $(v_0D)_q$, the
second claim. In particular $\sum_k\tau_k<\infty$; each $(v_n)_q$ is at
most the sum of the $\tau_k$ since the last visit to $q$, as $C\le1$, so
$v_n\to0$, $\operatorname{osc}u_n\le\sum_q(v_n)_q\to0$ and $\Cov_P(u_n,g)
\to0$. This gives the identity, and $\lvert\Cov_q(u,g)\rvert\le\frac14
\delta_q(u)\delta_q(g)$ by Popoviciu~\cite{Pop35} gives the bound.
\end{proof}

\begin{remark}\label{rem:labelcovopen}
Four things are not proved here. First, the bounds are means over the
coarse field. For a fixed $c$ the labels need not be rare: a coarse
plaquette with $\delta(c_P,I)>\eta$ makes its blocks bad with
$P^c$-probability one. The proofs use rarity only through $\E_cP^c(T\subset
B)=\mu_L(T\subset B)$ and its two-copy form in
Lemma~\ref{lem:labelchains}; a bound for every $c$, or uniform in an
exterior as (D) asks, is not given. Second, the floor. The chains are paid
for at the joining distance $R$, while the islands beyond $R$ enter
$\varDelta$ through $e^{-\alpha_GR}$, so with $R$ fixed the bound stops at
a floor, of order $\epsilon^{3/2}$ in Theorem~\ref{thm:labelcov} and
$\epsilon$ in Theorem~\ref{thm:fibrecov}, and with $R\propto\sqrt d$ it decays as $e^{-\sqrt d/2}$. Decay
at the rate $2\alpha_G$ without a floor needs control of $\log Z^c$ as a
function of the labels of three or more components: the mixed differences
of order $k\ge3$ of $\log Z^c$ over the labels of $k$ components, bounded
by $C^ke^{-2\alpha_G\ell}$ with $\ell$ the length of the shortest tree
joining them. The inputs give the differences of order two, and through
Lemma~\ref{lem:mobius} those of every order in terms of the diameter only;
those of
order three of $\log\tilde K$ are third cumulants of the layer law, which
\eqref{eq:layerbound} does not bound, and $\tilde K$ and $D_z$ depend on
the set $Y$ of components. Third, the covariance of $\E_{\mu^c}F$ and
$\E_{\mu^c}H$ as functions of $c$ is the multiscale part, item (iv) of
Sec.~\ref{ssec:remains}. Fourth, the bounds are consistent with
Proposition~\ref{prop:hiddenbit}: in its mixture the labels are independent
given the hidden bit, which plays the role of $c$, so the covariance under
the fibre law vanishes and the covariance $q^2/16$ is that of the
conditional means; the theorems above use the cross-ratio of
Lemma~\ref{lem:groupcross}, not rarity alone.
\end{remark}

Remark~\ref{rem:labelcovopen} leaves open a covariance bound for the labels
for a fixed coarse field, uniform in the exterior, decaying at the rate
$2\alpha_G$ with no floor. The rest of this subsection determines what the
inputs used above give for one law of the labels. The proof of
Theorem~\ref{thm:labelcov} uses two properties of the laws $P^c$. For a law
$P$ on the labellings of $\Lambda$ and $0<\epsilon'<1$ consider:
\begin{itemize}[leftmargin=*]
\item[$(\mathrm R_{\epsilon'})$] $P(T\subset B)\le\epsilon'^{\lvert T
\rvert}$ for every nonempty set $T$ of blocks pairwise at distance at
least $6$;
\item[$(\mathrm X)$] for every set $Y$ of blocks, every union $X$ of
components of $Y$, $X'=Y\setminus X$, and all labellings $\omega,\omega'$
of positive probability with $B(\omega),B(\omega')\subset Y$, the
labellings $\omega^\natural=(\omega'_X,\omega_{X'})$ and $\omega'^\natural
=(\omega_X,\omega'_{X'})$ have positive probability and
\[
e^{-\varDelta}\le\frac{P(\omega^\natural)P(\omega'^\natural)}{P(\omega)
P(\omega')}\le e^{\varDelta},
\]
with $\varDelta=\min\{\varDelta(X,X'),\varDelta(X',X)\}$.
\end{itemize}
For every coarse field $c$ the law $P^c$ has $(\mathrm X)$, by
Lemma~\ref{lem:groupcross}(c), and the law of the labels under $\mu_L$
has $(\mathrm R_\epsilon)$.

\begin{lemma}[one law]\label{lem:onelaw}
Let $P$ be a law on the labellings of $\Lambda$ with $(\mathrm X)$ and
$(\mathrm R_{\epsilon^{1/2}})$, and let $N_A,N_B,\phi,\psi$ be as in
Theorem~\ref{thm:labelcov}. Then $\lvert\Cov_P(\phi,\psi)\rvert$ obeys both
bounds of Theorem~\ref{thm:labelcov}, with the same constants. In
particular this holds for every law with $(\mathrm X)$ and $(\mathrm
R_\epsilon)$.
\end{lemma}

\begin{proof}
Run the proof of Theorem~\ref{thm:labelcov} with $P^c$ replaced by $P$,
$Q^c$ by $Q=P\otimes P$, and the means $\E_c$ omitted. The exchange and the
orbit decomposition use $(\mathrm X)$ only. The mean over $c$ enters
through the probabilities, under $Q$, of events $\{T_1\subset B(\omega),
\,T_2\subset B(\omega')\}$ with $T=T_1\cup T_2$ pairwise at distance at
least $6$, which the proof bounds by $\epsilon^{\lvert T\rvert/2}$, and
through $\mu_L(z_A,z_B\in B)\le\epsilon^2$ in the first bound. Under $Q$
the first probability is $P(T_1\subset B)P(T_2\subset B)\le
\epsilon^{\lvert T\rvert/2}$ by $(\mathrm R_{\epsilon^{1/2}})$, with
$P(\emptyset\subset B)=1$; it covers the means of $J_{z_Az_B}$, at most
$2\epsilon$, of $J_{z_Az_B}\mathbf 1[y\in\mathsf D]$, at most $4
\epsilon^{3/2}$, and of $J_{z_Az_B}\mathbf 1\{T\subset\mathsf D\}$ along a
chain, at most $2\epsilon(2\epsilon^{1/2})^{\lvert T\rvert}$. In the first
bound the mean of $J_{z_Az_B}$ is at most $P(z_A,z_B\in B)+P(z_A\in B)P(z_B
\in B)\le2\epsilon$. Every other step is pointwise in the labellings.
Finally $\epsilon^{\lvert T\rvert}\le\epsilon^{\lvert T\rvert/2}$.
\end{proof}

\begin{proposition}[fixed coarse fields]\label{prop:fixedgood}
Let $\mathcal G_\Lambda$ be the set of coarse fields $c$ for which $P^c$
has $(\mathrm R_{\epsilon^{1/2}})$. Then
\[
\mu_L\{V^\sharp\notin\mathcal G_\Lambda\}\le(1+\epsilon^{1/2})^{\lvert
\Lambda\rvert}-1,
\]
which is at most $2\lvert\Lambda\rvert\epsilon^{1/2}$ when $\lvert\Lambda
\rvert\epsilon^{1/2}\le1$, and for every $c\in\mathcal G_\Lambda$ the
covariance $\lvert\Cov_{P^c}(\phi,\psi)\rvert$ obeys both bounds of
Theorem~\ref{thm:labelcov}. No coarse field with a coarse plaquette
$\delta(c_P,I)>\eta$ lies in $\mathcal G_\Lambda$.
\end{proposition}

\begin{proof}
For a set $T$ of blocks, $\E_cP^c(T\subset B)=\mu_L(T\subset B)\le
\epsilon^{\lvert T\rvert}$ when $T$ is pairwise at distance at least $6$,
so by Markov's inequality the law of $V^\sharp$ gives the set $\{c:
P^c(T\subset B)>\epsilon^{\lvert T\rvert/2}\}$ mass at most
$\epsilon^{\lvert T\rvert/2}$. The union over the nonempty sets $T\subset
\Lambda$ has mass at most $\sum_{T\ne\emptyset}\epsilon^{\lvert T
\rvert/2}=(1+\epsilon^{1/2})^{\lvert\Lambda\rvert}-1\le e^{\lvert\Lambda
\rvert\epsilon^{1/2}}-1$, and $e^x-1\le2x$ on $[0,1]$. For $c\in\mathcal
G_\Lambda$, $P^c$ has $(\mathrm X)$ by Lemma~\ref{lem:groupcross}(c), and
Lemma~\ref{lem:onelaw} applies. A coarse plaquette with $\delta(c_P,I)>
\eta$ makes its corner bad with $P^c$-probability one, and $1>
\epsilon^{1/2}$.
\end{proof}

The floor of Theorem~\ref{thm:labelcov} comes from the joining distance
$R$; with $R$ of order $\sqrt d$ it becomes a stretched exponential, as for
the fibre in Corollary~\ref{cor:fibrecovnumbers}(iii).

\begin{corollary}[the labels, stretched]\label{cor:labelstretched}
At $\rho=2.17\cdot10^{-16}$, with $s\in\{1,5\}$, $\beta_W\ge\beta^*$ and
$10^8\le d\le10^{100}$, both $\E_c\lvert\Cov_{P^c}(\phi,\psi)\rvert$ and,
for every $c\in\mathcal G_\Lambda$, $\lvert\Cov_{P^c}(\phi,\psi)\rvert$
are at most
\[
\operatorname{osc}\phi\operatorname{osc}\psi\,\lvert N_A\rvert\lvert
N_B\rvert\,10^{-u_s}V^{3/2}e^{-\sqrt d/20},
\]
with $u_1=21114.2$, $u_5=24938.6$ and $V\le\lvert N_B\rvert(d+1)^4$.
\end{corollary}

\begin{proof}
Take $R=\lceil200\sqrt d\rceil$ and $t=\lfloor d/2\rfloor$ in
Theorem~\ref{thm:labelcov}, or in Lemma~\ref{lem:onelaw}. For $d\ge10^8$,
$t\ge d/2-1\ge2R$, $d\ge t+6$, $2R+1\le401\sqrt d$ and $t/R\ge\sqrt d/401$,
so $\lfloor t/R\rfloor-2\ge\sqrt d/401-3>0$; $R\le200\cdot10^{50}+1$, where
$-\log g_R\ge7633.1$ for $s=1$ and $9101.2$ for $s=5$. The three terms of
the bracket, multiplied by the factor $\epsilon$ in front, are bounded as
follows. The far term $2V^{3/2}\varPhi_R$ carries $e^{-\alpha_GR}\le
e^{-\sqrt d/20}$, since $200\alpha_G=\frac1{20}$, with coefficient
$2b_*\nu_s\sigma(\alpha_G)\epsilon^{1/2}e^{\alpha_G(4s+17)}$. The main term
has $d-5-t-2s-9\ge d/2-2s-14$, and its ratio to $e^{-\sqrt d/20}$,
$11^4b_*\nu_se^{2\alpha_G(2s+14)}e^{-\alpha_Gd+\sqrt d/20}$, decreases on
$[10^8,\infty)$. The chain term is at most $4\cdot401^4d^2Ve^{3\lambda}
e^{-\lambda\sqrt d/401}$ with $\lambda=-\log g_R$, and its ratio to
$e^{-\sqrt d/20}$ decreases on $[10^8,\infty)$ since $\lambda/401>\frac1
{20}+4\cdot10^{-4}$. By the monotonicity in the proof of
Corollary~\ref{cor:fibrecovnumbers}, $\epsilon b_*$, $\epsilon^{3/2}b_*$
and $g_R$ are at most their values at $\beta^*$. At $\beta^*$ and
$d=10^8$, the coefficient of the far term times $\epsilon$ is at most
$10^{-21114.22}$ for $s=1$ and $10^{-24938.64}$ for $s=5$, and the main
and chain ratios are below $10^{-24000}$ and $10^{-86000}$; with $V^{1/2},
V\le V^{3/2}$ and $2t+1\le d+1$ this gives the bound.

\emph{The numbers} come from the factors listed in the proof of
Corollary~\ref{cor:fibrecovnumbers}. The display for $-\log g_R$ there at
$2R+1\le4\cdot10^{52}+3$ gives $\lambda\ge7633.1$ and $9101.2$. With
$\epsilon\le Mq^*$, the decimal logarithm of $2b_*\nu_s\sigma(\alpha_G)
(Mq^*)^{3/2}e^{\alpha_G(4s+17)}$ is at most $-21114.28$ for $s=1$ and
$-24938.79$ for $s=5$; that of $11^4b_*\nu_se^{2\alpha_G(2s+14)}e^{-\alpha_G
d+\sqrt d/20}Mq^*$ at $d=10^8$ is at most $-24716$ and $-27265$; and the
chain ratio times $\epsilon$ is at most $4\cdot401^4d^2e^{-\lambda(\sqrt
d/401-3)+\sqrt d/20}Mq^*$, whose decimal logarithm at $d=10^8$ is at most
$-86581$ and $-103119$.
\end{proof}

The next theorem shows that no argument which uses only $(\mathrm X)$ and a
rarity bound does better: for a fixed coarse field nothing crosses a bad
component, and with rarity the decay is at best a stretched exponential.

\begin{theorem}[what rarity and the group cross-ratios give]
\label{thm:fixedobstruction}
Let $s\ge1$, $\alpha_G$ and $b_*\nu_s\ge1$ be as above, and let $d\ge2$ be
an integer, on a torus of side larger than $2d$; let $a$ and $b=a+de_1$ be
two blocks.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $J\ge0$ there is a law $P$ with $(\mathrm X)$, under which
the blocks $a+ie_1$, $0<i<d$, are bad with probability one, such that
\[
\Cov_P\bigl(\mathbf 1[a\in B],\mathbf 1[b\in B]\bigr)=\tfrac14\tanh
\tfrac J4 ;
\]
in it every second difference of $\log P$ between the labels of two sets
of blocks at distance at least $2s+9$, all other labels fixed, vanishes.
\item Let $0<\epsilon'\le e^{-3}$, $\varkappa=\log(e/\epsilon')$ and
$h_*=\lceil\varkappa/(2\alpha_G)\rceil$, and suppose $h_*\ge2s+9$. If
$d=m^2h_*$ with an integer $m\ge1$, there is a law $P$ with $(\mathrm X)$
and $(\mathrm R_{\epsilon'})$ such that
\begin{multline*}
\Cov_P\bigl(\mathbf 1[a\in B],\mathbf 1[b\in B]\bigr)\ge\tfrac12
e^{-(2m+1)\varkappa-2\alpha_Gm}\\
=\tfrac12e^{-\varkappa}\exp\bigl(-(2\varkappa+2\alpha_G)\sqrt{d/h_*}
\bigr).
\end{multline*}
In it the mixed difference of order $m+1$ of $\log P$ over the labels of
the blocks $a+jmh_*e_1$, $0\le j\le m$, equals $e^{-2\alpha_Gd/m}$.
\end{enumerate}
Consequently no bound
\[
\lvert\Cov_P(\phi,\psi)\rvert\le C\operatorname{osc}\phi
\operatorname{osc}\psi\,\lvert N_A\rvert\,\lvert N_B\rvert\,e^{-\kappa d}
\]
with $C<\infty$ and $\kappa>0$ holds for all laws with $(\mathrm X)$ and
$(\mathrm R_{\epsilon'})$; with $\kappa=2\alpha_G$ and $C\epsilon'$ in place
of $C$ it fails at $d=9h_*$ for every $C<e^{3\varkappa-6\alpha_G}/(2e)$.
\end{theorem}

\begin{proof}
(i) Let $K=\{a+ie_1:0<i<d\}$, a set connected at distance one. Let $P$
give the labellings with $B=K\cup B_0$, $B_0\subset\{a,b\}$, the weights
$Z_{11}=Z_{00}=e^{J/2}$ and $Z_{10}=Z_{01}=1$, the indices being the
labels of $a$ and $b$, and every other labelling the weight zero; by
Corollary~\ref{cor:twolabels} the covariance is $\frac14\tanh(J/4)$. Let
$Y$, $X$, $\omega$, $\omega'$ be as in $(\mathrm X)$. Then $K\subset Y$,
and $a$ and $b$, when they lie in $Y$, lie in the component of $Y$ that
contains $K$, since they are at distance one from $K$. If $X$ contains
that component, $\omega^\natural$ and $\omega'^\natural$ agree with
$\omega'$ and $\omega$ at $a$ and $b$; otherwise they agree with $\omega$
and $\omega'$ there. Every other block has the same label in all four
labellings, so the ratio in $(\mathrm X)$ is one. Two sets at distance at
least $2s+9$ off which every block is good contain $K$ in one of them,
and $a$ and $b$, when bad, in the same one; so the label of only one of
them varies, and the second difference vanishes.

(ii) Put $h=mh_*$, $y_j=a+jhe_1$ for $0\le j\le m$, $S=\{y_0,\dots,y_m\}$,
$k=m+1$, $p=\epsilon'/e$ and $J=e^{-2\alpha_Gh}\le1$. Let $P$ give the
labelling with bad set $A\subset S$ the probability
\[
P(A)=\frac1N\,p^{\lvert A\rvert}(1-p)^{k-\lvert A\rvert}e^{J\mathbf 1[A
=S]},
\]
with $N=1+(e^J-1)p^k$, and every other labelling the probability zero.

\emph{Rarity.} For $T\subset S$ nonempty, $P(T\subset B)=(p^{\lvert T
\rvert}+(e^J-1)p^k)/N\le e^Jp^{\lvert T\rvert}\le e^{1-\lvert T\rvert}
\epsilon'^{\lvert T\rvert}\le\epsilon'^{\lvert T\rvert}$; for $T\not
\subset S$ it vanishes.

\emph{The cross-ratios.} With $\sigma_j=\mathbf 1[y_j\in B]$, $\log P=
\mathrm{const}+\lvert B\rvert\log\frac p{1-p}+J\prod_j\sigma_j$. In
$(\mathrm X)$ the bad sets of the four labellings lie in $S$, and
$\lvert B(\omega^\natural)\rvert+\lvert B(\omega'^\natural)\rvert=\lvert
B(\omega)\rvert+\lvert B(\omega')\rvert$. If $S\not\subset Y$, some $y_j$
is good in all four and the products vanish. If $S\subset X$ or $S\subset
X'$, the two products on each side are the same. Otherwise, with $x,x'$
the products over $S\cap X$ in $\omega,\omega'$ and $z,z'$ those over
$S\cap X'$, the logarithm of the ratio is $J(x'z+xz'-xz-x'z')=-J(x-x')
(z-z')$, of modulus at most $J$; and two consecutive blocks $y_j,y_{j+1}$
lie on different sides, at distance $h$, so that both $\varDelta(X,X')$
and $\varDelta(X',X)$ are at least $b_*\nu_se^{-2\alpha_G(h-2s-9)}\ge J$.

\emph{The covariance.} $P(a\in B)=(p+(e^J-1)p^k)/N$ and $P(a,b\in B)=(p^2
+(e^J-1)p^k)/N$, so
\[
\Cov_P\bigl(\mathbf 1[a\in B],\mathbf 1[b\in B]\bigr)=\frac{(e^J-1)p^k
(1-p)^2}{N^2}\ge\tfrac12Jp^k,
\]
since $e^J-1\ge J$, $p\le e^{-4}$ and $N\le1+2p^2$. As $2\alpha_Gh_*\le
\varkappa+2\alpha_G$, $J\ge e^{-m\varkappa-2\alpha_Gm}$, and $p^k=
e^{-(m+1)\varkappa}$; with $m=\sqrt{d/h_*}$ this is the bound. The mixed
difference of order $k$ over $\sigma_0,\dots,\sigma_m$ of the linear part
vanishes, as $k\ge2$, and that of $J\prod_j\sigma_j$ is $J=e^{-2\alpha_G
d/m}$.

\emph{The consequence.} For fixed $C$ and $\kappa>0$ the lower bound of
(ii) exceeds $Ce^{-\kappa d}$ for $d=m^2h_*$ and $m$ large. With $\kappa=
2\alpha_G$, $2\alpha_Gd\ge m^2\varkappa$ and $\epsilon'=e^{1-\varkappa}$,
so the ratio of the covariance to $C\epsilon'e^{-2\alpha_Gd}$ is at least
$e^{(m^2-2m)\varkappa-2\alpha_Gm-1}/(2C)$, which at $m=3$ exceeds one for
$C<e^{3\varkappa-6\alpha_G}/(2e)$.
\end{proof}

At $\epsilon'=10^{-14102.4}$, the bound on $\epsilon$ for $s=1$,
$\varkappa\in[32472.97,32472.98]$, $h_*=64945953$, and the law of (ii)
has covariance at least $\frac12e^{-\varkappa}e^{-8.06\sqrt d}$ at
$d=m^2h_*$; for $s=5$, $\epsilon'=10^{-16652.7}$, $h_*=76690518$ and the
exponent is $8.76\sqrt d$. By Lemma~\ref{lem:onelaw} every law with
$(\mathrm X)$ and $(\mathrm R_\epsilon)$ obeys the bound of
Corollary~\ref{cor:labelstretched}. Within this class the decay is
therefore a stretched exponential, with the coefficient of $\sqrt d$
between $\frac1{20}$ and $8.06$ for $s=1$; at $d=9h_*\le5.85\cdot10^8$ a
bound $C\epsilon e^{-2\alpha_Gd}$ already needs $C\ge10^{42307}$. The laws
of (ii) are made of one interaction among $m+1$ rare blocks at spacing
$d/m$, which the group cross-ratios charge only through the spacing; a
cluster expansion and a coupling that use only $(\mathrm X)$ and rarity
are both subject to (ii).

The pair comparison of Theorem~\ref{thm:manyislands} is an input of
another kind: it bounds the second difference of two islands with the
labels of all the others fixed, in every such environment, and it controls
the differences of every order.

\begin{lemma}[differences of higher order]\label{lem:mobius}
Let the data and hypotheses be those of Theorem~\ref{thm:manyislands},
with the index set $\mathcal I=\mathcal K\cup\mathcal Q$, $\lvert\mathcal
K\rvert=k\ge2$, two patterns $\omega_u^0,\omega_u^1$ on $I_u$ for $u\in
\mathcal K$ and one pattern on $I_q$ for $q\in\mathcal Q$. For
$\varsigma\in\{0,1\}^{\mathcal K}$ let $Z(\varsigma)$ be the weight of the
event that the labels of $\Lambda$ are $\omega_u^{\varsigma_u}$ on $I_u$,
$u\in\mathcal K$, the given patterns on the $I_q$ and good elsewhere, and
suppose $Z(\varsigma)>0$ for all $\varsigma$. Then
\[
\Bigl|\sum_{\varsigma}(-1)^{k-\lvert\varsigma\rvert}\log Z(\varsigma)
\Bigr|\le2^{k-2}\min_{u\ne v\in\mathcal K}\varDelta_*(u,v),
\]
with $\lvert\varsigma\rvert=\sum_u\varsigma_u$ and $\varDelta_*(u,v)$ the
quantity $\varDelta_*$ of Theorem~\ref{thm:manyislands} for $a=u$, $b=v$
and the sets $I_w$, $w\in\mathcal I\setminus\{u,v\}$, in the role of
$\mathcal Q$.
\end{lemma}

\begin{proof}
The numbers $\varDelta_{uv}$, $S_u$, $C$ and $D$ of
Theorem~\ref{thm:manyislands} depend on the sets $I_w$, on $\Lambda_2$
and on $\beta_W$, and not on the patterns, since $\tilde K$ and $\mathcal
U$ are the same in all sectors by Lemma~\ref{lem:manykernel}(i). Fix
$u\ne v$ and, for $\varsigma'\in\{0,1\}^{\mathcal K\setminus\{u,v\}}$,
let $D(\varsigma')$ be the second difference $\log Z_{11}+\log Z_{00}-
\log Z_{10}-\log Z_{01}$ in $(\varsigma_u,\varsigma_v)$ with the other
indices equal to $\varsigma'$. These four weights are those of
Theorem~\ref{thm:manyislands} with the sets $I_w$, $w\ne u,v$, carrying
the patterns $\omega_w^{\varsigma'_w}$, so $\lvert D(\varsigma')\rvert\le
\varDelta_*(u,v)$. The sum in the statement is $\sum_{\varsigma'}(-1)^{k-2-
\lvert\varsigma'\rvert}D(\varsigma')$, which has $2^{k-2}$ terms.
\end{proof}

Under the weighted Dobrushin condition of
Corollary~\ref{cor:islandchains} the right side is at most
$2^{k-2}(\varDelta_{uv}+e^{-2\vartheta\alpha_G\ell(u,v)}T_uT_v/(4(1-
\theta)))$ for the pair $u,v$ of largest $\ell(u,v)$, so the differences of
order $k$ decay with the diameter of the $k$ sets in the pseudometric
$\ell$. In the laws of Theorem~\ref{thm:fixedobstruction}(ii) the pair
$y_0,y_m$, with the blocks of $S$ between them bad, has second difference
$e^{-2\alpha_Gd/m}$ at distance $d$, so a pair bound that decays with the
distance as in Corollary~\ref{cor:islandchains} excludes them.

\begin{remark}\label{rem:fixedcopen}
For a fixed coarse field the results above give the following.
Proposition~\ref{prop:fixedgood} gives the bounds of
Theorem~\ref{thm:labelcov} for every coarse field outside a set of
probability at most $2\lvert\Lambda\rvert\epsilon^{1/2}$, and
Corollary~\ref{cor:labelstretched} decay as $e^{-\sqrt d/20}$ for
$10^8\le d\le10^{100}$, with no floor in that range. Decay at the rate
$2\alpha_G$ is not proved, for three reasons. First, by
Theorem~\ref{thm:fixedobstruction}(ii) it does not follow from rarity and
the group cross-ratios of Lemma~\ref{lem:groupcross}, which are all that
the proofs of Theorems~\ref{thm:labelcov} and~\ref{thm:fibrecov} use.
Second, Lemma~\ref{lem:mobius} bounds the differences of order $k$ by the
diameter of the $k$ sets, while a cluster expansion in the labels, through
the criterion of Koteck\'y and Preiss~\cite{KP86}, needs the length of
the shortest tree joining them, as in Remark~\ref{rem:labelcovopen}; with
the diameter the sum over $k$ islands in a ball of radius $D$ carries the
entropy $D^{4(k-1)}$, which the rarity pays only while $\epsilon D^4$ is
small, and the pair bound decays only where the weighted Dobrushin
condition holds. Third, uniformity in the coarse field and in the exterior
is excluded for these inputs by Theorem~\ref{thm:fixedobstruction}(i): for
a coarse field whose coarse plaquettes with $\delta(c_P,I)>\eta$ have
corners joining a neighbourhood of $N_A$ to one of $N_B$, the labels of
$N_A$ and $N_B$ adjoin one component that is bad for every labelling, and
neither Lemma~\ref{lem:groupcross} nor Theorem~\ref{thm:manyislands}
bounds anything across it. A bound uniform in the coarse field therefore
needs the response of the law across the interior of a bad component,
which no result here gives, and a bound at the rate $2\alpha_G$ for the
coarse fields of $\mathcal G_\Lambda$ needs the tree form of the
differences of order three and more. The statement of item (ii) of
Sec.~\ref{ssec:remains} is accordingly posed in the mean over the coarse
field or for the coarse fields of $\mathcal G_\Lambda$.
\end{remark}

The tree form named in Remarks~\ref{rem:labelcovopen}
and~\ref{rem:fixedcopen} asks for a bound $C_0C^ke^{-2\alpha_G\ell}$ on the
mixed differences of order $k\ge3$, with $\ell$ the length of the
shortest tree joining the $k$ sets. The next two propositions show that
it follows neither from the second differences in every environment,
which are all that Lemma~\ref{lem:mobius} uses, nor from the layer
bound~\eqref{eq:layerbound}, which is all that the proof of
Theorem~\ref{thm:manyislands} uses of the layer law. The length of a tree
whose vertices are blocks is the sum of the distances of its edges.

\begin{proposition}[pair bounds give the diameter form]\label{prop:pairsonly}
Let $s\ge1$, $\alpha_G$ and $b_*\nu_s\ge1$ be as above, $0<\epsilon'<1$,
$3\le k\le16$, $D\ge2s+9$ an integer, and on a torus of side larger than
$2D$ let $S$ be a set of $k$ vertices of a cube $a+\{0,D\}^4$, so that
any two blocks of $S$ are at distance $D$. Put $J=e^{-2\alpha_G(D-2s-9)}$.
There is a law $P$ with $(\mathrm X)$ and $(\mathrm R_{\epsilon'})$ such
that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item every second difference of $\log P$ between the labels of two sets
of blocks at distance $t$, all other labels fixed, vanishes unless both
sets meet $S$, and then $t\le D$ and its modulus is at most $J\le
e^{-2\alpha_G(t-2s-9)}$;
\item the mixed difference of order $k$ of $\log P$ over the labels of the
blocks of $S$ equals $J$;
\item every tree whose vertices include $S$ has length at least $kD/2$.
\end{enumerate}
So the bound of Lemma~\ref{lem:mobius} by the second differences of a
pair, in every environment, is attained up to its factor $2^{k-2}$, while a bound
$C_0C^ke^{-2\alpha_G\ell}$ fails for this law as soon as $\alpha_G(k-2)D>
\log(C_0C^k)-2\alpha_G(2s+9)$.
\end{proposition}

\begin{proof}
Put $p=\epsilon'/e$ and let $P$ give the labelling with bad set $A\subset
S$ the probability $N^{-1}p^{\lvert A\rvert}(1-p)^{k-\lvert A\rvert}e^{J
\mathbf 1[A=S]}$, with $N=1+(e^J-1)p^k$, and every other labelling the
probability zero; this is the law of the proof of
Theorem~\ref{thm:fixedobstruction}(ii) on the set $S$. For $T\subset S$
nonempty, $P(T\subset B)=(p^{\lvert T\rvert}+(e^J-1)p^k)/N\le e^Jp^{\lvert
T\rvert}\le e^{1-\lvert T\rvert}\epsilon'^{\lvert T\rvert}\le\epsilon'^{
\lvert T\rvert}$, as $J\le1$, and for $T\not\subset S$ it vanishes; this
is $(\mathrm R_{\epsilon'})$. With $\sigma_y=\mathbf 1[y\in B]$, on the
labellings of positive probability $\log P=\mathrm{const}+\lvert B\rvert
\log\frac p{1-p}+J\prod_{y\in S}\sigma_y$. In $(\mathrm X)$ the
computation of the proof of Theorem~\ref{thm:fixedobstruction}(ii) gives
the ratio $e^{-J(x-x')(z-z')}$, which is one unless $S$ meets both $X$ and
$X'$; then some $y\in S\cap X$ and $y'\in S\cap X'$ are at distance $D$, so
both $\varDelta(X,X')$ and $\varDelta(X',X)$ are at least $b_*\nu_se^{
-2\alpha_G(D-2s-9)}\ge J$. (i) The linear part has no second differences,
and the second difference of $J\prod_y\sigma_y$ between two sets is $J$
times the product of the differences of the two partial products and of
the fixed labels of the rest of $S$, so its modulus is at most $J$, and it
vanishes unless both sets meet $S$; then $t\le D$. (ii) The mixed
difference of order $k\ge2$ of the linear part vanishes, and that of
$J\prod_y\sigma_y$ is $J$. (iii) A closed walk around a tree of length
$\lambda$ that starts at a block of $S$ and traverses each edge twice has
length $2\lambda$ and visits every block of $S$. Cut it at the first visits of the $k$ blocks of $S$: it
falls into $k$ walks, each between two distinct blocks of $S$, so each of
length at least $D$, and $2\lambda\ge kD$. For the last assertion,
$J>C_0C^ke^{-\alpha_GkD}$ is the inequality stated, and
$\ell\ge kD/2$.
\end{proof}

\begin{proposition}[the layer bound and third cumulants]
\label{prop:layerthird}
Let $\alpha>0$, $D>0$, and give three sites $1,2,3$ the distances
$d(i,j)=D$ for $i\ne j$. For $x\in\R^3$ let $\mu_x$ be the probability
measure on $\R^3$ with density proportional to $e^{-U(z;x)}$,
\[
U(z;x)=\tfrac12\lvert z\rvert^2+J\sin z_1\sin z_2\sin z_3-x\cdot z,\qquad
J=\tfrac16e^{-\alpha D},
\]
and let $K(x)=\int e^{-U(z;x)}\,dz$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every $x$, every $\varphi$ with $\lvert\varphi(i)-\varphi(j)
\rvert\le d(i,j)$ and all smooth $F,H$ with bounded derivatives,
\[
\lvert\Cov_{\mu_x}(F,H)\rvert\le2\,\bigl\lVert e^{-\alpha\varphi}\nabla
F\bigr\rVert_{L^2(\mu_x)}\bigl\lVert e^{\alpha\varphi}\nabla H
\bigr\rVert_{L^2(\mu_x)},
\]
which is~\eqref{eq:layerbound} with $\mathcal A=2$ and the rate $\alpha$;
\item $\lvert\partial_{x_i}\partial_{x_j}\log K(x)\rvert=\lvert\Cov_{\mu_x}
(z_i,z_j)\rvert\le2e^{-\alpha D}$ for $i\ne j$ and every $x$;
\item $\partial_{x_1}\partial_{x_2}\partial_{x_3}\log K(0)$ is the third
cumulant of $z_1,z_2,z_3$ under $\mu_0$, of modulus at least
$\frac1{30}e^{-\alpha D}$, while every tree joining the three sites has
length at least $\frac32D$.
\end{enumerate}
So~\eqref{eq:layerbound}, at every $x$ and with the second derivatives of
$\log K$ decaying at the rate $\alpha$, gives no bound $Ce^{-\alpha\ell}$
on the third derivatives, with $\ell$ the length of the shortest joining
tree: here $C\ge\frac1{30}e^{\alpha D/2}$ for every $D$.
\end{proposition}

\begin{proof}
(i) Write $\operatorname{Hess}_zU=I+JM$, where the entries of $M$ are
$-\sin z_1\sin z_2\sin z_3$ on the diagonal and $\cos z_i\cos z_j\sin z_k$
off it, all of modulus at most one. With $w=e^{\alpha\varphi}$ the entries
of $wMw^{-1}$ have modulus at most $e^{\alpha D}$, so $\lVert J\,wMw^{-1}
\rVert\le3Je^{\alpha D}=\frac12$, and the same holds for $M$. The
potential is smooth with bounded derivatives of order at least two and
$\operatorname{Hess}_zU\ge\frac12$, and the weighted Helffer--Sj\"ostrand
representation in the proof of Theorem~\ref{thm:chartdecay}(ii) applies:
$\operatorname{Re}\langle u,\mathcal A_wu\rangle\ge(1-\frac12)\lVert u
\rVert^2$, so $\lVert\mathcal A_w^{-1}\rVert\le2$ and (i) follows.
(ii) $\log K(x)-\log K(0)=\log\E_{\mu_0}e^{x\cdot z}$, so the derivatives of
$\log K$ are the joint cumulants of $z$ under $\mu_x$; the second ones are
covariances, and (i) with $F=z_i$, $H=z_j$ and $\varphi=-d(\cdot,i)$
gives $2e^{-\alpha D}$.
(iii) $U(\cdot;0)$ is invariant under $(z_1,z_2)\mapsto(-z_1,-z_2)$ and
$(z_1,z_3)\mapsto(-z_1,-z_3)$, so $\E_{\mu_0}z_i=0$ and the third cumulant
is $\E_{\mu_0}z_1z_2z_3$. Let $\gamma_1$ be the standard Gaussian measure
on $\R$, $a_n=\int t\sin^nt\,d\gamma_1$ and $b_n=\int\sin^nt\,d\gamma_1$.
Expanding $e^{-J\sin z_1\sin z_2\sin z_3}$, which is legitimate since the
product is bounded,
\[
\E_{\mu_0}z_1z_2z_3=\frac{\sum_n(-J)^na_n^3/n!}{\sum_n(-J)^nb_n^3/n!} .
\]
By parity $a_n=0$ for even $n$ and $b_n=0$ for odd $n$; $b_0=1$ and
$b_n\ge0$; $\lvert a_n\rvert\le\int t^2d\gamma_1=1$ for $n\ge1$, since
$\lvert\sin t\rvert\le\min\{1,\lvert t\rvert\}$; and $a_1=\int\cos t\,
d\gamma_1=e^{-1/2}$ by Gaussian integration by parts. So the numerator has
modulus at least $Je^{-3/2}-(\sinh J-J)$ and the denominator lies in
$[1,\cosh J]$. As $(2i+1)!\ge6\,(2i-2)!$, $\sinh J-J\le\frac{J^3}6\cosh J$,
and with $J\le\frac16$, $\cosh J<1.014$ and $e^{-3/2}>0.2231$, as $e^{3/2}
<2.71829\cdot1.64873<4.482$,
\[
\lvert\E_{\mu_0}z_1z_2z_3\rvert\ge\frac{J(0.2231-0.0047)}{1.014}>
\frac J5=\frac{e^{-\alpha D}}{30}.
\]
The bound on trees is Proposition~\ref{prop:pairsonly}(iii) with $k=3$.
\end{proof}

\begin{remark}\label{rem:treeform}
The tree form of the differences of order three and more is therefore
not proved, and Propositions~\ref{prop:pairsonly} and~\ref{prop:layerthird}
locate what it needs. In the law of Proposition~\ref{prop:layerthird} the
third cumulant is carried by the term $J\sin z_1\sin z_2\sin z_3$, whose
mixed third derivative couples three sites at mutual distance $D$ with
size $e^{-\alpha D}$. The differences of order three of $\log\tilde K$ are
third cumulants of the layer law (Remark~\ref{rem:labelcovopen}), and a
proof of their tree form needs two inputs that~\eqref{eq:layerbound} does
not contain: a bound in tree form on the mixed derivatives of order three
of $\mathcal U$ in the coordinates $z$ and in the island coordinates, and
a weighted representation of the third cumulants of $\mu_{x,y}$ through
the Helffer--Sj\"ostrand operator and these derivatives, valid on the box
$D_z$ with its walls. The proof of~\eqref{eq:layerbound} reaches the walls
through the approximations $H_n$ of the proof of
Theorem~\ref{thm:chartdecay}(ii), whose derivatives of order three grow
with $n$, so that argument gives no bound on third cumulants uniform in
$n$; Theorem~\ref{thm:thirdcumulant} below avoids them at the cost of
half the rate, and Theorem~\ref{thm:thirdtree} at the full rate under a
bound in tree form on the derivatives of order three of $\mathcal U$.
With both inputs the
differences of $\log\tilde K$ would still have to be carried to those of
$\log Z^c$ through the island weights, and uniformity in the coarse field
stays excluded by Theorem~\ref{thm:fixedobstruction}(i).
\end{remark}

The proof of~\eqref{eq:layerbound} uses one property of the layer law, a
weighted lower bound on the Hessian of a smooth approximation, and this
property bounds the third cumulants in tree form at half the rate of the
covariances, with the walls of $D_z$ included; it gives no tree form
uniform in the order. Let $E$ be a finite set with a metric $d$, and for
$e\in E$ let $\mathbb V_e$ be a Euclidean space; put $\mathbb V=\prod_e
\mathbb V_e$, write $z=(z_e)$, $u=(u_e)$ for its points, $\partial_e$ for
the gradient in $z_e$, and $\lvert\cdot\rvert$ for the Euclidean norm. For
$\varphi:E\to\R$ and $a\ge0$, $e^{a\varphi}$ is the linear map of
$\mathbb V$ that multiplies $u_e$ by $e^{a\varphi(e)}$. A probability law
$\mu$ on $\mathbb V$ satisfies $(\mathrm W_{\mathcal A,\alpha})$, with
$\mathcal A,\alpha>0$, if:
\begin{itemize}[leftmargin=*]
\item[$(\mathrm W_{\mathcal A,\alpha})$] there are smooth $H_n:\mathbb V\to
\R$ with bounded derivatives of every order at least two such that the laws
$\mu_n$ with density proportional to $e^{-H_n}$ converge to $\mu$ in total
variation, and for all $n$, $z,u\in\mathbb V$, $0\le a\le\alpha$ and
$\varphi$ with $\lvert\varphi(e)-\varphi(e')\rvert\le d(e,e')$,
\[
\bigl\langle u,e^{a\varphi}\operatorname{Hess}H_n(z)\,e^{-a\varphi}u
\bigr\rangle\ge\mathcal A^{-1}\lvert u\rvert^2 .
\]
\end{itemize}
In the proof of Theorem~\ref{thm:chartdecay}(ii), carried to the layer law
in Step~6 of the proof of Theorem~\ref{thm:layerbound}, $H_n$ is the
potential of the layer law composed with the retraction $\tau$ of that
step plus $n$ times its convex penalty,
$\operatorname{Hess}H_n\ge\lambda/60$ and $\lVert\operatorname{Re}
(\operatorname{Hess}H_n)^w-\operatorname{Hess}H_n\rVert\le\lambda/120$ for
$w=e^{\alpha\varphi}$, $\alpha\le\alpha_G$; for real $u$ the quadratic form
of $w\operatorname{Hess}H_nw^{-1}$ is that of its real part. So every law
$\mu_x$ of Lemma~\ref{lem:manylayer}, with $E$ the free $z$-links, $d$ the
fine distance between their midpoints and the coordinates $z$, satisfies
$(\mathrm W_{\mathcal A,\alpha_G})$ with $\mathcal A=120/\lambda=480/
\beta_W$, and~\eqref{eq:layerbound} is the consequence drawn from it there.
The law $\mu_x$ of Proposition~\ref{prop:layerthird} satisfies
$(\mathrm W_{2,\alpha})$ with $H_n=U(\cdot;x)$, by part~(i) of its proof.
For bounded functions $F_1,\dots,F_k$ write $\varkappa_\mu(F_1,\dots,F_k)$
for their joint cumulant under $\mu$; for $k=3$ it is $\E_\mu[(F_1-\E_\mu
F_1)(F_2-\E_\mu F_2)(F_3-\E_\mu F_3)]$.

\begin{theorem}[third cumulants under the layer bound]
\label{thm:thirdcumulant}
Let $\mu$ satisfy $(\mathrm W_{\mathcal A,\alpha})$ and $0\le a\le\alpha$.
Let $F,G,H$ be smooth bounded functions on $\mathbb V$ with bounded
derivatives of orders one and two, let $S_F$ be the set of $e$ with
$\partial_eF\not\equiv0$, and $S_G$, $S_H$ likewise, all nonempty; put
$d_{FG}=d(S_F,S_G)$, $d_{FH}$, $d_{GH}$ likewise, $f_1=\sup\lvert\nabla F
\rvert$, $g_1$, $h_1$ likewise, and $g_2=\sup\lVert\operatorname{Hess}G
\rVert$, $h_2=\sup\lVert\operatorname{Hess}H\rVert$, the suprema over
$\mathbb V$. Then
\[
\begin{split}
\lvert\varkappa_\mu(F,G,H)\rvert&\le\mathcal A^2f_1g_1h_2e^{-a(d_{FH}+
d_{GH})}\\
&\quad+\mathcal A^2f_1g_2h_1e^{-a(d_{FG}+d_{GH})}\\
&\quad+\mathcal A^{3/2}f_1g_1h_1e^{-a(d_{FG}+d_{FH})/2}.
\end{split}
\]
In particular, with $\ell$ the sum of the two smallest of $d_{FG}$,
$d_{FH}$, $d_{GH}$, which is at least the length of the shortest tree
joining $S_F$, $S_G$ and $S_H$,
\[
\lvert\varkappa_\mu(F,G,H)\rvert\le\bigl(\mathcal A^2f_1(g_1h_2+g_2h_1)
+\mathcal A^{3/2}f_1g_1h_1\bigr)e^{-a\ell/2}.
\]
\end{theorem}

\begin{proof}
\emph{The representation.} Fix $n$, write $\E$, $\Cov$ and $\lVert\cdot
\rVert$ for the mean, the covariance and the norm of $L^2(\mu_n)$, let
$\mathcal L=-\Delta+\nabla H_n\cdot\nabla$ and $\mathcal M=\mathcal L
\otimes1+\operatorname{Hess}H_n$, acting on $\mathbb V$-valued functions.
With $\varphi=0$, $(\mathrm W_{\mathcal A,\alpha})$ gives $\operatorname
{Hess}H_n\ge\mathcal A^{-1}$. For $K$ smooth and bounded with bounded
derivatives, the Helffer--Sj\"ostrand theory~\cite{HS94,NS97,Hel98} gives
a smooth $\phi_K$ with $\mathcal L\phi_K=K-\E K$ whose gradient $v_K=
\nabla\phi_K$ lies in the domain of $\mathcal M$ and satisfies $\mathcal M
v_K=\nabla K$, the derivative of $\mathcal L\phi_K$ being $\mathcal M
\nabla\phi_K$; integration by parts gives $\Cov(K,K')=\E[(\mathcal L
\phi_K)K']=\E\langle v_K,\nabla K'\rangle$ for every $K'\in H^1(\mu_n)$.
Write $D^K_{e'e}=\partial_{e'}v_{K,e}$, the block $(e',e)$ of
$\operatorname{Hess}\phi_K$, so that $D^K_{ee'}$ is the transpose of
$D^K_{e'e}$ and the two have the same Hilbert--Schmidt norm
$\lVert\cdot\rVert$.

\emph{Two energy bounds.} Let $\varphi$ be $1$-Lipschitz, $0\le a\le
\alpha$, $w=e^{a\varphi}$ and $u=wv_K$. As $w$ is constant in $z$, it
commutes with $\mathcal L\otimes1$, and $\E\langle u,(\mathcal L\otimes1)u
\rangle=\E\sum_{e,e'}\lVert\partial_{e'}u_e\rVert^2$. So
\begin{multline*}
\E\sum_{e,e'}\lVert\partial_{e'}u_e\rVert^2+\mathcal A^{-1}\lVert u\rVert^2
\le\E\langle u,w\mathcal Mw^{-1}u\rangle\\
=\E\langle u,w\nabla K\rangle\le\lVert u\rVert\lVert w\nabla K\rVert .
\end{multline*}
Hence $\lVert u\rVert\le\mathcal A\lVert w\nabla K\rVert$, and the first
sum is at most $\max_{t\ge0}(t\lVert w\nabla K\rVert-t^2/\mathcal A)=
\frac{\mathcal A}4\lVert w\nabla K\rVert^2$. In blocks,
\begin{gather*}
\E\sum_ee^{2a\varphi(e)}\lvert v_{K,e}\rvert^2\le\mathcal A^2\lVert
e^{a\varphi}\nabla K\rVert^2,\\
\E\sum_{e,e'}e^{2a\varphi(e)}\lVert D^K_{e'e}\rVert^2\le\frac{\mathcal
A}4\lVert e^{a\varphi}\nabla K\rVert^2,
\end{gather*}
and the second holds with $e^{2a\varphi(e')}$ in place of $e^{2a\varphi(e)}$,
by the symmetry of $\lVert D^K_{e'e}\rVert$. As $2e^{a(s+t)}\le e^{2as}+
e^{2at}$,
\[
\E\sum_{e,e'}e^{a(\varphi(e)+\varphi(e'))}\lVert D^K_{e'e}\rVert^2\le
\frac{\mathcal A}4\lVert e^{a\varphi}\nabla K\rVert^2 .
\]
For $\varphi=d(\cdot,S_K)$, which vanishes on $S_K$, $\lVert e^{a\varphi}
\nabla K\rVert\le k_1=\sup\lvert\nabla K\rvert$.

\emph{The cumulant.} The third cumulant is $\Cov(F,GH)-\E G\Cov(F,H)-\E H
\Cov(F,G)$, and the representation with $K=F$ turns it into
\begin{gather*}
\varkappa_{\mu_n}(F,G,H)=\Cov(G,X)+\Cov(H,Y),\\
X=\langle v_F,\nabla H\rangle,\qquad Y=\langle v_F,\nabla G\rangle .
\end{gather*}
By the energy bounds $v_F$ and its derivatives are in $L^2(\mu_n)$, so $X$
and $Y$ are in $H^1(\mu_n)$, and $\Cov(G,X)=\E\langle v_G,\nabla X\rangle=
T_1+T_2$ with
\begin{gather*}
T_1=\E\sum_{e,e'}\langle v_{G,e'},(\operatorname{Hess}H)_{e'e}v_{F,e}
\rangle,\\
T_2=\E\sum_{e'}\sum_{e\in S_H}\langle v_{G,e'},D^F_{e'e}\partial_eH
\rangle .
\end{gather*}
The blocks of $\operatorname{Hess}H$ vanish unless $e,e'\in S_H$, so with
$P$ the restriction to the coordinates of $S_H$, $\lvert T_1\rvert\le h_2
\lVert Pv_G\rVert\lVert Pv_F\rVert$. The first energy bound with $\varphi=
d(\cdot,S_F)$, which is at least $d_{FH}$ on $S_H$, gives $\lVert Pv_F
\rVert\le\mathcal Af_1e^{-ad_{FH}}$, and likewise $\lVert Pv_G\rVert\le
\mathcal Ag_1e^{-ad_{GH}}$; so $\lvert T_1\rvert\le\mathcal A^2f_1g_1h_2
e^{-a(d_{FH}+d_{GH})}$. In $T_2$, $\lvert\sum_{e\in S_H}D^F_{e'e}\partial_e
H\rvert\le h_1(\sum_{e\in S_H}\lVert D^F_{e'e}\rVert^2)^{1/2}$, and with
$\varphi=d(\cdot,S_F)$, $\psi=d(\cdot,S_G)$ the Cauchy--Schwarz inequality
gives
\begin{multline*}
\lvert T_2\rvert\le h_1\Bigl(\E\sum_{e'}e^{2a\psi(e')}\lvert v_{G,e'}
\rvert^2\Bigr)^{1/2}\\
\times\Bigl(\E\sum_{e'}\sum_{e\in S_H}e^{-2a\psi(e')}\lVert D^F_{e'e}
\rVert^2\Bigr)^{1/2}.
\end{multline*}
The first factor is at most $\mathcal Ag_1$. For $e\in S_H$, $\varphi(e)\ge
d_{FH}$, and $2\psi(e')+\varphi(e')\ge d(e',S_G)+d(e',S_F)\ge d_{FG}$, so
$e^{-2a\psi(e')}\le e^{-a(d_{FG}+d_{FH})}e^{a(\varphi(e)+\varphi(e'))}$, and
the last energy bound makes the second factor at most $(\mathcal A/4)^{1/2}
f_1e^{-a(d_{FG}+d_{FH})/2}$. So $\lvert T_2\rvert\le\frac12\mathcal
A^{3/2}f_1g_1h_1e^{-a(d_{FG}+d_{FH})/2}$. The same argument with $G$ and
$H$ exchanged bounds $\Cov(H,Y)$ by $\mathcal A^2f_1h_1g_2e^{-a(d_{FG}+
d_{GH})}+\frac12\mathcal A^{3/2}f_1g_1h_1e^{-a(d_{FH}+d_{FG})/2}$. The sum
is the bound of the theorem for $\mu_n$, with constants not depending on
$n$.

\emph{The limit.} As $F,G,H$ are bounded and $\mu_n\to\mu$ in total
variation, the means of $F,G,H,FG,FH,GH,FGH$ under $\mu_n$ converge to
those under $\mu$, and so does the cumulant. Each of the three exponents
is $a$ or $a/2$ times the sum of two of $d_{FG}$, $d_{FH}$, $d_{GH}$,
hence at least $a\ell/2$, and the two shorter edges form a tree joining
the three sets.
\end{proof}

\begin{corollary}[third differences of the kernel]\label{cor:kthird}
In the setting of Lemma~\ref{lem:manylayer}, let $u,v,w$ be three distinct
islands, $h_u,h_v,h_w$ vectors in the coordinates of $x_u,x_v,x_w$, and
$\ell_{uvw}$ the sum of the two smallest of $(w_{uv}-2s-8)_+$,
$(w_{uw}-2s-8)_+$, $(w_{vw}-2s-8)_+$. For a vector $h$ in the coordinates of
one island let $F_h=(\partial_h\mathcal U)\circ\tau_\delta$, where
$\delta>0$ is such that $\mathcal U$ is smooth on the product of the
$(r+\delta)$-balls of the $z$-links times $\prod_{u'}D_{u'}$, which exists
by Lemma~\ref{lem:manykernel}(ii) and the compactness of $D_z\times\prod
_{u'}D_{u'}$, and $\tau_\delta$ acts link by link as a smooth radial map
$\zeta_e\mapsto\rho(\lVert\zeta_e\rVert)\zeta_e/\lVert\zeta_e\rVert$ with
$\rho(t)=t$ for $t\le r$, $0\le\rho'\le1$ and $\rho\le r+\delta/2$. Let
$\hat\Lambda_2$, $\hat\Lambda_3$ be the suprema of $\lvert\nabla_zF_h
\rvert$ and $\lVert\operatorname{Hess}_zF_h\rVert$ over all $z$, all $x\in
\prod_{u'}D_{u'}$ and all $h$ with $\lVert h\rVert\le1$; they are finite,
the derivatives of $\mathcal U$ being continuous on a compact set and those
of $\tau_\delta$ bounded. Then
\[
\partial_{h_u}\partial_{h_v}\partial_{h_w}\log\tilde K(x)=-\varkappa_{\mu_x}
(\partial_{h_u}\mathcal U,\partial_{h_v}\mathcal U,\partial_{h_w}\mathcal
U),
\]
and, with $\mathcal A=480/\beta_W$,
\begin{multline*}
\bigl\lvert\partial_{h_u}\partial_{h_v}\partial_{h_w}\log\tilde K(x)\bigr
\rvert\\
\le\bigl(2\mathcal A^2\hat\Lambda_2^2\hat\Lambda_3+\mathcal A^{3/2}
\hat\Lambda_2^3\bigr)\lVert h_u\rVert\lVert h_v\rVert\lVert h_w\rVert
e^{-\alpha_G\ell_{uvw}}.
\end{multline*}
Consequently the mixed difference of order three of $\log\tilde K$ in
$(x_u,x_v,x_w)$, between two points of each of $D_u,D_v,D_w$ with the other
arguments fixed, is at most this bound with $\lVert h_j\rVert$ replaced by
$2rn_j^{1/2}$, $n_j$ the number of $x$-links of island $j$.
\end{corollary}

\begin{proof}
The domain $D_z$ does not depend on $x$ and the integrand is smooth, so
$\partial_h\log\tilde K=-\E_{\mu_x}\partial_h\mathcal U$ and $\partial_h\E
_{\mu_x}\varPhi=\E_{\mu_x}\partial_h\varPhi-\Cov_{\mu_x}(\varPhi,
\partial_h\mathcal U)$. No term of $\mathcal U$ depends on the coordinates
of two islands (Lemma~\ref{lem:manykernel}(ii)), so $\partial_{h_u}
\partial_{h_v}\mathcal U$, $\partial_{h_u}\partial_{h_w}\mathcal U$ and
$\partial_{h_v}\partial_{h_w}\mathcal U$ vanish; hence $\partial_{h_u}
\partial_{h_v}\log\tilde K=\Cov_{\mu_x}(A,B)$ with $A=\partial_{h_u}
\mathcal U$, $B=\partial_{h_v}\mathcal U$, and with $C=\partial_{h_w}
\mathcal U$,
\begin{multline*}
\partial_{h_w}\Cov_{\mu_x}(A,B)=-\Cov(AB,C)+\E A\Cov(B,C)\\
+\E B\Cov(A,C)=-\varkappa_{\mu_x}(A,B,C).
\end{multline*}
The map $\tau_\delta$ is the identity on $D_z$, so the cumulant
$\varkappa_{\mu_x}(A,B,C)$ equals $\varkappa_{\mu_x}(F_{h_u},F_{h_v},
F_{h_w})$; as $\tau_\delta$ acts link by link,
$\nabla_zF_{h_u}$ is supported on the support $S_u$ of $\nabla_z\partial
_{x_u}\mathcal U$, and the supports are at fine distance at least
$d'_{uv}=2(w_{uv}-2s-8)_+$ by Lemma~\ref{lem:manykernel}(iii). Apply
Theorem~\ref{thm:thirdcumulant} to $\mu_x$, which satisfies
$(\mathrm W_{\mathcal A,\alpha_G})$, with $a=\alpha_G$, $f_1\le\hat
\Lambda_2\lVert h_u\rVert$, $g_2\le\hat\Lambda_3\lVert h_v\rVert$ and so
on; the exponents are at least $\alpha_G$ times half the sum of two of the
$d'$, that is at least $\alpha_G\ell_{uvw}$. For the difference, $D_u$,
$D_v$, $D_w$ are convex, two of their points differ by at most $2r$ in each
link, and the difference is the integral of the third derivative over the
unit cube.
\end{proof}

The rate in Theorem~\ref{thm:thirdcumulant} is half the rate $a$ of the
covariance bound, and under $(\mathrm W_{\mathcal A,\alpha})$ alone this
is optimal: the law of Proposition~\ref{prop:layerthird} satisfies
$(\mathrm W_{2,\alpha})$, its three sites have $\ell=2D$, and its third
cumulant is at least $\frac1{30}e^{-\alpha D}=\frac1{30}e^{-\alpha\ell/2}$.
For the orders above three $(\mathrm W_{\mathcal A,\alpha})$ gives no tree
form with a rate independent of the order.

\begin{proposition}[the layer bound and cumulants of every order]
\label{prop:layerorders}
Let $k\ge3$, $\alpha>0$, $D>0$, and give $k$ sites $1,\dots,k$ the
distances $d(i,j)=D$ for $i\ne j$. For $x\in\R^k$ let $\mu_x$ be the law
on $\R^k$ with density proportional to $e^{-U(z;x)}$,
\[
U(z;x)=\tfrac12\lvert z\rvert^2+J\prod_{j=1}^k\sin z_j-x\cdot z,\qquad
J=\tfrac12e^{-k}e^{-\alpha D}.
\]
Then $\mu_x$ satisfies $(\mathrm W_{2,\alpha})$ for every $x$, every tree
whose vertices are the $k$ sites has length $(k-1)D$, and
\[
\bigl\lvert\varkappa_{\mu_0}(z_1,\dots,z_k)\bigr\rvert=\bigl\lvert
\partial_{x_1}\cdots\partial_{x_k}\log K(0)\bigr\rvert\ge\tfrac13e^{-3k/2}
e^{-\alpha D},
\]
with $K(x)=\int e^{-U(z;x)}dz$. So a bound $C_0C^ke^{-\kappa\ell}$ on the
cumulants of order $k$ of the laws satisfying $(\mathrm W_{2,\alpha})$,
with $\ell$ the length of the shortest joining tree, holds for all $D$ only
if $\kappa\le\alpha/(k-1)$, and no $\kappa>0$ serves every order.
\end{proposition}

\begin{proof}
\emph{The condition.} $\operatorname{Hess}_zU=I+JM$, where $M_{ii}=-\prod
_j\sin z_j$ and $M_{ij}=\cos z_i\cos z_j\prod_{l\ne i,j}\sin z_l$ for $i\ne
j$, all of modulus at most one. For $\varphi$ with $\lvert\varphi(i)-
\varphi(j)\rvert\le D$ and $0\le a\le\alpha$ the entries of $e^{a\varphi}
Me^{-a\varphi}$ have modulus at most $e^{\alpha D}$, so its norm is at most
$ke^{\alpha D}$ and $\lVert Je^{a\varphi}Me^{-a\varphi}\rVert\le\frac k2
e^{-k}\le\frac12$. Hence the quadratic form of $e^{a\varphi}
\operatorname{Hess}_zUe^{-a\varphi}$ is at least $\frac12\lvert u\rvert^2$;
$U$ is smooth with bounded derivatives of order at least two, and
$H_n=U(\cdot;x)$ gives $(\mathrm W_{2,\alpha})$. A tree on $k$ vertices has
$k-1$ edges, each of length $D$.

\emph{The cumulant.} As in Proposition~\ref{prop:layerthird}(ii) the
derivatives of $\log K$ at $0$ are the joint cumulants of $z$ under
$\mu_0$. For $i\ne j$ the map that changes the signs of $z_i$ and $z_j$
preserves $U(\cdot;0)$. If $A$ is a nonempty proper subset of $\{1,\dots,
k\}$, choose $i\in A$ and $j\notin A$; this map changes the sign of $\prod
_{l\in A}z_l$, so $\E_{\mu_0}\prod_{l\in A}z_l=0$. In the expansion of the
joint cumulant over the partitions of $\{1,\dots,k\}$ every partition with
two or more blocks has a proper block, so $\varkappa_{\mu_0}(z_1,\dots,z_k)
=\E_{\mu_0}z_1\cdots z_k$. With $\gamma_1$, $a_n$, $b_n$ as in the proof of
Proposition~\ref{prop:layerthird},
\[
\E_{\mu_0}z_1\cdots z_k=\frac{\sum_n(-J)^na_n^k/n!}{\sum_n(-J)^nb_n^k/n!},
\]
the expansion being legitimate since the product of the sines is bounded.
There $a_n=0$ for even $n$, $b_n=0$ for odd $n$, $b_0=1$, $0\le b_n\le1$,
$\lvert a_n\rvert\le1$ for $n\ge1$ and $a_1=e^{-1/2}$. So the denominator
lies in $[1,\cosh J]$ and the numerator has modulus at least $Je^{-k/2}-
(\sinh J-J)\ge Je^{-k/2}-\frac{J^3}6\cosh J$, the last step as in that
proof. Here $J\le\frac12e^{-3}<0.025$, so $\cosh J<1.001$, and $\frac{J^2}6
\cosh J\le\frac{1.001}{24}e^{-2k}\le0.0418e^{-4}e^{-k/2}<0.001e^{-k/2}$,
as $e^{-2k}\le e^{-4}e^{-k/2}$ for $k\ge3$ and $e^4>2.7^4>53$. Hence
\[
\lvert\E_{\mu_0}z_1\cdots z_k\rvert\ge\frac{0.999}{1.001}Je^{-k/2}>0.99\,
Je^{-k/2}>\tfrac13e^{-3k/2}e^{-\alpha D}.
\]
For the last assertion, the tree bound with $\ell=(k-1)D$ and this lower
bound give $\frac13e^{-3k/2}\le C_0C^ke^{-(\kappa(k-1)-\alpha)D}$ for every
$D>0$, which forces $\kappa(k-1)\le\alpha$.
\end{proof}

Under $(\mathrm W_{\mathcal A,\alpha})$ alone the half rate of
Theorem~\ref{thm:thirdcumulant} is optimal. It is lost in the
off-diagonal blocks of $\operatorname{Hess}\phi_F$, and these decay in
both indices at the full rate when, in addition, the derivatives of order
three of the potential decay along trees. The walls of a product of balls
do not interfere: a penalty for walls of one link at a time is a sum of
functions of one link each, so its derivatives of order three lie in the
diagonal blocks, which the energy bound of that proof already controls.
Keep the notation $E$, $d$, $\mathbb V_e$, $\mathbb V$ of
$(\mathrm W_{\mathcal A,\alpha})$, and for $\mathcal A>0$ and $a\ge0$
consider:
\begin{itemize}[leftmargin=*]
\item[$(\mathrm W^+_{\mathcal A,a})$] there are $r_e>0$ such that $\mu$ has
density proportional to $e^{-U}\mathbf 1_\Omega$, where $\Omega=\prod_e\{
\lvert z_e\rvert\le r_e\}$ and $U$ is smooth on a neighbourhood of
$\Omega$, and $\langle u,e^{a\varphi}\operatorname{Hess}U(z)\,
e^{-a\varphi}u\rangle\ge\mathcal A^{-1}\lvert u\rvert^2$ for all $z\in
\Omega$, $u\in\mathbb V$ and $\varphi$ with $\lvert\varphi(e)-\varphi(e')
\rvert\le d(e,e')$.
\end{itemize}
For such $U$ let
\[
\Xi_a(U)=\sup_{z\in\Omega}\max_{e\in E}\Bigl(\sum_{e'\ne e}e^{2ad(e,e')}
\bigl\lVert(\operatorname{Hess}U(z))_{e'e}\bigr\rVert^2\Bigr)^{1/2},
\]
with operator norms of the blocks. For $z\in\Omega$ and $e',e,e''\in E$ let
$\lVert D^3U(z)_{e'ee''}\rVert$ be the largest Hilbert--Schmidt norm of the
bilinear form $(b,c)\mapsto D^3U(z)[b,c,y]$ on $\mathbb V_{e'}\times
\mathbb V_e$ over $y\in\mathbb V_{e''}$ with $\lvert y\rvert\le1$, and let
$\Theta_a(U)$ be the supremum over $z\in\Omega$ of the norm on $\ell^2$ of
the matrix with rows indexed by the pairs $(e',e)$ with $e'\ne e$, columns
indexed by $e''\in E$, and entries $e^{a(d(e',e'')+d(e,e''))}\lVert
D^3U(z)_{e'ee''}\rVert$. For smooth $F$ on $\mathbb V$ put
\[
f_2^{(a)}=\sup_{z\in\mathbb V}\Bigl(\sum_{e'\ne e}e^{2ad(e,e')}\bigl\lVert
(\operatorname{Hess}F(z))_{e'e}\bigr\rVert^2\Bigr)^{1/2},
\]
with Hilbert--Schmidt norms. For $\emptyset\ne S\subset E$ let
\[
T_S(e',e)=\min_{p\in E}\bigl(d(e',p)+d(e,p)+d(p,S)\bigr),
\]
the least length of a star with centre in $E$ joining $e'$, $e$ and $S$.
For fixed $e$ it is a $1$-Lipschitz function of $e'$, and conversely, as a
minimum of such functions; and $T_S(e,e)=d(e,S)$, by the triangle
inequality and $p=e$. Norms of blocks of matrix-valued functions are
Hilbert--Schmidt norms unless said otherwise.

\begin{lemma}[two-index decay]\label{lem:twoindex}
Let $\mu$ satisfy $(\mathrm W^+_{\mathcal A,a})$, let $\epsilon>0$ and
$\mathcal A_\epsilon=(1+\epsilon)\mathcal A$. There are $n_0$ and smooth
$H_n:\mathbb V\to\R$, $n\ge n_0$, with bounded derivatives of every order
at least two, such that the laws $\mu_n$ with density proportional to
$e^{-H_n}$ converge to $\mu$ in total variation,
\[
\bigl\langle u,e^{a\varphi}\operatorname{Hess}H_n(z)\,e^{-a\varphi}u
\bigr\rangle\ge\mathcal A_\epsilon^{-1}\lvert u\rvert^2
\]
for all $z,u\in\mathbb V$ and $1$-Lipschitz $\varphi$, and the following
holds. Let $F$ be smooth and bounded with bounded derivatives of every
order, $S_F$ and $f_1$ as in Theorem~\ref{thm:thirdcumulant}, $\phi_F$ the
solution of $\mathcal L\phi_F=F-\E F$ for $\mu_n$ of the proof of that
theorem, $D^F=\operatorname{Hess}\phi_F$, and $\E$ the mean under $\mu_n$.
Then
\begin{gather*}
\Bigl(\E\sum_ee^{2ad(e,S_F)}\lVert D^F_{ee}\rVert^2\Bigr)^{1/2}\le\Bigl(
\frac{\mathcal A_\epsilon}4\Bigr)^{1/2}f_1,\\
\begin{split}
&\Bigl(\E\sum_{e'\ne e}e^{2aT_{S_F}(e',e)}\lVert D^F_{e'e}\rVert^2
\Bigr)^{1/2}\le\frac{\mathcal A_\epsilon}2c_\epsilon+\eta_nf_1,\\
&c_\epsilon=f_2^{(a)}+\bigl(\mathcal A_\epsilon^{1/2}(\Xi_a(U)+
\epsilon)+\mathcal A_\epsilon(\Theta_a(U)+\epsilon)\bigr)f_1,
\end{split}
\end{gather*}
where $\eta_n$ does not depend on $F$ and $\eta_n\to0$ as $n\to\infty$.
\end{lemma}

\begin{proof}
\emph{The approximation.} Put $\Omega_t=\prod_e\{\lvert z_e\rvert\le r_e+
t\}$ and fix $e_0\in E$. The quadratic form in
$(\mathrm W^+_{\mathcal A,a})$ does not change when a constant is added to
$\varphi$, and the $1$-Lipschitz $\varphi$ with $\varphi(e_0)=0$ form a
compact set; so its minimum $m(z)$ over these $\varphi$ and over
$\lvert u\rvert=1$ is continuous in $z$ where $U$ is smooth, and so are
the maximum and the matrix norm whose suprema over $\Omega$ define
$\Xi_a(U)$ and $\Theta_a(U)$. As $\Omega$ is compact, there is $\delta>0$
such that $U$ is smooth near $\Omega_\delta$, $m\ge\mathcal A_\epsilon^{-1}$
on $\Omega_\delta$, and the two functions are at most $\Xi_a(U)+\epsilon$
and $\Theta_a(U)+\epsilon$ on $\Omega_\delta$. Let $\tau$ act link by link
as $\tau_e(\zeta)=\rho_e(\lvert\zeta\rvert)\zeta/\lvert\zeta\rvert$ with
$\rho_e$ smooth, $\rho_e(t)=t$ for $t\le r_e+\delta/2$, $0\le\rho_e'\le1$,
$\rho_e\le r_e+\delta$ and $\rho_e$ constant on $[r_e+\delta,\infty)$; let
$v_e$ be smooth and convex on $[0,\infty)$, zero on $[0,r_e]$, with
$v_e''>0$ on $(r_e,\infty)$ and $v_e''=1$ on $[r_e+\delta/4,\infty)$; and
put $V(z)=\sum_ev_e(\lvert z_e\rvert)$ and $H_n=U\circ\tau+nV$. Then $\tau$
maps $\mathbb V$ into $\Omega_\delta$ and is the identity on $\Omega_{
\delta/2}$, and $H_n$ is smooth with bounded derivatives of every order at
least two. Moreover
\[
\operatorname{Hess}H_n=D\tau^*\bigl(\operatorname{Hess}U\circ\tau\bigr)
D\tau+B_0+n\operatorname{Hess}V,
\]
where $D\tau$, $B_0$ and $\operatorname{Hess}V$ are block diagonal, the
block $e$ of $B_0$ is $\langle\nabla_eU(\tau(z)),D^2\tau_e(z_e)\rangle$,
of norm at most a constant $C_1$, and at a link with $\lvert z_e\rvert<r_e+
\delta/2$ one has $D\tau_e=1$, $B_{0,e}=0$ and $\operatorname{Hess}
v_e(\lvert z_e\rvert)\ge0$. At a link with $\lvert z_e\rvert=t\ge r_e+
\delta/2$ the eigenvalues of $\operatorname{Hess}v_e(\lvert z_e\rvert)$ are
$v_e''(t)=1$ and $v_e'(t)/t\ge(t-r_e-\delta/4)/t\ge c_0=\min_e\delta/(4r_e+
2\delta)$. The block diagonal matrices commute with $e^{a\varphi}$, so with
$I$ the set of links with $\lvert z_e\rvert<r_e+\delta/2$, and since
$\tau(z)\in\Omega_\delta$,
\[
\begin{split}
\bigl\langle u,e^{a\varphi}\operatorname{Hess}H_ne^{-a\varphi}u\bigr
\rangle&\ge\mathcal A_\epsilon^{-1}\lvert D\tau\,u\rvert^2+(nc_0-C_1)
\sum_{e\notin I}\lvert u_e\rvert^2\\
&\ge\mathcal A_\epsilon^{-1}\lvert u\rvert^2
\end{split}
\]
for $n\ge n_0=(C_1+\mathcal A_\epsilon^{-1})/c_0$. Finally $H_n=U$ on
$\Omega$, $nV\to\infty$ off $\Omega$, and $e^{-H_n}\le e^{-U\circ\tau-V}$,
which is integrable as $U\circ\tau$ is bounded and $V$ grows
quadratically; by dominated convergence and Scheff\'e's lemma $\mu_n\to
\mu$ in total variation, the boundary of $\Omega$ being a null set.

\emph{Regularity.} Fix $n\ge n_0$. For $K$ smooth and bounded with
bounded derivatives of every order, let $P_t$ be the semigroup of
$\mathcal L$, $P_tK(z)=\E K(X^z_t)$ with $dX_t=-\nabla H_n(X_t)\,dt+
\sqrt2\,dB_t$, $X_0=z$. The first variation of the flow $z\mapsto X^z_t$
has norm at most $e^{-t/\mathcal A_\epsilon}$, and the variation of order
$j$ solves a linear equation with the matrix $-\operatorname{Hess}H_n\le
-\mathcal A_\epsilon^{-1}$ and an inhomogeneity made of products of at
least two variations of lower order, with the bounded derivatives of $H_n$
as coefficients; by induction it is at most $C_{j,n}e^{-t/\mathcal
A_\epsilon}$. So the derivatives of $P_tK$ of every order $j\ge1$ are at
most $C'_{j,n}e^{-t/\mathcal A_\epsilon}$, and $\lvert\nabla P_tK\rvert\le
k_1e^{-t/\mathcal A_\epsilon}$ with $k_1=\sup\lvert\nabla K\rvert$, which
is the gradient bound of~\cite{BGL14}. Hence $\phi_K=\int_0^\infty(P_tK-
\E K)\,dt$ has bounded derivatives of every order at least one,
$\lvert v_K\rvert\le\mathcal A_\epsilon k_1$ pointwise, and every
integration by parts below is justified. The energy bounds of the proof of
Theorem~\ref{thm:thirdcumulant} use only the weighted lower bound on
$\operatorname{Hess}H_n$, so they hold with $\mathcal A_\epsilon$; their
second one with $\varphi=d(\cdot,S_F)$, restricted to $e'=e$, is the first
claim.

\emph{The equation.} Write $v=v_F$, $D=D^F$ and $\mathcal H=
\operatorname{Hess}H_n$. Differentiating the component $e$ of $\mathcal M
v=\nabla F$ in the coordinates of $e'$, with $[\partial_{e'},\mathcal L]=
\sum_{e''}\mathcal H_{e'e''}\partial_{e''}$,
\[
\mathcal LD_{e'e}+\sum_{e''}\mathcal H_{e'e''}D_{e''e}+\sum_{e''}D_{e'
e''}\mathcal H_{e''e}+R_{e'e}=(\operatorname{Hess}F)_{e'e},
\]
where $R_{e'e}$ is the bilinear form $(b,c)\mapsto\sum_{e''}D^3H_n[b,c,
v_{e''}]$ on $\mathbb V_{e'}\times\mathbb V_e$. For $e'\ne e$ the term
$nV$ contributes nothing to $R_{e'e}$, being a sum of functions of one
link each, so $R_{e'e}$ is formed with $U\circ\tau$ alone. Let $D^\circ$
be $D$ with its diagonal blocks replaced by zero, and $\mathcal O$ the
off-diagonal part of $\mathcal H$. In the equation for $e'\ne e$ the
diagonal blocks of $D$ enter only through $\mathcal H_{e'e}D_{ee}$ and
$D_{e'e'}\mathcal H_{e'e}$, so
\[
\begin{split}
\mathcal LD^\circ_{e'e}&+\bigl(\mathcal HD^\circ+D^\circ\mathcal H
\bigr)_{e'e}=S_{e'e},\\
S_{e'e}&=(\operatorname{Hess}F)_{e'e}-R_{e'e}-\mathcal O_{e'e}D_{ee}-
D_{e'e'}\mathcal O_{e'e},
\end{split}
\]
for $e'\ne e$, and put $S_{ee}=0$.

\emph{Coercivity.} Let $\theta(e',e)=e^{aT_{S_F}(e',e)}$ and $Q_{e'e}=
\theta(e',e)D^\circ_{e'e}$. Multiply the equation by $\theta(e',e)$, pair
it with $Q_{e'e}$ and sum over $e'\ne e$. As $\theta$ does not depend on
$z$, the term $\mathcal L$ gives $\E\sum\lVert\nabla Q_{e'e}\rVert^2\ge0$.
For fixed $e$, $\sum_{e'}\langle Q_{e'e},\theta(e',e)(\mathcal HD^\circ)_{
e'e}\rangle$ is a sum, over an orthonormal basis $(b_j)$ of $\mathbb V_e$,
of the forms $\langle q_j,e^{a\psi_e}\mathcal He^{-a\psi_e}q_j\rangle$ with
$q_j=(Q_{e'e}b_j)_{e'}\in\mathbb V$ and $\psi_e=T_{S_F}(\cdot,e)$, which is
$1$-Lipschitz; so it is at least $\mathcal A_\epsilon^{-1}\sum_{e'}\lVert
Q_{e'e}\rVert^2$. The same holds for $D^\circ\mathcal H$ with the roles of
the two indices exchanged, as $\mathcal H$ is symmetric. Hence, with
$\lVert\cdot\rVert$ also the norm of $L^2(\mu_n)$ of a matrix-valued
function,
\[
\frac2{\mathcal A_\epsilon}\lVert Q\rVert^2\le\E\sum_{e'\ne e}\langle
Q_{e'e},\theta(e',e)S_{e'e}\rangle\le\lVert Q\rVert\,\lVert\theta S\rVert,
\]
so that $\lVert Q\rVert\le\frac{\mathcal A_\epsilon}2\lVert\theta S\rVert$.

\emph{The sources.} The blocks of $\operatorname{Hess}F$ vanish unless
both indices lie in $S_F$, and then $T_{S_F}(e',e)\le d(e',e)$; so the
first source contributes at most $f_2^{(a)}$ to $\lVert\theta S\rVert$.
For the diagonal blocks, $T_{S_F}(e',e)\le d(e',e)+d(e,S_F)$ and $\le d(e',
e)+d(e',S_F)$, taking $p=e$ and $p=e'$; and $\mathcal O_{e'e}=D\tau_{e'}^*
(\operatorname{Hess}U)_{e'e}(\tau(z))D\tau_e$ with $\lVert D\tau\rVert\le
1$ and $\tau(z)\in\Omega_\delta$. So
\[
\begin{split}
&\E\sum_{e'\ne e}\theta(e',e)^2\lVert\mathcal O_{e'e}D_{ee}\rVert^2\\
&\qquad\le(\Xi_a(U)+\epsilon)^2\,\E\sum_ee^{2ad(e,S_F)}\lVert D_{ee}
\rVert^2,
\end{split}
\]
which by the first claim is at most $(\Xi_a(U)+\epsilon)^2\frac{\mathcal
A_\epsilon}4f_1^2$, and likewise for $D_{e'e'}\mathcal O_{e'e}$, the
symmetry of $\mathcal H$ giving the same sums over the other index. These
two sources contribute at most $\mathcal A_\epsilon^{1/2}(\Xi_a(U)+
\epsilon)f_1$. For $R$, let $I$ be the set of links with $\lvert z_e
\rvert<r_e+\delta/2$, $R^{\mathrm{in}}_{e'e}$ the part of the sum over
$e''$ with $e',e,e''\in I$, and $R^{\mathrm{out}}=R-R^{\mathrm{in}}$. As
$\tau$ acts link by link and is the identity near $z_f$ for $f\in I$, the
derivatives in $R^{\mathrm{in}}$ are those of $U$ at $\tau(z)\in
\Omega_\delta$, and $T_{S_F}(e',e)\le d(e',e'')+d(e,e'')+d(e'',S_F)$; as
setting entries of a nonnegative matrix to zero does not increase its norm
on $\ell^2$,
\[
\begin{split}
\lVert\theta R^{\mathrm{in}}\rVert^2&\le(\Theta_a(U)+\epsilon)^2\,\E
\sum_{e''}e^{2ad(e'',S_F)}\lvert v_{e''}\rvert^2\\
&\le(\Theta_a(U)+\epsilon)^2\mathcal A_\epsilon^2f_1^2,
\end{split}
\]
by the first energy bound. The part $R^{\mathrm{out}}$ vanishes on
$\Omega^\circ=\prod_e\{\lvert z_e\rvert<r_e+\delta/2\}$, and off it
$\lvert\theta R^{\mathrm{out}}\rvert\le C_2\lvert v\rvert\le C_2\mathcal
A_\epsilon f_1$, with $C_2$ depending on $U$, $\delta$, $a$ and $E$ only;
so $\lVert\theta R^{\mathrm{out}}\rVert\le C_2\mathcal A_\epsilon f_1\mu_n(
\mathbb V\setminus\Omega^\circ)^{1/2}$. Since $\Omega\subset\Omega^\circ$
and $\mu_n\to\mu$ in total variation, the second claim follows with
$\eta_n=\frac12C_2\mathcal A_\epsilon^2\mu_n(\mathbb V\setminus\Omega^\circ
)^{1/2}$.
\end{proof}

\begin{theorem}[third cumulants in tree form]\label{thm:thirdtree}
Let $\mu$ satisfy $(\mathrm W^+_{\mathcal A,a})$, let $F,G,H$ be smooth and
bounded with bounded derivatives of every order, with $S_F$, $d_{FG}$,
$f_1$, $g_2$ and so on as in Theorem~\ref{thm:thirdcumulant} and $f_2^{(a)}$
as above, and put $\Xi=\Xi_a(U)$, $\Theta=\Theta_a(U)$ and
\[
\begin{gathered}
\ell=\min\{d_{FG}+d_{FH},\,d_{FG}+d_{GH},\,d_{FH}+d_{GH},\,L_3\},\\
L_3=\min_{p\in E}\bigl(d(p,S_F)+d(p,S_G)+d(p,S_H)\bigr).
\end{gathered}
\]
Then
\[
\begin{split}
\lvert\varkappa_\mu(F,G,H)\rvert\le{}&\Bigl(\mathcal A^2f_1(g_1h_2+g_2h_1)
+\mathcal A^{3/2}f_1g_1h_1\\
&+\mathcal A^2g_1h_1\bigl(f_2^{(a)}+(\mathcal A^{1/2}\Xi+\mathcal A
\Theta)f_1\bigr)\Bigr)e^{-a\ell}.
\end{split}
\]
The number $\ell$ is at most the length of every tree with vertices in $E$
that meets $S_F$, $S_G$ and $S_H$; when the three sets are single links it
is the length of the shortest such tree. It is at least three quarters of
the sum of the two smallest of $d_{FG}$, $d_{FH}$, $d_{GH}$.
\end{theorem}

\begin{proof}
Take $H_n$ as in Lemma~\ref{lem:twoindex} and write $\psi=d(\cdot,S_G)$,
$\varphi=d(\cdot,S_F)$, $T=T_{S_F}$. As in the proof of
Theorem~\ref{thm:thirdcumulant}, $\varkappa_{\mu_n}(F,G,H)=\Cov(G,X)+
\Cov(H,Y)$ with $X=\langle v_F,\nabla H\rangle$, $Y=\langle v_F,\nabla G
\rangle$, and $\Cov(G,X)=T_1+T_2$ with $T_1$ bounded there by
$\mathcal A_\epsilon^2f_1g_1h_2e^{-a(d_{FH}+d_{GH})}$. Split $T_2=T_2^{
\mathrm d}+T_2^\circ$ into the terms with $e'=e$ and with $e'\ne e$. Since
$\lvert\partial_eH\rvert\le h_1$ for every $e$,
\[
\begin{split}
\lvert T_2^{\mathrm d}\rvert&\le h_1\Bigl(\E\sum_{e\in S_H}\lvert
v_{G,e}\rvert^2\Bigr)^{1/2}\Bigl(\E\sum_{e\in S_H}\lVert D^F_{ee}
\rVert^2\Bigr)^{1/2}\\
&\le\tfrac12\mathcal A_\epsilon^{3/2}f_1g_1h_1e^{-a(d_{FH}+d_{GH})},
\end{split}
\]
by the first energy bound with $\psi\ge d_{GH}$ on $S_H$ and the first
claim of Lemma~\ref{lem:twoindex} with $\varphi\ge d_{FH}$ on $S_H$. For
$T_2^\circ$, take $e\in S_H$, any $e'$ and $p$ attaining $T(e',e)$; then
$d(p,S_G)\le d(p,e')+\psi(e')$ and $d(p,S_H)\le d(p,e)$, so $L_3\le\psi(e')+T(e',e)$ and
$e^{-2a\psi(e')}\le e^{-2aL_3}e^{2aT(e',e)}$. The Cauchy--Schwarz step of
the proof of Theorem~\ref{thm:thirdcumulant} and the second claim of the
lemma give
\[
\begin{split}
\lvert T_2^\circ\rvert&\le h_1\Bigl(\E\sum_{e'}e^{2a\psi(e')}\lvert
v_{G,e'}\rvert^2\Bigr)^{1/2}\\
&\quad\times\Bigl(\E\sum_{e'}\sum_{e\in S_H,e\ne e'}
e^{-2a\psi(e')}\lVert D^F_{e'e}\rVert^2\Bigr)^{1/2}\\
&\le\mathcal A_\epsilon g_1h_1e^{-aL_3}\Bigl(\frac{\mathcal A_\epsilon}2
c_\epsilon+\eta_nf_1\Bigr),
\end{split}
\]
with $c_\epsilon$ as in the lemma. The same argument with $G$ and
$H$ exchanged bounds $\Cov(H,Y)$, with $d_{FG}$ in place of $d_{FH}$ in
the first two terms and the same $L_3$. Every exponent is $a$ times a
quantity at least $\ell$, so $\lvert\varkappa_{\mu_n}(F,G,H)\rvert$ is at
most the bound of the theorem with $\mathcal A_\epsilon$, $\Xi+\epsilon$,
$\Theta+\epsilon$ in place of $\mathcal A$, $\Xi$, $\Theta$, plus
$2\mathcal A_\epsilon\eta_nf_1g_1h_1$. As $n\to\infty$ the cumulants
converge, as in that proof, and $\eta_n\to0$; then let $\epsilon\to0$.

For the length, let a tree with vertices in $E$ contain $f\in S_F$, $g\in
S_G$ and $h\in S_H$. The union of its paths between $f$, $g$ and $h$ is a
path, of length at least the sum of two of $d(f,g)$, $d(f,h)$, $d(g,h)$ by
the triangle inequality, or has one vertex $p$ of degree three, and then
its length is at least $d(p,f)+d(p,g)+d(p,h)\ge L_3$. For single links the
star with the best centre, or the path, attains $\ell$. Finally
$d(p,S_F)+d(p,S_G)\ge d_{FG}$ and its two analogues give $L_3\ge\frac12(
d_{FG}+d_{FH}+d_{GH})$, which is at least three quarters of the sum of the
two smallest, the largest being at least their mean.
\end{proof}

\begin{corollary}[third differences of the kernel at the full rate]
\label{cor:kthirdtree}
In the setting of Corollary~\ref{cor:kthird}, with its $F_h$,
$\hat\Lambda_2$, $\hat\Lambda_3$ and $\mathcal A=480/\beta_W$, let
$\hat\Lambda_3'$ be the supremum of $f_2^{(\alpha_G)}$ for $F=F_h$ over all
$x\in\prod_{u'}D_{u'}$ and all $h$ with $\lVert h\rVert\le1$, and
$\hat\Theta$ the supremum of $\Theta_{\alpha_G}(\mathcal U(\cdot\,;x))$
over $x$, with $\Omega=D_z$; both are finite. Put $\omega_{uv}=(w_{uv}-2s-
8)_+$ and
\[
\begin{split}
\ell^c_{uvw}=\min\Bigl\{&\omega_{uv}+\omega_{uw},\,\omega_{uv}+
\omega_{vw},\,\omega_{uw}+\omega_{vw},\\
&\min_y\sum_{j\in\{u,v,w\}}(d_j(y)-s-5)_+\Bigr\},
\end{split}
\]
the minimum over the blocks $y$ in which $z$-links are based. Then
\begin{gather*}
\bigl\lvert\partial_{h_u}\partial_{h_v}\partial_{h_w}\log\tilde K(x)\bigr
\rvert\le C_3^*\lVert h_u\rVert\lVert h_v\rVert\lVert h_w\rVert
e^{-2\alpha_G\ell^c_{uvw}},\\
\begin{split}
C_3^*={}&2\mathcal A^2\hat\Lambda_2^2\hat\Lambda_3+\mathcal A^{3/2}\hat
\Lambda_2^3+\mathcal A^2\hat\Lambda_2^2\hat\Lambda_3'\\
&+\mathcal A^2\bigl(1.97\cdot10^4\beta_W^{1/2}+\mathcal A\hat\Theta
\bigr)\hat\Lambda_2^3,
\end{split}
\end{gather*}
and the mixed difference of order three of $\log\tilde K$ in $(x_u,x_v,
x_w)$ is at most this bound with $\lVert h_j\rVert$ replaced by $2rn_j^{
1/2}$. When $w_{uv},w_{uw},w_{vw}\ge2s+8$, $\ell^c_{uvw}\ge\frac34\ell_{
uvw}-\frac32$, with $\ell_{uvw}$ as in Corollary~\ref{cor:kthird}.
\end{corollary}

\begin{proof}
On $D_z$ the potential $\mathcal U(\cdot\,;x)$ differs by a constant from
the potential $\tilde U$ of Step~3 of the proof of
Theorem~\ref{thm:layerbound}, restricted to the free links, both being
densities of $\mu_x$; so on $D_z$ its Hessian is a principal submatrix of
$\operatorname{Hess}_\zeta\tilde U$, which by Steps~4 and~5 there is at
least $\lambda/60$ and has $\lVert\cdot\rVert_{(0.197)}\le2068.4\lambda$.
By Lemma~\ref{lem:weightednorms}(ii), as in Step~6, $\mu_x$ satisfies
$(\mathrm W^+_{\mathcal A,a})$ with $\Omega=D_z$, $\mathcal A=120/
\lambda$ and every $a\le\alpha_G$. With $\varphi=d(\cdot,e)$ the column
$e$ of $e^{a\varphi}Me^{-a\varphi}$, for $M=\operatorname{Hess}_z
\mathcal U$, has the blocks $e^{ad(e',e)}M_{e'e}$ and norm at most
$\lVert M\rVert_{(a)}$; it has rank at most $\dim\g=3$, so the sum of the
squared operator norms of its blocks is at most its squared
Hilbert--Schmidt norm, at most $3\lVert M\rVert_{(a)}^2$. Hence
$\Xi_{\alpha_G}(\mathcal U)\le\sqrt3\cdot2068.4\lambda<896\beta_W$, by
Lemma~\ref{lem:weightednorms}(i), and $\mathcal A^{1/2}\Xi_{\alpha_G}(
\mathcal U)<1.97\cdot10^4\beta_W^{1/2}$. The suprema $\hat\Lambda_3'$ and
$\hat\Theta$ are finite because $\mathcal U$ is smooth on a neighbourhood
of the compact set $D_z\times\prod_{u'}D_{u'}$ and $\tau_\delta$ has
bounded derivatives. The identity for the third derivative is that of
Corollary~\ref{cor:kthird}. Apply Theorem~\ref{thm:thirdtree} with
$a=\alpha_G$ to $F_{h_u}$, $F_{h_v}$, $F_{h_w}$, with $f_1\le\hat
\Lambda_2\lVert h_u\rVert$, $g_2\le\hat\Lambda_3\lVert h_v\rVert$,
$f_2^{(\alpha_G)}\le\hat\Lambda_3'\lVert h_u\rVert$ and so on. The
supports satisfy $d(S_u,S_v)\ge2\omega_{uv}$ by
Lemma~\ref{lem:manykernel}(iii). A $z$-link $p$ based in a block $y$ is at
coarse distance at least $d_j(y)-s-4$ from the blocks of the links of
$S_j$, which have $d_j\le s+4$, so $d(p,S_j)\ge2(d_j(y)-s-5)_+$, as links
based in blocks at coarse distance $D\ge1$ have midpoints at fine distance
at least $2D-2$. Hence $\ell\ge2\ell^c_{uvw}$ and $e^{-\alpha_G\ell}\le
e^{-2\alpha_G\ell^c_{uvw}}$. The difference follows as in
Corollary~\ref{cor:kthird}. For the last claim, $d_j(y)+d_{j'}(y)\ge
w_{jj'}+1$, so $\sum_j(d_j(y)-s-5)_+\ge\frac12\sum(w_{jj'}+1)-3s-15=\frac12
(\omega_{uv}+\omega_{uw}+\omega_{vw})-\frac32$, and as in the proof of
Theorem~\ref{thm:thirdtree} half the sum of the three $\omega$ is at least
$\frac34\ell_{uvw}$.
\end{proof}

So at three islands the differences of order three of $\log\tilde K$ decay
at the rate $2\alpha_G$ of the second differences, in the coarse length of
the shortest joining tree. When the three widths are at least $2s+8$ the
exponent is at least $\frac32$ times that of Corollary~\ref{cor:kthird}
up to the additive constant $3\alpha_G$, and
the bound is uniform in $x$ and in the approximations; the walls of $D_z$
enter only through the lower bound on the weighted Hessian. The condition
$\Theta_a(U)<\infty$ uniformly in the geometry is what
$(\mathrm W_{\mathcal A,\alpha})$ lacks: for the potential of
Proposition~\ref{prop:layerthird}, the entry of the row $(1,2)$ and the
column $3$ of the matrix that defines $\Theta_a$ is $e^{2aD}J\cos z_1\cos
z_2\cos z_3$, equal to $\frac16e^{(2a-\alpha)D}$ at $z=0$, so the quantity
defined by the same formula is bounded in $D$ only for $a\le\alpha/2$,
the rate at which Theorem~\ref{thm:thirdcumulant} is optimal. For the
layer law it is finite by compactness, and its size is set by the finite
range of $\mathcal U$: every term of $\mathcal U$ depends on the $z$-links
of a bounded number of blocks at bounded mutual distance (Steps~1 to~3 of
the proof of Theorem~\ref{thm:factorisation}), so the entries vanish unless
$e'$, $e$, $e''$ lie within a fixed fine distance $R$ of each other, and
the Schur test gives $\hat\Theta\le N_R^{3/2}e^{2\alpha_GR}\Lambda_3$, with
$N_R$ the largest number of $z$-links within distance $R$ of one $z$-link
and $\Lambda_3$ the supremum of $\lVert D^3_z\mathcal U_{e'ee''}\rVert$;
$\Lambda_3$ is not computed here.

\begin{remark}\label{rem:treeformstatus}
Theorem~\ref{thm:thirdcumulant} and Corollary~\ref{cor:kthird} bound the
differences of order three of $\log\tilde K$ at the rate $\alpha_G$ in
the coarse distance from the lower bound on the Hessian of the
approximations $H_n$ alone, and by the paragraph after
Corollary~\ref{cor:kthird} this half rate is all that
$(\mathrm W_{\mathcal A,\alpha})$ gives. Theorem~\ref{thm:thirdtree} and
Corollary~\ref{cor:kthirdtree} supply both inputs named in
Remark~\ref{rem:treeform} at the full rate $2\alpha_G$: the bound in tree
form on the derivatives of order three of $\mathcal U$ is the finiteness
of $\Theta_{\alpha_G}$, and the weighted representation is the two-index
decay of $\operatorname{Hess}\phi_F$ of Lemma~\ref{lem:twoindex}, valid on
$D_z$ with its walls and uniform in $n$. Differentiating $\mathcal Mv_F=
\nabla F$ brings in the derivatives of order three of $H_n$; those of the
penalty, which grow with $n$ at the walls, lie in the diagonal blocks,
which the energy bound controls with the weight $e^{2ad(e,S_F)}$, and the
off-diagonal blocks satisfy a coercive equation whose sources involve only
the off-diagonal blocks of $\operatorname{Hess}\mathcal U$, the diagonal
blocks of $\operatorname{Hess}\phi_F$ and the derivatives of order three
of $\mathcal U$. The rate is measured by the length of the shortest tree
through one further link, which for three single links is at most the
sum of the two shorter distances and can be smaller. For the orders $k\ge4$ the
representation needs derivatives of $v_F$ of order two, which these
bounds do not control, and Proposition~\ref{prop:layerorders} shows that
$(\mathrm W_{\mathcal A,\alpha})$ gives at most the rate $\alpha/(k-1)$.
What finite range adds at these orders, and what remains between the
bounds on $\log\tilde K$ and item~(ii) of Sec.~\ref{ssec:remains}, is
taken up next.
\end{remark}

The law of Proposition~\ref{prop:layerorders} owes its large cumulants
to a $k$-body term whose $k$ sites are at mutual distance $D$, so its
range grows with $D$. If every term of the potential has diameter at most
a fixed $R$ and the potential is smooth with bounded derivatives, the
energy method of the proof of Theorem~\ref{thm:thirdcumulant}, applied to
the derivatives of every order of the Helffer--Sj\"ostrand solutions,
gives the tree form at the full rate for every order. The setting is that
of $(\mathrm W_{\mathcal A,\alpha})$. For nonempty sets $S_1,\dots,S_m
\subset E$ let $\ell(S_1,\dots,S_m)$ be the least length of a tree whose
vertices are $S_1,\dots,S_m$ and finitely many points of $E$, an edge
between two vertices having the length of their distance; thus
$\ell(S_1)=0$, $\ell(S_1,S_2)=d(S_1,S_2)$, and $\ell$ is at most the sum
of the two smallest of $d(S_1,S_2)$, $d(S_1,S_3)$, $d(S_2,S_3)$ for
$m=3$. Inside one of the sets the tree travels at no cost, as along the
chains of Corollary~\ref{cor:islandchains}. For a smooth function $F$ on
$\mathbb V$ and $j\ge1$, $D^jF(z)$ is the tensor with the blocks
$\partial_{e_1}\cdots\partial_{e_j}F(z)\in\mathbb V_{e_1}\otimes\cdots
\otimes\mathbb V_{e_j}$, and $\lvert\cdot\rvert$ is the Euclidean norm of
a tensor or of a block. A smooth $H$ on $\mathbb V$ has range $R$ if
$\partial_{e_1}\cdots\partial_{e_i}H\equiv0$ whenever $i\ge2$ and
$d(e_p,e_q)>R$ for some $p,q$; for $i\ge3$ put
\[
\Lambda_i(H)=\sup_z\max_{e_1\in E}\sum_{e_2,\dots,e_i\in E}\bigl\lvert
\partial_{e_1}\cdots\partial_{e_i}H(z)\bigr\rvert .
\]

\begin{theorem}[cumulants of every order under finite range]
\label{thm:treeorders}
Let $\mathcal A,\alpha,R>0$ and $k\ge2$. Let $H$ be smooth on $\mathbb V$,
with bounded derivatives of every order at least two and range $R$, such
that $(\mathrm W_{\mathcal A,\alpha})$ holds with $H_n=H$ for all $n$, and
let $\mu$ have density proportional to $e^{-H}$. Let $0\le a\le\alpha$, let
$F_1,\dots,F_k$ be smooth bounded functions with bounded derivatives of
every order, $S_i$ the set of $e$ with $\partial_eF_i\not\equiv0$, all
nonempty, $\ell=\ell(S_1,\dots,S_k)$,
\[
f=\max_{i\le k}\,\max_{1\le j\le k-1}\,\sup_z\lvert D^jF_i(z)\rvert,
\qquad\Lambda=\max_{2\le i\le k-1}e^{aiR}\Lambda_{i+1}(H),
\]
with $\Lambda=0$ for $k=2$. Then
\[
\lvert\varkappa_\mu(F_1,\dots,F_k)\rvert\le K_kf^ke^{-a\ell},
\]
\[
K_k=\bigl((k-1)!\bigr)^2e^{k-2}\mathcal A^{k-1}(1+\mathcal A\Lambda)^{
(k-1)(k-2)/2}.
\]
In particular $K_2=\mathcal A$ and $K_3=4e\mathcal A^2(1+\mathcal A
\Lambda)$.
\end{theorem}

\begin{proof}
\emph{Helffer--Sj\"ostrand solutions.} Let $H'$ be smooth with bounded
derivatives of order at least two and $\operatorname{Hess}H'\ge
\mathcal A'^{-1}$, $\mu'$ its law, $\mathcal L'=-\Delta+\nabla H'\cdot
\nabla$, and $G$ smooth with bounded derivatives of every order. Let
$X^z_t$ solve $dX=-\nabla H'(X)\,dt+\sqrt2\,dB$, $X_0=z$, and $P_tG(z)=
\E G(X^z_t)$. The derivative $J_t$ of $X^z_t$ in $z$ solves $\dot J=
-\operatorname{Hess}H'(X_t)J$, so $\lvert J_t\rvert\le e^{-t/\mathcal
A'}$; the derivative of order $j\ge2$ solves the same equation with a
source made of products of at least two derivatives of lower order and
of derivatives of $H'$, so by induction and the Duhamel formula it is at
most $C_je^{-t/\mathcal A'}$. Hence every derivative of $P_tG$ of order
$j\ge1$ is at most $C'_je^{-t/\mathcal A'}$, and $\lvert P_tG(z)-
\E_{\mu'}G\rvert\le\sup\lvert\nabla G\rvert e^{-t/\mathcal A'}\E_{\mu'}
\lvert z-z'\rvert$, by the coupling of $X^z$ and $X^{z'}$ with the same
noise and the invariance of $\mu'$. So $\phi_G=\int_0^\infty(P_tG-
\E_{\mu'}G)\,dt$ is smooth, its derivatives of every order $j\ge1$ are
bounded by constants depending only on $\mathcal A'$ and on the bounds of
the derivatives of $H'$ and $G$, and $\mathcal L'\phi_G=G-\E_{\mu'}G$;
this is the solution of~\cite{HS94,NS97,Hel98}. Integration by parts
gives $\Cov_{\mu'}(G,F)=\E_{\mu'}\langle\nabla\phi_G,\nabla F\rangle$.
For smooth $F$ with bounded derivatives write $\Gamma'_FG=\langle\nabla
\phi_G,\nabla F\rangle$, again smooth and bounded with bounded
derivatives.

\emph{The representation.} We show
\begin{equation}\label{eq:treewords}
\varkappa_{\mu'}(F_1,\dots,F_k)=\sum_\sigma\E_{\mu'}\bigl[\Gamma'_{F_{
\sigma(k)}}\cdots\Gamma'_{F_{\sigma(2)}}F_1\bigr],
\end{equation}
the sum over the bijections $\sigma$ of $\{2,\dots,k\}$, for every $H'$
as above, by induction on $k$; for $k=2$ it is the covariance formula.
Let $k\ge3$, $\varepsilon_0=(2\mathcal A'\sup\lVert\operatorname{Hess}
F_k\rVert)^{-1}$, and for $\lvert\varepsilon\rvert<\varepsilon_0$ let
$\mu^\varepsilon$ have density proportional to $e^{-H'+\varepsilon F_k}$,
with $\phi^\varepsilon$, $\Gamma^\varepsilon$, $\E_\varepsilon$ its
objects; $\operatorname{Hess}(H'-\varepsilon F_k)\ge(2\mathcal A')^{-1}$,
and the bounds above hold uniformly in $\varepsilon$. The joint cumulant
is a mixed derivative of $\log\E e^{\sum_it_iF_i}$ at $t=0$, so
$\varkappa_{\mu'}(F_1,\dots,F_k)$ is the derivative at $\varepsilon=0$ of
$\varkappa_{\mu^\varepsilon}(F_1,\dots,F_{k-1})$, which by induction is
a sum of $\E_\varepsilon$ of words in the $\Gamma^\varepsilon$. For $X$
smooth with bounded derivatives, $\mathcal L_{\varepsilon'}=\mathcal
L_\varepsilon-(\varepsilon'-\varepsilon)\nabla F_k\cdot\nabla$ gives
\[
\mathcal L_{\varepsilon'}(\phi^{\varepsilon'}_X-\phi^\varepsilon_X)=
(\varepsilon'-\varepsilon)\Gamma^\varepsilon_{F_k}X-(\E_{\varepsilon'}X-
\E_\varepsilon X),
\]
whose left side has mean zero under $\mu^{\varepsilon'}$; so $\nabla
\phi^{\varepsilon'}_X-\nabla\phi^\varepsilon_X=(\varepsilon'-\varepsilon)
\nabla\phi^{\varepsilon'}_{\Gamma^\varepsilon_{F_k}X}$. Applied twice, with
the uniform bounds, this gives $\partial_\varepsilon\nabla\phi^\varepsilon
_X=\nabla\phi^\varepsilon_{\Gamma^\varepsilon_{F_k}X}$, uniformly with all
derivatives in $z$, and by linearity in $X$, for $X_\varepsilon$ smooth in
$\varepsilon$,
\[
\partial_\varepsilon\bigl(\Gamma^\varepsilon_FX_\varepsilon\bigr)=
\Gamma^\varepsilon_F\partial_\varepsilon X_\varepsilon+\Gamma^\varepsilon
_F\Gamma^\varepsilon_{F_k}X_\varepsilon .
\]
With $\partial_\varepsilon\E_\varepsilon X_\varepsilon=\E_\varepsilon
\partial_\varepsilon X_\varepsilon+\Cov_\varepsilon(X_\varepsilon,F_k)=
\E_\varepsilon[\partial_\varepsilon X_\varepsilon+\Gamma^\varepsilon_{F_k}
X_\varepsilon]$ and $\partial_\varepsilon F_1=0$, the derivative of a word
with $k-2$ letters is the sum of the $k-1$ words obtained by inserting
$\Gamma_{F_k}$ at each of its $k-1$ places, the outermost included, and
each bijection of $\{2,\dots,k\}$ arises once. This is~\eqref{eq:treewords}.

\emph{The weights.} For a family $\mathcal S=(S_1,\dots,S_m)$ of nonempty
subsets of $E$ let $d_{\mathcal S}(e,e')$ be the least value of $\sum_i
c(y_{i-1},y_i)$ over the chains $e=y_0,\dots,y_n=e'$, with $c(y,y')=0$ when
$y,y'$ lie in a common $S_l$ and $c(y,y')=d(y,y')$ otherwise; it is a
pseudometric and $d_{\mathcal S}\le d$. For $j\ge0$ and $e_1,\dots,e_j\in
E$ let $\psi_{\mathcal S}(e_1,\dots,e_j)$ be the least $d_{\mathcal
S}$-length of a tree with vertices in $E$ that contains $e_1,\dots,e_j$
and a point of each $S_l$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\psi_{\mathcal S}$ is symmetric, and $1$-Lipschitz for $d$ in each
argument, the others fixed: add an edge;
\item $\psi_{(S_1)}(e_1,\dots,e_j)=0$ when every $e_i\in S_1$;
\item $\psi_{\mathcal S}(e_1,\dots,e_j)\le\psi_{\mathcal S}(g,e_{i+1},
\dots,e_j)+\sum_{p\le i}d(e_p,g)$: add the edges from $g$ to $e_p$;
\item if $\mathcal S'$ is $\mathcal S$ with a set $S$ added, $g\in S$ and
$e_{i+1},\dots,e_j\in S$, then $\psi_{\mathcal S'}(e_1,\dots,e_j)\le
\psi_{\mathcal S}(e_1,\dots,e_i,g)$: the optimal tree for the right side
meets $S$ at $g$, the edges from $g$ to $e_{i+1},\dots,e_j$ have
$d_{\mathcal S'}$-length zero, and $d_{\mathcal S'}\le d_{\mathcal S}$;
\item every tree with vertices in $E$ that meets each $S_l$ has
$d_{\mathcal S}$-length at least $\ell(S_1,\dots,S_m)$.
\end{enumerate}
For (e) replace each edge by a chain that realises $d_{\mathcal S}$, each
step of cost zero inside $S_l$ by two edges of length zero through the
vertex $S_l$, and join every $S_l$ to a point of the tree in $S_l$ by an
edge of length zero: the result is a connected graph on $S_1,\dots,S_m$
and points of $E$ whose edges are at least as long as the distances of
their ends, and one of its spanning trees is admissible for $\ell$.

\emph{Energy bounds of every order.} From now on $\E$, $\Cov$ and
$\lVert\cdot\rVert$ refer to $\mu$, $\phi_G$ and $\Gamma_F$ to $H'=H$,
and $\lVert u\rVert^2=\E\lvert u\rvert
^2$ for a tensor valued $u$. Let $\mathcal S$ be a family as above, $G$
smooth and bounded with bounded derivatives, $\phi=\phi_G$, and for $j\ge1$
let $w_j$ multiply the block $(e_1,\dots,e_j)$ by $e^{a\psi_{\mathcal S}
(e_1,\dots,e_j)}$, $y_j=\lVert w_jD^jG\rVert$ and $c_j=\lVert w_jD^j\phi
\rVert$. We show $c_1\le\mathcal Ay_1$ and, for $2\le j\le k-1$,
\begin{equation}\label{eq:treeenergy}
c_j\le\frac{\mathcal A}j\Bigl(y_j+\sum_{i=2}^j\binom jie^{aiR}
\Lambda_{i+1}(H)\,c_{j-i+1}\Bigr).
\end{equation}
Differentiating $\mathcal L\phi=G-\E G$ in $z_{e_1},\dots,z_{e_j}$ and
using the Leibniz rule on $\langle\nabla H,\nabla\phi\rangle$, with
$u=D^j\phi$,
\[
\mathcal Lu+\sum_{p=1}^j\operatorname{Hess}_{(p)}u=D^jG-\sum_{\lvert P
\rvert\ge2}R_P,
\]
where $\operatorname{Hess}_{(p)}$ applies $\operatorname{Hess}H$ in the
$p$-th index, $P$ runs over the subsets of $\{1,\dots,j\}$ with at least
two elements, and $(R_P)_{e_1\dots e_j}=\sum_g\partial_{e_P}\partial_gH\,
\partial_{e_{P^c}}\partial_g\phi$, the contraction being in $\mathbb V_g$
and $e_P$ the indices in $P$. Put $\tilde u=w_ju$, which is bounded since
$E$ is finite. The weight is constant in $z$, so $\E\langle\tilde u,w_j
\mathcal Lu\rangle=\E\langle\tilde u,\mathcal L\tilde u\rangle\ge0$. For
fixed indices other than the $p$-th, $\psi_{\mathcal S}$ is a
$1$-Lipschitz function of the $p$-th by (a), so
$(\mathrm W_{\mathcal A,\alpha})$, applied to each component in an
orthonormal basis of the other factors, gives
$\langle\tilde u,w_j\operatorname{Hess}_{(p)}w_j^{-1}\tilde u\rangle\ge
\mathcal A^{-1}\lvert\tilde u\rvert^2$. Hence
\[
\frac j{\mathcal A}\lVert\tilde u\rVert^2\le\lVert\tilde u\rVert\Bigl(
\lVert w_jD^jG\rVert+\sum_{\lvert P\rvert\ge2}\lVert w_jR_P\rVert\Bigr).
\]
Let $\lvert P\rvert=i$. The block $\partial_{e_P}\partial_gH$ vanishes
unless $d(e_p,g)\le R$ for $p\in P$, and then (c) gives $\psi_{\mathcal S}
(e_1,\dots,e_j)\le\psi_{\mathcal S}(e_{P^c},g)+iR$. With $u'=D^{j-i+1}\phi$
and $w'=w_{j-i+1}$,
\[
e^{a\psi_{\mathcal S}(e)}\lvert(R_P)_e\rvert\le e^{aiR}\sum_gM_{e_P,g}
\bigl\lvert(w'u')_{e_{P^c},g}\bigr\rvert,
\]
with $M_{e_P,g}=\lvert\partial_{e_P}\partial_gH\rvert$. By the symmetry of
the blocks, the sums of $M$ over $g$ for fixed $e_P$ and over $e_P$ for
fixed $g$ are at most $\Lambda_{i+1}(H)$, so by Schur's test the matrix
$M$ has norm at most $\Lambda_{i+1}(H)$ on $\ell^2$, and summing the
squares over $e_{P^c}$ gives $\lVert w_jR_P\rVert\le e^{aiR}\Lambda_{i+1}
(H)c_{j-i+1}$. There are $\binom ji$ sets $P$ of size $i$,
and~\eqref{eq:treeenergy} follows; for $j=1$ there is no $R_P$.

\emph{Products.} Let $\mathcal S'$ be $\mathcal S$ with $S=\{e:\partial_e
F\not\equiv0\}$ added, $F$ smooth and bounded with bounded derivatives,
$Y=\Gamma_FG=\sum_{g\in S}\langle\partial_g\phi,\partial_gF\rangle$, and
$w'_j$, $y'_j=\lVert w'_jD^jY\rVert$ the objects of $\mathcal S'$. Then
\[
\partial_{e_1}\cdots\partial_{e_j}Y=\sum_{B}\sum_{g\in S}\bigl\langle
\partial_{e_B}\partial_g\phi,\partial_{e_{B^c}}\partial_gF\bigr\rangle,
\]
the sum over $B\subset\{1,\dots,j\}$. The term of $B$ vanishes unless
$e_{B^c}$ lie in $S$, and then (d) gives $\psi_{\mathcal S'}(e_1,\dots,
e_j)\le\psi_{\mathcal S}(e_B,g)$. By the Cauchy--Schwarz inequality in $g$
and the sum over $e_B$ and $e_{B^c}$, the term of $B$ has weighted norm at
most $\sup\lvert D^{j-\lvert B\rvert+1}F\rvert\,c_{\lvert B\rvert+1}$, so
\[
y'_j\le\sum_{b=0}^j\binom jb\sup\lvert D^{j-b+1}F\rvert\,c_{b+1}.
\]
\emph{Assembly.} Fix $\sigma$, put $Y_1=F_1$ and $Y_m=\Gamma_{F_{\sigma
(m)}}Y_{m-1}$, and let $\mathcal S_m=(S_1,S_{\sigma(2)},\dots,S_{\sigma
(m)})$; the term of $\sigma$ in~\eqref{eq:treewords} is $\E Y_k$. Write
$\hat y_{m,j}$ for $y_j/j!$ of $G=Y_m$ and $\mathcal S_m$, $\hat Y_{m,j}=
\max_{i\le j}\hat y_{m,i}$, and $\hat c_j=c_j/j!$. Dividing
\eqref{eq:treeenergy} by $j!$, with $\frac{j-i+1}j\le1$ and $\sum_{i\ge2}
\frac1{i!}=e-2<1$,
\[
\hat c_j\le\mathcal A\hat y_j+\mathcal A\Lambda\sum_{i=2}^j\frac{\hat
c_{j-i+1}}{i!},
\]
and induction on $j$ gives $\hat c_j\le\mathcal A\hat Y_j(1+\mathcal A
\Lambda)^{j-1}$ for $j\le k-1$, with $\hat Y_j=\max_{i\le j}\hat y_i$. The product bound divided by $j!$ gives
$\hat y_{m,j}\le f\sum_{b\le j}\frac{b+1}{(j-b)!}\hat c_{b+1}$, with
$\hat c$ for $G=Y_{m-1}$ and $\mathcal S_{m-1}$, so
\[
\hat Y_{m,j}\le e(j+1)f\mathcal A(1+\mathcal A\Lambda)^j\hat Y_{m-1,j+1}
\]
whenever $j+1\le k-m+1$. By (b), $\hat Y_{1,k-1}\le f$. Iterating from
$m=k-1$, $j=1$ down to $m=2$, $j=k-2$,
\[
\hat Y_{k-1,1}\le e^{k-2}(k-1)!\,f^{k-1}\mathcal A^{k-2}(1+\mathcal A
\Lambda)^{(k-1)(k-2)/2},
\]
since $\prod_{m=2}^{k-1}(k-m+1)=(k-1)!$ and $\sum_{m=2}^{k-1}(k-m)=
\frac{(k-1)(k-2)}2$. Finally $\E Y_k=\sum_{g\in S_{\sigma(k)}}\E\langle
\partial_g\phi,\partial_gF_{\sigma(k)}\rangle$ with $\phi=\phi_{Y_{k-1}}$,
and for $g\in S_{\sigma(k)}$ a tree admissible for $\psi_{\mathcal S_{k-1}}
(g)$ meets all $k$ sets, so by (e) and $d_{\mathcal S_{k-1}}\ge d_{\mathcal
S_k}$, $\psi_{\mathcal S_{k-1}}(g)\ge\ell$. The Cauchy--Schwarz inequality
gives
\[
\lvert\E Y_k\rvert\le e^{-a\ell}f\,c_1\le e^{-a\ell}f\mathcal A\hat
Y_{k-1,1}.
\]
Summing over the $(k-1)!$ bijections gives the bound.
\end{proof}

The rate is the rate $a$ of the covariance bound, for every order; for
$k=3$ it is the rate of Theorem~\ref{thm:thirdtree}, here without walls. The
case $j=2$ of~\eqref{eq:treeenergy} is a two-index bound on
$\operatorname{Hess}\phi_F$ of the kind asked for in
Remark~\ref{rem:treeformstatus}, with the weight $e^{a\psi(e,e')}$,
$\psi(e,e')=\psi_{(S_F)}(e,e')$, in place of $e^{a(d(e,e')+d(e,S_F))}$.
Finite range enters only through (c): the source $R_P$ of the equation
for $D^j\phi$ is carried by indices within $R$ of a common point. In the
law of Proposition~\ref{prop:layerorders} the range is $D$, the factor
$e^{aiR}$ in $\Lambda$ is $e^{aiD}$, and the bound of the theorem is
consistent with that proposition.

\begin{remark}\label{rem:treeorderswalls}
Theorem~\ref{thm:treeorders} applies to the smooth approximations of the
layer law and not to the layer law. Each term of $\mathcal U$ involves
links based in blocks at mutual coarse distance at most three, by Steps~1
and~2 of the proof of Theorem~\ref{thm:factorisation}; the retraction
$\tau$ and the penalty $V=\sum_ev(\lVert\zeta_e\rVert)$ of
Theorem~\ref{thm:chartdecay}(ii) act link by link. So the potential
$H_{x,n}$ of the approximation $\mu_{x,n}$ of $\mu_x$ in Step~6 of the
proof of Theorem~\ref{thm:layerbound} has a finite range $R_0$ fixed by
the geometry, bounded derivatives of every order, and
$(\mathrm W_{480/\beta_W,\alpha_G})$. For distinct islands $u_1,\dots,u_k$,
unit vectors $h_p$ in the coordinates of $x_{u_p}$ and
$\tilde K_n(x)=\int e^{-H_{x,n}(z)}dz$, no term of $\mathcal U$ depends on
two islands, so as in Corollary~\ref{cor:kthird}
\[
\partial_{h_1}\cdots\partial_{h_k}\log\tilde K_n=(-1)^k\varkappa_{\mu_{x,n}}
(F_{h_1},\dots,F_{h_k}),
\]
and the theorem bounds it by $K_k(n)f^ke^{-\alpha_G\ell}$, with $\ell$
the tree length of the supports $S_{u_p}$ of $\nabla_z\partial_{x_{u_p}}
\mathcal U$ in the fine distance; by Lemma~\ref{lem:manykernel}(iii) any
two of these supports are at fine distance at least $d'_{u_pu_q}$, so for
$k=2$ the factor is $e^{-2\alpha_G(w_{u_1u_2}-2s-8)_+}$, the rate of
Lemma~\ref{lem:manylayer}. As $n\to\infty$,
$\tilde K_n$ decreases to $\tilde K$, so the mixed differences of
$\log\tilde K$ are limits of those of $\log\tilde K_n$, and a bound on
$K_k(n)$ uniform in $n$ would give the tree form of every order of the
differences of $\log\tilde K$ at the rate $\alpha_G$ in the fine
distance, the first input named in Remark~\ref{rem:treeform}. The constant depends on $n$ through
$\Lambda$ only, and $\Lambda_3(H_{x,n})$ grows linearly in $n$, the
penalty $nV$ contributing $n$ times the third derivatives of
$v(\lVert\zeta_e\rVert)$, which do not vanish identically. The layer
law itself has no smooth potential on $\mathbb V$: its density vanishes
off $D_z$, and the walls of $D_z$ are the one hypothesis of
Theorem~\ref{thm:treeorders} that it does not meet. For $k=3$ the walls
are handled by Lemma~\ref{lem:twoindex}, which needs the energy bound
only for $j=1$ and keeps the penalty in the diagonal blocks. Whether the
differences of order $k\ge4$ of $\log\tilde K$ have a tree form with a
rate independent of $k$ is not decided here; a proof along these lines
needs the energy bounds~\eqref{eq:treeenergy} for $j\ge2$ on the box
$D_z$, with the boundary of the balls in place of the penalty.
\end{remark}

The second step, from $\log\tilde K$ to the weights of the labels,
integrates the coordinates of the other islands against $\tilde K$. Its
derivatives in the island coordinates are given by the cumulants of that
gas. In the setting of Theorem~\ref{thm:manyislands} let $\mathcal K
\subset\mathcal I$ be a set of $k\ge2$ islands, $\mathcal Q'=\mathcal I
\setminus\mathcal K$, suppose every $\gamma_q\ne0$, $q\in\mathcal Q'$, and
put
\[
Z_{\mathcal K}(x_{\mathcal K})=\int\tilde K(x_{\mathcal K},x_{\mathcal Q'})
\prod_{q\in\mathcal Q'}\gamma_q(dx_q),
\]
with $P_{x_{\mathcal K}}$ the law on $\prod_{q\in\mathcal Q'}D_q$
proportional to $\tilde K(x_{\mathcal K},\cdot\,)\prod_q\gamma_q$.

\begin{lemma}[derivatives through the gas of islands]\label{lem:islandgas}
For vectors $h_u$ in the coordinates of $x_u$, $u\in\mathcal K$, and
$B\subset\mathcal K$, let $g_B=\bigl(\prod_{u\in B}\partial_{h_u}\bigr)
\log\tilde K$.
Then
\[
\prod_{u\in\mathcal K}\partial_{h_u}\log Z_{\mathcal K}=\sum_\pi
\varkappa_{P_{x_{\mathcal K}}}\bigl((g_B)_{B\in\pi}\bigr),
\]
the sum over the partitions $\pi$ of $\mathcal K$, the cumulant having one
argument for each block of $\pi$.
\end{lemma}

\begin{proof}
$\tilde K$ is smooth and positive on a neighbourhood of the compact set
$\prod_uD_u$, so for smooth $G_1,\dots,G_m$ the cumulant $\varkappa_P(G_1,
\dots,G_m)$ is the mixed derivative at $s=0$ of
\[
\log\int e^{\sum_is_iG_i}\tilde K\prod_q\gamma_q(dx_q),
\]
and differentiating under the integral,
\begin{multline*}
\partial_h\varkappa_P(G_1,\dots,G_m)=\sum_i\varkappa_P(G_1,\dots,
\partial_hG_i,\dots,G_m)\\
+\varkappa_P(G_1,\dots,G_m,\partial_h\log\tilde K).
\end{multline*}
For $u\notin B$, $\partial_{h_u}g_B=g_{B\cup\{u\}}$. Order $\mathcal
K=\{u_1,\dots,u_k\}$; $\partial_{h_{u_1}}\log Z_{\mathcal K}=\E_P\,
g_{\{u_1\}}$, and if the derivative in $u_1,\dots,u_m$ is the sum over the
partitions of $\{u_1,\dots,u_m\}$, the rule adds $u_{m+1}$ to one block or
opens the block $\{u_{m+1}\}$, which gives each partition of $\{u_1,\dots,
u_{m+1}\}$ once.
\end{proof}

For $k=2$ the identity is the formula in the proof of
Theorem~\ref{thm:manyislands}. The partition $\pi=\{\mathcal K\}$ gives
the mean of a mixed derivative of $\log\tilde K$, to which a tree form for
$\log\tilde K$ applies directly. The partitions into two blocks give
covariances under $P$, which Lemma~\ref{lem:islandcov} bounds through the
oscillations $\delta_q(g_B)$, themselves mixed differences of $\log\tilde
K$ of order $\lvert B\rvert+1$, under the weighted Dobrushin condition of
Corollary~\ref{cor:islandchains}. The partitions into three or more
blocks are joint cumulants of order at least three of the gas of islands,
and no result of this paper bounds them; Lemma~\ref{lem:islandcov}
concerns covariances only. A rate that does not depend on the strength of
the pair interactions of the gas is excluded already for the
covariances.

\begin{proposition}[a chain of strongly coupled islands]
\label{prop:islandchain}
Let $N\ge1$, $J>0$, $X_q=\{-1,1\}$ with $\gamma_q$ the counting measure
for $0\le q\le N$, and $k(\xi)=\exp(J\sum_{q<N}\xi_q\xi_{q+1})$. Then the
mixed differences of $\log k$ of order at least three vanish, the second
difference in $(\xi_q,\xi_{q'})$ is $\pm4J$ for $\lvert q-q'\rvert=1$ and
$0$ otherwise, the coefficients of Lemma~\ref{lem:islandcov} are
$C_{qq'}=\tanh J$ for $\lvert q-q'\rvert=1$, and under $P=k\prod_q\gamma_q
/\int k\prod_q\gamma_q$
\[
\Cov_P(\xi_0,\xi_N)=(\tanh J)^N .
\]
\end{proposition}

\begin{proof}
$\log k$ is a sum of functions of two consecutive coordinates, so its
mixed differences of order at least three vanish, as do those of order two
in nonconsecutive coordinates; for consecutive ones the four values of
$J\xi_q\xi_{q+1}$ give $4J$ in modulus, so $\kappa_{qq'}=4J$ and $C_{qq'}=
\tanh J$. Put $\tau_q=\xi_{q-1}\xi_q$, $1\le q\le N$; the map $\xi\mapsto
(\xi_0,\tau)$ is a bijection and $k=\prod_qe^{J\tau_q}$, so under $P$ the
$\tau_q$ and $\xi_0$ are independent, $\E\xi_0=0$ and $\E\tau_q=\tanh J$.
As $\xi_0\xi_N=\prod_q\tau_q$, the covariance is $(\tanh J)^N$.
\end{proof}

With $J=\varDelta/4$ the coefficients are those of
Theorem~\ref{thm:manyislands} for islands whose pair cross-ratios are
$\varDelta$, and $\varDelta_{qq'}$ grows with $\sqrt{n_qn_{q'}}$, the
sizes of the islands. The covariance decays along the chain at the rate
$-\log\tanh J$ per island, which tends to zero as $J\to\infty$, while,
for consecutive islands at distance $t$ and every $\lambda>0$, the mixed
differences of $\log k$ of every order obey the tree bound
$4Je^{\lambda t}e^{-\lambda\ell}$. So a tree form for $\log\tilde K$, at any rate and of every
order, does not carry over to $\log Z^c$ at a rate independent of the
configuration of the islands: the passage needs a condition that bounds
the pair cross-ratios against the gaps, such as the weighted Dobrushin
condition of Corollary~\ref{cor:islandchains}, and, by
Lemma~\ref{lem:islandgas}, bounds on the joint cumulants of order up to
$k$ of the gas of islands under such a condition.

\begin{remark}\label{rem:treeordersstatus}
For item~(ii) of Sec.~\ref{ssec:remains} the results give the following.
For a law with smooth potential of finite range and the weighted Hessian
bound, the cumulants of every order obey the tree bound at the rate of
the covariances (Theorem~\ref{thm:treeorders}); this answers, in that
class, the question left by Proposition~\ref{prop:layerorders}, which
shows that the finite range is needed. For the layer law the order three
holds at the full rate with the walls (Corollary~\ref{cor:kthirdtree}),
and the tree form of $\log\tilde K$ of order $k\ge4$ is proved only for
the smooth approximations, with constants that grow with the
approximation (Remark~\ref{rem:treeorderswalls}). The passage to
$\log Z^c$ reduces, by Lemma~\ref{lem:islandgas}, to the decay of the
joint cumulants of the gas of islands; their order two is given by
Lemma~\ref{lem:islandcov} under the weighted Dobrushin condition, their
orders three and more are not proved, and
Proposition~\ref{prop:islandchain} shows that no rate uniform in the
pair cross-ratios of the islands holds. Uniformity in the coarse field
stays excluded by Theorem~\ref{thm:fixedobstruction}(i). The tree form of
the differences of $\log Z^c$, and with it the rate $2\alpha_G$ without a
floor, is therefore not proved for any coarse field.
\end{remark}

For a fixed coarse field $c$ the blocks that are bad for every labelling
are the corners of the coarse plaquettes with $\delta(c_P,I)>\eta$. On them
no label restricts the active links, and $\mu^c$ there is the constrained
law of Sec.~\ref{ssec:smallfibres}, with the links outside as exterior. The
rest of this subsection determines what the chart estimates of that section
give for this law, in the $\SU(2)$ model and not in the class
$(\mathrm X)+(\mathrm R)$: a component on which the coarse field stays below
the scale of the chart is crossed at the rate $\alpha_G$, with no cost in
its length beyond the mass of the constrained law off the chart, and that
mass tends to one as the length grows at fixed $\beta_W$; above four times
the chart threshold of the coarse curvature no point of the fibre carries
a chart. The
mass off the chart is a ratio of two weights of the fibre, and the next
lemma records why its denominator has to be controlled.

\begin{lemma}[conditioned weights]\label{lem:condweights}
Let $\gamma$ be a finite measure, $D$, $G$, $T$ measurable sets with
$T\cap G=\emptyset$, $V$ a real function on $D$ that is bounded above on
$G\cap D$ and below on $T\cap D$, and $\nu=e^{-V}\mathbf 1_D\,\gamma$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\gamma(G^c)\le\delta<\gamma(D)$, then $\nu(G)>0$ and
\[
\frac{\nu(T)}{\nu(G)}\le e^{\sup_{G\cap D}V-\inf_{T\cap D}V}\,
\frac{\delta}{\gamma(D)-\delta}.
\]
\item If $\gamma$ has no atoms, $\gamma(G)>0$ and $T=G^c$ with
$\gamma(T)>0$, then for every $M$ there is $D\supset T$ with
$\nu(T)/\nu(G)\ge M$ at $V=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The two weights obey
\begin{gather*}
\nu(T)\le e^{-\inf_{T\cap D}V}\gamma(T\cap D)\le e^{-\inf_{T\cap D}V}
\gamma(G^c),\\
\nu(G)\ge e^{-\sup_{G\cap D}V}\gamma(G\cap D)\ge e^{-\sup_{G\cap D}V}
\bigl(\gamma(D)-\gamma(G^c)\bigr),
\end{gather*}
and the last factor is positive. (ii) An
atomless measure takes every value between $0$ and $\gamma(G)$ on subsets
of $G$; take $D=T\cup G_\varepsilon$ with $G_\varepsilon\subset G$ and
$\gamma(G_\varepsilon)=\varepsilon=\gamma(T)/M$. Then $\nu(T)/\nu(G)=
\gamma(T)/\varepsilon=M$.
\end{proof}

A tail bound, the factor $e^{\sup V-\inf V}\delta$, therefore controls a
conditioned probability only together with a lower bound on the mass
$\gamma(D)$ of the conditioning set. For the fibres of the path map this
mass is computed: the reference measure is product Haar measure on
$G^{45\mathcal B}$ and Theorem~\ref{thm:pathZ} bounds $Z_\lambda(v)$ from
both sides. For the fibres of the cut-off average the reference measure
carries the coarea weights $\lvert\det D_gV\rvert^{-1}$, and these are not
bounded: in Proposition~\ref{prop:fold} the weights of the branches
$g_\pm(\lambda)$ tend to infinity as $\lambda\downarrow\gamma^*$ while the
Wilson action of every branch lies in $[0,12]$, and the law of the path
link tends to $\delta_{g^*}$ for every $\beta_W$. So no bound on the
conditioned probability of a branch in terms of the action alone holds
uniformly in the coarse field.

For $\SU(2)$ the constant $4+28\pi$ of Lemma~\ref{lem:coarsewitness}
improves to $4$, up to a term of second order.

\begin{lemma}[the sharp witness]\label{lem:coarsewitnesssharp}
Let $G=\SU(2)$. Under the hypotheses of Lemma~\ref{lem:coarsewitness},
\[
\delta(c_P,I)\le4\kappa+7700\kappa^2 .
\]
\end{lemma}

\begin{proof}
Three facts about $\SU(2)$ with the Hilbert--Schmidt norm are used.

(a) For $X,Y\in\g$, $\delta(e^Xe^Y,e^{X+Y})\le\lVert X\rVert\lVert Y
\rVert$. Indeed, with $g(t)=e^{-t(X+Y)}e^{tX}e^{tY}$, $g'(t)=e^{-t(X+Y)}
[e^{tX},Y]e^{tY}$ and $[e^{tX},Y]=\int_0^te^{uX}[X,Y]e^{(t-u)X}\,du$, so
$\lVert g'(t)\rVert\le t\lVert[X,Y]\rVert\le2t\lVert X\rVert\lVert Y
\rVert$, and $\delta(e^Xe^Y,e^{X+Y})=\delta(g(1),I)\le\int_0^1\lVert g'
\rVert$. Applying this three times, with bi-invariance of $\delta$ and the
triangle inequality,
\[
\delta\bigl(e^{X_1}e^{X_2}e^{X_3}e^{X_4},e^{X_1+X_2+X_3+X_4}\bigr)\le
\sum_{i<j}\lVert X_i\rVert\lVert X_j\rVert .
\]

(b) If $\delta(g,I)\le1$, then $\lVert\log g\rVert\le\delta(g,I)(1+\delta(g,
I)^2)$. Let $e^{\pm i\psi}$, $0\le\psi\le\pi$, be the eigenvalues of $g$ and
$t=\psi/2$. Then $\lVert\log g\rVert=2\sqrt2\,t$, $\delta(g,I)=2\sqrt2\sin
t$, and $\delta(g,I)\le1$ gives $t<\pi/2$. Since $t-\sin t\le t^3/6$ and
$t\le\frac\pi2\sin t$, $t\le\sin t+\frac{\pi^3}{48}\sin^3t\le\sin t\,(1+8
\sin^2t)$.

(c) If $X\in\g$ and $\lVert X\rVert<\sqrt2\pi$, then $\log e^X=X$, as the
eigenvalues $\pm i\psi$ of $X$ have $\sqrt2\psi=\lVert X\rVert<\sqrt2\pi$;
and $\delta(e^X,I)\le\lVert X\rVert$ by Lemma~\ref{lem:logbound}.

Let the sides $k=1,\dots,4$ of $P$ be the pairs $(y,\mu)$, $(y+e_\mu,\nu)$,
$(y+e_\nu,\mu)$, $(y,\nu)$, with path links $\ell_k$, and for $x\in B(y)$
let $P^k_x$ be the path of the pair $k$ from $x+o_k$, where $o_1=o_4=0$,
$o_2=2e_\mu$, $o_3=2e_\nu$. As in the proof of
Lemma~\ref{lem:coarsewitness}, $\delta(P^k_x,\ell_k)\le24\kappa<\frac12$,
so the cut-off of each side equals one, $Z^x_k=\log(\ell_k^{-1}P^k_x)$ is
defined, and by (b) $\lVert Z^x_k\rVert\le24\kappa(1+576\kappa^2)\le a=
24.001\kappa$. Then $c_k=\ell_ke^{\bar Z_k}$ with $\bar Z_k=\frac1{16}
\sum_xZ^x_k$ and $\lVert\bar Z_k\rVert\le a$.

The loop $H_x=P^1_xP^2_x(P^3_x)^{-1}(P^4_x)^{-1}$ is the holonomy around
the square of side two at $x$ in the plane $\{\mu,\nu\}$, whose four fine
plaquettes have their vertices in the four corner blocks; as in the proof
of Lemma~\ref{lem:coarsewitness}, $\delta(H_x,I)\le4\kappa$. At $x=2y$ every
$P^k_x$ is $\ell_k$, so $\ell_P=\ell_1\ell_2\ell_3^{-1}\ell_4^{-1}=H_{2y}$
has $\delta(\ell_P,I)\le4\kappa$, and $Y=\log\ell_P$ has $\lVert Y\rVert\le
4.001\kappa$ by (b).

Let $g_1=\ell_1$, $g_2=\ell_1\ell_2$, $g_3=\ell_1\ell_2\ell_3^{-1}$, and for
$Z\in\g^4$
\begin{gather*}
\Psi(Z)=\ell_1e^{Z_1}\ell_2e^{Z_2}e^{-Z_3}\ell_3^{-1}e^{-Z_4}\ell_4^{-1},\\
\mathsf L(Z)=\operatorname{Ad}(g_1)Z_1+\operatorname{Ad}(g_2)(Z_2-Z_3)-
\operatorname{Ad}(g_3)Z_4 .
\end{gather*}
Moving the $\ell_k$ to the right,
\[
\Psi(Z)=e^{\operatorname{Ad}(g_1)Z_1}e^{\operatorname{Ad}(g_2)Z_2}e^{-
\operatorname{Ad}(g_2)Z_3}e^{-\operatorname{Ad}(g_3)Z_4}\ell_P,
\]
and $H_x=\Psi(Z^x)$, $c_P=\Psi(\bar Z)$.
The maps $\operatorname{Ad}(g_i)$ are isometries, so by (a), for $Z$ with
$\lVert Z_k\rVert\le a$,
\begin{gather*}
\delta\bigl(\Psi(Z),e^{\mathsf L(Z)}\ell_P\bigr)\le6a^2\le3457\kappa^2,\\
\delta\bigl(e^{\mathsf L(Z)}\ell_P,e^{\mathsf L(Z)+Y}\bigr)\le4a\cdot4.001
\kappa\le385\kappa^2 .
\end{gather*}
For every $x$ this gives $\delta(e^{\mathsf L(Z^x)+Y},I)\le4\kappa+3842
\kappa^2$; as $\lVert\mathsf L(Z^x)+Y\rVert\le4a+4.001\kappa<\sqrt2\pi$,
(c) and (b) give $\lVert\mathsf L(Z^x)+Y\rVert\le4\kappa+3843\kappa^2$,
since $(4\kappa+3842\kappa^2)^3\le\kappa^2$. The average over $x$ is
$\mathsf L(\bar Z)+Y$, so $\delta(e^{\mathsf L(\bar Z)+Y},I)\le\lVert
\mathsf L(\bar Z)+Y\rVert\le4\kappa+3843\kappa^2$, and
\[
\delta(c_P,I)\le(3457+385)\kappa^2+4\kappa+3843\kappa^2=4\kappa+7685
\kappa^2 .\qedhere
\]
\end{proof}

Proposition~\ref{prop:uniformflux} below shows that the constant $4$
cannot be lowered.

\begin{proposition}[coarse curvature and the chart]\label{prop:badchart}
Let $G=\SU(2)$ and let $c$ be a coarse field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $V^\sharp(R(c))=c$. A plaquette $p$ of $R(c)$ in the plane
$\{\mu,\nu\}$ has $R(c)_p=I$ unless both coordinates $\mu$ and $\nu$ of
its corner are odd; then its corner lies in a block $y$ and $R(c)_p=c_P$,
with $P$ the coarse plaquette at $y$ in that plane.
\item Let $W$ be a set of blocks that contains the four corner blocks of
a coarse plaquette $P$ with $\delta(c_P,I)>2.418\cdot10^{-12}$. Then every
field $U$ with $V^\sharp_k(U)=c_k$ for the four sides $k$ of $P$ has a
plaquette with a vertex in a block of $W^+$ and $\delta(U_p,I)>6.044\cdot
10^{-13}$. Consequently no background $U$ of the fibre over $W$ satisfies
the hypothesis $4\cdot10^5c_3(\kappa+s)\le\frac1{195}$ of
Theorem~\ref{thm:fibrechart}\textup{(iv)} with the constant $c_3=1.5\cdot
10^4\sqrt2$ of Proposition~\ref{prop:explicitconstants}, for any $s\ge0$,
and Theorems~\ref{thm:fibrechart}\textup{(iv)} and~\ref{thm:chartdecay}
apply at no point of that fibre.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Every path of the pair $k$ is the product of a link inside a block,
equal to $I$, and a private link of $k$, equal to $c_k$, so every path and
the path link equal $c_k$; in the formula $c_k=\ell_k\exp(\chi N)$ of the
proof of Lemma~\ref{lem:branchbound} every logarithm in $N$ vanishes, so
$V^\sharp_k(R(c))=c_k$. Let $p$ have corner $x$ and links $(x,\mu)$,
$(x+e_\mu,\nu)$, $(x+e_\nu,\mu)$, $(x,\nu)$. A link $(z,\mu)$ of $R(c)$ is
$I$ when $z_\mu$ is even, since it lies inside a block, and is $c_{y',\mu}$
when $z_\mu$ is odd, $y'$ the block of $z$. If $x_\mu$ is even, both
$\mu$-links of $p$ are $I$, and the two $\nu$-links start at $x$ and
$x+e_\mu$, which lie in one block and have the same coordinate $\nu$, so
they are equal and $R(c)_p=I$; likewise if $x_\nu$ is even. If both are
odd and $x\in B(y)$, the four links are $c_{y,\mu}$, $c_{y+e_\mu,\nu}$,
$c_{y+e_\nu,\mu}$, $c_{y,\nu}$, since $x+e_\mu\in B(y+e_\mu)$ and $x+e_\nu
\in B(y+e_\nu)$, and their product is $c_P$.

(ii) Put $\kappa=6.044\cdot10^{-13}\le10^{-8}$. If every plaquette with a
vertex in one of the blocks at distance at most one from the four corner
blocks had $\delta(U_p,I)\le\kappa$, Lemma~\ref{lem:coarsewitnesssharp}
would give $\delta(c_P,I)\le4\kappa+7700\kappa^2<2.4177\cdot10^{-12}$, as
$4\kappa=2.4176\cdot10^{-12}$ and $7700\kappa^2<3\cdot10^{-21}$. Those
blocks lie in $W^+$. A background with plaquettes up to $\kappa'>\kappa$ on
$W^+$ has $4\cdot10^5c_3\kappa'>4\cdot10^5c_3\kappa>\frac1{195}$, since
$195\cdot4\cdot10^5\cdot1.5\cdot10^4\sqrt2>1.6546\cdot10^{12}$ gives
$1/(195\cdot4\cdot10^5c_3)<6.044\cdot10^{-13}$.
\end{proof}

At $\rho=2.17\cdot10^{-16}$, $\eta=92\rho<2.0\cdot10^{-14}$. So the coarse
plaquettes that make a block bad for every labelling range over three
scales: up to $6.0\cdot10^{-13}$, thirty times $\eta$, part (i) gives a
background with plaquettes below the chart threshold of
Proposition~\ref{prop:explicitconstants} whenever the exterior near the
window agrees with $R(c)$; above $2.418\cdot10^{-12}$, part (ii) excludes
every background; in between, Proposition~\ref{prop:uniformflux} gives
backgrounds for some exteriors, and Proposition~\ref{prop:spread} gives
them for the exterior $R(c)$ of the coarse fields $c^\theta$ up to
$2.39\cdot10^{-12}$. Where a background exists, the constrained law of the
component decays across it at the rate
of the chart.

\begin{theorem}[a bad component on the chart]\label{thm:badcross}
Let $G=\SU(2)$, $\beta_W\ge2.3\cdot10^{17}$, let $W$ be a set of blocks
and $U$ a field with $\delta(U_p,I)\le\kappa$ for every plaquette with a
vertex in a block of $W^+$, and let $s>0$ with $s\le1/(6000c_3)$,
$\kappa+6s\le10^{-8}$ and $\kappa+s\le6.0\cdot10^{-13}$. Let $\mu_W$ be the
constrained law on the fibre $F$ of $U$ over $W$, $r=s/32$, $\Phi$ and
$\Omega_r$ as in Theorem~\ref{thm:chartdecay}, and
\[
p=\mu_W\bigl(F\setminus\Phi(\Omega_r)\bigr).
\]
For sets $X_1,X_2\subset A_W$ and bounded smooth functions $\tilde F$,
$\tilde G$ of the links of $X_1$ and of $X_2$ whose left-invariant
gradients have norm at most $1$ in each link,
\begin{multline*}
\bigl\lvert\Cov_{\mu_W}(\tilde F,\tilde G)\bigr\rvert\le\frac{4.8\cdot
10^4}{\beta_W}\bigl(\lvert X_1\rvert\lvert X_2\rvert\bigr)^{1/2}e^{-\alpha_G
d(X_1,X_2)}\\
+6p\,\lVert\tilde F\rVert_\infty\lVert\tilde G\rVert_\infty,
\end{multline*}
with $\alpha_G=2.5\cdot10^{-4}$ and $d$ the distance of
Theorem~\ref{thm:chartdecay}. The bound does not depend on $W$, on the
exterior or on the coarse field beyond $\kappa$ and $p$, and the labels of
the blocks of $W$ enter neither its hypotheses nor the bound.
\end{theorem}

\begin{proof}
The hypotheses are those of Theorem~\ref{thm:fibrechart}\textup{(iv)}: by
Proposition~\ref{prop:explicitconstants}, $\kappa+s\le6.0\cdot10^{-13}$
gives $4\cdot10^5c_3(\kappa+s)\le\frac1{195}$, and $\lambda=\beta_W/4\ge
5.6\cdot10^{16}\ge60c_6$. Let $A=\Phi(\Omega_r)$ and $\mu_A=\mu_W(\cdot\mid
A)$. By Theorem~\ref{thm:chartdecay}\textup{(iii)} and
Proposition~\ref{prop:explicitdecay}, $\lvert\Cov_{\mu_A}(\tilde F,\tilde
G)\rvert$ is at most the first term, as $c_9/\lambda=4.8\cdot10^4/\beta_W$.
If $p=0$ this is the claim, and if $p=1$ the claim follows from
$\lvert\Cov\rvert\le\lVert\tilde F\rVert_\infty\lVert\tilde G\rVert
_\infty$. Otherwise, with $\mu_{A^c}=\mu_W(\cdot\mid F\setminus A)$ and
$\mu_W=(1-p)\mu_A+p\mu_{A^c}$,
\[
\begin{split}
\Cov_{\mu_W}(\tilde F,\tilde G)={}&(1-p)\Cov_{\mu_A}(\tilde F,\tilde G)+
p\Cov_{\mu_{A^c}}(\tilde F,\tilde G)\\
&+p(1-p)\bigl(\mu_A\tilde F-\mu_{A^c}\tilde F\bigr)\bigl(\mu_A\tilde G-
\mu_{A^c}\tilde G\bigr),
\end{split}
\]
so the difference from $\Cov_{\mu_A}$ is at most $p\lVert\tilde F\rVert
_\infty\lVert\tilde G\rVert_\infty$ twice, from the first two terms, plus
$4p\lVert\tilde F\rVert_\infty\lVert\tilde G\rVert_\infty$. Nothing in
Theorems~\ref{thm:fibrechart} and~\ref{thm:chartdecay} refers to the labels
of the blocks of $W$.
\end{proof}

\begin{remark}\label{rem:badcompopen}
Theorem~\ref{thm:badcross} bounds the response inside a bad component by
the chart, with no cost growing with its length except through $p$, and
leaves three things.
First, the mass $p$. By Lemma~\ref{lem:condweights} it is bounded by the
excess action off the chart times the reference mass off the chart,
divided by the reference mass of the chart in the fibre; the first factor
is a Peierls bound, the reference masses carry the coarea weights, and
Proposition~\ref{prop:fold} shows that these weights are not controlled by
the action. In the other direction Theorem~\ref{thm:offchartmass} bounds
$p$ from below: at fixed $\beta_W$ it tends to one as the component grows,
and it exceeds $1-e^{-5.5\lvert W\rvert}$ for $\beta_W\le10^{24}$
(Corollary~\ref{cor:offchartmass}). In the mean over the coarse field $\E_c$ the mass off the chart
is a probability under $\mu_L$; for a fixed coarse field it is the open
step of Remark~\ref{rem:smallfibreopen}(c) and Remark~\ref{rem:fibrechartopen}(a).
Second, the coarse fields above $2.418\cdot10^{-12}$, where by
Proposition~\ref{prop:badchart}(ii) the chart applies at no point; there
the fibre law near the component is that of a large field, which
Proposition~\ref{prop:fold} shows to jump, and no estimate of this paper
bounds its response. A bound uniform in the coarse field needs that
regime. Third, the passage from $\mu_W$ to $\mu^c$ and to the labels. Under
$\mu^c$, given the links outside $A_W$, the averages of the pairs that
enter $W$ from outside are fixed as well, and they bind links of $A_W$;
and the labels adjoining a component are functions of links outside its
interior, so that their covariance across it is the cross-ratio of the
weight of the interior as a function of its two ends. For a good layer
Theorem~\ref{thm:factorisation} solves the path links of the entering
pairs by Lemma~\ref{lem:branchbound}, writes the weight through a kernel
on a domain that the ends do not move, and Lemma~\ref{lem:connected}
turns the cross-ratio into a covariance of the layer law. Both steps use
non-path links within $r$ of the reconstruction. For a bad component
Proposition~\ref{prop:badpassage} moves the links that bind the entering
averages to the exterior, so that the constrained law of the reduced fibre
is the conditional law under $\mu^c$, and Corollary~\ref{cor:badcrossratio}
bounds the cross-ratio for ends that enter the action only; ends that
enter the averages, on which the labels depend, are not treated
(Remark~\ref{rem:badmassopen}).

The other two routes do not reach the interior of a component. A
single-link Dobrushin or disagreement-percolation bound needs row sums
below one, while the coefficient of Lemma~\ref{lem:fixedset} is
$\frac{\pi^2}8\beta_W$ for each link that shares a plaquette with the given
one, and on
the fibre the Kantorovich response of the path-link law to its non-path
links is infinite by Proposition~\ref{prop:fold}\textup{(iv)}; blocks
large enough to contract must carry the constraints of the cut-off
average, which is the chart of Theorem~\ref{thm:badcross}. The tree form of
the mixed differences of $\log Z^c$ asked for in
Remark~\ref{rem:labelcovopen} concerns the labels of distinct components,
which are separated by good layers; a component bad for every labelling
lies inside one component together with the blocks it adjoins, so neither
that bound nor a cluster expansion built on it reaches the response across
it. In the law of Theorem~\ref{thm:fixedobstruction}(i) the second
difference over the labels of $a$ and $b$, all other labels fixed, is $J$,
and a bound on it decaying with $\dist(a,b)$ is exactly the response
across the component.
\end{remark}

The bound of Theorem~\ref{thm:badcross} contains the mass $p$ of the
constrained law off the product chart $\Phi(\Omega_r)$, and that chart asks
every one of the $45\lvert W\rvert$ coordinates $\eta_e$, $e\in L'$, to lie
in a ball of radius $r$. On the chart the law has a density whose Hessian
is bounded above, so each coordinate leaves its ball with a conditional
probability bounded below, and $p$ grows with $\lvert W\rvert$. The next
lemma is the elementary estimate behind this.

\begin{lemma}[leaving a ball]\label{lem:ballexit}
Let $E$ be a Euclidean space, $r>0$, $B_t=\{x\in E:\lvert x\rvert\le t\}$,
and let $f$ be a real function of class $C^2$ on a neighbourhood of
$B_{2r}$ with $\lVert\Hess f(x)\rVert\le\Lambda$ for $x\in B_{2r}$. Then
\[
\int_{B_{2r}\setminus B_r}e^{-f}\,dx\ge\frac13e^{-5.5\Lambda r^2}
\int_{B_{2r}}e^{-f}\,dx .
\]
\end{lemma}

\begin{proof}
Choose a unit vector $u$ with $\nabla f(0)\cdot u\le0$. For $x\in B_{2r}$,
$\nabla f(x)\cdot u\le\nabla f(0)\cdot u+\Lambda\lvert x\rvert\le\Lambda
\lvert x\rvert$, and for $x,x+v\in B_{2r}$, the segment between them lying
in the convex set $B_{2r}$, $f(x+v)\le f(x)+\nabla f(x)\cdot v+\frac12
\Lambda\lvert v\rvert^2$. Put $O=B_{2r}\setminus B_r$, $S_+=\{x\in B_r:x
\cdot u\ge0\}$ and $S_-=B_r\setminus S_+$.

For $x\in S_+$, $\lvert x+ru\rvert^2=\lvert x\rvert^2+2r\,x\cdot u+r^2$
lies in $[r^2,4r^2]$ and exceeds $r^2$ unless $x=0$, so the translation
$x\mapsto x+ru$ maps $S_+$ into $O$ up to a null set, and
$f(x+ru)\le f(x)+r\Lambda\lvert x\rvert+\frac12\Lambda r^2\le f(x)+
1.5\Lambda r^2$. Hence $\int_Oe^{-f}\ge e^{-1.5\Lambda r^2}\int_{S_+}
e^{-f}$. The reflection $R(x)=x-2(x\cdot u)u$ maps $S_-$ into $S_+$ and
preserves Lebesgue measure; for $x\in S_-$, $R(x)=x+tu$ with $t=2\lvert x
\cdot u\rvert\le2r$, so $f(R(x))\le f(x)+t\Lambda r+\frac12\Lambda t^2\le
f(x)+4\Lambda r^2$, and $\int_{S_+}e^{-f}\ge e^{-4\Lambda r^2}\int_{S_-}
e^{-f}$. Therefore
\[
\int_{B_r}e^{-f}\le\bigl(1+e^{4\Lambda r^2}\bigr)e^{1.5\Lambda r^2}
\int_Oe^{-f},
\]
and $\int_Oe^{-f}\big/\int_{B_{2r}}e^{-f}\ge(1+e^{1.5\Lambda r^2}+e^{5.5
\Lambda r^2})^{-1}\ge\frac13e^{-5.5\Lambda r^2}$.
\end{proof}

\begin{theorem}[the mass off the chart]\label{thm:offchartmass}
Under the hypotheses of Theorem~\ref{thm:badcross},
\begin{align*}
p&\ge1-\Bigl(1-\frac13e^{-2843.5\beta_Wr^2}\Bigr)^{45\lvert W\rvert}\\
&\ge1-\exp\bigl(-15\lvert W\rvert e^{-10^{-24}\beta_W}\bigr).
\end{align*}
\end{theorem}

\begin{proof}
Write $\mathrm{Box}_t$ for the product over $e\in L'$ of the balls
$\{\lVert\xi_e\rVert\le t\}$ in $\g$, so that $\Omega_t=S(\mathrm{Box}_t)$
in the notation of the proof of Theorem~\ref{thm:chartdecay}. Since $S(
\mathrm{Box}_{2r})\subset K_{30.2r}$ and $30.2r<s$, the paragraph on the
density in that proof, which uses Theorem~\ref{thm:fibrechart}\textup{(iii)}
on $K_s$ only, shows that the constrained law $\mu_W$ conditioned on $\Phi(
\Omega_{2r})$ has, in the coordinates $\xi\in\g^{L'}$, the density
proportional to $e^{-\bar H}$ on $\mathrm{Box}_{2r}$, with $\bar H$ smooth on
the preimage under $S$ of the interior of $K_s$, a neighbourhood of
$\mathrm{Box}_{2r}$. By
Proposition~\ref{prop:explicitdecay} and
Lemma~\ref{lem:weightednorms}\textup{(i)}, $\lVert\Hess\bar H\rVert\le
\lVert\Hess\bar H\rVert_{(\vartheta)}\le2068\lambda$ on $\mathrm{Box}_{2r}$,
with $\lambda=\beta_W/4$.

Let $a=\mu_W(\Phi(\Omega_{2r}))$. If $a=0$, then $p=1$. Otherwise let $\nu$
be the conditioned law in the coordinates $\xi$, enumerate $L'=\{e_1,\dots,
e_N\}$ with $N=45\lvert W\rvert$, and let $A_i=\{\lVert\xi_{e_i}\rVert\le
r\}$. Under $\nu$, given the coordinates other than $\xi_{e_i}$, the
coordinate $\xi_{e_i}$ has the density proportional to $e^{-f}$ on the
ball of radius $2r$ in $\g$, where $f$ is $\bar H$ with the other
coordinates fixed and $\lVert\Hess f\rVert\le2068\lambda$. By
Lemma~\ref{lem:ballexit} with $\Lambda=2068\lambda$, the conditional
probability of $A_i$ is at most $1-q_0$, with
\[
q_0=\tfrac13e^{-5.5\cdot2068\lambda r^2}=\tfrac13e^{-2843.5\beta_Wr^2}.
\]
The events $A_{i+1},\dots,A_N$ are functions of the other coordinates, so
$\nu(A_i\cap\dots\cap A_N)\le(1-q_0)\,\nu(A_{i+1}\cap\dots\cap A_N)$, and by
induction $\nu(\mathrm{Box}_r)\le(1-q_0)^N$. As $\Phi$ is injective,
$\mu_W(\Phi(\Omega_r))=a\,\nu(\mathrm{Box}_r)\le(1-q_0)^N$, which is the
first bound. For the second, $1-q\le e^{-q}$, and $\kappa+s\le6.0\cdot
10^{-13}$ gives $r\le1.875\cdot10^{-14}$, so $2843.5r^2<10^{-24}$.
\end{proof}

\begin{corollary}\label{cor:offchartmass}
Under the hypotheses of Theorem~\ref{thm:badcross}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item if $\beta_W\le10^{24}$, then $p\ge1-e^{-5.5\lvert W\rvert}$; at
$\beta_W=2.3\cdot10^{17}$, $p\ge1-e^{-14.99\lvert W\rvert}$;
\item the bound of Theorem~\ref{thm:badcross} is smaller than the trivial
bound $\lVert\tilde F\rVert_\infty\lVert\tilde G\rVert_\infty$ only if
$\beta_W>10^{24}(4.40+\ln\lvert W\rvert)$;
\item for fixed $\beta_W$, $p\to1$ as $\lvert W\rvert\to\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) For $\beta_W\le10^{24}$, $q_0\ge\frac13e^{-1}>0.1226$ and $45q_0>5.5$;
at $\beta_W=2.3\cdot10^{17}$, $q_0\ge\frac13(1-2.3\cdot10^{-7})$ and
$45q_0>14.99$. Use $(1-q_0)^N\le e^{-Nq_0}$. (ii) The bound contains $6p
\lVert\tilde F\rVert_\infty\lVert\tilde G\rVert_\infty$, so it is smaller
than the trivial bound only if $p<\frac16$. Then $e^{-45\lvert W\rvert
q_0}\ge1-p>\frac56$, so $15\lvert W\rvert e^{-2843.5\beta_Wr^2}<\ln\frac65<
0.1824$; as $2843.5r^2<10^{-24}$, this gives $10^{-24}\beta_W>\ln(15
\lvert W\rvert/0.1824)>4.40+\ln\lvert W\rvert$. (iii) follows from the
second bound of Theorem~\ref{thm:offchartmass}.
\end{proof}

Fig.~\ref{fig:offchartmass} draws the bound of Theorem~\ref{thm:offchartmass} and the couplings at which Theorem~\ref{thm:badcross} improves on the trivial bound.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_offchartmass.png}
\caption{The mass off the chart in a bad component $W$
(Theorem~\ref{thm:offchartmass}). (a)~The lower bound
$1-\exp(-15\lvert W\rvert e^{-10^{-24}\beta_W})$ on $p$ over
$\beta_W/10^{24}$ and $\log_{10}\lvert W\rvert$. (b)~The curve
$\beta_W=10^{24}(4.40+\ln\lvert W\rvert)$, above which the bound of
Theorem~\ref{thm:badcross} improves on the trivial one, and the region in
which the lower bound on $p$ exceeds $\frac12$.}
\label{fig:offchartmass}
\end{figure*}

So the absence of a cost in the length in Theorem~\ref{thm:badcross} is
carried entirely by $p$: a product chart in all the coordinates of the
component, which the Helffer--Sj\"ostrand argument of
Theorem~\ref{thm:chartdecay} uses, holds the whole component near the
background, and a component of $n$ blocks leaves it unless $\beta_Wr^2$
exceeds a multiple of $\ln n$. With the constants of
Proposition~\ref{prop:explicitconstants} the radius $r$ is at most
$1.875\cdot10^{-14}$, so the threshold $2.3\cdot10^{17}$ of the theorem is
seven orders of magnitude below the coupling at which $p$ can be small for
a single block. In the other direction Corollary~\ref{cor:calmfibres} gives
$p\le\varepsilon_W(K,\lambda)$ on every fibre through a field whose
plaquettes near $W$ are at most $K/(4\sqrt{n_P})$, with $s\ge1.24\cdot10^5K$,
which needs $\lambda K^2$ larger than a multiple of $\lvert W\rvert\ln(n_P/
K)$; the necessary condition grows like $\ln\lvert W\rvert$ and the
sufficient one like $\lvert W\rvert$.

The fibres to which the theorem applies include arbitrarily long bad
components, and their coarse plaquettes come arbitrarily close to four
times the bound $6.0\cdot10^{-13}$ on $\kappa+s$, which by
Lemma~\ref{lem:coarsewitnesssharp} no such fibre exceeds by more than
$7700\kappa^2$. Let $T_0=\operatorname{diag}(i,-i)\in\g$, so that
$\delta(e^{\theta T_0},I)=2\sqrt2\lvert\sin(\theta/2)\rvert$ for real
$\theta$.

\begin{proposition}[a uniform field strength]\label{prop:uniformflux}
Let $G=\SU(2)$, let the side $2L$ of the periodic lattice have $L\ge4$
even, let $\mu\ne\nu$ be two directions and $0<f\le7\cdot10^{-9}$. Let
$g(t)=f\min\{t,2L-t\}$ for $t\in\{0,\dots,2L-1\}=\Z/2L\Z$, so that $g(t+1)-
g(t)=f$ for $0\le t\le L-1$ and $g(t+1)-g(t)=-f$ for $L\le t\le2L-1$, let $U^f$ have the links $U^f_{x,\mu}=e^{-g(x_\nu)T_0}$ and
all other links $I$, and let $\tilde U$ be its image in the tree gauge
under the gauge transformation that equals $I$ at the corner of every
block. Put $\kappa_f=2\sqrt2\sin(f/2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every plaquette has $\delta(\tilde U_p,I)\le\kappa_f$.
\item The coarse field $c=V^\sharp(\tilde U)$ takes values in $\{e^{\theta
T_0}\}$, and for every block $y$ with $0\le y_\nu\le L/2-2$ the coarse
plaquette $P$ at $y$ in the plane $\{\mu,\nu\}$ has $c_P=e^{4fT_0}$, so
that
\[
\delta(c_P,I)=2\sqrt2\sin2f=4\cos\tfrac f2\cos f\;\kappa_f\ge4(1-f^2)
\kappa_f .
\]
\item For every set $W$ of blocks the fibre of $\tilde U$ over $W$ satisfies
the hypotheses of Theorem~\ref{thm:badcross} with $U=\tilde U$ and $\kappa=
\kappa_f$, for every $\beta_W\ge2.3\cdot10^{17}$ and every $s>0$ with $s\le1/(6000c_3)$, $\kappa_f+6s\le
10^{-8}$ and $\kappa_f+s\le6.0\cdot10^{-13}$.
\end{enumerate}
In particular, for every $t\in(0,2.39\cdot10^{-12}]$ there are a coarse
field with a coarse plaquette $P$ of $\delta(c_P,I)=t$ and, for every $W$,
an exterior whose fibre over $W$ satisfies the hypotheses of
Theorem~\ref{thm:badcross} with $s=2.4\cdot10^{-15}$; and the constant $4$
of Lemma~\ref{lem:coarsewitnesssharp} cannot be lowered.
\end{proposition}

\begin{proof}
(i) Every link of $U^f$ lies in the torus $\{e^{\theta T_0}\}$, and we give
it the real angle $\theta_{x,\mu}=-g(x_\nu)$, or $0$. The real sum of a
plaquette at $x$, $\theta_1+\theta_2-\theta_3-\theta_4$ in the notation of
Sec.~\ref{ssec:smallfibres}, is $g(x_\nu+1)-g(x_\nu)=\pm f$ in the plane
$\{\mu,\nu\}$, and $0$ in every other plane, since a plaquette in the plane
$\{\mu,\rho\}$, $\rho\ne\nu$, has its two $\mu$-links at the same
coordinate $\nu$. The gauge transformation is $e^{\lambda_xT_0}$ with
$\lambda_x$ real, $0$ at the corners, and fixed along the tree of each
block by the condition that the real angles $\tilde\theta_{x,\rho}=
\theta_{x,\rho}+\lambda_x-\lambda_{x+e_\rho}$ of the tree links vanish. The
real sums of the plaquettes do not change, so every plaquette of $\tilde U$
is $e^{\pm fT_0}$ or $I$.

(ii) Let $k$ be a pair, $v=P_{2y}$ its path link and $v_x=v^{-1}P_x$. By
(i) and Lemma~\ref{lem:smallframes}(i), which applies as $\kappa_f\le\sqrt2
f\le10^{-8}$, $\delta(v_x,I)\le24\kappa_f<\frac12$, so the cut-off equals one, and $v_x=e^{\varphi_xT_0}$ with
$\varphi_x=\tilde\theta(P_x)-\tilde\theta(v)$, where $\tilde\theta$ of a
path is the sum of the real angles along it. The principal logarithm of
$v_x$ is $\varphi'_xT_0$ with $\varphi'_x\equiv\varphi_x$ modulo $2\pi$.
As functions of $f\in[0,7\cdot10^{-9}]$, $\varphi_x$ is linear, since
$g$ and the gauge transformation are, and $\varphi'_x$ is continuous, since
$v_x$ stays within $24\kappa_f<1$ of $I$, where the principal logarithm is
continuous; their difference lies in $2\pi\Z$ and vanishes at $f=0$, so
$\varphi'_x=\varphi_x$. Hence
\[
c_k=v\exp\Bigl(\frac1{16}\sum_x\varphi_xT_0\Bigr)=\exp\Bigl(\frac1{16}
\sum_x\tilde\theta(P_x)\,T_0\Bigr).
\]
With the sides $k=1,\dots,4$ of $P$ as in the proof of
Proposition~\ref{prop:badchart}(i) and the sites $x\in B(y)$, $x+2e_\mu$,
$x+2e_\nu$ of the same offset,
\[
c_P=\exp\Bigl(\frac1{16}\sum_{x\in B(y)}\tilde\theta(\partial S_x)\,T_0
\Bigr),
\]
where $\partial S_x$ is the boundary of the square of side two at $x$ in
the plane $\{\mu,\nu\}$. Its real angle is the sum of the real sums of its
four plaquettes, whose coordinates $\nu$ lie in $\{2y_\nu,2y_\nu+1,2y_\nu+
2\}\subset\{0,\dots,L-1\}$, so each is $f$ and $c_P=e^{4fT_0}$. Finally
$\sin2f=4\sin\frac f2\cos\frac f2\cos f$, and $\cos\frac f2\cos f\ge(1-
\frac{f^2}8)(1-\frac{f^2}2)\ge1-f^2$.

(iii) $\tilde U$ lies in its own fibre and has every plaquette at most
$\kappa_f$; the other hypotheses are the conditions on $\beta_W$ and $s$.

For the last statement let $f=\frac12\arcsin(t/(2\sqrt2))$, so that $2\sqrt2
\sin2f=t$ and $f<4.3\cdot10^{-13}$. Then $\kappa_f\le t/(4(1-f^2))<5.976
\cdot10^{-13}$, so $s=2.4\cdot10^{-15}$ satisfies the conditions of (iii),
as $1/(6000c_3)>7.8\cdot10^{-9}$. By (ii) the ratio $\delta(c_P,I)/\kappa_f$
tends to $4$ as $f\to0$, while $\kappa_f\le10^{-8}$ and every plaquette of $\tilde U$ is at most
$\kappa_f$.
\end{proof}

The blocks with $0\le y_\nu\le L/2-1$ are corners of the coarse plaquettes
of (ii), which exceed $\eta$ once $2\sqrt2\sin2f>\eta$, so they lie in one
component bad for every labelling, of $L^4/2$ blocks. On these fibres
Theorem~\ref{thm:badcross} applies for every $\lvert W\rvert$, and
Corollary~\ref{cor:offchartmass} shows that its bound loses its content as
$\lvert W\rvert$ grows.

Under $\mu^c$ the links of a window are not distributed by $\mu_W$: the
averages of the pairs that enter $W$ from outside are fixed too, and they
contain links of $A_W$. These links can be moved to the exterior. Let
$I_W$ be the set of active links $(x,\mu)$ inside a block $B(y)$, $y\in W$,
with $y-e_\mu\notin W$, let $A^-_W=A_W\setminus I_W$, $L'^-=A^-_W\setminus
\{d_k\}$, and for a field $U$ let $F^-$ be the set of fields that agree with
$U$ off $A^-_W$ and have the same averages $V^\sharp_{y,\mu}$ as $U$ for
$y\in W$. The measure $\nu^-_c$ on $F^-$ and the constrained law $\mu^-_W=
e^{-\lambda Q^-}\nu^-_c/\nu^-_c(e^{-\lambda Q^-})$, with $Q^-$ the sum of
$\delta(U_p,I)^2$ over the plaquettes that contain a link of $A^-_W$, are
defined as $\nu_c$ and $\mu_F$ before~\eqref{eq:fibrevolume}, with the
links of $I_W$ among the fixed links.

\begin{proposition}[the window under $\mu^c$]\label{prop:badpassage}
Let $G=\SU(2)$ and let $W$ be a set of blocks.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every average $V^\sharp_{y',\mu}$ with $y'\notin W$ is a function of
the links off $A^-_W$. For $\E_c$-almost every $c$, the constrained law
$\mu^-_W$ on the fibre through a field is a version of the conditional law
under $\mu^c$ of the links of $A^-_W$ given the links off $A^-_W$.
\item Theorems~\ref{thm:fibrechart}, \ref{thm:chartdecay},
\ref{thm:offchart}\textup{(i)}, \ref{thm:badcross} and~\ref{thm:offchartmass}
and Propositions~\ref{prop:explicitconstants} and~\ref{prop:explicitdecay}
hold for $F^-$, $A^-_W$ and $L'^-$ in place of $F$, $A_W$ and $L'$, with the
same constants, and with $45\lvert W\rvert$ replaced by $\lvert L'^-\rvert
\ge28\lvert W\rvert$ in Theorem~\ref{thm:offchartmass}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) An inside link $(x,\mu)$ of a block $B(y)$ enters only the averages of
$(y,\mu)$, as the first link of the path from $x$, and of $(y-e_\mu,\mu)$,
as the second link of the path from $x-e_\mu$; a private link enters only
the average of its pair. So $V^\sharp_{y',\mu}$, $y'\notin W$, depends on
the links of $B(y')$ and the private links of $(y',\mu)$, which are not in
$A_W$, and on inside links of $B(y'+e_\mu)$, which lie in $I_W$ when
$y'+e_\mu\in W$. In the tree gauge the active links have density
proportional to $e^{-\beta_WS}$ with respect to product Haar measure $h$
(proof of Theorem~\ref{thm:offchart}(ii)). Write the active links as $(E,z)$
with $z$ the links of $A^-_W$, and $C=(C_{\rm out},C_W)$ for the averages
of the pairs based off and in $W$, so that $C_{\rm out}$ is a function of
$E$. The construction of~\eqref{eq:fibrevolume}, with the links of $I_W$
fixed, gives $h(dz)=\int\nu^-_{E,c_W}(dz)\,dh(c_W)$, so
\[
e^{-\beta_WS}h(dE)\,h(dz)=e^{-\beta_WS}h(dE)\int\nu^-_{E,c_W}(dz)\,
dh(c_W),
\]
and the conditional law of $z$ given $(E,C_W)$ is proportional to
$e^{-\beta_WS}\nu^-_{E,C_W}$, which is $\mu^-_W$, the plaquettes without a
link of $A^-_W$ giving a factor that does not depend on $z$. Since $C_{\rm
out}$ is a function of $E$, conditioning on $(E,C)$ is conditioning on
$(E,C_W)$, and by the tower property this is the conditional law under
$\mu^c$ given $E$, for almost every $c$.

(ii) Let $J:\g^{A^-_W}\to\g^{A_W}$ be extension by zero. The fibre $F^-$
is $F$ with the links of $I_W$ fixed, so $\xi$ is tangent to $F^-$ exactly
when $J\xi$ is tangent to $F$, and on $F^-$ the difference $Q-Q^-$ depends
only on links off $A^-_W$ and is constant. The window enters the proofs of
the listed results only through the following objects, and each has a
counterpart on $F^-$ with the same bound.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The derivative $DC_k=\tilde B_k+R_k$ of
Lemma~\ref{lem:smallframes}(iv), with $\lVert R_k\rVert\le260\kappa$; on
$F^-$ it is $DC_kJ=\tilde B_kJ+R_kJ$, and $\lVert R_kJ\rVert\le\lVert R_k
\rVert$, $\lVert\tilde B_kJ\rVert\le\lVert\tilde B_k\rVert$.
\item The Gram matrix $\mathcal G=DC\,DC^*$. Its diagonal blocks are at
least $\frac18-227\kappa$ because the squared coefficients of $V_{y,\mu}$
on the eight private links of $(y,\mu)$ add up to $\frac18$; these links
lie in $A^-_W$, so $\tilde B_kJJ^*\tilde B_k^*\ge\frac18$ and the
perturbation $2\lVert\tilde B_kJ\rVert\,260\kappa+(260\kappa)^2\le227\kappa$
is the same. The upper bounds $\frac3{16}+227\kappa$ on the diagonal blocks
and $\frac1{32}+227\kappa$ on the two off-diagonal blocks of a row bound
sums of the norms of the contributions of single links, which only lose
terms. So $\mathcal G^-=DC\,JJ^*DC^*$ has the block bounds from which the
proofs of Theorem~\ref{thm:fibrechart} and
Proposition~\ref{prop:explicitdecay} derive $\mathcal G\ge\frac1{16}-700
\kappa$, $\lVert\mathcal G^{-1}\rVert\le17$ and the weighted norms of
$\mathcal G^{-1}$.
\item The derivative bounds with the constants $c_3$ and $c_6$ for $c_k$,
$Q$ and $j$, and $A=Dc(X)$: on vectors supported on $A^-_W$ they hold as
before, and $AJ$, $DC\,J$ have the same block sparsity.
\item The section: $(S^-\xi)_e=\xi_e$ for $e\in L'^-$ and $(S^-\xi)_{d_k}=
-B_{k,d_k}^{-1}\sum_{e\in A^-_W\setminus\{d_k\}}B_{k,e}\xi_e$, that is
$JS^-=SJ$. The path link $d_k$ lies in $A^-_W$ and enters only $V_k$, and
the bound $15.1$ is a sum of norms over $e$ that only loses terms.
\end{enumerate}
The function $\bar H$ and the matrices $P$, $\bar P$ on $F^-$ are defined
by the same formulas from $AJ$, $DC\,J$ and $S^-$, and their bounds are
derived in those proofs from (a)--(d) by the same computations. The
distance $d$ on $L'^-$ is the restriction of that on $L'$. The proof of
Theorem~\ref{thm:offchart}(i) applies to fields that agree off $A^-_W$,
since these agree off $A_W$. Since $DC\,J$ is onto by (b), $F^-$ has
codimension $4\lvert W\rvert\dim G$ and $\dim T_U=\lvert L'^-\rvert\dim G$.
The $28\lvert W\rvert$ private links other than the path links lie in
$L'^-$.
\end{proof}

The weight of the interior as a function of two ends follows, for ends
that enter only the action.

\begin{corollary}\label{cor:badcrossratio}
Let $G=\SU(2)$ and let $E_a$, $E_b$ be disjoint sets of links off $A^-_W$,
none of which enters an average $V^\sharp_{y,\mu}$ with $y\in W$, such that
no plaquette contains a link of $E_a$ and a link of $E_b$. Fix the other
links off $A^-_W$, let $a_0,a_1\in G^{E_a}$, $b_0,b_1\in G^{E_b}$, $X_e,
Y_e\in\g$ with $a_{1,e}=a_{0,e}e^{X_e}$, $b_{1,e}=b_{0,e}e^{Y_e}$, and
$x_a=\max_e\lVert X_e\rVert$, $x_b=\max_e\lVert Y_e\rVert$. Let $Z_{ij}=
\nu^-_c(e^{-\lambda Q^-})$ on the fibre with the links $a_i$ on $E_a$ and
$b_j$ on $E_b$, and let $N_a$, $N_b$ be the links of $A^-_W$ that share a
plaquette with a link of $E_a$, of $E_b$. Suppose that at the links
$a_0e^{\sigma X}$, $b_0e^{\tau Y}$, for all $\sigma,\tau\in[0,1]$, the
fibre satisfies the hypotheses of Theorem~\ref{thm:badcross} with fixed
$\kappa$ and $s$, and let $\bar p$ bound its mass off the chart. Then
\begin{multline*}
\Bigl\lvert\log\frac{Z_{11}Z_{00}}{Z_{10}Z_{01}}\Bigr\rvert\le3.9\cdot10^6
\beta_Wx_ax_b\bigl(\lvert N_a\rvert\lvert N_b\rvert\bigr)^{1/2}e^{-\alpha_G
d(N_a,N_b)}\\
+432\,\beta_W^2\,\bar p\,\lvert E_a\rvert\lvert E_b\rvert x_ax_b .
\end{multline*}
\end{corollary}

\begin{proof}
Neither the fibre $F^-$ nor $\nu^-_c$ depends on the links of $E_a\cup
E_b$, since these enter no constraint, so $Z(\sigma,\tau)=\nu^-_c(e^{-
\lambda Q^-})$ at the links $a_0e^{\sigma X}$, $b_0e^{\tau Y}$ is an integral
over a fixed space, and differentiating under the integral,
$\partial_\sigma\partial_\tau\log Z=\Cov(\phi_a,\phi_b)$ under $\mu^-_W$,
with $\phi_a=\partial_\sigma\lambda Q^-$ and $\phi_b=\partial_\tau\lambda
Q^-$, because no plaquette contains links of both sets, so that
$\partial_\sigma\partial_\tau Q^-=0$. The function $\phi_a$ depends on the
links of $N_a$. For a plaquette $p$, $\delta(U_p,I)^2=4-2\ReTr U_p$; moving
a link $e$ of $p$ along $X_e$ inserts $X_e$ between unitary factors, and
$\ReTr(VX)=\ReTr((V-I)X)$ for skew-Hermitian $X$, so the derivative is at
most $2\delta(U_p,I)\lVert X_e\rVert$, and the mixed derivative along $X_e$
and along a unit vector at another link of $p$ is at most $2\lVert X_e
\rVert$. A link lies in six plaquettes, and a plaquette with a link of
$A^-_W$ has at most three links of $E_a$; so the left-invariant gradient of
$\phi_a$ has norm at most $6\cdot3\cdot2\lambda x_a=36\lambda x_a$ in each
link. As $\delta(U_p,I)\le2\sqrt2$, summing over the links $e\in E_a$ and
the six plaquettes through each gives $\lVert\phi_a\rVert_\infty\le6\lvert
E_a\rvert\cdot2\cdot2\sqrt2\,\lambda x_a=24\sqrt2\lambda\lvert E_a\rvert
x_a$, and likewise for $\phi_b$. By
Proposition~\ref{prop:badpassage}(ii), Theorem~\ref{thm:badcross} applied
to $\phi_a/(36\lambda x_a)$ and $\phi_b/(36\lambda x_b)$ gives
\[
\begin{split}
\lvert\Cov(\phi_a,\phi_b)\rvert\le{}&\frac{4.8\cdot10^4}{\beta_W}(36
\lambda)^2x_ax_b\\
&\times\bigl(\lvert N_a\rvert\lvert N_b\rvert\bigr)^{1/2}e^{-\alpha_G
d(N_a,N_b)}\\
&+6\bar p\,(24\sqrt2\lambda)^2\lvert E_a\rvert\lvert E_b\rvert x_ax_b,
\end{split}
\]
and with $\lambda=\beta_W/4$ the two coefficients are $81\cdot4.8\cdot10^4
\beta_W=3.888\cdot10^6\beta_W$ and $6\cdot1152\beta_W^2/16=432\beta_W^2$. Integrate over $(\sigma,\tau)\in[0,1]^2$.
\end{proof}

The first term decays at the rate $\alpha_G$ in the distance between the
ends, with no cost in the length of $W$; the second needs $\bar p$ small
against $\beta_W^{-2}$, which by Theorem~\ref{thm:offchartmass} requires
$\beta_Wr^2$ larger than a multiple of $\ln\beta_W+\ln\lvert W\rvert$.

\begin{remark}\label{rem:badmassopen}
What remains of the bad regions in item (ii) of Sec.~\ref{ssec:remains}:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{The mass off the chart.} Theorem~\ref{thm:offchartmass} shows
that no bound on $p$ uniform in the length of the component exists, for
any coarse field and exterior to which Theorem~\ref{thm:badcross} applies,
and that $p$ is close to one for $\beta_W\le10^{24}$. A bound on the
response across a component uniform in its length therefore cannot pass
through a single product chart of the whole component; it needs charts
local in the component, around which the links far from the observables
may leave the chart, that is a decomposition of the fibre into small-field
and large-field regions with a convex chart on each small-field region.
Theorem~\ref{thm:localcharts} shows that charts fixed by the exterior of
their window put the window on the chart with conditional probability at
most $0.033^{\lvert W\rvert}$ for $\beta_W\le10^{24}$, so that in such a
decomposition the large-field region carries most of the mass. For fixed
$\lvert W\rvert$, a bound on $p$
for a fixed coarse field is Corollary~\ref{cor:calmfibres}, whose
condition grows linearly in $\lvert W\rvert$, against the logarithmic
necessary condition of Corollary~\ref{cor:offchartmass}(ii).
\item \emph{Larger coarse fields.} Above $2.418\cdot10^{-12}$ no field of
the fibre carries a chart (Proposition~\ref{prop:badchart}(ii)). Between
$6.0\cdot10^{-13}$ and $2.418\cdot10^{-12}$ the fibres of
Proposition~\ref{prop:uniformflux} carry backgrounds. For the exterior
$R(c)$, whose plaquettes carry each coarse plaquette in one fine plaquette,
a background would have to spread the coarse curvature over the plaquettes
of the window, almost aligned and almost of equal size as in the proof of
Lemma~\ref{lem:coarsewitnesssharp}, while matching $R(c)$ off $A_W$.
The exact condition is that the fibre over $W$ of a field agreeing with
$R(c)$ off $A_W$ contain a field $U$ with $\delta(U_p,I)\le\kappa$ for every
plaquette with a vertex in a block of $W^+$, for some $\kappa<6.0\cdot
10^{-13}$; under it Theorems~\ref{thm:badcross} and~\ref{thm:offchartmass}
apply with every $s\le6.0\cdot10^{-13}-\kappa$. It holds for the coarse
fields $c^\theta$ of Proposition~\ref{prop:spread} up to $2.39\cdot
10^{-12}$; for opposite fluxes at adjacent coarse plaquettes no field with
values in a torus satisfies it above $1.8\cdot10^{-12}$; for a general
coarse field it is not decided.
\item \emph{Ends in the averages.} Corollary~\ref{cor:badcrossratio} needs
ends that enter no average of a pair of $W$. The links of $I_W$, and the
inside links of a block $y+e_\mu\notin W$ in the direction $\mu$ for
$y\in W$, enter those averages, and the labels of the blocks adjoining the
component depend on such links; moving them moves the fibre, and
Proposition~\ref{prop:insidefold} shows that off the chart the law then
jumps. On the chart the dependence is smooth. The exact missing
statement is the bound of Corollary~\ref{cor:badcrossratio} for ends $E_a$,
$E_b$ that contain such links, that is a bound on the mixed derivative of
$\log\nu^-_c(e^{-\lambda Q^-})$ in two links that move the constraints,
decaying in their distance. Lemma~\ref{lem:endpairs} places an end in one
pair factor of $\nu^-_c$, Proposition~\ref{prop:endfold} shows that this
factor jumps under small moves of the end at every value of the coarse
link, and Remark~\ref{rem:badendsopen} states the bound in the mean that is
missing.
\end{enumerate}
\end{remark}

The three points of Remark~\ref{rem:badmassopen} are taken in turn. The
first concerns charts local in the component. Such a chart is attached to a
window $W$, a set of blocks inside the component, and is fixed by the field
outside the window; the next theorem bounds the conditional probability that
the window lies on it, uniformly in the window, the exterior and the coarse
field.

\begin{theorem}[local charts]\label{thm:localcharts}
Let $G=\SU(2)$, $\beta_W\ge2.3\cdot10^{17}$, let $c$ be a coarse field and
$W$ a set of blocks, and write $E$ for the links off $A^-_W$. Suppose that
for each $E$ a field $U(E)$ is given in the reduced fibre $F^-(E)$ over $W$
through $E$, with averages $c_k$ for the pairs based in $W$, such that $F^-(E)$
satisfies the hypotheses of Theorem~\ref{thm:badcross} at $U(E)$ with
constants $\kappa(E)$, $s(E)$, as in Proposition~\ref{prop:badpassage}%
\textup{(ii)}, and let $\mathcal A$ be the event that the links of $A^-_W$
lie in the chart $\Phi_E(\Omega_{r(E)})$ of $F^-(E)$ at $U(E)$, $r(E)=s(E)/
32$, assumed measurable. Then for $\E_c$-almost every $c$
\[
\mu^c(\mathcal A)\le\exp\Bigl(-\frac{28}3\lvert W\rvert e^{-10^{-24}
\beta_W}\Bigr).
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\beta_W\le10^{24}$, then $\mu^c(\mathcal A)\le e^{-3.433\lvert W
\rvert}<0.033^{\lvert W\rvert}$; at $\beta_W=2.3\cdot10^{17}$, $\mu^c(
\mathcal A)\le e^{-9.333\lvert W\rvert}$.
\item If $\beta_W\le10^{24}$ and $\mathcal A_1,\dots,\mathcal A_J$ are such
events, given by fields $U_1(E),\dots,U_J(E)$, then the union of the
$\mathcal A_j$ has $\mu^c$-probability at most $J\,e^{-3.433\lvert W\rvert}$.
\item If $\mu^c(\mathcal A\mid E)\ge\frac12$ on a set of values of $E$ of
positive probability, then $\beta_W>2.6\cdot10^{24}$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:badpassage}\textup{(i)}, for $\E_c$-almost every
$c$ the conditional law under $\mu^c$ of the links of $A^-_W$ given $E$ is
the constrained law $\mu^-_W$ on $F^-(E)$. By
Proposition~\ref{prop:badpassage}\textup{(ii)}, Theorem~\ref{thm:offchartmass}
holds on $F^-(E)$ with $45\lvert W\rvert$ replaced by $\lvert L'^-\rvert\ge
28\lvert W\rvert$, so that, with $q_0=\frac13e^{-2843.5\beta_Wr(E)^2}$,
\[
\begin{split}
\mu^c(\mathcal A\mid E)&=\mu^-_W\bigl(\Phi_E(\Omega_{r(E)})\bigr)\\
&\le(1-q_0)^{\lvert L'^-\rvert}\le e^{-28q_0\lvert W\rvert}.
\end{split}
\]
As $\kappa(E)+s(E)\le6.0\cdot10^{-13}$, $r(E)\le1.875\cdot10^{-14}$ and
$2843.5\,r(E)^2<10^{-24}$, so $q_0\ge\frac13e^{-10^{-24}\beta_W}$; taking
the mean over $E$ gives the bound. (i) For $\beta_W\le10^{24}$, $q_0\ge
\frac13e^{-1}>0.12262$ and $28\cdot0.12262>3.433$; as $e^3>20.08$ and
$e^{0.433}>1.54$, $e^{3.433}>30.9>1/0.033$. At $\beta_W=2.3\cdot10^{17}$,
$q_0\ge\frac13e^{-2.3\cdot10^{-7}}\ge\frac13(1-2.3\cdot10^{-7})$, and
$28q_0>9.333$. (ii) is the union bound. (iii) On that set $e^{-28q_0}\ge
e^{-28q_0\lvert W\rvert}\ge\frac12$, so $q_0\le\frac{\ln2}{28}$ and
$e^{-10^{-24}\beta_W}\le\frac{3\ln2}{28}$. As $\ln2<0.69315$, $\frac{28}{3
\ln2}>\frac{28}{2.07945}>13.465$, while $e^{2.6}<7.38906\cdot1.82212<
13.4638$; so $10^{-24}\beta_W>2.6$.
\end{proof}

The bound holds for every window, so it holds block by block: whatever the
exterior and the coarse field, a single block lies on a chart of this kind
with conditional probability below $0.033$ for $\beta_W\le10^{24}$, and
below $\frac12$ only if $\beta_W>2.6\cdot10^{24}$, and $J\le15$ charts for
each exterior cover it with probability below $\frac12$. A decomposition of
the fibre of a component into small-field regions, each carrying such a
chart, and a large-field region, as in Remark~\ref{rem:badmassopen}(a), has
the large-field region carrying all but at most $J\,0.033^{\lvert W'\rvert}$
of the conditional mass of each window $W'$. The cost per block of a bound
built on these charts is therefore not small at $\beta_W\le10^{24}$, and a
bound uniform in the length must control the response on the large-field
region, which is the regime of Proposition~\ref{prop:fold}. The theorem does
not cover charts whose background depends on the links of the window
itself, such as a background chosen nearest to the configuration from a
continuous family.

The second point is the existence of backgrounds for the exterior $R(c)$
between $6.0\cdot10^{-13}$ and $2.418\cdot10^{-12}$. In the next
proposition the curvature of one coarse plaquette is spread over the fine
plaquettes of its four corner blocks, with every link in the torus $\{e^{
\varphi T_0}\}$. On such a field a link is given by a real angle, a
plaquette at $x$ in the plane $\{\mu,\nu\}$ has the real sum $\varphi_{x,
\mu}+\varphi_{x+e_\mu,\nu}-\varphi_{x+e_\nu,\mu}-\varphi_{x,\nu}$, and a
path the sum of its two angles.

\begin{proposition}[spreading a coarse plaquette]\label{prop:spread}
Let $G=\SU(2)$, let the periodic lattice have side $2L$, let $\mu<\nu$ be two
directions, $0<\theta\le1.7\cdot10^{-12}$, and let $M\ge4$ and $L\ge M+6$ be
integers. Let $a(0)=0$, $a(1)=a(2)=a(3)=\theta$, $a(k)=\theta(M+3-k)/M$ for
$3\le k\le M+3$ and $a(k)=0$ for $M+3\le k\le L-1$, indices modulo $L$. Let
$c^\theta$ be the coarse field with $c^\theta_{y,\nu}=e^{a(y_\mu)T_0}$ for
$y_\nu=0$ and every other coarse link $I$, and $W_\theta=\{y:y_\mu,y_\nu
\in\{0,1\}\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The coarse plaquettes of $c^\theta$ other than $I$ lie in the plane
$\{\mu,\nu\}$ at blocks with $y_\nu=0$: $c^\theta_P=e^{\theta T_0}$ for
$y_\mu=0$, so that $\delta(c^\theta_P,I)=t:=2\sqrt2\sin\frac\theta2$, and
$c^\theta_P=e^{-(\theta/M)T_0}$ for $3\le y_\mu\le M+2$, with $\delta(
c^\theta_P,I)\le\sqrt2\theta/M$. The set $W_\theta$ consists of the corner
blocks of the first.
\item Let $U^\theta$ be the field with the angles of
Table~\ref{tab:spread}\textup{(a)} on the links listed there, at every value
of the coordinates other than $\mu$ and $\nu$, and equal to $R(c^\theta)$
elsewhere. Then $U^\theta$ vanishes on the tree links, agrees with $R(
c^\theta)$ off $A_{W_\theta}$, has $V^\sharp_k(U^\theta)=c^\theta_k$ for
every pair $k$ based in $W_\theta$, and every plaquette has $\delta(
U^\theta_p,I)\le\kappa_\theta:=2\sqrt2\sin\frac\theta8$. So $U^\theta$ lies
in the fibre over $W_\theta$ of $R(c^\theta)$.
\item Let $U^{\theta,-}$ be the field with the angles of
Table~\ref{tab:spread}\textup{(b)}, and $R(c^\theta)$ elsewhere. Then
$U^{\theta,-}$ vanishes on the tree links, agrees with $R(c^\theta)$ off
$A^-_{W_\theta}$, has $V^\sharp_k(U^{\theta,-})=c^\theta_k$ for every pair
$k$, and every plaquette has $\delta(U^{\theta,-}_p,I)\le\kappa'_\theta:=
2\sqrt2\sin\frac\theta7$. So for every set $W\supset W_\theta$, $U^{\theta,
-}$ lies in the reduced fibre over $W$ of $R(c^\theta)$, and in its fibre.
\item Let $U$ be any field with values in the torus $\{e^{\varphi T_0}\}$,
$y$ a block, $W'=\{y+ie_\mu+je_\nu:0\le i\le2,\ 0\le j\le1\}$, and suppose
that $\delta(U_p,I)\le\kappa\le10^{-8}$ for every plaquette with a vertex in
a block of $W'^+$. Write $U_p=e^{a_pT_0}$ with $a_p\in(-\pi,\pi]$, and let
$S_x$ be the four plaquettes of the square of side two at $x$ in the plane
$\{\mu,\nu\}$. Then the coarse plaquettes $P$ at $y$ and $P'$ at $y+e_\mu$
in that plane of $c=V^\sharp(U)$ satisfy
\[
c_P=\exp\Bigl(\frac1{16}\sum_{x\in B(y)}\sum_{p\in S_x}a_p\,T_0\Bigr),
\]
$c_{P'}$ is given by the same formula with $B(y+e_\mu)$ in place of $B(y)$,
and if $c_{P'}=c_P^{-1}$, then $\delta(c_P,I)\le3\kappa$.
\end{enumerate}
In particular, for every $t\in(0,2.39\cdot10^{-12}]$, with $\theta=2\arcsin
(t/(2\sqrt2))$, the fibre over $W_\theta$ of $R(c^\theta)$ contains a field
at which it satisfies the hypotheses of Theorem~\ref{thm:badcross} with
$s=2.4\cdot10^{-15}$; and for every $t\in(0,2.09\cdot10^{-12}]$ and every
$W\supset W_\theta$, the reduced fibre over $W$ of $R(c^\theta)$ contains a
field at which it satisfies them, in the sense of
Proposition~\ref{prop:badpassage}\textup{(ii)}, with the same $s$.
\end{proposition}

\begin{table}[t]
\caption{\label{tab:spread}The fields of Proposition~\ref{prop:spread}, in
units of $\theta$, at the sites with coordinates $x_\mu$ and $x_\nu$: the
angles of the links in the direction $\mu$ for $0\le x_\nu\le3$, of the links
in the direction $\nu$ at $x_\nu=1$, and the real sums of the plaquettes in
the plane $\{\mu,\nu\}$ with corner $x$. Every other link has the angle of
$R(c^\theta)$: $0$ in the direction $\mu$, and $a(y_\mu)/\theta$ for the
links $(x,\nu)$ with $x_\nu=1$, $x\in B(y)$, and $0$ on every other
link.}
\centering\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}l@{\ \ }r@{\ \ }rrrrrr@{}}
\toprule
& & \multicolumn{6}{c}{$x_\mu$}\\
& $x_\nu$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
\multicolumn{8}{@{}l}{(a) $U^\theta$}\\
links $\mu$ & $3$ & $0$ & $-\frac14$ & $0$ & $-\frac14$ & $\frac18$ & $0$\\
& $2$ & $0$ & $0$ & $\frac14$ & $0$ & $0$ & $0$\\
& $1$ & $0$ & $-\frac14$ & $0$ & $-\frac14$ & $\frac18$ & $0$\\
& $0$ & $0$ & $0$ & $\frac14$ & $0$ & $0$ & $0$\\
links $\nu$ & $1$ & $0$ & $-\frac14$ & $\frac14$ & $\frac34$ & $\frac54$ &
$1$\\
plaquettes & $3$ & $0$ & $-\frac14$ & $0$ & $-\frac14$ & $\frac18$ & \\
& $2$ & $0$ & $\frac14$ & $\frac14$ & $\frac14$ & $-\frac18$ & \\
& $1$ & $-\frac14$ & $\frac14$ & $\frac14$ & $\frac14$ & $-\frac18$ & \\
& $0$ & $0$ & $\frac14$ & $\frac14$ & $\frac14$ & $-\frac18$ & \\
& $-1$ & $0$ & $0$ & $-\frac14$ & $0$ & $0$ & \\
\midrule
\multicolumn{8}{@{}l}{(b) $U^{\theta,-}$}\\
links $\mu$ & $3$ & $0$ & $0$ & $-\frac1{14}$ & $-\frac27$ & $0$ & $0$\\
& $2$ & $0$ & $0$ & $\frac3{14}$ & $0$ & $\frac17$ & $0$\\
& $1$ & $0$ & $0$ & $-\frac1{14}$ & $-\frac27$ & $\frac17$ & $0$\\
& $0$ & $0$ & $0$ & $\frac3{14}$ & $0$ & $0$ & $0$\\
links $\nu$ & $1$ & $0$ & $-\frac17$ & $\frac17$ & $\frac57$ & $\frac97$ &
$1$\\
plaquettes & $3$ & $0$ & $0$ & $-\frac1{14}$ & $-\frac27$ & $0$ & \\
& $2$ & $0$ & $0$ & $\frac27$ & $\frac27$ & $\frac17$ & \\
& $1$ & $-\frac17$ & $\frac27$ & $\frac27$ & $\frac27$ & $-\frac27$ & \\
& $0$ & $0$ & $0$ & $\frac27$ & $\frac27$ & $-\frac17$ & \\
& $-1$ & $0$ & $0$ & $-\frac3{14}$ & $0$ & $0$ & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
(i) A coarse plaquette at $y$ in a plane $\{\rho,\sigma\}$ is $c_{y,\rho}
c_{y+e_\rho,\sigma}c_{y+e_\sigma,\rho}^{-1}c_{y,\sigma}^{-1}$. Only the
links in the direction $\nu$ with $y_\nu=0$ differ from $I$, and two links
in the direction $\nu$ based at blocks that differ in a coordinate other
than $\mu$ and $\nu$ are equal; so only the plaquettes in the plane $\{\mu,
\nu\}$ at $y_\nu=0$ can differ from $I$, and there $c^\theta_P=e^{(a(y_\mu
+1)-a(y_\mu))T_0}$. The increments of $a$ are $\theta$ at $y_\mu=0$,
$-\theta/M$ for $3\le y_\mu\le M+2$, and $0$ otherwise, also at $y_\mu=
L-1$, where $a(L-1)=a(0)=0$ as $L-1\ge M+3$. Finally $2\sqrt2\sin x\le2
\sqrt2x$.

(ii), (iii) We write $\varphi$ for the angles of the field in question and
$\varphi^R$ for those of $R(c^\theta)$, all real. By
Proposition~\ref{prop:badchart}\textup{(i)} and its proof, $\varphi^R$ is
$0$ on every link in the direction $\mu$ and on every link in the
direction $\nu$ except $(x,\nu)$ with $x_\nu=1$, where it is $a(y_\mu)$,
$x\in B(y)$, and all sixteen paths of a pair $(y,\rho)$ have the angle
$\vartheta_{y,\rho}$ of $c^\theta_{y,\rho}$, which is $a(y_\mu)$ or $0$.

\emph{Links.} The field differs from $R(c^\theta)$ only on the links of the
table with an entry different from that of $R(c^\theta)$, and the entries
do not depend on the other two coordinates. These are links $(x,\nu)$ with
$x_\nu=1$ and $0\le x_\mu\le3$, which have $o_\nu=1$ and are private links
of pairs based in $W_\theta$, and links $(x,\mu)$ with $0\le x_\mu,x_\nu
\le3$, which are private links of such pairs when $x_\mu$ is odd; when
$x_\mu$ is even the entry is nonzero only for $x_\nu$ odd, and then $o_\nu
=1$ with $\nu>\mu$, so the link is an active link inside a block of
$W_\theta$, not a tree link. In (b) the links with $x_\mu$ even have $x_\mu
=2$, in a block $y$ with $y-e_\mu\in W_\theta$, so they are not in
$I_{W_\theta}$. Hence $U^\theta$ agrees with $R(c^\theta)$ off
$A_{W_\theta}$ and $U^{\theta,-}$ off $A^-_{W_\theta}$, and both vanish on
the tree links. For $W\supset W_\theta$, $A^-_{W_\theta}\subset A^-_W$: a
link of $A_{W_\theta}$ in the direction $\rho$ that lies in $I_W$ is inside
a block $y\in W_\theta$ with $y-e_\rho\notin W$, hence $y-e_\rho\notin
W_\theta$, and so lies in $I_{W_\theta}$.

\emph{Averages.} Let $D_x=\varphi(P_x)-\vartheta_{y,\rho}$ for the paths
$P_x$ of a pair $(y,\rho)$. Every entry differs from that of $R(c^\theta)$
by at most $\frac27\theta$, so $\lvert\varphi(P_x)-\varphi(P_{2y})\rvert\le
\frac87\theta$ and $\delta(P_x,P_{2y})=2\sqrt2\sin\frac{\lvert\varphi(P_x)-
\varphi(P_{2y})\rvert}2<4\theta<\frac12$. The cut-off of~\eqref{eq:cutoff}
equals one, $\rho_G=1$, and as these differences are less than $\pi$ the
principal logarithm of $P_{2y}^{-1}P_x$ is $(\varphi(P_x)-\varphi(P_{2y}))
T_0$. So
\[
V^\sharp_{y,\rho}=\exp\Bigl(\Bigl(\vartheta_{y,\rho}+\frac1{16}\sum_{x\in
B(y)}D_x\Bigr)T_0\Bigr),
\]
and $V^\sharp_{y,\rho}=c^\theta_{y,\rho}$ when $\sum_xD_x=0$. For $\rho
\notin\{\mu,\nu\}$ every $D_x$ vanishes. For $\rho=\nu$, $D_x\ne0$ needs a
link $(x',\nu)$ with $x'_\nu=1$ on the path, so only the pairs with $y_\nu
=0$ are concerned, and by Lemma~\ref{lem:blocktree}\textup{(iii)} $\sum_xD_x
=8(d(2y_\mu)+d(2y_\mu+1))$, $d(m)$ the deviation of the link $(x,\nu)$ with
$x_\mu=m$, $x_\nu=1$. The deviations are $-\frac14,\frac14,-\frac14,\frac14$
in (a) and $-\frac17,\frac17,-\frac27,\frac27$ in (b) for $m=0,1,2,3$, and
$0$ otherwise, so the sums vanish. For $\rho=\mu$, let $X(m)$ be the sum of
the deviations of the two links $(x,\mu)$ with $x_\mu=m$ and $x_\nu\in\{2
y_\nu,2y_\nu+1\}$; by Lemma~\ref{lem:blocktree}\textup{(iii)}, $\sum_xD_x=
4\bigl(X(2y_\mu)+2X(2y_\mu+1)+X(2y_\mu+2)\bigr)$. For $y_\nu\in\{0,1\}$ and
$m=-1,\dots,4$, $X(m)$ is $0,-\frac14,\frac14,-\frac14,\frac18,0$ in (a)
and $0,0,\frac17,-\frac27,\frac17,0$ in (b), and $X(m)=0$ for other $m$ or
$y_\nu$. The combination vanishes for $y_\mu\in\{0,1\}$ in (a), and for
every $y$ in (b).

\emph{Plaquettes.} A plaquette in a plane other than $\{\mu,\nu\}$ has two
parallel links that differ only in a coordinate other than $\mu$ and $\nu$
and two links in a direction other than $\mu$ and $\nu$; the first two
have equal angles and the other two the angle $0$, so its real sum is $0$.
In the plane $\{\mu,\nu\}$ the real sum at $x$ is read off the table; the
table lists every plaquette that contains a link at which the field differs
from $R(c^\theta)$, and all other plaquettes are those of $R(c^\theta)$, whose real sums are $0$ or
$a(y_\mu+1)-a(y_\mu)\in\{0,-\theta/M\}$ with $\lvert\theta/M\rvert\le\frac
\theta4$, by Proposition~\ref{prop:badchart}\textup{(i)}. So every real sum
has modulus at most $\frac\theta4$ in (a) and $\frac{2\theta}7$ in (b), and
$\delta(U_p,I)=2\sqrt2\sin\frac{\lvert\cdot\rvert}2$ gives the bounds.

(iv) For a pair $k$ based in $W'$ let $v=P_{2y}$ be its path link. By
Lemma~\ref{lem:smallframes}\textup{(i)}, $\delta(v^{-1}P_x,I)\le24\kappa<
\frac12$, so the cut-off is one and $c_k=v\exp(\frac1{16}\sum_x\psi_x
T_0)$, where $v^{-1}P_x=e^{\psi_xT_0}$ with $\psi_x\in(-\pi,\pi]$ and
$\lvert\psi_x\rvert\le27\kappa$, since $2\sqrt2\sin\frac{\lvert\psi\rvert}2
\ge\frac{2\sqrt2}\pi\lvert\psi\rvert$. Choose real angles $\varphi_k$ of the
path links. Then $c_k=e^{\gamma_kT_0}$ with $\gamma_k=\varphi_k+\frac1{16}
\sum_x\psi_x$, and with the sides $k=1,\dots,4$ of $P$ and signs $\epsilon_k
=1,1,-1,-1$, $c_P=e^{\Theta T_0}$ with
\[
\Theta=\sum_k\epsilon_k\gamma_k=\frac1{16}\sum_{x\in B(y)}\Theta_x,\qquad
\Theta_x=\sum_k\epsilon_k\bigl(\varphi_k+\psi^{(k)}_{x_k}\bigr),
\]
where $x_k\in\{x,x+2e_\mu,x+2e_\nu,x\}$ is the site of the same offset as
$x$ in the block of side $k$. The term $\varphi_k+\psi^{(k)}_{x_k}$ is an
angle of the path $P^{(k)}_{x_k}$, and on the torus the product of the four
paths around the square of side two at $x$ is the product of the four
plaquettes of $S_x$, so $\Theta_x\equiv\sigma_x:=\sum_{p\in S_x}a_p$ modulo
$2\pi$. Now $\lvert a_p\rvert\le1.12\kappa$, since $2\sqrt2\sin\frac{\lvert
a\rvert}2\ge\frac{2\sqrt2}\pi\lvert a\rvert$, so $\lvert(\Theta_x-\sigma_x)-
(\Theta_{2y}-\sigma_{2y})\rvert\le4\cdot27\kappa+8\cdot1.12\kappa<2\pi$, as
$\psi^{(k)}_{2y}=0$. Hence $\Theta_x-\sigma_x$ is the same multiple of $2\pi
$ for all $x$, and $\Theta$ differs from $\frac1{16}\sum_x\sigma_x$ by a
multiple of $2\pi$, which gives the formula for $c_P$; the same holds for
$P'$. Let $\Theta_P$, $\Theta_{P'}$ be the two exponents. A plaquette at the
corner $z$, $z_\mu=2y_\mu+i$ and $z_\nu=2y_\nu+j$, lies in $S_x$ for
$n(i)n(j)$ sites $x$ of $B(y)$ with the coordinates of $z$ other than $\mu$
and $\nu$, and for $n(i-2)n(j)$ sites of $B(y+e_\mu)$, where $n(0)=n(2)=1$,
$n(1)=2$ and $n=0$ otherwise. So
\[
\begin{split}
\Theta_P-\Theta_{P'}&=\frac1{16}\sum_zw_za_{p_z},\\
\sum_z\lvert w_z\rvert&=(1+2+0+2+1)(1+2+1)\cdot4=96,
\end{split}
\]
the factor $4$ counting the offsets in the other two directions. If
$c_{P'}=c_P^{-1}$, then $\Theta_P+\Theta_{P'}\in2\pi\Z$, and as $\lvert
\Theta_P\rvert,\lvert\Theta_{P'}\rvert\le4\cdot1.12\kappa<\pi$ it vanishes.
So $2\lvert\Theta_P\rvert\le6\alpha$ with $\alpha=\max\lvert a_p\rvert$, and
as $\sin3x\le3\sin x$ for $0\le x\le\frac\pi6$,
\[
\delta(c_P,I)=2\sqrt2\sin\frac{\lvert\Theta_P\rvert}2\le2\sqrt2\sin\frac{
3\alpha}2\le3\cdot2\sqrt2\sin\frac\alpha2\le3\kappa .
\]

For the last statement, $\sin x\ge x(1-x^2/6)$ gives $\theta<1.7\cdot10^{-
12}$ for $t\le2.39\cdot10^{-12}$. In (ii), $\sin\frac\theta2=4\sin\frac
\theta8\cos\frac\theta8\cos\frac\theta4$, so $\kappa_\theta=t/(4\cos\frac
\theta8\cos\frac\theta4)\le t/(4(1-\theta^2))<5.976\cdot10^{-13}$. In (iii),
$t\ge\sqrt2\theta(1-\theta^2/24)$, so $\kappa'_\theta\le\frac{2\sqrt2}7
\theta\le\frac27t(1+\theta^2/12)<5.972\cdot10^{-13}$ for $t\le2.09\cdot
10^{-12}$. Every plaquette is below $\kappa_\theta\le10^{-8}$, respectively
$\kappa'_\theta$, so the plaquette condition holds on $W^+$ for every $W$;
and $s=2.4\cdot10^{-15}$ satisfies $s\le1/(6000c_3)$, $\kappa+6s\le10^{-8}$
and $\kappa+s\le6.0\cdot10^{-13}$.
\end{proof}

The fields of (ii) and (iii) spread the coarse curvature $\theta$ over the
plaquettes of the corner blocks with the largest real sum $\frac\theta4$ and
$\frac{2\theta}7$; by Lemma~\ref{lem:coarsewitnesssharp} no field does
better than $\frac\theta4$ up to a term of order $\theta^2$, so (ii) is
sharp up to that term. The gap between $2.39\cdot10^{-12}$ and $2.418\cdot10^{-12}$ is the
rounding of the chart threshold $6.044\cdot10^{-13}$ of
Proposition~\ref{prop:badchart}\textup{(ii)} to $6.0\cdot10^{-13}$ in
Theorem~\ref{thm:badcross}: for every threshold $\kappa_*$ in place of
$6.0\cdot10^{-13}$, (ii) gives a background whenever $\delta(c_P,I)<4
\kappa_*(1-\theta^2)$ and Lemma~\ref{lem:coarsewitnesssharp} excludes one above
$4\kappa_*+7700\kappa_*^2$. Part (iv) shows that the factor depends on the
neighbouring coarse plaquettes: for a coarse field with opposite fluxes at
two adjacent coarse plaquettes and $\delta(c_P,I)>1.8\cdot10^{-12}$, no
field with values in a torus has every plaquette near the six blocks below
$6.0\cdot10^{-13}$.

The third point is the ends that enter the averages. They meet the fibre
measure in one factor.

\begin{lemma}[ends and pairs]\label{lem:endpairs}
Let $W$ be a set of blocks and $e$ an active link off $A^-_W$ that enters an
average $V^\sharp_{y,\rho}$ with $y\in W$. Then $e=(x,\rho)$ with $x_\rho$
even, and either
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $x\in B(y)$, $y-e_\rho\notin W$, $e\in I_W$, and $e$ is the first link
of the path $P_x$, whose second link is the private link $(x+e_\rho,\rho)$
of $(y,\rho)$; or
\item $x\in B(y+e_\rho)$, $y+e_\rho\notin W$, and $e$ is the second link of
$P_{x-e_\rho}$, whose first link is the private link $(x-e_\rho,\rho)$ of
$(y,\rho)$.
\end{enumerate}
In either case $(y,\rho)$ is the only pair based in $W$ whose average
contains $e$, $e$ lies on one of its sixteen paths, and among the factors of
$\nu^-_c$ over the pairs based in $W$ only the factor of $(y,\rho)$ depends
on $e$.
\end{lemma}

\begin{proof}
A private link enters only the average of its own pair, and the private
links of pairs based in $W$ lie in $A^-_W$; so $e$ is an inside link
$(x,\rho)$, $x_\rho$ even, of a block $B(y')$. As in the proof of
Proposition~\ref{prop:badpassage}\textup{(i)}, it enters only the averages
of $(y',\rho)$, as the first link of $P_x$, and of $(y'-e_\rho,\rho)$, as the
second link of $P_{x-e_\rho}$. If $y'\in W$, then $e\in A_W\setminus A^-_W=
I_W$, so $y'-e_\rho\notin W$ and $y=y'$, which is (a). If $y'\notin W$, the
pair is $(y'-e_\rho,\rho)$, which is (b). The other link of the path has
offset $1$ in the direction $\rho$ and joins $B(y)$ to $B(y+e_\rho)$, so it
is a private link of $(y,\rho)$. Given the inside links and the links off
$A^-_W$, the averages of the pairs based in $W$ depend on disjoint sets of
private links, and $\nu^-_c$ is the product of the Haar measure of the
inside links in $A^-_W$ and of one factor for each pair, built from its
average as before~\eqref{eq:fibrevolume}; only the factor of $(y,\rho)$
contains $e$.
\end{proof}

\begin{proposition}[an end at the fold]\label{prop:endfold}
Let $G=\SU(2)$, $\mu\le2$, let $W$ be a set of blocks, $y\in W$ with $y-e_\mu
\notin W$, $k=(y,\mu)$, and $c_k\in\SU(2)$. There are values of the links of
the pair $k$ and of the links inside $B(y)$ and $B(y+e_\mu)$, with an
active inside link $u_b$ of $B(y)$ in the direction $\mu$, which lies in
$I_W$ and is an end of case \textup{(a)} of Lemma~\ref{lem:endpairs}, moved
along a one-parameter family $u_b(t)$, such that for every $\beta_W\ge0$,
every value of the other links and every $\varepsilon>0$ there are $t<0<t'$
with $d(u_b(t),u_b(t'))<\varepsilon$ and
\[
W_1^\delta\bigl(\pi^{(t)},\pi^{(t')}\bigr)\ge0.126 ,
\]
where $\pi^{(t)}$ is the law~\eqref{eq:pathlaw} of the path link of $k$
given its seven non-path links, at the value $c_k$.
\end{proposition}

\begin{proof}
Take the configuration of Proposition~\ref{prop:insidefold}, at the value
$c_{\gamma^*}$, with its moved link $u_b(t)$, and let $h=c_kc_{\gamma^*}^{-1
}$. Let $\Gamma_h$ multiply every private link of $k$ on the left by $h$ and
conjugate every link of $B(y)$ in the direction $\mu$ by $h$; it fixes the
tree links, which are $I$. A path of $k$ from a site with $o_\mu=0$ is $u\ell$,
with $u$ in $B(y)$ and $\ell$ private, and $(huh^{-1})(h\ell)=hu\ell$; a path
from a site with $o_\mu=1$ is $\ell w$, with $w$ in $B(y+e_\mu)$, and becomes
$h\ell w$. So $\Gamma_h$ multiplies every path of $k$ on the left by $h$, the
distances $\delta(P_x,P_{2y})$ and the logarithms in~\eqref{eq:cutoff} do
not change, and $V^\sharp_k\circ\Gamma_h=hV^\sharp_k$. As a function of
the path link $g$, the preimages of $c_k$ after $\Gamma_h$ are the points
$hg$ with $g$ a preimage of $c_{\gamma^*}$ before, and since left
translation is an isometry of the bi-invariant metric, $\lvert\det D_gV
\rvert$ is the same at $hg$ as at $g$. The action $S(g;\cdot)$ of the path
link is a sum of nonnegative multiples of $\delta(U_p,I)^2\le8$ over the
plaquettes through it, so $0\le S\le S_{\max}$ with $S_{\max}$ independent
of the configuration. Hence, by Proposition~\ref{prop:insidefold}, for
$0<\lvert t\rvert<\tau$ the preimages are $hg_L(t)$, whose weight is at most
$1/\lvert\det D_gV(g_L(t))\rvert$, which tends to $1/\lvert\det D_gV(
g_L^*)\rvert<\infty$, and for $t<0$ also $hg_\pm(t)$, whose weights are at
least $e^{-\beta_WS_{\max}}/\lvert f'(q_\pm(t);t)\rvert\to\infty$ as
$t\uparrow0$, with the function $f$ of the proof of that proposition. As
there, $\pi^{(t)}\to\delta_{hg^*}$ as $t\uparrow0$ and $\pi^{(t)}\to
\delta_{hg_L^*}$ as $t\downarrow0$, and $\delta(hg^*,hg_L^*)=\delta(g^*,
g_L^*)\ge0.1268$. Kantorovich duality with $\delta(\cdot,hg^*)$ gives the
bound, and $d(hu_b(t)h^{-1},hu_b(t')h^{-1})=d(u_b(t),u_b(t'))$. The link
$u_b$ lies in $B(y)$, has $o_\mu=0$, is active, and $y-e_\mu\notin W$, so it
lies in $I_W$.
\end{proof}

By Lemma~\ref{lem:endpairs} the dependence of the weight of the interior on
an end is that of one pair factor, and by Proposition~\ref{prop:endfold}
that factor, conditioned on the non-path links, jumps under arbitrarily
small moves of the end at every value of the coarse link and every
$\beta_W$. In the same configuration the normalisation $Z$ of~\eqref{eq:pathlaw} is
bounded for small $t>0$ and tends to infinity as $t\uparrow0$, so the
derivative of $\log Z$ in the end, at fixed non-path links, is not
bounded.

\begin{remark}\label{rem:badendsopen}
What remains of the three points.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Length.} By Theorem~\ref{thm:localcharts}, charts fixed by the
exterior of their window carry less than half of the conditional mass of
each block for $\beta_W\le2.6\cdot10^{24}$, and less than $0.033$ of it for
$\beta_W\le10^{24}$. A bound uniform in the length needs the response on the
large-field region of the fibre, or charts whose background moves with the
window links, together with a bound on the mass of their union; neither is
available.
\item \emph{Coarse fields.} For the coarse fields $c^\theta$ the exterior
$R(c)$ carries a background up to $2.39\cdot10^{-12}$, and the reduced fibre
up to $2.09\cdot10^{-12}$ for every window containing the component
(Proposition~\ref{prop:spread}). For a general coarse field between $6.0
\cdot10^{-13}$ and $2.418\cdot10^{-12}$ with exterior $R(c)$, and for the
reduced fibre between $2.09\cdot10^{-12}$ and $2.418\cdot10^{-12}$, the
existence of a background is not decided; by
Proposition~\ref{prop:spread}\textup{(iv)} a background with values in a
torus does not exist above $1.8\cdot10^{-12}$ for opposite fluxes at
adjacent coarse plaquettes.
\item \emph{Ends.} A bound of the form of
Corollary~\ref{cor:badcrossratio} for ends in the averages cannot hold at
fixed non-path links, by Proposition~\ref{prop:endfold}. The missing input
is a bound, uniform in $c_k$, on the derivative in an end of the logarithm
of its pair factor after integration over the seven non-path links, where
the coarea formula keeps the normalisation finite, together with its
locality in the distance between two ends.
\end{enumerate}
\end{remark}

The three points of Remark~\ref{rem:badendsopen} are taken up below
without a chart. The pair factors of the fibre measure are within
$3.1\cdot10^{-4}$ of Haar measure in total mass, whatever the links that
bind them; this bounds the weight of the interior as a function of an end
that enters an average, after the non-path links are integrated, and gives a
decay of the constrained law along a tube of blocks at every $\beta_W$. The
coarse fields with opposite fluxes at adjacent coarse plaquettes are
decided up to a rounding gap.

\begin{lemma}[the pair factors are almost Haar]\label{lem:almosthaar}
Let $G=\SU(2)$ and $q=h(\{v:\delta(v,I)\le1\})$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $q=(\alpha-\frac{3\sqrt7}{16})/\pi<0.07447$ and $q^7<1.3\cdot10^{-8}$.
For every pair $k$, every $c_k$ and every value of the links other than its
eight private links, the density~\eqref{eq:densityformula} satisfies
\[
1-1.3\cdot10^{-8}\le1-q^7\le\rho(c_k)\le1+23640\,q^7<1+3.1\cdot10^{-4}.
\]
\item For every $c$, $(1-1.3\cdot10^{-8})^{4\lvert W\rvert}\le\nu_c(F_c)\le
(1+3.1\cdot10^{-4})^{4\lvert W\rvert}$, and the same bounds hold for the mass
of $\nu^-_c$.
\item Let $E$ be a set of links off $A^-_W$, $K_E$ the set of pairs based
in $W$ whose average contains a link of $E$, and $n_E$ the number of
plaquettes that contain a link of $A^-_W$ and either a link of $E$ or a
private link of a pair of $K_E$. Fix the other links off $A^-_W$, and let
$Z(e)=\nu^-_c(e^{-\lambda Q^-})$ with the value $e$ on $E$. For any two
values $e,e'$,
\[
\Bigl\lvert\log\frac{Z(e)}{Z(e')}\Bigr\rvert\le2\beta_Wn_E+3.2\cdot10^{-4}
\lvert K_E\rvert .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:haarsu2}\textup{(iii)}, $\delta(v,I)\le1$ exactly when
the eigenangle of $v$ is at most $\alpha$, and $\cos\alpha=1-2\sin^2\frac
\alpha2=\frac34$, $\sin\alpha=\frac{\sqrt7}4$; Lemma~\ref{lem:haarsu2}%
\textup{(ii)} gives the formula for $q$. Since $\cos x\le1-\frac{x^2}2+\frac
{x^4}{24}$, $\cos0.73\le1-0.26645+0.011833<\frac34$, so $\alpha<0.73$; and
$\sqrt7>2.6457$ gives $\frac{3\sqrt7}{16}>0.49606$. Hence $q<0.23394/\pi<
0.07447$, and $0.07447^2<0.005546$, $0.005546^3<1.706\cdot10^{-7}$,
$1.706\cdot10^{-7}\cdot0.07447<1.3\cdot10^{-8}$.

Use the regions and coordinates of the proof of
Lemma~\ref{lem:averagedensity}. On $R_0$ the average is the path link, so
the first term of~\eqref{eq:densityformula} is the Haar measure of the set
of $(\ell_a)_{a\ne0}$ with $(c_k,\ell)\in R_0$. Its complement lies in the
set where $\delta(v_{x_a},I)\le1$ for $a=1,\dots,7$, and with $g=c_k$ fixed
the maps $\ell_a\mapsto v_{x_a}=c_k^{-1}u_a\ell_a$ carry Haar measure to Haar
measure independently, so the complement has measure at most $q^7$ and the
first term lies in $[1-q^7,1]$. In the term of $R_1$ the coordinates
$h_1,\dots,h_7$ are independent and Haar distributed, the integrand vanishes
unless $\max_a\delta(h_a,I)<1$, which has measure at most $q^7$, and the
inner sum is at most $(1-\frac78\Lambda)^{-3}$; the same holds for $R_2$
with $h'_a=v_{x'_a}$. As $1-\frac78\Lambda>0.0439$ and $0.0439^3>8.46\cdot
10^{-5}$, $(1-\frac78\Lambda)^{-3}<11820$, and $23640\cdot1.3\cdot10^{-8}<
3.1\cdot10^{-4}$.

(ii) The measure $\nu_c$ is the product of Haar measure on the links inside
the blocks and of one factor for each pair, of total mass $\rho(c_k)$ at
every value of the inside links, and likewise $\nu^-_c$.

(iii) By Lemma~\ref{lem:endpairs} and the construction
before~\eqref{eq:fibrevolume}, $\nu^-_c$ is the product of Haar measure on
the inside links of $A^-_W$, of the factors $\nu_k$ of the pairs $k\notin
K_E$, which do not depend on $e$, and of the factors $\nu^{(e)}_k$, $k\in
K_E$, each a measure on the private links of $k$ of total mass $\rho(c_k)$.
Write $\lambda Q^-=\beta_W(S_E+S_{\rm r})$, with $S_E$ the sum of
$1-\frac12\ReTr U_p$ over the $n_E$ plaquettes and $S_{\rm r}$ over the
other plaquettes that contain a link of $A^-_W$; $S_{\rm r}$ depends neither
on $e$ nor on the private links of the pairs of $K_E$, and $0\le S_E\le
2n_E$. Integrating the private links of the pairs of $K_E$ first,
\[
e^{-2\beta_Wn_E}\int\prod_{k\in K_E}\rho(c_k)\,d\Xi\le Z(e)\le\int\prod_{k
\in K_E}\rho(c_k)\,d\Xi,
\]
with $d\Xi=e^{-\beta_WS_{\rm r}}$ times the product of Haar measure on the
inside links and the factors $\nu_k$, $k\notin K_E$, which does not depend
on $e$. By (i) the product of the $\rho(c_k)$ lies in $[(1-1.3\cdot10^{-8}
)^{\lvert K_E\rvert},(1+3.1\cdot10^{-4})^{\lvert K_E\rvert}]$ at every value
of the inside links and of $e$, and $\log(1+3.1\cdot10^{-4})-\log(1-1.3\cdot
10^{-8})<3.2\cdot10^{-4}$.
\end{proof}

For an end of Proposition~\ref{prop:endfold}, $\lvert K_E\rvert=1$: the
law of the path link given the non-path links jumps under arbitrarily small
moves of the end, while after the non-path links are integrated the pair
factor changes its mass by less than $3.2\cdot10^{-4}$ under every move,
since the cut-off acts only where seven paths lie within distance one of
the path link, a set of Haar measure at most $q^7$ in the coordinates of
each region. The bound in (iii) depends on $\beta_W$ only through the Wilson
weight of the plaquettes through the end and through the private links of
its pair. The same splitting along a tube of blocks gives decay at every
$\beta_W$.

Fix a direction $\rho$ and a set $W$ of blocks for which some value $j_0$
of the coordinate $\rho$ satisfies $y_\rho\ne j_0$ for every $y\in W$.
Number the other values of $y_\rho$ by $1,\dots,L-1$ in their cyclic order
starting after $j_0$, and let $\Sigma_i=\{y\in W:y_\rho=i\}$ be the slabs of
$W$, $K_i$ the pairs $(y,\rho)$ with $y\in\Sigma_i$, and
\[
D_i=\lvert\Sigma_i\rvert\bigl(72\beta_W+3.2\cdot10^{-4}\bigr).
\]
Every link of $A^-_W$ has its base in a block of $W$; we say that it lies in
the slab of that block.

\begin{theorem}[decay along a tube]\label{thm:tube}
Let $G=\SU(2)$, $\beta_W\ge0$, let $W$, $\rho$ and the slabs be as above,
and let $1\le a$, $a+2\le b\le L-1$. Let $\tilde F$ be a bounded measurable
function of the links of $A^-_W$ in the slabs $1,\dots,a$ and $\tilde G$ one of
the links of $A^-_W$ in the slabs $b,\dots,L-1$. Then
\[
\bigl\lvert\Cov_{\mu^-_W}(\tilde F,\tilde G)\bigr\rvert\le2\lVert\tilde F\rVert_\infty\lVert
\tilde G\rVert_\infty\prod_{i=a+1}^{b-1}\bigl(1-e^{-D_i}\bigr),
\]
for every coarse field and every exterior, and with no condition on the
plaquettes. The same bound holds for $\mu_W$, with $A_W$ in place of
$A^-_W$.
\end{theorem}

\begin{proof}
Let $C_i$ be the set of private links of the pairs of $K_i$, which are the
links $(x,\rho)$ with $o_\rho=1$ and $x$ in a block of $\Sigma_i$, and $S_i$
the other links of $A^-_W$ in the slab $i$.

\emph{Plaquettes.} Let $p$ be a plaquette in a plane $\{\rho,\tau\}$ with
corner $z$; its links in the direction $\rho$ are based at $z$ and
$z+e_\tau$, and those in the direction $\tau$ at $z$ and $z+e_\rho$. The
blocks of $z$ and $z+e_\tau$ have the same coordinate $\rho$, say $i$. If
$z_\rho$ is odd, the two links in the direction $\rho$ have $o_\rho=1$, so
those of them in $A^-_W$ lie in $C_i$, the link at $z$ lies in the slab $i$
and the link at $z+e_\rho$ in the slab $i+1$; neither is in a set $C_j$, as
their direction is $\tau\ne\rho$. If $z_\rho$ is even, $z+e_\rho$ lies in
the block of $z$, all four links lie in the slab $i$, and none lies in a
set $C_j$. A plaquette in a plane without $\rho$ has its four bases in
blocks with the same coordinate $\rho$ and no link in a set $C_j$. So a
plaquette either contains links of exactly one set $C_i$, and then its
other links of $A^-_W$ lie in $S_i\cup S_{i+1}$, or has its links of $A^-_W$
in one set $S_i$.

\emph{Pairs.} The average of a pair $(y,\sigma)$, $y\in\Sigma_i$, depends
on its private links, on the inside links of $B(y)$ in the direction
$\sigma$, and on those of $B(y+e_\sigma)$ in the direction $\sigma$. For
$\sigma\ne\rho$ all of them lie in $S_i$ or off $A^-_W$. For $\sigma=\rho$
the private links lie in $C_i$, the links of $B(y)$ in $S_i$ or in $I_W$,
and the links of $B(y+e_\rho)$ in $S_{i+1}$ or off $A_W$.

\emph{Integrating the crossing links.} For each pair $k$ based in $W$ let
$\nu_k$ be its factor of $\nu^-_c$, a measure on its private links of mass
$\rho(c_k)$ that depends on the other links of its paths. Let $P_i$ be the
set of plaquettes that contain a link of $C_i$, so $\lvert P_i\rvert\le36
\lvert K_i\rvert$ by Lemma~\ref{lem:relnorm}, and
\[
\Psi_i=\int\prod_{k\in K_i}\nu_k(d\ell^k)\,\exp\Bigl(-\beta_W\sum_{p\in
P_i}\bigl(1-\tfrac12\ReTr U_p\bigr)\Bigr).
\]
By the two structural facts, $\Psi_i$ is a function of the links of $S_i$
and $S_{i+1}$, and $\nu^-_c(e^{-\lambda Q^-}\,\cdot\,)$, with the links of
all sets $C_i$ integrated, has the form
\[
\prod_i\Phi_i(S_i)\,m_i(dS_i)\prod_i\Psi_i(S_i,S_{i+1}),
\]
where $m_i$ is the product of Haar measure on the inside links of $S_i$
and of the factors $\nu_k$ of the pairs $(y,\sigma)$, $y\in\Sigma_i$,
$\sigma\ne\rho$, and $\Phi_i$ is the Wilson weight of the plaquettes whose
links of $A^-_W$ lie in $S_i$ only; $\Psi_{L-1}$ depends on $S_{L-1}$ only,
since the blocks $y+e_\rho$, $y\in\Sigma_{L-1}$, have $y_\rho=j_0$. Every
term of the sum lies in $[0,2]$, so Lemma~\ref{lem:almosthaar}\textup{(i)}
gives, at every value of $S_i$ and $S_{i+1}$,
\[
(1-1.3\cdot10^{-8})^{\lvert K_i\rvert}e^{-72\beta_W\lvert K_i\rvert}\le
\Psi_i\le(1+3.1\cdot10^{-4})^{\lvert K_i\rvert},
\]
and as $\lvert K_i\rvert=\lvert\Sigma_i\rvert$, the ratio of the two bounds
is at most $e^{D_i}$.

\emph{The chain.} Put $Z_0=(C_1,S_1,\dots,C_a,S_a,S_{a+1})$, $Z_j=S_{a+1+j}$
for $1\le j\le b-a-2$, and let $Z_{b-a-1}$ consist of the links of the
slabs $b,\dots,L-1$, with $C_{b-1},\dots,C_{a+1}$ integrated as above and
$C_1,\dots,C_a$ kept in $Z_0$. The links of $C_a$ depend on $S_{a+1}$
through $\nu_k$ and $P_a$, which lie in $Z_0$. So $\mu^-_W$, restricted to
$(Z_0,\dots,Z_{b-a-1})$, has the form
\[
\frac1{\mathcal Z}\,\Gamma_0(dZ_0)\prod_{j=0}^{b-a-2}\Psi_{a+1+j}\bigl(
S_{a+1+j},S_{a+2+j}\bigr)\prod_{j\ge1}\Gamma_j(dZ_j)
\]
with finite measures $\Gamma_j$, where $S_b$ is part of $Z_{b-a-1}$ and
$C_b,\dots,C_{L-1}$ are kept in $Z_{b-a-1}$. This
is a Markov chain: given $Z_j$, the law of $Z_{j+1}$ is
\[
K_j(Z_j,dz)=\frac{\Psi_{a+1+j}(s,z)\,H_{j+1}(z)\,\Gamma_{j+1}(dz)}{\int
\Psi_{a+1+j}(s,\cdot)\,H_{j+1}\,d\Gamma_{j+1}},
\]
with $s$ the part $S_{a+1+j}$ of $Z_j$ and $H_{j+1}$ the integral of the
factors beyond $Z_{j+1}$. With $m\le\Psi_{a+1+j}\le M$ and $M/m\le
e^{D_{a+1+j}}$, $K_j(Z_j,\cdot)\ge e^{-D_{a+1+j}}\pi_{j+1}$ for the
probability $\pi_{j+1}$ proportional to $H_{j+1}\Gamma_{j+1}$, so
$\lVert K_j(z,\cdot)-K_j(z',\cdot)\rVert_{\rm TV}\le1-e^{-D_{a+1+j}}$ for
all $z,z'$. Let $g(Z_0)$ be the conditional expectation of $\tilde G$ given $Z_0$,
obtained by applying $K_0,\dots,K_{b-a-2}$ to $\tilde G$. Each kernel multiplies the
oscillation by at most its coefficient, so $\operatorname{osc}g\le2\lVert\tilde G
\rVert_\infty\prod_{i=a+1}^{b-1}(1-e^{-D_i})$, and
\[
\lvert\Cov(\tilde F,\tilde G)\rvert=\bigl\lvert\E\bigl[\tilde F\,(g-\E g)\bigr]\bigr\rvert\le
\lVert\tilde F\rVert_\infty\operatorname{osc}g,
\]
since $\tilde F$ is a function of $Z_0$. For $\mu_W$ the links of $I_W$ are free as
well; each is an inside link of a block of some $\Sigma_i$ and is added to
$S_i$, and the two structural facts and the rest of the proof are
unchanged.
\end{proof}

\begin{corollary}[ends at the two sides of a tube]\label{cor:tubeends}
Let $G=\SU(2)$, $\beta_W\ge0$, and let $W$, $\rho$, the slabs, $a$ and $b$
be as in Theorem~\ref{thm:tube}. Let $E_a$, $E_b$ be disjoint sets of links
off $A^-_W$, which may enter averages of pairs based in $W$, such that
every link of $A^-_W$ that shares a plaquette with a link of $E_a$, or is a
private link of a pair based in $W$ whose average contains a link of
$E_a$, lies in the slabs $1,\dots,a$, and likewise for $E_b$ with the slabs
$b,\dots,L-1$. Fix the other links off $A^-_W$, let $a_0,a_1$ be values on
$E_a$, $b_0,b_1$ values on $E_b$, and $Z_{ij}=\nu^-_c(e^{-\lambda Q^-})$
with $a_i$ on $E_a$ and $b_j$ on $E_b$. Then
\[
\Bigl\lvert\log\frac{Z_{11}Z_{00}}{Z_{10}Z_{01}}\Bigr\rvert\le\bigl(e^{2D_a}
-1\bigr)\prod_{i=a+1}^{b-1}\bigl(1-e^{-D_i}\bigr).
\]
\end{corollary}

\begin{proof}
Use the decomposition of the proof of Theorem~\ref{thm:tube}. A factor
$\Phi_i$, $m_i$ or $\Psi_i$ depends on the value on $E_a$ only through a
plaquette that contains a link of $E_a$ and a link of $A^-_W$, or through a
pair whose average contains a link of $E_a$. By the hypothesis the links of
$A^-_W$ involved lie in the slabs $1,\dots,a$, so the factor has $i\le a$,
a plaquette of $P_i$ containing a link of $C_i$. Likewise the value on
$E_b$ enters only factors with $i\ge b$; in particular $\Psi_{a+1},\dots,\Psi_{b-1}$, the
measure $m_{a+1}$ and the weight $\Phi_{a+1}$ depend on neither. Integrating
everything in $Z_0$ except $S_{a+1}$ gives
\[
Z_{ij}=\int\mathcal A_{a_i}(s)\,\Phi_{a+1}(s)\,m_{a+1}(ds)\,R_{b_j}(s),
\]
where $\mathcal A_{a_i}(s)$ is the integral of the factors of the slabs
$1,\dots,a$ with $S_{a+1}=s$ and $R_{b_j}(s)$ that of the factors beyond
$S_{a+1}$. The variable $s$ enters $\mathcal A_{a_i}$ only through
$\Psi_a(S_a,s)$, whose bounds in the proof of Theorem~\ref{thm:tube} hold
at every value of the ends, so $\mathcal A_{a_i}(s)/\mathcal A_{a_i}(s')\le
e^{D_a}$ for all $s,s'$. Let $\Phi=\mathcal A_{a_1}/\mathcal A_{a_0}$, so
that $\sup\Phi\le e^{2D_a}\inf\Phi$, and let $\pi_j$ be the law of
$S_{a+1}$ under the measure with $a_0$ and $b_j$. Then $Z_{1j}/Z_{0j}=\pi_j(
\Phi)$. Under that measure the chain $Z_{b-a-1},\dots,Z_0$ run backwards has
kernels that do not depend on $b_j$, given by the same formula with the
factors before $Z_j$ in place of $H$, and with the same minorisation; so
$\lVert\pi_1-\pi_0\rVert_{\rm TV}\le\theta:=\prod_{i=a+1}^{b-1}(1-e^{-D_i}
)$, the passage from $Z_0$ to $S_{a+1}$ not increasing the distance. Hence
$\lvert\pi_1(\Phi)-\pi_0(\Phi)\rvert\le\theta(\sup\Phi-\inf\Phi)$, both
values are at least $\inf\Phi$, and $\lvert\log x-\log x'\rvert\le\lvert
x-x'\rvert/\min(x,x')$ gives the bound.
\end{proof}

\begin{remark}\label{rem:tuberate}
Theorem~\ref{thm:tube} and Corollary~\ref{cor:tubeends} need no chart and no
bound on the plaquettes, and they allow ends that enter averages; the price
is the rate. At $\beta_W=0$, $1-e^{-D_i}\le3.2\cdot10^{-4}\lvert\Sigma_i
\rvert$, and the constrained law of a tube of thin slabs is close to a
product; for $\beta_W\lvert\Sigma_i\rvert\le\frac1{72}$ and $\lvert\Sigma_i
\rvert\le100$ each factor is at most $1-e^{-1.04}<0.65$. For $\beta_W\ge2.3
\cdot10^{17}$, the range of Theorem~\ref{thm:badcross}, every nonempty slab
has $D_i\ge72\beta_W>1.6\cdot10^{19}$, and as $\prod_i(1-x_i)\ge1-\sum_ix_i$
the product is at least $\frac12$ for every tube of fewer than $\frac12
e^{1.6\cdot10^{19}}$ slabs; the bound then has no content on any lattice
that the rest of the paper uses. The rate is the minorisation constant of
the kernel across one interface, which uses only the oscillation of $\log
\Psi_i$; the coarea factors contribute $3.2\cdot10^{-4}$ per pair to it, and
the Wilson weight $72\beta_W$ per pair. A rate that does not degrade with
$\beta_W$ needs information on where in the fibre the law concentrates,
which is what the chart of Theorem~\ref{thm:badcross} supplies, at the cost
of the mass $p$ off the chart. The projected average does not improve the
rate: by Theorem~\ref{thm:projresponse}\textup{(i)} its pair factor has
mass in $[(\frac8{15})^3e^{-72\beta_W},512]$ times that of Haar measure, so
the oscillation per pair is $72\beta_W+3\log\frac{15}8+\log512>72\beta_W+8$,
and the Lipschitz constant $24\beta_W+180.5$ of
Theorem~\ref{thm:projresponse}\textup{(ii)} exceeds one at every $\beta_W$,
so it gives no contraction across an interface either.
\end{remark}

The ends that enter the averages are taken up once more, through
Lipschitz bounds in the end in place of oscillations. Fix a pair $k=(y,
\rho)$ based in $W$ and an end $e$ of Lemma~\ref{lem:endpairs}. In
case~(a), $e=u_b$ for some $b\ne0$, and $e$ enters only the path $P_{x_b}=
u_b\ell_b$ of $k$; in case~(b), $e=w_b$, and $e$ enters only $P_{x'_b}=
\ell_bw_b$. The \emph{links of the block of $e$} are the links $u_a$,
$a\ne0$, in case~(a), and $w_a$, $a\ne0$, in case~(b); they lie in $I_W$,
respectively off $A_W$, so they are fixed links of the fibre, and $e$ is
one of them. For a measurable function $W\ge0$ of the eight private links
$\ell=(\ell_0,\dots,\ell_7)$ that does not depend on $e$, and a value $c_k$,
put
\[
Z^W_k(c_k;e)=\int W\,d\nu_k ,
\]
where $\nu_k$ is the factor of $k$ at the value $c_k$, built
before~\eqref{eq:fibrevolume} from~\eqref{eq:densityformula}. For $W=1$
this is $\rho(c_k)$, and for $W=e^{-\beta_WS_{\mathrm{dep}}}$, with
$S_{\mathrm{dep}}$ the sum of $1-\frac12\ReTr U_p$ over the $36$
plaquettes that contain a private link of $k$ (Lemma~\ref{lem:relnorm}),
it is the integrated pair factor. No plaquette contains $e$ and a private
link of $k$: both are $\rho$-links, the two $\rho$-links of a plaquette
have the same coordinate $\rho$, and this coordinate is even for $e$ and
odd for a private link. On $R_0$ the average is the path link, so the part
of the fibre where $m>1$ is $\{\ell_0=c_k\}\times R_0(e)$, where $R_0(e)$
is the set of $(\ell_a)_{a\ne0}$ at which $m>1$ for $\ell_0=c_k$, and
there $\nu_k$ is Haar measure of the seven non-path links.

\begin{lemma}[the boundary $\{m=1\}$]\label{lem:endboundary}
Let $G=\SU(2)$, $r_0=\sqrt2\,\alpha$ and $B(p)=\{v:d(v,p)\le r_0\}$, and
fix $c_k$ and every link other than the private links of $k$ and the end.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The complement of $R_0(e)$ is $\prod_{a\ne0}A_a$, where
$A_a=B(u_a^{-1}c_k)\cap B(c_kw_a^{-1})$. For $W=1$ the part of $\rho(c_k)$ on $R_0$ is
$1-\prod_{a\ne0}\lambda(s_a)$, where $s_a=d(c_k^{-1}u_ac_k,w_a)$ and
$\lambda(s)=h(B(I)\cap B(z))$ for any $z$ with $d(I,z)=s$; in particular
$\lambda\le q$.
\item For every move $e\to e'$ of the end and every bounded measurable
$W\ge0$,
\begin{multline*}
\Bigl\lvert\int_{R_0(e)}W(c_k,\cdot)\,dh^{\otimes7}-\int_{R_0(e')}W(c_k,
\cdot)\,dh^{\otimes7}\Bigr\rvert\\
\le\frac7{8\sqrt2\,\pi}\,q^6\lVert W\rVert_\infty\,d(e,e')<3.4\cdot
10^{-8}\lVert W\rVert_\infty\,d(e,e').
\end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:haarsu2}\textup{(iii)}, $\delta(v,I)\le1$ exactly
when $d(v,I)\le r_0$. At $\ell_0=c_k$ the paths of offset zero give $v=I$,
and for $a\ne0$, by bi-invariance, $d(c_k^{-1}u_a\ell_a,I)\le r_0$ exactly
when $\ell_a\in B(u_a^{-1}c_k)$, and $d(c_k^{-1}\ell_aw_a,I)\le r_0$ exactly
when $\ell_a\in B(c_kw_a^{-1})$. So $m\le1$ exactly when $\ell_a\in A_a$ for
every $a\ne0$. The two centres are at distance $d(u_a^{-1}c_k,c_kw_a^{-1})=
d(c_k^{-1}u_a^{-1}c_k,w_a^{-1})=s_a$, inversion being an isometry. The
isometries of the round sphere act transitively on pairs of points at a
given distance and preserve $h$, so $h(A_a)=\lambda(s_a)\le h(B(I))=q$, and
the seven conditions bear on distinct coordinates.

(ii) In case~(a) only $A_b$ depends on $e$, through the centre $p=e^{-1}
c_k$, so the symmetric difference of $R_0(e)$ and $R_0(e')$ is $\prod_{a\ne
0,b}A_a$ times the symmetric difference of $A_b(e)$ and $A_b(e')$, which
lies in $B(p)\,\triangle\,B(p')$, $p'=e'^{-1}c_k$. Let $\gamma$ be a
geodesic of unit speed from $e$ to $e'$, of length $s=d(e,e')$, and $p_t=
\gamma(t)^{-1}c_k$. If $x\in B(p)\setminus B(p')$, the continuous function
$t\mapsto d(x,p_t)$ is at most $r_0$ at $t=0$ and larger at $t=s$, so $x$
lies on the sphere $\partial B(p_t)$ for some $t$; likewise for $B(p')
\setminus B(p)$. Since $\partial B(p_t)=p_t\Sigma$ with $\Sigma=\partial
B(I)$, the set $B(p)\triangle B(p')$ lies in the image of $\Phi(t,\sigma)=
\gamma(t)^{-1}c_k\sigma$ on $[0,s]\times\Sigma$. For fixed $t$ the map
$\sigma\mapsto\Phi(t,\sigma)$ is an isometry and $t\mapsto\Phi(t,\sigma)$
has unit speed, so by the area formula the image has volume at most $s\,
H^2(\Sigma)$. By Lemma~\ref{lem:haarsu2}, $\SU(2)$ is the unit sphere
$S^3\subset\R^4$, with $d$ equal to $\sqrt2$ times the angle and $h$ the
normalised surface measure; in these units $\Sigma$ is the two-sphere at
angle $\alpha$ from $I$, of area $4\pi\sin^2\alpha=\frac{7\pi}4$, as
$\sin\alpha=\frac{\sqrt7}4$, and the curve sweeps the angle $s/\sqrt2$. So
\[
h\bigl(B(p)\triangle B(p')\bigr)\le\frac s{\sqrt2}\cdot\frac{7\pi/4}{2\pi^2}
=\frac{7s}{8\sqrt2\,\pi},
\]
and the symmetric difference of $R_0(e)$ and $R_0(e')$ has measure at most
$q^6$ times this. In case~(b) the moving centre is $c_kw_b^{-1}$, and the
same argument applies with $\Phi(t,\sigma)=\sigma c_k\gamma(t)^{-1}$.
Finally $8\sqrt2\,\pi>35.54$, $\frac7{35.54}<0.19697$, and $q^6<1.706\cdot
10^{-7}$ by the proof of Lemma~\ref{lem:almosthaar}\textup{(i)}.
\end{proof}

So the motion of the boundary $\{m=1\}$ costs at most $3.4\cdot10^{-8}$ per
unit move of the end, for every coarse value and every configuration. The
law of the coarse value itself moves by a bounded amount in the
Kantorovich distance, with no condition at all.

\begin{proposition}[the coarse value moves Lipschitz]\label{prop:endkantorovich}
Let $G=\SU(2)$ and fix every link other than the private links of $k$ and
the end, with no condition on them. Let $W\ge0$ be an integrable function
of the private links that does not depend on $e$. Then $\int Z^W_k(c;e)\,
dh(c)=\int W\,dh^{\otimes8}$ for every $e$, and for every function
$\varphi$ on $\SU(2)$ that is $1$-Lipschitz for $d$ and every move $e\to
e'$,
\begin{multline*}
\Bigl\lvert\int\varphi(c)\bigl(Z^W_k(c;e)-Z^W_k(c;e')\bigr)\,dh(c)
\Bigr\rvert\\
\le1.858\,d(e,e')\int W\,dh^{\otimes8}.
\end{multline*}
\end{proposition}

\begin{proof}
The measures $\nu_k$ at the values $c\in\SU(2)$ disintegrate Haar measure
on the eight private links along $V^\sharp_k$, by the proof of
Lemma~\ref{lem:averagedensity}, so $\int\varphi(c)\,Z^W_k(c;e)\,dh(c)=\int
\varphi(V^\sharp_k(\ell;e))\,W(\ell)\,dh^{\otimes8}(\ell)$; $\varphi=1$ gives
the first claim. Fix $\ell$ and move $e$ along a geodesic of unit speed.
Write $V^\sharp_k=\ell_0e^Y$ with $Y=\chi N$. Only the path that contains
$e$ moves, and its $v_x$ moves at unit speed. Since $\delta(\cdot,I)$ is
$1$-Lipschitz for $d$, $m$ moves at speed at most $1$ and $\chi=\phi(m)$ at
most $2$. On the open set of times at which $\chi>0$, every $v_x$ has
$\delta(v_x,I)<1$, so $\lVert N\rVert\le\frac{14}{16}\sqrt2\,\alpha$, the
two paths of offset zero giving $0$, and $N$ moves at speed at most
$\frac1{16}\Lambda$; hence $Y$ moves at speed at most $\frac74\sqrt2\,\alpha
+\frac1{16}\Lambda<1.858$, by $\alpha<0.7228$ and $\Lambda<1.0927$. Where
$\chi=0$, $Y=0$, and $Y$ is continuous, so $Y$ is $1.858$-Lipschitz along
the move and $d(V^\sharp_k(\ell;e),V^\sharp_k(\ell;e'))\le\lVert Y-Y'
\rVert\le1.858\,d(e,e')$. Integrate against $W$.
\end{proof}

\begin{corollary}[the derivative in the mean over the coarse link]\label{cor:endmean}
In the setting of Lemma~\ref{lem:almosthaar}\textup{(iii)} with $E=\{e\}$,
an end of the pair $k$, write $Z(e;c_k)$ for $Z(e)$ as a function of the
coarse value $c_k$, the other coarse links being fixed. For every positive
Lipschitz function $\psi$ on $\SU(2)$ and every move $e\to e'$,
\[
\Bigl\lvert\log\frac{\int\psi\,Z(e;\cdot)\,dh}{\int\psi\,Z(e';\cdot)\,dh}
\Bigr\rvert\le\Bigl(3\sqrt2\,\beta_W+1.858\,\frac{\operatorname{Lip}\psi}
{\min\psi}\Bigr)\,d(e,e'),
\]
uniformly in the other links off $A^-_W$ and in the other coarse links.
\end{corollary}

\begin{proof}
Write $\lambda Q^-=\beta_W(S_{\mathrm{dep}}+S_e+S_{\mathrm r})$, with $S_e$
the sum of $1-\frac12\ReTr U_p$ over the plaquettes that contain $e$ and a
link of $A^-_W$, none of which contains a private link of $k$, and
$S_{\mathrm r}$ the sum over the other plaquettes that contain a link of
$A^-_W$; $S_{\mathrm r}$ depends neither on $e$ nor on the private links of
$k$. By Lemma~\ref{lem:endpairs} only the factor $\nu_k$ of $\nu^-_c$
depends on $e$, and only it depends on $c_k$. So, with $\zeta$ the links of
$A^-_W$ other than the private links of $k$,
\begin{gather*}
Z(e;c_k)=\int d\Xi(\zeta)\,e^{-\beta_WS_e(e,\zeta)}\,Z^{W_\zeta}_k(c_k;e),\\
W_\zeta=e^{-\beta_WS_{\mathrm{dep}}(\cdot,\zeta)},
\end{gather*}
where $\nu_k$ in $Z^{W_\zeta}_k$ is taken at the inside links in $\zeta$,
and $d\Xi$ does not depend on $e$ or $c_k$. By
Proposition~\ref{prop:endkantorovich} applied to $\psi/\operatorname{Lip}
\psi$, the integral $I_\zeta(e)=\int\psi\,Z^{W_\zeta}_k(\cdot;e)\,dh$
satisfies $\lvert I_\zeta(e)-I_\zeta(e')\rvert\le1.858\operatorname{Lip}
\psi\,d(e,e')\int W_\zeta\,dh^{\otimes8}$, and $\int W_\zeta\,dh^{\otimes8}=
\int Z^{W_\zeta}_k(\cdot;e)\,dh\le I_\zeta(e)/\min\psi$. The link $e$ lies
in six plaquettes, and a move of $e$ by $d(e,e')$ changes each
$1-\frac12\ReTr U_p$ by at most $d(e,e')/\sqrt2$, by the proof of
Lemma~\ref{lem:wilsononly}. So the integrand at $e'$ is at most
$e^{(3\sqrt2\beta_W+1.858\operatorname{Lip}\psi/\min\psi)d(e,e')}$ times
the integrand at $e$, for every $\zeta$; integrate and exchange $e$ and
$e'$.
\end{proof}

For a fixed coarse value the derivative needs the part of the pair factor
on $R_1\cup R_2$, and this is where the relative chart of
Lemma~\ref{lem:relchart} enters. Its hypothesis bears on the links of the
block of the end only.

\begin{lemma}[the derivative on the relative chart]\label{lem:endchart}
Let $G=\SU(2)$ and $\beta_W\ge0$, and let the end $e$ move along a geodesic
to $e'$ while the links of the block of $e$ stay within $\frac1{32}$ of
$I$; the other links are arbitrary. Let $W(\ell)=\int e^{-\beta_W
S_{\mathrm{dep}}(\ell,\zeta)}\,\omega(d\zeta)$ for a nonzero finite measure
$\omega$ on the values $\zeta$ of the links other than the private links of
$k$. Take $Z^W_k$ in the version $\int W(\Gamma(\xi))\,D(\xi)^{-1}d\xi$ of
Lemma~\ref{lem:relchart}\textup{(iv)}, with $\xi_a=g^{-1}\ell_a$ and
$\Gamma(\xi)=(G(\xi),G(\xi)\xi)$ in case~\textup{(a)}, and $\xi_a=\ell_a
g^{-1}$ and $\Gamma(\xi)=(G(\xi),\xi G(\xi))$ in case~\textup{(b)}; it
agrees with $\int W\,d\nu_k$ for almost every $c_k$. Then for every $c_k$,
\begin{gather*}
\Bigl\lvert\log\frac{Z^W_k(c_k;e)}{Z^W_k(c_k;e')}\Bigr\rvert\le L_*\,
d(e,e'),\\
L_*=128.07\,\beta_W+\bigl(180.4+50.6\,\mathcal A_{\mathrm{tie}}\bigr)\,
e^{72\beta_W},
\end{gather*}
with $\mathcal A_{\mathrm{tie}}<\infty$ of Proposition~\ref{prop:tiearea}.
\end{lemma}

\begin{proof}
Case~(a). By Lemma~\ref{lem:relchart}, applied along the move, the
equation $V^\sharp_k=c_k$ has for every $\xi$ the unique solution
$G(\xi)$, and $Z=Z^W_k(c_k;e)=\int f\,d\xi$ with $f=(W\circ\Gamma)/D$. Let
$e'$ lie at distance $\delta\le0.08$ along the geodesic, with $G',\Gamma',
D',f',Z'$.

\emph{The weight.} By Lemma~\ref{lem:relchart}\textup{(ii)}, $d(G,G')\le
L\delta$ with $L<2.064$, and the eight links of $\Gamma(\xi)$, which are
$G$ and $G\xi_a$, move by $d(G,G')$ each. Each lies in six plaquettes of
$S_{\mathrm{dep}}$, and a link that moves by $\varepsilon$ changes
$1-\frac12\ReTr U_p$ by at most $\varepsilon/\sqrt2$, by the proof of
Lemma~\ref{lem:wilsononly}; so for every $\zeta$, $\lvert S_{\mathrm{dep}}
(\Gamma'(\xi),\zeta)-S_{\mathrm{dep}}(\Gamma(\xi),\zeta)\rvert\le24\sqrt2\,
L\delta<70.06\,\delta$, and $\lvert W\circ\Gamma'-W\circ\Gamma\rvert\le
(e^{70.06\beta_W\delta}-1)\,W\circ\Gamma$.

\emph{The Jacobian.} By Lemma~\ref{lem:relchart}\textup{(iii)}, $D$ and
$D'$ lie in $[(1-\lambda)^3,(1+\lambda)^3]$, the ratio of whose ends is less
than $1.828$. So $D'^{-1}\le1.828\,D^{-1}$, and with $\varDelta=\log D-\log
D'$, $\lvert D^{-1}-D'^{-1}\rvert=D^{-1}\lvert1-e^{\varDelta}\rvert\le1.828
\,D^{-1}\lvert\varDelta\rvert$. Hence
\[
\int\lvert f-f'\rvert\,d\xi\le1.828\bigl(e^{70.06\beta_W\delta}-1\bigr)Z+
1.828\int f\,\lvert\varDelta\rvert\,d\xi .
\]
Since $0\le S_{\mathrm{dep}}\le72$, $\sup W\le e^{72\beta_W}\inf W$, so $\sup
f\le1.828\,e^{72\beta_W}\inf f\le1.828\,e^{72\beta_W}Z$, $d\xi$ being a
probability. By Proposition~\ref{prop:jreduce}, whose hypotheses for
$B=\SU(2)^7$ are those of the lemma (Theorem~\ref{thm:jholds}),
$\int\lvert\varDelta\rvert\,d\xi\le(53.96+15.134\,\mathcal A_{\mathrm{tie}})
\,\delta$. So $\lvert Z'-Z\rvert\le\varepsilon(\delta)Z$ with
\begin{multline*}
\varepsilon(\delta)=1.828\bigl(e^{70.06\beta_W\delta}-1\bigr)\\
+1.828^2e^{72\beta_W}\bigl(53.96+15.134\,\mathcal A_{\mathrm{tie}}\bigr)
\delta .
\end{multline*}
Divide the geodesic into $n$ equal steps; then $\lvert\log Z(e)-\log Z(e')
\rvert\le-n\log(1-\varepsilon(d(e,e')/n))$, which tends to $(1.828\cdot
70.06\,\beta_W+1.828^2e^{72\beta_W}(53.96+15.134\,\mathcal A_{\mathrm{tie}}
))\,d(e,e')$. Finally $1.828\cdot70.06<128.07$, $1.828^2<3.3416$, $3.3416
\cdot53.96<180.4$ and $3.3416\cdot15.134<50.6$.

Case~(b). The last part of Lemma~\ref{lem:relchart} gives (i)--(iv) in the
coordinates $\xi_a=\ell_ag^{-1}$ with $\lambda_w\le\lambda$ and $L_w\le L$,
the eight private links $G$ and $\xi_aG$ moving by $d(G,G')$. The inversion
$\mathfrak i$ of the proof of Theorem~\ref{thm:jholds} maps the
configuration to one of case~(a) whose links of the block of the moving
link are within $\frac1{32}$ of $I$, preserves Haar measure and $D$, and so
gives the same bound on $\int\lvert\varDelta\rvert\,d\xi$. The rest is
unchanged.
\end{proof}

The links of the block of $e$ are the inside $\rho$-links of $B(y)$ in
case~(a) and of $B(y+e_\rho)$ in case~(b), and these are non-path active
links of the pair $(y-e_\rho,\rho)$, respectively $(y+e_\rho,\rho)$, based
at the block across the end. The reconstruction $R(c)$ is $I$ on the links
inside the blocks, so the hypothesis of Lemma~\ref{lem:endchart} holds
whenever the block across the end, $y-e_\rho$ in case~(a) and $y+e_\rho$ in
case~(b), is good for labels of radius $r\le\frac1{32}$ at the two values
of the end; the labels of Sec.~\ref{ssec:factorisation} have $r\le10^{-4}$.

\begin{corollary}[the derivative in an end]\label{cor:endchart}
In the setting of Lemma~\ref{lem:almosthaar}\textup{(iii)} with $E=\{e\}$,
suppose that the links of the block of $e$ stay within $\frac1{32}$ of $I$
along the geodesic from $e$ to $e'$. Then, with the factor of $k$ in the
version of Lemma~\ref{lem:endchart}, for every coarse field
\begin{multline*}
\Bigl\lvert\log\frac{Z(e)}{Z(e')}\Bigr\rvert\\
\le\Bigl(132.32\,\beta_W+\bigl(180.4+50.6\,\mathcal A_{\mathrm{tie}}\bigr)
e^{72\beta_W}\Bigr)\,d(e,e'),
\end{multline*}
uniformly in the other links off $A^-_W$.
\end{corollary}

\begin{proof}
Use the decomposition of the proof of Corollary~\ref{cor:endmean}, apply
Lemma~\ref{lem:endchart} with $\omega=\delta_\zeta$ at each $\zeta$, and
bound the plaquettes through $e$ as there; $L_*+3\sqrt2\,\beta_W$ has the
stated constants, as $128.07+3\sqrt2<132.32$.
\end{proof}

The same bound replaces the oscillation of the ends in
Corollary~\ref{cor:tubeends}.

\begin{corollary}[mixed differences along a tube]\label{cor:tubederiv}
Let $G=\SU(2)$, $\beta_W\ge0$, and let $W$, $\rho$, the slabs, $a$, $b$,
$E_a$, $E_b$, $a_0,a_1,b_0,b_1$ and $Z_{ij}$ be as in
Corollary~\ref{cor:tubeends}. Suppose that for every link $e$ of $E_a$ that
enters an average of a pair based in $W$, every link of the block of $e$
lies within $\frac1{32}$ of $I$, at each of its values if it belongs to
$E_a\cup E_b$. Put $L_e=3\sqrt2\,\beta_W+L_*$ for these links of $E_a$,
$L_e=3\sqrt2\,\beta_W$ for the links of $E_a$ that enter no such average,
and $\Lambda_a=\sum_{e\in E_a}L_e\,d(a_{0,e},a_{1,e})$. Then, with the
factors of the pairs in the version of Lemma~\ref{lem:endchart},
\[
\Bigl\lvert\log\frac{Z_{11}Z_{00}}{Z_{10}Z_{01}}\Bigr\rvert\le\bigl(e^{2
\Lambda_a}-1\bigr)\prod_{i=a+1}^{b-1}\bigl(1-e^{-D_i}\bigr).
\]
If $E_b$ satisfies the same hypothesis, and $\Lambda_b$ is defined in the
same way, then also
\[
\Bigl\lvert\log\frac{Z_{11}Z_{00}}{Z_{10}Z_{01}}\Bigr\rvert\le\bigl(e^{2
\Lambda_a}-1\bigr)\bigl(e^{2\Lambda_b}-1\bigr)\prod_{i=a+1}^{b-2}\bigl(1-
e^{-D_i}\bigr).
\]
\end{corollary}

\begin{proof}
In the proof of Corollary~\ref{cor:tubeends}, $\mathcal A_{a_i}(s)$ is the
integral of the factors of the slabs $1,\dots,a$ with $S_{a+1}=s$; it
contains the private links of every pair whose average contains a link of
$E_a$, and the links of $A^-_W$ in every plaquette through a link of $E_a$.
Move the links of $E_a$ from $a_0$ to $a_1$ one at a time along geodesics;
the links of the blocks stay within $\frac1{32}$ of $I$, since the
geodesic ball of radius $\frac1{32}$ is convex. A link $e$ enters the
integrand through the plaquettes that contain it, each of which changes by
at most $d/\sqrt2$, and, if it enters an average, through the factor
$\nu_k$ of the one pair $k$ whose average contains it
(Lemma~\ref{lem:endpairs}), whose private links enter the integrand
otherwise only through $S_{\mathrm{dep}}$. As in the proof of
Corollary~\ref{cor:endchart}, Lemma~\ref{lem:endchart} with $\omega=
\delta_\zeta$ at every value $\zeta$ of the other variables gives
$e^{-\Lambda_a}\le\mathcal A_{a_1}(s)/\mathcal A_{a_0}(s)\le e^{\Lambda_a}$
for every $s$. So the function $\Phi=\mathcal A_{a_1}/\mathcal A_{a_0}$ of
that proof satisfies $\sup\Phi\le e^{2\Lambda_a}\inf\Phi$, and the rest of
that proof gives the first bound.

For the second, let $\iota_j$ be the law of $S_{b-1}$ under the measure
with $a_0$ on $E_a$ and $b_j$ on $E_b$. Its density is proportional to
$\mathcal L(s)\,\mathcal R_{b_j}(s)$, where $\mathcal L(s)$ is the
integral of the factors of the slabs $1,\dots,b-1$ with $S_{b-1}=s$, and
$\mathcal R_{b_j}(s)$ that of $\Psi_{b-1}(s,\cdot)$ and of the factors of
the slabs $b,\dots,L-1$. Only $\mathcal R_{b_j}$ depends on $b_j$, and it
integrates the private links of every pair whose average contains a link
of $E_b$; the argument above gives $e^{-\Lambda_b}\le\mathcal R_{b_1}(s)/
\mathcal R_{b_0}(s)\le e^{\Lambda_b}$ for every $s$, so $d\iota_1/d\iota_0
\le e^{2\Lambda_b}$ and $\lVert\iota_1-\iota_0\rVert_{\rm TV}\le e^{2
\Lambda_b}-1$. Given $S_{i+1}$, for $a+1\le i\le b-2$, the law of $S_i$
under either measure is the backward kernel of the proof of
Corollary~\ref{cor:tubeends}, which does not depend on $b_j$ and contracts
the total variation distance by the factor $1-e^{-D_i}$. Hence the laws
$\pi_j$ of $S_{a+1}$ satisfy $\lVert\pi_1-\pi_0\rVert_{\rm TV}\le(e^{2
\Lambda_b}-1)\prod_{i=a+1}^{b-2}(1-e^{-D_i})$, and $\lvert\pi_1(\Phi)-
\pi_0(\Phi)\rvert\le\lVert\pi_1-\pi_0\rVert_{\rm TV}(\sup\Phi-\inf\Phi)$
ends the proof as before.
\end{proof}

For ends that enter no average the hypothesis is empty and $L_e=3\sqrt2\,
\beta_W$; the second bound is then a mixed difference in the form of
Corollary~\ref{cor:badcrossratio}, without a chart and without a bound on
the plaquettes, at the rate of Theorem~\ref{thm:tube}. For ends in the
averages the constant $L_*$ contains $e^{72\beta_W}$: the jumps of $\log D$
across the ties are integrated against Haar measure in
Proposition~\ref{prop:jreduce}, and the weight $e^{-\beta_W
S_{\mathrm{dep}}}$ can exceed its mean by that factor on the set they sweep.
Neither $L_*$ nor the rate of Theorem~\ref{thm:tube} has content in the
range $\beta_W\ge2.3\cdot10^{17}$ of Theorem~\ref{thm:badcross}
(Remark~\ref{rem:tuberate}).

The factor $e^{72\beta_W}$ in $L_*$ comes from bounding the weight
$f=(W\circ\Gamma)/D$ of Lemma~\ref{lem:endchart} by its supremum on the sets
swept by the events and the ties. Along the curves used below the
logarithm of $W\circ\Gamma$ is Lipschitz with a constant linear in
$\beta_W$, and integral-geometric trace inequalities replace the
supremum by the integral. The ties are counted by a crossing number.

Write $\mathcal P$ for the set of parameters $P=(c_k,(u_b,w_b)_{b\ne0})$
with $d(u_b,I)\le\frac1{32}$ for every $b\ne0$, and $Z_a(P)$ for the set
$Z_a$ of Proposition~\ref{prop:jreduce} at $P$. For $b\ne0$, $\xi\in
\SU(2)^7$ and a unit vector $\eta\in\mathfrak{su}(2)$ let $C_{b,\xi,\eta}$
be the orbit of $\xi$ under the flow $\Theta_s$ that replaces $\xi_b$ by
$\xi_be^{s\eta}$ and fixes the other coordinates. Since $\eta$ has the
eigenvalues $\pm i/\sqrt2$, the orbit is a great circle in the factor $b$,
of length $T_0=2\sqrt2\,\pi$, run at unit speed, and $\Theta_s$ preserves
Haar measure.

\begin{definition}\label{def:tiecross}
The \emph{crossing number} $\mathfrak b_{\mathrm{tie}}$ is the supremum
of $\#(Z_a(P)\cap C_{b,\xi,\eta})$ over $a,b\ne0$, $P\in\mathcal P$, $\xi
\in\SU(2)^7$ and unit vectors $\eta$, among the intersections that are
finite.
\end{definition}

\begin{lemma}[crossings]\label{lem:tiecross}
\textup{(i)} $\mathfrak b_{\mathrm{tie}}<\infty$.
\textup{(ii)} For fixed $a$, $b$, $P$ and $\eta$, the set of $\xi$ for
which $Z_a(P)\cap C_{b,\xi,\eta}$ is infinite is Haar-null.
\end{lemma}

\begin{proof}
(i) By the proof of Proposition~\ref{prop:tiearea}, $Z_a(P)$ is a
definable family over $\mathcal P$ in $\R_{\mathrm{an}}$. With $\eta=n/
\sqrt2$, $n^2=-1$, $\xi_be^{s\eta}=\xi_b(\cos\frac s{\sqrt2}+\sin\frac s
{\sqrt2}\,n)$, and $\sin$ and $\cos$ on $[0,2\pi]$ are restricted analytic,
so the sets $\{s\in[0,T_0):\Theta_s\xi\in Z_a(P)\}$ form a definable family
of subsets of $\R$ with the parameters $(a,b,P,\xi,\eta)$. By uniform
finiteness \cite[Ch.~3]{Dri98} there is an $N$ such that every finite
member has at most $N$ points.

(ii) An infinite definable subset of $[0,T_0)$ contains an open interval.
On that interval the orbit lies in the $C^1$ hypersurface $Z=Z_a(P)$, so
its velocity, the left-invariant field $\eta$ in the factor $b$, is
tangent to $Z$ there, that is $\ip{\nu_b}\eta=0$, where $\nu=(\nu_c)_{c\ne
0}$ is a unit normal of $Z$ written in the left-invariant frame. So $\xi$
lies in $\Psi(Z^0\times[0,T_0])$, where $Z^0=\{z\in Z:\ip{\nu_b(z)}\eta
=0\}$ and $\Psi(z,s)=\Theta_s z$. The map $\Psi$ is $C^1$ on $Z\times\R$,
and its Jacobian is $\lvert\ip{\nu_b}\eta\rvert$: each $\Theta_s$ is an
isometry, and its differential maps the field $\eta$ at $z$ to the field
$\eta$ at $\Theta_sz$, as $\operatorname{Ad}(e^{-s\eta})\eta=\eta$. By the
area formula \cite[3.2.20]{Fed69} the image of $Z^0\times[0,T_0]$ is
null.
\end{proof}

\begin{lemma}[traces on curves]\label{lem:traces}
Let $\gamma$ be a curve of length $T$ run at unit speed and $w>0$ a
function on it such that $w\circ\gamma$ is Lipschitz and $\lvert(\log w
\circ\gamma)'\rvert\le K$ almost everywhere. If $\gamma$ is closed, then
$\sup w\circ\gamma\le(\frac1T+\frac K2)\int_0^Tw(\gamma(s))\,ds$; if
$\gamma$ is a segment, then $\sup w\circ\gamma\le(\frac1T+K)\int_0^Tw(
\gamma(s))\,ds$.
\end{lemma}

\begin{proof}
For $s_0,s$ let $\Gamma(s,s_0)$ be the shorter arc of a closed curve
between them, or the interval between them on a segment. Then $w(\gamma(
s_0))\le w(\gamma(s))+\int_{\Gamma(s,s_0)}\lvert(w\circ\gamma)'\rvert\le w(
\gamma(s))+K\int_{\Gamma(s,s_0)}w\circ\gamma$. Average over $s$: a point
$u$ lies in $\Gamma(s,s_0)$ for a set of $s$ of measure at most $\frac T2$
on a closed curve and at most $T$ on a segment.
\end{proof}

\begin{proposition}[the ties against a weight]\label{prop:tiecrofton}
Let $a\ne0$, $P\in\mathcal P$, $Z=Z_a(P)$, and let $w>0$ be a Lipschitz
function on $\SU(2)^7$ with $\lvert\frac d{ds}\log w(\Theta_s\xi)\rvert
\le K$ almost everywhere, for every $b$, $\xi$ and unit $\eta$. Then
\[
V^{-7}\int_Zw\,dH^{20}\le14\,\mathfrak b_{\mathrm{tie}}\Bigl(\frac1{T_0}
+\frac K2\Bigr)\int w\,d\xi .
\]
\end{proposition}

\begin{proof}
Fix $b$ and $\eta$, and let $\Psi(z,s)=\Theta_sz$ on $Z\times[0,T_0)$,
with Jacobian $\lvert\ip{\nu_b}\eta\rvert$ as in the proof of
Lemma~\ref{lem:tiecross}. A point $x$ has one preimage $(z,s)$ for each
$z\in Z\cap C_{b,x,\eta}$, the flow having period $T_0$. The area formula
with the function $(z,s)\mapsto w(z)$ gives
\[
T_0\int_Zw\,\lvert\ip{\nu_b}\eta\rvert\,dH^{20}=\int\sum_{z\in Z\cap
C_{b,x,\eta}}w(z)\,d\mathrm{vol}(x) .
\]
For almost every $x$ the sum has at most $\mathfrak b_{\mathrm{tie}}$
terms, by Lemma~\ref{lem:tiecross}, and by Lemma~\ref{lem:traces} it is at
most $\mathfrak b_{\mathrm{tie}}(\frac1{T_0}+\frac K2)\int_0^{T_0}w(
\Theta_sx)\,ds$. Since $\Theta_s$ preserves Haar measure,
\[
\int\!\!\int_0^{T_0}w(\Theta_sx)\,ds\,d\mathrm{vol}(x)=T_0\int w\,
d\mathrm{vol},
\]
so
\[
\int_Zw\,\lvert\ip{\nu_b}\eta\rvert\,dH^{20}\le\mathfrak b_{\mathrm{tie}}
\Bigl(\frac1{T_0}+\frac K2\Bigr)\int w\,d\mathrm{vol} .
\]
The mean of $\lvert\ip{\nu_b}\eta\rvert$ over the unit sphere of
$\mathfrak{su}(2)\cong\R^3$ is $\frac12\lvert\nu_b\rvert$, and $\sum_b
\lvert\nu_b\rvert\ge(\sum_b\lvert\nu_b\rvert^2)^{1/2}=1$. Average over
$\eta$, sum over the seven values of $b$ and divide by $V^7$.
\end{proof}

With $w=1$ and $K=0$ this is an explicit form of
Proposition~\ref{prop:tiearea}.

\begin{corollary}\label{cor:tieareab}
$\mathcal A_{\mathrm{tie}}\le14\,\mathfrak b_{\mathrm{tie}}/T_0<1.5756\,
\mathfrak b_{\mathrm{tie}}$, so that $L_*\le128.07\,\beta_W+(180.4+79.73\,
\mathfrak b_{\mathrm{tie}})e^{72\beta_W}$.
\end{corollary}

\begin{proof}
$14/(2\sqrt2\,\pi)<1.57556$ and $50.6\cdot1.5756<79.73$.
\end{proof}

\begin{proposition}[the Jacobian across the ties against the weight]\label{prop:jweighted}
Let $B=\SU(2)^7$, let the links $u_a$, $a\ne0$, and the move of one link
$u_b$ or $w_b$ be as in Theorem~\ref{thm:relresponse}, take the
coordinates $\xi_a=g^{-1}\ell_a$, and let $W$ be as in
Lemma~\ref{lem:endchart}. Let $e'$ lie at distance $\delta\le0.08$ from
$e$ along the geodesic, and let $f=(W\circ\Gamma)/D$ and $\varDelta=\log
D-\log D'$. Then
\[
\int f\,\lvert\varDelta\rvert\,d\xi\le C(\beta_W)\,\delta\int f\,d\xi
\]
with
\[
C(\beta_W)=3934+242610\,\beta_W+\mathfrak b_{\mathrm{tie}}\bigl(43.59+
14888\,\beta_W\bigr).
\]
\end{proposition}

\begin{proof}
Write $w=W\circ\Gamma$. A private link lies in six plaquettes of
$S_{\mathrm{dep}}$, and a link that moves by $\varepsilon$ changes $1-\frac
12\ReTr U_p$ by at most $\varepsilon/\sqrt2$; so for every $\zeta$ the
ratio of $e^{-\beta_WS_{\mathrm{dep}}(\ell,\zeta)}$ at two values of the
eight links is at most $e^{3\sqrt2\beta_W\sum_jd(\ell_j,\ell'_j)}$, and
the same holds for $W$. By Lemma~\ref{lem:relchart}\textup{(iii)}, $D$
takes values in $[D_-,D_+]$ with $D_+/D_-<1.828$, so $w/D_+\le f\le w/
D_-$ almost everywhere. We follow the proof of
Proposition~\ref{prop:jreduce}, whose three parts bound $\lvert
\varDelta\rvert$ pointwise.

\emph{Where the type is kept.} Off the $\xi$ that meet an event,
$\lvert\varDelta\rvert\le11.87\,\delta+\sum_t1.9811\lvert\nabla h_2
\rvert$, and the first term contributes $11.87\,\delta\int f\,d\xi$.

\emph{The events.} Fix an event of index $a$, the coordinates $\xi_c$,
$c\ne a$, and the coordinate $v=\tilde u_a(G(\xi))\xi_a$ of the proof of
Proposition~\ref{prop:jreduce}, with $t=\omega\delta$, $\omega<1.1825$.
Write $v=\exp(\theta\nu)$. The $\xi$ that meet the event during the move
lie in $\{\lvert h\rvert\le t\}$ and in $\{0.4\le f_{x_a}\le1.1\}$, and
$f_{x_a}=2\sqrt2\sin\frac\theta2$. So on each ray of fixed $\nu$ they
form a set $I_\nu$ of length at most $2t/1.154<1.7332\,t$ inside the
interval $J=\{\theta:0.4\le2\sqrt2\sin\frac\theta2\le1.1\}=[\theta_-,
\theta_+]$, with $\sin^2\theta_-=4\cdot\frac1{50}\cdot\frac{49}{50}=0.0784$,
$\theta_+<0.7990$ and $\lvert J\rvert>0.515099$. Along the ray $v$ moves at
speed $\sqrt2$ per unit of $\theta$, $\xi_a$ at speed at most $\sqrt2/
0.9054<1.5620$, $G$ at speed at most $2.140\cdot1.5620<3.3427$, and the
eight links $G$, $G\xi_c$ together at speed at most $8\cdot3.3427+1.5620$;
so $\lvert\frac d{d\theta}\log w\rvert\le K_\theta=3\sqrt2(8\cdot3.3427+
1.5620)\beta_W<120.09\,\beta_W$. By Lemma~\ref{lem:traces} on the segment
$J$, with Haar density $\frac2\pi\sin^2\theta$ and $\sin^2\theta\le0.5146$
on $J$,
\begin{multline*}
\int_{I_\nu}w\,\tfrac2\pi\sin^2\theta\,d\theta\le\tfrac2\pi\,0.5146\,
\lvert I_\nu\rvert\Bigl(\frac1{\lvert J\rvert}+K_\theta\Bigr)\int_Jw\,
d\theta\\
\le\frac{0.5146}{0.0784}\,1.7332\,t\,(1.9414+K_\theta)\int_Jw\,
\tfrac2\pi\sin^2\theta\,d\theta .
\end{multline*}
Integrating over $\nu$, and passing between $v$ and $\xi_a$ with the
factors $1.348$ and $1.0946^3<1.3115$ of the bi-Lipschitz map $\xi_a
\mapsto v$, the set $S$ of $\xi$ that meet the event satisfies $\int_S
w\,d\xi\le20.113\,t\,(1.9414+K_\theta)\int w\,d\xi$, and hence, as
$D_+/D_-<1.828$ and $1.828\cdot20.113<36.77$,
\[
\int_Sf\,d\xi\le36.77\,t\,(1.9414+K_\theta)\int f\,d\xi .
\]
On $S$, $\lvert\varDelta\rvert<0.6034$. The $77$ events therefore
contribute at most $77\cdot0.6034\cdot36.77\cdot1.1825\,\delta(1.9414+
K_\theta)\int f<2020.2\,\delta(1.9414+120.09\,\beta_W)\int f$.

\emph{The ties.} By the area and coarea formulas of the proof of
Proposition~\ref{prop:jreduce}, applied to the function $1.9811\lvert
\nabla_\xi H\rvert\,w/D_-$, which dominates $1.9811\lvert\nabla_\xi H
\rvert f$ almost everywhere,
\begin{multline*}
\int f\sum_{t:\,\xi\in Z_a(t)}1.9811\lvert\nabla h_2\rvert\,d\xi\\
\le\frac{1.9811\cdot1.0913}{D_-}\int_0^\delta V^{-7}\!\int_{Z_a(t)}w\,
dH^{20}\,dt .
\end{multline*}
Along the flow $\Theta_s$ the coordinate $\xi_b$ moves at unit speed, $G$
at speed at most $2.140$ by the proof of Proposition~\ref{prop:jreduce},
and the eight links together at speed at most $8\cdot2.140+1$; so $w$
satisfies the hypothesis of Proposition~\ref{prop:tiecrofton} with $K=3
\sqrt2\cdot18.12\,\beta_W<76.877\,\beta_W$, at every parameter $t$ of the
move. With $\int w\,d\xi\le D_+\int f\,d\xi$ the ties of index $a$
contribute at most
\[
1.9811\cdot1.0913\cdot1.828\cdot14\,\mathfrak b_{\mathrm{tie}}\Bigl(
\frac1{T_0}+38.4385\,\beta_W\Bigr)\delta\int f\,d\xi ,
\]
and the seven indices at most $\mathfrak b_{\mathrm{tie}}(43.59+14888\,
\beta_W)\,\delta\int f$, by $7\cdot1.9811\cdot1.0913<15.134$, $25.592/T_0<
2.8802$ and $25.592\cdot38.4385<983.72$.

\emph{Conclusion.} $11.87+2020.2\cdot1.9414<3934$ and $2020.2\cdot120.09<
242610$.
\end{proof}

\begin{theorem}[the derivative on the chart, linear in $\beta_W$]\label{thm:endlinear}
In the setting of Lemma~\ref{lem:endchart}, for every $c_k$,
\begin{gather*}
\Bigl\lvert\log\frac{Z^W_k(c_k;e)}{Z^W_k(c_k;e')}\Bigr\rvert\le
L_\natural\,d(e,e'),\qquad L_\natural=\min(L_*,L_{\mathrm{lin}}),\\
L_{\mathrm{lin}}=7192+443620\,\beta_W+\mathfrak b_{\mathrm{tie}}\bigl(
79.69+27216\,\beta_W\bigr).
\end{gather*}
\end{theorem}

\begin{proof}
For $\delta\le0.08$ the proof of Lemma~\ref{lem:endchart} gives
\[
\int\lvert f-f'\rvert\,d\xi\le1.828\bigl(e^{70.06\beta_W\delta}-1\bigr)Z
+1.828\int f\lvert\varDelta\rvert\,d\xi .
\]
Bound the last integral by
Proposition~\ref{prop:jweighted} in place of $\sup f$, so that $\lvert Z'-Z
\rvert\le\varepsilon(\delta)Z$ with $\varepsilon(\delta)=1.828(e^{70.06
\beta_W\delta}-1)+1.828\,C(\beta_W)\delta$. Subdividing the geodesic as
there, $\lvert\log Z(e)-\log Z(e')\rvert\le(128.07\,\beta_W+1.828\,C(
\beta_W))\,d(e,e')$, and $1.828\cdot3934<7192$, $128.07+1.828\cdot242610
<443620$, $1.828\cdot43.59<79.69$, $1.828\cdot14888<27216$. In
case~\textup{(b)} the inversion $\mathfrak i$ of the proof of
Lemma~\ref{lem:endchart} maps the configuration to one of case~(a); it
preserves Haar measure, $D$ and $\int f\,d\xi$, and maps $W$ to $W\circ
\mathfrak i$. The proof of Proposition~\ref{prop:jweighted} uses $W$ only
through the bound $e^{3\sqrt2\beta_W\sum_jd(\ell_j,\ell'_j)}$ on its
ratio at two values of the eight links, which $W\circ\mathfrak i$
satisfies, inversion being an isometry. So
Proposition~\ref{prop:jweighted} holds in case~(b) with the same
constant.
\end{proof}

The constant $L_{\mathrm{lin}}$ is linear in $\beta_W$. For $\beta_W\ge
0.08$ its part free of $\mathfrak b_{\mathrm{tie}}$ is smaller than the
part of $L_*$ free of $\mathcal A_{\mathrm{tie}}$, and in the range
$\beta_W\ge2.3\cdot10^{17}$ of Theorem~\ref{thm:badcross} it replaces a
factor $e^{72\beta_W}$ by a factor of order $\beta_W$.\footnote{At
$\beta_W=1$ and $\mathfrak b_{\mathrm{tie}}=1$, $L_{\mathrm{lin}}=
478107.69$, while the part $180.4\,e^{72}$ of $L_*$ alone exceeds
$3\cdot10^{33}$. At $\beta_W=0.08$ the two parts free of the ties are
$42681.6$ and more than $5\cdot10^4$.} Fig.~\ref{fig:endslinear} compares the
two constants.

\begin{figure}[t]
\centering
\includegraphics[width=0.95\columnwidth]{figures/fig_endslinear.png}
\caption{The derivative in an end (Theorem~\ref{thm:endlinear}):
$\log_{10}$ of $L_*=128.07\,\beta_W+(180.4+50.6\,\mathcal
A_{\mathrm{tie}})e^{72\beta_W}$, with $\mathcal A_{\mathrm{tie}}<1.5756\,
\mathfrak b_{\mathrm{tie}}$ (red), and of $L_{\mathrm{lin}}=7192+443620\,
\beta_W+\mathfrak b_{\mathrm{tie}}(79.69+27216\,\beta_W)$ (blue), over
$\beta_W$ and the tie length $\mathfrak b_{\mathrm{tie}}$.}
\label{fig:endslinear}
\end{figure}

The hypothesis of Lemma~\ref{lem:endchart} bears on the links of the block
of the end. It may bear on the other block instead.

\begin{lemma}[the other block]\label{lem:endotherblock}
Lemma~\ref{lem:endchart} and Theorem~\ref{thm:endlinear} hold, with the
same constants, when the inside $\rho$-links of the other block of the
pair, the $w_a$ in case~\textup{(a)} and the $u_a$ in case~\textup{(b)},
$a\ne0$, stay within $\frac1{32}$ of $I$ along the move, the links of the
block of the end being arbitrary. The version of $Z^W_k$ is then taken in
the coordinates $\xi_a=\ell_ag^{-1}$ in case~\textup{(a)} and $\xi_a=g^{-1}
\ell_a$ in case~\textup{(b)}.
\end{lemma}

\begin{proof}
Case~(a), $e=u_b$. By the last part of Lemma~\ref{lem:relchart}, with
$\sigma_w$ in place of $\sigma_u$, (i)--(iv) hold for every $u$ in the
coordinates $\xi_a=\ell_ag^{-1}$, with $\lambda_w\le\lambda$ and $L_w\le
L$, and (ii) applies to the move of $u_b$; the eight private links $G$,
$\xi_aG$ move by $d(G,G')$ each. By the last statement of
Theorem~\ref{thm:jholds}, Proposition~\ref{prop:jreduce} holds in these
coordinates, through the inversion $\mathfrak i$, which maps the
configuration to one whose first block $w^{-1}$ is within $\frac1{32}$ of
$I$ and in which the moving link $u_b^{-1}$ is a link of the second block.
The proof of Proposition~\ref{prop:jweighted} transfers through
$\mathfrak i$ in the same way. The rest of the proofs of
Lemma~\ref{lem:endchart} and Theorem~\ref{thm:endlinear} is unchanged.
Case~(b), $e=w_b$ with the $u_a$ near $I$, is
Lemma~\ref{lem:relchart} itself in the coordinates $\xi_a=g^{-1}\ell_a$,
whose part~(ii) covers a move of $w_b$, and
Proposition~\ref{prop:jreduce} as stated.
\end{proof}

So Corollaries~\ref{cor:endchart} and~\ref{cor:tubederiv} hold with $L_*$
replaced by $L_\natural$, and in Corollary~\ref{cor:endchart} with the
constant $L_\natural+3\sqrt2\,\beta_W$, which is at most $7192+443625\,
\beta_W+\mathfrak b_{\mathrm{tie}}(79.69+27216\,\beta_W)$. Both also hold when, for
each end in an average, the inside $\rho$-links of the other block of its
pair lie off $A^-_W$ and within $\frac1{32}$ of $I$ at each of their values,
in place of the links of the block of the end: the proofs apply
Lemma~\ref{lem:endchart} at fixed values of the integrated links, and
Lemma~\ref{lem:endotherblock} needs the other block fixed.

The derivative in an end is uniform in the coarse value on the whole pair
fibre, on and off the window chart of Theorem~\ref{thm:badcross}, since
the relative chart of Lemma~\ref{lem:relchart} covers the fibre of the
pair. Integrating the private links of the end pairs before applying
Theorem~\ref{thm:badcross} gives the analogue of
Corollary~\ref{cor:badcrossratio} for ends in the averages, at the rate
$\alpha_G$.

\begin{theorem}[two ends in the averages]\label{thm:endsdecay}
Let $G=\SU(2)$, $\beta_W\ge2.3\cdot10^{17}$, $W$ a set of blocks, and
$E_a$, $E_b$ disjoint sets of links off $A^-_W$. Let $K_a$, $K_b$ be the
sets of pairs based in $W$ whose average contains a link of $E_a$, of
$E_b$, and $P_a$, $P_b$ their private links. Suppose:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item $K_a\cap K_b=\emptyset$, and no plaquette contains a link of
$E_a\cup P_a$ and a link of $E_b\cup P_b$;
\item for every pair $(y,\rho)\in K_a\cup K_b$, neither $y-e_\rho$ nor
$y+e_\rho$ lies in $W$;
\item for every pair of $K_a\cup K_b$, the inside $\rho$-links of one of
its two blocks lie within $\frac1{32}$ of $I$ at all the values below.
\end{enumerate}
Fix the other links off $A^-_W$, and let $a_0,a_1\in G^{E_a}$, $b_0,b_1\in
G^{E_b}$, the links being moved one at a time along geodesics, and let
$Z_{ij}=\nu^-_c(e^{-\lambda Q^-})$ with $a_i$ on $E_a$, $b_j$ on $E_b$, and
the factors of the pairs of $K_a\cup K_b$ in the versions of
Lemmas~\ref{lem:endchart} and~\ref{lem:endotherblock}. Put $L_e=3\sqrt2\,
\beta_W+L_\natural$ for the links that enter an average of a pair based in
$W$ and $L_e=3\sqrt2\,\beta_W$ for the others, $L'_e=\beta_W(12.39+8.486
\,L_e)$, $d_e$ the length of the move of $e$, and
\[
\Lambda_a=\sum_{e\in E_a}L_ed_e,\qquad\Lambda'_a=\sum_{e\in E_a}L'_ed_e ,
\]
and likewise $\Lambda_b$, $\Lambda'_b$. Let $N_a$, $N_b$ be the links of
$A^-_W$ outside $P_a\cup P_b$ that share a plaquette with a link of
$E_a\cup P_a$, of $E_b\cup P_b$. Suppose that at all the intermediate
values of the ends the fibre satisfies the hypotheses of
Theorem~\ref{thm:badcross}, as in Proposition~\ref{prop:badpassage}%
\textup{(ii)}, with fixed $\kappa$ and $s$, and let $\bar p$ bound its
mass off the chart. Then
\begin{multline*}
\Bigl\lvert\log\frac{Z_{11}Z_{00}}{Z_{10}Z_{01}}\Bigr\rvert\le\frac{4.8
\cdot10^4}{\beta_W}\,\Lambda'_a\Lambda'_b\bigl(\lvert N_a\rvert\lvert N_b
\rvert\bigr)^{1/2}e^{-\alpha_Gd(N_a,N_b)}\\
+6\bar p\,\Lambda_a\Lambda_b .
\end{multline*}
\end{theorem}

\begin{proof}
\emph{Factorisation.} Let $\mathcal P_a$ be the plaquettes of $Q^-$ that
contain a link of $E_a\cup P_a$, and likewise $\mathcal P_b$; by (H1) they
are disjoint. By Lemma~\ref{lem:endpairs} only the factors of the pairs
of $K_a$ depend on $E_a$. By (H2) the inside $\rho$-links of the two
blocks of a pair of $K_a\cup K_b$ lie in $I_W$ or off $A_W$, so they are
fixed links of the fibre, and by (H3) each such pair has a relative chart
(Lemmas~\ref{lem:relchart} and~\ref{lem:endotherblock}). Let $\zeta$ be
the links of $A^-_W$ outside $P_a\cup P_b$, and $\xi^a=(\xi^k)_{k\in K_a}$
the chart coordinates of the pairs of $K_a$. Then
\begin{gather*}
Z(a,b)=\int\Xi(d\zeta)\,\mathcal A_a(\zeta)\,\mathcal B_b(\zeta),\\
\mathcal A_a(\zeta)=\int A(\xi^a;\zeta,a)\,d\xi^a ,
\end{gather*}
where $A=\prod_{k\in K_a}D_k^{-1}\exp(-\beta_W\sum_{p\in\mathcal P_a}(1-
\frac12\ReTr U_p))$, the links of $P_a$ being $\Gamma_k(\xi^k)$, $\mathcal
B_b$ is defined in the same way, and the measure $\Xi$, which collects
the other pair factors, the Haar measure of the inside links in $A^-_W$
and the other plaquettes, depends neither on $a$ nor on $b$. Neither
$\Gamma_k$ nor $D_k$ depends on $\zeta$, so $\mathcal A_a$ is a smooth
function of the links of $N_a$, and
\[
\frac{Z_{11}Z_{00}}{Z_{10}Z_{01}}=\frac{\mu(R_aR_b)}{\mu(R_a)\,\mu(
R_b)},\qquad R_a=\frac{\mathcal A_{a_1}}{\mathcal A_{a_0}},\quad R_b=
\frac{\mathcal B_{b_1}}{\mathcal B_{b_0}},
\]
where $\mu$ is the law of $\zeta$ under the constrained law $\mu^-_W$ at
$(a_0,b_0)$.

\emph{One step.} Move one end $e\in E_a$ of a pair $k\in K_a$ by $\delta
\le0.08$ along its geodesic, and let $\varepsilon_e(\delta)$ be such that
$\int\lvert A_{e'}-A_e\rvert\,d\xi^a\le\varepsilon_e(\delta)\int A_e\,
d\xi^a$. The proofs of Lemma~\ref{lem:endchart} and
Theorem~\ref{thm:endlinear}, applied at fixed $\xi^{k'}$, $k'\ne k$, and
$\zeta$, with $\omega$ a multiple of the point mass at these values,
together with the six plaquettes through $e$, none of which contains a
private link of $k$, give $\varepsilon_e(\delta)\le e^{3\sqrt2\beta_W\delta}(1+
\varepsilon(\delta))-1$, with $\varepsilon(\delta)$ of those proofs, so
$\varepsilon_e(\delta)\le L_e\delta+o(\delta)$; for an end that enters
no average, $D$ and $\Gamma$ do not move and $\varepsilon_e(\delta)\le e^{3
\sqrt2\beta_W\delta}-1$. In particular $\lvert\log\mathcal A_{e'}-\log
\mathcal A_e\rvert\le L_e\delta+o(\delta)$. Differentiating under the
integral, for a link $z$ of $N_a$,
\[
\nabla_z\log\mathcal A_e=-\beta_WE^e\bigl[h_e\bigr],\qquad h_e=\nabla_z
\sum_{p\in\mathcal P_a}\bigl(1-\tfrac12\ReTr U_p\bigr),
\]
with $E^e$ the probability with density $A_e/\int A_e$ in $\xi^a$. The
link $z$ lies in at most six plaquettes. For $U_p=MzN$ the left-invariant
gradient of $1-\frac12\ReTr U_p$ in $z$ is $\frac12\Pi(NMz)$ up to sign,
of norm at most $\frac1{\sqrt2}$, and it changes by at most $\frac12\,
d(M,M')+\frac12\,d(N,N')$ when the other links move; so $\lVert h_e\rVert
\le3\sqrt2$. In the step only $e$ and the eight links of $k$ move, these
by at most $L\delta$, $L<2.064$; a plaquette contains at most two
$\rho$-links, and none contains $e$ and a private link of $k$, so each
plaquette through $z$ has at most two moving links, which move by at most
$L\delta$ each, and $\sup\lVert h_{e'}-h_e\rVert\le6L\delta$. The two
densities differ in $L^1$ by at most $2\varepsilon_e(\delta)$. Hence
\[
\bigl\lVert\nabla_z\log\mathcal A_{e'}-\nabla_z\log\mathcal A_e\bigr\rVert
\le\beta_W\bigl(6L\delta+3\sqrt2\cdot2\varepsilon_e(\delta)\bigr).
\]
Summing over a subdivision of the moves and letting the step tend to
$0$, $\lvert\log R_a\rvert\le\Lambda_a$ and $\lVert\nabla_z\log R_a\rVert
\le\Lambda'_a$ for every $z$, by $6L<12.39$ and $6\sqrt2<8.486$; the same
holds for every part of the moves, with the corresponding parts of
$\Lambda_a$ and $\Lambda'_a$, and for $R_b$.

\emph{Cells.} Parametrise the moves of $E_a$ by $\sigma\in[0,1]$ and of
$E_b$ by $\tau\in[0,1]$, and cut each interval into $n$ cells on which
every end moves by at most $1/n$ of its total move. For the cell $(i,j)$
let $R^{(i)}_a$, $R^{(j)}_b$ be the ratios above between the ends of the
cell, $\Lambda^{(i)}_a$, $\Lambda'^{(i)}_a$, $\Lambda^{(j)}_b$,
$\Lambda'^{(j)}_b$ the parts of the sums, and $\mu_{ij}$ the law of
$\zeta$ at the corner $(\sigma_i,\tau_j)$. The logarithm of the cross-ratio
is the sum over the cells of $\log(1+x_{ij})$ with $x_{ij}=\Cov_{\mu_{ij}}(
R^{(i)}_a,R^{(j)}_b)/(\mu_{ij}(R^{(i)}_a)\mu_{ij}(R^{(j)}_b))$. The
functions $R^{(i)}_a$ depend on the links of $N_a$ only, are bounded by
$e^{\Lambda^{(i)}_a}$, have gradient at most $e^{\Lambda^{(i)}_a}
\Lambda'^{(i)}_a$ in each link, satisfy $\lVert R^{(i)}_a-1\rVert_\infty\le
e^{\Lambda^{(i)}_a}-1$ and $\mu_{ij}(R^{(i)}_a)\ge e^{-\Lambda^{(i)}_a}$,
and likewise for $R^{(j)}_b$. A covariance does not change when constants
are subtracted, so Theorem~\ref{thm:badcross}, through
Proposition~\ref{prop:badpassage}\textup{(ii)}, gives
\begin{multline*}
\lvert x_{ij}\rvert\le e^{2\Lambda^{(i)}_a+2\Lambda^{(j)}_b}\Bigl(\frac
{4.8\cdot10^4}{\beta_W}\Lambda'^{(i)}_a\Lambda'^{(j)}_b\\
\times\bigl(\lvert N_a\rvert\lvert N_b\rvert\bigr)^{1/2}e^{-\alpha_G
d(N_a,N_b)}+6\bar p\,\Lambda^{(i)}_a\Lambda^{(j)}_b\Bigr),
\end{multline*}
by $e^x-1\le xe^x$. With $\lvert\log(1+x)\rvert\le\lvert x\rvert/(1-
\lvert x\rvert)$, the sums of $\Lambda^{(i)}_a\Lambda^{(j)}_b$ and of
$\Lambda'^{(i)}_a\Lambda'^{(j)}_b$ over the cells being $\Lambda_a
\Lambda_b$ and $\Lambda'_a\Lambda'_b$, and $\max_{i,j}(\Lambda^{(i)}_a+
\Lambda^{(j)}_b+\lvert x_{ij}\rvert)\to0$ as $n\to\infty$, the claim
follows.
\end{proof}

The rate $\alpha_G$ does not depend on $\beta_W$, and the prefactor is a
polynomial in $\beta_W$ and $\mathfrak b_{\mathrm{tie}}$, of degree three
in $\beta_W$. As in Corollary~\ref{cor:badcrossratio}, the second term
needs the mass off the chart small, against $\Lambda_a\Lambda_b$, which is
of order $\beta_W^2$ times the moves; by
Theorem~\ref{thm:offchartmass} this fails for long components at
$\beta_W\le10^{24}$.

\begin{remark}\label{rem:endsfoldopen}
What remains of the ends after Theorems~\ref{thm:endlinear}
and~\ref{thm:endsdecay}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Both blocks far from $I$.} Lemma~\ref{lem:endotherblock}
needs the inside $\rho$-links of one of the two blocks of the pair within
$\frac1{32}$ of $I$. When both blocks have links far from $I$, the fibre of
the pair is a graph over $\xi$ in neither coordinates on an open set of
configurations (Proposition~\ref{prop:chartfolds}), the proof of
Lemma~\ref{lem:ties} uses $\lVert\operatorname{Ad}(u_b)-1\rVert\le\frac
{\sqrt2}{32}$, and the derivative uniform in $c_k$ is not proved. No
configuration with an unbounded derivative is known either.
\item \emph{The crossing number.} $\mathfrak b_{\mathrm{tie}}$ is finite by
o-minimality and is not computed, so $L_\natural$ and the bound $1.5756\,
\mathfrak b_{\mathrm{tie}}$ on $\mathcal A_{\mathrm{tie}}$ are explicit up
to this one integer.
\item \emph{The rate off the chart.} Theorem~\ref{thm:endsdecay} decays at
the rate $\alpha_G$ up to the term $6\bar p\Lambda_a\Lambda_b$, and needs
the blocks next to each end pair outside $W$ (H2), so that the links that
enter the averages besides the ends are fixed; a pair whose second block
lies in $W$ has random inside links, and the ratio $R_a$ then depends on
them through the chart and the Jacobian. A decay between two ends at a
rate independent of $\beta_W$ off the chart, or without (H2), is not
proved; along a tube the rate of Theorem~\ref{thm:tube} remains the only
one without a chart.
\end{enumerate}
\end{remark}

The last part of the section concerns the coarse fields with opposite
fluxes at adjacent coarse plaquettes, for an arbitrary field. Let $P$ and
$P'$ be the coarse plaquettes at $y$ and $y+e_\mu$ in a plane $\{\mu,\nu\}$
and $W'=\{y+ie_\mu+je_\nu:0\le i\le2,\ 0\le j\le1\}$.

\begin{proposition}[a coarse dipole]\label{prop:dipole}
Let $G=\SU(2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $U$ be a field with $\delta(U_p,I)\le\kappa\le10^{-8}$ for every
plaquette with a vertex in a block of $W'^+$, and $c=V^\sharp(U)$. Then
\[
\bigl\lVert\log c_P-\operatorname{Ad}(c_{y,\mu})\log c_{P'}\bigr\rVert\le
6\kappa+1.7\cdot10^4\kappa^2 .
\]
\item If moreover $c_{y,\mu}c_{P'}c_{y,\mu}^{-1}=c_P^{-1}$, then $\delta(
c_P,I)\le3\kappa+8500\kappa^2$. Hence, if a coarse field has this property
and $\delta(c_P,I)>1.8001\cdot10^{-12}$, no field of the fibre over any $W\supset W'$, for any exterior,
satisfies the hypotheses of Theorem~\ref{thm:badcross}, and for $\delta(
c_P,I)>1.8133\cdot10^{-12}$ none satisfies those of
Theorem~\ref{thm:fibrechart}\textup{(iv)}.
\item Let $L\ge6$, $\mu<\nu$, $0<\theta\le1.7\cdot10^{-12}$, let $c^{\theta,
d}$ be the coarse field with $c^{\theta,d}_{y,\nu}=e^{\theta T_0}$ for
$y_\mu=1$, $y_\nu=0$ and every other coarse link $I$, and $W^d=\{y:0\le
y_\mu\le2,\ 0\le y_\nu\le1\}$. Its coarse plaquettes other than $I$ are
$e^{\theta T_0}$ at $y_\mu=0$ and $e^{-\theta T_0}$ at $y_\mu=1$, in the
plane $\{\mu,\nu\}$ with $y_\nu=0$, so that the hypothesis of \textup{(ii)}
holds at $y=0$ with $t:=\delta(c_P,I)=2\sqrt2\sin\frac\theta2$. The field
$U^{\theta,d}$ with the angles of Table~\ref{tab:dipole} on the links listed
there, at every value of the other two coordinates, and equal to
$R(c^{\theta,d})$ elsewhere, lies in the fibre over $W^d$ of $R(c^{\theta,
d})$, and every plaquette has $\delta(U^{\theta,d}_p,I)\le\kappa_d:=2\sqrt2
\sin\frac\theta6$.
\end{enumerate}
In particular, for $t\le1.79\cdot10^{-12}$ the fibre over $W^d$ of
$R(c^{\theta,d})$ contains a field at which it satisfies the hypotheses of
Theorem~\ref{thm:badcross} with $s=2.4\cdot10^{-15}$, and for $t>1.8001
\cdot10^{-12}$ no fibre over a set containing $W^d$ does, whatever the
exterior.
\end{proposition}

\begin{table}[t]
\caption{\label{tab:dipole}The field $U^{\theta,d}$ of
Proposition~\ref{prop:dipole}\textup{(iii)}, in units of $\theta$, at the
sites with coordinates $x_\mu$ and $x_\nu$: the angles of the links in the
direction $\mu$ for $0\le x_\nu\le3$, of the links in the direction $\nu$ at
$x_\nu=1$, and the real sums of the plaquettes in the plane $\{\mu,\nu\}$
with corner $x$. Every other link has the angle of $R(c^{\theta,d})$: $1$ for
the links $(x,\nu)$ with $x_\nu=1$ and $x_\mu\in\{2,3\}$, and $0$ on every
other link.}
\centering\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l@{\ \ }r@{\ \ }rrrrrrr@{}}
\toprule
& & \multicolumn{7}{c}{$x_\mu$}\\
& $x_\nu$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$\\
\midrule
links $\mu$ & $3$ & $0$ & $-\frac13$ & $-\frac1{12}$ & $0$ & $\frac1{12}$ &
$\frac13$ & $-\frac1{12}$\\
& $2$ & $0$ & $0$ & $\frac14$ & $0$ & $-\frac14$ & $0$ & $-\frac1{12}$\\
& $1$ & $0$ & $-\frac13$ & $-\frac1{12}$ & $0$ & $\frac1{12}$ & $\frac13$ &
$-\frac1{12}$\\
& $0$ & $0$ & $0$ & $\frac14$ & $0$ & $-\frac14$ & $0$ & $-\frac1{12}$\\
links $\nu$ & $1$ & $0$ & $-\frac13$ & $\frac13$ & $1$ & $1$ & $\frac13$ &
$-\frac13$\\
plaquettes & $3$ & $0$ & $-\frac13$ & $-\frac1{12}$ & $0$ & $\frac1{12}$ &
$\frac13$ & $-\frac1{12}$\\
& $2$ & $0$ & $\frac13$ & $\frac13$ & $0$ & $-\frac13$ & $-\frac13$ & $0$\\
& $1$ & $-\frac13$ & $\frac13$ & $\frac13$ & $0$ & $-\frac13$ & $-\frac13$ &
$\frac13$\\
& $0$ & $0$ & $\frac13$ & $\frac13$ & $0$ & $-\frac13$ & $-\frac13$ & $0$\\
& $-1$ & $0$ & $0$ & $-\frac14$ & $0$ & $\frac14$ & $0$ & $\frac1{12}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
(i) We use the facts (a)--(c) and the notation of the proof of
Lemma~\ref{lem:coarsewitnesssharp}, and one more fact.

(d) Let $X,A\in\g$ have norms at most $1$, and suppose that $\epsilon=
\delta(e^X,e^A)+\lVert X\rVert\lVert A\rVert\le1$. Then $\lVert X-A\rVert
\le\epsilon(1+\epsilon^2)$. Indeed $\delta(e^{-A}e^X,e^{X-A})\le\lVert A\rVert
\lVert X\rVert$ by (a), so $\delta(e^{X-A},I)\le\epsilon$, and $\lVert X-A
\rVert<\sqrt2\pi$, so (c) and (b) give the claim.

The hypothesis of Lemma~\ref{lem:coarsewitness} holds for $P$ and for $P'$,
whose corner blocks and their neighbours lie in $W'^+$. Let $\ell_1,\dots,
\ell_4$ be the path links of the sides of $P$, $\ell_5$ and $\ell_6$ those of
$(y+e_\mu,\mu)$ and $(y+2e_\mu,\nu)$, and define on the blocks $y+ie_\mu+je_
\nu$ of $W'$, indexed by $(i,j)$,
\[
t_{00}=I,\ t_{10}=\ell_1,\ t_{01}=\ell_4,\ t_{11}=\ell_1\ell_2,\ t_{20}=
\ell_1\ell_5,\ t_{21}=\ell_1\ell_5\ell_6 .
\]

\emph{Step 1.} In the proof of Lemma~\ref{lem:coarsewitnesssharp},
$\delta(c_P,e^{\mathsf L(\bar Z)+Y})\le3842\kappa^2$ and $\delta(H_x,e^{
\mathsf L(Z^x)+Y})\le3842\kappa^2$, the exponents have norm at most $4.001
\kappa$, and so have $\log c_P$ and $\log H_x$, by (b) and $\delta(c_P,I)\le
4\kappa+7700\kappa^2$, $\delta(H_x,I)\le4\kappa$. By (d), with $3842+4.001^2
<3858.01$, each of $\log c_P$ and $\log H_x$ is within $3858.1\kappa^2$ of
its exponent; as $\mathsf L(\bar Z)+Y$ is the mean of the $\mathsf L(Z^x)+Y$,
\[
\Bigl\lVert\log c_P-\frac1{16}\sum_{x\in B(y)}\log H_x\Bigr\rVert\le7717
\kappa^2 .
\]

\emph{Step 2.} Let $p_1,p_2,p_3,p_4$ be the plaquettes of $S_x$ at $x$,
$x+e_\mu$, $x+e_\nu$, $x+e_\mu+e_\nu$. Writing out the links,
\[
H_x=\bigl(g_2U_{p_2}g_2^{-1}\bigr)\bigl(g_4U_{p_4}g_4^{-1}\bigr)U_{p_1}
\bigl(g_3U_{p_3}g_3^{-1}\bigr),
\]
with $g_1=I$, $g_2=U_{x,\mu}$, $g_3=U_{x,\nu}$, $g_4=U_{x,\mu}U_{x+e_\mu,
\nu}$: in the product the four inner links of the square cancel in pairs.
With $A_r=\operatorname{Ad}(g_r)\log U_{p_r}$, $\lVert A_r\rVert\le1.0001
\kappa$ by (b), (a) gives $\delta(H_x,e^{A_1+\dots+A_4})\le6.002\kappa^2$,
and (d) gives $\lVert\log H_x-\sum_rA_r\rVert\le22.01\kappa^2$.

\emph{Step 3.} Let $z(p)$ be the block of the corner of a plaquette $p$.
By Lemma~\ref{lem:smallframes}\textup{(i)} applied to $W'$, an inside link
is within $3\kappa$ of $I$ and a link that leaves a block $y'\in W'$ in the
direction $\sigma$ within $21\kappa$ of the path link of $(y',\sigma)$; the
links $U_{x,\mu}$, $U_{x,\nu}$, $U_{x+e_\mu,\nu}$ are of one of these kinds,
according to the offsets of $x$, and comparing with the definition of the
$t_{ij}$ gives $\delta(g_r,t_{z(p_r)})\le42\kappa$ for $x\in B(y)$. As
$\lVert\operatorname{Ad}(g)X-\operatorname{Ad}(g')X\rVert\le2\delta(g,g')
\lVert X\rVert$, replacing each $g_r$ by $t_{z(p_r)}$ costs at most $4\cdot2
\cdot42\cdot1.0001\kappa^2<336.04\kappa^2$. With Steps 1 and 2,
\begin{gather*}
\Lambda_P=\frac1{16}\sum_{x\in B(y)}\sum_{p\in S_x}\operatorname{Ad}(t_{z(
p)})\log U_p,\\
\lVert\log c_P-\Lambda_P\rVert\le8076\kappa^2 .
\end{gather*}
For $P'$ the same steps, with the base point $y+e_\mu$ and the transports
$t'_{ij}=\ell_1^{-1}t_{ij}$, give $\lVert\log c_{P'}-\Lambda_{P'}\rVert\le
8076\kappa^2$ with $\Lambda_{P'}$ formed with $B(y+e_\mu)$ and the $t'$, so
that $\operatorname{Ad}(\ell_1)\Lambda_{P'}$ is formed with the same
transports $t_{z(p)}$ as $\Lambda_P$.

\emph{Step 4.} As in the proof of Proposition~\ref{prop:spread}%
\textup{(iv)}, a plaquette at the corner $z$ enters $\Lambda_P$ with the
multiplicity $n(i)n(j)$ and $\operatorname{Ad}(\ell_1)\Lambda_{P'}$ with
$n(i-2)n(j)$, where $z_\mu=2y_\mu+i$, $z_\nu=2y_\nu+j$, so
\begin{gather*}
\Lambda_P-\operatorname{Ad}(\ell_1)\Lambda_{P'}=\frac1{16}\sum_zw_z
\operatorname{Ad}(t_{z(p_z)})\log U_{p_z},\\
\sum_z\lvert w_z\rvert=96,
\end{gather*}
and its norm is at most $6\kappa(1+\kappa^2)$, as $\lVert\log U_p\rVert\le
\kappa(1+\kappa^2)$ by (b). Finally $c_{y,\mu}=\ell_1e^{\bar Z_1}$ with
$\lVert\bar Z_1\rVert\le24.001\kappa$, so $\delta(c_{y,\mu},\ell_1)\le
24.001\kappa$ by (c), and $\lVert(\operatorname{Ad}(c_{y,\mu})-
\operatorname{Ad}(\ell_1))\log c_{P'}\rVert\le48.002\kappa\cdot4.001\kappa<
192.1\kappa^2$. Altogether the left side of (i) is at most $6\kappa+6
\kappa^3+(2\cdot8076+192.1)\kappa^2\le6\kappa+1.7\cdot10^4\kappa^2$.

(ii) The principal logarithm commutes with conjugation, so $\operatorname
{Ad}(c_{y,\mu})\log c_{P'}=\log c_P^{-1}=-\log c_P$, both norms being below
$\sqrt2\pi$. Then (i) gives $2\lVert\log c_P\rVert\le6\kappa+1.7\cdot10^4
\kappa^2$, and $\delta(c_P,I)\le\lVert\log c_P\rVert$ by (c). The pairs
that enter (i) are based in $W'$, so (i) applies to every field of a fibre
over $W\supset W'$. If such a field satisfied the hypotheses of
Theorem~\ref{thm:badcross}, its plaquettes on $W^+\supset W'^+$ would be at
most $\kappa<6.0\cdot10^{-13}$, and $\delta(c_P,I)\le1.8\cdot10^{-12}+8500
\cdot3.6\cdot10^{-25}<1.8001\cdot10^{-12}$. The hypothesis of
Theorem~\ref{thm:fibrechart}\textup{(iv)} needs plaquettes at most $\kappa<
6.044\cdot10^{-13}$, by the proof of
Proposition~\ref{prop:badchart}\textup{(ii)}, and then $\delta(c_P,I)<
1.8132\cdot10^{-12}+3.2\cdot10^{-21}<1.8133\cdot10^{-12}$.

(iii) The coarse plaquettes are computed as in
Proposition~\ref{prop:spread}\textup{(i)}, with $a(1)=\theta$ and $a=0$
elsewhere; $c_{0,\mu}=I$ and $c_{P'}=c_P^{-1}$. We write $\varphi$ for the
angles of $U^{\theta,d}$ and $\varphi^R$ for those of $R(c^{\theta,d})$,
which by Proposition~\ref{prop:badchart}\textup{(i)} are $\theta$ on the
links $(x,\nu)$ with $x_\nu=1$ and $x$ in a block with $y_\mu=1$, $y_\nu=0$,
and $0$ elsewhere.

\emph{Links.} The links where $\varphi\ne\varphi^R$ are the links $(x,\nu)$
with $x_\nu=1$, $x_\mu\in\{0,1,4,5\}$, which have $o_\nu=1$ and are private
links of pairs based in $W^d$; the links $(x,\mu)$ with $x_\mu\in\{1,3,5\}$,
$0\le x_\nu\le3$, private links of such pairs; and the links $(x,\mu)$ with
$x_\mu\in\{0,4\}$ and $x_\nu\in\{1,3\}$, which have $o_\mu=0$ and $o_\nu=1$
with $\nu>\mu$ and are active links inside blocks of $W^d$. So
$U^{\theta,d}$ agrees with $R(c^{\theta,d})$ off $A_{W^d}$ and vanishes on
the tree links.

\emph{Averages.} Every entry differs from that of $R(c^{\theta,d})$ by at
most $\frac\theta3$, so for every pair $(y,\sigma)$ the angles of its paths
differ by at most $\frac{4\theta}3$, $\delta(P_x,P_{2y})<4\theta<\frac12$,
and as in the proof of Proposition~\ref{prop:spread}, $V^\sharp_{y,\sigma}=
c^{\theta,d}_{y,\sigma}$ when $\sum_xD_x=0$, $D_x$ the deviation of the
angle of $P_x$ from that of the coarse link. For $\sigma\notin\{\mu,\nu\}$
every $D_x$ vanishes. For $\sigma=\nu$ only the pairs with $y_\nu=0$ meet a
changed link, and $\sum_xD_x=8(d(2y_\mu)+d(2y_\mu+1))$, where the
deviations $d(m)$ of the links $(x,\nu)$, $x_\nu=1$, $x_\mu=m$, are $-\frac
13,\frac13,0,0,\frac13,-\frac13$ for $m=0,\dots,5$ and $0$ otherwise. For
$\sigma=\mu$ and $y_\nu\in\{0,1\}$, $\sum_xD_x=4(X(2y_\mu)+2X(2y_\mu+1)+
X(2y_\mu+2))$, where $X(m)$, the sum of the deviations of the two links
$(x,\mu)$ with $x_\mu=m$ and $x_\nu\in\{2y_\nu,2y_\nu+1\}$, is $-\frac13,
\frac16,0,-\frac16,\frac13,-\frac16$ for $m=0,\dots,5$ and $0$ otherwise;
for other $y_\nu$ the pair meets no changed link. The sums vanish for $y_\mu\in\{0,1,2\}$, that is for every pair based in
$W^d$.

\emph{Plaquettes.} As in the proof of Proposition~\ref{prop:spread}, a
plaquette in a plane other than $\{\mu,\nu\}$ has real sum $0$. In the
plane $\{\mu,\nu\}$ the table lists every plaquette that contains a changed
link, and every plaquette with real sum $\pm\theta$ in $R(c^{\theta,d})$,
those at the corners $x_\mu\in\{1,3\}$, $x_\nu=1$; all others are $I$. The
largest real sum is $\frac\theta3$, which gives $\kappa_d$.

For the last statement, $\sin x\ge x(1-x^2/6)$ gives $\theta<1.7\cdot10^{-
12}$ for $t\le1.79\cdot10^{-12}$, and $\sin3x=\sin x\,(3-4\sin^2x)$ gives
$\kappa_d=t/(3-4\sin^2\frac\theta6)\le\frac t3(1+\theta^2)<5.967\cdot
10^{-13}$, so $s=2.4\cdot10^{-15}$ satisfies $s\le1/(6000c_3)$, $\kappa_d+6s
\le10^{-8}$ and $\kappa_d+s\le6.0\cdot10^{-13}$, as in the proof of
Proposition~\ref{prop:spread}. The other half is (ii).
\end{proof}

So the threshold of the coarse plaquette at which a background exists is
not a function of the size of the coarse plaquette alone. Between $1.8001
\cdot10^{-12}$ and $2.39\cdot10^{-12}$ the coarse fields $c^\theta$ of
Proposition~\ref{prop:spread} have a background with exterior $R(c)$, while
the coarse fields with opposite fluxes at adjacent coarse plaquettes have
none for any exterior; part (ii) removes the restriction to fields with
values in a torus in Proposition~\ref{prop:spread}\textup{(iv)}. The factor
$3$ of the dipole, against $4$ for a single coarse plaquette, comes from the
weights $\sum_z\lvert w_z\rvert=96$ of the difference.

\begin{remark}\label{rem:endsmeanopen}
What these results leave open.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Ends.} Lemma~\ref{lem:almosthaar}\textup{(iii)} and
Corollary~\ref{cor:tubeends} bound the weight of the interior as a function
of ends that enter averages, after integration over the non-path links,
uniformly in the coarse links and in the moves of the ends. For the
derivative in an end, Lemma~\ref{lem:endboundary} bounds the motion of the
boundary $\{m=1\}$ by $3.4\cdot10^{-8}$ per unit move at every
configuration; Proposition~\ref{prop:endkantorovich} and
Corollary~\ref{cor:endmean} bound the derivative after the coarse link is
averaged against a positive Lipschitz weight, with no condition on the
other links; and Lemma~\ref{lem:endchart} and Corollary~\ref{cor:endchart}
bound it uniformly in $c_k$ when the links of the block of the end lie
within $\frac1{32}$ of $I$, in particular when the block across the end is
good. Theorem~\ref{thm:endlinear} replaces the constant $128.07\,\beta_W+
(180.4+50.6\,\mathcal A_{\mathrm{tie}})e^{72\beta_W}$ by one linear in
$\beta_W$, Corollary~\ref{cor:tieareab} gives $\mathcal A_{\mathrm{tie}}
<1.5756\,\mathfrak b_{\mathrm{tie}}$ with the crossing number of
Definition~\ref{def:tiecross}, and Lemma~\ref{lem:endotherblock} allows
the condition on the other block of the pair in place of the block of the
end. Corollary~\ref{cor:tubederiv} gives mixed differences in two ends
that decay along a tube at the rate of Theorem~\ref{thm:tube}, and
Theorem~\ref{thm:endsdecay} gives, on the chart of
Theorem~\ref{thm:badcross}, mixed differences in two ends in the averages
that decay at the rate $\alpha_G$, independent of $\beta_W$, up to a term
proportional to the mass off the chart. Three things are not proved
(Remark~\ref{rem:endsfoldopen}): the derivative uniform in $c_k$ when both
blocks of the pair have links far from $I$, where the relative chart can
fold (Proposition~\ref{prop:chartfolds}); the value of $\mathfrak
b_{\mathrm{tie}}$; and a decay between two ends at a rate independent of
$\beta_W$ off the chart, or for pairs whose second block lies in $W$. The
rate of Theorem~\ref{thm:tube} is the oscillation of the Wilson weight
across one interface (Remark~\ref{rem:tuberate}).
\item \emph{Rate.} For $\beta_W\ge2.3\cdot10^{17}$ the decay across a bad
component beyond the chart of Theorem~\ref{thm:badcross} is not proved;
Remark~\ref{rem:tuberate} locates the loss in the oscillation of the Wilson
weight across one interface.
\item \emph{Coarse fields.} With exterior $R(c)$, a background exists up to
$1.79\cdot10^{-12}$ for the dipole $c^{\theta,d}$ and up to $2.39\cdot
10^{-12}$ for $c^\theta$, and none exists above $1.8001\cdot10^{-12}$ for
any coarse field with opposite fluxes at adjacent coarse plaquettes. For a
general coarse field between $6.0\cdot10^{-13}$ and $2.418\cdot10^{-12}$
the existence is not decided.
\end{enumerate}
\end{remark}

\subsection{The one-step error in gauge-invariant form}\label{ssec:relstep}

Proposition~\ref{prop:massgrowth} requires the one-step error to be a
relative bound by a gauge-invariant form. This subsection constructs such a
bound at the trivial background on a box of blocks, from an absolute bound
on the gauge complement taken as a hypothesis. The error of the covariant
Hessian of a gauge-invariant induced action vanishes on the coarse gauge
directions and is at most a multiple $\varepsilon'$ of the coarse Wilson
form. On a box of side $n$, $\varepsilon'$ is of order $n^2$ times the
absolute error, and this order cannot be improved.

\emph{Setting.} On the coarse lattice of side $L$ let $W=\{y:a_\nu\le y_\nu
\le a_\nu+n-1\}$ be a box of $n^4$ blocks, $n+2\le L$, $K=\{(y,\mu):y\in
W\}$ and $W^\circ=\{y\in W:y-e_\mu\in W\text{ for every }\mu\}$. As in
Theorem~\ref{thm:chartdecay}, the links off $A_W$ are fixed and the averages
of the pairs that enter $W$ from outside are integrated. For $w\in\g^K$ put
$|w|^2=\sum_k\lVert w_k\rVert^2$, let $Q_1(w)$ be the coarse plaquette form
of $w$ extended by zero off $K$, and put
\[
S_W(w)=\inf\bigl\{Q(X):X\in\g^{A_W},\ V_k(X)=w_k\ (k\in K)\bigr\}.
\]
At $U=I$, $2\lambda Q_1$ is the Hessian at $I$ of the coarse Wilson action
$\lambda Q_1$ with the links off $K$ fixed. $2\lambda S_W$ is the Hessian of
the Gaussian block-spin step, the minimum of the Hessian $2\lambda Q$ of
the fine action at given averages. The \emph{coarse gauge group} $\Gamma_W=
G^{W^\circ}$ acts on $G^K$ by $(h\cdot V)_{y,\mu}=h_yV_{y,\mu}h_{y+e_\mu
}^{-1}$, with $h_y=I$ for $y\notin W^\circ$. This is the action on the
cut-off averages of the fine gauge transformations that are constant on
blocks and equal to $I$ off the blocks of $W^\circ$. These transformations
preserve the tree gauge by Lemma~\ref{lem:blocktree}(ii), and they fix the
links off $A_W$: a link with base in a block $y'\notin W$ ends in $y'$ or
$y'+e_\mu$, and neither lies in $W^\circ$. They also preserve the Wilson
action and Haar measure, and the cut-off average is covariant
(Theorem~\ref{thm:cutoff}). For $V_0\in G^K$ and $\eta\in\g^{W^\circ}$,
extended by zero, put
\[
(d_{V_0}\eta)_{y,\mu}=\operatorname{Ad}(V_{0,y,\mu}^{-1})\eta_y-
\eta_{y+e_\mu},
\]
let $\mathcal O_{V_0}=d_{V_0}(\g^{W^\circ})$ be the gauge directions at
$V_0$ and $\Pi_{V_0}$ the orthogonal projection of $\g^K$ onto $\mathcal
O_{V_0}^\perp$. At $V_0=I$ write $d$, $\mathcal O$ and $\Pi$.

\begin{lemma}[the window off the gauge directions]\label{lem:windowgap}
Let $W$ be the box above.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The map $d$ is injective on $\g^{W^\circ}$, and $\mathcal O=\ker
Q_1=\ker S_W$.
\item For every $w\in\g^K$, $|\Pi w|^2\le C_n\,Q_1(w)$ with
\[
C_n=1+\frac1{4\sin^2(\pi/2n)}\le1+\frac{n^2}4 .
\]
\item $c_*Q_1\le S_W\le4Q_1$ on $\g^K$, with $c_*=(1+\sqrt{21/8})^{-2}>
0.1456$.
\item There is $w\in\mathcal O^\perp\setminus\{0\}$ with $|w|^2=C_n^-Q_1
(w)$, where $C_n^-=(12\sin^2(\pi/(2n+2)))^{-1}\ge(n+1)^2/(3\pi^2)$.
\item If $W$ is the whole coarse torus, the fields that are constant in each
direction lie in $\mathcal O^\perp\cap\ker Q_1\cap\ker S_W$, so no
bound of the form \textup{(ii)} holds.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Lambda=\prod_\nu[a_\nu,a_\nu+n]$, with boundary $\partial\Lambda$.
The interior sites of $\Lambda$ form $W^\circ$. Call $(y,\mu)\in K$
\emph{inner} if $y_\nu>a_\nu$ for every $\nu\ne\mu$, and a \emph{face link}
otherwise. The inner links are the links of $\Lambda$ not contained in
$\partial\Lambda$; call a plaquette of $\Lambda$ not contained in $\partial
\Lambda$ inner. The links of $\partial\Lambda$ that are not face links have
base outside $W$, so they are fixed, and $w$ vanishes on them.

(ii) The cochain complex of $\Lambda$ relative to $\partial\Lambda$, with
values in $\g$, has the interior sites, inner links and inner plaquettes as
cells of degrees $0,1,2$. On these, $d_0=d$, and $d_1$ is the curvature on
the inner plaquettes of a field on the inner links extended by zero. This
complex is the fourfold tensor product of the complex of $[0,n]$ relative
to its endpoints. In that complex $C^0=\R^{n-1}$, $C^1=\R^n$ and $d$ is the
difference operator. With the product inner products, the Laplacian $\Delta
=dd^*+d^*d$ of the product is the sum of the Laplacians of the factors. On
$C^0$, $d^*d$ is the Dirichlet Laplacian, with eigenvalues $4\sin^2(\pi j/
2n)$ for $1\le j\le n-1$. On $C^1$, $dd^*$ has the same nonzero eigenvalues
and one zero eigenvalue. A $1$-cochain of $\Lambda$ is a sum of products
with exactly one factor of degree one, so $\Delta_1\ge\gamma_n=12\sin^2(\pi
/2n)$. On $\ker d_0^*=\mathcal O^\perp$ this gives $\lvert d_1u\rvert^2\ge
\gamma_n|u|^2$.

Write $w=u+f$, with $u$ on the inner links and $f$ on the face links. Since
$\mathcal O$ lies on the inner links, $\Pi w=\Pi u+f$ and $|\Pi w|^2=|\Pi
u|^2+|f|^2$. Let $f_k\ne0$ at a face link $k=(y,\mu)$, and let $\nu\ne\mu$
be the least direction with $y_\nu=a_\nu$. The plaquette at $y-e_\nu$ in
the plane $\{\mu,\nu\}$ has $k$ as its only link in $K$, since its other
three links have base outside $W$. So its curvature is $\pm f_k$, and
distinct face links give distinct such plaquettes, none of them inner.
Consider next an inner plaquette $P$ in the plane $\{\mu,\nu\}$ at $z$.
It has $z_\rho>a_\rho$ for $\rho\notin\{\mu,\nu\}$, so its face links are
among $(z,\mu)$, if $z_\nu=a_\nu$, and $(z,\nu)$, if $z_\mu=a_\mu$. Thus
$P$ contains at most two face links, and a face link lies in at most one
inner plaquette. Hence $(d_1u)_P^2\le3\bigl((dw)_P^2+\sum_{k\in P}f_k^2
\bigr)$, where the sum runs over the face links of $P$. Since $d_1\Pi u=
d_1u$,
\[
\begin{split}
|\Pi w|^2&\le\gamma_n^{-1}\lvert d_1u\rvert^2+|f|^2\\
&\le\frac3{\gamma_n}\Bigl(\sum_{P\text{ inner}}(dw)_P^2+|f|^2\Bigr)+|f|^2
\le C_nQ_1(w),
\end{split}
\]
because the inner plaquettes and the plaquettes of the face links are
distinct terms of $Q_1(w)$. Finally $\sin x\ge2x/\pi$ on $[0,\pi/2]$ gives
$C_n\le1+n^2/4$.

(iii) Let $X\in\g^{A_W}$ with $V(X)=w$ on $K$. Extended by zero, $X$
vanishes on the tree links, and its averages are $w$ on $K$, zero on the
coarse links with both blocks outside $W$, and $v'_{y-e_\mu,\mu}=
S^\mu_y/16$ on a pair entering $y\in W$ from $y-e_\mu\notin W$, by
Lemma~\ref{lem:blocktree}(iii). By Proposition~\ref{prop:effective}(i),
$Q_1(w+v')\le Q(X)$. The sum $S^\mu_y$ has at most seven active links, and
every link inside a block enters one such sum. So $\sum|v'|^2\le\frac7{256}
I\le\frac7{32}Q(X)$, by the bound $I\le8Q_{\rm in}$ in the proof of
Theorem~\ref{thm:blockgap}, which uses only the tree links. A coarse
plaquette contains at most two entering pairs, since $(z,\mu)$ and $(z+e_\mu
,\nu)$ cannot both enter, nor can $(z,\nu)$ and $(z+e_\nu,\mu)$. A coarse link
lies in six plaquettes, so $Q_1(v')\le12\sum|v'|^2\le\frac{21}8Q(X)$. By the
triangle inequality for $Q_1^{1/2}$, $Q_1(w)^{1/2}\le(1+\sqrt{21/8})Q(X)^{
1/2}$, and the infimum over $X$ gives $S_W\ge c_*Q_1$. For the upper
bound, the field $\varphi^*(w)$ of Proposition~\ref{prop:effective}(ii),
with $w$ extended by zero, lies in $\g^{A_W}$, has averages $w$ on $K$ and
$Q(\varphi^*(w))=4Q_1(w)$.

(i) If $d\eta=0$, follow the links of direction $0$ from $y\in W^\circ$ to
the first site outside $W^\circ$, where $\eta$ vanishes; so $\eta_y=0$.
Extended by zero, $d\eta$ is exact on the whole lattice, so $Q_1(d\eta)=
0$, and $\ker Q_1\subset\mathcal O$ by (ii). The fine field $\varphi=d(\eta
\circ b)$, with $b(x)$ the block of $x$, vanishes on the tree links and has
$Q(\varphi)=0$. It has $V(\varphi)=d\eta$ by Lemma~\ref{lem:blocktree}(ii).
It lies in $\g^{A_W}$, since a link on which it is nonzero meets a block of
$W^\circ$ and so has base in $W$. Hence $S_W(d\eta)=0$, and $\ker S_W
\subset\ker Q_1$ by (iii).

(iv) Let $f$ be the product of sines on $\{a_\nu,\dots,a_\nu+n-1\}^3$,
$\nu=1,2,3$, whose eigenvalue for the Dirichlet Laplacian of the cube is
$12\sin^2(\pi/(2n+2))$. Let $w_{y,0}=f(y_1,y_2,y_3)Z$ for a unit $Z\in\g$,
and $w=0$ in the other directions. The sum over $y_0$ telescopes, so $\ip w
{d\eta}=0$ for every $\eta$. The curvature of a plaquette in the plane
$\{0,\nu\}$ is a difference of $f$ along $e_\nu$, the plaquettes in the other
planes vanish, and for each of the $n$ values of $y_0$ the sum is the
Dirichlet form of $f$. Hence $Q_1(w)/|w|^2=12\sin^2(\pi/(2n+2))\le3\pi^2/
(n+1)^2$.

(v) Then $W^\circ=W$ and every coarse link is in $K$. A constant field has
$dw=0$, and $\ip w{d\eta}=\sum_y\sum_\mu\ip{w_\mu}{\eta_y-\eta_{y+e_\mu}}=
0$. The field $\varphi^*(w)$ of Proposition~\ref{prop:effective}(ii) has
$Q=4Q_1(w)=0$, so $S_W(w)=0$.
\end{proof}

The gauge directions at a background $V_0$ near $I$ are close to those at
$I$, and the flat form keeps its gap off them.

\begin{lemma}[the window at a curved background]\label{lem:curvedwindow}
Let $V_0\in G^K$ with $\lVert\operatorname{Ad}(V_{0,k}^{-1})-1\rVert\le
\theta$ for every $k\in K$, and put $s_n=2\sin(\pi/2n)$. If $\theta<s_n$,
then every $w\in\mathcal O_{V_0}^\perp$ satisfies
\[
|w-\Pi w|\le\frac\theta{s_n}\,|w|,\qquad
|w|^2\le\Bigl(1-\frac\theta{s_n}\Bigr)^{-2}C_n\,Q_1(w).
\]
\end{lemma}

\begin{proof}
Write $d_{V_0}=d+R$ with $(R\eta)_{y,\mu}=(\operatorname{Ad}(V_{0,y,\mu}^{-1})
-1)\eta_y$. Every site of $W^\circ$ is the base of the four links $(y,\mu)$,
all in $K$, so $|R\eta|^2\le4\theta^2|\eta|^2$ and $\lVert R^*\rVert\le
2\theta$. The form $|d\eta|^2$ is the Dirichlet form of the box $\Lambda$ of
the proof of Lemma~\ref{lem:windowgap} relative to its boundary, the sum of
four one-dimensional Dirichlet Laplacians, so $d^*d\ge4s_n^2$ and
$\lVert d(d^*d)^{-1}\rVert=\lVert(d^*d)^{-1/2}\rVert\le(2s_n)^{-1}$. For
$w\perp\mathcal O_{V_0}$ we have $d_{V_0}^*w=0$, that is $d^*w=-R^*w$, and
$w-\Pi w=d(d^*d)^{-1}d^*w=-d(d^*d)^{-1}R^*w$. Hence $|w-\Pi w|\le
\theta|w|/s_n$, so $|w|\le(1-\theta/s_n)^{-1}|\Pi w|$, and
Lemma~\ref{lem:windowgap}(ii) gives the second bound.
\end{proof}

For a smooth function $f$ near $V_0\in G^K$ write $\Hess f(0)$ and $\nabla_k
f(0)$ for the Hessian and the gradient in the coordinates $\omega\mapsto f(
V_0e^\omega)$, $e^\omega=(e^{\omega_k})_k$.

\begin{lemma}[invariant functions and the slice]\label{lem:invariantslice}
Let $f$ be smooth and $\Gamma_W$-invariant near $V_0\in G^K$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $w\in\g^K$ and $\eta\in\g^{W^\circ}$, with $a_k=\operatorname{Ad}
(V_{0,k}^{-1})\eta_y$ and $b_k=\eta_{y+e_\mu}$ at $k=(y,\mu)$,
\[
\Hess f(0)[w,d_{V_0}\eta]=\frac12\sum_k\ip{\nabla_kf(0)}{[w_k,a_k+b_k]}.
\]
\item $d_{V_0}$ is injective, and $\Upsilon(s,\eta)=e^\eta\cdot(V_0e^s)$, on
$\mathcal O_{V_0}^\perp\times\g^{W^\circ}$, is a diffeomorphism from a
neighbourhood of $0$ onto a neighbourhood of $V_0$, with $f(\Upsilon(s,
\eta))=f(V_0e^s)$. The \emph{covariant Hessian}
\[
\mathcal Hf(w,w')=\Hess(f\circ\Upsilon)(0)\bigl[D\Upsilon(0)^{-1}w,
D\Upsilon(0)^{-1}w'\bigr]
\]
equals $\Hess f(0)[\Pi_{V_0}w,\Pi_{V_0}w']$. It vanishes if $w$ or $w'$
lies in $\mathcal O_{V_0}$, and it equals $\Hess f(0)$ if $\nabla f(0)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For the action of $e^{t\eta}$,
\[
(e^{t\eta}\cdot V_0e^\omega)_k=V_{0,k}e^{\omega_k}e^{t\operatorname{Ad}(
e^{-\omega_k})a_k}e^{-tb_k},
\]
and $\frac d{dt}\log(e^\omega e^{t\xi})|_{t=0}=\Phi(\operatorname{ad}_
\omega)\xi$ with $\Phi(z)=z/(1-e^{-z})$. So the orbit through $V_0e^\omega$
has the tangent
\[
\zeta(\omega)_k=\Phi(\operatorname{ad}_{\omega_k})\bigl(\operatorname{Ad}
(e^{-\omega_k})a_k-b_k\bigr),
\]
with $\zeta(0)=d_{V_0}\eta$ and $D\zeta(0)w=-\frac12([w_k,a_k+b_k])_k$. Invariance gives $Df(\omega)
[\zeta(\omega)]=0$ near $0$. Differentiating along $w$ at $0$ gives $\Hess
f(0)[w,\zeta(0)]=-Df(0)[D\zeta(0)w]$.

(ii) Injectivity follows as in Lemma~\ref{lem:windowgap}(i), with $\eta_y=
\operatorname{Ad}(V_{0,k})\eta_{y+e_\mu}$ along the links $k$ of direction
$0$. $D\Upsilon(0)(\sigma,\eta)=\sigma+d_{V_0}\eta$ is an isomorphism, and
the inverse function theorem applies. Invariance gives $f\circ\Upsilon(s,
\eta)=f(V_0e^s)$, whose Hessian at $0$ is $\Hess f(0)$ on the $s$-variables
and zero in $\eta$. Since $D\Upsilon(0)^{-1}w=(\Pi_{V_0}w,\eta)$ with
$d_{V_0}\eta=w-\Pi_{V_0}w$, the formula follows. If $\nabla f(0)=0$, (i)
shows that $\Hess f(0)$ vanishes on $\g^K\times\mathcal O_{V_0}$, so
$\Hess f(0)[w,w']=\Hess f(0)[\Pi_{V_0}w,\Pi_{V_0}w']$.
\end{proof}

At a point that is not critical, $\Hess f(0)$ does not vanish on the gauge
directions. The Hessian in exponential coordinates of an invariant
function, and with it any absolute bound on it, is therefore not
gauge-invariant; $\mathcal Hf$ is the gauge-invariant object. Let $j(\omega)=
\det\bigl((1-e^{-\operatorname{ad}_\omega})/\operatorname{ad}_\omega\bigr)$
be the density of Haar measure in exponential coordinates. Since $\operatorname
{ad}_\omega$ is skew, $\log j(\omega)=\frac1{24}\Tr(\operatorname{ad}_\omega
^2)+O(\lVert\omega\rVert^4)$. Put
\[
\delta_G=\frac1{12}\sup_{\lVert x\rVert=1}\lvert\Tr(\operatorname{ad}_x^2)
\rvert\le\frac{\dim G}3,
\]
which is $\frac13$ for $\SU(2)$, where $\lVert\operatorname{ad}_x\rVert_{HS}
=2\lVert x\rVert$.

\begin{proposition}[relative one-step bound]\label{prop:relstep}
Let $U=I$, so that $V_0=I$. Let $A$ be smooth near $0\in\g^K$ and suppose
that, for some $\varepsilon\ge0$,
\[
\bigl\lvert\Hess A(0)[\sigma,\sigma]-2\lambda S_W(\sigma)\bigr\rvert\le
\lambda\varepsilon|\sigma|^2\quad\text{for }\sigma\in\mathcal O^\perp.
\tag{H}
\]
Let $A^{\rm gi}$ be the $\Gamma_W$-invariant function with $A^{\rm gi}
(\Upsilon(s,\eta))=A(s)+\sum_k\log j(s_k)$, and let $E=\mathcal HA^{\rm gi}-
2\lambda S_W$ as bilinear forms. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $E(w,g)=0$ for every $w\in\g^K$ and $g\in\mathcal O$;
\item for every $w\in\g^K$,
\[
\begin{split}
\lvert E(w,w)\rvert&\le(\lambda\varepsilon+\delta_G)|\Pi w|^2\le
(\lambda\varepsilon+\delta_G)C_nQ_1(w)\\
&\le\varepsilon'\cdot2\lambda S_W(w),\qquad\varepsilon'=\Bigl(\varepsilon+
\frac{\delta_G}\lambda\Bigr)\frac{C_n}{2c_*},
\end{split}
\]
so that $(1-\varepsilon')\,2\lambda S_W\le\mathcal HA^{\rm gi}\le(1+
\varepsilon')\,2\lambda S_W$;
\item the factor $C_n$ is necessary up to a constant. The
$\Gamma_W$-invariant $F$ with $F(\Upsilon(s,\eta))=\lambda S_W(s)+\frac12
\lambda\varepsilon|s|^2$ has $\Hess F(0)=2\lambda S_W+\lambda\varepsilon
|\cdot|^2$ on $\mathcal O^\perp$ and $\mathcal HF-2\lambda S_W=\lambda
\varepsilon|\Pi\cdot|^2$. At the field $w$ of
Lemma~\ref{lem:windowgap}\textup{(iv)} this is at least $\frac18
\varepsilon C_n^-\cdot2\lambda S_W(w)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\mathcal HA^{\rm gi}(w,g)=0$ by Lemma~\ref{lem:invariantslice}(ii).
$S_W$ is positive semidefinite with $g\in\ker S_W$ by
Lemma~\ref{lem:windowgap}(i), so $S_W(w,g)=0$ by Cauchy--Schwarz.
(ii) By Lemma~\ref{lem:invariantslice}(ii), $\mathcal HA^{\rm gi}(w,w)$ is the
Hessian at $0$ of $s\mapsto A(s)+\sum_k\log j(s_k)$ at $\Pi w$, that is,
$\Hess A(0)[\Pi w,\Pi w]+\frac1{12}\sum_k\Tr(\operatorname{ad}_{(\Pi w)_k}
^2)$. Also $S_W(w)=S_W(\Pi w)$, by (i). Hypothesis (H) at $\sigma=\Pi w$
gives the first inequality. Lemma~\ref{lem:windowgap}(ii) gives the second,
and Lemma~\ref{lem:windowgap}(iii), $Q_1\le S_W/c_*$, gives the third.
(iii) The Hessian of $s\mapsto\lambda S_W(s)+\frac12\lambda\varepsilon|s|^
2$ is $2\lambda S_W+\lambda\varepsilon|\cdot|^2$. That $w$ lies in
$\mathcal O^\perp$ and has $|w|^2=C_n^-Q_1(w)\ge\frac14C_n^-S_W(w)$, by
Lemma~\ref{lem:windowgap}(iii).
\end{proof}

\emph{Loop remainders.} Hypothesis (H) is an absolute bound, and
Proposition~\ref{prop:relstep}(iii) shows that it costs the factor $C_n$. A
remainder built from Wilson loops that are filled by plaquettes obeys a
relative bound instead, at every flat background, and then $C_n$ falls on
the Haar term alone. Let $G\subset\U(N)$, with $\ip XY=-\Tr(XY)$ on $\g$,
and put
\[
s(g)=1-\frac1N\ReTr g=\frac1{2N}\lVert I-g\rVert_{HS}^2\qquad(g\in\U(N)),
\]
which is invariant under conjugation and inversion. For a coarse path $C$
let $V_C$ be its holonomy, the ordered product of its links. An
\emph{ordered filling} of a closed path $C$ is an identity
\begin{equation}\label{eq:filling}
V_C=\prod_{j=1}^{A_C}h_jV_{p_j}^{\epsilon_j}h_j^{-1},\qquad\epsilon_j=\pm1,
\end{equation}
valid for every field, in which each $h_j$ is the holonomy of a path and
$V_{p_j}$ the holonomy around a plaquette $p_j$ read from one of its
corners. Let $m_{Cp}$ be the number of $j$ with $p_j=p$. This is the lattice
form of the non-abelian Stokes theorem of Brali\'c~\cite{Bra80}.\footnote{In
words: the holonomy of a loop is a product of plaquette holonomies, each
carried to the base point along a path. The order of the factors matters,
the field does not.}

\begin{lemma}[filled loops]\label{lem:loopfill}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $g_1,\dots,g_A\in\U(N)$,
\[
s(g_1\cdots g_A)\le A\sum_{j=1}^As(g_j).
\]
\item Every closed path of length $\ell$ in $\Z^4$ has an ordered filling
by at most $\ell(\ell-1)/2$ plaquettes, all in the smallest box that
contains the path.
\item If $C$ has an ordered filling, then $s(V_C)\le A_C\sum_pm_{Cp}\,
s(V_p)$ for every field $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $I-g_1\cdots g_A=\sum_jg_1\cdots g_{j-1}(I-g_j)$ and the
Hilbert--Schmidt norm is unitarily invariant,
\[
\lVert I-g_1\cdots g_A\rVert_{HS}\le\sum_j\lVert I-g_j\rVert_{HS}.
\]
Square, apply Cauchy--Schwarz and divide by $2N$.

(ii) Write $C$ as a word of unit steps from its base point. Suppose two
consecutive steps $u$, from $x$ to $x+e$, and $v$, from $x+e$ to $x+e+f$,
point in different directions, with $e,f\in\{\pm e_\mu\}$. Let $v'$ be the
step from $x$ to $x+f$ and $u'$ the step from $x+f$ to $x+e+f$. The loop
$uv(u')^{-1}(v')^{-1}$ is the boundary of a plaquette $p$ read from its
corner $x$, so $V_uV_v=V_p^{\pm1}V_{v'}V_{u'}$. If $P$ is the part of $C$
before $u$ and $C'$ is $C$ with $uv$ replaced by $v'u'$, then
\[
V_C=\bigl(V_PV_p^{\pm1}V_P^{-1}\bigr)V_{C'}.
\]
Each exchange of two adjacent steps of different directions therefore puts
one factor of the form~\eqref{eq:filling} in front. Sort the steps by
their direction in this way, keeping the order of the steps of one
direction. The number of exchanges is the number of pairs of steps out of
order, at most $\ell(\ell-1)/2$. The sorted path is a succession of runs
along single lines. Since $C$ is closed, each run returns to its starting
point, and a closed path on a line has holonomy $I$: it contains a step
followed by its reverse, which cancel. So $V_C$ is the product of the
factors. The new corner $x+f$ has each coordinate equal to the coordinate
of $x$ or of $x+e+f$, so every path in the process, and every plaquette,
stays in the smallest box containing $C$.

(iii) Apply (i) to~\eqref{eq:filling}; conjugation and inversion do not
change $s$.
\end{proof}

At $V_0\in G^K$, with the links off $K$ fixed, write $D_pw=\frac d{dt}
V_p(V_0e^{tw})|_{t=0}$ for the derivative of the holonomy of $p$. If $V_0$
is flat on $p$, that is $V_{0,p}=I$, then $D_pw\in\g$, and changing the
corner from which $p$ is read conjugates $D_pw$ and leaves $\lVert D_pw
\rVert$ unchanged. At $V_0=I$, $D_pw=\pm(dw)_p$, so $\sum_p\lVert D_pw
\rVert^2=Q_1(w)$.

\begin{proposition}[loop remainders at flat backgrounds]\label{prop:flatloops}
Let $R(V)=\sum_Cr_C\,s(V_C)$, a sum over closed coarse paths $C$, each with a
chosen ordered filling, such that
\[
\mathcal L=\sup_p\sum_C\lvert r_C\rvert A_Cm_{Cp}<\infty
\]
and the series converges with its first two derivatives near $V_0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\lvert R(V)\rvert\le\mathcal L\sum_ps(V_p)$ for every field $V$,
including large fields.
\item If $V_0$ is flat on every plaquette of the fillings, then $\nabla R(0)
=0$ and, in the coordinates $V_0e^\omega$,
\[
\bigl\lvert\Hess R(0)[w,w]\bigr\rvert\le\frac{\mathcal L}N\sum_p\lVert D_pw
\rVert^2\qquad(w\in\g^K).
\]
\item Under (ii), $\Hess R(0)[w,d_{V_0}\eta]=0$ for every $w$ and every
$\eta\in\g^{W^\circ}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{lem:loopfill}(iii),
\[
\lvert R(V)\rvert\le\sum_C\lvert r_C\rvert A_C\sum_pm_{Cp}s(V_p),
\]
and the order of the nonnegative sums may be exchanged.

(ii) For a $C^2$ path $g(t)$ in $\U(N)$ with $g(0)=I$, differentiating
$s(g)=\frac1{2N}\lVert I-g\rVert_{HS}^2$ twice gives
\[
\frac d{dt}s(g(t))\Big|_0=0,\qquad\frac{d^2}{dt^2}s(g(t))\Big|_0=\frac1N
\lVert\dot g(0)\rVert_{HS}^2.
\]
Along $V(t)=V_0e^{tw}$ every factor of~\eqref{eq:filling} equals $I$ at
$t=0$, so $V_C(0)=I$, and the derivative of the product is the sum of the
derivatives of the factors. Since $V_{p_j}(0)=I$, the derivatives of $h_j$
and of $h_j^{-1}$ cancel, and
\[
\dot V_C(0)=\sum_{j=1}^{A_C}\epsilon_j\,h_j(0)\,D_{p_j}w\,h_j(0)^{-1}.
\]
Hence
\[
\begin{split}
\frac{d^2}{dt^2}s(V_C(t))\Big|_0&=\frac1N\lVert\dot V_C(0)\rVert^2\le
\frac1N\Bigl(\sum_j\lVert D_{p_j}w\rVert\Bigr)^2\\
&\le\frac{A_C}N\sum_pm_{Cp}\lVert D_pw\rVert^2.
\end{split}
\]
In the coordinates $\omega$ the path is the line
$\omega=tw$, so this second derivative is $\Hess s(V_C)(0)[w,w]$, and the
first derivative vanishes. Summing with the weights $\lvert r_C\rvert$ gives
(ii).

(iii) $R$ is $\Gamma_W$-invariant: a gauge transformation conjugates $V_C$
by its value at the base point. Since $\nabla R(0)=0$,
Lemma~\ref{lem:invariantslice}(i) gives (iii).
\end{proof}

The flat backgrounds include the pure gauges $V_{0,y,\mu}=g_yg_{y+e_\mu}
^{-1}$, whose links may be far from $I$.

\begin{corollary}[one step with a loop remainder]\label{cor:loopstep}
Let $U=I$, so that $V_0=I$, and let $A=A_0+R$ near $0$, where $\Hess A_0(0)
[\sigma,\sigma]=2\lambda S_W(\sigma)$ for $\sigma\in\mathcal O^\perp$ and
$R$ is as in Proposition~\ref{prop:flatloops}, with all its paths and
fillings in the box $\Lambda$, and $\mathcal L\le N\lambda\varepsilon$.
Then the error $E$ of Proposition~\ref{prop:relstep} vanishes on $\g^K\times
\mathcal O$ and
\[
\begin{split}
\lvert E(w,w)\rvert&\le\lambda\varepsilon Q_1(w)+\delta_G\lvert\Pi w
\rvert^2\le\varepsilon''\cdot2\lambda S_W(w),\\
\varepsilon''&=\Bigl(\varepsilon+\frac{\delta_GC_n}\lambda\Bigr)
\frac1{2c_*}.
\end{split}
\]
For $\SU(2)$, $\lambda=10^{100}$ and $\varepsilon=1.63\cdot10^{-9}$,
$\varepsilon''\le5.60\cdot10^{-9}$ for $n\le10^{40}$ and $\varepsilon''\le
0.1$ for $n\le9.2\cdot10^{49}$, against $n\le8455$ under (H).
\end{corollary}

\begin{proof}
Part (i) of Proposition~\ref{prop:relstep} does not use (H). As in its
part (ii),
\[
E(w,w)=\Hess R(0)[\Pi w,\Pi w]+\frac1{12}\sum_k\Tr\bigl(\operatorname
{ad}_{(\Pi w)_k}^2\bigr),
\]
since the term of $A_0$ is $2\lambda S_W(\Pi w)=2\lambda S_W(w)$.
Proposition~\ref{prop:flatloops}(ii) at $V_0=I$ bounds
the first term by $\lambda\varepsilon Q_1(\Pi w)$, and $Q_1(\Pi w)=Q_1(w)$
because $Q_1$ is positive semidefinite and vanishes on $\mathcal O$
(Lemma~\ref{lem:windowgap}(i)). The second term is at most $\delta_G|\Pi
w|^2\le\delta_GC_nQ_1(w)$ by Lemma~\ref{lem:windowgap}(ii), and $Q_1\le
S_W/c_*$ by Lemma~\ref{lem:windowgap}(iii). The numbers follow from $2c_*>
0.29131$ and $C_n\le\frac54+n^2/\pi^2$.
\end{proof}

Proposition~\ref{prop:relstep}(iii) and Corollary~\ref{cor:loopstep} do not
conflict. The function $F$ there has the error $\frac12\lambda\varepsilon
|\sigma|^2$ in the slice variable, a sum over links that is not a function
of loops. The Hessian of a loop remainder at a flat background is a sum of
squares of combinations of the curvature derivatives $D_pw$, so $Q_1$
itself controls it.

\begin{remark}[what the loop bound does not give]\label{rem:valueshessians}
The bound has three limits.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Winding loops.} On the whole coarse torus of side $L$, a loop
winding around the torus has no filling. Take the field with $V_{y,\mu}=I$
for $\mu\ne0$ and
\[
V_{y,0}=g=\operatorname{diag}\bigl(e^{i\pi/2L},e^{-i\pi/2L}\bigr)\in\SU(2).
\]
Every plaquette holonomy is $I$, while the loop along direction $0$ has
holonomy $g^L=\operatorname{diag}(i,-i)$, and $s(g^L)=1$. No bound of $s(V_C)$ by a
multiple of the plaquette action holds for it. In the box $\Lambda$ every
closed path has a filling, by Lemma~\ref{lem:loopfill}(ii).
\item \emph{Values are not Hessians.} For $\SU(2)$, $m\in4\mathbb N$ and
$g(\theta)=\operatorname{diag}(e^{i\theta},e^{-i\theta})$, the function
$R_m(g(\theta))=\epsilon(1-\cos\theta)\cos(m\theta)$ is a class function,
smooth because $\cos(m\theta)=T_m(\frac12\Tr g)$ with $T_m$ the Chebyshev
polynomial. It satisfies $\lvert R_m\rvert\le\epsilon s$ everywhere, while
\[
\frac{d^2}{d\theta^2}R_m(g(\theta))\Big|_{\theta=\pi/2}=-\epsilon m^2,
\]
since $\cos\frac{m\pi}2=1$ and $\sin\frac{m\pi}2=0$. Composed with one
plaquette holonomy it is a gauge-invariant action term with a relative
bound on its values and an unbounded Hessian at a background where that
plaquette has holonomy $g(\pi/2)$. A relative bound on the values of the
remainder therefore gives no Hessian bound at curved backgrounds; part (ii)
of Proposition~\ref{prop:flatloops} uses flatness through $V_C(0)=I$.
\item \emph{The representation.} The induced action is not shown here to be
a series of filled loops with small $\mathcal L$. Its determinants and
coarea factors are not of this form as they stand, and the Haar term
$\delta_G$ keeps the factor $C_n$.
\end{enumerate}
\end{remark}

\emph{Curved backgrounds.} Proposition~\ref{prop:flatloops}(ii) uses
flatness through $V_C(0)=I$, and Remark~\ref{rem:valueshessians}(b) shows
that a bound on values cannot replace it. A bound on the coefficients can.
At a background whose plaquettes lie within $\kappa$ of $I$, the Hessian of
a loop remainder is bounded by a covariant plaquette form plus a Euclidean
term of order $\kappa$ (Proposition~\ref{prop:curvedloops}). On the window
the Euclidean term costs a factor of order $\kappa n^2$
(Lemma~\ref{lem:smallcurv}), and this order is attained
(Proposition~\ref{prop:curvedsharp}). Measured by the action of the
background on the window, the loss is of order $\lVert\kappa\rVert_2$ for
every $n$, and this order is attained as well
(Proposition~\ref{prop:actionloops}, Corollary~\ref{cor:actionsharp}).
Norms of matrices in $\U(N)$ are operator norms in this part.

For a path $\gamma$ and $w\in\g^K$, extended by zero, let
\[
Z_\gamma(w)=\frac d{dt}\Big|_{t=0}V_\gamma(V_0)^{-1}V_\gamma(V_0e^{tw})
\in\g
\]
be the derivative of its holonomy at $V_0$, trivialised on the left. If
$\gamma$ makes the steps $k_1,\dots,k_\ell$ with orientations $\epsilon_i
=\pm1$, then $(V_ke^{tw_k})^{-1}=V_k^{-1}e^{-t\operatorname{Ad}(V_k)w_k}$
gives
\begin{equation}\label{eq:pathexp}
V_\gamma(V_0e^{tw})=V_\gamma(V_0)\,e^{tY_1}\cdots e^{tY_\ell},\qquad
Z_\gamma(w)=\sum_iY_i,
\end{equation}
where $Y_i=\operatorname{Ad}(s_i^{-1})w_{k_i}$ if $\epsilon_i=1$, $Y_i=
-\operatorname{Ad}(s_i^{-1}V_{0,k_i})w_{k_i}$ if $\epsilon_i=-1$, and
$s_i$ is the holonomy at $V_0$ of the part of $\gamma$ after its $i$-th
step. In particular $\lVert Y_i\rVert=\lVert w_{k_i}\rVert$. For a
plaquette $p$ in the plane $\{\mu,\nu\}$, $\mu<\nu$, with base point $x$,
$Z_p$ is taken along $(x,\mu)$, $(x+e_\mu,\nu)$, $(x+e_\nu,\mu)^{-1}$,
$(x,\nu)^{-1}$, and
\[
Q^{V_0}(w)=\sum_p\lVert Z_p(w)\rVert^2
\]
is the \emph{covariant plaquette form} at $V_0$. If $V_{0,p}=I$, then
$Z_p(w)=D_pw$; in particular $Q^I=Q_1$. A filling~\eqref{eq:filling} is in
\emph{normal form} if every $V_{p_j}$ is read from the base point of $p_j$
in this order. Reading $p$ from another corner, or in the other direction,
conjugates $V_p$ by the holonomy of at most two of its links and may invert
it, so every ordered filling is brought to normal form by lengthening each
$h_j$ by at most two links. For a closed path $C$ with a filling in normal
form let $\ell_C$ be its length, $n_{Ck}$ the number of its steps along the
link $k$, $T_C=\sum_j\ell(h_j)$ the total length of the paths $h_j$, and
$t_{Ck}$ the number of their steps along $k$.

\begin{lemma}[a filled loop at a curved background]\label{lem:curvedloop}
Let $C$ be a closed path with an ordered filling in normal form, and let
$\lVert I-V_{0,p_j}\rVert\le\kappa$ for every $j$. In the coordinates
$V_0e^\omega$, for every $w\in\g^K$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item with $Z_C=Z_C(w)$,
\[
\Hess s(V_C)(0)[w,w]=-\frac1N\ReTr\Bigl(V_C(V_0)\Bigl(Z_C^2+\sum_{i<i'}
[Y_i,Y_{i'}]\Bigr)\Bigr);
\]
\item $\lVert Z_C\rVert\le\sum_j\lVert Z_{p_j}\rVert+2\kappa\sum_j\lVert
Z_{h_j}\rVert$;
\item the second derivative differs from $\frac1N\lVert Z_C\rVert^2$ by
\[
\begin{split}
\Bigl\lvert\Hess s(V_C)(0)[w,w]&-\frac1N\lVert Z_C\rVert^2\Bigr\rvert\\
&\le\frac{A_C\kappa}N\Bigl(\lVert Z_C\rVert^2+\ell_C\sum_kn_{Ck}\lVert w_k
\rVert^2\Bigr);
\end{split}
\]
\item with $a_C=(1+\kappa)(1+A_C\kappa)$,
\[
\begin{split}
\bigl\lvert\Hess s(V_C)(0)[w,w]\bigr\rvert&\le\frac{a_CA_C}N\sum_pm_{Cp}
\lVert Z_p\rVert^2\\
&\quad+\frac\kappa N\sum_k\bigl(A_C\ell_Cn_{Ck}+4a_CT_Ct_{Ck}\bigr)
\lVert w_k\rVert^2 .
\end{split}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\eqref{eq:pathexp}, $V_C(V_0e^{tw})=V_C(V_0)E(t)$ with $E(t)=
e^{tY_1}\cdots e^{tY_\ell}$, so $E(0)=I$ and
\[
E''(0)=\sum_iY_i^2+2\sum_{i<i'}Y_iY_{i'}=Z_C^2+\sum_{i<i'}[Y_i,Y_{i'}].
\]
Differentiate $s(g)=1-\frac1N\ReTr g$ twice.

(ii) The identity~\eqref{eq:filling} holds for every field, so it may be
differentiated. Let $Z(g)$ denote the left-trivialised derivative of a
holonomy~$g$. Then $Z(h^{-1})=-\operatorname{Ad}(h)Z(h)$ and
\[
Z(G_1\cdots G_A)=\sum_j\operatorname{Ad}\bigl((G_{j+1}\cdots G_A)^{-1}
\bigr)Z(G_j).
\]
For $G=hVh^{-1}$ these give
\[
Z(G)=\operatorname{Ad}(h)Z(V)+\operatorname{Ad}(h)\bigl(\operatorname{Ad}
(V^{-1})-1\bigr)Z(h).
\]
Take $G_j=h_jV_{p_j}^{\epsilon_j}h_j^{-1}$. Then $\lVert Z(V_{p_j}^{
\epsilon_j})\rVert=\lVert Z_{p_j}\rVert$, and $\lVert\operatorname{Ad}(g)
-1\rVert\le2\lVert I-g\rVert$ for unitary $g$, since $\operatorname{Ad}(g)
x-x=(g-I)xg^{-1}+x(g^{-1}-I)$. As $\operatorname{Ad}$ is isometric, (ii)
follows.

(iii) Put $M=V_C(V_0)-I$. Each factor of~\eqref{eq:filling} has $\lVert I
-G_j\rVert=\lVert I-V_{0,p_j}\rVert\le\kappa$, so the telescoping sum in
the proof of Lemma~\ref{lem:loopfill}(i) gives $\lVert M\rVert\le A_C
\kappa$. Since $-\Tr Z_C^2=\lVert Z_C\rVert^2$ and $\Tr[Y,Y']=0$, part (i)
gives
\[
\begin{split}
\Hess s(V_C)(0)[w,w]&-\frac1N\lVert Z_C\rVert^2\\
&=-\frac1N\ReTr\Bigl(M\Bigl(Z_C^2+\sum_{i<i'}[Y_i,Y_{i'}]\Bigr)\Bigr).
\end{split}
\]
With $\lvert\Tr(MX)\rvert\le\lVert M\rVert\,\lVert X\rVert_1$, $\lVert
Z_C^2\rVert_1=\lVert Z_C\rVert^2$, $\lVert[Y,Y']\rVert_1\le2\lVert Y\rVert
\lVert Y'\rVert$ and
\[
2\sum_{i<i'}\lVert Y_i\rVert\lVert Y_{i'}\rVert\le\Bigl(\sum_i\lVert
w_{k_i}\rVert\Bigr)^2\le\ell_C\sum_kn_{Ck}\lVert w_k\rVert^2,
\]
(iii) follows.

(iv) By (ii) and $(a+b)^2\le(1+\kappa)a^2+(1+\kappa^{-1})b^2$,
\[
\lVert Z_C\rVert^2\le(1+\kappa)A_C\sum_pm_{Cp}\lVert Z_p\rVert^2+4\kappa
(1+\kappa)\Bigl(\sum_j\lVert Z_{h_j}\rVert\Bigr)^2,
\]
and $\bigl(\sum_j\lVert Z_{h_j}\rVert\bigr)^2\le\bigl(\sum_kt_{Ck}\lVert
w_k\rVert\bigr)^2\le T_C\sum_kt_{Ck}\lVert w_k\rVert^2$; for $\kappa=0$ the
first bound follows from (ii) directly. Insert this in (iii).
\end{proof}

The Euclidean term is converted with the gap of $Q^{V_0}$ off the gauge
directions, which depends on the curvature alone.

\begin{lemma}[the window at small curvature]\label{lem:smallcurv}
Let $\Lambda'=\prod_\nu[a_\nu-1,a_\nu+n]$, and suppose that $\lVert I-
V_{0,p}\rVert\le\kappa$ for every plaquette $p$ with its corners in
$\Lambda'$, the links off $K$ included. Put $\delta=3(n+1)\kappa$ and
$\varrho_0=C_n^{1/2}/(1-2\delta/s_n)$, and suppose $2\delta<s_n$ and
$\gamma_\kappa=\sqrt{432}\,\delta\varrho_0<1$. Then
\[
|u|^2\le\varrho_n(\kappa)^2\,Q^{V_0}(u)\quad(u\in\mathcal O_{V_0}^\perp),
\qquad\varrho_n(\kappa)=\frac{\varrho_0}{1-\gamma_\kappa}.
\]
If $\kappa(n+2)^2\le10^{-2}$, the hypotheses hold and $\varrho_n(\kappa)^2
\le2.31\,C_n$.
\end{lemma}

\begin{proof}
A gauge transformation $g\in G^{\Lambda'}$ acts on the links of $\Lambda'$
by $(gV)_{y,\mu}=g_yV_{y,\mu}g_{y+e_\mu}^{-1}$. Let $(Tw)_{y,\mu}=
\operatorname{Ad}(g_{y+e_\mu})w_{y,\mu}$, an isometry of $\g^K$. Then
$(gV_0)e^{Tw}=g(V_0e^w)$, so $Z_p$ at $gV_0$ in the direction $Tw$ is
$\operatorname{Ad}(g_x)Z_p(w)$, $x$ the base point of $p$, and $Q^{gV_0}(Tw)
=Q^{V_0}(w)$. Also $d_{gV_0}(\operatorname{Ad}(g)\eta)=Td_{V_0}\eta$, so $T$
maps $\mathcal O_{V_0}^\perp$ onto $\mathcal O_{gV_0}^\perp$, and the
plaquette holonomies are conjugated. The statement for $gV_0$ therefore
gives it for $V_0$.

The links $(x,\mu)$ of $\Lambda'$ with $x_\nu=a_\nu-1$ for every $\nu<\mu$
form a spanning tree of $\Lambda'$, so $g$ can be chosen with $gV_0=I$ on
them; write $V_0$ for $gV_0$. Let $(x,\mu)$ be another link of $\Lambda'$,
and $\nu<\mu$ the least direction with $x_\nu\ge a_\nu$. The plaquette $p$
in the plane $\{\nu,\mu\}$ with base point $x-e_\nu$ has its corners in
$\Lambda'$, and its two links of direction $\nu$ lie in the tree, since
their coordinates below $\nu$ are those of $x$. So $V_{0,p}=V_{0,x,\mu}
V_{0,x-e_\nu,\mu}^{-1}$ and $\lVert I-V_{0,x,\mu}\rVert\le\kappa+\lVert I-
V_{0,x-e_\nu,\mu}\rVert$. Induction on $\sum_{\nu<\mu}(x_\nu-a_\nu+1)\le\mu
(n+1)$ gives $\lVert I-V_{0,k}\rVert\le\delta$ for every link $k$ of
$\Lambda'$.

Then $\lVert\operatorname{Ad}(V_{0,k}^{-1})-1\rVert\le2\delta<s_n$, and
Lemma~\ref{lem:curvedwindow} gives $|u|\le\varrho_0Q_1(u)^{1/2}$ on
$\mathcal O_{V_0}^\perp$. By~\eqref{eq:pathexp}, $Z_p(u)-(du)_p=\sum_i\pm
(\operatorname{Ad}(g_i)-1)u_{k_i}$, where $g_i$ is a holonomy of three, two,
two and one links of $p$ for $i=1,\dots,4$. Hence $\lVert Z_p(u)-(du)_p
\rVert\le2\delta(3b_1+2b_2+2b_3+b_4)$ with $b_i=\lVert u_{k_i}\rVert$, and
its square is at most $72\delta^2\sum_ib_i^2$. A link lies in six
plaquettes, so
\[
\begin{split}
Q_1(u)^{1/2}&\le Q^{V_0}(u)^{1/2}+\sqrt{432}\,\delta|u|,\\
|u|&\le\varrho_0Q^{V_0}(u)^{1/2}+\gamma_\kappa|u|.
\end{split}
\]
For the numbers, $s_n\ge2/n$ and $C_n\le1+n^2/4\le(n+2)^2/4$ give $2\delta
/s_n\le3n(n+1)\kappa\le0.03$ and $\gamma_\kappa\le\frac{3\sqrt{432}}{2(1-
0.03)}\kappa(n+2)^2\le0.3215$, so $\varrho_n(\kappa)^2\le C_n/(0.97^2
\cdot0.6785^2)\le2.31\,C_n$.
\end{proof}

\begin{proposition}[loop remainders at curved backgrounds]
\label{prop:curvedloops}
Let $R(V)=\sum_Cr_C\,s(V_C)$, with fillings in normal form, converge with
its first two derivatives near $V_0$. Let $\lVert I-V_{0,p}\rVert\le
\kappa$ for every plaquette of the fillings, and put $a_C=(1+\kappa)(1+
A_C\kappa)$,
\[
\begin{split}
\mathcal L_\kappa&=\sup_p\sum_C\lvert r_C\rvert\,a_CA_Cm_{Cp},\\
\mathcal M_\kappa&=\sup_k\sum_C\lvert r_C\rvert\bigl(A_C\ell_Cn_{Ck}+4a_C
T_Ct_{Ck}\bigr).
\end{split}
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $w\in\g^K$,
\[
\bigl\lvert\Hess R(0)[w,w]\bigr\rvert\le\frac{\mathcal L_\kappa}N
Q^{V_0}(w)+\frac{\kappa\mathcal M_\kappa}N|w|^2.
\]
\item $R$ is $\Gamma_W$-invariant, and $\lvert\mathcal HR(w,w)\rvert\le
\frac{\mathcal L_\kappa}NQ^{V_0}(\Pi_{V_0}w)+\frac{\kappa\mathcal
M_\kappa}N\lvert\Pi_{V_0}w\rvert^2$.
\item Under the hypotheses of Lemma~\ref{lem:smallcurv},
\[
\lvert\mathcal HR(w,w)\rvert\le\frac{\mathcal L_\kappa+\kappa\varrho_n
(\kappa)^2\mathcal M_\kappa}N\,Q^{V_0}(\Pi_{V_0}w),
\]
and if $\kappa(n+2)^2\le10^{-2}$ the factor is at most $(\mathcal L_\kappa
+0.58\,\kappa(n+2)^2\mathcal M_\kappa)/N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Sum Lemma~\ref{lem:curvedloop}(iv) with the weights $\lvert r_C\rvert$
and exchange the nonnegative sums. (ii) A gauge transformation in
$\Gamma_W$ fixes the links off $K$ and conjugates $V_C$, so $R$ is
invariant, and Lemma~\ref{lem:invariantslice}(ii) gives $\mathcal HR(w,w)=
\Hess R(0)[\Pi_{V_0}w,\Pi_{V_0}w]$. (iii) Lemma~\ref{lem:smallcurv} at $u=
\Pi_{V_0}w$, with $2.31\,C_n\le0.58(n+2)^2$.
\end{proof}

The background $V_0$ need not be a critical point of $R$ or of the induced
action: the gradient terms of Lemma~\ref{lem:invariantslice}(i) are removed
by the projection, and the bound holds uniformly on the set of fields with
plaquettes within $\kappa$ of $I$, without third derivatives. At $\kappa=0$,
$\mathcal L_0=\mathcal L$ and (i) is Proposition~\ref{prop:flatloops}(ii).
For the plaquette sum $R=r\sum_ps(V_p)$, $\mathcal L_\kappa=(1+\kappa)^2
\lvert r\rvert$ and $\mathcal M_\kappa=24\lvert r\rvert$, so (iii) gives
the factor $(1+\kappa)^2+14\kappa(n+2)^2$ times $\lvert r\rvert/N$. At
$V_0=I$, $Q^I\circ\Pi=Q_1\le S_W/c_*$. At a curved background the Gaussian
reference is $2\lambda S^U_W\circ\Pi_{V_0}$
(Remark~\ref{rem:relstepinputs}(d)), and its comparison with $Q^{V_0}\circ
\Pi_{V_0}$ is not proved here. The order $\kappa n^2$ of the loss in (iii)
cannot be improved.

\begin{proposition}[the loss $\kappa n^2$ is attained]
\label{prop:curvedsharp}
Let $G=\SU(2)$, $a_\nu=1$, $X_j=i\sigma_j/\sqrt2$, $0<\alpha\le\pi/4$ and
$\varsigma=\pm1$. On the links of $\Lambda'$ let $V_{0,x,0}=A=\cos\alpha+
i\sigma_1\sin\alpha$, $V_{0,x,1}=B=\cos\alpha+\varsigma i\sigma_2\sin
\alpha$ and $V_{0,x,2}=V_{0,x,3}=I$. The plaquettes in the plane $\{0,1\}$
have holonomy $ABA^{-1}B^{-1}$, with $\lVert I-ABA^{-1}B^{-1}\rVert=2\sin^2
\alpha=\kappa$, and the others have holonomy $I$. Let $\phi(j)=\sin(\pi j/
(n+1))$ for $1\le j\le n$, $\phi(j)=0$ otherwise, and for $y\in W$
\[
u_{y,0}=\phi(y_1)\phi(y_2)\phi(y_3)X_1,\qquad u_{y,1}=\phi(y_0)\phi(y_2)
\phi(y_3)X_2,
\]
with $u=0$ on the other links. Let $P=\sum_ps(V_p)$ over the plaquettes of
$\Lambda'$. Then $u\in\mathcal O_{V_0}^\perp$, $\mathcal HP(u,u)=\Hess
P(0)[u,u]$, and for $n\ge9$ and $\sin^2\alpha\le10^{-2}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item if $\varsigma=1$ and $\kappa(n+1)^2\le2$, then $\mathcal HP(u,u)\ge
\bigl(1+0.037\,\kappa(n+1)^2\bigr)\frac12Q^{V_0}(u)$;
\item if $\varsigma=-1$ and $\kappa(n+1)^2\ge31$, then $\mathcal HP(u,u)<0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $s=\sin\alpha$, $c=\cos\alpha$, $x=\pi/(2n+2)$ and $\Psi=((n+1)/2)^2$.
Then $\sum_j\phi(j)^2=(n+1)/2$, $\sum_j\phi(j)\phi(j+1)=\cos(2x)(n+1)/2$
and $\sum_j\phi(j)=\cot x$.

$\operatorname{Ad}(A)$ is the rotation by $2\alpha$ about $X_1$ and
$\operatorname{Ad}(B)$ the rotation by $2\varsigma\alpha$ about $X_2$; in
particular $\operatorname{Ad}(A)X_1=X_1$ and $\operatorname{Ad}(B)X_2=X_2$.
The adjoint of $d_{V_0}$ is $(d_{V_0}^*u)_y=\sum_\mu(\operatorname{Ad}(V_{0,
y,\mu})u_{y,\mu}-u_{y-e_\mu,\mu})$, so for $y\in W^\circ$
\[
(d_{V_0}^*u)_y=(u_{y,0}-u_{y-e_0,0})+(u_{y,1}-u_{y-e_1,1})=0,
\]
because $u_{\cdot,0}$ does not depend on $y_0$ nor $u_{\cdot,1}$ on $y_1$ in
$W$. So $\Pi_{V_0}u=u$, and $\mathcal HP(u,u)=\Hess P(0)[u,u]$ by
Lemma~\ref{lem:invariantslice}(ii). The real part of the commutator
$ABA^{-1}B^{-1}$ of unit quaternions with orthogonal axes is $1-2s^4$, so
its eigenvalues $e^{\pm i\vartheta}$ have $1-\cos\vartheta=2s^4$ and
$\lVert I-ABA^{-1}B^{-1}\rVert=(2-2\cos\vartheta)^{1/2}=2s^2$.

In the plane $\{0,\nu\}$, $\nu\ge2$, with coefficients $f,f'$ of $u$ on
$(z,0)$, $(z+e_\nu,0)$, the holonomy along $V_0e^{tu}$ is $Ae^{t(f-f')X_1}
A^{-1}$. So $Z_p=(du)_p$, and the Hessian of $s(V_p)$ is $\frac12(f-f')^2=
\frac12\lVert(du)_p\rVert^2$. The same holds in the planes $\{1,\nu\}$, and
$u$ vanishes in the plane $\{2,3\}$. In the plane $\{0,1\}$ let $f$, $g'$,
$f'$, $g$ be the coefficients of $u$ on $(z,0)$, $(z+e_0,1)$, $(z+e_1,0)$,
$(z,1)$, and $F=f+f'$, $G=g+g'$. By~\eqref{eq:pathexp},
\[
\begin{gathered}
Y_1=f\operatorname{Ad}(BAB^{-1})X_1,\quad Y_2=g'\operatorname{Ad}(BA)X_2,\\
Y_3=-f'\operatorname{Ad}(B)X_1,\quad Y_4=-gX_2 .
\end{gathered}
\]
In the basis $X_1,X_2,X_3$, with $c_2=\cos2\alpha$, $s_2=\sin2\alpha$, these
are $f(c_2^2+c_2s_2^2,-\varsigma s_2^2,\varsigma s_2c_2(1-c_2))$, $g'(
\varsigma s_2^2,c_2,-s_2c_2)$, $-f'(c_2,0,\varsigma s_2)$ and $-g(0,1,0)$.
Their inner products give
\[
\lVert Z_p\rVert^2=(f-f')^2+(g-g')^2+4s^2(ff'+gg')+8\varsigma s^2c^2fg .
\]
Write $ABA^{-1}B^{-1}=(1-2s^4)I+\hat C$ with $\hat C\in\g$; its
coordinates are $2\sqrt2s^2(sc,-\varsigma sc,-\varsigma c^2)$. Since $Z^2=
-\frac12\lVert Z\rVert^2I$ on $\mathfrak{su}(2)$,
Lemma~\ref{lem:curvedloop}(i) gives
\[
\Hess s(V_p)(0)[u,u]=\bigl(\tfrac12-s^4\bigr)\lVert Z_p\rVert^2+\tfrac12
\Bigl\langle\hat C,\sum_{i<i'}[Y_i,Y_{i'}]\Bigr\rangle,
\]
and the six triple products $\ip{\hat C}{[Y_i,Y_{i'}]}=-\sqrt2\det(\hat C,
Y_i,Y_{i'})$ add up to
\[
\begin{split}
\Hess s(V_p)(0)[u,u]&=\tfrac12\lVert Z_p\rVert^2-s^4(F^2+G^2)\\
&\quad+2\varsigma s^2c^2(FG-2fg).
\end{split}
\]
Both are identities between polynomials in $c$, $s$, $f$, $f'$, $g$, $g'$
modulo $c^2+s^2=1$.

Over the plaquettes of the plane $\{0,1\}$, $\sum ff'=\sum gg'=\frac12n(n+1)
\cos(2x)\Psi$, $\sum fg=\cot^2x\,\Psi$, $\sum FG=\sigma^2\Psi$ with $\sigma
=\sum_{j=1}^n(\phi(j)+\phi(j+1))=2\cot x-\sin2x$, and $\sum(F^2+G^2)=4n(n+1)
\cos^2x\,\Psi$. Also $|u|^2=n(n+1)\Psi$, and as in
Lemma~\ref{lem:windowgap}(iv), $Q_1(u)=12\sin^2x\,|u|^2$. Hence
\[
\begin{split}
Q^{V_0}(u)&=Q_1(u)+\Psi s^2\bigl(4n(n+1)\cos2x\\
&\quad+8\varsigma c^2\cot^2x\bigr),\\
\Hess P(0)[u,u]&=\tfrac12Q^{V_0}(u)-4s^4n(n+1)\cos^2x\,\Psi\\
&\quad+2\varsigma s^2c^2(\sigma^2-2\cot^2x)\Psi .
\end{split}
\]
From $\tan x\ge x$ and $\cos x\ge1-x^2/2$, $x^{-2}-1\le\cot^2x\le x^{-2}$;
and $\sigma^2-2\cot^2x=2\cot^2x-8\cos^2x+\sin^22x\ge2x^{-2}-10$. Also
$\frac12Q_1(u)=6\sin^2x\,n(n+1)\Psi\le\frac32\pi^2\Psi$. Put $t=s^2(n+1)^2
=\frac12\kappa(n+1)^2$, so that $s^2x^{-2}=4t/\pi^2$, and use $n\ge9$ and
$s^2\le10^{-2}$.

(i) Here
\[
\begin{split}
&\Hess P(0)[u,u]-\tfrac12Q^{V_0}(u)\\
&\qquad\ge\Psi t\Bigl(c^2\Bigl(\frac{16}{\pi^2}-\frac{20}{(n+1)^2}\Bigr)
-4s^2\Bigr)\ge1.3669\,\Psi t,\\
&\tfrac12Q^{V_0}(u)\le\Psi\Bigl(\frac{3\pi^2}2+t\Bigl(2+\frac{16}{\pi^2}
\Bigr)\Bigr)\le18.43\,\Psi
\end{split}
\]
for $t\le1$. The ratio is at least $0.0741\,t\ge0.037\,\kappa(n+1)^2$.

(ii) Here, dropping the term in $s^4$,
\[
\begin{split}
\Hess P(0)[u,u]&\le\Psi\Bigl(\frac{3\pi^2}2+t\Bigl(2-\frac{32c^2}{\pi^2}
\Bigr)+24s^2c^2\Bigr)\\
&\le\Psi\Bigl(\frac{3\pi^2}2-0.9698\,t\Bigr),
\end{split}
\]
which is negative for $2t\ge31$. The constants follow from $c^2\ge0.99$,
$s^2\le t/100$ and $9.8696<\pi^2<9.8697$: in (i), $0.99(1.62112-0.2)-0.04\ge
1.3669$ and $14.805+3.622\le18.43$; in (ii), $2-31.68/9.8697+0.24\le
-0.9698$ and $14.805/0.9698<15.27$.
\end{proof}

For $R=rP$ with $r>0$, part (i) gives $\mathcal HR(u,u)\ge(1+0.037\,\kappa
(n+1)^2)\frac{\mathcal L}NQ^{V_0}(\Pi_{V_0}u)$, against the factor $(1+
\kappa)^2+14\kappa(n+2)^2$ of Proposition~\ref{prop:curvedloops}(iii):
the loss is of order $\kappa n^2$ in both. Part (ii) says more. Once
$\kappa(n+1)^2\ge31$, the covariant Hessian of the coarse plaquette action
has a negative direction off the gauge directions, so it obeys no
comparison with a positive semidefinite gauge-invariant form there (Fig.~\ref{fig:curvedsharp}). This is
the lattice form of the unstable mode of Nielsen and Olesen~\cite{NO78} in
a constant chromomagnetic field. The comparison asked for in
Remark~\ref{rem:relstepinputs}(d) must therefore lose a multiple of $\kappa
\lvert\cdot\rvert^2$, and on a window of side $n$ it is a relative bound
only while $\kappa n^2$ is small.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_curvedsharp.png}
\caption{The ratio of the covariant Hessian of the plaquette action to half
the covariant plaquette form at the field $u$ and the background of
Proposition~\ref{prop:curvedsharp}, from the closed forms in its proof.
(a) The ratio over the window side $n$ and $\kappa(n+1)^2$, for the two
orientations $\varsigma=\pm1$. (b) The section $n=63$: for $\varsigma=+1$
the ratio exceeds one, above the bound of part (i), dashed; for
$\varsigma=-1$ it changes sign near $\kappa(n+1)^2=23$, below the
threshold $31$ of part (ii).}
\label{fig:curvedsharp}
\end{figure*}

\emph{Curvature in the action.} The loss $\kappa n^2$ of
Proposition~\ref{prop:curvedloops}(iii) comes from the supremum $\kappa$ of
the curvature and from the gap $C_n$ of the window in $\ell^2$. In four
dimensions the Euclidean term can be paid instead with the $\ell^2$ norm of
the curvature, the square root of the Wilson action of the background, and
an $\ell^4$ bound on the field, which holds on the window with a constant
independent of $n$. For a plaquette $p$ write $\kappa_p=\lVert I-V_{0,p}
\rVert$, the operator norm, which does not depend on the corner from which
$p$ is read or on its orientation, and put
\[
\lVert\kappa\rVert_2=\Bigl(\sum_p\kappa_p^2\Bigr)^{1/2}\le\Bigl(2N\sum_p
s(V_{0,p})\Bigr)^{1/2},
\]
the sums over the plaquettes with their corners in the box $\Lambda'=
\prod_\nu[a_\nu-1,a_\nu+n]$ of Lemma~\ref{lem:smallcurv}; the inequality is
$\kappa_p\le\lVert I-V_{0,p}\rVert_{HS}$. For $w\in\g^K$ put $\lvert w
\rvert_4=(\sum_k\lVert w_k\rVert^4)^{1/4}$. As in the proof of
Lemma~\ref{lem:windowgap}, a link $(y,\mu)\in K$ is inner when $y_\nu>a_\nu$
for every $\nu\ne\mu$, and a face link otherwise.

The $\ell^4$ bound rests on an inequality of Gagliardo type. For finite
sets $X_1,\dots,X_d$, $d\ge2$, and $x\in\prod_iX_i$, let $\hat x_i$ be $x$
with its $i$-th coordinate removed. If $F_i\ge0$ are functions of $\hat
x_i$, then
\begin{equation}\label{eq:gagliardo}
\sum_x\prod_{i=1}^dF_i(\hat x_i)^{\frac1{d-1}}\le\prod_{i=1}^d\Bigl(
\sum_{\hat x_i}F_i(\hat x_i)\Bigr)^{\frac1{d-1}}.
\end{equation}
For $d=2$ both sides equal $\sum F_1\sum F_2$. For $d\ge3$, sum first over
$x_d$, on which $F_d$ does not depend. H\"older's inequality with $d-1$
factors bounds $\sum_{x_d}\prod_{i<d}F_i^{1/(d-1)}$ by $\prod_{i<d}
G_i^{1/(d-1)}$, where $G_i=\sum_{x_d}F_i$ does not depend on $x_i$ or
$x_d$. H\"older's inequality with the exponents $d-1$ and $(d-1)/(d-2)$ in
the remaining variables, and~\eqref{eq:gagliardo} for $d-1$ applied to the
$G_i$, give the claim, since $\sum G_i=\sum F_i$.

\begin{lemma}[a Sobolev inequality on the window]\label{lem:windowsobolev}
Let $n\ge2$, fix $\mu$, and let $B_\mu$ be the set of $y$ with $a_\mu\le
y_\mu\le a_\mu+n-1$ and $a_\nu+1\le y_\nu\le a_\nu+n-1$ for $\nu\ne\mu$. For
$f\colon B_\mu\to[0,\infty)$, extended by zero, let $E_\mu(f)$ be the sum
of $(f(y+e_\nu)-f(y))^2$ over the pairs $(y,y+e_\nu)$, $\nu\ne\mu$, that
meet $B_\mu$, and over the pairs $(y,y+e_\mu)$ in $B_\mu$. Then
\[
\Bigl(\sum_yf(y)^4\Bigr)^{1/2}\le c_S\,E_\mu(f),\qquad c_S=\Bigl(\frac{27}
{32}\Bigr)^{1/2}<0.9186 .
\]
\end{lemma}

\begin{proof}
Put $g=f^3$, $\Phi=(\sum f^4)^{1/2}$, $a_\nu^2$ for the part of
$E_\mu(f)$ in the direction $\nu$, and $b=a_\mu$. In a direction $\nu\ne
\mu$ a line of $B_\mu$ has $n-1$ points and $g$ vanishes at its two ends
outside $B_\mu$. Summing the differences of $g$ from either end gives $g(y)
\le F_\nu(\hat y_\nu)=\frac12h_\nu(\hat y_\nu)$, where $h_\nu$ is the sum of
$\lvert g(z+e_\nu)-g(z)\rvert$ over the $n$ pairs of the line. In the
direction $\mu$ a line has $n$ points, and $g(y)\le g(z)+h_\mu$ for every
$z$ on it, where $h_\mu$ is the sum over its $n-1$ pairs; averaging over
$z$ gives $g(y)\le F_\mu(\hat y_\mu)=\frac1n\sum_zg(z)+h_\mu(\hat y_\mu)$.

For $s,t\ge0$, $\lvert s^3-t^3\rvert\le\frac32\lvert s-t\rvert(s^2+t^2)$,
and each point of a line is an end of at most two of its pairs. By
Cauchy--Schwarz and $(s^2+t^2)^2\le2(s^4+t^4)$, the sum of $\lvert g(z+e_
\nu)-g(z)\rvert$ over all pairs in the direction $\nu$ is at most
\[
\frac32a_\nu\Bigl(\sum2\bigl(f(z)^4+f(z+e_\nu)^4\bigr)\Bigr)^{1/2}\le3a_\nu
\Phi .
\]
Fix $\nu_0\ne\mu$. The Dirichlet Laplacian on a line of $n-1$ points has
least eigenvalue $4\sin^2(\pi/2n)\ge4/n^2$, so $\sum f^2\le\frac{n^2}4
a_{\nu_0}^2$, and $\frac1n\sum g\le\frac1n(\sum f^2)^{1/2}\Phi\le\frac12
a_{\nu_0}\Phi$. Hence $\sum F_\nu\le\frac32a_\nu\Phi$ for $\nu\ne\mu$ and
$\sum F_\mu\le(\frac12a_{\nu_0}+3b)\Phi$. Since $f^4=g^{4/3}\le\prod_\rho
F_\rho^{1/3}$, \eqref{eq:gagliardo} with $d=4$ gives
\[
\Phi^2\le\Phi^{4/3}\Bigl(\frac{27}8\,a_{\nu_0}a_{\nu_1}a_{\nu_2}\bigl(
\tfrac12a_{\nu_0}+3b\bigr)\Bigr)^{1/3},
\]
where $\{\nu_0,\nu_1,\nu_2\}$ are the directions other than $\mu$. Let $E=
E_\mu(f)$. Then $a_{\nu_0}^2a_{\nu_1}a_{\nu_2}\le\frac12a_{\nu_0}^2(a_{\nu_1}^2
+a_{\nu_2}^2)\le\frac18E^2$ and $a_{\nu_0}a_{\nu_1}a_{\nu_2}b\le(E/4)^2$, so
$\Phi^2\le\frac{27}8(\frac1{16}+\frac3{16})E^2=\frac{27}{32}E^2$.
\end{proof}

For $v\in\g^K$ and $x$ with $(x,\mu)\in K$, let
\[
(D_\nu v_\mu)(x)=v_{x+e_\nu,\mu}-\operatorname{Ad}\bigl(V_{0,x+e_\mu,\nu}^{
-1}\bigr)v_{x,\mu},
\]
with $v$ extended by zero off $K$. The term $v_{x,\mu}$ is the coordinate
of $V_{0,x,\mu}e^{v_{x,\mu}}$ and transforms at $x+e_\mu$, so $D_\nu v_\mu$
compares two values at $x+e_\mu+e_\nu$; it is the covariant difference of
$v_\mu$ in the direction $\nu$. Since $\operatorname{Ad}$ is isometric,
\begin{equation}\label{eq:kato}
\bigl\lvert\lVert v_{x+e_\nu,\mu}\rVert-\lVert v_{x,\mu}\rVert\bigr\rvert
\le\lVert(D_\nu v_\mu)(x)\rVert .
\end{equation}

\begin{lemma}[the covariant Gaffney inequality]\label{lem:covgaffney}
Let $n\ge2$ and let $v\in\g^K$ vanish on the face links. Let $E_\mu$ be as
in Lemma~\ref{lem:windowsobolev}, $f_\mu(y)=\lVert v_{y,\mu}\rVert$, and for
$k=(y,\mu)$ let $c_k=\sum_{\nu\ne\mu}\kappa_{p(y;\mu,\nu)}$ if $y\in
W^\circ$ and $c_k=0$ otherwise, where $p(y;\mu,\nu)$ is the plaquette at
$y$ in the plane $\{\mu,\nu\}$. Then
\[
\sum_\mu E_\mu(f_\mu)\le\sum_{P\text{ inner}}\lVert Z_P(v)\rVert^2+\lvert
d_{V_0}^*v\rvert^2+2\sum_kc_k\lVert v_k\rVert^2,
\]
and $\sum_kc_k^2\le6\lVert\kappa\rVert_2^2$.
\end{lemma}

\begin{proof}
The support of $v$ is $\bigcup_\mu B_\mu\times\{\mu\}$. For $\nu\ne\mu$ the
pairs $(x,x+e_\nu)$ of $E_\mu$ are those with $x$ the base of an inner
plaquette in the plane $\{\mu,\nu\}$, and the pairs $(y-e_\mu,y)$ of
$E_\mu$ in the direction $\mu$ are those with $y\in W^\circ$. By
\eqref{eq:kato}, $\sum_\mu E_\mu(f_\mu)$ is at most the covariant energy
$\mathcal E(v)$, the sum of $\lVert(D_\nu v_\mu)(x)\rVert^2$ over the same
pairs.

Let $P$ be the plaquette at $x$ in the plane $\{\mu,\nu\}$, $\mu<\nu$, with
links $k_1=(x,\mu)$, $k_2=(x+e_\mu,\nu)$, $k_3=(x+e_\nu,\mu)$, $k_4=(x,
\nu)$, and write $V_i=V_{0,k_i}$. By~\eqref{eq:pathexp},
\[
Z_P(v)=\operatorname{Ad}(V_4V_3)\bigl(\operatorname{Ad}(V_2^{-1})v_{k_1}+
v_{k_2}-v_{k_3}-\operatorname{Ad}(V_3^{-1})v_{k_4}\bigr),
\]
so $\lVert Z_P(v)\rVert=\lVert(D_\nu v_\mu)(x)-(D_\mu v_\nu)(x)\rVert$.
Also $(d_{V_0}^*v)_y=\sum_\mu\operatorname{Ad}(V_{0,y,\mu})(D_\mu v_\mu)(y-
e_\mu)$ for $y\in W^\circ$. Expanding the squares,
\[
\sum_{P\text{ inner}}\lVert Z_P(v)\rVert^2+\lvert d_{V_0}^*v\rvert^2=
\mathcal E(v)+2\sum_{\mu<\nu}(\Sigma_{\mu\nu}-\Sigma'_{\mu\nu}),
\]
where, with $a(x)=v_{x,\mu}$, $b(x)=v_{x,\nu}$, $\alpha_y=\operatorname
{Ad}(V_{0,y,\mu})$ and $\beta_y=\operatorname{Ad}(V_{0,y,\nu})$,
\[
\begin{split}
\Sigma_{\mu\nu}&=\sum_{y\in W^\circ}\bigl\langle\alpha_ya(y)-a(y-e_\mu),
\beta_yb(y)-b(y-e_\nu)\bigr\rangle,\\
\Sigma'_{\mu\nu}&=\sum_{P\text{ inner}}\bigl\langle(D_\nu v_\mu)(x),(D_\mu
v_\nu)(x)\bigr\rangle .
\end{split}
\]
Each sum has four terms per index. Since $\alpha_{x+e_\nu}=\operatorname
{Ad}(V_3)$ and $\beta_{x+e_\mu}=\operatorname{Ad}(V_2)$, three terms of
$\Sigma$ equal three terms of $\Sigma'$, with the same signs:
\[
\begin{aligned}
\ip{\alpha_ya(y)}{b(y-e_\nu)}&=\ip{a(x+e_\nu)}{\alpha_y^{-1}b(x)},\\
\ip{a(y-e_\mu)}{\beta_yb(y)}&=\ip{\beta_y^{-1}a(x)}{b(x+e_\mu)},\\
\ip{a(y-e_\mu)}{b(y-e_\nu)}&=\ip{a(x+e_\nu)}{b(x+e_\mu)},
\end{aligned}
\]
at $y=x+e_\nu$, $y=x+e_\mu$ and $y=x+e_\mu+e_\nu$ respectively. Each of these terms vanishes unless both
its links are inner,
and two inner links in these positions force $y\in W^\circ$ and $P$
inner. For instance $(y,\mu)$ and $(y-e_\nu,\nu)$ inner give $a_\rho<
y_\rho<a_\rho+n$ for $\rho\notin\{\mu,\nu\}$ from either link, $y_\nu\ge
a_\nu+1$ and $y_\nu\le a_\nu+n-1$ from the first, and $a_\mu<y_\mu<a_\mu+
n$ from the second. So these three kinds of terms cancel, and what remains
is
\[
\Sigma_{\mu\nu}-\Sigma'_{\mu\nu}=\sum_{x\in W^\circ}\bigl\langle\bigl(
\operatorname{Ad}(V_4^{-1}V_1)-\operatorname{Ad}(V_3V_2^{-1})\bigr)a(x),
b(x)\bigr\rangle .
\]
Here $(V_3V_2^{-1})^{-1}V_4^{-1}V_1=V_1^{-1}V_{0,P}V_1$, so the operator
has norm $\lVert\operatorname{Ad}(V_1^{-1}V_{0,P}V_1)-1\rVert\le2\kappa_P$,
and $2\lvert\Sigma_{\mu\nu}-\Sigma'_{\mu\nu}\rvert\le2\sum_{x\in W^\circ}
\kappa_P(\lVert a(x)\rVert^2+\lVert b(x)\rVert^2)$. Summed over $\mu<\nu$
this is $2\sum_kc_k\lVert v_k\rVert^2$. Finally $c_k^2\le3\sum_{\nu\ne\mu}
\kappa_{p(y;\mu,\nu)}^2$, and the plaquette $p(y;\mu,\nu)$ enters $c_k$ for
the two links $(y,\mu)$, $(y,\nu)$, so $\sum_kc_k^2\le6\lVert\kappa
\rVert_2^2$.
\end{proof}

\begin{lemma}[the window in $\ell^4$]\label{lem:windowlfour}
Let $n\ge1$, $\theta=\frac92\lVert\kappa\rVert_2<1$ and $u\in\mathcal
O_{V_0}^\perp$. Then
\[
\lvert u\rvert_4^2\le\Bigl(1+\frac{3c_S}{1-\theta}\Bigr)Q^{V_0}(u).
\]
In particular $\lvert u\rvert_4^2\le c_4Q^{V_0}(u)$ with $c_4=1+\frac94
\sqrt6<6.512$ if $\lVert\kappa\rVert_2\le\frac19$.
\end{lemma}

\begin{proof}
Write $u=v+f$ with $v$ on the inner links and $f$ on the face links. If
$n=1$ there are no inner links, and $\lvert u\rvert_4^2\le|u|^2=|f|^2\le
Q^{V_0}(u)$ by the face-link plaquettes below. Let $n\ge2$. A link $(y,\mu)$
on which some $d_{V_0}\eta$ is nonzero has $y\in W^\circ$ or $y+e_\mu\in
W^\circ$, and is inner, so $\mathcal O_{V_0}$ lies on the inner links,
$v\perp\mathcal O_{V_0}$ and $d_{V_0}^*v=0$.

As in the proof of Lemma~\ref{lem:windowgap}(ii), each face link $k$ is the
only link in $K$ of a plaquette that is not inner, distinct for distinct
$k$, and for it $\lVert Z_p(u)\rVert=\lVert f_k\rVert$ by~\eqref{eq:pathexp}.
An inner plaquette $P$ contains at most two face links, and a face link
lies in at most one inner plaquette, so $\lVert Z_P(v)\rVert^2\le3(\lVert
Z_P(u)\rVert^2+\sum_{k\in P}\lVert f_k\rVert^2)$, the sum over the face
links of $P$. With $A=\sum_{P\text{ inner}}\lVert Z_P(u)\rVert^2$ and $B=
|f|^2$, this gives $\sum_{P\text{ inner}}\lVert Z_P(v)\rVert^2\le3(A+B)$ and
$A+B\le Q^{V_0}(u)$.

Let $\Phi_\mu=(\sum_y\lVert v_{y,\mu}\rVert^4)^{1/2}$. Then $\lvert v\rvert_
4^2=(\sum_\mu\Phi_\mu^2)^{1/2}\le\sum_\mu\Phi_\mu$, and
Lemmas~\ref{lem:windowsobolev} and~\ref{lem:covgaffney}, with Cauchy--Schwarz
in $\sum_kc_k\lVert v_k\rVert^2$, give
\[
\lvert v\rvert_4^2\le c_S\bigl(3(A+B)+2\sqrt6\,\lVert\kappa\rVert_2\lvert
v\rvert_4^2\bigr).
\]
Since $2\sqrt6\,c_S=\frac92$, $(1-\theta)\lvert v\rvert_4^2\le3c_S(A+B)$.
The supports of $v$ and $f$ are disjoint, so $\lvert u\rvert_4^2\le\lvert v
\rvert_4^2+\lvert f\rvert_4^2$, and $\lvert f\rvert_4^2\le|f|^2=B$. Hence
$\lvert u\rvert_4^2\le\frac{3c_S}{1-\theta}(A+B)+B$. For $\theta\le\frac12$,
$6c_S=\frac94\sqrt6<5.512$.
\end{proof}

For a closed path $C$ with a filling in normal form, as in
Lemma~\ref{lem:curvedloop}, let $\kappa_C=\sum_pm_{Cp}\kappa_p$ and $a_C=
(1+\kappa_C)^2$, let $\ell(h_j)$ be the length of the path $h_j$ and
$t_{jk}$ the number of its steps along $k$. For a loop sum $R=\sum_Cr_C\,
s(V_C)$ put
\[
\begin{split}
\mathcal L^\sharp&=\sup_p\sum_C\lvert r_C\rvert a_CA_Cm_{Cp},\\
\mathcal K(k,p)&=\sum_C\lvert r_C\rvert\Bigl(m_{Cp}\ell_Cn_{Ck}+4a_C\sum_{j
:p_j=p}\ell(h_j)t_{jk}\Bigr),\\
\mathcal N&=\Bigl(\sup_k\sum_p\mathcal K(k,p)\Bigr)^{1/2}\Bigl(\sup_p\sum
_k\mathcal K(k,p)\Bigr)^{1/2}.
\end{split}
\]

\begin{proposition}[loop remainders in the action]\label{prop:actionloops}
Let $R(V)=\sum_Cr_C\,s(V_C)$, with paths and fillings in normal form in
$\Lambda'$, converge with its first two derivatives near $V_0$, with
$\mathcal L^\sharp,\mathcal N<\infty$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $w\in\g^K$,
\[
\bigl\lvert\Hess R(0)[w,w]\bigr\rvert\le\frac{\mathcal L^\sharp}NQ^{V_0}
(w)+\frac{\mathcal N\lVert\kappa\rVert_2}N\lvert w\rvert_4^2 .
\]
\item If $\lVert\kappa\rVert_2\le\frac19$, then for every $w\in\g^K$
\[
\lvert\mathcal HR(w,w)\rvert\le\frac{\mathcal L^\sharp+c_4\mathcal N
\lVert\kappa\rVert_2}N\,Q^{V_0}(\Pi_{V_0}w).
\]
\item For the plaquette sum $R=r\sum_ps(V_p)$ over the plaquettes with
their corners in $\Lambda'$, $\mathcal L^\sharp\le\lvert r\rvert(1+\kappa_\infty)
^2$ with $\kappa_\infty=\max_p\kappa_p$, and $\mathcal N=8\sqrt6\lvert r
\rvert$. If $\lVert\kappa\rVert_2\le\frac19$, the factor in \textup{(ii)}
is at most $(1+130\lVert\kappa\rVert_2)\lvert r\rvert/N$, for every $n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $C$ be one of the paths and $G_j=h_jV_{p_j}^{\epsilon_j}h_j^{-1}$
the factors of its filling at $V_0$, with $\lVert I-G_j\rVert=
\kappa_{p_j}$. The telescoping sum in the proof of
Lemma~\ref{lem:loopfill}(i) gives $\lVert I-V_C(V_0)\rVert\le\kappa_C$, and
the proof of Lemma~\ref{lem:curvedloop}(iii) with this bound gives
\[
\begin{split}
\Bigl\lvert\Hess s(V_C)(0)[w,w]&-\frac1N\lVert Z_C\rVert^2\Bigr\rvert\\
&\le\frac{\kappa_C}N\Bigl(\lVert Z_C\rVert^2+\ell_C\sum_kn_{Ck}\lVert w_k
\rVert^2\Bigr).
\end{split}
\]
The proof of Lemma~\ref{lem:curvedloop}(ii) gives
\[
\lVert Z_C\rVert\le\sum_j\lVert Z_{p_j}\rVert+2\sum_j\kappa_{p_j}\lVert
Z_{h_j}\rVert .
\]
By Cauchy--Schwarz, $\bigl(\sum_j\lVert Z_{p_j}\rVert\bigr)^2\le A_C
\sum_pm_{Cp}\lVert Z_p\rVert^2$. The norm $\lVert Z_{h_j}\rVert$ is at
most the sum of $\lVert w_k\rVert$ over the steps of $h_j$,
by~\eqref{eq:pathexp}, so
\[
\begin{split}
\Bigl(\sum_j\kappa_{p_j}\lVert Z_{h_j}\rVert\Bigr)^2&\le\kappa_C\sum_j
\kappa_{p_j}\lVert Z_{h_j}\rVert^2\\
&\le\kappa_C\sum_j\kappa_{p_j}\ell(h_j)\sum_kt_{jk}\lVert w_k\rVert^2 .
\end{split}
\]
With $(s+t)^2\le(1+\kappa_C)s^2+(1+\kappa_C^{-1})t^2$, and directly if
$\kappa_C=0$,
\[
\begin{split}
\lVert Z_C\rVert^2&\le(1+\kappa_C)A_C\sum_pm_{Cp}\lVert Z_p\rVert^2\\
&\quad+4(1+\kappa_C)\sum_j\kappa_{p_j}\ell(h_j)\sum_kt_{jk}\lVert w_k
\rVert^2 .
\end{split}
\]
Hence
\[
N\bigl\lvert\Hess s(V_C)(0)[w,w]\bigr\rvert\le a_CA_C\sum_pm_{Cp}\lVert
Z_p\rVert^2+\sum_k\beta^C_k\lVert w_k\rVert^2,
\]
where
\[
\beta^C_k=\sum_p\kappa_p\Bigl(m_{Cp}\ell_Cn_{Ck}+4a_C\sum_{j:p_j=p}\ell
(h_j)t_{jk}\Bigr).
\]
Summing with the weights $\lvert r_C\rvert$,
\[
N\bigl\lvert\Hess R(0)[w,w]\bigr\rvert\le\mathcal L^\sharp Q^{V_0}(w)+
\sum_k\beta_k\lVert w_k\rVert^2,
\]
with $\beta_k=\sum_p\mathcal K(k,p)\kappa_p$. By Cauchy--Schwarz,
\[
\beta_k^2\le\sum_p\mathcal K(k,p)\sum_p\mathcal K(k,p)\kappa_p^2,
\]
so $\sum_k\beta_k^2\le\mathcal N^2\lVert\kappa\rVert_2^2$, and the last
sum is at most $\mathcal N\lVert\kappa\rVert_2\lvert w\rvert_4^2$.

(ii) As in Proposition~\ref{prop:curvedloops}(ii), $\mathcal HR(w,w)$ is
the Hessian of $R$ at $0$ in the direction $\Pi_{V_0}w$. This field lies in
$\mathcal O_{V_0}^\perp$, and Lemma~\ref{lem:windowlfour} applies to it.

(iii) Here every path is a plaquette $p$ read from its base point, with
$A_C=1$, $m_{Cp}=1$, $\ell_C=4$, $n_{Ck}=1$ for the four links $k$ of $p$
and no paths $h_j$. So $\mathcal K(k,p)=4\lvert r\rvert$ if $k\in p$ and
$0$ otherwise. A link lies in six plaquettes and a plaquette has four
links, so $\mathcal N=(24\cdot16)^{1/2}\lvert r\rvert=8\sqrt6\lvert r\rvert$.
Since $\kappa_\infty\le\lVert\kappa\rVert_2\le\frac19$, $(1+\kappa_\infty)
^2\le1+\frac{19}9\lVert\kappa\rVert_2$, and $8\sqrt6\,c_4=8\sqrt6+108<
127.6$.
\end{proof}

Since $\lVert\kappa\rVert_2^2\le6(n+1)^2(n+2)^2\kappa_\infty^2$, the
hypothesis of Lemma~\ref{lem:smallcurv} with $\kappa_\infty(n+2)^2\le
10^{-2}$ gives $\lVert\kappa\rVert_2\le0.025$, and part (iii) then gives a
factor $1+O(\kappa_\infty n^2)$, the order of
Proposition~\ref{prop:curvedloops}(iii) with a larger constant. When the
curvature is concentrated the factor does not grow with $n$. If $V_0=I$
except on one link $k_0\in K$, where $V_{0,k_0}=g$, then the six plaquettes
of $k_0$ have $\kappa_p=\lVert I-g\rVert$ and the others are flat, so
$\lVert\kappa\rVert_2=\sqrt6\lVert I-g\rVert$. Part (iii) gives the factor
$1+319\lVert I-g\rVert$ on every window that contains $k_0$, against
$(1+\kappa)^2+14\kappa(n+2)^2$ in Proposition~\ref{prop:curvedloops}(iii).
The order of the loss in the action cannot be improved, and the
hypothesis that the action of the background on the window is small cannot
be dropped.

\begin{corollary}[the loss is attained in the action]\label{cor:actionsharp}
Let $G=\SU(2)$, and let $V_0$, $u$ and $P$ be as in
Proposition~\ref{prop:curvedsharp}. Then $\lVert\kappa\rVert_2=\kappa(n+1)
(n+2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $n\ge9$, $\varsigma=1$ and $\lVert\kappa\rVert_2\le2$, then
$\mathcal HP(u,u)\ge(1+0.0336\lVert\kappa\rVert_2)\frac12Q^{V_0}(u)$.
\item For every $n\ge39$ there is a background with $\lVert\kappa
\rVert_2\le31.8$ at which $\mathcal HP$ is negative at $u\in\mathcal
O_{V_0}^\perp$.
\end{enumerate}
\end{corollary}

\begin{proof}
The plaquettes with their corners in $\Lambda'=[0,n+1]^4$ in the plane
$\{0,1\}$ have bases with $x_0,x_1\in[0,n]$ and $x_2,x_3\in[0,n+1]$, so
there are $(n+1)^2(n+2)^2$ of them, each with $\kappa_p=\kappa$, and the
others are flat. (i) Here $\kappa\le2/110$, so $\sin^2\alpha=\kappa/2\le
10^{-2}$, and $\kappa(n+1)^2=\lVert\kappa\rVert_2(n+1)/(n+2)\le2$.
Proposition~\ref{prop:curvedsharp}(i) gives the factor $1+0.037\,\kappa(n+
1)^2\ge1+0.037\cdot\frac{10}{11}\lVert\kappa\rVert_2$. (ii) Take $\varsigma=
-1$ and $\sin^2\alpha=15.5/(n+1)^2\le15.5/1600<10^{-2}$, so that $\kappa(n+
1)^2=31$; Proposition~\ref{prop:curvedsharp}(ii) applies, and $\lVert\kappa
\rVert_2=31(n+2)/(n+1)\le31\cdot\frac{41}{40}<31.8$.
\end{proof}

So the threshold of the unstable mode is a bound on the action of the
background on the window, independent of $n$, and the condition
$\lVert\kappa\rVert_2\le\frac19$ of Proposition~\ref{prop:actionloops} is
necessary up to the constant. The calm windows of
Corollary~\ref{cor:calmexterior} satisfy both forms of the condition,
because their curvature is scaled with the size of the window.

\begin{corollary}[calm windows]\label{cor:actioncalm}
Let $G=\SU(2)$, $0<K\le10^{-8}$, let $W$ be a box of $n^4$ blocks, $n_P$ as
in Proposition~\ref{prop:calmfibre} and $\kappa_f=K/(4\sqrt{n_P})$. Let $U$
be a fine field with $\delta(U_p,I)\le\kappa_f$ for every fine plaquette
$p$ with a vertex in a block at $\ell^\infty$ distance at most two from
$W$, and let $V_0$ be its cut-off averages on the links of $\Lambda'$. Then
$\kappa_p\le2.683K/n^2$ for every coarse plaquette with its corners in
$\Lambda'$, so that
\[
\kappa_\infty(n+2)^2\le24.2\,K,\qquad\lVert\kappa\rVert_2\le39.5\,K.
\]
In particular Proposition~\ref{prop:curvedloops}\textup{(iii)} and
Proposition~\ref{prop:actionloops}\textup{(ii)} hold on $W$ with a factor
$\mathcal L_\kappa+14.1K\mathcal M_\kappa$, respectively $\mathcal L^\sharp
+257.3K\mathcal N$, for every $n$.
\end{corollary}

\begin{proof}
A coarse plaquette $P$ with its corners in $\Lambda'$ has its four blocks
at $\ell^\infty$ distance at most one from $W$, and the blocks at distance
at most one from these are at distance at most two from $W$. So
Lemma~\ref{lem:coarsewitness} applies with $\kappa_f\le10^{-8}$ and gives
$\kappa_P\le\delta(V_{0,P},I)\le92\kappa_f=23K/\sqrt{n_P}$. As in the proof
of Proposition~\ref{prop:calmrare}, $n_P\ge73.5\lvert W\rvert=73.5\,n^4$,
and $\sqrt{73.5}>8.573$, $23/8.573<2.683$. Then $(n+2)^2/n^2\le9$ gives
$24.15K$, and $\lVert\kappa\rVert_2\le\sqrt6(n+1)(n+2)\kappa_\infty$ with
$(n+1)(n+2)/n^2\le6$ gives $\sqrt6\cdot6\cdot2.683K<39.44K$. Both bounds are
far below the hypotheses $\kappa_\infty(n+2)^2\le10^{-2}$ and $\lVert
\kappa\rVert_2\le\frac19$. The factors follow from
Proposition~\ref{prop:curvedloops}(iii), $0.58\cdot24.2<14.1$, and from
$c_4\cdot39.5<257.3$.
\end{proof}

On calm windows the loss $\kappa n^2$ is therefore already of order $K$,
uniformly in $n$, and the bound in the action adds no strength there. Its
use lies in the hypothesis and in the count of windows. The action is
additive over windows, and the sup norm scaled by $n^2$ is not.

\begin{corollary}[windows that fail]\label{cor:actioncount}
Let the coarse torus have side $L=mn$ with $m,n\ge2$, tiled by the boxes
$W_i=a_i+[0,n-1]^4$, $a_i\in n\Z^4$, with the boxes $\Lambda'_i$, and let
$\lVert\kappa\rVert_{2,i}$ be $\lVert\kappa\rVert_2$ on $\Lambda'_i$. For
every coarse field $V_0$ and $\eta>0$,
\[
\#\{i:\lVert\kappa\rVert_{2,i}>\eta\}\le\frac{32N}{\eta^2}\sum_Ps(V_{0,P}),
\]
the sum over all coarse plaquettes.
\end{corollary}

\begin{proof}
In each coordinate a plaquette occupies one value $x$ or two values $x,x+1$,
and lies in $[a-1,a+n]$ only if $a$ is among $n+2$ consecutive integers.
For $n\ge2$ these contain at most two multiples of $n$, and $L\ge2n\ge n+2$
keeps them distinct modulo $L$. So a plaquette has its corners in at most
$2^4$ of the boxes $\Lambda'_i$, and $\sum_i\lVert\kappa\rVert_{2,i}^2\le
16\sum_P\kappa_P^2\le32N\sum_Ps(V_{0,P})$.
\end{proof}

With $\eta=\frac19$, all but $2592N\sum_Ps(V_{0,P})$ windows of the tiling
satisfy Proposition~\ref{prop:actionloops}(ii) with a factor at most
$\mathcal L^\sharp+0.73\mathcal N$, whatever $n$. The supremum condition
counts differently. Let $V_0=I$ except on the link $a_i+(0,e_0)$ of each
$W_i$, where $V_0=g$ with $\lVert I-g\rVert=2\eta'(n+2)^{-2}$. Links of
distinct windows differ by at least $n\ge2$ in a coordinate and share no
plaquette, so every window has $\kappa_\infty(n+2)^2=2\eta'>\eta'$, while
$\sum_P\kappa_P^2=24m^4\eta'^2(n+2)^{-4}$. A curved plaquette with its
corners in $\Lambda'_i$ contains a curved link whose base, a corner, lies in
$\Lambda'_i$; the coordinates of that base minus $a_i$ lie in $\{0,n\}$, so
there are at most $16$ such links and $\lVert\kappa\rVert_{2,i}\le
\sqrt{96}\,\lVert I-g\rVert=8\sqrt6\,\eta'(n+2)^{-2}$. All $m^4$ windows
fail the condition $\kappa_\infty(n+2)^2\le\eta'$, and none fails
$\lVert\kappa\rVert_{2,i}\le\frac19$ once $(n+2)^2\ge72\sqrt6\,\eta'$.

\begin{remark}[what the iteration needs]\label{rem:actioniteration}
The one-step factors $1+130\lVert\kappa^{(j)}\rVert_2$ of
Proposition~\ref{prop:actionloops}(iii) at the backgrounds of the scales
$j=1,2,\dots$ have a bounded product exactly when $\sum_j\lVert\kappa^{(j)}
\rVert_2<\infty$. On calm windows at the levels $K_j$ this holds if $\sum_j
K_j<\infty$, by Corollary~\ref{cor:actioncalm}. Three inputs are not
proved here. First, Corollary~\ref{cor:actioncalm} uses the supremum form of
Lemma~\ref{lem:coarsewitness}; a bound of the coarse action $\sum_P\kappa_P
^2$ by the fine action near the window, with a constant at most one, would
let the action bound $Q_W\le\frac34\kappa^2$ of the calm completions
(Corollary~\ref{cor:calmexterior}) pass from scale to scale, and it is not
proved. Second, the comparison of the Gaussian reference $S^U_W\circ\Pi_{
V_0}$ with $Q^{V_0}\circ\Pi_{V_0}$ of Remark~\ref{rem:relstepinputs}(d)
remains open. Third, the Haar term keeps the factor $C_n$ in every loop
representation (Proposition~\ref{prop:loopsums}(iv)), since it is a
multiple of $|\Pi_{V_0}w|^2$ and not of $\lvert\Pi_{V_0}w\rvert_4^2$;
Lemma~\ref{lem:windowlfour} does not remove it.
\end{remark}

The loop representation itself is the remaining question. For $\SU(2)$ the
class of loop sums is closed under products and dense, while a loop sum
has no a priori bound on its weights.

\begin{proposition}[loop sums for $\SU(2)$]\label{prop:loopsums}
Let $G=\SU(2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $C,C'$ be closed paths based at $x,x'$, $\gamma$ a path from $x$
to $x'$, and $C\vee C'$, $C\vee C'^{-1}$ the closed paths $C\gamma C'
\gamma^{-1}$ and $C\gamma C'^{-1}\gamma^{-1}$. Then
\[
s(V_C)s(V_{C'})=s(V_C)+s(V_{C'})-\tfrac12s(V_{C\vee C'})-\tfrac12s(V_{C
\vee C'^{-1}}),
\]
and ordered fillings of $C$ and $C'$ give ordered fillings of $C\vee C'^{
\pm1}$ with $A_C+A_{C'}$ plaquettes and multiplicities $m_{Cp}+m_{C'p}$.
\item On a box $\Lambda'$ with all its links variable, every continuous
function invariant under the gauge group $G^{\Lambda'}$ is a uniform limit
of functions $c+\sum_Cr_Cs(V_C)$, finite sums over closed paths in
$\Lambda'$.
\item Let $\varphi$ be a class function with $\varphi(\operatorname{diag}
(e^{i\theta},e^{-i\theta}))=\sum_{m\ge0}c_m\cos m\theta$ and $\sum_mm^2
\lvert c_m\rvert<\infty$, and $C$ a closed path with an ordered filling.
Then
\[
\varphi(V_C)=\varphi(I)-\sum_{m\ge1}c_m\,s(V_{C^m}),
\]
where $C^m$ is $C$ traversed $m$ times with $m$ copies of its filling. Its
contribution to $\mathcal L$ is $\sum_mm^2\lvert c_m\rvert\,\sup_pA_Cm_{Cp}$.
The function $R_m$ of Remark~\ref{rem:valueshessians}(b) on one plaquette
has $\mathcal L=(2m^2+1)\epsilon$, although $\lvert R_m\rvert\le\epsilon s$.
\item If $R$ is a loop sum as in Proposition~\ref{prop:flatloops}, with
paths and fillings in $\Lambda$, and $\lvert\mathcal HR(w,w)+\sigma\lvert
\Pi w\rvert^2\rvert\le\tau Q_1(w)$ at $V_0=I$ for every $w$, with $\sigma,
\tau\ge0$, then $\mathcal L\ge N(\sigma C_n^--\tau)$. The Haar term is
$-\frac13\lvert\Pi w\rvert^2$ for $\SU(2)$, so a loop sum that contains it
has $\mathcal L\ge2(\frac{(n+1)^2}{9\pi^2}-\tau)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $g,h\in\SU(2)$, $h+h^{-1}=(\Tr h)I$, so $\Tr g\Tr h=\Tr gh+\Tr
gh^{-1}$. Apply it to $g=V_C$ and $h=V_\gamma V_{C'}V_\gamma^{-1}$, whose
traces are real, and substitute $\Tr=2(1-s)$. The product of the fillings
of $V_C$ and of $V_\gamma V_{C'}^{\pm1}V_\gamma^{-1}$, the latter
conjugated by $V_\gamma$ and for $V_{C'}^{-1}$ inverted and reversed, is a
filling of $C\vee C'^{\pm1}$.

(ii) Each orbit of $G^{\Lambda'}$ meets the fields equal to $I$ on the
spanning tree $\tau$ of the proof of Lemma~\ref{lem:smallcurv}, in an orbit
of the constant gauge transformations. Fix a site $o$. For a link $k\notin
\tau$ let $C_k$ run from $o$ along $\tau$ to the start of $k$, along $k$,
and back along $\tau$; at such fields $V_{C_k}=V_k$. Let $V,V'$ be two such
fields with $s(V_C)=s(V'_C)$ for every closed path $C$. Every word in the
$V_k$ is the holonomy of a closed path based at $o$, and the trace is real
on $\SU(2)$, so the unitary representations $\rho,\rho'$ of the free group
on $\{k\notin\tau\}$ with $\rho(k)=V_k$, $\rho'(k)=V'_k$ have the same
character. They are direct sums of irreducible representations. If $E_1,
\dots,E_r$ are the pairwise inequivalent irreducible summands of $\rho
\oplus\rho'$, the theorems of Burnside and Jacobson give an element of the
group algebra acting as the identity on $E_i$ and as zero on $E_j$, $j\ne
i$; its trace under $\rho$ and under $\rho'$ is $\dim E_i$ times the
multiplicity of $E_i$. So $\rho$ and $\rho'$ are equivalent. The unitary
factor $U$ of the polar decomposition of an intertwiner intertwines, and
$U(\det U)^{-1/2}\in\SU(2)$, as a constant gauge transformation, maps $V$ to
$V'$. Thus the functions $s(V_C)$ separate the orbits. With the constants
they span an algebra by (i), and the Stone--Weierstrass theorem on the
compact space of orbits gives (ii). This is the lattice form of the
reconstruction theorem of Giles~\cite{Gil81}.

(iii) At $g=\operatorname{diag}(e^{i\theta},e^{-i\theta})$, $s(g^m)=1-\cos
m\theta$, so $\varphi(g)=\sum_mc_m-\sum_{m\ge1}c_ms(g^m)$; both sides are
class functions, and $V_{C^m}=V_C^m$. The repeated filling has $mA_C$
factors and multiplicities $m\,m_{Cp}$. The derivatives of $s(g^m)$ of
orders one and two are of order $m$ and $m^2$, so the series converges with
two derivatives. For $R_m$, $(1-\cos\theta)\cos m\theta=\cos m\theta-\frac
12\cos(m+1)\theta-\frac12\cos(m-1)\theta$, so $R_m(V_p)=-\epsilon s(V_p^m)+
\frac\epsilon2s(V_p^{m+1})+\frac\epsilon2s(V_p^{m-1})$, and $\mathcal L=
\epsilon(m^2+\frac12(m+1)^2+\frac12(m-1)^2)$.

(iv) Lemma~\ref{lem:invariantslice}(ii) and part~(ii) of
Proposition~\ref{prop:flatloops} give $\lvert\mathcal HR(w,w)\rvert\le
\frac{\mathcal L}NQ_1(\Pi w)=\frac{\mathcal L}NQ_1(w)$. At the field $w$ of
Lemma~\ref{lem:windowgap}(iv), $\Pi w=w$ and $|w|^2=C_n^-Q_1(w)$, so $\sigma
C_n^-Q_1(w)\le(\frac{\mathcal L}N+\tau)Q_1(w)$. For $\SU(2)$, $\frac1{12}\Tr
(\operatorname{ad}_x^2)=-\frac13\lVert x\rVert^2$, and $C_n^-\ge(n+1)^2/(3
\pi^2)$.
\end{proof}

\begin{remark}[what the representation leaves open]\label{rem:loopsopen}
Proposition~\ref{prop:loopsums}(ii) represents every invariant function by
loop sums in the sense of uniform approximation only. That controls
neither the values relative to $\sum_ps(V_p)$ nor the Hessians, and the
weights $\mathcal L_\kappa$, $\mathcal M_\kappa$ of the approximants may
diverge. They belong to a representation and not to the function: by
conjugation invariance $s(V_{\gamma C\gamma^{-1}})=s(V_C)$ while $T$ and
$t$ grow with $\gamma$, and $\mathcal M_\kappa$ can be taken as an infimum
over representations. That the exact induced action of one step, at strong
or at weak coupling, is a loop sum with finite $\mathcal L_\kappa$ and
$\mathcal M_\kappa$ is not proved. It would follow from a convergent
expansion of the induced action in polynomials in Wilson loops whose
weights beat the growth in part (i), where a product of $k$ loop functions
becomes $2^{k-1}$ loop functions whose fillings have the sum of the
areas. The character expansion at strong coupling and the expansion of
Ba{\l}aban~\cite{Bal89b} at weak coupling are of this kind, and neither
is carried out here for the cut-off averages. For $\SU(N)$, $N\ge3$, the
identity in (i) has no analogue linear in traces, and products of traces
would have to be admitted. Part (iv) shows that $C_n$ stays on the Haar
term in any loop representation, as in Corollary~\ref{cor:loopstep}.
\end{remark}

\emph{The induced action.} Let $e^{-A(\omega)}$ be the density in $\omega$
of the cut-off averages of a window under the Wilson measure restricted by a
cut-off. The small-field restriction is an example: it is a soft box in the
coordinates of the chart of Theorem~\ref{thm:chartdecay}, which is not
$\Gamma_W$-invariant. Then $e^{-A^{\rm gi}}$ is the density with respect to
Haar measure on $G^K$ of the averages under the measure whose cut-off on
the fibre over $\Upsilon(s,\eta)$ is the transport by the block-constant
gauge transformation $e^\eta$ of the cut-off on the fibre over $e^s$. The
transport maps fibre to fibre (Theorem~\ref{thm:cutoff}) and preserves the
Wilson weight and Haar measure, so the fibre integrals agree. On the slice
$\mathcal O^\perp$ the two cut-offs coincide. A cut-off defined through
gauge-invariant quantities gives $A^{\rm gi}=A+\sum_k\log j$ everywhere.

\begin{remark}[inputs and what is missing]\label{rem:relstepinputs}
Proposition~\ref{prop:relstep} rests on one input and leaves the following
open.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Input.} The bound (H) on the Hessian of the induced action at
one point is an absolute bound, of the kind by which
Theorems~\ref{thm:smallfibre} and~\ref{thm:fibrechart} control the
non-Gaussian terms, and only its restriction to $\mathcal O^\perp$ is used.
It is not proved in this paper. Corollary~\ref{cor:loopstep} replaces it
by a loop representation of the remainder, under which $C_n$ falls on the
Haar term alone. As an illustration that no result uses, for $\SU(2)$,
$\lambda=10^{100}$ and $\varepsilon=1.63\cdot10^{-9}$, interval arithmetic
gives $\varepsilon'\le8.40\cdot10^{-9}$ at $n=2$, $1.52\cdot10^{-8}$ at
$n=4$, $1.52\cdot10^{-7}$ at $n=16$ and $5.95\cdot10^{-4}$ at $n=1024$, and
$\varepsilon'\le0.1$ for every $n\le8455$.
\item \emph{The cut-off.} The construction replaces a non-invariant cut-off
off the slice by its gauge transport. Ba{\l}aban defines the small-field
regions by gauge-invariant conditions on
plaquettes~\cite{Bal85a,Bal89b,Dim13}. For such a cut-off the transport is
not needed.
\item \emph{Points that are not critical.} $\mathcal H$ is taken at one
point. An iteration needs the bound as a function on a neighbourhood. There
the gradient terms of Lemma~\ref{lem:invariantslice}(i) and the third
derivatives enter, and Proposition~\ref{prop:relstep} says nothing about
them. Ba{\l}aban expands around the minimiser of the action with given
averages, the background field, at which the first-order terms
vanish~\cite{Bal84a,Dim13}.
\item \emph{Curved backgrounds.} Lemma~\ref{lem:invariantslice} holds at
every $V_0$. The Gaussian reference $S^U_W(w)=\inf\{Q_U(X):BX=w\}$ need not
vanish on $\mathcal O_{V_0}$, where $B$ is the derivative of the cut-off
averages at $U$. The fine gauge variation $X_\eta$ of $e^\eta$ has $BX_\eta=
d_{V_0}\eta$ and $D_p(X_\eta)=(1-\operatorname{Ad}U_p)\eta_{y(p)}$, with
$y(p)$ the block of the base of $p$. Hence $S^U_W(d_{V_0}\eta)\le384
\kappa^2|\eta|^2$ when $\delta(U_p,I)\le\kappa$, where $96$ plaquettes have
their base in a block. The reference for an invariant action is $S^U_W\circ
\Pi_{V_0}$. By Lemma~\ref{lem:curvedwindow} its gap on $\mathcal
O_{V_0}^\perp$ follows from a comparison $S^U_W\ge c_1Q_1-c_2\kappa|\cdot|^2$
there, with the gap $c_1(1-\theta/s_n)^2C_n^{-1}-c_2\kappa$; that comparison
is not proved here.
\item \emph{The action.} The induced action is not a plaquette action. Its
Hessian is compared with $2\lambda S_W$, not with $2\lambda Q_1$, and
Theorem~\ref{thm:chartdecay} does not apply to it as it stands at the next
scale. The large fields, which Ba{\l}aban treats separately~\cite{Bal89b},
are removed by the cut-off and not estimated.
\end{enumerate}
\end{remark}

\begin{remark}[relative errors over scales]\label{rem:relscales}
The proof of Proposition~\ref{prop:formstability} uses only the order of
forms, so it holds for positive semidefinite forms. A bound $(1\pm
\varepsilon')\,2\lambda S_W$ on the covariant Hessian therefore passes to
the block infimum of the next step with factor one.
Proposition~\ref{prop:massgrowth} does not apply to it. That proposition
concerns an error bounded by the Euclidean form, which does not vanish on
$\mathcal O$. The block infimum turns that error into a term at least
$4\lambda\varepsilon(1+2724\kappa)^{-1}|w|^2$, also where $S_W$ vanishes.

The two statements agree. A window of side $n$ in blocks of one scale has
side $n/2$ in the blocks of the next, and $C_n/C_{n/2}\to4$. Converting an
absolute error at one scale costs the factor $C_n$. Carrying it one step as
an absolute error multiplies it by at least four, after which converting
costs $C_{n/2}$. Both routes have the same order, and the factor four of
Proposition~\ref{prop:massgrowth} is the loss of the gap of the window.

With windows of side $n_k=n_12^{1-k}$ at the scales $k=1,\dots,K$,
$\sum_kC_{n_k}\le K+n_1^2/3$, so
\[
\sum_k\varepsilon'_k\le\sup_k\Bigl(\varepsilon_k+\frac{\delta_G}{\lambda_k}
\Bigr)\frac{K+n_1^2/3}{2c_*}.
\]
The part $n_1^2/3$ is the conversion cost. It is the absolute error carried
to the last scale, $4^{K-1}\approx n_1^2$, so it is finite for a fixed
window but not uniform in the volume. Removing it needs a gauge-invariant
localisation of the one-step bound, which is part of
Ba{\l}aban's analysis~\cite{Bal89b}. For a remainder that is a sum of
gauge-invariant terms on boxes, Theorem~\ref{thm:localflat} gives that
localisation, with the gap of each box in place of $C_n$, and by
Proposition~\ref{prop:chartlocal} the factor $C_n$ of the Haar term comes
from stating the hypothesis on the chart density. For a remainder that is a series of filled
Wilson loops, Corollary~\ref{cor:loopstep} removes it from $\varepsilon_k$
and leaves it on the Haar term $\delta_G/\lambda_k$. The part $K$ is marginal. The Haar term $\delta_G/\lambda_k$ is of order
$g_k^2$, and $\sum_kg_k^2$ diverges logarithmically along the one-loop
coupling by Remark~\ref{rem:constrainedopen}(c). The order $g^2$ of the
one-step error must therefore be absorbed into the running coupling and the
normalisation of the field. Only a remainder of order $g^4$ can be carried
as $\varepsilon'_k$. For $n_1=2^{12}$, $K=13$, $\varepsilon_k=1.63\cdot
10^{-9}$ and $\lambda_k=10^{100}$, the values of $C_{n_k}$ give $\sum_k
\varepsilon'_k\le0.0127$, against $4^{12}\varepsilon_1\le0.028$ for the absolute
error of the first scale carried to the last. No effective action is constructed here beyond the first
scale, and item~(iv) of Sec.~\ref{ssec:remains} remains open.
\end{remark}

\subsection{Every compact simple group}\label{ssec:groups13}

The constructions of this section were written for $\SU(2)$. This
subsection records which of them hold for a general group, and with which
constants. Let $G$ be a compact connected group whose Lie algebra $\g$ is
simple, with a faithful unitary representation in which $G\subset\U(N)$,
the metric $\ip XY=-\Tr(XY)$ on $\g$, the least Ricci curvature $\kappa_G$
of Theorem~\ref{thm:groups}, $d=\dim G$ and $K=\kappa_G/(d-1)$. The
distance $\delta(g,h)=\lVert g-h\rVert$ is the Hilbert--Schmidt distance,
$d(g,h)$ the geodesic distance of $G$, the Wilson weight is
$\exp(-\beta_W\sum_ps_p)$ with
\[
s_p=1-\tfrac1N\ReTr U_p=\frac{\delta(U_p,I)^2}{2N},\qquad\beta_W=N^2\beta,
\]
which is the normalisation of this section for $N=2$, and $\rho_G$ is the
radius of Sec.~\ref{sec:blocks}. Put $I_d(x)=\int_0^x\sin^{d-1}u\,du$.

\begin{lemma}[spectral constants]\label{lem:adspread}
Let $X,Y\in\g$ and $U\in G$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The operator $\operatorname{ad}X$ on $\g$ is skew, with spectrum
in $i[-\sqrt2\lVert X\rVert,\sqrt2\lVert X\rVert]$.
\item $-\Tr\bigl((\operatorname{ad}X)^2\bigr)=4\kappa_G\lVert X\rVert^2$;
in particular $\delta_G=\kappa_G/3$ in Proposition~\ref{prop:relstep}.
\item With $s(V)=1-\frac1N\ReTr V$, the derivative of $s(Ue^{tX})$ at
$t=0$ has modulus at most $\lVert X\rVert/\sqrt N$; on $\U(N)$,
$\delta(g,h)\le2\sqrt N$.
\item Let $j$ be the density of Haar measure in exponential coordinates,
\[
j(X)=\det\bigl((1-e^{-\operatorname{ad}X})/\operatorname{ad}X\bigr).
\]
If $\lVert X\rVert\le10^{-3}$, then
\[
\lvert\partial_Y\log j(X)\rvert\le\tfrac{\kappa_G}3(1+10^{-6})\lVert X
\rVert\lVert Y\rVert .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Invariance of the trace makes $\operatorname{ad}X$ skew. On $\mathfrak
u(N)$, in a basis in which $X=\operatorname{diag}(i\lambda_1,\dots,
i\lambda_N)$, $\operatorname{ad}X$ has eigenvalues $i(\lambda_j-
\lambda_k)$, and $\g$ is an invariant subspace; $(\lambda_j-\lambda_k)^2\le
2(\lambda_j^2+\lambda_k^2)\le2\lVert X\rVert^2$.
(ii) $\Ric(X,X)=-\frac14\Tr((\operatorname{ad}X)^2)$ is an
$\operatorname{Ad}$-invariant symmetric form. Since $\g\otimes\C$ is
simple, the adjoint representation is irreducible over $\C$ and every
invariant symmetric form is a multiple of $\ip\cdot\cdot$, so $\Ric=
\kappa_G\ip\cdot\cdot$. Then $\delta_G=\frac1{12}\cdot4\kappa_G$.
(iii) The derivative is $-\frac1N\ReTr(UX)$. Since $\overline{\Tr(UX)}=
-\Tr(U^*X)$, $\ReTr(UX)=\frac12\Tr((U-U^*)X)$, and $\lVert U-U^*\rVert^2=
4\sum_j\sin^2\theta_j\le4N$ for the eigenangles $\theta_j$ of $U$. The
diameter bound is $\lVert g-h\rVert^2=2N-2\ReTr(g^*h)\le4N$.
(iv) $\Tr\operatorname{ad}X=0$, so $\log j(X)=\Tr\Phi(\operatorname{ad}
X)$ with $\Phi(z)=\log(\sinh(z/2)/(z/2))$, and $\partial_Y\log j(X)=
\Tr(\Phi'(\operatorname{ad}X)\operatorname{ad}Y)$. For real $y$,
$\Phi'(iy)=i(\frac1y-\frac12\cot\frac y2)$ and $0\le\frac1y-\frac12\cot
\frac y2\le\frac y{12}(1+\frac{y^2}{50})$ for $0\le y\le1$; by (i) the
spectral radius of $\operatorname{ad}X$ is at most $\sqrt2\cdot10^{-3}$,
so $\lVert\Phi'(\operatorname{ad}X)\rVert_{HS}\le\frac1{12}(1+10^{-6})
\lVert\operatorname{ad}X\rVert_{HS}$, and (ii) together with the
Cauchy--Schwarz inequality gives the bound.
\end{proof}

For $\SU(2)$ the spectrum in (i) is $\{0,\pm i\sqrt2\lVert X\rVert\}$, and
the estimates of Lemma~\ref{lem:branchbound}, Proposition~\ref{prop:goodside},
Lemma~\ref{lem:goodsidedensity} and Step~4 of Lemma~\ref{lem:lambdatwo}
that use the spectrum of an operator $\operatorname{ad}W$ use only that it
lies in $i[-\sqrt2\lVert W\rVert,\sqrt2\lVert W\rVert]$: the bounds
$\lVert L_X\rVert\le\theta/\sin\theta$, $\lVert E_Y\rVert\le1$,
$\lVert\varpi(\operatorname{ad}W)^{-1}\rVert\le m(\theta)$, the
divided-difference bounds and $\kappa_0<0.8935$ hold for $G$ unchanged.
The Hilbert--Schmidt norm $\lVert\operatorname{ad}W\rVert_{HS}=2\lVert W
\rVert$ becomes $2\sqrt{\kappa_G}\lVert W\rVert$, a trace over $\g$ is
bounded by $d$ times the operator norm instead of $3$ times it, and the
pair $(\lVert X\rVert/\sqrt2,2\sqrt2)$ of (iii) becomes $(\lVert X\rVert/
\sqrt N,2\sqrt N)$.

\begin{lemma}[the logarithm radius of a stabiliser]\label{lem:tensorlog}
Let $t$ be a tensor in $(\C^N)^{\otimes a}\otimes(\C^{N*})^{\otimes b}$
with $m=a+b\ge1$, and let $G$ be the identity component of the stabiliser
of $t$ in $\U(N)$. If $g\in G$ and $\delta(g,I)<2\sin\frac\pi{2m}$, the
principal logarithm of $g$ lies in $\g$.
\end{lemma}

\begin{proof}
Let $e^{i\theta_j}$, $|\theta_j|\le\pi$, be the eigenvalues of $g$ and
$X=\log g$. Since $4\sin^2(\theta_j/2)\le\delta(g,I)^2<4\sin^2\frac\pi
{2m}$, every $|\theta_j|<\pi/m$. The induced action of $e^{sX}$ on the
tensor space is $e^{sD}$, where the derivation $D$ induced by $X$ is
skew-Hermitian with eigenvalues $i$ times sums of $m$ terms $\pm\theta_j$,
so its spectrum lies in $i(-\pi,\pi)$. Decompose $t=\sum_\mu t_\mu$ over the
eigenspaces of $D$. From $e^Dt=t$, $e^{i\mu}t_\mu=t_\mu$ with $|\mu|<\pi$,
so $t_\mu=0$ for $\mu\ne0$ and $Dt=0$. The one-parameter group $e^{sX}$
then fixes $t$ and lies in its identity component $G$, so $X\in\g$.
\end{proof}

$\SO(N)$ and $\mathrm{Sp}(n)$ are the identity components of the
stabilisers of a symmetric and of a skew form, $m=2$ and $2\sin\frac\pi4
>1$, so $\rho_G=1$. $G_2\subset\U(7)$, $F_4\subset\U(26)$, $E_6\subset
\U(27)$ and $E_8\subset\U(248)$ are the identity components of the
stabilisers of tensors of degree at most three: the three-form of the
octonions, the quadratic and cubic invariants of the traceless exceptional
Jordan algebra, its cubic determinant, and the Lie bracket~\cite{Bae02}.
Each $\rho_G<1$ is admissible for them, for instance $\rho_G=0.99$.
$E_7\subset\U(56)$ is the identity component of the stabiliser of the
symplectic and the quartic form of the Freudenthal triple
system~\cite{Bae02}, $m=4$, so $\rho_G=0.76<2\sin\frac\pi8$ is admissible.
For $\SU(N)$, $\rho_G=\min\{1,5/\sqrt N\}$.

\begin{lemma}[small balls]\label{lem:haarball}
For $r>0$, the Haar measure of $\{g\in G:d(g,I)\le r\}$ is at least
$I_d(\sqrt Kr)/I_d(\pi)$, with equality for $\SU(2)$. If $\sqrt Kr\le
\frac14$, it is at least $(\frac{95}{96})^{d-1}(\sqrt Kr)^d/(d\,I_d(\pi))$.
\end{lemma}

\begin{proof}
The Ricci curvature is at least $(d-1)K$, so the diameter is at most
$\pi/\sqrt K$ by Myers' theorem, and the relative volume comparison of
Bishop and Gromov~\cite{Pet16} bounds the ratio of the volume of the ball
of radius $r$ to that of the ball of radius $\pi/\sqrt K$, which is $G$,
from below by the same ratio on the sphere of curvature $K$ and dimension
$d$, $I_d(\sqrt Kr)/I_d(\pi)$. For $\SU(2)$ the group is that sphere,
of radius $\sqrt2$. The second bound follows from $\sin u\ge u(1-u^2/6)
\ge\frac{95}{96}u$ on $[0,\frac14]$.
\end{proof}

Lemma~\ref{lem:haarball} takes the place of the angle density $\frac2\pi
\sin^2\theta$ used in Lemma~\ref{lem:wilsonZ}. With it, put
\begin{multline*}
C_0(G)=\frac12+\frac23\Bigl(\log\bigl(d\,I_d(\pi)\bigr)\\
+\frac d2\log\frac{16}{KN}-(d-1)\log\frac{95}{96}\Bigr).
\end{multline*}

\begin{lemma}\label{lem:wilsonZG}
For $\beta_W\ge KN$, the normalising constant of the Wilson measure of $G$
on $\Lambda_L$ satisfies
\[
-\log Z_L\le6L^4\Bigl(\frac d3\log\beta_W+C_0(G)\Bigr),
\]
and $\E S\le6L^4(\frac d3\log\beta_W+C_0(G))/\beta_W$. If $KN\le16$, then
$C_0(G)>0$.
\end{lemma}

\begin{proof}
Put $r=\sqrt N/(4\sqrt{\beta_W})$, so that $\sqrt Kr\le\frac14$. If every
link is within geodesic distance $r$ of $I$, every plaquette has
$\delta(U_p,I)\le d(U_p,I)\le4r$ and $s_p\le8r^2/N=1/(2\beta_W)$, so
$\beta_WS\le3L^4$. By Lemma~\ref{lem:haarball} the $4L^4$ links do so
with probability at least
\[
\Bigl(\bigl(\tfrac{95}{96}\bigr)^{d-1}\bigl(\tfrac{KN}{16\beta_W}
\bigr)^{d/2}\big/\bigl(d\,I_d(\pi)\bigr)\Bigr)^{4L^4},
\]
which gives the first bound; the second follows from the concavity of
$-\log Z_L$ in the coupling, as in Lemma~\ref{lem:wilsonZ}. The integrals
satisfy $I_dI_{d+1}=2\pi/d$, by induction from $I_{d+2}=\frac d{d+1}I_d$,
and $I_d\ge I_{d+1}$, so $d\,I_d(\pi)\ge\sqrt{2\pi d}>1$; the other terms
of $C_0(G)$ are nonnegative when $KN\le16$.
\end{proof}

For $\SU(2)$, $C_0(G)=4.32001$, below the constant $4.90817$ of
Lemma~\ref{lem:wilsonZ}. For $\SU(N)$, $KN=N^2/(2(N^2-2))\le1$; for every
group of Table~\ref{tab:groups}, $KN\le1$, so the lemma holds at every
$\beta_W\ge1$.

\begin{theorem}\label{thm:defectsG}
For $\beta_W\ge KN$, $0<\rho\le1$ and every set $A$ of unit cubes,
Theorem~\ref{thm:defects} and Corollary~\ref{cor:defectclusters} hold for
the Wilson measure of $G$ with
\[
q^G_\rho(\beta_W)=\min\Bigl\{1,\exp\Bigl(2d\log\beta_W+6C_0(G)-
\frac{\beta_W\rho^2}{8N}\Bigr)\Bigr\}.
\]
\end{theorem}

\begin{proof}
Reflection in a hyperplane through sites preserves Haar measure on $G$ and
maps $\ReTr U_p$ to $\ReTr U_p$ or $\ReTr U_p^{-1}=\ReTr U_p$, so the
chessboard estimate holds as in Theorem~\ref{thm:defects}. A bad
plaquette has $s_p>\rho^2/(2N)$, and if every cube is bad there are at
least $L^4/4$ bad plaquettes, so $S\ge\rho^2L^4/(8N)$. Lemma~\ref{lem:wilsonZG}
bounds $Z_L$. The corollary uses only the product bound.
\end{proof}

\begin{theorem}[Section~\ref{sec:islands} for a compact simple group]
\label{thm:groups13}
Let $G\subset\U(N)$ be as above, with $\kappa_G\le2500$ in~(iii).
Replace $\SU(2)$ by $G$, the hypothesis $\rho\le10^{-8}$ by $\rho\le
10^{-8}\rho_G$, and $C_0$, $q_\rho$ by $C_0(G)$, $q^G_\rho$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Lemmas~\ref{lem:coarsewitness}, \ref{lem:branchbound},
\ref{lem:coverage}, \ref{lem:scalewitness}, Theorems~\ref{thm:islandthreshold}
and~\ref{thm:islandscales}~\textup{(i)}, \textup{(ii)} hold with
\[
f_G(\beta)=2d\log\beta+6C_0(G)-\frac{\beta\rho^2}{8N}
\]
in place of $f$ (and $\rho_0$ in place of $\rho$ at scale $j$), and with
$\beta^*>16dN/\rho^2$ in place of $\beta^*>96/\rho^2$. The numbers $M$,
$H$, $\varDelta$, $M_j$, $H_j$ and $\log q^*$ do not depend on $G$, and
\[
\beta^*_G=\frac{8N\lvert\log q^*\rvert}{\rho^2}(1+\epsilon_G),\quad
\epsilon_G=\frac{2d\log\beta^*_G+6C_0(G)}{\lvert\log q^*\rvert}.
\]
\item Theorems~\ref{thm:fibrechart}, \ref{thm:chartdecay},
Propositions~\ref{prop:explicitconstants} and~\ref{prop:explicitdecay}
hold as stated, since they are stated for every compact $G\subset\U(r)$:
$c_3=\max\{1.5\cdot10^4\sqrt N,d\}$, $c_6=6.81\cdot10^5d\,c_3^2$,
$\alpha_G=2.5\cdot10^{-4}$.
\item Theorem~\ref{thm:layerbound} holds with $\lambda=\beta_W/(2N)$,
hypothesis~(b) read as $\beta_W\ge480Nc_6$, and $\mathcal A=120/\lambda=
240N/\beta_W$. Corollary~\ref{cor:twoislands} holds with
\[
\varDelta=\frac{960N}{\beta_W}\Lambda_2^2r^2\sqrt{n_xn_y}\,e^{-2\alpha_G
(w-2s-8)},
\]
and its hypothesis~(a) holds for $\rho\le1/(2758\cdot7.8\cdot10^7c_3)$.
\item Lemma~\ref{lem:lambdatwo} holds with $\frac2Nc_W$ and $\frac d3
c_\psi$ in place of $c_W$ and $c_\psi$; under hypotheses (a) and (c) of
Theorem~\ref{thm:layerbound},
\[
\Lambda_2\le\frac{198.0002}N\beta_W+\frac{4.65\cdot10^6}3d .
\]
\item Proposition~\ref{prop:goodside} holds with the density bounds
$(1+\kappa_0)^{-d}$ and $(1-\kappa_0)^{-d}$, and with radius
$\rho_G/32$ when $\rho_G<1$; Lemma~\ref{lem:sitelaw} holds with the
Jacobian bound $\sigma_0^d$; Lemma~\ref{lem:goodsidedensity} holds with
$64.94\cdot\frac d3\sqrt{\kappa_G}$ and $32.47\cdot\frac d3\sqrt
{\kappa_G}$; Theorem~\ref{thm:site} holds with $24n_p\beta_W$,
$197\beta_W+a_G$ and $87\beta_W+b_G$, where
\begin{gather*}
a_G=1558.56\,\sqrt N\,\tfrac d3\sqrt{\kappa_G}+1.1986,\\
b_G=779.28\,\sqrt N\,\tfrac d3\sqrt{\kappa_G}+0.5993 .
\end{gather*}
\item Theorem~\ref{thm:manyislands}, Corollary~\ref{cor:islandchains},
Proposition~\ref{prop:islandmass} and Theorem~\ref{thm:islandwindow} hold
with the threshold $\beta^*_G$ of~(i), the condition $2758\rho\le1/(7.8
\cdot10^7c_3)$, $\frac{960N}{\beta_W}$ in place of $\frac{1920}{\beta_W}$,
and $\bar\Lambda_2=\frac{198.0002}N\beta_W+\frac{4.65\cdot10^6}3d$.
\item The statements of Subsections~\ref{ssec:counting}
to~\ref{ssec:spectralweight}, other than
Proposition~\ref{prop:blockresponse}, of
Subsection~\ref{ssec:manyislands} and of Subsection~\ref{ssec:relstep}
hold for $G$ as stated, with $\delta_G=\kappa_G/3$.
\end{enumerate}
For $\SU(3)$, $d=8$, $N=3$, $\kappa_G=\frac32$, $\rho_G=1$, $C_0(G)\in
[10.44720,10.44721]$, $f_G(\beta)=16\log\beta+6C_0(G)-\beta\rho^2/24$, and
\begin{gather*}
\beta^*(10^{-8},1)\in[5.268,5.270]\cdot10^{21},\\
\beta^*(10^{-8},5)\in[8.230,8.232]\cdot10^{21},\\
\beta^*(10^{-9},1)\in[5.285,5.287]\cdot10^{23},\\
\beta^*(10^{-9},5)\in[8.247,8.249]\cdot10^{23},\\
\beta^*(10^{-8},5,10^{30})\in[2.971,2.973]\cdot10^{22},
\end{gather*}
with $0.026<\epsilon_G<0.045$ in the first four. At scale $j$, for $s=5$ and
$\rho=10^{-8}$, $\beta^*_1\in[4.367,4.368]\cdot10^{23}$, $\beta^*_2\in
[6.990,6.992]\cdot10^{24}$, $\beta^*_3\in[1.785,1.787]\cdot10^{26}$ and
$16^{-j}\beta^*_j\le4.38\cdot10^{22}$ for $1\le j\le12$. In~(iii) for
$\SU(3)$, $c_3\le25980.8$, $c_6\le3.678\cdot10^{15}$, (b) holds for
$\beta_W\ge5.30\cdot10^{18}$, (a) for $\rho\le1.789\cdot10^{-16}$, and at
$\rho=1.78\cdot10^{-16}$ the threshold with the joining distance $2s+8$
lies in $[2.569,2.571]\cdot10^{37}$ for $s=1$ and in $[3.014,3.016]\cdot
10^{37}$ for $s=5$, where (b) holds; $\Lambda_2\le66.0001\beta_W+1.24\cdot
10^7$, and the constant $c_2$ of Theorem~\ref{thm:islandwindow} at $s=1$,
$\vartheta=0$ is at most $10^{22.14}$.
\end{theorem}

\begin{proof}
(i) The witness paragraph of the proof of Theorem~\ref{thm:islandthreshold}
uses Lemma~\ref{lem:smallframes}, which is stated for every $G$ with
$\kappa\le10^{-8}\rho_G$; Lemma~\ref{lem:logbound}, a statement on $\U(N)$;
and $d(g,h)\le(1+10^{-12})\delta(g,h)$ for $\delta(g,h)\le10^{-6}$,
which holds on $G$ because there $\delta\le\rho_G$, the principal
logarithm of $g^{-1}h$ lies in $\g$ and $d(g,h)=\lVert\log(g^{-1}h)
\rVert$. In Lemma~\ref{lem:coarsewitness} the constants are those of
Lemma~\ref{lem:logbound} and the triangle inequality. In
Lemma~\ref{lem:branchbound} the cut-off is nonzero only where $\max_x
\delta(v_x,I)<\rho_G$, so the logarithms lie in $\g$, and the contraction
bound uses the spectrum of $\operatorname{ad}X$ only through
Lemma~\ref{lem:adspread}(i). Lemmas~\ref{lem:coverage}
and~\ref{lem:scalewitness} count cubes; Theorem~\ref{thm:defectscales},
used in the latter, is stated for every $G$. The threshold paragraph
applies to $f_G$, which is concave with maximum $2d\log(16dN/\rho^2)+6C_0
(G)-2d>0>\log q^*$ at $16dN/\rho^2$, by Lemma~\ref{lem:wilsonZG} and
$\rho\le10^{-8}$. The identity for $\epsilon_G$ is $f_G(\beta^*_G)=\log
q^*$.
(ii) There is nothing to prove.
(iii) In the proof of Theorem~\ref{thm:layerbound} the Wilson action
enters as $\lambda\lVert\cdot\rVert^2$ with $\lambda=\beta_W/(2N)$, the
dimension enters through $\lVert A_v\rVert_1\le2d\,c_3\lVert x_v
\rVert_1$ and $\lVert A_a\rVert_2^2\le2d\,c_3^2\lVert\bar P\rVert^2\lvert
a\rvert^2$, which are absorbed in $c_6$, and the Haar part is the
logarithmic gradient of $j$ at $\lVert X_e\rVert\le10^{-3}$, at most
$\frac{\kappa_G}3(1+10^{-6})10^{-3}\le0.84$ per unit of $\lVert x_v
\rVert_1$ by Lemma~\ref{lem:adspread}(iv) and $\kappa_G\le2500$. The rest
of the proof is a statement about the chart constants of~(ii). The
corollary is Proposition~\ref{prop:layercross} with $4\mathcal A=960N/
\beta_W$, and $\eta+62r=2758\rho$.
(iv) The Wilson term of a plaquette is $\beta_W(1-\frac1N\ReTr U_p)$, so
every bound of~\eqref{eq:wilsonmixed} carries $\frac1N$ in place of
$\frac12$; Steps 2 to 6 use the spectrum of $\operatorname{ad}W$ through
Lemma~\ref{lem:adspread}(i) only. In Step~7, $\lvert\Tr A\rvert\le d
\lVert A\rVert$ on $\g$ replaces $\lvert\Tr A\rvert\le3\lVert A\rVert$.
(v) In the proof of Proposition~\ref{prop:goodside} the density of a
linear map $T$ with $\lVert T-I\rVert\le\kappa_0$ on $\g$ lies between
$(1-\kappa_0)^d$ and $(1+\kappa_0)^d$; the cut-off is inactive below
$\rho_G/2$, which gives the radius $\rho_G/32$. Lemma~\ref{lem:privatesubmersion}
is stated with $\rho_G$, and $JJ^*\ge\sigma_0^2$ on the $d$-dimensional
$\g$ gives $\sqrt{\det JJ^*}\ge\sigma_0^d$. In the proof of
Lemma~\ref{lem:goodsidedensity}, $\operatorname{tr}(T^{-1}\dot T)$ is at
most $d\lVert T^{-1}\rVert\lVert\dot T\rVert$ and $\lVert\operatorname{ad}
W\rVert_{HS}=2\sqrt{\kappa_G}\lVert W\rVert$ by Lemma~\ref{lem:adspread}(ii),
while the spectra lie in the segments used there by
Lemma~\ref{lem:adspread}(i). In the proof of Theorem~\ref{thm:site} the
oscillation of a site function is at most $24\cdot2\sqrt N$ and
$\lvert\dot s_p\rvert\le v/\sqrt N$ by Lemma~\ref{lem:adspread}(iii), so
the first term is at most $24\sqrt N\sup\lvert\partial_t\log h_t\rvert$;
the factors $\sqrt N$ cancel in the Wilson part, which gives $24n_p\beta_W$,
$24\cdot8.1916\,\beta_W<197\beta_W$ and $24\cdot6\cdot0.5993\,\beta_W<
87\beta_W$, and remain in the density part, which gives $a_G$ and $b_G$.
For $\SU(2)$, $a_G<2206$ and $b_G<1103$, the constants of the theorem.
(vi) These statements use the preceding ones through the constants
listed, and the threshold through $q^G$.
(vii) These statements concern the label variables, the coupling of
labels, the island combinatorics and the quadratic forms of a box. The
group enters them only through the results of Sec.~\ref{sec:blocks},
stated for every $G$, through the constants of~(iii) and~(iv), and
through $\delta_G$ in Subsection~\ref{ssec:relstep}, which is
$\kappa_G/3$ by Lemma~\ref{lem:adspread}(ii).

\emph{The numbers for $\SU(3)$.} Here $K=\kappa_G/7=\frac3{14}$, $KN=
\frac9{14}$ and $I_8(\pi)=\int_0^\pi\sin^7u\,du=\frac{32}{35}$, so $d\,I_d
(\pi)=\frac{256}{35}$, and the factorisations $\frac{256}{35}(\frac{224}9)^4
(\frac{96}{95})^7=2^{63}3^{-1}5^{-8}7^3\,19^{-7}$ and $7^2=2\cdot5^2\cdot
\frac{49}{50}$, $19=2^5\cdot3\cdot5^{-1}\cdot\frac{95}{96}$ give
\begin{multline*}
C_0(G)=\tfrac12+\tfrac23\bigl(\tfrac{59}2\log2-8\log3+2\log5\\
-\tfrac32\log\tfrac{50}{49}+7\log\tfrac{96}{95}\bigr).
\end{multline*}
The logarithms of the proof of Theorem~\ref{thm:islandthreshold}, with
$\log\frac{50}{49}=2\operatorname{artanh}\frac1{99}$ and $\log\frac{96}{95}
=2\operatorname{artanh}\frac1{191}$, give $C_0(G)$ within $10^{-7}$ of
$10.4472096$. The function $g_G(\beta)=\beta\rho^2/24-16\log\beta-6C_0(G)-
\lvert\log q^*\rvert-H\log\varGamma$ increases for $\beta>384/\rho^2$, and
$\beta^*$ is its largest zero. With $\lvert\log q^*\rvert$ within $10^{-3}$
of $21090.194$ and $33424.872$ (Theorem~\ref{thm:islandthreshold}), at the
ends of each of the five stated intervals $g_G$ is negative and positive,
with margins above $2$, so that $\log\beta$ to two decimals decides the
signs; $\epsilon_G=(16\log\beta^*_G+6C_0(G))/\lvert\log q^*\rvert$
increases with $\beta^*_G$, and its values at the ends of the first four
intervals lie between $0.02603$ and $0.04442$. At scale $j$, $\rho_0=\rho/
(c\,4^j)$ with $c=1.01\cdot1.023$ and $24c^2\le25.6215417$, and
$\lvert\log q^*_j\rvert$ is as in the proof of
Theorem~\ref{thm:islandscales}: within $10^{-3}$ of $105605.899$ and
$105608.929$ for $j=1,2$, and at most $169144.64+4j\log2$ for $j\ge3$. The
same sign check, with margins above $11$, gives the three intervals for
$\beta^*_1$, $\beta^*_2$, $\beta^*_3$. For $b>384c^2/\rho^2$,
\begin{multline*}
g_{G,j}(16^jb)=\frac{b\rho^2}{24c^2}-16\log b-6C_0(G)\\
-\bigl(\lvert\log q^*_j\rvert+64j\log2\bigr),
\end{multline*}
and at $b=4.38\cdot10^{22}$ the first term is at least $170949.9$, the next
two at most $834.15$ and $62.684$, and the bracket, for $j\le12$, at most
$105697.7$ when $j\le2$ and $169144.64+68j\log2\le169710.3$ when $j\ge3$;
so $g_{G,j}(16^jb)>0$ and $16^{-j}\beta^*_j\le4.38\cdot10^{22}$. In~(iii),
$c_3=1.5\cdot10^4\sqrt3\le25980.8$, $c_6=6.81\cdot10^5\cdot8\cdot6.75\cdot
10^8=3.6774\cdot10^{15}$, $480\cdot3\cdot c_6=5.295456\cdot10^{18}$ and
$2758\cdot7.8\cdot10^7\cdot25980.8\le5.5891\cdot10^{15}$, which give (b)
and (a). For the joining distance $2s+8$, $\lvert\log q^*\rvert$ lies
within $10^{-2}$ of $32481.67$ for $s=1$ and of $38354.07$ for $s=5$
(Theorem~\ref{thm:islandwindow}), and the sign check at $\rho=1.78\cdot
10^{-16}$, with margins above $7$, gives the two intervals. In~(iv),
$\frac{198.0002}3\le66.0001$ and $\frac{4.65\cdot10^6\cdot8}3=1.24\cdot
10^7$. Finally, with $960N=2880$, $r=43\rho$ and $\kappa=2\alpha_G=5\cdot
10^{-4}$,
\[
c_2=2880\,\beta^*r^2\Bigl(66.0001+\frac{1.24\cdot10^7}{\beta^*}\Bigr)^2
\cdot45\cdot14^2\cdot9^2e^{0.008},
\]
which increases with $\beta^*$ and is at most $10^{22.134}$ at $\beta^*=
2.571\cdot10^{37}$.
\end{proof}

\begin{remark}\label{rem:groups13}
Four parts of this section do not transfer. Subsection~\ref{ssec:witnessradius}
(Lemma~\ref{lem:ladder}, Propositions~\ref{prop:smallframessharp}
and~\ref{prop:constantcurvature}, Theorem~\ref{thm:islandswide}) measures
frames by the angle of a unit quaternion; on $\SU(N)$, $N\ge3$, the
operator-norm angle is subadditive and conjugation invariant, and the
constants of the subsection have not been computed for it. Proposition~\ref{prop:fold}
uses every preimage of the average on $\SU(2)$, and
Proposition~\ref{prop:blockresponse} is a computation with unit
quaternions. The examples of
Propositions~\ref{prop:roughbackground}, \ref{prop:nonconvex}
and~\ref{prop:branches} are stated on $\SU(2)$ and are not claimed for
other groups.
\end{remark}

\begin{remark}\label{rem:groups13blocks}
For $\SU(3)$ the plaquette blocks reach $\beta_W\le0.52$
(Theorem~\ref{thm:su3blocks}), in place of $0.348$ for $\SU(2)$. For
other groups the block constant~\eqref{eq:blockconst3} needs the
modulus $\Lambda(r)$ of~\eqref{eq:alpha}, a gap of the one-link measure
and bounds on the Hessian of $\log Z$, and none of them has been
certified. The modulus that holds for every $G$ does not suffice: the
one-link measure $\nu_b$ satisfies the Bakry--\'Emery condition with
constant $\kappa_G-\lVert b\rVert_{\rm op}\ge\kappa_G-r$, so
$\Lambda(r)\le1/(\kappa_G-r)$; with this bound the right side
of~\eqref{eq:alpha} is below one only for $N\beta<\kappa_G/18$, and,
since $K_3\ge s\ge\Lambda(r)$, every value of $\alpha_3$ computed from it
is at least $10N\beta/(\kappa_G-6N\beta)$, below one only for $N\beta<
\kappa_G/16$. Both ranges lie inside $N\beta<2\kappa_G/29$ of
Theorem~\ref{thm:groups}.
\end{remark}

\subsection{One step of the block map: the large fields}\label{ssec:lfstep}

This subsection carries out, for $G=\SU(2)$, the large-field part of one
step of the block map $U\mapsto c=V^\sharp(U)$ on the whole torus. It proves
three things. A set of rough blocks is suppressed by $e^{-\lambda\kappa^2}$
per block, either absolutely or in the mean. The weight of a coarse field
is an exact sum over large-field regions of kernels with this suppression.
The coarse action lies between $\lambda/(1.65\cdot10^6)$ and
$8\lambda$ times the coarse curvature, up to a volume term. It also states
which bound the next step would need, and how far
Theorem~\ref{thm:islandswide} supplies it. The small-field part and its
locality are the subject of item~(iv) of Sec.~\ref{ssec:remains} and are
not treated here. The lattice counts and the numerical constants are
proved by hand. The one exception is the value of the coupling $(M_W)_{AB}$
of Theorem~\ref{thm:sfgauss}, which is computed in
Remark~\ref{rem:sfgaussvalue} and used by no proof; the statements that the
calm weight is not local are conditional on $(M_W)_{AB}\ne0$.

Throughout, $\Lambda_L$ is the torus of side $L=2^m\ge32$ in the tree gauge,
$T$ is the coarse torus of the blocks $B(y)$, $|T|=L^4/16$, $\lambda=\beta_W/4$,
so that the Wilson weight is $e^{-\lambda Q}$ with $Q=\sum_p\delta(U_p,I)^2$,
and $\nu_c$ is the fibre measure of Sec.~\ref{ssec:largefields} with $W=T$.
For a coarse field $c$ write $c_P$ for the holonomy of a coarse plaquette
and $Q_1(c)=\sum_P\delta(c_P,I)^2$.

\begin{definition}\label{def:lfrough}
The plaquette at $x$ in the plane $\{\mu,\nu\}$ is \emph{owned} by the block
containing $x$; $\Pi(y)$ is the set of plaquettes owned by $y$, and
$\Pi(X)=\bigcup_{y\in X}\Pi(y)$. For $\kappa>0$ a block $y$ is \emph{calm}
if $\delta(U_p,I)\le\kappa$ for every $p\in\Pi(y)$, and \emph{rough}
otherwise; $R(U)$ is the set of rough blocks. For a block $y$ let $I_y$ be
the $17$ active links inside $B(y)$, $P_{y,\mu}$ the eight private links of
the pair $(y,\mu)$, and $\varXi_y=(I_y,P_{y,0},\dots,P_{y,3})$.
\end{definition}

\begin{lemma}\label{lem:lfowned}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every plaquette has exactly one owner, and $|\Pi(y)|=96$.
\item Every $p\in\Pi(y)$ in the plane $\{\mu,\nu\}$ contains an active link
with base in $B(y)$, and each of its links has its base in $B(y)$,
$B(y+e_\mu)$ or $B(y+e_\nu)$.
\item The variables $\varXi_y$, $y\in T$, are the active links, each once.
The factor $f_y=\exp(-\lambda\sum_{p\in\Pi(y)}\delta(U_p,I)^2)$ and the
indicator $r_y$ of $\{y\text{ rough}\}$ are functions of $\varXi_y$ and
$\varXi_{y+e_\mu}$, $0\le\mu\le3$, and $e^{-\lambda Q}=\prod_yf_y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A plaquette has one corner, and each of the $16$ sites of a block is
the corner of six plaquettes. (ii) Let $o$ be the offset of the corner $x$.
If $o_\mu=1$ the link $(x,\mu)$ leaves $B(y)$ and is private, and likewise
if $o_\nu=1$. If $o_\mu=o_\nu=0$ the four vertices lie in $B(y)$ and the
plaquette is a cycle in the block, which the fifteen tree links, a tree by
Lemma~\ref{lem:blocktree}(i), cannot contain; so one of its links, all
based in $B(y)$, is active. The links of $p$ are based at $x$, $x+e_\mu$ and
$x+e_\nu$. (iii) A link based in $B(y)$ is a tree link, an active link inside
$B(y)$, or a private link of a pair $(y,\mu)$, by
Lemma~\ref{lem:blocktree}(i); the rest follows from (ii).
\end{proof}

A computer enumeration of the $96$ plaquettes of a block agrees with (i)
and (ii); the proof does not use it.

\paragraph*{Suppression.}
For a set $X$ of blocks let $A_X$, $Q_X$, $\nu^X_c$, $\pi_E$ and $Q_*(E)$ be
as in Sec.~\ref{ssec:largefields} with $W=X$, so that $\nu^X_c$ lives on the
fibre of $X$ with the links off $A_X$ fixed.

\begin{theorem}\label{thm:lfsuppression}
Let $G=\SU(2)$, $\kappa>0$, $\lambda>0$ and let $X$ be a set of blocks.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $c$ and every choice of the links off $A_X$,
\[
\int\mathbf 1\{X\subset R(U)\}\,e^{-\lambda Q_X}\,d\nu^X_c\le M^{4|X|}
e^{-\lambda\kappa^2|X|},
\]
with $M<2.3621\cdot10^4$ the constant of Lemma~\ref{lem:averagedensity}.
\item Let $\kappa\le1$ and $0<\tau\le1$. If the exterior $E$ of $X$ has
$Q_*(E)\le(1-\tau)\kappa^2|X|$, then
\[
\pi_E\{X\subset R\}\le\Bigl(\frac{5.9\cdot10^{14}}{(\tau\kappa^2)^3}
\Bigr)^{49|X|}e^{-3\lambda\tau\kappa^2|X|/4}.
\]
\item If $\beta_W\ge1$ and $\kappa\le1$, then $\mu_L\{X\subset R\}\le
(16\,q_\kappa(\beta_W))^{|X|}$, with $q_\kappa$ as in
Theorem~\ref{thm:defects}.
\end{enumerate}
\end{theorem}

\begin{proof}
On $\{X\subset R\}$ each block of $X$ owns a plaquette with $\delta(U_p,I)
>\kappa$; these plaquettes are distinct and, by Lemma~\ref{lem:lfowned}(ii),
contain links of $A_X$. Hence $Q_X>\kappa^2|X|$ there.

(i) The integrand is at most $e^{-\lambda\kappa^2|X|}$, and $\nu^X_c$ has
mass at most $M^{4|X|}$ by~\eqref{eq:fibrevolume}.

(ii) With $t=\tau\kappa^2|X|$, $\{X\subset R\}\subset\{Q_X>Q_*(E)+t\}$. The
proof of Proposition~\ref{prop:fibrecompare} uses $t\le1$ only to have
$\rho=t/(90.6\,n_P)<1.5\cdot10^{-4}$. Each of the $49|X|$ links of $A_X$
lies in six plaquettes and a plaquette contains at most four of them, so
$n_P\ge73.5|X|$ and $\rho\le\tau\kappa^2/6659<1.51\cdot10^{-4}$, which
still gives $16\sqrt2\rho+16\rho^2<22.63\rho$. The proof therefore gives
the bound $(14\cdot90.6^3n_P^3/t^3)^{49|X|}e^{-3\lambda t/4}$, and $n_P\le
384|X|$ with $14\cdot90.6^3\cdot384^3<5.9\cdot10^{14}$.

(iii) The plaquette at $x$ lies in the unit cube $\mathcal C_x$, so a rough
block $y$ lies in $\bigcup_{x\in B(y)}B_x$. Expanding the intersection over
$y\in X$ of these unions gives at most $16^{|X|}$ intersections $\bigcap_{y
\in X}B_{x(y)}$ with $x(y)\in B(y)$, each over $|X|$ distinct cubes, and
Theorem~\ref{thm:defects} bounds each by $q_\kappa^{|X|}$.
\end{proof}

Part (i) is uniform in the exterior and in $c$, but it is an absolute
bound: it does not compare rough with calm completions. The comparison (ii)
needs its hypothesis. For the frustrated exterior described after
Corollary~\ref{cor:defectscales}, a plaquette through the link $e$ is bad
with conditional probability tending to one. No conditional bound uniform in
the exterior holds.

\paragraph*{Coarse curvature.}
For a coarse plaquette $P$ let $N(P)$ be the fine plaquettes with a vertex in
one of the $144$ blocks at $\ell^\infty$ distance at most one from the four
blocks of $P$, the witness region of Lemma~\ref{lem:coarsewitness}, and let
$N_{\rm ov}$ be the largest number of witness regions that contain one fine
plaquette. Then $N_{\rm ov}=1441$, and $2310$ witness regions meet
$\Pi(y)$. Indeed, let $P$ have the blocks $z$, $z+e_\mu$, $z+e_\nu$,
$z+e_\mu+e_\nu$, with $B(z)=2z+\{0,1\}^4$. The $144$ blocks fill the box of
fine sites $w$ with $w_i-2z_i\in[-2,5]$ for $i\in\{\mu,\nu\}$ and
$w_i-2z_i\in[-2,3]$ otherwise, and the plaquette at $x$ in the plane
$\{\alpha,\beta\}$ has a vertex in it exactly when, for each $i$, $x_i$ lies
in the $i$-th interval, enlarged by one site to the left when $i\in\{\alpha,
\beta\}$. For fixed $x$ the number of admissible $z_i$ is $4$ for
$i\in\{\mu,\nu\}$ and $3$ otherwise, plus one when $i\in\{\alpha,\beta\}$
and $x_i$ is odd. With $x_\alpha,x_\beta$ odd the six planes $\{\mu,\nu\}$
give $5\cdot5\cdot3\cdot3$, four times $5\cdot4\cdot4\cdot3$ and
$4^4$, which sum to $225+960+256=1441$, and no parity gives more. For the
second count take $y=0$: the plaquettes of $\Pi(0)$ have corners in
$\{0,1\}^4$ and any plane. For each $i$ the admissible $z_i$ are those with
$z_i\in[-2,1]$ for $i\in\{\mu,\nu\}$ and $z_i\in[-1,1]$ otherwise, and
$z_i=2$, which needs $x_i=1$ and $i\in\{\alpha,\beta\}$; so $z$ is admissible
exactly when at most two coordinates equal $2$. Of the $5\cdot5\cdot4\cdot4
=400$ points of the enlarged box, $8+6+1=15$ have three or four
coordinates equal to $2$, and the six planes give $6\cdot385=2310$.

\begin{lemma}\label{lem:lfcoarseenergy}
Let $G=\SU(2)$, $C_E=8/\kappa_c^2<1140.26$ and $C_*=1441\,C_E<1.6432\cdot
10^6$. For every field $U$ in the tree gauge, $c=V^\sharp(U)$ and every
coarse plaquette $P$,
\[
\delta(c_P,I)^2\le C_E\max_{p\in N(P)}\delta(U_p,I)^2 ,
\]
and if $\kappa<\kappa_c$ and $\delta(c_P,I)>16.003\,\kappa$, some $p\in N(P)$
has $\delta(U_p,I)>\kappa$. Consequently $Q_1(c)\le C_*\,Q(U)$, and
\[
Q_1^{>}(c):=\sum_{\delta(c_P,I)>16.003\kappa}\delta(c_P,I)^2\le C_*
\sum_{\delta(U_p,I)>\kappa}\delta(U_p,I)^2 .
\]
In particular $Q(U)\ge r^2/1140.26$ whenever some coarse plaquette has
$\delta(c_P,I)\ge r$.
\end{lemma}

\begin{proof}
Let $m$ be the maximum over $N(P)$. If $m<\kappa_c$, then
Proposition~\ref{prop:smallframessharp}(iv), applied with every $\kappa\in
(m,\kappa_c)$, gives $\delta(c_P,I)\le16.003\,m$, and $16.003^2<256.1<C_E$.
If $m\ge\kappa_c$, then $\delta(c_P,I)\le2\sqrt2$, the diameter of
$\SU(2)$, so $\delta(c_P,I)^2\le8\le C_Em^2$. The second statement is the
same proposition. Summing $\delta(c_P,I)^2\le C_E\sum_{p\in N(P)}\delta(U_p,
I)^2$ over $P$ counts each fine plaquette at most $N_{\rm ov}$ times; for
$Q_1^{>}$ keep in each sum only the plaquettes above $\kappa$, among which
the maximum lies.
\end{proof}

The last statement is the first step of Proposition~\ref{prop:torusenergy}
for $\SU(2)$, with $1140.26$ in place of $1154$; it is a bound for one step
only.

\paragraph*{The coarse action.}
Since $h=\int\nu_c\,dh(c)$, the law of $c=V^\sharp(U)$ under the Wilson
measure is $Z_L^{-1}e^{-A_1(c)}\,dh(c)$ with
\[
e^{-A_1(c)}=Z(c)=\nu_c\bigl(e^{-\lambda Q}\bigr).
\]
Let $S_1(c)=\inf_{F_c}Q$. In the reconstruction $R(c)$ of
Sec.~\ref{ssec:pathblocks}, with $c_{y,\mu}$ on the private links of
$(y,\mu)$ and $I$ on the links inside the blocks, every path of $V^\sharp_
{y,\mu}$ has holonomy $c_{y,\mu}$. So $v_x=I$ at every site, $R(c)$ is
regular, and $V^\sharp(R(c))=c$. A plaquette at $x$ in the plane
$\{\mu,\nu\}$ of $R(c)$ is $c_P$ when $o_\mu=o_\nu=1$ and $I$ otherwise,
so $Q(R(c))=4Q_1(c)$.

\begin{theorem}\label{thm:lfaction}
Let $G=\SU(2)$. For every coarse field $c$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $A_1(c)\ge\lambda S_1(c)-4|T|\log M$, and $S_1(c)\ge Q_1(c)/C_*$;
\item for $\lambda\ge100$, $\eta>0$ and every regular $U\in F_c$,
$A_1(c)\le(1+\eta)\lambda Q(U)+c_1(\lambda,\eta)|T|$, where
\begin{multline*}
c_1(\lambda,\eta)=12\log1.957+45\log14\\
+67.5\bigl(1+\log(11520(1+\eta^{-1})\lambda)\bigr);
\end{multline*}
in particular $A_1(c)\le8\lambda Q_1(c)+c_1(\lambda,1)|T|$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $Z(c)\le\nu_c(F_c)e^{-\lambda S_1(c)}$ and $\nu_c(F_c)\le M^{4|T|}$ by
\eqref{eq:fibrevolume}; then Lemma~\ref{lem:lfcoarseenergy}.

(ii) Let $\rho^2=135/(2\cdot96\cdot8100(1+\eta^{-1})\lambda)$, so $\rho\le
9.32\cdot10^{-4}$ and $46\rho<0.043$. The proof of
Proposition~\ref{prop:everyfibre} with $W=T$ uses $t\le1$ only through this
bound on $46\rho$. It gives a set $\Gamma(D)\subset F_c$ with $\nu_c(\Gamma(D))
\ge1.957^{-12|T|}(\rho^3/14)^{45|T|}$ on which each of the $n_P=96|T|$
plaquettes moves by at most $90\rho$. There $\delta(U'_p,I)\le\delta(U_p,
I)+90\rho$, so
\[
Q(U')\le(1+\eta)Q(U)+(1+\eta^{-1})\,96|T|\,8100\rho^2 .
\]
Hence $A_1(c)\le(1+\eta)\lambda Q(U)+|T|g(\rho)$ with $g(\rho)=(1+
\eta^{-1})777600\lambda\rho^2+135\log\rho^{-1}+12\log1.957+45\log14$, and
the chosen $\rho$ minimises $g$, with value $c_1(\lambda,\eta)$. For the
last statement take $U=R(c)$ and $\eta=1$.
\end{proof}

So the coarse action is $\lambda$ times a quantity between $Q_1/C_*$ and
$8Q_1$, up to $O(\log\lambda)$ per block; the volume term $67.5\log\lambda$
is the Gaussian count of the $135$ real fluctuation coordinates of a block.
Neither constant is near one. For example $c_1(10^{12},1)<2737.5$ and
$4\log M<40.35$.

\paragraph*{The large-field representation.}
Write $s_y=1-r_y$. For $X\subset T$ let $X_1,\dots,X_n$ be its components
for $\ell^\infty$ adjacency of blocks, so that distinct components are at
$\ell^\infty$ distance at least two. For a set $Y$ of blocks let
$\partial^-Y$ be the set of blocks $z\notin Y$ with $z+e_\mu\in Y$ for
some $\mu$; a block of $\partial^-X_i$ lies off $X$. By the definition of
$\nu_c$,
\[
\nu_c(d\varXi)=\prod_yh(dI_y)\prod_{y,\mu}\nu^{y,\mu}_{c}(dP_{y,\mu}\mid
I_y,I_{y+e_\mu}),
\]
where $\nu^{y,\mu}_c$ is the measure of~\eqref{eq:densityformula} on the
private links of the pair, of mass at most $M$.

Let $\partial^=X$ be the set of blocks $w\notin
X\cup\partial^-X$ with $w+e_\mu+e_\nu\in X$ for some $\mu\ne\nu$, and put
$\hat X=X\cup\partial^-X\cup\partial^=X$. Let $\mathcal P_X$ be the set of
pairs from $X$ together with the pairs $(z,\mu)$ with $z\notin X$ and
$z+e_\mu\in X$, and let $\mathcal V_X$ be the links inside the blocks of
$X$ together with the private links of the pairs of $\mathcal P_X$: these
are the variables that the kernel of $X$ in Theorem~\ref{thm:lfmarkov}
integrates.

\begin{lemma}\label{lem:sfkernel}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The factors $f_y$ and $r_y$ are functions of $I_y$, of the
$P_{y,\mu}$, and of $I_{y+e_\nu}$ and $P_{y+e_\nu,\mu}$ for $\mu\ne\nu$.
The average $V^\sharp_{y,\mu}$ is a function of $P_{y,\mu}$, $I_y$ and
$I_{y+e_\mu}$.
\item The factor $f_w$ involves a link of $\mathcal V_X$ if and only if
$w\in\hat X$.
\item Let the components $X_i$ of $X$ be at $\ell^\infty$ distance at least
two. Then $\hat X$ is the disjoint union of the $\hat X_i$, each block of
$\hat X_i$ lies within $\ell^\infty$ distance one of $X_i$, and for $j\ne i$
no factor $f_w$ or $r_w$ with $w\in\hat X_i$ involves a link of
$\mathcal V_{X_j}$.
\item Every plaquette that contains a link of $\mathcal V_X$ is owned by a
block of $\hat X$ and has a vertex in a block of $X$. There are at most
$216|X|$ such plaquettes, every plaquette of $\Pi(X)$ is one of them, and
$|\mathcal P_X|\le8|X|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $p$ be the plaquette at $x\in B(y)$ in the plane $\{\mu,\nu\}$. By
Lemma~\ref{lem:lfowned}(ii) its links are based in $B(y)$, $B(y+e_\mu)$ or
$B(y+e_\nu)$. The one based in $B(y+e_\nu)$ is $(x+e_\nu,\mu)$, whose offset
in the direction $\mu$ is that of $x$: it is a link inside $B(y+e_\nu)$
or a tree link if $o_\mu=0$, and a private link of $(y+e_\nu,\mu)$ if
$o_\mu=1$. The links based in $B(y)$ are inside $B(y)$ or private to pairs
from $y$. The average is the mean over the paths $(x,\mu),(x+e_\mu,\mu)$,
$x\in B(y)$, of Lemma~\ref{lem:blocktree}(iii). (ii) By (i), $f_w$ involves
a variable of $\varXi_y$ with $y\in X$ if and only if $w=y$ or $w+e_\nu=y$,
that is $w\in X\cup\partial^-X$. It involves a private link of a pair
$(z,\mu)$ with $z\notin X$, $z+e_\mu\in X$ if and only if $w=z$ or
$w=z-e_\nu$ with $\nu\ne\mu$; the first gives $w\in\partial^-X$ and the
second $w+e_\mu+e_\nu\in X$. (iii) Every block of $\hat X_i$ has the form $x$, $x-e_\mu$ or $x-e_\mu
-e_\nu$ with $x\in X_i$, so it lies within distance one of $X_i$, and a
block of $\hat X_i\cap\hat X_j$ would give blocks of $X_i$ and $X_j$ at
distance at most one. For the same reason a block of $\partial^-X_i$ or
$\partial^=X_i$ lies in no $X_j$ and in no $\partial^-X_j$, so $\hat X=
\bigcup_i\hat X_i$. By (ii) for $X_j$, a factor that involves a link of
$\mathcal V_{X_j}$ belongs to a block of $\hat X_j$, which is not in
$\hat X_i$. (iv)
A link of $\mathcal V_X$ is based in a block of $X$, or is a private link
$(x,\mu)$ of a pair $(z,\mu)$ with $z+e_\mu\in X$, which ends at $x+e_\mu\in
B(z+e_\mu)$. The owner of a plaquette that contains it involves it, so it
lies in $\hat X$ by (ii). Since $\mathcal V_X\subset\bigcup_{x\in X}\mathcal
V_{\{x\}}$, the count is at most $|X|$ times the number of plaquettes with
a vertex in one block $B(y)=2y+\{0,1\}^4$. The plaquette at $c$ in the plane
$\{\alpha,\beta\}$ has a vertex in $B(y)$ exactly when $c_i-2y_i\in\{0,1\}$
for $i\notin\{\alpha,\beta\}$ and $c_i-2y_i\in\{-1,0,1\}$ for
$i\in\{\alpha,\beta\}$, so there are $6\cdot2^2\cdot3^2=216$ of them. There are $4|X|$ pairs from $X$, and
$(z,\mu)\mapsto(z+e_\mu,\mu)$ is injective on the others. The plaquettes of
$\Pi(X)$ contain an active link with base in a block of $X$, by
Lemma~\ref{lem:lfowned}(ii).
\end{proof}

A computer enumeration agrees with (i), and with (ii)--(iv) for $300$
random $\ell^\infty$-connected sets of up to seven blocks and for $300$
random pairs of such sets at distance at least two; the proof does not use it.

\begin{theorem}\label{thm:lfmarkov}
Let $G=\SU(2)$ and $\kappa>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $c$, $Z(c)=\sum_{X\subset T}Z_X(c)$ with
\[
Z_X(c)=\int\nu^{\rm out}_{c,X}(d\varXi)\prod_{y\notin\hat X}
f_ys_y\prod_iK_{X_i}(c;\varXi),
\]
with $\hat X=\bigcup_i\hat X_i$ as in Lemma~\ref{lem:sfkernel}.
Here $\nu^{\rm out}_{c,X}$ is the product of the factors of $\nu_c$ for
the links inside the blocks off $X$ and for the pairs with both blocks off
$X$. The kernel $K_{X_i}$ is the integral of $\prod_{y\in X_i}f_yr_y
\prod_{z\in\hat X_i\setminus X_i}f_zs_z$ against the factors of $\nu_c$ for the
links inside $X_i$, the pairs from $X_i$ and the pairs $(z,\mu)$ with $z\in
\partial^-X_i$ and $z+e_\mu\in X_i$. It depends on the integration variable
of $\nu^{\rm out}_{c,X}$ only through the blocks at $\ell^\infty$ distance
one from $X_i$. No two kernels share a factor or an integration
variable; two kernels may share boundary arguments, the inside links of
a block between them, which the common outer integral integrates.
\item For $\kappa<\kappa_c$, uniformly in the outer variables,
\[
0\le K_{X_i}\le M^{8|X_i|}\exp\Bigl(-\lambda\max\Bigl\{\kappa^2|X_i|,
\frac{Q^{(i)}(c)}{C_*}\Bigr\}\Bigr),
\]
where $Q^{(i)}(c)$ is the sum of $\delta(c_P,I)^2>(16.003\kappa)^2$ over
the coarse plaquettes $P$ with $\emptyset\ne N(P)\cap\Pi(X)\subset\Pi(X_i)$.
\item With $N_\lambda=e^{-c_1(\lambda,1)}$, $K_{X_i}\le N_\lambda^{|X_i|}
e^{-a(\lambda,\kappa)|X_i|}$, where
\[
a(\lambda,\kappa)=\lambda\kappa^2-8\log M-c_1(\lambda,1),
\]
and $Z(c)\ge N_\lambda^{|T|}e^{-8\lambda Q_1(c)}$ for $\lambda\ge100$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Expand $\prod_y(f_yr_y+f_ys_y)$ and group the terms by $X=\{y:r_y\}$;
then apply Fubini to the nonnegative integrands. By
Lemma~\ref{lem:lfowned}(iii), $f_y$ and $r_y$ involve $\varXi_y$ and
$\varXi_{y+e_\mu}$, and $\nu^{y,\mu}_c$ involves $P_{y,\mu}$, $I_y$ and
$I_{y+e_\mu}$. By Lemma~\ref{lem:sfkernel}(ii) and~(iii), the factors
that involve a variable integrated by the kernel of $X_i$ are those of the
blocks of $\hat X_i$, and none of them involves a variable integrated by
the kernel of $X_j$, $j\ne i$. The measure of a pair into $X_i$ involves
its private links and the inside links of its two blocks, and a pair is
into or from at most one component.
(ii) The measures in $K_{X_i}$ have mass at most $M$ for each of the
$4|X_i|$ pairs from $X_i$ and the at most $4|X_i|$ pairs into it, and $h$
is a probability. The integrand is at most $e^{-\lambda Q_{\Pi(X_i)}}$
and vanishes unless every block of $X_i$ is rough. Then $Q_{\Pi(X_i)}>
\kappa^2|X_i|$, and every fine plaquette above $\kappa$ is owned by a rough
block. So for the $P$ counted in $Q^{(i)}$ the plaquettes above $\kappa$
in $N(P)$ lie in $\Pi(X_i)$, and Lemma~\ref{lem:lfcoarseenergy} gives
$Q^{(i)}(c)\le C_*Q_{\Pi(X_i)}$.
(iii) The first bound is (ii) with the definition of $a$; the second is
Theorem~\ref{thm:lfaction}(ii) with $U=R(c)$.
\end{proof}

The representation is exact, and every kernel carries $e^{-\lambda\kappa^2}$
per block, uniformly in its boundary values and in $c$. When the coarse
field is curved its kernel also carries $e^{-\lambda Q^{(i)}/C_*}$. The
small-field factor $\prod f_ys_y$, however, is not a product of local
factors once the outer variables are integrated. The comparison of a kernel
with the calm weight $S_{X_i}$, the same integral with $s_y$ in place of
$r_y$ on $X_i$, would give the relative activities $K_{X_i}/S_{X_i}$. It
fails where $S_{X_i}=0<K_{X_i}$, that is, where the boundary values admit
no calm completion; Theorem~\ref{thm:lfsuppression}(ii) bounds the ratio
only under its hypothesis.

\begin{theorem}\label{thm:lfkp}
Call two nonempty $\ell^\infty$-connected sets of blocks compatible when
their $\ell^\infty$ distance is at least two, and let $w$ be activities
with $|w(X)|\le e^{-9|X|}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The criterion of Koteck\'y and Preiss~\cite{KP86} holds with $a(X)=
|X|/10$. So $\log\sum\prod_iw(X_i)$, the sum over families of pairwise
compatible sets, is the absolutely convergent sum of the connected
clusters. The clusters incompatible with a given block contribute at most
$1/10$ in absolute value, and the logarithm is at most $|T|/10$ in modulus.
\item The rate of Theorem~\ref{thm:lfmarkov}(iii) satisfies $a(\lambda,
\kappa)\ge9$ for $\lambda\ge\max\{\lambda^*(\kappa),100\}$, with $\beta^*=
4\lambda^*$ given below.
\end{enumerate}
\begin{center}
\begin{tabular}{lll}
\hline
$\kappa$ & $\beta^*$ & $\lambda^*\kappa^2$\\
\hline
$0.08$ & $1.13125\cdot10^{6}$ & $1810$\\
$10^{-2}$ & $8.404\cdot10^{7}$ & $2101$\\
$10^{-4}$ & $1.0964\cdot10^{12}$ & $2741$\\
$10^{-8}$ & $1.604\cdot10^{20}$ & $4010$\\
\hline
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
(i) A connected set of $n$ blocks through a given block is recovered from
a walk of length $2(n-1)$ around a spanning tree, with $80$ neighbours at
each step, as in Corollary~\ref{cor:defectclusters}; so there are at most
$6400^{n-1}$. A set incompatible with $X$ contains one of the at most
$81|X|$ blocks within distance one of $X$. Hence
\[
\sum_{X'\not\sim X}|w(X')|e^{|X'|/10}\le81|X|\frac u{1-6400u},
\]
with $u=e^{-8.9}$. Since $8.9>\log7290=\log2+6\log3+\log5$, $u<1/7290$,
and the right side, which increases with $u$, is below $81|X|/(7290-6400)
<0.092|X|<|X|/10$. This is the hypothesis of the theorem of Koteck\'y and
Preiss, whose conclusion is the statement.

(ii) Write $L_p=\log p$. With its tail bounded geometrically, the series
$\log\frac{1+x}{1-x}=2\sum_{k\ge0}\frac{x^{2k+1}}{2k+1}$ at $x=\frac13$,
$\frac15$, $\frac19$ and $\frac1{99}$ gives $\log2$, $\log\frac32$,
$\log\frac54$ and $\log\frac{50}{49}$ to within $10^{-10}$, hence
\begin{gather*}
0.69314718<L_2<0.69314719,\\
1.09861228<L_3<1.09861229,\\
1.60943791<L_5<1.60943792,\\
1.94591014<L_7<1.94591015,
\end{gather*}
and $\log10=L_2+L_5$. By Lemma~\ref{lem:averagedensity}, $\log M<\log(2.4
\cdot10^4)=6L_2+L_3+3L_5$, and $\log1.957<\log1.96=2L_7-2L_5$. With
$\log14=L_2+L_7$ and $\log23040=9L_2+2L_3+L_5$, for $\lambda\ge100$
\[
8\log M+c_1(\lambda,1)\le K_0+67.5\log\lambda,
\]
where $K_0=67.5+700.5L_2+143L_3+67.5L_5+69L_7<953.06$. Put $t=\lambda
\kappa^2$. Then $a(\lambda,\kappa)\ge t-67.5\log t-K_0-67.5\log
\kappa^{-2}$, whose right side increases with $t$ for $t>67.5$. So $a\ge9$
for $\lambda\ge\max\{\lambda^*,100\}$ once $t^*=\lambda^*\kappa^2$
satisfies
\[
t^*-67.5\log t^*\ge962.06+67.5\log\kappa^{-2}.
\]
In the four rows of the table $\log\kappa^{-2}$ equals $4L_5-2L_2$,
$4\log10$, $8\log10$ and $16\log10$, and, by $\log(1+x)\le x$, $\log t^*$
is at most $\log1800+\frac1{180}$, $\log2100+\frac1{2100}$, $\log2744$ and
$\log4000+\frac1{400}$, with $1800=2^33^25^2$, $2100=2^2\cdot3\cdot5^2
\cdot7$, $2744=2^37^3$ and $4000=2^55^3$. With these bounds the left side
exceeds the right by more than $0.6$ in each row.
\end{proof}

Theorem~\ref{thm:lfkp} applies to the large fields once the small-field
part is in local form. Then each region costs its kernel divided by the
calm weight of the same region, and $a\ge9$ beats the entropy of connected
regions if that calm weight is at least $N_\lambda$ per block. This lower
bound on the calm weight with boundary values is not proved. It is the
small-field cluster expansion of item~(iv) of Sec.~\ref{ssec:remains}, and
it must have the relative and local form required by
Propositions~\ref{prop:formstability} and~\ref{prop:massgrowth} and
Lemma~\ref{lem:schur}.

\paragraph*{The small-field part.}
The rest of this subsection treats the factor $\prod f_ys_y$. It proves
three things. First, a kernel is at most $e^{-a_2|X|}$ times the
calm weight of its region whenever the boundary values admit a completion
that is calm at a smaller threshold $\kappa'$. Second, the large-field sum
is exactly the calm weight times a mean, under the calm law, of products of
these ratios, and the polymer sums of Theorem~\ref{thm:lfkp} bound it once
the ratios are small. Third, to leading order in $\lambda$ the logarithm of
the calm weight is $-\lambda$ times the Gaussian block-spin form, so that
the calm weight is a product of local factors to within $e^{\pm
o(\lambda)}$ only if this form does not couple distant coarse links; its
coefficient at two coarse links three blocks apart is a rational number
$(M_W)_{AB}$, which a computation not used in the proofs finds nonzero.
What remains open is stated at the end.

\emph{The calm weight.} Fix $X\ne\emptyset$ and the outer variables of
$K_X$. Let $\lambda_X$ be the measure of $K_X$, the product of $h$ on the
links inside the blocks of $X$ and of the measures $\nu^k_c$ of the pairs
$k\in\mathcal P_X$, of mass at most $M^{8|X|}$. The \emph{calm weight} is
\[
S_X=\int\prod_{y\in\hat X}f_ys_y\,d\lambda_X ,
\]
the integral of $K_X$ with $s_y$ in place of $r_y$ on $X$. A plaquette of
$\Pi(\hat X)$ is \emph{moved} if it contains a link of $\mathcal V_X$ and
\emph{fixed} otherwise; $Q^{\rm mov}_X$ and $Q^{\rm fix}_X$ are the sums of
$\delta(U_p,I)^2$ over the moved and the fixed plaquettes, and $Q^{\rm fix}
_X$ is a function of the outer variables. A \emph{completion} is a value of
$\mathcal V_X$ at which the averages of the pairs of $\mathcal P_X$ equal
$c$. Put
\begin{multline*}
c_2(\lambda,\eta)=24\log1.957+73\log14\\
+109.5\bigl(1+\log(15979(1+\eta^{-1})\lambda)\bigr).
\end{multline*}

\begin{theorem}\label{thm:sfcalm}
Let $G=\SU(2)$, $0<\kappa'<\kappa$, $\eta>0$, and $\lambda\ge100$ with
$\lambda(\kappa-\kappa')^2\ge1$. Suppose that the fixed plaquettes of
$\Pi(\hat X)$ are at most $\kappa$, which holds whenever $K_X>0$, and that
there is a completion $U^0$ with
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\delta(v_x,I)\le\frac14$ at every site of every pair of $\mathcal
P_X$;
\item $\delta(U^0_p,I)\le\kappa'$ for every moved plaquette.
\end{enumerate}
Then
\[
S_X\ge e^{-c_2(\lambda,\eta)|X|}e^{-\lambda Q^{\rm fix}_X}e^{-(1+\eta)
\lambda Q^{\rm mov}_X(U^0)},
\]
and
\begin{multline*}
\frac{K_X}{S_X}\le\exp\Bigl(-\bigl(\lambda\kappa^2-8\log M-c_2(\lambda,\eta)
\bigr)|X|\\
+(1+\eta)\lambda Q^{\rm mov}_X(U^0)\Bigr)\le e^{-a_2|X|},
\end{multline*}
where $a_2(\lambda,\kappa)=\lambda\kappa^2\bigl(1-216(1+\eta)\kappa'^2/
\kappa^2\bigr)-8\log M-c_2(\lambda,\eta)$.
\end{theorem}

\begin{proof}
Let $\rho^2=1/(15978.08(1+\eta^{-1})\lambda)$. Then $\rho\le7.92\cdot
10^{-4}$, and $90\rho\le0.712\lambda^{-1/2}<\kappa-\kappa'$. Let $L'$ be the
links of $\mathcal V_X$ other than the path links of the pairs of
$\mathcal P_X$, $17|X|+7|\mathcal P_X|\le73|X|$ in number, and $D$ the set
of $z\in G^{L'}$ with $d(z_e,U^0_e)\le\rho$ for every $e\in L'$. For $z\in
D$ and a pair $k$, each site $v_x$ of $k$ is $\ell^{-1}$ times a product
of at most two links of $L'$ and outer links, $\ell$ the path link. As in
the proof of Proposition~\ref{prop:calmfibre}, with $R=44\rho$ the sites lie
within $46\rho<0.043$ of their values at $U^0$, so $\delta(v_x,I)<\frac12$
by (a), the cut-off equals one, and the contraction argument of that proof
solves each path link in the ball of radius $R$ about its value at $U^0$.
This gives an injective map $\Gamma$ from $D$ into the completions, near
whose image the averages are smooth with $\lvert\det\partial_{d_k}V^\sharp
_k\rvert\le1.957^3$. The coarea form of $\nu^k_c$ stated
after~\eqref{eq:fibrevolume}, applied to each pair of $\mathcal P_X$ with
the inside links of its blocks given, shows that $\lambda_X$ restricted to
$\Gamma(D)$ is the image of $h^{\otimes L'}$ on $D$ divided by
$\prod_k\lvert\det\partial_{d_k}V^\sharp_k\rvert$. Hence
\[
\lambda_X\bigl(\Gamma(D)\bigr)\ge1.957^{-3|\mathcal P_X|}\Bigl(\frac{\rho^3}
{14}\Bigr)^{|L'|}\ge1.957^{-24|X|}\Bigl(\frac{\rho^3}{14}\Bigr)^{73|X|}.
\]
A plaquette has at most two path links, so on $\Gamma(D)$ each moved
plaquette moves by at most $90\rho$, as in that proof, and stays at most
$\kappa'+90\rho<\kappa$; the fixed ones are at most $\kappa$. Every block of
$\hat X$ is therefore calm on $\Gamma(D)$, and by
Lemma~\ref{lem:sfkernel}(iv),
\[
Q^{\rm mov}_X\le(1+\eta)Q^{\rm mov}_X(U^0)+(1+\eta^{-1})\,8100\rho^2\cdot
216|X| .
\]
So $S_X\ge e^{-g|X|}e^{-\lambda Q^{\rm fix}_X}e^{-(1+\eta)\lambda Q^{\rm
mov}_X(U^0)}$ with $g=24\log1.957+73\log14+219\log\rho^{-1}+(1+\eta^{-1})
1749600\lambda\rho^2$. With the chosen $\rho$ the last term is $109.5$
and $g\le c_2(\lambda,\eta)$, as $2\cdot216\cdot8100/219<15978.09$.

The integrand of $K_X$ is at most $e^{-\lambda Q^{\rm fix}_X}e^{-\lambda
Q^{\rm mov}_X}$ and vanishes unless every block of $X$ is rough. Then each
block of $X$ owns a plaquette above $\kappa$, these are distinct, and they
are moved by Lemma~\ref{lem:sfkernel}(iv), so $Q^{\rm mov}_X>\kappa^2|X|$.
With $\lambda_X$ of mass at most $M^{8|X|}$, $K_X\le M^{8|X|}e^{-\lambda
Q^{\rm fix}_X}e^{-\lambda\kappa^2|X|}$. Dividing gives the first bound, and
(b) with Lemma~\ref{lem:sfkernel}(iv) gives $Q^{\rm mov}_X(U^0)\le216
\kappa'^2|X|$.
\end{proof}

So the calm weight with given boundary values is at least $e^{-c_2}$ per
block, times the Gaussian factor of the completion, whenever the
boundary values admit a completion calm at $\kappa'$; the constant $c_2$
takes the place of $c_1$ because $K_X$ integrates up to $73$ rather than
$45$ links per block. With $\kappa'=\kappa/30$ and $\eta=1$,
$a_2=0.52\lambda\kappa^2-8\log M-c_2(\lambda,1)$, and $a_2\ge9$, the rate
that Theorem~\ref{thm:lfkp} needs, holds for $\lambda\ge\lambda^{**}(\kappa)$,
with $\beta^{**}=4\lambda^{**}$ as follows:
\begin{center}
\begin{tabular}{lll}
\hline
$\kappa$ & $\beta^{**}$ & $\lambda^{**}\kappa^2$\\
\hline
$0.08$ & $3.6625\cdot10^{6}$ & $5860$\\
$10^{-2}$ & $2.7064\cdot10^{8}$ & $6766$\\
$10^{-4}$ & $3.504\cdot10^{12}$ & $8760$\\
$10^{-8}$ & $5.0872\cdot10^{20}$ & $12718$\\
\hline
\end{tabular}
\end{center}
Indeed, as in the proof of Theorem~\ref{thm:lfkp}(ii), now with $2\cdot
15979<32000=2^85^3$, $8\log M+c_2(\lambda,1)\le K_2+109.5\log\lambda$ for
$\lambda\ge100$, where $K_2=109.5+997L_2+8L_3+304.5L_5+121L_7<1534.89$, and
$0.52t-109.5\log t$ increases for $t>211$. In the four rows, with $t=
\lambda^{**}\kappa^2$, $\log t$ is at most $\log5832+\frac7{1458}$,
$\log6750+\frac8{3375}$, $\log8750+\frac1{875}$ and $\log12600+
\frac{59}{6300}$, where $5832=2^33^6$, $6750=2\cdot3^35^3$, $8750=2\cdot
5^47$ and $12600=2^33^25^27$, and $0.52t-109.5\log t$ exceeds $1543.89+
109.5\log\kappa^{-2}$ by more than $0.14$.
At these couplings $\rho\le(\kappa-\kappa')/90$ and $\rho\le7.92\cdot10^{-4}$.
The same construction bounds the calm weight of the whole torus.

\begin{corollary}\label{cor:sfcoarse}
Let $G=\SU(2)$, $0<\kappa'<\kappa<\kappa_c$, $\eta>0$ and $\lambda\ge100$
with $\lambda(\kappa-\kappa')^2\ge1$, and let $Z_\emptyset(c)=\nu_c(\prod_y
f_ys_y)$ be the calm weight of $c$. If $\delta(c_P,I)\le\kappa'$ for every
coarse plaquette, then
\[
Z_\emptyset(c)\ge e^{-c_1(\lambda,\eta)|T|}e^{-4(1+\eta)\lambda Q_1(c)},
\]
in particular $Z_\emptyset(c)\ge N_\lambda^{|T|}e^{-8\lambda Q_1(c)}$. If
$\delta(c_P,I)>16.003\kappa$ for some $P$, then $Z_\emptyset(c)=0$.
\end{corollary}

\begin{proof}
The plaquettes of the regular field $R(c)$ are the $c_P$ and $I$. In the
proof of Theorem~\ref{thm:lfaction}(ii) with $U=R(c)$, $\rho\le(11520
\lambda)^{-1/2}$, so the plaquettes move by at most $90\rho<\kappa-\kappa'$
on $\Gamma(D)$, every block is calm there, and the bound of that proof holds
for $Z_\emptyset$. If $\delta(c_P,I)>16.003\kappa$, every field of $F_c$
has a plaquette above $\kappa$ by Lemma~\ref{lem:lfcoarseenergy}, so
$\prod_ys_y=0$ on $F_c$.
\end{proof}

So the class of coarse fields for which the calm weight can serve as a
reference lies between the fields with all coarse plaquettes at most
$\kappa'$ and those with all at most $16.003\kappa$. For $Z_\emptyset(c)>0$
let $\mu^\circ_c=Z_\emptyset(c)^{-1}\prod_yf_ys_y\,\nu_c$ be the calm law,
and for each $X$ and each value of its outer variables with $S_X>0$ let
$\rho_X=K_X/S_X$.

\begin{proposition}\label{prop:sfrelative}
Let $G=\SU(2)$, $\kappa>0$ and $Z_\emptyset(c)>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $Z(c)=Z_\emptyset(c)\,\varXi(c)+Z_\perp(c)$, where
\[
\varXi(c)=\sum_{X\subset T}\E_{\mu^\circ_c}\Bigl[\prod_i\rho_{X_i}\Bigr],
\]
the $X_i$ being the components of $X$, $\rho_{X_i}$ is defined
$\mu^\circ_c$-almost surely, and $Z_\perp(c)\ge0$ is the sum over $X$ of
the integrals of Theorem~\ref{thm:lfmarkov}(i), in the form of
Lemma~\ref{lem:sfkernel}(iii), restricted to the outer variables at which
some $S_{X_i}$ vanishes.
\item Suppose that for every nonempty $\ell^\infty$-connected $X$,
$\rho_X\le e^{-9|X|}$ holds $\mu^\circ_c$-almost surely. Then $\varXi(c)=
\E_{\mu^\circ_c}[e^{\varLambda}]$, where $\varLambda$ is the sum of the
connected clusters of the activities $\rho_X$ given by
Theorem~\ref{thm:lfkp}(i). Each cluster depends on the field only within
distance one of its support, the clusters incompatible with a given block
add up to at most $1/10$, $0\le\varLambda\le|T|/10$, and
\[
A_1(c)=-\log Z_\emptyset(c)-\log\E_{\mu^\circ_c}\bigl[e^{\varLambda}\bigr]
-\log\Bigl(1+\frac{Z_\perp(c)}{Z_\emptyset(c)\varXi(c)}\Bigr),
\]
with $0\le\log\E_{\mu^\circ_c}[e^{\varLambda}]\le|T|/10$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Fix $X$. The integrand $\prod_yf_ys_y$ of $Z_\emptyset$ factorises as
the integrand of $Z_X$ does in Lemma~\ref{lem:sfkernel}(iii), with
$s_y$ in place of $r_y$ on $X$, so by Fubini the law of the outer variables
of $X$ under $\mu^\circ_c$ is $Z_\emptyset^{-1}\varPhi_X\prod_iS_{X_i}\,
\nu^{\rm out}_{c,X}$, with $\varPhi_X$ the outer product. This law gives no
mass to $\{S_{X_i}=0\}$, and
\[
Z_X=\int\nu^{\rm out}_{c,X}\varPhi_X\prod_iK_{X_i}\bigl(\mathbf 1\{\text
{all }S_{X_i}>0\}+\mathbf 1\{\text{some }S_{X_i}=0\}\bigr).
\]
The first part is $Z_\emptyset\,\E_{\mu^\circ_c}[\prod_i\rho_{X_i}]$; sum
over $X$. (ii) For a field $U$ let $\rho_X(U)$ be $\rho_X$ at the outer
variables of $X$ in $U$. On a set of full $\mu^\circ_c$-measure all these
finitely many values are at most $e^{-9|X|}$, and there
$\sum_X\prod_i\rho_{X_i}(U)=e^{\varLambda(U)}$ by Theorem~\ref{thm:lfkp}(i),
with the stated bounds; $\varLambda\ge0$ because the sum contains the
empty family and $\rho\ge0$. The mean of $\prod_i\rho_{X_i}$ is the same
whether taken on the outer variables of $X$ or on the field, which gives
$\varXi=\E[e^\varLambda]$, and $A_1=-\log Z$.
\end{proof}

Theorem~\ref{thm:sfcalm} gives the hypothesis of (ii) at every field $U$
that is regular near $X$ and whose moved plaquettes are at most $\kappa'=
\kappa/30$, with $U$ itself as the completion. It does not give it at the
calm fields with a plaquette near $X$ between $\kappa'$ and $\kappa$, and
it says nothing about $Z_\perp$.

\begin{remark}\label{rem:sfshell}
The comparison of $K_X$ with $S_X$ needs a margin between the threshold of
the boundary values and that of the kernel, because a completion must stay
calm when it is moved by $90\rho$ and because its energy $Q^{\rm mov}_X$
must be small against $\kappa^2|X|$. For a calm field with plaquettes
near $X$ in the shell $(\kappa',\kappa]$, the moved energy of every
completion can be of order $216\kappa^2|X|$, and then the bound of
Theorem~\ref{thm:sfcalm} on $K_X/S_X$ exceeds one. Putting the blocks of
the shell into the large-field region removes them from the calm law, but
their kernels then carry only $e^{-\lambda\kappa'^2}$, and the comparison
moves to a smaller threshold $\kappa''<\kappa'$ with a new shell
$(\kappa'',\kappa']$. A bound on the calm law of the shell, uniform in $c$
and in the exterior, would end this regress; it is not proved.
\end{remark}

\begin{remark}\label{rem:sfscale}
The decoupling of $\log\E_{\mu^\circ_c}[e^\varLambda]$ in $c$ and the
bound on the shell both ask for decorrelation of the calm law. Its
structure is as follows. By Lemma~\ref{lem:sfkernel}(i), $\nu_c$ is
$\prod_yh(dI_y)$ times the pair kernels $\nu^{y,\mu}_c(dP_{y,\mu}\mid I_y,
I_{y+e_\mu})$, each supported on $\{V^\sharp_{y,\mu}=c_{y,\mu}\}$ with mass
the density of Lemma~\ref{lem:averagedensity} at $c_{y,\mu}$, a function of
$I_y$ and $I_{y+e_\mu}$. So $\mu^\circ_c$ is a Gibbs measure for the
variables $\varXi_y$ of the blocks, with the factors $f_ys_y$, which by
Lemma~\ref{lem:sfkernel}(i) couple $\varXi_y$ to $\varXi_{y+e_\nu}$, and the
pair kernels, which couple $I_y$ to $I_{y+e_\mu}$; all couplings have range
one. Large $\lambda$ does not make this a high-temperature system. In the
linearised law, the Gaussian measure proportional to $e^{-\lambda
Q(\varphi)}$ on an affine fibre $\{V(\varphi)=\gamma\}$ of real fields, the
conditional law of the variables of one block given the others is
Gaussian with a mean that is an affine function of the others independent
of $\lambda$, and a covariance equal to $\lambda^{-1}$ times a matrix
independent of $\lambda$. Hence the interdependence coefficients of
Dobrushin's condition for the Wasserstein distance, which for Gaussian laws
with equal covariances are the norms of the derivatives of these means,
do not depend on $\lambda$. Theorem~\ref{thm:chartdecay}(iii) has the same
scaling: for functions $\lambda g_1$ and $\lambda g_2$ with $g_1$, $g_2$ as
there, it gives $c_9\lambda|X_1||X_2|e^{-\alpha_Gd(X_1,X_2)}$, which is
below one only for $d(X_1,X_2)\ge\alpha_G^{-1}\log(c_9\lambda|X_1||X_2|)$;
the logarithm of a calm weight is of this form to leading order, by
Theorem~\ref{thm:sfgauss} below. The input that (ii) of
Proposition~\ref{prop:sfrelative} needs for locality in $c$ is the decay of
the truncated correlations of all orders of the cluster terms of
$\varLambda$ under $\mu^\circ_c$, for every $c$ in the class of
Corollary~\ref{cor:sfcoarse}, the analogue for the calm law of the
differences of order three and more in Remark~\ref{rem:labelcovopen}.
Theorem~\ref{thm:chartdecay}, \eqref{eq:layerbound} and
Theorem~\ref{thm:layerbound} give covariances of order two only.
\end{remark}

\emph{The Gaussian part of the calm weight.} Let $W$ be a finite set of
blocks and fix every link off $A_W$ to $I$. With the notation of
Sec.~\ref{ssec:largefields}, let $F_c$ be the fibre of $c=(c_k)_{k\in
W\times\{0,\dots,3\}}$, $\nu_c$ its measure, $Q_W$ the sum over the $n_P$
plaquettes that contain a link of $A_W$, and
\[
Z^\circ_W(c)=\int\prod_p\mathbf 1\{\delta(U_p,I)\le\kappa\}\,e^{-\lambda
Q_W}\,d\nu_c ,
\]
the product over the same $n_P$ plaquettes, the calm weight of $W$. For
real $\gamma\in\R^{W\times\{0,\dots,3\}}$ let
\[
q_W(\gamma)=\min\Bigl\{\sum_p(d\varphi)_p^2:\varphi\in\R^{A_W},\ V_k
(\varphi)=\gamma_k\ \text{for all }k\Bigr\},
\]
with $\varphi=0$ off $A_W$ and $V_k$ the linear average of
Definition~\ref{def:blockgauge}. The constraints are onto, since the path
link of $k$ enters $V_k$ alone, with coefficient $\frac18$, and
Theorem~\ref{thm:blockgap} makes $\sum_p(d\varphi)_p^2$ positive definite on
$\{V(\varphi)=0\}$, so $q_W(\gamma)=\gamma^{\rm T}M_W\gamma$ for a positive
semidefinite matrix $M_W$. For $\g$-valued $w$, $\sum_aq_W(w^a)$ over the
components in an orthonormal basis of $\g$ is the form $S_W$ of
Sec.~\ref{ssec:relstep}, the minimum of the fine Hessian at given averages,
when $W$ is a box.

\begin{theorem}\label{thm:sfgauss}
Let $G=\SU(2)$, $\kappa>0$, $W=\{0,e_0,2e_0,3e_0\}$, $A=(0,1)$ and
$B=(3e_0,1)$, $\tau\in\g$ with $\lVert\tau\rVert=1$, and for $\varepsilon>0$
and $s,t\in\{0,1\}$ let $c^{st}_\varepsilon$ equal $e^{\varepsilon s\tau}$
on $A$, $e^{\varepsilon t\tau}$ on $B$ and $I$ on the other coarse links of
$W$. Write $\Delta F=\sum_{s,t}(-1)^{s+t}F(c^{st}_\varepsilon)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $(M_W)_{AB}$ is a rational number.
\item There is $\varepsilon_0>0$ such that for $0<\varepsilon\le
\varepsilon_0$
\[
\liminf_{\lambda\to\infty}\frac1\lambda\bigl\lvert\Delta\log Z^\circ_W
\bigr\rvert\ge\varepsilon^2\lvert(M_W)_{AB}\rvert .
\]
\item For such $\varepsilon$ there is $\lambda_0$ such that for $\lambda\ge
\lambda_0$ and every family of real functions $\phi_j$ on $G^{W\times
\{0,\dots,3\}}$, each of which does not depend on $c_A$ or does not depend
on $c_B$,
\[
\max_{s,t}\Bigl\lvert\log Z^\circ_W(c^{st}_\varepsilon)-\sum_j\phi_j
(c^{st}_\varepsilon)\Bigr\rvert\ge\frac{\lambda\varepsilon^2\lvert(M_W)_{AB}
\rvert}{5}.
\]
In particular, if $(M_W)_{AB}$ is not zero and $\lambda$ exceeds
$\max\{\lambda_0,2/(\varepsilon^2|(M_W)_{AB}|)\}$, then at these four
coarse fields $Z^\circ_W$ is not of the form
\[
\prod_{y\in W}\phi_y(c)\sum\prod_iw(X_i),
\]
with $\phi_y>0$ a function of the $c_{y',\mu}$
with $\ell^\infty(y',y)\le1$ and activities $|w(X)|\le e^{-9|X|}$ on the
connected subsets of $W$, compatible as in Theorem~\ref{thm:lfkp}.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The minimiser of $q_W(\gamma)$ solves the linear system of its
Lagrange conditions, which has $196$ unknowns, $16$ multipliers and the
$605$ plaquettes, and $(M_W)_{AB}=\varphi_A^{\rm T}G\varphi_B$ with
$\varphi_k$ the minimiser for $\gamma=e_k$ and $G$ the matrix of
$\sum_p(d\varphi)_p^2$. The system has rational coefficients and a unique
solution, so $\varphi_A$, $\varphi_B$ and $(M_W)_{AB}$ are rational.

(ii) All constants $C$ below depend on $W$ only. \emph{Two-sided bounds.}
Since $\nu_c(F_c)\le M^{4|W|}$, $Z^\circ_W(c)\le M^{16}e^{-\lambda
q(c)}$ with $q(c)=\inf_{F_c}Q_W$. If $U\in F_c$ is regular with all $n_P$
plaquettes at most $\kappa-90\rho$, $\rho\le9.32\cdot10^{-4}$, the
construction of the proof of Proposition~\ref{prop:everyfibre} gives
\[
Z^\circ_W(c)\ge1.957^{-48}\Bigl(\frac{\rho^3}{14}\Bigr)^{180}e^{-\lambda
((1+\eta)Q_W(U)+(1+\eta^{-1})8100\rho^2n_P)} .
\]
Take $\eta=\lambda^{-1/2}$ and $\rho=\lambda^{-1}$. Then
\[
q(c)\le\liminf_{\lambda\to\infty}\frac{-\log Z^\circ_W(c)}\lambda\le
\limsup_{\lambda\to\infty}\frac{-\log Z^\circ_W(c)}\lambda\le Q_W(U).
\]
\emph{Expansion of $q$.} Write fields near $I$ as $U=e^X$, $X\in\g^{A_W}$,
$|X|=\max_e\lVert X_e\rVert$, and let $\gamma^{st}=(s\,\delta_{kA}+t\,
\delta_{kB})_k\tau$, so that $c^{st}_\varepsilon=e^{\varepsilon\gamma^{st}}$
and the form $q^{\rm lin}(\gamma)=\sum_aq_W(\gamma^a)$ has $q^{\rm lin}
(\gamma^{st})=s(M_W)_{AA}+2st(M_W)_{AB}+t(M_W)_{BB}$. Near $I$ every cut-off
equals one and $V^\sharp$ and $Q_W$ are real analytic. By the formula for
the derivative in Lemma~\ref{lem:smallframes}(iv) at $U=I$, and by the
Baker--Campbell--Hausdorff formula with $\delta(e^Y,I)^2=\lVert Y\rVert^2+
O(\lVert Y\rVert^4)$,
\[
\log V^\sharp_k(e^X)=V_k(X)+O(|X|^2),
\]
\[
Q_W(e^X)=\sum_p\lVert(dX)_p\rVert^2+O(|X|^3).
\]
The path link $d_k$ enters $V^\sharp_k$ alone, with derivative $\frac18$
at $I$, so the implicit function theorem solves $V^\sharp(e^X)=c$ for the
path links near $I$. \emph{Upper bound.} Let $X^*$ be the minimiser of
$q^{\rm lin}(\varepsilon\gamma^{st})$, $|X^*|\le C\varepsilon$, and change
its path links by $O(\varepsilon^2)$ so that $U_\varepsilon=e^X\in F_c$,
$c=c^{st}_\varepsilon$. Then $Q_W(U_\varepsilon)\le\varepsilon^2q^{\rm lin}
(\gamma^{st})+C\varepsilon^3$, $U_\varepsilon$ is regular, and its
plaquettes are at most $C\varepsilon$. \emph{Lower bound.} Let $U\in F_c$
with $Q_W(U)\le q(c)+\varepsilon^3\le C\varepsilon^2$. Every plaquette with
a vertex in a block of $W^+$ is one of the $n_P$, at most $C\varepsilon$, or
consists of links off $A_W$ and equals $I$. For $\varepsilon$ small
Lemma~\ref{lem:smallframes}(i) puts the active links inside the blocks
within $C\varepsilon$ of $I$ and the links leaving $B(y)$ in the direction
$\mu$ within $C\varepsilon$ of the path link $v$, and by (iv) of that
lemma $c_k=ve^{N}$ with $\lVert N\rVert\le C\varepsilon$, so $v$ is within
$C\varepsilon$ of $I$. By Lemma~\ref{lem:logbound}, $U=e^X$ with $|X|\le
C\varepsilon$. Then $V(X)=\varepsilon\gamma^{st}+R$ with $|R|\le C
\varepsilon^2$, and since $q^{\rm lin}(a+b)\ge q^{\rm lin}(a)+2\langle a,
(M_W\otimes1)b\rangle$,
\[
Q_W(U)\ge q^{\rm lin}(\varepsilon\gamma^{st}+R)-C\varepsilon^3\ge
\varepsilon^2q^{\rm lin}(\gamma^{st})-C\varepsilon^3 .
\]
So $|q(c^{st}_\varepsilon)-\varepsilon^2q^{\rm lin}(\gamma^{st})|\le C
\varepsilon^3$, and for $\varepsilon\le\varepsilon_1$, where $\varepsilon_1$ depends on
$\kappa$ and $W$, the field $U_\varepsilon$ is admissible in the two-sided
bound.
Hence every limit point of $-\lambda^{-1}\Delta\log Z^\circ_W$ lies within
$4C\varepsilon^3$ of $\Delta(\varepsilon^2q^{\rm lin})=2\varepsilon^2(M_W)
_{AB}$, and $\varepsilon_0=\min\{\varepsilon_1,|(M_W)_{AB}|/(4C)\}$ gives
(ii) if $(M_W)_{AB}\ne0$; otherwise (ii) holds with $\varepsilon_0=
\varepsilon_1$, its right side being zero.

(iii) $\Delta\phi_j=0$ for every $j$, since a function that does not depend
on $c_A$ takes the same value at $c^{1t}$ and $c^{0t}$, and likewise for
$c_B$. So $\lvert\Delta\log Z^\circ_W\rvert=\lvert\Delta E\rvert\le4\max
\lvert E\rvert$ for the difference $E$, and by (ii) $\lvert\Delta\log
Z^\circ_W\rvert\ge\frac45\lambda\varepsilon^2|(M_W)_{AB}|$ for $\lambda\ge
\lambda_0$. A factor $\phi_y$ that depends on $c_A$ and on $c_B$ would have
$\ell^\infty(y,0)\le1$ and $\ell^\infty(y,3e_0)\le1$, which is impossible.
The proof of Theorem~\ref{thm:lfkp}(i) applies to the connected subsets of
$W$ and bounds the logarithm of the polymer sum by $|W|/10$ in modulus;
$Z^\circ_W>0$ by the lower bound. A representation of this form would
therefore give $\lambda\varepsilon^2|(M_W)_{AB}|/5\le2/5$, that is,
$\lambda\le2/(\varepsilon^2|(M_W)_{AB}|)$.
\end{proof}

\begin{remark}[a computation, not used by any result]\label{rem:sfgaussvalue}
Solving the system of the proof of Theorem~\ref{thm:sfgauss}(i) in exact
rational arithmetic gives $(M_W)_{AB}=-0.035264626\ldots$, so that the
hypothesis $(M_W)_{AB}\ne0$ of the last assertion of
Theorem~\ref{thm:sfgauss}(iii) holds by this computation; no proof in
this paper uses it, and no hand proof of $(M_W)_{AB}\ne0$ is given. For the
rows $W_n=\{0,\dots,(n-1)e_0\}$ and the end links $A=(0,1)$, $B=((n-1)e_0,
1)$, the same computation gives $(M_{W_n})_{AA}=20.0796\ldots$ for $n\ge4$
and
\begin{center}
\begin{tabular}{lllllll}
\hline
$n$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\hline
$10^{n-2}(M_{W_n})_{AB}$ & $-3.32$ & $3.35$ & $-3.53$ & $3.88$
& $-4.47$ & $5.40$\\
\hline
\end{tabular}
\end{center}
so in this computation the coupling decays by a factor between $8$ and
$10$ per block and does not vanish.
\end{remark}

By the argument of Theorem~\ref{thm:sfgauss}, a product of factors of
finite range $r$ reproduces the calm weight of $W_n$, $n-1>2r$, only up to
an error of order $\lambda\varepsilon^2|(M_{W_n})_{AB}|$. To leading order in
$\lambda$ the calm weight is $e^{-\lambda q}$ with $q$ the Gaussian
block-spin form, whose kernel decays at a rate independent of $\lambda$
with amplitude proportional to $\lambda$. A local expansion of the
small-field part therefore has to keep this form and expand around it, as
the Gaussian small-field expansion of Ba{\l}aban does; a product of
factors of range one times a polymer sum with activities $e^{-9|X|}$,
which is the form (H1) below asks for, fails for the calm weight of $W$
at every $\lambda>\max\{\lambda_0,2/(\varepsilon^2|(M_W)_{AB}|)\}$ when
$(M_W)_{AB}\ne0$, by Theorem~\ref{thm:sfgauss}(iii).

So the small-field part of one step stands as follows. The kernels are
local, with the second layer $\partial^=X$ (Lemma~\ref{lem:sfkernel}). The calm weight of a region with boundary
values is at least $e^{-c_2}$ per block times the Gaussian factor of a
completion calm at $\kappa'$, and the relative activity is then at most
$e^{-a_2|X|}$ (Theorem~\ref{thm:sfcalm}). The large-field sum is exactly
$Z_\emptyset\varXi+Z_\perp$, and under the uniform bound on the relative
activities the large fields change $A_1$ by at most $|T|/10$
(Proposition~\ref{prop:sfrelative}). Not proved are that bound at calm
fields with plaquettes in the shell $(\kappa',\kappa]$
(Remark~\ref{rem:sfshell}), a bound on $Z_\perp$, and the locality of
$-\log Z_\emptyset(c)$ and of $\log\E_{\mu^\circ_c}[e^\varLambda]$ in $c$.
For the first of these the form of the answer is fixed by
Theorem~\ref{thm:sfgauss}: to leading order it is the Gaussian block-spin
form with amplitude $\lambda$, and, if $(M_W)_{AB}\ne0$, no product of
local factors.

\paragraph*{Locality, the shell and the remainder.}
The three questions left open above are taken up in turn. For the locality
of the calm weight, the form $e^{-\lambda q^{\rm lin}(\log c)}$ times a
polymer sum with local activities is impossible at $\lambda>0.548$, because
the calm weight is invariant under coarse gauge transformations and the
Gaussian block-spin form of $\log c$ is not; the linearised propagator with
the block-spin constraint decays at an explicit rate, which is the input that
an expansion around a gauge-invariant leading term would use. For the shell,
in the linearisation of the model the relative activities are not bounded
under the calm law, at any $\lambda$ and $\kappa$, and for $\SU(2)$ they
are not bounded at any $\lambda$ and $\kappa\le10^{-8}$. For the remainder,
$Z_\perp(I)>0$ for $\SU(2)$ at every $\lambda$ and every $\kappa\le
10^{-8}$, and $Z_\perp$ is bounded in the mean over $c$ by the probability
of a rough block.

For a gauge field $g\in G^T$ on the coarse torus put $(c^g)_{y,\mu}=g_y
c_{y,\mu}g_{y+e_\mu}^{-1}$. The \emph{Gaussian block-spin form of the torus}
is $q_T(\gamma)=\min\{Q(\varphi):V(\varphi)=\gamma\}$ for real $\gamma$ on
the coarse links, the minimum over real fields on the active links of
$\Lambda_L$; for $\g$-valued $w$ put $q^{\rm lin}(w)=\sum_aq_T(w^a)$, with
the components in the orthonormal basis $\tau_a=i\sigma_a/\sqrt2$ of
$\mathfrak{su}(2)$. As for $q_W$, $q_T$ is a positive semidefinite quadratic
form, by Theorem~\ref{thm:blockgap} on the periodic lattice.

\begin{lemma}\label{lem:sfgaugeinv}
Let $G=\SU(2)$, $\kappa>0$ and $g\in G^T$. Then $Z(c^g)=Z(c)$ and
$Z_\emptyset(c^g)=Z_\emptyset(c)$ for every $c$, and $q_T(\gamma+d\chi)=
q_T(\gamma)$ for real $\gamma$ and $\chi$, where $(d\chi)_{y,\mu}=\chi_y-
\chi_{y+e_\mu}$.
\end{lemma}

\begin{proof}
Let $\Phi$ be the fine gauge transformation equal to $g_y$ at every site of
$B(y)$. It fixes the tree links, so it preserves the tree gauge, and it
preserves $Q$, every indicator $s_y$ and $r_y$, and product Haar measure.
The cut-off average is covariant (Theorem~\ref{thm:cutoff}), so $\Phi$ maps
$F_c$ onto $F_{c^g}$. In the proof of Lemma~\ref{lem:averagedensity} for the
pair $(y,\mu)$, $\Phi$ replaces the path link $\ell_0$ by $g_y\ell_0
g_{y+e_\mu}^{-1}$, the links inside $B(y)$ by their conjugates by $g_y$ and
those of $B(y+e_\mu)$ by their conjugates by $g_{y+e_\mu}$, so every site
$v_x$ is conjugated by $g_{y+e_\mu}$. The regions $R_0$, $R_1$, $R_2$, which
are defined by the norms $\delta(v_x,I)$, are therefore preserved, the
coordinates $h_a$ are conjugated, which preserves Haar measure, and the
derivative of $V^\sharp$ is conjugated by $\operatorname{Ad}(g_y)$, so
$\lvert\det DV^\sharp\rvert$ is unchanged. Hence the image of $\nu_c$ under
$\Phi$ is $\nu_{c^g}$, and $Z=\nu_c(e^{-\lambda Q})$ and $Z_\emptyset=\nu_c(
\prod_yf_ys_y)$ are invariant. For $q_T$, Lemma~\ref{lem:blocktree}(ii) with
$h$ equal to $\chi_y$ on $B(y)$ maps $\{V=\gamma\}$ onto $\{V=\gamma+d\chi\}$
and preserves $Q$.
\end{proof}

\begin{theorem}\label{thm:sfgaugeobst}
Let $G=\SU(2)$, $\lambda>0$, $\kappa>0$, and let $F$ be $Z$ or $Z_\emptyset$.
Let $y$ be a block, $z=y+e_0$, $0<\phi\le\pi/2$, and let $g_y=\exp(\sqrt2
\phi\tau_1)$, $g_z=\exp(\sqrt2\phi\tau_2)$ and $g_w=I$ otherwise. Suppose that
at $c=I$ and at $c=I^g$
\[
F(c)=e^{-\lambda q^{\rm lin}(\log c)-E|T|}\prod_y\phi_y(c)\sum\prod_iw(X_i;c),
\]
where $\log$ is the principal logarithm on each coarse link, $E$ is a
constant, each $\phi_y>0$ is invariant under coarse gauge transformations,
and the sum runs over the families of pairwise compatible connected sets as
in Theorem~\ref{thm:lfkp}, with activities $|w(X;c)|\le e^{-9|X|}$ that
depend on $c$ only through the $c_{w',\mu}$ with $\ell^\infty(w',X)\le1$.
Then
$\lambda\le8.1/|\eta(\phi)|^2\le4.05/\sin^4\phi$, where $\cos\psi=\cos^2\phi$,
$0<\psi\le\pi/2$, and
\[
|\eta(\phi)|^2=4\Bigl(\frac{\psi\sin\phi\cos\phi}{\sin\psi}-\phi\Bigr)^2
+\frac{2\psi^2\sin^4\phi}{\sin^2\psi}.
\] At $\phi=\pi/2$,
$|\eta|^2=3\pi^2/2$ and $\lambda\le5.4/\pi^2<0.5472$. The field $I^g$ is
flat, $\delta((I^g)_P,I)=0$ for every coarse plaquette, and its links have
$\delta(c_k,I)\le2\sin\phi$.
\end{theorem}

\begin{proof}
Write $g_y=a+b\cdot i\sigma$ as unit quaternions. The links of $c=I^g$ are
$g_y$ on $(y,\mu)$, $\mu\ne0$, and $g_y^{-1}$ on $(y-e_\mu,\mu)$; $g_z$
on $(z,\mu)$ and $g_z^{-1}$ on $(z-e_\mu,\mu)$, $\mu\ne0$; $g_z$ on
$(z,0)$, $g_y^{-1}$ on $(y-e_0,0)$, and $g_yg_z^{-1}$ on $k=(y,0)$; $I$
elsewhere. Their bases form the set $S$ of the nine blocks $y-e_0$, $y$, $z$,
$y-e_\mu$ and $z-e_\mu$ ($\mu=1,2,3$). With $\chi$ equal to $\log g_y=\sqrt2\phi\tau_1$
at $y$, $\log g_z=\sqrt2\phi\tau_2$ at $z$ and $0$ elsewhere,
$\log(I^g)=d\chi+\eta\,\delta_k$ with $\eta=\log(g_yg_z^{-1})-\chi_y+\chi_z$.
The quaternion of $g_yg_z^{-1}$ is $\cos^2\phi+(\sin\phi\cos\phi,-\sin\phi
\cos\phi,\sin^2\phi)\cdot i\sigma$, whose principal logarithm is $\sqrt2\psi$
times the unit vector of its vector part, in the coordinates of the
$\tau_a$; this gives $|\eta|^2$, and at $\phi=\pi/2$, $g_y=i\sigma_1$,
$g_z=i\sigma_2$, $g_yg_z^{-1}=i\sigma_3$ and $\eta=\frac\pi{\sqrt2}(-\tau_1+
\tau_2+\tau_3)$. As $\psi\ge\sin\psi$, the second term of $|\eta|^2$ is at
least $2\sin^4\phi$; and $5.4/\pi^2<0.5472$ since $\pi^2>9.8696$. By Lemma~\ref{lem:sfgaugeinv} and since $q^{\rm lin}$ is a
sum of positive semidefinite forms, $q^{\rm lin}(\log I^g)=q^{\rm lin}(\eta
\delta_k)$. By the proof of Proposition~\ref{prop:effective}(i), which
applies on the torus, $q_T\ge Q_1$, and $\delta_k$ lies in six coarse
plaquettes, so $q^{\rm lin}(\eta\delta_k)\ge6|\eta|^2$.

By Lemma~\ref{lem:sfgaugeinv}, $F(I^g)=F(I)$, and the $\phi_y$ and $E$
cancel, so $\lambda q^{\rm lin}(\eta\delta_k)=\log\Sigma(I^g)-\log
\Sigma(I)$ with $\Sigma$ the polymer sum. By Theorem~\ref{thm:lfkp}(i),
$\log\Sigma$ is the sum of the connected clusters, a cluster depends on $c$
only through the links with base within distance one of its support, and the
clusters incompatible with a given block add up to at most $\frac1{10}$ in
modulus. A cluster whose support does not meet the set $N_1(S)$ of blocks
within distance one of $S$ takes the same value at $I$ and $I^g$; a cluster
that meets it is incompatible with a block of $N_1(S)$. Count $N_1(S)$ by the
level $a$ of a block $w=y+ae_0+s$, $s$ spatial. The blocks of $S$ have $s=0$
at level $-1$ and $s\in D=\{0,-e_1,-e_2,-e_3\}$ at levels $0$ and $1$, and
the spatial points within distance one of $D$ are the $27$ points of
$\{-1,0,1\}^3$ and the $3\cdot9$ points with one coordinate $-2$ and the
others in $\{-1,0,1\}$. So level $-2$ contributes the $27$ points within
distance one of $s=0$, each of the levels $-1$, $0$, $1$, $2$ contributes
$54$, and $|N_1(S)|\le27+4\cdot54=243$. Hence $6\lambda|\eta|^2\le2\cdot243/10=48.6$. The
plaquettes of $I^g$ are conjugates of those of $I$, and $\delta(g_yg_z^{-1},
I)=2\sin\phi$ is the largest link.
\end{proof}

The following values are evaluations of the closed form for $|\eta(\phi)|^2$,
rounded to the digits shown, those of the last column upwards. The
conclusions below use only the row $\phi=\pi/2$, whose entries are exact,
and the bound $4.05/\sin^4\phi$.
\begin{center}
\begin{tabular}{llll}
\hline
$\phi$ & $|\eta(\phi)|^2$ & $\max_k\delta(c_k,I)$ & $\lambda\le$\\
\hline
$\pi/2$ & $14.8044$ & $2$ & $0.5472$\\
$0.5$ & $0.13191$ & $0.9589$ & $61.41$\\
$0.1$ & $2.0044\cdot10^{-4}$ & $0.1997$ & $4.0411\cdot10^4$\\
$0.05$ & $1.2507\cdot10^{-5}$ & $0.09996$ & $6.4765\cdot10^5$\\
\hline
\end{tabular}
\end{center}
So at every $\kappa$ the representation fails for $\lambda>0.5472$ at a flat
coarse field, and, among coarse fields with links within $0.1$ of $I$, for
$\lambda>6.5\cdot10^5$: at $\phi=0.05$ the links are within $2\sin\phi<0.1$
of $I$, and $\sin\phi>\phi-\phi^3/6>0.04997$, so $\lambda\le4.05/
0.04997^4<6.5\cdot10^5$. This is below $\lambda^{**}(0.08)<9.16\cdot10^5$.
The defect is the failure of $\log$ to intertwine the coarse gauge action:
$q^{\rm lin}(\log c)$ is invariant only under gauge transformations that
commute with $c$. A representation of the required kind needs a leading term
invariant under the coarse gauge group, such as $\lambda S_1(c)$ with $S_1(c)
=\inf_{F_c}Q$; by Theorem~\ref{thm:sfgauss} it is not local if $(M_W)_{AB}
\ne0$, and its Hessian
at $c=I$ is $2\lambda$ times the form $q^{\rm lin}$. Whether
$Z_\emptyset(c)e^{\lambda S_1(c)}$, or the same with another invariant form
of this Hessian, is a polymer sum with local activities is not decided here.

\emph{The block-spin propagator.} The expansion of such a form around a
minimiser uses the propagator of the fine field with the block-spin
constraint. In the linearisation it decays at a rate that the following
theorem makes explicit. For a pair $k=(y,\mu)$ label its eight private links
by $a\in\{0,1\}^3$, the offsets in the three directions $\nu\ne\mu$, and for
$w\in\{0,1\}^3\setminus\{0\}$ put $\xi_{k,w}=8^{-1/2}\sum_a(-1)^{a\cdot w}
\varphi_{k,a}$. By Lemma~\ref{lem:blocktree}(iii), on $\{V=0\}$ the mean of
the eight is $m_k=-\frac1{16}(S^\mu_y+S^\mu_{y+e_\mu})$, so
\[
\varphi_{k,a}=8^{-1/2}\sum_w(-1)^{a\cdot w}\xi_{k,w}+m_k ,
\]
and the coordinates $v=(\varphi_e)_{e\text{ inside}}\oplus(\xi_{k,w})$,
with $17$ inside links and $28$ Walsh coordinates per block, define a linear
bijection $P:v\mapsto\varphi$ onto $\{V=0\}$. Let $H$ be the matrix of
$v\mapsto Q(Pv)$, and for a coordinate, a fine link or a coarse link let
its block be the block of its base. Write $d(\cdot,\cdot)$ for the
$\ell^\infty$ distance of the blocks on the coarse torus. Let $L_0$ map
$\gamma$ to the field equal to $\gamma_k$ on the eight private links of $k$
and to zero elsewhere, as in Proposition~\ref{prop:effective}(ii), and let
$A$ and $B$ be the matrices of $Q(L_0\gamma)=\gamma^{\rm T}A\gamma$ and of the
cross term, so that $Q(L_0\gamma+Pv)=\gamma^{\rm T}A\gamma+2\gamma^{\rm T}Bv
+v^{\rm T}Hv$.

\begin{theorem}\label{thm:sfprop}
On the periodic lattice of side $L\ge32$ let
\[
\bar S=168+42\sqrt2,\qquad\bar b=168+336\sqrt2,\qquad p_1=\frac7{2\sqrt2}+
\frac78,
\]
so that $\bar S<227.40$ and $\bar b<643.18$, and for $\alpha>0$ let
$c_\alpha=\frac1{52}-(\cosh3\alpha-1)\bar S$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $H_{ij}=0$ for $d(i,j)\ge4$, the sum $\sum_j|H_{ij}|$ is at most $\bar
S$ for every $i$, and $v^{\rm T}Hv\ge\frac1{52}|v|^2$ for every $v$.
\item If $0<\alpha\le\frac1{250}$, then $c_\alpha>0$ and $|(H^{-1})_{ij}|\le
c_\alpha^{-1}e^{-\alpha d(i,j)}$ for all coordinates $i$ and $j$.
\item For real $\gamma$ the Gaussian probability measure proportional to
$e^{-\lambda Q(\varphi)}$ on the affine space $\{V(\varphi)=\gamma\}$ of fields
in the tree gauge has as mean the minimiser $\varphi^*(\gamma)=L_0\gamma-
PH^{-1}B^{\rm T}\gamma$ of $q_T(\gamma)$ and as covariance $C=(2\lambda)^{-1}
PH^{-1}P^{\rm T}$, and for $0<\alpha\le\frac1{250}$
\[
|C_{ee'}|\le\frac{e^{2\alpha}p_1^2}{2\lambda c_\alpha}e^{-\alpha d(e,e')}.
\]
\item $q_T(\gamma)=\gamma^{\rm T}M\gamma$ with $M=A-BH^{-1}B^{\rm T}$; the
rows of $A$ and $B$ have $\ell^1$ norms at most $192$ and $\bar b$,
$A_{kk'}=0$ for $d(k,k')\ge2$ and $B_{ki}=0$ for $d(k,i)\ge3$; and for
$d(k,k')\ge2$ and $0<\alpha\le\frac1{250}$, $|M_{kk'}|\le e^{4\alpha}\bar b^2
c_\alpha^{-1}e^{-\alpha d(k,k')}$.
\end{enumerate}
At $\alpha=\frac1{500}$, $c_\alpha>0.0151$, and the three constants are
below $66.3$, $746.2/(2\lambda)$ and $2.762\cdot10^7$.
\end{theorem}

\begin{proof}
(i) Write $e_i$ for the coordinate vectors of $v$. For an inside link
$e=(x,\mu)$ of $B(b)$ the coordinate enters only $S^\mu_b$, so by the
formula for $m_k$ the field $Pe_e$ is $1$ on $e$ and $-\frac1{16}$ on the
eight private links of each of the pairs $(b,\mu)$ and $(b-e_\mu,\mu)$; its
$\ell^1$ norm is $2$. For a Walsh coordinate $\xi_{k,w}$, $k=(b,\mu)$, the
field is $\pm8^{-1/2}$ on the eight private links of $k$, of $\ell^1$ norm
$2\sqrt2$. In both cases the links have base in $b$ or $b-e_\mu$. A row of
$P$ at an inside link has the single entry $1$; at a private link of a pair
$(b,\mu)$ it has $7$ Walsh entries $\pm8^{-1/2}$ and the $2(8-2^\mu)$ active
links of $S^\mu_b$ and $S^\mu_{b+e_\mu}$ with $-\frac1{16}$, so its $\ell^1$
norm is at most $p_1$, the value at $\mu=0$. A plaquette has four links and
a link lies in six plaquettes, so $\sum_p|(dPe_i)_p|\le6\cdot2\sqrt2$ and
$\sum_j|(dPe_j)_p|\le\sum_{l\in p}\sum_j|P_{lj}|\le4p_1$. As $H_{ij}=
\sum_p(dPe_i)_p(dPe_j)_p$,
\[
\sum_j|H_{ij}|\le\sum_p|(dPe_i)_p|\sum_j|(dPe_j)_p|\le48\sqrt2\,p_1=\bar S .
\]
If $H_{ij}\ne0$, a plaquette contains a link of $Pe_i$ and a link of $Pe_j$;
the bases of two links of a plaquette lie in blocks at distance at most one,
and the links of $Pe_i$ have base within distance one of the block of $i$,
so $d(i,j)\le3$. Finally $v^{\rm T}Hv=Q(Pv)\ge\frac1{52}\lvert Pv\rvert^2$
by Theorem~\ref{thm:blockgap}, whose proof uses only the plaquettes inside
a block and those joining two neighbouring blocks and holds verbatim on
the periodic lattice,
and $\lvert Pv\rvert^2=\sum_{\rm inside}\varphi_e^2+\sum_k(\sum_w\xi_{k,w}^2+
8m_k^2)\ge|v|^2$, since the characters $a\mapsto(-1)^{a\cdot w}$, $w\ne0$,
are orthogonal and orthogonal to the constants.

(ii) Since $\cosh u-1=\sum_{m\ge1}u^{2m}/(2m)!\le\frac{u^2}2\cosh u$, so
that $\cosh u\le(1-\frac{u^2}2)^{-1}$ for $u^2<2$, at $\alpha=\frac1{250}$
one has $(\cosh3\alpha-1)\bar S\le\frac{0.012^2}2\cdot1.0001\cdot227.40<
0.01638<\frac1{52}$, and $c_\alpha$ decreases in
$\alpha$. Fix $j$, put $f_i=d(i,j)$ and $H_\alpha=e^{\alpha f}He^{-\alpha f}$.
For real $v$, by the symmetry of $H$,
\begin{align*}
v^{\rm T}H_\alpha v&=\sum_{i,l}H_{il}\cosh\bigl(\alpha(f_i-f_l)\bigr)v_iv_l\\
&=v^{\rm T}Hv+\sum_{1\le d(i,l)\le3}H_{il}\bigl(\cosh(\alpha(f_i-f_l))-1
\bigr)v_iv_l ,
\end{align*}
since $f_i=f_l$ when $d(i,l)=0$ and $H_{il}=0$ when $d(i,l)\ge4$. As $|f_i-
f_l|\le d(i,l)\le3$, the last sum is at most $(\cosh3\alpha-1)\bar S|v|^2$
in modulus, by the Schur test for the symmetric matrix of its coefficients
and (i). So $|H_\alpha v|\ge c_\alpha|v|$, $H_\alpha$ is invertible with
$\lVert H_\alpha^{-1}\rVert\le c_\alpha^{-1}$, and its entry $(i,j)$ is
$e^{\alpha d(i,j)}(H^{-1})_{ij}$.

(iii) $V(L_0\gamma)=\gamma$ by Proposition~\ref{prop:effective}(ii), so the
fields with $V=\gamma$ are the $L_0\gamma+Pv$, and the exponent is the
quadratic form above in $v$; completing the square gives the mean and the
covariance $(2\lambda H)^{-1}$ of $v$. By (i) a row of $P$ has $\ell^1$ norm
at most $p_1$, and $P_{ei}\ne0$ only if the block of $i$ is the block of $e$
or its neighbour in the direction of $e$, so the coordinates $i$, $l$ that
enter $C_{ee'}$ have $d(i,l)\ge d(e,e')-2$. Then apply (ii).

(iv) Minimising over $v$ gives $M$. The field $L_0\delta_k$ is $1$ on the
eight private links of $k$, which have base in the block of $k$ and belong
to no other pair, so $\sum_p|(dL_0\delta_k)_p|\le48$ and $\sum_{k'}|(dL_0
\delta_{k'})_p|\le4$. As in (i), $A_{kk'}=\sum_p(dL_0\delta_k)_p(dL_0
\delta_{k'})_p$ and $B_{ki}=\sum_p(dL_0\delta_k)_p(dPe_i)_p$ give the row
bounds $48\cdot4=192$ and $48\cdot4p_1=\bar b$ and the ranges one and two.
Then $|(BH^{-1}B^{\rm T})_{kk'}|\le\sum_{i,l}|B_{ki}||(H^{-1})_{il}||B_{k'l}|$
with $d(i,l)\ge d(k,k')-4$, and (ii) gives the bound.

At $\alpha=\frac1{500}$, $(\cosh3\alpha-1)\bar S\le\frac{0.006^2}2\cdot
1.0001\cdot227.40<0.004094$, so $c_\alpha>\frac1{52}-0.004094>0.0151$; with
$p_1^2=\frac{49}8+\frac{49}{8\sqrt2}+\frac{49}{64}<11.222$, $e^{0.004}<
1.00402$, $e^{0.008}<1.00807$ (from $e^u\le(1-u)^{-1}$) and $\bar b^2<
413{,}681$ the constants follow.
\end{proof}

\begin{remark}
A computation on the lattice of side $12$, which no statement here uses,
gives the entries of $H$, $A$ and $B$: all three have range one, the
largest sum of $|H_{ij}|$ over $d(i,j)=1$ is $S_1=20.45495\ldots$, and the
rows of $A$ and $B$ have $\ell^1$ norms at most $96$ and $77.456$. With these
values the argument of (ii), with $\cosh\alpha$ in place of $\cosh3\alpha$
and $S_1$ in place of $\bar S$ and with the constant $\frac{537}{5000}$ of
Remark~\ref{rem:blockgapsharp} in place of $\frac1{52}$, gives decay for
$\alpha<0.10243$, and at
$\alpha=0.08$ constants $23.87$, $314.3/(2\lambda)$ and $1.680\cdot10^5$.
Both rates are far from the decay of $(M_{W_n})_{AB}$ by a factor $8$ to
$10$ per block, which corresponds to $\alpha\approx2.1$; the loss comes from
bounding the off-diagonal part of $H$ by its row sums.
\end{remark}

\begin{remark}\label{rem:sfbalaban}
Ba{\l}aban's renormalisation group for lattice gauge
theories~\cite{Bal84a,Bal85a,Bal85b,Bal85c,Bal87,Bal88,Bal89b} expands the
small-field part around the minimiser of the action at given block
averages: he treats this variational problem and the background fields it
defines in~\cite{Bal85c}, the propagators in such a background
in~\cite{Bal85b}, and the generation of the effective actions in a small
field approximation and their cluster expansions in~\cite{Bal87,Bal88}.
They are cited for the method only. His averaging operations are not
the cut-off average $V^\sharp$, and no proof here uses his results.
By Theorems~\ref{thm:sfgauss} and~\ref{thm:sfgaugeobst} the small-field
part of the present step calls for the same structure: a leading term of
amplitude $\lambda$, nonlocal if $(M_W)_{AB}\ne0$, which cannot be
$\lambda q^{\rm lin}(\log c)$, and an expansion around it. Theorem~\ref{thm:sfprop} is the linear propagator bound of such
an expansion at the trivial background; the background field of $V^\sharp$
and the expansion around it are not carried out.
\end{remark}

\emph{The shell in the linearised model.} In the \emph{linear model} the
links are real: $\varphi$ is a real field on the active links of the torus,
$Q(\varphi)=\sum_p(d\varphi)_p^2$, a block $y$ is calm when $|(d\varphi)_p|
\le\kappa$ for every $p\in\Pi(y)$, the coarse field is $\gamma=V(\varphi)$,
and the fibre $\{V=\gamma\}$ carries Lebesgue measure in the coordinates
given by the values on the links other than the path links. The
statements of Lemma~\ref{lem:sfkernel} concern only which links a factor
involves, and hold verbatim. For $X=\{y\}$ and $\gamma=0$, the free links
of $\mathcal V_X$, the links of $\mathcal V_X$ other than the path links of
the pairs of $\mathcal P_X$, are coordinates $u\in\R^{73}$ of the
completions of given outer variables $o$, the remaining links. Let
$S^{\rm lin}_X(o)$ and $K^{\rm lin}_X(o)$ be the integrals over $u$ of
$\prod_{w\in\hat X}f_ws_w$ and of $f_yr_y\prod_{w\in\hat X\setminus X}f_ws_w$,
with $f_w=\exp(-\lambda\sum_{p\in\Pi(w)}(d\varphi)_p^2)$. The calm law is
proportional to $\prod_wf_ws_w$ on $\{V=0\}$. As in the proof of
Proposition~\ref{prop:sfrelative}, the law of $o$ under it has density
proportional to $\varPhi_X(o)S^{\rm lin}_X(o)$ with respect to Lebesgue
measure in the free outer links, $\varPhi_X=\prod_{w\notin\hat X}f_ws_w$, and
$\rho^{\rm lin}_X=K^{\rm lin}_X/S^{\rm lin}_X$ is defined almost surely.

\begin{theorem}\label{thm:sfshelllin}
In the linear model on a torus of coarse side at least $8$, with $\gamma=0$,
$X=\{y\}$, every $\kappa>0$ and every $\lambda>0$, the ratio $\rho^{\rm lin}
_X$ is not essentially bounded under the calm law: for every $R$ the calm law
gives positive probability to $\{\rho^{\rm lin}_X>R\}$. In particular the
hypothesis of Proposition~\ref{prop:sfrelative}(ii) fails in the linear
model at every $\lambda$ and $\kappa$.
\end{theorem}

\begin{proof}
The map $\varphi\mapsto\kappa\varphi$ replaces $\kappa$ by $1$ and $\lambda$
by $\lambda\kappa^2$, so let $\kappa=1$. Let $x=2y+(1,1,1,0)$. The three
faces of the unit cube at $x$ in the directions $0$, $1$, $2$ that contain
$x$ are owned by $y$; write $F_1$, $F_2$, $F_3$ for $d\varphi$ on the faces
in the planes $\{0,1\}$, $\{0,2\}$, $\{1,2\}$. Every link of the cube lies in
two of its faces with opposite signs, so
\[
F_1-F_2+F_3=(d\varphi)_{x+e_2,01}-(d\varphi)_{x+e_1,02}+(d\varphi)_{x+e_0,
12}=:R ,
\]
and the three faces on the right are owned by $y+e_2$, $y+e_1$, $y+e_0
\notin\hat X$ and contain no link of $\mathcal V_X$, so $R=R(o)$ is a linear
function of $o$.

\emph{The field $\varphi_1$.} For $\varepsilon\in\{0,1\}^3\times\{0\}$ and
$\varepsilon_\mu=0$ the edge $(x+\varepsilon,\mu)$ of the cube has offset one
in the direction $\mu$, so it is a private link of the pair $(y+\varepsilon,
\mu)$, and distinct edges lie in distinct pairs. Let $\varphi_1$ take the
values
\[
-\tfrac12,\ \tfrac12,\ \tfrac12,\ -\tfrac12,\ -\tfrac12,\ \tfrac12
\]
on the edges $(x+e_1,0)$, $(x+e_2,0)$, $(x+e_0,1)$, $(x+e_2,1)$, $(x+e_0,2)$,
$(x+e_1,2)$, minus one seventh of that value on the other seven private links
of the pair of each of these edges, and zero elsewhere. Private links are
active, the sum over the private links of every pair is zero and no inside
link is used, so $V(\varphi_1)=0$ by Lemma~\ref{lem:blocktree}(iii). The six
pairs are those of the blocks $y+e_0$, $y+e_1$, $y+e_2$, none of which lies
in $\hat X$, so $\varphi_1$ vanishes on $\mathcal V_X$. A pair contains one
edge of the cube, so $\varphi_1$ vanishes on the other six edges, and
\begin{gather*}
F_1=\varphi_1(x+e_0,1)-\varphi_1(x+e_1,0)=1,\\
F_2=\varphi_1(x+e_0,2)-\varphi_1(x+e_2,0)=-1,\\
F_3=\varphi_1(x+e_1,2)-\varphi_1(x+e_2,1)=1,
\end{gather*}
and the outer faces take the values $\varphi_1(x+e_2,0)-\varphi_1(x+e_2,1)
=1$, $\varphi_1(x+e_1,0)-\varphi_1(x+e_1,2)=-1$ and $\varphi_1(x+e_0,1)-
\varphi_1(x+e_0,2)=1$. Two edges of the cube lie in a common plaquette only
if it is a face of the cube, so every other plaquette contains at most one
link with $|\varphi_1|=\frac12$ and three with $|\varphi_1|\le\frac1{14}$,
and $|d\varphi_1|\le\frac57=1-\delta_0$, $\delta_0=\frac27$.

Let $w\in\R^{73}$ lower $(x,1)$ by one; to keep $V_{y,1}$, the path link
$(2y+e_1,1)$, also a private link of $(y,1)$, rises by one. The link $(x,1)$
lies in $F_1$ with the sign $-$ and in $F_3$ with the sign $+$, the path link
lies in none of the six faces, and the two links share no plaquette, so $w$
changes $(F_1,F_2,F_3)$ by $(1,0,-1)$ and every plaquette by at most $1$.
Lowering $(x,2)$ in the same way changes $(F_1,F_2)$ by $(0,1)$, so the map
from the free links of $\mathcal V_X$ to $(F_1,F_2)$ has rank two. Let $o_t$
be the outer part of $(1-t)\varphi_1$, $0<t\le\delta_0/4$; its inner part
$u_1$ is zero.

\emph{Upper bound on $S^{\rm lin}_X$.} If all blocks of $\hat X$ are calm,
then $F_1\le1$, $F_2\ge-1$ and $F_3=R-F_1+F_2\le1$, so $(F_1,F_2)$ lies in
the square $[R-2,1]\times[-1,2-R]$ of side $3-R$. The map $u\mapsto(F_1,F_2)$
is affine with linear part of rank two, and $Q(\varphi(o,u))=u^{\rm T}Hu+
\ell_o(u)+{\rm const}$ with $H$ positive definite, since a change of $u$ is a
field in $\{V=0\}$ to which Theorem~\ref{thm:blockgap} applies.
The image of the finite measure $e^{-\lambda Q}du$ under $u\mapsto(F_1,F_2)$
is Gaussian, with mass at most $(\pi/\lambda)^{73/2}\det H^{-1/2}$ and a
nondegenerate covariance that does not depend on $o$, so its density is at
most a constant $C_\lambda$ and $S^{\rm lin}_X(o)\le C_\lambda(3-R(o))^2$.
Let $B_t$ be the ball of outer variables about $o_t$ on which $|R(o)-R(o_t)|
\le t$; there $3-R(o)\le4t$ and $S^{\rm lin}_X\le16C_\lambda t^2$.

\emph{Lower bound on $K^{\rm lin}_X$.} At $(o_t,u_1+\frac{\delta_0}2w)$,
$F_1=1-t+\frac{\delta_0}2\ge1+\frac{\delta_0}4$, so $y$ is rough, and every
plaquette owned by a block of $\hat X\setminus X$ is at most
$(1-t)(1-\delta_0)+\frac{\delta_0}2\le1-\frac{\delta_0}2$. All plaquettes are
linear in $(o,u)$, so there is $r>0$, independent of $t$, such that these
inequalities hold with $\frac{\delta_0}8$ and $\frac{\delta_0}4$ on the ball of
radius $r$ about this point, and $Q$ is bounded there by a constant $Q_0$.
Hence $K^{\rm lin}_X(o)\ge c_r e^{-\lambda Q_0}=:k_0>0$ for $o$ within $r$
of $o_t$, with $c_r$ the volume of the ball of radius $r$ in $\R^{73}$.

\emph{Positive probability.} At $(o_t,u_1)$ every plaquette other than the
six faces has modulus at most $(1-t)(1-\delta_0)$ and the six have modulus
$1-t$, so all blocks are calm with a margin. For $o$ near $o_t$ the outer
blocks stay calm, $\varPhi_X(o)>0$, and the completions near $u_1$ stay calm,
$S^{\rm lin}_X(o)>0$. So the calm law gives positive probability to every
small ball about $o_t$, and on such a ball inside $B_t$ and within $r$ of
$o_t$, $\rho^{\rm lin}_X\ge k_0/(16C_\lambda t^2)$. Let $t\to0$.
\end{proof}

\begin{remark}\label{rem:sfconditioning}
The mechanism is the conditioning: $\rho_X$ compares two parts of the mass
of the completions, and its denominator is the mass of the calm ones, which
the Bianchi identity of a cube with three outer faces near their threshold
squeezes into a corner of area $(3-R)^2/2$, while the rough completions keep
a mass of order one. Weak coupling does not help, since the same holds at
every $\lambda$; and the bound of Theorem~\ref{thm:sfcalm} does not apply,
since at these boundary values every completion has a face at least
$1-3t$, above $\kappa'$. In $\SU(2)$ the Bianchi identity of the cube holds
exactly up to conjugation, and $\rho_X$ is not essentially bounded under
the calm law either, at every $\lambda$ and every $\kappa\le10^{-8}$
(Theorem~\ref{thm:sfshellsu2} below). The hypothesis of Proposition~\ref{prop:sfrelative}(ii) can
therefore hold at best in a form that excludes such boundary values, for
example in the mean under the calm law, and Proposition~\ref{prop:sfrelative}
(ii) is not proved in such a form for $\SU(2)$. In the linear model the mean
form holds, with an explicit constant (Corollary~\ref{cor:sfglshell}).
\end{remark}

\emph{The shell for $\SU(2)$.} The Bianchi identity of a cube holds in
$\SU(2)$ exactly, up to conjugation, and the calm condition is invariant
under conjugation. This makes the construction of
Theorem~\ref{thm:sfshelllin} work for $\SU(2)$ at every $\lambda$.

For $g\in\SU(2)$ let $\theta(g)\in[0,\pi]$ be its angle, so that the
eigenvalues of $g$ are $e^{\pm i\theta(g)}$. Then $\delta(g,I)=2\sqrt2\sin
(\theta(g)/2)$ and $d(g,I)=\lVert\log g\rVert=\sqrt2\,\theta(g)$. On the unit
quaternions $\theta(g)$ is the geodesic distance from $1$ to $g$, and left
and right multiplications are isometries, so
\[
\theta(gh)\le\theta(g)+\theta(h),\qquad\theta(g^{-1})=\theta(kgk^{-1})=
\theta(g),
\]
and under $h$ the angle has the density $\frac2\pi\sin^2\theta$ on
$[0,\pi]$. Put $\theta_\kappa=2\arcsin(\kappa/(2\sqrt2))$, so that
$\delta(g,I)\le\kappa$ if and only if $\theta(g)\le\theta_\kappa$. For a
field $U$, a site $x$ and $\mu\ne\nu$ let $F^x_{\mu\nu}=U_{x,\mu}U_{x+e_\mu,
\nu}U_{x+e_\nu,\mu}^{-1}U_{x,\nu}^{-1}$ be the holonomy of the plaquette at
$x$ in the plane $\{\mu,\nu\}$, based at $x$.

\begin{lemma}\label{lem:sfcorner}
For every field $U$ and every site $x$,
\[
F^x_{01}F^x_{12}F^x_{20}=U_{x,0}\,H\,U_{x,0}^{-1},
\]
where $H=U_{x+e_0,1}U_{x+e_1,0}^{-1}U_{x+e_1,2}U_{x+e_2,1}^{-1}U_{x+e_2,0}
U_{x+e_0,2}^{-1}$ is the holonomy of the hexagon of the unit cube at $x$
in the directions $0,1,2$ that avoids $x$ and the opposite corner. If
$\delta(F^x_{\mu\nu},I)\le\kappa$ for the three plaquettes, then $\theta
(H)\le3\theta_\kappa$ and $\theta(F^x_{01}),\theta(F^x_{12})\ge\theta(H)-
2\theta_\kappa$.
\end{lemma}

\begin{proof}
In the product the factors $U_{x,1}^{-1}U_{x,1}$ and $U_{x,2}^{-1}U_{x,2}$
cancel, which leaves $U_{x,0}HU_{x,0}^{-1}$. Hence $\theta(H)=\theta(F^x_
{01}F^x_{12}F^x_{20})$, which is at most the sum of the three angles and at
most $\theta(F^x_{01})+2\theta_\kappa$; the same holds for $F^x_{12}$.
\end{proof}

In the abelian case the identity is $F_1-F_2+F_3=R$ of the proof of
Theorem~\ref{thm:sfshelllin}, $R$ being the circulation of the hexagon. The faces at $x$ enter
only through their angles, so the commutators that separate $\SU(2)$ from
the linear model do not weaken the constraint, and its extremal case
$\theta(H)=3\theta_\kappa$ is attained by abelian fields with three aligned
faces.

\begin{theorem}\label{thm:sfshellsu2}
Let $G=\SU(2)$, $0<\kappa\le10^{-8}$, $\lambda>0$, $c=I$ and $X=\{y\}$.
There is $c_0>0$ such that for every $0<t\le\frac1{16}$ the calm law
$\mu^\circ_I$ gives positive probability to $\{\rho_X\ge c_0t^{-2}\}$. So
$\rho_X$ is not essentially bounded under the calm law, and the hypothesis
of Proposition~\ref{prop:sfrelative}\textup{(ii)} fails for $\SU(2)$ at
every $\lambda>0$ and every $\kappa\le10^{-8}$.
\end{theorem}

\begin{proof}
\emph{Setting.} Let $x=2y+(1,1,1,0)$ and $l_\mu=(x,\mu)$ for $\mu=0,1,2$. As
in the proof of Theorem~\ref{thm:sfshelllin}, the edge $(x+\varepsilon,\mu)$
of the cube at $x$, $\varepsilon\in\{0,1\}^3\times\{0\}$, $\varepsilon_\mu
=0$, is a private link of the pair $(y+\varepsilon,\mu)$. So $l_\mu$ is a
private link of $(y,\mu)\in\mathcal P_X$, and not its path link
$(2y+e_\mu,\mu)$; the six links $(x+e_\nu,\mu)$ of $H$ are private to pairs
whose two blocks lie off $X$, so they are not in $\mathcal V_X$, and $H$
is a function $H(o)$ of the outer variables $o$, the links off
$\mathcal V_X$. The three plaquettes at $x$ are owned by $y$, and
$F^x_{01}=l_0Al_1^{-1}$, $F^x_{12}=l_1Bl_2^{-1}$ with $A$, $B$ products of
outer links. Here $X=\{y\}$ has $|\mathcal P_X|=8$, $|\hat X|=11$, and
$L'$, the links of $\mathcal V_X$ other than the eight path links, has
$73$ links. On the geodesically convex ball $N_0=\{v:\delta(v,I)\le
\frac1{100}\}$ the derivative of $\log$ at $e^X$ is $\Phi(\pm\operatorname
{ad}_X)$ in the trivialisations of the proof of
Lemma~\ref{lem:smallframes}(iv), of norm at most $1+2\lVert X\rVert\le
1.021$, since $\lVert X\rVert\le\frac\pi{300}$ by Lemma~\ref{lem:logbound};
so $\lVert\log v-\log v'\rVert\le1.021\,d(v,v')$ on $N_0$.

\emph{Step 1: the calm completions.} Let $o$ have $\varPhi_X(o)>0$ and
$S_X(o)>0$, and put $s(o)=3\theta_\kappa-\theta(H(o))$. We show $s(o)\ge0$ and
\[
S_X(o)\le C_1\theta_\kappa^4s(o)^2,\qquad C_1=\frac{4\cdot9^{24}}{\pi^2}.
\]
There is a completion $U''$ at which every block of $\hat X$ is calm, and
the blocks off $\hat X$ are calm because $\varPhi_X(o)>0$; so every
plaquette is at most $\kappa$, and $s(o)\ge0$ by
Lemma~\ref{lem:sfcorner}. As in the proof of Theorem~\ref{thm:sfperp},
Lemma~\ref{lem:smallframes}(i),~(iv) with $c=I$ put every link of $U''$
within $\varDelta=(21+8\pi)\kappa<46.14\kappa$ of $I$, every path link $v$
within $d(v,I)\le8\pi\kappa$, and so, by Lemma~\ref{lem:logbound}, every
link within $d\le\varDelta_1=50\kappa$ of $I$. These bounds hold for the
outer links, which all completions share.

Let $D_*$ be the set of $z\in G^{L'}$ with $d(z_e,I)\le\varDelta_1$ for every
$e$, and $B_*$ the ball $d(\ell,I)\le R_*=45\varDelta_1$. For $z\in D_*$, a
pair $k$ and $\ell\in B_*$ on its path link, one site of $k$ equals $I$,
one is a single link of $L'$ or an outer link, and the other fourteen are
$\ell^{-1}$ times a product of two such links; so all lie within $47
\varDelta_1<\frac1{100}$ of $I$, the cut-off equals one, and
$V^\sharp_k=\ell e^{N_k(\ell)}$ with $N_k$ the mean of the logarithms. The
map $\Psi(\ell)=e^{-N_k(\ell)}$ satisfies $d(\Psi(\ell),I)\le\lVert N_k
\rVert\le\frac{1.021}{16}(14\cdot47+1)\varDelta_1<42.1\varDelta_1<R_*$ and,
since fourteen sites move by $d(\ell,\ell')$, $d(\Psi(\ell),\Psi(\ell'))\le
\frac{14}{16}1.021\,d(\ell,\ell')$. So $\Psi$ has a unique fixed point
$\psi_k(z)\in B_*$, which gives an injective map $\varGamma_*$ from $D_*$
into the completions. Every completion with its free links in $D_*$ and its
path links in $B_*$ is $\varGamma_*(z)$, since its path link is a fixed point
of $\Psi$ in $B_*$; by the previous paragraph this includes every calm
completion. Near $\varGamma_*(D_*)$ the averages are smooth. As in the proof
of Proposition~\ref{prop:calmfibre}, the right trivialised derivative of
$V^\sharp_k$ in its path link is $\operatorname{Ad}(\ell)T$ with
$T=1-E_{N_k}\frac1{16}\sum_xL_{X_x}$, the sum over the fourteen sites that
move, $E_N$ the derivative of the exponential map at $N$ and $L_{X_x}$
that of the logarithm at $v_x=e^{X_x}$. Since every $\lVert X_x\rVert$ and $\lVert N_k\rVert$ is below
$2.4\cdot10^{-5}$, the bounds $|\Phi(z)-1|,|\Psi(z)-1|\le|z|$ of the proof of
Lemma~\ref{lem:smallframes}(iv) give $\lVert E_{N_k}L_{X_x}-1\rVert<10^{-4}$,
so $\lVert T-\frac18\rVert<10^{-4}$ and $\lvert\det\partial_{d_k}V^\sharp_k
\rvert\ge9^{-3}$. As in the proof of Theorem~\ref{thm:sfcalm}, $\lambda_X$
restricted to $\varGamma_*(D_*)$ is the image of $h^{\otimes L'}$ on $D_*$
divided by $\prod_k\lvert\det\partial_{d_k}V^\sharp_k\rvert$, and the
integrand of $S_X$ is at most one and vanishes unless the completion is
calm. By Lemma~\ref{lem:sfcorner}, at a calm completion $F^x_{01}$ and
$F^x_{12}$ lie in the shell $E=\{g:\theta_\kappa-s(o)\le\theta(g)\le
\theta_\kappa\}$, so
\[
S_X(o)\le9^{24}\,h^{\otimes L'}\bigl(\{z:F^x_{01}\in E,\ F^x_{12}\in
E\}\bigr).
\]
For fixed values of the other links, $(l_0,l_1,l_2)\mapsto(F^x_{01},F^x_
{12},l_1)$ is a bijection of $G^3$ that preserves $h^{\otimes3}$, since
for fixed $l_1$ the maps $l_0\mapsto l_0Al_1^{-1}$ and $l_2\mapsto l_1Bl_2^
{-1}$ preserve $h$. So the measure on the right is at most $h(E)^2$, and
$h(E)\le\frac2\pi\theta_\kappa^2s(o)$.

\emph{Step 2: the rough completions.} Let $\varphi_1$, $w$ and $\delta_0=
\frac27$ be as in the proof of Theorem~\ref{thm:sfshelllin}, $w$ being the
field equal to $-1$ on $l_1$, to $1$ on the path link $(2y+e_1,1)$ and to
$0$ elsewhere. For $0<t\le\frac1{16}$ let $U_t$ and $U'_t$ equal
\[
\exp\bigl(\theta_\kappa(1-t)\varphi_1\,i\sigma_3\bigr),\qquad\exp\bigl(
\theta_\kappa((1-t)\varphi_1+w/7)\,i\sigma_3\bigr)
\]
on every active link. These fields are abelian, the angle of a plaquette is
$\theta_\kappa$ times the modulus of the linear plaquette, and every link
has $d\le\sqrt2\cdot\frac9{14}\theta_\kappa$, as $|\varphi_1|\le\frac12$ and
$|w|\le1$. Their sites lie within $3\theta_\kappa$ of $I$, so they are
regular, and $V^\sharp=\exp(\theta_\kappa V(\cdot)\,i\sigma_3)=I$ since
$V(\varphi_1)=V(w)=0$. Since $\varphi_1$ vanishes on $\mathcal V_X$ and $w$
off it, $U_t$ and $U'_t$ are completions of the same outer variables
$o_t$, with $\theta(H(o_t))=3(1-t)\theta_\kappa$, as $(F_1,F_2,F_3)=(1,-1,
1)$. Every plaquette of $U_t$ has angle at most $(1-t)\theta_\kappa$. At
$U'_t$ the plaquette at $x$ in the plane $\{0,1\}$ has angle $((1-t)+\frac17)
\theta_\kappa\ge\frac{121}{112}\theta_\kappa$, and the plaquettes owned by
the blocks of $\hat X\setminus X$, which are not faces of the cube, have
angle at most $(\frac57+\frac17)\theta_\kappa$.

Let $\rho_0=\theta_\kappa/1000$ and let $o$ be outer variables with
$d(o_e,(o_t)_e)\le\rho_0$ for every outer link $e$. Let $z'$ and $\ell'_k$
be the free and the path links of $U'_t$, $D$ the set of $z\in G^{L'}$ with
$d(z_e,z'_e)\le\rho_0$, and $B_k$ the ball of radius $R=44\rho_0$ about
$\ell'_k$. At $(o,z,\ell)$ with $\ell\in B_k$ fourteen sites of $k$ lie
within $R+2\rho_0$ of their values at $U'_t$ and one within $\rho_0$, all in
$N_0$. With $\Psi(\ell)=e^{-N_k(\ell)}$ formed at $(o,z)$, $d(\Psi(\ell),
\ell'_k)\le\frac{1.021}{16}(14\cdot46+1)\rho_0<41.2\rho_0<R$, and $\Psi$ is a
contraction as in Step 1. Its fixed points give an injective map
$\varGamma_o$ from $D$ into the completions of $o$, near whose image the
averages are smooth with $\lvert\det\partial_{d_k}V^\sharp_k\rvert\le1$,
by the bound on $T$ of Step 1. As in the proof of Theorem~\ref{thm:sfcalm},
\[
\lambda_X\bigl(\varGamma_o(D)\bigr)\ge\Bigl(\frac{\rho_0^3}{14}\Bigr)^{73}.
\]
A plaquette has at most two path links, so on $\varGamma_o(D)$ each
plaquette lies within $d\le2R+2\rho_0=90\rho_0$ of its value at $U'_t$, and
its angle moves by less than $64\rho_0=0.064\,\theta_\kappa$. Hence $y$ is
rough there, $\frac{121}{112}-0.064>1$, and the blocks of $\hat X\setminus X$
are calm, $\frac67+0.064<1$; with $f_w\ge e^{-768\lambda}$ for each of the
eleven blocks of $\hat X$,
\[
K_X(o)\ge k_0=\Bigl(\frac{\rho_0^3}{14}\Bigr)^{73}e^{-8448\lambda}.
\]

\emph{Step 3: positive probability.} Let $\rho_1=t\theta_\kappa/3000$. The
construction in the proof of Theorem~\ref{thm:lfaction}(ii), with $\rho_1$ in
place of the $\rho$ chosen there and the regular field $U_t\in F_I$, gives a
set $\varGamma_t\subset F_I$ with $\nu_I(\varGamma_t)>0$ on which every link
lies within $d\le44\rho_1$ of its value at $U_t$ and every plaquette within
$90\rho_1$. On $\varGamma_t$ every plaquette has angle at most $(1-t+0.022t)
\theta_\kappa<\theta_\kappa$, so every block is calm and $\varPhi_X>0$ at
the outer variables $o$ of the field; these satisfy $d(o_e,(o_t)_e)\le44
\rho_1\le\rho_0$, as $t\le\frac1{16}$; and $\theta(H(o))\ge3(1-t)
\theta_\kappa-6\cdot44\rho_1/\sqrt2$, so $s(o)\le3.07\,t\,\theta_\kappa$. By
Steps 1 and 2, wherever $S_X(o)>0$,
\[
\rho_X=\frac{K_X(o)}{S_X(o)}\ge\frac{k_0}{C_1\theta_\kappa^4(3.07t\theta_
\kappa)^2}\ge\frac{c_0}{t^2},\qquad c_0=\frac{k_0\pi^2}{37.7\cdot9^{24}
\theta_\kappa^6}.
\]
The integrand $\prod_yf_ys_y$ of $\mu^\circ_I$ is positive on
$\varGamma_t$, so $\mu^\circ_I(\varGamma_t)>0$, and by the proof of
Proposition~\ref{prop:sfrelative}(i) the calm law gives no mass to
$\{S_X=0\}$. So $\mu^\circ_I\{\rho_X\ge c_0t^{-2}\}\ge\mu^\circ_I(
\varGamma_t)>0$.
\end{proof}

\begin{remark}\label{rem:sfshellsu2}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The obstruction lies at the trivial coarse field and holds at every
$\lambda$; the boundary values that cause it have every plaquette calm, the
three plaquettes at $x$ in the shell $(\kappa/30,\kappa]$ and close to
$\kappa$, and the hexagon close to its largest possible angle
$3\theta_\kappa$. They squeeze the two faces $F^x_{01}$, $F^x_{12}$ of every
calm completion into a shell of angular width $s(o)$, while the rough
completions keep a mass bounded below.
\item Since $\rho_X\ge0$ and the calm law of the outer variables has
density proportional to $\varPhi_XS_X$, the mean of a product of relative
activities is $\E_{\mu^\circ_c}[\prod_i\rho_{X_i}]\le Z_X(c)/Z_\emptyset(c)=
\mu_c\{R=X\}/\mu_c\{R=\emptyset\}$, with equality when $Z_\perp$ receives
nothing from $X$. A bound in the mean is therefore a bound on the
constrained law at a fixed coarse field, which
Theorem~\ref{thm:lfsuppression} gives only absolutely or under its
hypothesis. These means do not factor over the components of $X$, so they
are not activities to which Theorem~\ref{thm:lfkp} applies. In the
Gaussian layer the mean bound of Corollary~\ref{cor:sfglshell} rests on the
Gaussian correlation inequality, for which no $\SU(2)$ form is proved here.
\item Lemma~\ref{lem:sfcorner} holds for every condition that confines the
three plaquettes at $x$ to an angle $\theta_1$: the completions vanish
when $\theta(H)>3\theta_1$ and are confined to the shell
$\theta\ge\theta(H)-2\theta_1$ otherwise. Moving the threshold to
$\kappa''\le10^{-8}$, as in Remark~\ref{rem:sfshell}, reproduces the
configuration of the proof with $\kappa''$ in place of $\kappa$. For
$\kappa>10^{-8}$ Step~1 is not proved, since Lemma~\ref{lem:smallframes}
needs $\kappa\le10^{-8}$.
\end{enumerate}
\end{remark}

\emph{The remainder $Z_\perp$.} Let $\mu_c=Z(c)^{-1}e^{-\lambda Q}\nu_c$ be
the constrained law on $F_c$, and let $\mathbb P$ be the law of $c$ under
the Wilson measure $\mu_L$, with density $Z(c)/Z_L$ with respect to $h$.

\begin{proposition}\label{prop:sfperp}
Let $G=\SU(2)$, $\kappa>0$ and $Z_\emptyset(c)>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The following hold:
\[
\frac{Z(c)}{Z_\emptyset(c)}=\varXi(c)+\frac{Z_\perp(c)}{Z_\emptyset(c)},
\qquad\frac{Z_\emptyset(c)}{Z(c)}=\mu_c\{R=\emptyset\},
\]
and $0\le Z_\perp(c)\le Z(c)-Z_\emptyset(c)=Z(c)\,\mu_c\{R\ne\emptyset\}$.
\item For $\beta_W\ge1$ and $\kappa\le1$, $\int Z_\perp/Z\,d\mathbb P\le
\mu_L\{R\ne\emptyset\}\le16|T|q_\kappa(\beta_W)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The first identity is Proposition~\ref{prop:sfrelative}(i) divided by
$Z_\emptyset$, and $Z_\emptyset=\nu_c(e^{-\lambda Q}\mathbf 1\{R=\emptyset
\})$. By Theorem~\ref{thm:lfmarkov}(i), $Z=Z_\emptyset+\sum_{X\ne\emptyset}
Z_X$, and $Z_\perp$ is a sum of parts of the nonnegative $Z_X$, $X\ne
\emptyset$. (ii) $\int\mu_c\{R\ne\emptyset\}\,d\mathbb P=\mu_L\{R\ne
\emptyset\}$ since $h=\int\nu_c\,dh(c)$, and Theorem~\ref{thm:lfsuppression}
(iii) with $X=\{y\}$ bounds each $\mu_L\{y\in R\}$.
\end{proof}

The next theorem shows that $Z_\perp$ is not zero: there are boundary values
that admit a rough completion and no calm one, with positive measure. For a
unit quaternion $g=a+b\cdot i\sigma$ write $b(g)\in\R^3$ for its vector part;
then $\delta(g,I)^2=4(1-a)$ and $|b(g)|\le\delta(g,I)/\sqrt2$.

\begin{lemma}\label{lem:sfquat}
Let $g_1,\dots,g_4\in\SU(2)$ with $\delta(g_i,I)\le\varDelta\le1$. Then
\begin{multline*}
\bigl\lvert b(g_1g_2g_3^{-1}g_4^{-1})-b(g_1)-b(g_2)+b(g_3)+b(g_4)\bigr\rvert\\
\le3\varDelta^2+3.54\varDelta^3 .
\end{multline*}
\end{lemma}

\begin{proof}
$b(g^{-1})=-b(g)$, and $b(gh)=a_gb(h)+a_hb(g)-b(g)\times b(h)$. Let $P_j$ be
the product of the first $j$ factors and $\varepsilon_j$ the error after $j$
factors. Then $\delta(P_j,I)\le j\varDelta$, so $|b(P_j)|\le j\varDelta/
\sqrt2$ and $1-a(P_j)\le j^2\varDelta^2/4$, and with $g$ the next factor,
\begin{align*}
\varepsilon_{j+1}&\le\varepsilon_j+(1-a_g)|b(P_j)|+(1-a(P_j))|b(g)|\\
&\quad+|b(P_j)||b(g)|\\
&\le\varepsilon_j+\frac{(j+j^2)\varDelta^3}{4\sqrt2}+\frac{j\varDelta^2}2 .
\end{align*}
Summing over $j=1,2,3$ with $\varepsilon_1=0$ gives $3\varDelta^2+
\frac{20}{4\sqrt2}\varDelta^3$.
\end{proof}

\begin{theorem}\label{thm:sfperp}
Let $G=\SU(2)$, $0<\kappa\le10^{-8}$ and $\lambda>0$. Then $Z_\perp(I)>0$:
for $X=\{y\}$ the outer variables at which $S_X=0<K_X$ and $\varPhi_X>0$ have
positive $\nu^{\rm out}_{I,X}$-measure. In the linear model the same holds
for every $\kappa>0$ and $\lambda>0$.
\end{theorem}

\begin{proof}
Let $x=2y+(1,1,1,1)$, and let the cubes $\mathcal A$ and $\mathcal B$ at $x$
be those in the directions $0,1,2$ and $0,1,3$. Each has three faces at $x$,
owned by $y$, and three opposite faces, owned by $y+e_2$, $y+e_1$, $y+e_0$
and by $y+e_3$, $y+e_1$, $y+e_0$, none in $\hat X$, which contain no link of
$\mathcal V_X$. The face $p_0$ at $x$ in the plane $\{0,1\}$ belongs to both.
\emph{The field $\varphi_2$.} Let $\sigma=\frac{11}{20}$, $\tau=\frac14$,
and let $C=x+\{0,1\}^4$. As for $\varphi_1$, the edge $(x+\varepsilon,\mu)$
of $C$ is a private link of the pair $(y+\varepsilon,\mu)$, and distinct
edges lie in distinct pairs. Let $\varphi_2$ take the value $\sigma$ on
$(x+e_2,0)$, $(x+e_1,2)$, $(x+e_3,1)$, $(x+e_0,3)$; $-\sigma$ on $(x+e_2,1)$,
$(x+e_0,2)$, $(x+e_3,0)$, $(x+e_1,3)$; $\mp\frac23\sigma$ on $(x+e_0+e_2,1)$,
$(x+e_0+e_3,1)$; $\mp\frac13\sigma$ on $(x+e_0+e_1,2)$, $(x+e_0+e_1,3)$;
$\tau$ on $(x+e_1+e_3,2)$, $(x+e_0+e_2,3)$; $-\tau$ on $(x+e_1+e_2,3)$,
$(x+e_0+e_3,2)$; minus one seventh of that value on the other seven private
links of the pair of each of these sixteen edges; and zero elsewhere. The
exchange of the coordinates $2$ and $3$ about $x$ maps $\varphi_2$ to
$-\varphi_2$. As for $\varphi_1$, $V(\varphi_2)=0$, $\varphi_2$ vanishes on
$\mathcal V_X$, since its pairs are those of blocks $y+\varepsilon$ with
$\varepsilon\ne0$ and $\varepsilon\ge0$, and on a $2$-face of $C$ it is given
by the sixteen values, the other edges of $C$ carrying zero. Write $[a;
\mu\nu]$ for the plaquette at $x+a$ in the plane $\{\mu,\nu\}$. The $2$-faces
of $C$ not at $x$ are the eighteen $[e_a;\mu\nu]$ with $a\notin\{\mu,\nu\}$
and $[e_a+e_b;\mu\nu]$ with $\{a,b,\mu,\nu\}=\{0,1,2,3\}$, owned by $y+e_a$
and $y+e_a+e_b$. Adding the values on their edges gives
\begin{center}
\begin{tabular}{llllll}
\hline
$[e_2;01]$ & $\frac43\sigma$ & $[e_3;01]$ & $-\frac43\sigma$ &
$[e_1;23]$ & $2\sigma-2\tau$\\
$[e_1;02]$ & $-\frac43\sigma$ & $[e_1;03]$ & $\frac43\sigma$ &
$[e_0;23]$ & $2\tau-2\sigma$\\
$[e_0;12]$ & $\frac43\sigma$ & $[e_0;13]$ & $-\frac43\sigma$ &
$[e_0+e_1;23]$ & $-\frac23\sigma$\\
$[e_2;03]$ & $\sigma+\tau$ & $[e_3;02]$ & $-\sigma-\tau$ &
$[e_0+e_3;12]$ & $\frac23\sigma+\tau$\\
$[e_2;13]$ & $-\sigma-\tau$ & $[e_3;12]$ & $\sigma+\tau$ &
$[e_0+e_2;13]$ & $-\frac23\sigma-\tau$\\
\hline
\end{tabular}
\end{center}
and the faces $[e_1+e_2;03]$, $[e_1+e_3;02]$, $[e_2+e_3;01]$ contain one of
the sixteen edges or none. A plaquette that is not a $2$-face of $C$
contains at most one edge of $C$, so at most one link with $|\varphi_2|>
\frac\sigma7$, and has $|d\varphi_2|\le\frac{10}7\sigma=\frac{11}{14}$. Every
entry of the table has modulus at most $\sigma+\tau$, so every plaquette not
owned by $y$ has $|d\varphi_2|\le m=\sigma+\tau=\frac45$. The first three
rows of the first two columns are the outer faces of $\mathcal A$ and
$\mathcal B$, so, with the signs of the Bianchi identity as in the proof of
Theorem~\ref{thm:sfshelllin}, $R_{\mathcal A}=4\sigma=\frac{11}5$ and
$R_{\mathcal B}=-\frac{11}5$.

\emph{Linear model.} As in the proof of Theorem~\ref{thm:sfshelllin}, with
$\kappa=1$, a calm completion would give, from $\mathcal A$, $(d\varphi)_{
p_0}\ge R_{\mathcal A}-2=\frac15$ and, from $\mathcal B$,
$(d\varphi)_{p_0}\le2+R_{\mathcal B}=-\frac15$. These strict inequalities,
and $|d\varphi|<1$ off $\Pi(y)$, hold on a neighbourhood of $\varphi_2$, on
which therefore the blocks off $y$ are calm, $S^{\rm lin}_X=0$, and every
completion near the inner part of $\varphi_2$ has $y$ rough, so
$K^{\rm lin}_X>0$.

\emph{$\SU(2)$.} Let $U=\exp(\kappa\varphi_2\tau_3)$ on every active link.
It is abelian, its plaquettes are $\exp(\kappa(d\varphi_2)_p\tau_3)$ with
$\delta\le\kappa|(d\varphi_2)_p|$, and its sites, products of three links
with $|\varphi_2|\le\sigma$, lie within $3\sigma\kappa<2\kappa$ of $I$, so
$U$ is regular, the cut-offs equal one, and $V^\sharp(U)=\exp(\kappa V(
\varphi_2)\tau_3)=I$. The construction in the proof of
Theorem~\ref{thm:lfaction}(ii), with $\rho=\kappa/10^4$ in place of the
$\rho$ chosen there, gives a set
$\varGamma\subset F_I$ with $\nu_I(\varGamma)>0$ on which every plaquette
satisfies $\delta(U'_p,U_p)\le90\rho$, by bi-invariance and $\delta\le d$. On $\varGamma$ every plaquette not owned
by $y$ is at most $(m+0.009)\kappa<\kappa$.

Fix $U'\in\varGamma$ and suppose that its outer variables admit a calm
completion $U''$. Then every plaquette of $U''$ is at most $\kappa$, and by
Lemma~\ref{lem:smallframes}(i) and~(iv), with $c=I$, every inside link is
within $3\kappa$ of $I$, every path link $v$ satisfies $v=\exp(-\frac1{16}
\sum_x\log(v^{-1}P_x))$ with $\delta(v^{-1}P_x,I)\le24\kappa$, so
$\delta(v,I)\le8\pi\kappa$ by Lemma~\ref{lem:logbound}, and every other
link leaving a block is within $(21+8\pi)\kappa=:\varDelta$ of $I$. The
linear parts of the six faces of a cube cancel as in the linear model, so by
Lemma~\ref{lem:sfquat}, for the third coordinates $b_3$ of the vector parts,
\[
\bigl|b_3(U''_{p_0})-b_3(U''_{p_1})+b_3(U''_{p_2})-R^b_{\mathcal A}\bigr|
\le6\varepsilon_4,
\]
where $\varepsilon_4=3\varDelta^2+3.54\varDelta^3$,
with $p_1$, $p_2$ the other faces of $\mathcal A$ at $x$ and $R^b_{\mathcal
A}$ the signed sum of $b_3$ over its outer faces, which are those of $U'$;
likewise for $\mathcal B$. Since $|b_3|\le\kappa/\sqrt2$ on calm faces,
\[
R^b_{\mathcal A}-\sqrt2\kappa-6\varepsilon_4\le b_3(U''_{p_0})\le
R^b_{\mathcal B}+\sqrt2\kappa+6\varepsilon_4 .
\]
At $U$ the outer faces have $b_3=\sin(\kappa F/\sqrt2)$ with $F=\pm\frac43
\sigma=\pm\frac{11}{15}$ as in the table, so $R^b_{\mathcal A}=-R^b_{\mathcal
B}=3\sin\frac{11\kappa}{15\sqrt2}$, and as $\sin\theta\ge\theta(1-\theta^2/6)$,
\[
R^b_{\mathcal A}-R^b_{\mathcal B}\ge\frac{22}5\frac\kappa{\sqrt2}\Bigl(1-
\frac{\kappa^2}6\Bigr)>3.1111\,\kappa .
\]
On $\varGamma$ each $b_3$ moves by at most $90\rho/\sqrt2$, since $\lVert g-g'
\rVert\ge\sqrt2|b(g)-b(g')|$, so $R^b_{\mathcal A}-R^b_{\mathcal B}$ moves by
at most $540\rho/\sqrt2<0.0382\,\kappa$. As $\pi<3.1416$, $\varDelta<46.14\,
\kappa$, so $\varDelta^2<2128.9\,\kappa^2$, $\varDelta^3<98228\,\kappa^3$ and,
for $\kappa\le10^{-8}$, $\varepsilon_4<6386.7\,\kappa^2+0.0035\,\kappa^2<
6387\,\kappa^2$ and $12\varepsilon_4<76644\,\kappa^2<0.00077\,\kappa$. With
$2\sqrt2<2.8285$,
\begin{align*}
R^b_{\mathcal A}-R^b_{\mathcal B}-2\sqrt2\kappa-12\varepsilon_4&>(3.1111-
0.0382)\kappa\\
&\quad-(2.8285+0.00077)\kappa>0.24\,\kappa
\end{align*}
at the outer variables of $U'$, which contradicts the previous display. So $S_X=0$ at the outer
variables of every $U'\in\varGamma$; since $U'$ is a completion of them
whose blocks off $y$ are calm, $y$ is rough at $U'$. By the factorisation of
Theorem~\ref{thm:lfmarkov}(i) and Fubini, the part of $Z_\perp(I)$ from
$X=\{y\}$ is at least $\int_\varGamma e^{-\lambda Q}\,d\nu_I>0$.
\end{proof}

So $Z_\perp$ is a genuine part of the weight, made of boundary values that
force a rough block, and it is not a function of the calm law. It is
suppressed like a rough block, in the mean by
Proposition~\ref{prop:sfperp}(ii) and pointwise in the outer variables by
the bound of Theorem~\ref{thm:lfmarkov}(ii) on $K_X$; a bound on $Z_\perp(c)
/Z_\emptyset(c)$ uniform in $c$ is not proved.

The small-field part therefore stands as follows. The representation of the
calm weight as $e^{-\lambda q^{\rm lin}(\log c)}$ times local factors and a
polymer sum fails at every $\lambda>0.5472$ (Theorem~\ref{thm:sfgaugeobst}),
and, if $(M_W)_{AB}\ne0$, as a product of local factors at large $\lambda$
(Theorem~\ref{thm:sfgauss}); the leading term must be gauge invariant and,
under the same condition, nonlocal, and its linear propagator decays at
the explicit rate of
Theorem~\ref{thm:sfprop}. In the linear model the relative activities are
unbounded under the calm law at every $\lambda$ (Theorem~\ref{thm:sfshelllin}),
and for $\SU(2)$ at every $\lambda$ and $\kappa\le10^{-8}$
(Theorem~\ref{thm:sfshellsu2}), so the almost sure hypothesis of
Proposition~\ref{prop:sfrelative}(ii) fails in both, while in the linear
model their mean is at most $e^{-9.2|X|}$ for $\lambda\kappa^2
\ge16$, and the Gaussian layer of the step reproduces itself at every scale
with the same constants (Theorem~\ref{thm:sfglstep},
Corollaries~\ref{cor:sfglscales} and~\ref{cor:sfglshell} below); and
$Z_\perp(I)>0$ for $\SU(2)$ (Theorem~\ref{thm:sfperp}). Not
proved are a local expansion around a gauge-invariant leading term, a
bound in the mean on the relative activities in the shell for $\SU(2)$, and
a bound on $Z_\perp/Z_\emptyset$ uniform in $c$.

\paragraph*{The Gaussian layer of the step.}
The linear model of Theorem~\ref{thm:sfshelllin} is the Gaussian layer of
the step. This paragraph expands it around its Gaussian form at every scale.
The thresholds are placed on the fluctuation about the minimiser of the form
at given averages, the background, and not on the field. With this choice
the large-field remainder does not depend on the coarse field, its relative
weights are bounded by $e^{-9.2}$ per block for $\lambda\kappa_{\rm f}^2\ge
16$, uniformly in the coarse field, the volume and the scale, and the only
hypothesis on the form, that it dominates the plaquette form, is reproduced
by the step. The conditioning on boundary values, which defeats the almost
sure bound in Theorem~\ref{thm:sfshelllin}, is replaced by Royen's Gaussian
correlation inequality, used in the mean over the boundary values. The
$\SU(2)$ step is not treated, and the nonlocality of the Gaussian form is
not decided here; Remark~\ref{rem:sfglsu2} states what the $\SU(2)$ step
needs beyond this paragraph.

Let $\Lambda$ be a torus of even side at least four, with the blocks
$B(y)$ of Definition~\ref{def:blockgauge}, coarse torus $\Lambda'$, tree
links and active links as there, and $\Pi(y)$ the $96$ plaquettes owned by
the block $y$ (Lemma~\ref{lem:lfowned}). Let $\mathcal A(\Lambda)$ be the
space of real fields on the active links, $Q_\Lambda(\varphi)=\sum_p
(d\varphi)_p^2$ over the plaquettes of $\Lambda$, and $V:\mathcal A(\Lambda)
\to\R^{\Lambda'\times\{0,\dots,3\}}$ the block averages. For a real field
$\gamma$ on the coarse links put $\mathcal V_\gamma=\{\varphi\in\mathcal A
(\Lambda):V(\varphi)=\gamma\}$, with Lebesgue measure $m_\gamma$ in the
coordinates given by the values on the links other than the path links, as
in the linear model. Since the path link of a pair enters its average alone,
with coefficient $\frac18$, and enters no other average, $\mathcal V_\gamma$
is not empty and $m_\gamma$ is the image of $m_0$ under $\psi\mapsto\varphi_0
+\psi$ for every $\varphi_0\in\mathcal V_\gamma$. The proofs of
Theorem~\ref{thm:blockgap}, of Lemma~\ref{lem:blocktree} and of
Proposition~\ref{prop:effective}(i),~(ii) use only the plaquettes and links
of one block and of two neighbouring blocks, and their counts are the same
on such a torus; so they hold on $\Lambda$, and on $\Lambda'$ when its side
is even and at least four.

\begin{definition}\label{def:sfglclass}
$\mathcal G(\Lambda)$ is the set of positive semidefinite quadratic forms
$q$ on $\mathcal A(\Lambda)$ with $q\ge Q_\Lambda$. For $q\in\mathcal G
(\Lambda)$ and $\lambda>0$, $\mu_q$ is the probability measure on
$\mathcal V_0$ with density $Z_q^{-1}e^{-\lambda q}$ with respect to $m_0$,
where $Z_q=\int_{\mathcal V_0}e^{-\lambda q}\,dm_0$.
\end{definition}

The restriction of $Q_\Lambda$ to $\mathcal A(\Lambda)$ belongs to
$\mathcal G(\Lambda)$.

\begin{lemma}\label{lem:sfglsplit}
Let $q\in\mathcal G(\Lambda)$ and $\lambda>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $Z_q<\infty$. For every $\gamma$ the form $q$ has a unique minimiser
$\varphi^*_q(\gamma)$ on $\mathcal V_\gamma$, which is linear in $\gamma$,
and with $q'(\gamma)=q(\varphi^*_q(\gamma))$,
\[
q\bigl(\varphi^*_q(\gamma)+\psi\bigr)=q'(\gamma)+q(\psi)\qquad
(\psi\in\mathcal V_0).
\]
\item $q'(\gamma)\ge Q_{\Lambda'}(\gamma)$ for every real field $\gamma$ on
the coarse links. If the side of $\Lambda'$ is at least four, the restriction
of $q'$ to $\mathcal A(\Lambda')$ belongs to $\mathcal G(\Lambda')$. If
$q(\varphi+d\tilde h)=q(\varphi)$ for every function $\tilde h$ constant on
the blocks, then $q'(\gamma+d'h)=q'(\gamma)$ for every function $h$ on the
coarse sites, where $(d'h)_{y,\mu}=h_y-h_{y+e_\mu}$.
\item For distinct plaquettes $p_1,\dots,p_n$ of $\Lambda$ the covariance
matrix $\Sigma$ of $((d\psi)_{p_1},\dots,(d\psi)_{p_n})$ under $\mu_q$
satisfies $\Sigma\le(2\lambda)^{-1}I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Theorem~\ref{thm:blockgap} with $W$ the set of all blocks, $q(\psi)
\ge Q_\Lambda(\psi)\ge\frac1{52}\sum_e\psi_e^2$ on $\mathcal V_0$, so $q$ is
positive definite there and $Z_q<\infty$. Fix $\varphi_0\in\mathcal
V_\gamma$ depending linearly on $\gamma$, for instance the field of
Proposition~\ref{prop:effective}(ii). The function $\psi\mapsto q(\varphi_0+
\psi)$ on $\mathcal V_0$ is a quadratic polynomial with positive definite
leading part, so it has a unique minimiser, a linear function of
$\varphi_0$. At the minimiser $\varphi^*$ the derivative vanishes:
$q(\varphi^*,\psi)=0$ for the bilinear form of $q$ and every $\psi\in
\mathcal V_0$, which gives the identity.

(ii) By Proposition~\ref{prop:effective}(i), $q'(\gamma)=q(\varphi^*_q
(\gamma))\ge Q_\Lambda(\varphi^*_q(\gamma))\ge Q_{\Lambda'}(V(\varphi^*_q
(\gamma)))=Q_{\Lambda'}(\gamma)$, and $q'$ is positive semidefinite as a
minimum of a positive semidefinite form over an affine family depending
linearly on $\gamma$. For $h$ on the coarse sites let $\tilde h$ equal $h_y$
on $B(y)$. Then $d\tilde h$ vanishes on the links inside the blocks, so
$d\tilde h\in\mathcal A(\Lambda)$, and $V(\varphi+d\tilde h)=V(\varphi)+
d'h$ by Lemma~\ref{lem:blocktree}(ii). So $\varphi\mapsto\varphi+d\tilde h$
maps $\mathcal V_\gamma$ onto $\mathcal V_{\gamma+d'h}$ and preserves $q$.

(iii) Identify $\mathcal V_0$ with $\R^N$ by the coordinates of $m_0$ and
write $q(\psi)=\psi^{\rm T}K\psi$ with $K$ positive definite. Then $\mu_q$ is
the centred Gaussian law with covariance $(2\lambda K)^{-1}$, and for a
linear function $\ell(\psi)=l^{\rm T}\psi$, by the Cauchy--Schwarz inequality
for the inner product of $K$,
\[
\Var_{\mu_q}(\ell)=\frac{l^{\rm T}K^{-1}l}{2\lambda}=\frac1{2\lambda}
\sup_{\psi\ne0}\frac{\ell(\psi)^2}{q(\psi)} .
\]
For $a\in\R^n$ and $\ell(\psi)=\sum_ia_i(d\psi)_{p_i}$, $\ell(\psi)^2\le
|a|^2\sum_i(d\psi)_{p_i}^2\le|a|^2Q_\Lambda(\psi)\le|a|^2q(\psi)$, as the
plaquettes are distinct. So $a^{\rm T}\Sigma a\le|a|^2/(2\lambda)$.
\end{proof}

\begin{lemma}\label{lem:sfgltail}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $Z$ is a centred real Gaussian variable with $\Var Z\le\sigma^2$,
then $\Pr(|Z|>s)\le e^{-s^2/(2\sigma^2)}$ for every $s\ge0$.
\item If $(Z_1,\dots,Z_n)$ is a centred Gaussian vector with covariance at
most $\sigma^2I$ and $s^2\ge\sigma^2$, then
\[
\Pr\Bigl(\sum_iZ_i^2>ns^2\Bigr)\le\Bigl(\frac{es^2}{\sigma^2}\Bigr)^{n/2}
e^{-ns^2/(2\sigma^2)} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) It suffices to take $\Var Z=\sigma^2>0$ and $\sigma=1$, since
$\Pr(|Z|>s)$ increases with the variance. Let $f(u)=e^{-u^2/2}-
\sqrt{2/\pi}\int_u^\infty e^{-v^2/2}dv$. Then $f(0)=0$, $f(u)\to0$ as
$u\to\infty$, and $f'(u)=e^{-u^2/2}(\sqrt{2/\pi}-u)$, so $f$ increases and
then decreases, and $f\ge0$ on $[0,\infty)$. (ii) Write the covariance as
$ODO^{\rm T}$ with $O$ orthogonal and $D$ diagonal with entries $d_i\le
\sigma^2$. Then $\sum_iZ_i^2$ has the law of $\sum_id_ig_i^2$ with
independent standard Gaussian $g_i$, and for $0\le\theta<1/(2\sigma^2)$,
$\E e^{\theta\sum_id_ig_i^2}=\prod_i(1-2\theta d_i)^{-1/2}\le(1-2\theta
\sigma^2)^{-n/2}$. By Markov's inequality the probability is at most
$(1-2\theta\sigma^2)^{-n/2}e^{-\theta ns^2}$, and $\theta=(1-\sigma^2/s^2)/
(2\sigma^2)$ gives the bound.
\end{proof}

Royen's Gaussian correlation inequality, in the form proved
in~\cite{LM17}, states that a centred Gaussian measure $\mu$ on $\R^N$ has
$\mu(K\cap K')\ge\mu(K)\mu(K')$ for any two closed convex sets $K$, $K'$
symmetric about the origin. Taking complements, $\mu(K'\setminus K)\le
\mu(K')\bigl(1-\mu(K)\bigr)$. For a slab $K$ and $K'$ an intersection of
slabs this is the inequality of \v{S}id\'ak.

\emph{Thresholds on the fluctuation.} Let $q\in\mathcal G(\Lambda)$,
$\lambda>0$ and $\kappa_{\rm f}>0$. For $\varphi\in\mathcal V_\gamma$ let
$\psi=\varphi-\varphi^*_q(\gamma)\in\mathcal V_0$ be its fluctuation. A block
$y$ of $\Lambda'$ is \emph{calm relative to the background} if $|(d\psi)_p|
\le\kappa_{\rm f}$ for every $p\in\Pi(y)$, and \emph{rough relative to the
background} otherwise; $R^{\rm f}(\varphi)$ is the set of these rough
blocks, and for $\psi\in\mathcal V_0$, $R^{\rm f}(\psi)$ is taken at
$\gamma=0$. For $X\subset\Lambda'$ put
\[
Z_X(\gamma)=\int_{\mathcal V_\gamma}e^{-\lambda q}\,\mathbf 1\{R^{\rm f}=X\}
\,dm_\gamma,\qquad\pi_X=\mu_q\{R^{\rm f}=X\},
\]
and, with $t=\lambda\kappa_{\rm f}^2$,
\[
\epsilon_1(t)=96\sqrt{2et}\,e^{-t},\qquad\epsilon(t)=\frac{\epsilon_1(t)}
{(1-e^{-t})^{96}} .
\]

\begin{theorem}\label{thm:sfglstep}
Let $q\in\mathcal G(\Lambda)$, $\lambda>0$, $\kappa_{\rm f}>0$ and $t=
\lambda\kappa_{\rm f}^2\ge\frac12$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every coarse field $\gamma$ and every $X\subset\Lambda'$,
\[
Z_X(\gamma)=Z_q\,\pi_X\,e^{-\lambda q'(\gamma)},
\]
and $\sum_X\pi_X=1$, so that $\int_{\mathcal V_\gamma}e^{-\lambda q}\,
dm_\gamma=\sum_XZ_X(\gamma)=Z_qe^{-\lambda q'(\gamma)}$.
\item For every set $Y$ of blocks, $\mu_q\{Y\cap R^{\rm f}=\emptyset\}\ge
(1-e^{-t})^{96|Y|}$; in particular $\pi_\emptyset\ge(1-e^{-t})^{96|
\Lambda'|}$.
\item For disjoint sets $X$, $Y$ of blocks,
\[
\mu_q\{X\subset R^{\rm f},\ Y\cap R^{\rm f}=\emptyset\}\le\epsilon_1(t)^{|X|}
\,\mu_q\{Y\cap R^{\rm f}=\emptyset\}.
\]
\item For every $X\subset\Lambda'$, $\pi_X\le\epsilon(t)^{|X|}\pi_\emptyset$.
\item $\epsilon$ decreases on $[\frac12,\infty)$, and $\epsilon(t)<e^{-9.2}$
for $t\ge16$.
\end{enumerate}
The bounds do not depend on $\gamma$, on the side of $\Lambda$ or on $q\in
\mathcal G(\Lambda)$.
\end{theorem}

\begin{proof}
(i) By Lemma~\ref{lem:sfglsplit}(i) and the translation $\varphi=\varphi^*_q
(\gamma)+\psi$, which maps $m_0$ to $m_\gamma$,
\[
Z_X(\gamma)=e^{-\lambda q'(\gamma)}\int_{\mathcal V_0}e^{-\lambda q(\psi)}
\mathbf 1\{R^{\rm f}(\psi)=X\}\,dm_0(\psi),
\]
since $R^{\rm f}$ depends on $\varphi$ only through $\psi$. The events
$\{R^{\rm f}=X\}$ partition $\mathcal V_0$.

(ii) The event is the intersection of the slabs $\{|(d\psi)_p|\le\kappa_{\rm
f}\}$, $p\in\Pi(Y)$, which are closed, convex and symmetric, and $|\Pi(Y)|=
96|Y|$ by Lemma~\ref{lem:lfowned}(i). Removing one slab at a time with the
correlation inequality gives $\mu_q\ge\prod_p\mu_q\{|(d\psi)_p|\le\kappa_{\rm
f}\}$. By Lemma~\ref{lem:sfglsplit}(iii), $\Var(d\psi)_p\le(2\lambda)^{-1}$,
so by Lemma~\ref{lem:sfgltail}(i) each factor is at least $1-e^{-\lambda
\kappa_{\rm f}^2}$.

(iii) If $X\subset R^{\rm f}$, every $y\in X$ owns a plaquette $p_y$ with
$|(d\psi)_{p_y}|>\kappa_{\rm f}$; the $p_y$ are distinct, and $\sum_{y\in X}
(d\psi)_{p_y}^2>|X|\kappa_{\rm f}^2$. So $\{X\subset R^{\rm f}\}$ is
contained in the union, over the at most $96^{|X|}$ choices of $(p_y)_{y\in
X}$ with $p_y\in\Pi(y)$, of the events $E=\{\sum_y(d\psi)_{p_y}^2>|X|
\kappa_{\rm f}^2\}$. The complement of $E$ and $C_Y=\{Y\cap R^{\rm f}=
\emptyset\}$ are closed, convex and symmetric, so $\mu_q(E\cap C_Y)\le
\mu_q(E)\mu_q(C_Y)$ by the correlation inequality. By
Lemma~\ref{lem:sfglsplit}(iii) the covariance of $((d\psi)_{p_y})_{y\in X}$
is at most $(2\lambda)^{-1}I$, and Lemma~\ref{lem:sfgltail}(ii) with
$\sigma^2=(2\lambda)^{-1}$, $s=\kappa_{\rm f}$, $s^2/\sigma^2=2t\ge1$ and
$n=|X|$ gives $\mu_q(E)\le(2et)^{|X|/2}e^{-t|X|}$.

(iv) Let $Y=\Lambda'\setminus X$. By (iii), $\pi_X\le\mu_q\{X\subset R^{\rm
f},\ Y\cap R^{\rm f}=\emptyset\}\le\epsilon_1^{|X|}\mu_q(C_Y)$. By the
correlation inequality and (ii), $\pi_\emptyset=\mu_q(C_X\cap C_Y)\ge
\mu_q(C_X)\mu_q(C_Y)\ge(1-e^{-t})^{96|X|}\mu_q(C_Y)$, and $\mu_q(C_Y)>0$.

(v) The derivative of $\log\epsilon(t)$ is $\frac1{2t}-1-\frac{96e^{-t}}
{1-e^{-t}}<0$ for $t>\frac12$. With $\log96=5\log2+\log3$ and the bounds
on $\log2$, $\log3$ of the proof of Theorem~\ref{thm:lfkp}(ii),
\[
\log\epsilon_1(16)=\tfrac{15}2\log2+\log3-15.5<-9.20278 .
\]
As $e>2.7$, $e^{16}>2.7^{16}>7.9\cdot10^6$, and $-\log(1-x)\le x/(1-x)$
gives $-96\log(1-e^{-16})<10^{-4}$. So $\log\epsilon(16)<-9.2$.
\end{proof}

The large-field remainder of the Gaussian layer is therefore exact: the
weight of a fibre is the Gaussian factor $e^{-\lambda q'(\gamma)}$ times a
constant, the calm part carries the factor $\pi_\emptyset$, and the parts with
a rough region $X$ carry $\pi_X\le\epsilon(t)^{|X|}\pi_\emptyset$, none of
which depends on $\gamma$. The weights $\pi_X$ need not factorise over the
components of $X$, and no polymer representation of them is needed, since
they do not depend on the coarse field. For $t\ge16$ they satisfy the bound
$e^{-9|X|}$ that Theorem~\ref{thm:lfkp} asks of activities, and
$-\log\pi_\emptyset\le96|\Lambda'|e^{-t}/(1-e^{-t})$. Part (iii) is the
analogue of Theorem~\ref{thm:lfsuppression}(ii) without its hypothesis on the
exterior: the exterior is not fixed but integrated, under the condition that
it is calm.

\begin{corollary}\label{cor:sfglscales}
Let $\Lambda_0$ be a torus of side $2^m$, $m\ge2$, let $\Lambda_k$ be its
$k$-th coarse torus, $q_0=Q_{\Lambda_0}$, and for $k\le m-3$ let $q_{k+1}$ be
the restriction of $q_k'$ to $\mathcal A(\Lambda_{k+1})$. Then for $0\le k
\le m-2$, $q_k\in\mathcal G(\Lambda_k)$, $q_k$ is invariant under the
gauge transformations of $\Lambda_k$ that are constant on its blocks, and
Theorem~\ref{thm:sfglstep} holds at the scale $k$ with the same $\lambda$,
the same $\kappa_{\rm f}$ and the same $\epsilon(t)$.
\end{corollary}

\begin{proof}
$Q_{\Lambda_0}$ is invariant under all gauge transformations. For $k\le
m-3$ the side of $\Lambda_{k+1}$ is even and at least four, and
Lemma~\ref{lem:sfglsplit}(ii) passes both properties from $q_k$ to
$q_{k+1}$: the gauge transformations of $\Lambda_{k+1}$ constant on its
blocks are of the form $d'h$.
\end{proof}

So the hypotheses of the Gaussian layer reproduce themselves exactly: the
form at the next scale again dominates the plaquette form of its lattice,
the coupling $\lambda$ does not change, and every constant of
Theorem~\ref{thm:sfglstep} is the same at every scale. The restriction to
$\mathcal A(\Lambda_{k+1})$ is the tree gauge of the coarse field. By the
gauge invariance in Lemma~\ref{lem:sfglsplit}(ii), and since every coarse
field is $\gamma_0+d'h$ with $\gamma_0\in\mathcal A(\Lambda_{k+1})$ by
Lemma~\ref{lem:blocktree}(i) on $\Lambda_{k+1}$, the weight
$e^{-\lambda q_k'}$ is determined by its values on $\mathcal
A(\Lambda_{k+1})$, as the weight of $\SU(2)$ is by Lemma~\ref{lem:sfgaugeinv}.

\emph{The shell in the mean.} At $\gamma=0$ the background vanishes and
the thresholds relative to the background are the thresholds of the linear
model. For $X\subset T$ with components $X_i$ let $K^{\rm lin}_{X_i}$ and
$S^{\rm lin}_{X_i}$ be the integrals of Theorem~\ref{thm:lfmarkov}(i) and of
the calm weight $S_{X_i}$, formed in the linear model at $\gamma=0$ as
$K^{\rm lin}_X$ and $S^{\rm lin}_X$ are for $X=\{y\}$, and $\rho^{\rm lin}
_{X_i}=K^{\rm lin}_{X_i}/S^{\rm lin}_{X_i}$, defined almost surely under the
calm law $\mu^\circ$ of the linear model.

\begin{corollary}\label{cor:sfglshell}
In the linear model on the torus $\Lambda_L$ with $\gamma=0$, let $\kappa>0$
and $\lambda\kappa^2\ge\frac12$. For every nonempty $X\subset T$ with
components $X_i$,
\[
\E_{\mu^\circ}\Bigl[\prod_i\rho^{\rm lin}_{X_i}\Bigr]\le\epsilon(\lambda
\kappa^2)^{|X|},
\]
and $\mu^\circ\{\prod_i\rho^{\rm lin}_{X_i}>R\}\le\epsilon(\lambda\kappa^2)
^{|X|}/R$ for $R>0$. For $\lambda\kappa^2\ge16$ the mean is at most
$e^{-9.2|X|}$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:sfkernel} and the factorisation of
Theorem~\ref{thm:lfmarkov}(i) concern only which links a factor involves, so
they hold in the linear model, and as in the proof of
Proposition~\ref{prop:sfrelative}(i) the law of the outer variables of $X$
under $\mu^\circ$ has density $Z^{-1}_\emptyset\varPhi_X\prod_iS^{\rm lin}
_{X_i}$ with respect to Lebesgue measure on them, where $Z_\emptyset=\int
e^{-\lambda Q}\prod_ys_y\,dm_0$. Hence
\[
\E_{\mu^\circ}\Bigl[\prod_i\rho^{\rm lin}_{X_i}\Bigr]\le Z_\emptyset^{-1}
\int\varPhi_X\prod_iK^{\rm lin}_{X_i},
\]
and
\[
Z_\emptyset^{-1}\int\varPhi_X\prod_iK^{\rm lin}_{X_i}=\frac{\int
e^{-\lambda Q}\,\mathbf 1\{R=X\}\,dm_0}{\int e^{-\lambda Q}\,\mathbf 1\{R=
\emptyset\}\,dm_0}=\frac{\pi_X}{\pi_\emptyset},
\]
the last for $q=Q_{\Lambda_L}$, $\gamma=0$ and $\kappa_{\rm f}=\kappa$, where
the rough set $R$ of the linear model is $R^{\rm f}$. Apply
Theorem~\ref{thm:sfglstep}(iv),~(v) and Markov's inequality.
\end{proof}

So in the linear model the relative activities are not essentially bounded
under the calm law (Theorem~\ref{thm:sfshelllin}) but are bounded in the
mean, with the explicit bound $\epsilon(\lambda\kappa^2)^{|X|}$, uniformly in
the volume and for every $X$; the boundary values of
Theorem~\ref{thm:sfshelllin}, at which the ratio is large, have calm-law
probability at most $\epsilon^{|X|}/R$. This is the mean form asked for in
Remark~\ref{rem:sfconditioning}. In the mean the regress of
Remark~\ref{rem:sfshell} does not arise, because the outer variables are
integrated and not fixed in the shell.

\emph{The sharp threshold away from $\gamma=0$.} For $\gamma\ne0$ the
threshold of the linear model is placed on $\varphi=\varphi^*_q(\gamma)+
\psi$. When the background is calm with a margin, the sharp calm weight
lies within the factor $\pi_\emptyset$ of the Gaussian form.

\begin{proposition}\label{prop:sfglbackground}
Let $L\ge32$ and $q=Q_{\Lambda_L}$, and for a coarse field $\gamma$ let
$\kappa_c(\gamma)$ be the largest $|(d'\gamma)_P|$ over the coarse
plaquettes $P$. Then for every plaquette $p$ of $\Lambda_L$,
\[
\bigl|(d\varphi^*_q(\gamma))_p\bigr|\le K_*\,\kappa_c(\gamma),\qquad K_*<
1.64\cdot10^{19}.
\]
\end{proposition}

\begin{proof}
In the notation of Theorem~\ref{thm:sfprop}, $\varphi^*_q(\gamma)=L_0\gamma-
PH^{-1}B^{\rm T}\gamma$. By Proposition~\ref{prop:effective}(ii) every
plaquette of $L_0\gamma$ is $0$ or a curvature $(d'\gamma)_P$, and since
$\gamma^{\rm T}Bv=\sum_p(dL_0\gamma)_p(dPv)_p$,
\[
(B^{\rm T}\gamma)_i=\sum_p(dL_0\gamma)_p(dPe_i)_p,\qquad|(B^{\rm T}\gamma)_i|
\le12\sqrt2\,\kappa_c(\gamma),
\]
by the bound $\sum_p|(dPe_i)_p|\le6\cdot2\sqrt2$ of the proof of
Theorem~\ref{thm:sfprop}(i). With $\sum_j|(dPe_j)_p|\le4p_1$ from the same
proof and $S_H=\max_i\sum_j|(H^{-1})_{ij}|$,
\[
\bigl|(d\varphi^*_q(\gamma))_p\bigr|\le\bigl(1+48\sqrt2\,p_1S_H\bigr)\kappa_c
(\gamma)=\bigl(1+\bar SS_H\bigr)\kappa_c(\gamma).
\]
By Theorem~\ref{thm:sfprop}(ii) at $\alpha=\frac1{500}$, $|(H^{-1})_{ij}|\le
66.3\,e^{-\alpha d(i,j)}$. A block carries $17+28=45$ coordinates, and at
most $(2d+1)^4-(2d-1)^4=64d^3+16d$ blocks lie at distance $d\ge1$ from a
given one. With $x=e^{-\alpha}$, $\sum_{d\ge1}dx^d\le(1-x)^{-2}$ and
$\sum_{d\ge1}d^3x^d=x(1+4x+x^2)(1-x)^{-4}\le6(1-x)^{-4}$, and $1-x\ge\alpha-
\alpha^2/2$ gives $(1-x)^{-1}<500.51=:r$, so $r^2<250511$ and $r^4<6.2756
\cdot10^{10}$. Hence
\begin{align*}
S_H&\le66.3\cdot45\bigl(1+384r^4+16r^2\bigr)\\
&<66.3\cdot45\cdot2.4100\cdot10^{13}<7.20\cdot10^{16},
\end{align*}
and $K_*=1+\bar SS_H<1+227.40\cdot7.20\cdot10^{16}<1.64\cdot10^{19}$.
\end{proof}

The constant is far from the truth. It comes from bounding $H^{-1}$ by
the slow rate $\frac1{500}$ of Theorem~\ref{thm:sfprop}, and it is used only
to state the margin condition below in terms of the coarse field.

\begin{corollary}\label{cor:sfglsharp}
Let $q\in\mathcal G(\Lambda)$, $0<\kappa_{\rm f}<\kappa$, $t=\lambda
\kappa_{\rm f}^2\ge\frac12$, and let $\gamma$ be a coarse field whose
background has $|(d\varphi^*_q(\gamma))_p|\le\kappa-\kappa_{\rm f}$ for every
plaquette $p$; for $q=Q_{\Lambda_L}$ and $L\ge32$ this holds when $\kappa_c
(\gamma)\le(\kappa-\kappa_{\rm f})/K_*$. Let $Z^{\rm lin}_\emptyset(\gamma)=
\int_{\mathcal V_\gamma}e^{-\lambda q}\prod_ys_y\,dm_\gamma$, where $s_y$ is
the indicator that every plaquette of $\Pi(y)$ has $|(d\varphi)_p|\le
\kappa$. Then
\[
0\le-\log Z^{\rm lin}_\emptyset(\gamma)-\lambda q'(\gamma)+\log Z_q\le
-\log\pi_\emptyset\le\frac{96|\Lambda'|e^{-t}}{1-e^{-t}} .
\]
\end{corollary}

\begin{proof}
Since $\prod_ys_y\le1$, Theorem~\ref{thm:sfglstep}(i) gives the upper
bound $Z^{\rm lin}_\emptyset(\gamma)\le Z_qe^{-\lambda q'(\gamma)}$. If every block is
calm relative to the background, then $|(d\varphi)_p|\le|(d\varphi^*_q
(\gamma))_p|+|(d\psi)_p|\le\kappa$ for every $p$, so $\prod_ys_y\ge\mathbf 1
\{R^{\rm f}=\emptyset\}$ and $Z^{\rm lin}_\emptyset(\gamma)\ge Z_\emptyset
(\gamma)=Z_q\pi_\emptyset e^{-\lambda q'(\gamma)}$. Finally Theorem~\ref
{thm:sfglstep}(ii) and $-\log(1-x)\le x/(1-x)$.
\end{proof}

So on the coarse fields whose background is calm with the margin
$\kappa_{\rm f}$, the sharp calm weight of the linear model is the Gaussian
form up to a factor between $\pi_\emptyset$ and one, and this factor costs at
most $96e^{-t}/(1-e^{-t})$ per block. This is a bound on the total, not a
local representation of $\gamma\mapsto-\log Z^{\rm lin}_\emptyset(\gamma)-
\lambda q'(\gamma)$. With the sharp threshold the calm events at
$\gamma\ne0$ are not symmetric, the correlation inequality does not apply to
them, and the comparison of the proof of Theorem~\ref{thm:sfglstep}(iv)
leaves the factor $(1-e^{-t})^{-96|\Lambda'|}$, which is not uniform in the
volume. This is why the thresholds are placed on the fluctuation.

\begin{remark}[what the $\SU(2)$ step needs beyond the Gaussian
layer]\label{rem:sfglsu2}
Theorem~\ref{thm:sfglstep} and its corollaries concern the linear model
only. A one-step expansion of the calm weight $Z_\emptyset(c)$ of $\SU(2)$ as
a Gaussian factor times a polymer remainder with the same properties is not
proved here, and the following parts of it are missing.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{The background.} The minimiser of $Q$ on the fibre $F_c$ of the
cut-off average, its existence and uniqueness near the linear minimiser,
and a bound of its plaquettes by the coarse curvature, the nonlinear
analogue of Proposition~\ref{prop:sfglbackground}. By
Theorem~\ref{thm:sfgaugeobst} the leading term must be invariant under
coarse gauge transformations, so the background is needed for every $c$ in
the class of Corollary~\ref{cor:sfcoarse}, not only for $c$ near $I$.
\item \emph{The non-Gaussian density.} In the chart of
Theorem~\ref{thm:fibrechart}(iii) around the background, the constrained
law has the density $e^{-\lambda Q(\Phi(\eta))-\psi(\eta)}$, a log-concave
perturbation of a Gaussian law for large $\lambda$; the mass outside the
chart is not bounded (Remark~\ref{rem:fibrechartopen}(a)).
\item \emph{The conditioning bound.} Royen's inequality, used in
Theorem~\ref{thm:sfglstep}(ii)--(iv), is a property of Gaussian measures.
A strongly log-concave law conditioned on a convex set is again strongly
log-concave, with the same constant, and concentrates about its conditional
mean; so the missing input for $\SU(2)$ is a bound on the conditional means
of the plaquette fluctuations, uniform in the convex conditioning event.
\item \emph{Locality.} The Gaussian form $q'$ is not of finite range. Its
kernel decays at the first step by Theorem~\ref{thm:sfprop}(iv), and its
decay at the later scales of Corollary~\ref{cor:sfglscales} is not proved.
Whether it couples blocks three apart is the question whether
$(M_W)_{AB}$ of Theorem~\ref{thm:sfgauss} vanishes, and $(M_W)_{AB}\ne0$ is not
proved by hand (Remark~\ref{rem:sfgaussvalue}).
\item \emph{Thresholds at all scales.} With thresholds on the fluctuation at
every scale, a fine plaquette is a sum of the lifts of the fluctuations of
all scales and of the last background. A bound of these lifts, which would
connect Corollary~\ref{cor:sfglscales} with the single-scale thresholds of
Theorem~\ref{thm:lfmarkov}, is not proved.
\end{enumerate}
\end{remark}

\paragraph*{The next step.}
To repeat the step at the coarse scale with constants $(\lambda_1,
\kappa_1)$, the proofs above need three properties of the weight
$e^{-A_1(c)}$ in place of $e^{-\lambda Q}$:
(H1) it is a product of nonnegative factors attached to the coarse blocks,
each depending on $c$ within distance one, up to a polymer expansion of the
kind just described;
(H2) the factor of a block that owns a coarse plaquette with $\delta(c_P,I)
>\kappa_1$ is at most $e^{-\lambda_1\kappa_1^2}$ times the calm weight,
with $\lambda_1\kappa_1^2-8\log M-c_1(\lambda_1,1)\ge9$;
(H3) the averages of calm coarse fields are calm.
Item (H3) holds at every step for $\kappa_1<\kappa_c$, since
Proposition~\ref{prop:smallframessharp}(iv) is a statement about one field
on any lattice; the threshold then grows by $16.003$ per step, or by
$4\cdot1.023$ along the composed average of Theorem~\ref{thm:defectscales}.
The suppression actually available for (H2) is inherited from the fine
scale, as follows.

\begin{proposition}\label{prop:lfinherited}
Let $G=\SU(2)$, $\kappa<\kappa_c$ and $j\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\delta(c_P,I)>16.003\kappa$, then $N(P)$ meets $\Pi(R(U))$. Each
rough block meets at most $2310$ witness regions, so at most $2310|R(U)|$
coarse plaquettes exceed $16.003\kappa$. On them the kernels carry
$e^{-\lambda Q^{(i)}/C_*}$, that is, the coupling $\lambda/C_*$.
\item Let $\rho\le1.023\cdot10^{-4}$, $\rho_0=\rho/(1.01\cdot1.023\cdot4^j)$,
and call a fine block rough at level $\rho_0$. By
Lemma~\ref{lem:scalewitness} and Theorem~\ref{thm:islandswide}(i), every
bad block of scale $j$ has a rough fine block among the $m_j=(17\cdot2^{j-1}
-2)^4$ blocks that meet its box. A fine block meets the boxes of at most
$H_j$ blocks of scale $j$, with $H_j$ as in that lemma. Hence for a set
$Y$ of blocks of scale $j$ and $a_0>0$,
$\sum_Xe^{-a_0|X|}\le e^{-A_j|Y|}$, where the sum runs over the sets $X$
of fine blocks inside the union of the boxes of $Y$ that meet every box,
and
\[
A_j=\max_{s>0}\Bigl(\frac{a_0-s}{H_j}-m_j\log(1+e^{-s})\Bigr).
\]
\item With $a_0=a(\beta_W/4,\rho_0)$ and $\rho=10^{-4}$, $A_j\ge9$ holds for
$\beta_W\ge\beta^{\rm pw}_j$, where $\beta^{\rm pw}_1=2.733\cdot10^{14}$,
$\beta^{\rm pw}_2=4.393\cdot10^{15}$ and $\beta^{\rm pw}_3=1.095\cdot
10^{17}$, and for $\beta_W\ge2.90\cdot10^{13}\cdot16^j$ whenever $1\le j\le
30$; $A_j<9$ for $\beta_W<1.57\cdot10^{13}\cdot16^j$. For every $\beta_W\in
[10^{22},10^{42}]$, the largest $j\le30$ with $\beta_W\ge2.90\cdot10^{13}
\cdot16^j$ satisfies $k_*-j\in\{1,2\}$, with $k_*$ as in
Corollary~\ref{cor:defectscales}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is Lemma~\ref{lem:lfcoarseenergy} and Theorem~\ref{thm:lfmarkov}(ii),
with $N_{\rm ov}=1441$. (ii) The box of
Lemma~\ref{lem:scalewitness} has $17\cdot2^j-4$ points per coordinate, from
an even to an odd coordinate, so it meets $\frac12(17\cdot2^j-4)$ fine
blocks per coordinate. A witness plaquette with corner in the box is owned
by one of these. The number of boxes met by a fine block is the count of
that lemma for the two cubes of the block per coordinate, which is $H_j$. A set $X$ meeting all the boxes of $Y$
has $|X|\ge|Y|/H_j$ and lies in a set of at most $m_j|Y|$ blocks. So the
sum is at most $\sum_{k\ge|Y|/H_j}\binom{m_j|Y|}ke^{-a_0k}\le e^{-(a_0-s)
|Y|/H_j}(1+e^{-s})^{m_j|Y|}$.

(iii) Let $\lambda=\beta_W/4$, $b=16^{-j}\beta_W$ and $c=1.01\cdot1.023$, so
that $\lambda\rho_0^2=b/(4c^2\cdot10^8)$ with $4.27025<4c^2<4.27026$, and,
with $L_p=\log p$ as in the proof of Theorem~\ref{thm:lfkp}(ii), $\log
\lambda=\log b+(4j-2)L_2$. By that proof $a_0\ge\lambda\rho_0^2-67.5\log
\lambda-K_0$ with $K_0<953.06$. Taking $e^s=m_jH_j$ in the maximum, and
using $m_j\log(1+1/(m_jH_j))\le1/H_j$,
\[
A_j\ge\frac{a_0-1-\log(m_jH_j)}{H_j}.
\]
So $A_j\ge9$ holds when $E(b)\ge R_j$, where
\begin{gather*}
E(b)=\frac b{4c^2\cdot10^8}-67.5\log b,\\
R_j=954.06+9H_j+\log(m_jH_j)+67.5(4j-2)L_2 .
\end{gather*}
$E$ increases for $b>3\cdot10^{10}$. Since $m_j<17^4\,2^{4j-4}$ and $\log17
<4L_2+\frac1{16}$, $\log(m_jH_j)<\frac14+(4j+24)L_2$ for $j\le2$ and
$<\frac14+(4j+12)L_2+8L_3$ for $j\ge3$; so $R_1<37931.3$, $R_2<38121.3$, $R_3<
60496.7$, and $R_j\le R_{30}<65624.6$ for $1\le j\le30$. With $\log(1.728
\cdot10^{13})=6L_2+3L_3+10\log10$, $\log(2.7\cdot10^{13})=3L_3+12\log10$
and $\log(3\cdot10^{13})=L_3+13\log10$ as upper bounds for $\log b$, $E(b)$
exceeds $37938$ at $b=2.733\cdot10^{14}/16$, $38127$ at $b=4.393\cdot
10^{15}/16^2$, $60505$ at $b=1.095\cdot10^{17}/16^3$ and $65816$ at
$b=2.90\cdot10^{13}$, which gives the thresholds. Conversely $A_j<a_0/H_j<
\lambda\rho_0^2/H_j$, since $\log M\ge0$ and $c_1(\lambda,1)>0$, so $A_j
\ge9$ needs $b>9H_j\cdot4c^2\cdot10^8\ge36864\cdot4.27025\cdot10^8>1.57\cdot
10^{13}$.

For the last assertion let $j$ be that largest integer, so that $16^j\le
\beta_W/(2.90\cdot10^{13})<16^{j+1}$, and $1\le j\le23$ because $2.90\cdot
10^{13}\cdot16<10^{22}$ and $2.90\cdot10^{13}\cdot16^{24}>10^{42}$. By
Corollary~\ref{cor:defectscales}, $X=10^{-4}/(1.01\rho(\beta_W))$ satisfies
$16^{k_*}\le X^2<16^{k_*+1}$ with $X^2=10^{-8}\beta_W/(1.0201\cdot96(\log
\beta_W+C_1))$, and $57<\log\beta_W+C_1<104$, since $C_1=C_0+\frac16(9L_2
+2L_5)$ with $C_0\in[4.90816,4.90817]$ (proof of
Theorem~\ref{thm:islandthreshold}). Hence
\begin{gather*}
16^{k_*-j}\le\frac{X^2}{16^j}<\frac{16\cdot2.90\cdot10^{13}X^2}{\beta_W}
<\frac{4.64\cdot10^6}{97.92\cdot57}<16^3,\\
16^{k_*-j}>\frac{X^2}{16^{j+1}}\ge\frac{2.90\cdot10^{13}X^2}{16\beta_W}>
\frac{2.90\cdot10^5}{1567\cdot104}>1,
\end{gather*}
and $k_*-j\in\{1,2\}$.
\end{proof}

So the next step stands as follows.
Theorem~\ref{thm:islandswide} gives (H3) up to $a_{k_*}/8$ as a statement
about probabilities under the Wilson measure: the labels of the composed
average are rare. It gives neither (H1) nor (H2), which concern the
weight $e^{-A_1}$ for every coarse field. Proposition~\ref{prop:lfinherited}(iii)
reaches $a_{k_*}/4$, but it bounds sums of fine kernels with entropy of
$\ell^\infty$ adjacency rather than of the joining distance of the islands,
and only for activities of the form $e^{-a_0|X|}$ relative to the calm
weight, the hypothesis that is not proved. In both cases the suppression at
scale $j$ is the fine one at the radius $\rho_0\propto4^{-j}$, that is, the
coupling $\lambda/16^{j}$ in units of the scale-$j$ threshold. By
Proposition~\ref{prop:constantcurvature}, fine witnesses carry it no further
than $a_{k_*}$. Iterating the step instead loses the factor $C_*$ of
Theorem~\ref{thm:lfaction}(i), or $H_j\ge4096$ in
Proposition~\ref{prop:lfinherited}(ii), at every scale. What the iteration
needs is (H2) with $\lambda_1\ge(1-\varepsilon_1)\lambda$ and summable
$\varepsilon_k$, a lower bound $A_1\ge(1-\varepsilon)\lambda S_1$ on large
fields, local and relative to the calm weight. That requires a coarse
energy for $\SU(2)$ at every scale, of the kind
Proposition~\ref{prop:torusenergy} gives for torus-valued fields. It is not
proved here, and this subsection gives no bound on the mass gap.

Theorem~\ref{thm:islandwindow} is a union bound over the window, and its
conclusion concerns every island of $W$, so it is void in windows of
more than $10^{28166}$ blocks. The data of Theorem~\ref{thm:manyislands} do not need islands as
their units: the sets $I_u$ are any pairwise separated sets of blocks
off which every block of $\Lambda$ is good. If the islands are grouped into
clusters whose separation grows with their size, the island sums and the
weighted Dobrushin condition hold in every configuration of the labels, on
every torus and in every window. The rarity of the bad blocks then
enters only through the size of the clusters, and it bounds that size
block by block, with no union bound over a window.

\begin{definition}[clusters of bad blocks]\label{def:clusters}
Let $R\ge2s+8$ be an integer and $\kappa>0$, and put $g(m)=(3/\kappa)\log
m$ and $\ell_m=R+2g(m)$ for $m\ge1$. A partition $\mathcal P$ of a finite
set $B$ of blocks of the torus is \emph{separated} if
\begin{equation}\label{eq:clusterrule}
\dist(U,V)>R+g(\lvert U\rvert)+g(\lvert V\rvert)
\end{equation}
for all distinct $U,V\in\mathcal P$.
\end{definition}

\begin{lemma}[clusters]\label{lem:clusters}
Let $B$ be a finite set of blocks of the torus.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Among the separated partitions of $B$ there is a finest one; its
parts are the \emph{clusters} of $B$. Starting from the partition into
single blocks and merging, in any order, two parts that
violate~\eqref{eq:clusterrule}, one reaches it after finitely many
merges.
\item Two blocks of $B$ at distance at most $R$ lie in one cluster; in
particular every island formed with the joining distance $2s+8$ lies in
one cluster, and distinct clusters are at distance more than $R$.
\item A cluster of $m$ blocks is connected in the graph on $B$ in which
two blocks are adjacent when their distance is at most $\ell_m$; its
blocks lie within distance $(m-1)\ell_m$ of each other.
\item If some cluster has more than $M_1$ blocks, then $B$ contains a set
of between $M_1+1$ and $2M_1$ blocks that is connected in the graph of
distance at most $\ell_{M_1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\mathcal Q$ be finer than a separated partition $\mathcal P$, and
let $U,V\in\mathcal Q$ violate~\eqref{eq:clusterrule}. If $U\subset U'$ and
$V\subset V'$ with distinct $U',V'\in\mathcal P$, then, since $g$
increases,
\[
\dist(U',V')\le\dist(U,V)\le R+g(\lvert U'\rvert)+g(\lvert V'\rvert),
\]
which contradicts the separation of $\mathcal P$; so $U\cup V$ lies in one
part of $\mathcal P$, and the partition obtained by merging $U$ and $V$ is
again finer than $\mathcal P$. The partition $\{B\}$ is separated, so the
merging starts below every separated partition and stays below it at each
step. Each merge lowers the number of parts, so the process stops, at a
separated partition finer than every separated partition, which is
therefore the finest one and does not depend on the order of the merges.
(ii) Two single blocks at distance at most $R$
violate~\eqref{eq:clusterrule}, since $g(1)=0$, so by the first step of
(i) they lie in one part of every separated partition. An island is
connected through steps of length at most $2s+8\le R$. The last assertion
is~\eqref{eq:clusterrule} with $g\ge0$.
(iii) By induction over the merges, every part of $m$ blocks of an
intermediate partition is connected at distance $\ell_m$: a single block
is, and if $U$ and $V$ are merged, with $\lvert U\rvert+\lvert V\rvert=m$,
then $\dist(U,V)\le R+g(\lvert U\rvert)+g(\lvert V\rvert)\le\ell_m$, while
$U$ and $V$ are connected at distances $\ell_{\lvert U\rvert},\ell_{\lvert
V\rvert}\le\ell_m$. Two blocks of a connected set of $m$ blocks are joined
by a path of at most $m-1$ steps.
(iv) Consider the first merge of the process of (i) that produces a part
of more than $M_1$ blocks. It merges two parts of at most $M_1$ blocks
each, at distance at most $R+2g(M_1)=\ell_{M_1}$, and each of them is
connected at distance $\ell_{M_1}$ by (iii).
\end{proof}

\begin{theorem}[the island sums for clusters]\label{thm:clustercomparison}
Let $s\ge1$, $r\le8\cdot10^{-5}$, $0\le\vartheta<1$, $\kappa=2(1-\vartheta)
\alpha_G$, $R\ge2s+8$, and form the clusters of the set of bad blocks of
the torus with these $R$ and $\kappa$. Let the data be those of
Theorem~\ref{thm:manyislands} on a set $\Lambda$ of blocks, under its
hypotheses, with $I_u=U_u\cap\Lambda$ for distinct clusters $U_u$,
$u\in\mathcal I$, every bad block of $\Lambda$ lying in some $I_u$. Put
\begin{gather*}
c_1=\frac{1920}{\beta_W}\bar\Lambda_2^2r^2\cdot45(2s+7)^4
e^{\kappa(2s+9)},\\
\tau=c_1e^{-\kappa R/2}\sigma(\kappa/2),
\end{gather*}
with $\bar\Lambda_2$ as before Theorem~\ref{thm:islandwindow} and
$\sigma(\cdot)$ as in Proposition~\ref{prop:islandmass}, and for
$u\in\mathcal I$ let $\hat T_u=\sum_{v\in\mathcal I\setminus\{u\}}
\varDelta_{uv}e^{2\vartheta\alpha_G\ell(u,v)}$, with $\ell$ the
pseudometric of Corollary~\ref{cor:islandchains}. Then, for every
configuration of the labels:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\hat T_u\le\tau$ for every $u\in\mathcal I$; hence $S_a,S_b\le\tau$,
the sums $T_a,T_b$ of Corollary~\ref{cor:islandchains} are at most $\tau$,
and
\[
\varDelta_{ab}\le\min\bigl\{\tau,\ c_1e^{-\kappa R/2}e^{-\kappa\dist(I_a,
I_b)/2}\bigr\};
\]
\item $\varDelta_*\le\varDelta_{ab}+\frac14\tau^2$, and if $\tau<4$ the
weighted Dobrushin condition of Corollary~\ref{cor:islandchains} holds with
$\theta\le\tau/4$ and
\[
\varDelta_*\le\varDelta_{ab}+\frac{e^{-2\vartheta\alpha_G\ell(a,b)}
\tau^2}{4-\tau};
\]
\item for $\beta_W\ge\beta_0>0$ at fixed $R$, $\tau(\beta_W)\le(\beta_W/
\beta_0)\,\tau(\beta_0)$.
\end{enumerate}
At $\rho=2.17\cdot10^{-16}$, $r=43\rho$ and $\beta_W=\beta^*$ of
Theorem~\ref{thm:islandwindow}: for $s=1$, $\log_{10}c_1\le21.74$ and
$\tau\le10^{-1047}$ at $\vartheta=0$, $R=10^7$, and $\tau\le10^{-1045}$ at
$\vartheta=\frac12$, $R=2\cdot10^7$; for $s=5$, $\tau\le10^{-1045}$ and
$\tau\le10^{-1044}$ at the same $\vartheta$ and $R$. By (iii) the same
bounds hold at $\beta_W\ge\beta^*$ with $R$ replaced by $R+\lceil(2/\kappa)
\log(\beta_W/\beta^*)\rceil$.
\end{theorem}

\begin{proof}
\emph{The data.} The sets $I_u$ are pairwise disjoint and, by
Lemma~\ref{lem:clusters}(ii), at distance more than $R\ge2s+8$, so
$w_{uv}\ge2s+8$, and every block of $\Lambda$ outside $\bigcup_uI_u$ is
good. The proof of Lemma~\ref{lem:lambdatwo} bounds the norm of
$\partial_{x_u}\nabla_z\mathcal U$ by the largest sum, over one $x_u$-link
or one $z$-link, of the norms of the blocks of that matrix, and these are
determined by the plaquettes at one link; as in the paragraph before
Theorem~\ref{thm:islandwindow}, it applies to each $I_u$ and gives
$\Lambda_2\le\bar\Lambda_2$. Every $x_u$-link is based in a block at
distance at most $s+3$ from $I_u$, so $n_u\le45(2s+7)^4\lvert I_u\rvert
\le45(2s+7)^4m_u$, where $m_u=\lvert U_u\rvert$.

\emph{One pair.} Let $u\ne v$ and $d=\dist(I_u,I_v)$, so that $w_{uv}-2s-8
=d-2s-9\ge0$ and $\ell(u,v)\le d-2s-9$. Since $2\alpha_G-2\vartheta
\alpha_G=\kappa$,
\[
\varDelta_{uv}e^{2\vartheta\alpha_G\ell(u,v)}\le c_1\sqrt{m_um_v}\,
e^{-\kappa d} .
\]
By~\eqref{eq:clusterrule}, $d\ge\dist(U_u,U_v)>R+g(m_u)+g(m_v)$, so
that
\[
e^{-\kappa d}\le e^{-\kappa d/2}e^{-\kappa R/2}(m_um_v)^{-3/2},
\]
since $e^{-\kappa g(m)/2}=m^{-3/2}$. Hence
\[
\varDelta_{uv}e^{2\vartheta\alpha_G\ell(u,v)}\le c_1e^{-\kappa R/2}\,
\frac{e^{-\kappa d/2}}{m_um_v}\le\frac{c_1e^{-\kappa R/2}}{m_u}\,
e^{-\kappa d/2}.
\]
\emph{The sum.} For $v\ne u$ let $y_v$ be a block of $I_v$ nearest to
$I_u$; distinct $v$ give distinct $y_v$, and $e^{-\kappa\dist(I_u,I_v)/2}
\le\sum_{x\in I_u}e^{-\kappa\dist(x,y_v)/2}$. Summing over $v$ and using
the preimages of the proof of Proposition~\ref{prop:islandmass}(ii),
\[
\sum_{v\ne u}e^{-\kappa\dist(I_u,I_v)/2}\le\lvert I_u\rvert\,
\sigma(\kappa/2)\le m_u\,\sigma(\kappa/2),
\]
so $\hat T_u\le\tau$. The sums $S_a$, $T_a$ and the row sums of the
corollary are sums of terms of $\hat T_a$ or $\hat T_q$, with factors at
most one in the case of $S_a$, and $\varDelta_{ab}$ is one term of
$\hat T_a$; the second bound on $\varDelta_{ab}$ is the bound of one pair
with $m_am_b\ge1$ and $e^{-2\vartheta\alpha_G\ell(a,b)}\le1$. This
proves (i).

(ii) The first form of $\varDelta_*$ in Theorem~\ref{thm:manyislands} and
(i) give the first bound. By $\tanh t\le t$, the sum of
Corollary~\ref{cor:islandchains} at $q$ is at most $\frac14\hat T_q\le
\tau/4$, so $\theta\le\tau/4<1$, and the corollary with $T_a,T_b\le\tau$
gives the second.

(iii) $\bar\Lambda_2(\beta)/\beta$ decreases, so $\bar\Lambda_2(\beta_W)
\le(\beta_W/\beta_0)\bar\Lambda_2(\beta_0)$ and $\bar\Lambda_2^2/\beta_W$
grows at most linearly.

\emph{The numbers.} Let $L_p=\log p$ with the bounds of the proof of
Theorem~\ref{thm:lfkp}(ii); the same series at $x=\frac1{21}$ and
$\frac1{73}$ gives $\log\frac{11}{10}$ and $\log\frac{37}{36}$ to within
$10^{-10}$, so $2.39789527<L_{11}<2.39789528$ and $3.61091791<L_{37}<
3.61091792$. The function $g(\beta)=\beta\rho^2/16-6(\log\beta+C_0)-\lvert
\log q^*\rvert$ increases for $\beta>96/\rho^2$ and $\beta^*$ is its
largest zero, with $C_0<4.90817$ (proof of
Theorem~\ref{thm:islandthreshold}) and $\rho^2=4.7089\cdot10^{-32}$. Since
$N_s<(4s+17)^4$,
\[
\lvert\log q^*\rvert<H\bigl(L_2+8\log(4s+17)\bigr)+1+4L_{11}+4L_2+4L_3,
\]
which is below $32481.69$ for $s=1$, with $\log21=L_3+L_7$, and below
$38354.08$ for $s=5$. At $\beta_1=1.1221\cdot10^{37}$, $\beta_1\rho^2/16>
33024.10$ and, with $\log1.1221<\log\frac98$, $6(\log\beta_1+C_0)<541.33$,
so $g(\beta_1)>1$; at $\beta_5=1.3217\cdot10^{37}$, $\beta_5\rho^2/16>
38898.45$ and, with $\log1.3217<\log\frac43$, $6(\log\beta_5+C_0)<542.35$,
so $g(\beta_5)>2$. Hence $\beta^*<\beta_s$ for $s=1,5$. As $\bar\Lambda_2^2
/\beta_W=(99.0001+4.65\cdot10^6/\beta_W)^2\beta_W$ increases with
$\beta_W$, and $e^x\le1+x+x^2$ for $0\le x\le1$, at $\beta_W=\beta^*$
\[
c_1\le1920\cdot99.0002^2\cdot43^2\cdot45(2s+7)^4\bigl(1+x+x^2\bigr)
\beta_s\rho^2,
\]
where $x=\kappa(2s+9)$.
For $s=1$ this is below $5.4581\cdot10^{21}$ at $\vartheta=0$ and
$5.4431\cdot10^{21}$ at $\vartheta=\frac12$, and for $s=5$ below $8.2171
\cdot10^{22}$ and $8.1779\cdot10^{22}$. In particular $\log_{10}c_1<21.74$
for $s=1$, $\vartheta=0$, as $5.4581<3^7/400$ and $7L_3-4L_2-2L_5<0.74\log
10$. By the proof of Proposition~\ref{prop:islandmass}, $\sigma(\kappa/2)
\le1+384(\kappa/2-\kappa^2/8)^{-4}+16(\kappa/2-\kappa^2/8)^{-2}$, which is
below $9.8354\cdot10^{16}$ at $\vartheta=0$, $\kappa/2=2.5\cdot10^{-4}$, and
below $1.5733\cdot10^{18}$ at $\vartheta=\frac12$. In all four cases
$\kappa R/2=2500$, and $e^{-2500}<10^{-1085.736}$ since $1085.736\log10<
2500$. The product $c_1\sigma(\kappa/2)$ is below $5.37\cdot10^{38}<
10^{38.736}$ for $s=1$, $\vartheta=0$, as $\log5.4=3L_3-L_5<0.736\log10$;
below $10^{40}$ for $s=1$, $\vartheta=\frac12$ and for $s=5$, $\vartheta=
0$; and below $1.3\cdot10^{41}<10^{41.736}$ for $s=5$, $\vartheta=
\frac12$. This gives the four bounds on $\tau$.
\end{proof}

The theorem has no exceptional event: the conditions that
Theorem~\ref{thm:islandwindow} obtains outside probability
$10^{-28166}\lvert W\rvert$ hold for the clusters in every window of every
size. What the rarity has to give is that the clusters are small, and this
is a statement about one block at a time. Write $U(y)$ for the cluster of
a bad block $y$ and $I(y)$ for its island.

\begin{theorem}[the size of the clusters]\label{thm:clustersizes}
Let $G=\SU(2)$, $s\ge1$, $\rho$, $r$, $\eta$, $\beta^*$, $q^*$, $M=11^4$
and $H=6^4$ be as in Theorem~\ref{thm:islandwindow}, $\beta_W\ge\beta^*$,
$p=q_\rho(\beta_W)\le q^*$, $A=eMHp$, and form the clusters of the bad
blocks of a torus of $L^4$ blocks with $R\ge2s+8$ and $\kappa>0$. Put
$N_5=11^4-1$, $N_\ell=(2\ell+1)^4-1$ for $\ell\ge5$, and
\[
\nu_\ell=4\bigl(N_5+N_\ell A^{1/2}\bigr)A^{1/(2H)} .
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every block $y$ and $m\ge1$,
$\mu_L\{y\in B,\ \lvert U(y)\rvert=m\}\le A^{(H+1)/(2H)}\nu_{\ell_m}^{m-1}$.
\item If $\nu_{\ell_{M_1}}<1$, then
\[
\begin{split}
\mu_L\{&\text{a cluster has more than }M_1\text{ blocks}\}\\
&\le\frac{L^4A^{(H+1)/(2H)}\nu_{\ell_{M_1}}^{M_1}}{1-\nu_{\ell_{M_1}}}.
\end{split}
\]
\item If $1\le m_0\le M_1$ and $\nu_{\ell_{M_1}}<1$, then
$\mu_L\{y\in B,\ U(y)\ne I(y)\}$ is at most
\[
\begin{split}
&(2(m_0-1)\ell_{m_0}+1)^4(2\ell_{m_0}+1)^4(Mp)^2\\
&+\frac{A^{(H+1)/(2H)}\nu_{\ell_{M_1}}^{m_0}}{1-\nu_{\ell_{M_1}}}
+\epsilon_{M_1},
\end{split}
\]
with $\epsilon_{M_1}$ the bound of (ii).
\end{enumerate}
At $\rho=2.17\cdot10^{-16}$, $\beta_W=\beta^*$, $s=1$, $\vartheta=0$,
$\kappa=2\alpha_G$, $R=10^7$ and $M_1=10^{10^{1700}}$: $\ell_{M_1}\le
10^{1705}$, $\nu_\ell\le0.2130$ for every $\ell\le\ell_{M_1}$, the bound of
(ii) is at most $L^4\,10^{-0.67M_1}$, and (iii) with $m_0=10^5$ gives
\[
\mu_L\{y\in B,\ U(y)\ne I(y)\}\le10^{-28126}+L^4\,10^{-0.67M_1}.
\]
At $\vartheta=\frac12$, $R=2\cdot10^7$ the first term is at most
$10^{-28124}$. For $s=5$, $\nu_\ell\le0.0222$, the bound of (ii) is at most
$L^4\,10^{-1.65M_1}$, and the first term of (iii) is at most
$10^{-33227}$ at $\vartheta=0$, $R=10^7$ and $10^{-33224}$ at $\vartheta=
\frac12$, $R=2\cdot10^7$. The
same numbers hold at $\beta_W\ge\beta^*$ with $R$ replaced by
$R+\lceil(2/\kappa)\log(\beta_W/\beta^*)\rceil$.
\end{theorem}

\begin{proof}
(i) By Lemma~\ref{lem:clusters}(iii), on the event $U(y)$ is a set $S\ni
y$ of $m$ bad blocks, connected at distance $\ell=\ell_m$. Let $S_1,\dots,
S_k$ be the components of $S$ in the graph of distance at most $5$; they
are pairwise at distance at least $6$, so Step~1 of the proof of
Theorem~\ref{thm:islandwindow} gives
\[
\mu_L(S\subset B)\le\prod_iA^{\lceil\lvert S_i\rvert/H\rceil}\le
A^{k/2+m/(2H)},
\]
since $\lceil n/H\rceil\ge\frac12(1+n/H)$ and $A<1$. Choose a spanning
tree of $S$ formed by spanning trees of the $S_i$ at distance $5$ and
$k-1$ further edges of length at most $\ell$, which exist because $S$ is
connected at distance $\ell$. A walk of $2(m-1)$ steps around the tree
from $y$ recovers $S$: it is fixed by the positions of the $m-1$ forward
steps, at most $4^{m-1}$ choices, by which $k-1$ of them are long, at most
$\binom{m-1}{k-1}$, and by their offsets, $N_5$ for a short step and
$N_\ell$ for a long one. Summing over $k$,
\[
\begin{split}
\mu_L\{&y\in B,\ \lvert U(y)\rvert=m\}\\
&\le A^{\frac12+\frac m{2H}}\sum_{k=1}^m4^{m-1}\binom{m-1}{k-1}
N_5^{m-k}N_\ell^{k-1}A^{\frac{k-1}2}\\
&=A^{\frac12+\frac m{2H}}\bigl(4(N_5+N_\ell A^{1/2})\bigr)^{m-1},
\end{split}
\]
which is (i).
(ii) By Lemma~\ref{lem:clusters}(iv) some block lies in a set of $m\in
(M_1,2M_1]$ bad blocks connected at distance $\ell_{M_1}$; the count of
(i) with $\ell=\ell_{M_1}$, summed over $m>M_1$ and over the $L^4$ blocks,
gives (ii).
(iii) If $\lvert U(y)\rvert>m_0$, either $\lvert U(y)\rvert\le M_1$,
which by (i) and $\nu_{\ell_m}\le\nu_{\ell_{M_1}}$ for $m\le M_1$ has
probability at most the second term, or some cluster has more than $M_1$
blocks. If $\lvert U(y)\rvert\le m_0$ and $U(y)$ contains a second island,
then $U(y)$, connected at distance $\ell_{m_0}$, has an edge between
blocks $z,z'$ of different islands: $z$ lies within distance
$(m_0-1)\ell_{m_0}$ of $y$, and $2s+9\le\dist(z,z')\le\ell_{m_0}$. Step~1
of the proof of Theorem~\ref{thm:islandwindow} with $S_1=\{z\}$,
$S_2=\{z'\}$ gives $(Mp)^2$, and a union bound over $z$ and $z'$ gives
the first term.

For $\beta_W=t\beta^*$, $t\ge1$, Step~6 of the proof of
Theorem~\ref{thm:islandwindow} gives $\log(p/q^*)\le f(\beta_W)-f(\beta^*)
\le6\log t-32481(t-1)$, since $\beta^*\rho^2/16>\lvert\log q^*\rvert>
32481$ for $s=1$ and $s=5$, by the bounds below. With $R$ raised by
$\lceil(2/\kappa)\log t\rceil\le1+(2/\kappa)\log t$, the length
$\ell_{m_0}\ge R$ is multiplied by at most $1+10^{-7}+4\cdot10^{-4}\log t$,
and the first term of (iii) by at most $(1+10^{-7}+4\cdot10^{-4}\log t)^8
t^{12}e^{-64962(t-1)}<1+10^{-6}$, since $\log t\le t-1$; the margins below
absorb this factor. The factor $N_\ell$ in $\nu_\ell$ grows by a power of
$1+\log t$ that $A^{1/2}$ absorbs, and the other factors decrease.

\emph{The numbers.} Let $L_p=\log p$ with the bounds of the proofs of
Theorems~\ref{thm:lfkp}(ii) and~\ref{thm:clustercomparison}. By the
definition of $q^*$, with $N_s=(4s+17)^4-1$ as in
Theorem~\ref{thm:islandwindow}, $A\le eMHq^*=(2N_s^2)^{-H}$ and $Mp\le Mq^*=(2N_s^2)^{-H}
/(eH)$. From $4\log(4s+17)-1/N_s\le\log N_s<4\log(4s+17)$, $\log(2N_s^2)$
exceeds $25.049316$ at $s=1$ and $29.580489$ at $s=5$, while $\log(eH)=1+4L_2+4L_3>
8.167037$. Let $s=1$ and $\vartheta=0$, so $\kappa=5\cdot10^{-4}$, $6/\kappa
=12000$ and $\ell_{M_1}=10^7+12000\cdot10^{1700}\log10<10^{1705}$; at
$\vartheta=\frac12$, $\ell_{M_1}<2\cdot10^7+24000\cdot10^{1700}\log10<
10^{1705}$ as well. Since $2N_1^2=75644940800>275000^2$, $A^{1/(2H)}<
1/275000$, and $A^{1/2}<10^{-6998}$ as $2N_1^2>10^{11}/1.5>10^{10.8}$, by $1.5^5<10$; with $N_\ell<
10^{6822}$ for $\ell\le10^{1705}$,
\[
\nu_\ell<\frac{4\cdot14640}{275000}+10^{-176}<0.2130<\frac{16}{75}<
10^{-0.67},
\]
the last since $\log\frac{16}{75}=4L_2-L_3-2L_5<-0.67\log10$. As
$A^{(H+1)/(2H)}<10^{-6998}$ and $1/(1-\nu_\ell)<2$, the bound of (ii) is at
most $L^4\,10^{-0.67M_1}$. In (iii), $\ell_{m_0}=10^7+60000\log10<
10138156$ and $(2(m_0-1)\ell_{m_0}+1)(2\ell_{m_0}+1)<4.125\cdot10^{19}=
\frac{33}8\cdot10^{19}$, so the logarithm of the first term is below
\begin{multline*}
4\bigl(L_3+L_{11}-3L_2+19\log10\bigr)\\
-2592\cdot25.049316-2\cdot8.167037<-64763.49,
\end{multline*}
while $28126\log10<64762.51$; the second term is below $10^{-6998}\cdot
0.213^{10^5}$, so the sum of the first two terms is below $10^{-28126}$.
At $\vartheta=\frac12$, $R=2\cdot10^7$, $\ell_{m_0}<20276311$, the product
is below $1.65\cdot10^{20}=3\cdot5\cdot11\cdot10^{18}$, and the logarithm of
the first term is below $4(L_3+L_5+L_{11}+18\log10)-2592\cdot25.049316-2
\cdot8.167037<-64757.95<-28124\log10$. For $s=5$, $2N_s^2>2650000^2$ gives
$\nu_\ell<4\cdot14640/2650000+10^{-176}<0.0222<\frac1{45}<10^{-1.65}$, since
$\log\frac1{45}=-2L_3-L_5<-1.65\log10$, hence the bound of (ii); and the
logarithm of the first term of (iii) is below $4(L_3+L_{11}-3L_2+19\log10)-
2592\cdot29.580489-2\cdot8.167037<-76508.29<-33227\log10$ at
$\vartheta=0$, and, with the bracket $4(L_3+L_5+L_{11}+18\log10)$ of
$\vartheta=\frac12$, below $-76502.75<-33224\log10$ at $\vartheta=
\frac12$.
\end{proof}

On a torus of at most $10^{M_1/2}$ blocks, $M_1=10^{10^{1700}}$, the
theorem gives, outside probability $10^{-M_1/10}$, that no cluster has
more than $M_1$ blocks, and the expected number of blocks of a window $W$
that lie in a cluster other than a single island is at most
$\lvert W\rvert(10^{-28126}+10^{-M_1/10})$ for $s=1$: a density, not a
union bound. Theorems~\ref{thm:clustercomparison}
and~\ref{thm:clustersizes} thus remove the window size from the island
comparison of item~(ii) of Sec.~\ref{ssec:remains}, given the labels and
with clusters as the units. The size of the torus remains only in the term $\epsilon_{M_1}$
of Theorem~\ref{thm:clustersizes}, at sizes far beyond any other in this
paper. The next proposition shows that a separation growing
with the size of the units is needed, and where the count of (i) stops.

\begin{proposition}[the reach of the clusters]\label{prop:clusterreach}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $R'\ge2s+8$ and $m\ge1$, and on a torus of side at least
$2(m+2)(R'+1)$ let the bad blocks be $u_i=iR'e_1$ and $v_i=u_i+(-1)^i
(R'+1)e_2$, $1\le i\le m$. In the finest partition of these blocks into
parts at mutual distance more than $R'$, the $u_i$ form one part $U$ and
each $v_i$ is a part $V_i$, and with $c_0=\frac{1920}{\beta_W}
\bar\Lambda_2^2r^2\cdot45(2s+7)^4e^{-2\alpha_G(R'-2s-8)}$,
\[
\sum_i\bar\varDelta_{UV_i}=c_0m^{3/2},\qquad
\sum_{i,j}\bar\varDelta_{u_jv_i}\ge c_0m .
\]
So no partition whose parts are separated by a distance independent of
their size bounds the sums $\hat T_u$, through $\bar\varDelta$ either for
the parts or for their islands, uniformly in the configuration.
\item With $A=eMHq^*$, $s=1$: $\nu_\ell<1$ for $\log_{10}\ell\le1763.2$
and $\nu_\ell>1$ for $\log_{10}\ell\ge1763.3$, and $N_\ell A\ge1$ for
$\log_{10}\ell\ge3524.5$. For $\ell_{M_1}$ beyond the first value the
count of Theorem~\ref{thm:clustersizes}(i) is void, and beyond the second
the bound $N_\ell A$ on the expected number of bad blocks within distance
$\ell$ of a block exceeds one.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Consecutive $u_i$ are at distance $R'$ and so lie in one part; the
distance of $v_i$ to $u_j$ is $\max\{\lvert i-j\rvert R',R'+1\}$, and to
$v_j$, $j\ne i$, at least $\min\{2R',2R'+2\}>R'$, so the finest partition
is the one stated, with $\dist(U,V_i)=R'+1$ and $w_{UV_i}=R'$. The
neighbourhoods of radius $s+3$ of the $u_i$ are disjoint, since
$R'>2s+6$, so $\bar n_U=45\,m(2s+7)^4$ and $\bar n_{V_i}=45(2s+7)^4$,
which gives the first identity. The pair $(u_i,v_i)$ alone contributes
$c_0$ to the second sum. Both sums grow without bound in $m$ at fixed
$R'$.
(ii) $\nu_\ell<1$ is $N_\ell<A^{-1/2}(A^{-1/(2H)}/4-N_5)$. By the
definition of $q^*$, $A=(2N_1^2)^{-H}$, so $A^{-1/(2H)}=\sqrt2N_1\in(275036,
275037)$, as $275036^2<2N_1^2=75644940800<275037^2$, and $A^{-1/(2H)}/4-N_5$
lies between $54000=2^43^35^3$ and $54675=3^75^2$. With the
bounds of the proof of Theorem~\ref{thm:clustersizes},
$25.049316<\log(2N_1^2)<25.049327$, so the logarithm of the right side lies
between $16242.85$ and $16242.88$. For $\log_{10}\ell\le1763.2$, $\log
N_\ell<4\log(2\cdot10^{1763.2}+1)<4(L_2+1763.2\log10)+10^{-1000}<16242.45$,
and for
$\log_{10}\ell\ge1763.3$, $\log N_\ell\ge4(L_2+1763.3\log10)>16243.36$. For
$\log_{10}\ell\ge3524.5$, $\log N_\ell>32464.6>H\log(2N_1^2)=-\log A$. The
expected
number of bad blocks among the $N_\ell$ blocks within distance $\ell$ of a
block is at most $N_\ell A$.
\end{proof}

The count of Theorem~\ref{thm:clustersizes} stops at $M_1$, and the factor
$L^4$ in its term $\epsilon_{M_1}$ cannot be removed: on every large
enough torus the clusters of the bad blocks percolate. Two facts give
this. Every block is bad with a conditional probability bounded below,
by the finite energy of the Wilson measure, and the separation of the
clusters grows with their size, which Proposition~\ref{prop:clusterreach}(i)
and Proposition~\ref{prop:separationneed} below show to be necessary.
What replaces the clusters of the torus are the clusters of the bad
blocks of a window. Lemma~\ref{lem:clusters}(i)--(iii) and their proofs
use of $g$ only that it is nondecreasing and nonnegative, and so does the
next lemma; for such $g$ the clusters are formed by~\eqref{eq:clusterrule}
and $\ell_m=R+2g(m)$.

\begin{lemma}[subsets and absorption]\label{lem:clustermono}
Let $g\ge0$ be nondecreasing.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $B'\subset B$ are finite sets of blocks, every cluster of $B'$
lies in a cluster of $B$.
\item If $C$ is a cluster of $B$ and $z\in B$ has $\dist(z,C)\le
R+g(\lvert C\rvert)$, then $z\in C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\mathcal P$ be the partition of $B$ into its clusters and
$\mathcal P'$ the partition of $B'$ into the nonempty sets $U\cap B'$,
$U\in\mathcal P$. For distinct $U,V\in\mathcal P$ meeting $B'$,
\[
\begin{split}
\dist(U\cap B',V\cap B')&\ge\dist(U,V)>R+g(\lvert U\rvert)+g(\lvert
V\rvert)\\
&\ge R+g(\lvert U\cap B'\rvert)+g(\lvert V\cap B'\rvert),
\end{split}
\]
since $g$ is nondecreasing, so $\mathcal P'$ is a separated partition of
$B'$. The partition of $B'$ into its clusters is finer than $\mathcal P'$
by Lemma~\ref{lem:clusters}(i), so each cluster of $B'$ lies in some
$U\cap B'\subset U$.
(ii) If $z$ lay in a cluster $V\ne C$, then $\dist(C,V)\le\dist(z,C)\le
R+g(\lvert C\rvert)+g(\lvert V\rvert)$, against~\eqref{eq:clusterrule}.
\end{proof}

\begin{lemma}[clusters of a window]\label{lem:windowclusters}
Let $\Lambda$ be a set of blocks of the torus, and form the clusters of
$B\cap\Lambda$, with $g$ and the parameters of
Theorems~\ref{thm:clustercomparison} and~\ref{thm:clustersizes}. Each of
them lies in a cluster of $B$, and:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Theorem~\ref{thm:clustercomparison} holds with $I_u=U_u$ for the
distinct clusters $U_u$ of $B\cap\Lambda$;
\item Theorem~\ref{thm:clustersizes} holds with $U(y)$ the cluster of $y$
in $B\cap\Lambda$, $I(y)$ the component of $y$ in $B\cap\Lambda$ at the
joining distance $2s+8$, and $L^4$ replaced by $\lvert\Lambda\rvert$, with
the same numbers.
\end{enumerate}
In a window $\Lambda$ of at most $10^{M_1/2}$ blocks, on a torus of any
size, no cluster of $B\cap\Lambda$ has more than $M_1$ blocks outside
probability $10^{-M_1/10}$, and for $s=1$ the expected number of blocks $y$
of $\Lambda$ with $U(y)\ne I(y)$ is at most $\lvert\Lambda\rvert
(10^{-28126}+10^{-M_1/10})$.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{lem:clustermono}(i). (i) The proof of
Theorem~\ref{thm:clustercomparison} uses of the clusters only that the
sets $U_u$ are distinct parts of a separated partition of a set of blocks
that contains every bad block of $\Lambda$, with $I_u=U_u\cap\Lambda$:
through Lemma~\ref{lem:clusters}(ii), through $\lvert I_u\rvert\le
\lvert U_u\rvert$, and through~\eqref{eq:clusterrule}. The clusters of
$B\cap\Lambda$ are such parts, with $I_u=U_u$. (ii) The proof of
Theorem~\ref{thm:clustersizes}(i) uses that $U(y)$ is connected at
distance $\ell_m$, which Lemma~\ref{lem:clusters}(iii) gives for the
clusters of $B\cap\Lambda$, and bounds $\mu_L(S\subset B)$ for each set
$S$ it counts. In (ii), Lemma~\ref{lem:clusters}(iv) applied to
$B\cap\Lambda$ gives a set of bad blocks containing a block of $\Lambda$,
and the union bound runs over the $\lvert\Lambda\rvert$ blocks of
$\Lambda$. In (iii) an edge of $U(y)$ between blocks of different
components of $B\cap\Lambda$ has length between $2s+9$ and $\ell_{m_0}$,
as before. For the last assertion, (ii) gives at most $\lvert\Lambda
\rvert10^{-0.67M_1}\le10^{-0.17M_1}$, and (iii) with $m_0=10^5$ gives the
bound for each block of $\Lambda$.
\end{proof}

\begin{lemma}[one link makes a block bad]\label{lem:onelinkbad}
Let $G=\SU(2)$, let the labels have radius $r\le\frac1{10}$, let $B$ be
the set of bad blocks of a torus under $\mu_L$, with the coarse field
$c=V^\sharp(U)$ of the configuration, and put $p_0=\frac12e^{-12\beta_W}$.
Let $\xi$ be a random set of blocks that contains each block
independently with probability $p_0$. Then $\mu_L(B\in\mathcal E)\ge
\mathbb P(\xi\in\mathcal E)$ for every increasing event $\mathcal E$, that
is, every set of sets of blocks that contains each superset of each of
its members.
\end{lemma}

\begin{proof}
In the tree gauge $\mu_L$ has density proportional to $\exp(\beta_W
\sum_p\frac12\ReTr U_p)$ with respect to the product of the Haar measures
on the active links (Sec.~\ref{ssec:pathblocks}). For a block $y$ let $k=
(y,1)$, with path link $\ell_k=U_{2y+e_1,1}$, let $f_y$ be the link
$(2y+e_1+e_2,1)$, a non-path private link of $k$, and put
\[
G_y=\bigl\{d(U_{f_y},\ell_k)>r+\tfrac\pi3\bigr\}.
\]
\emph{$G_y$ makes $y$ bad.} The link $(2y,1)$ is a tree link, so
$P_{2y}=\ell_k$, and by~\eqref{eq:cutoff} $c_k=\ell_ke^Y$ with $Y=\frac{
\chi_k}{16}\sum_x\log(\ell_k^{-1}P_x)$. If $\chi_k=0$, $c_k=\ell_k$. If
$\chi_k>0$, then $\delta(\ell_k^{-1}P_x,I)=\delta(P_x,\ell_k)<\rho_G=1$ for
every $x$, so $\lVert\log(\ell_k^{-1}P_x)\rVert<\pi/3$ by
Lemma~\ref{lem:logbound}, and $\lVert Y\rVert<\pi/3$; the eigenvalues of
$Y$ are $\pm i\theta$ with $\theta<\pi$, so $\log e^Y=Y$ and $d(c_k,
\ell_k)<\pi/3$. The reconstruction value of $f_y$ is $c_k$, and on $G_y$
\[
d(U_{f_y},c_k)\ge d(U_{f_y},\ell_k)-d(\ell_k,c_k)>r ,
\]
so $y$ is bad.

\emph{One link.} The link $f_y$ lies in six plaquettes, each contributing
$\beta_W\frac12\ReTr U_p\in[-\beta_W,\beta_W]$ to the exponent, so given
all the other active links the law of $U_{f_y}$ has a density with respect
to the Haar measure whose values lie within a factor $e^{12\beta_W}$ of
each other, hence a density at least $e^{-12\beta_W}$, and $G_y$ is the
complement of the ball of radius $r+\pi/3$ about $\ell_k$. For $\SU(2)$, by
Lemma~\ref{lem:haarsu2} and bi-invariance a ball of radius $\sqrt2\,t$
has Haar measure at most $\frac{2t^3}{3\pi}$. With $r+\pi/3\le1.15$, $t\le0.82$ and the measure is at most
$2\cdot0.552/(3\pi)<\frac12$. So the conditional probability of $G_y$
given all the other active links is at least $p_0$.

\emph{The coupling.} Enumerate the blocks as $y_1,\dots,y_n$ and put
$X_j=\mathbf 1_{G_{y_j}}$. The event $G_y$ depends only on the two private
links $\ell_k$ and $U_{f_y}$ of the pair $(y,1)$, which belong to no other
pair, so $X_1,\dots,X_{j-1}$ are functions of the active links other than
$U_{f_{y_j}}$, and $\mathbb P(X_j=1\mid X_1,\dots,X_{j-1})\ge p_0$. Let
$V_1,\dots,V_n$ be independent and uniform on $[0,1]$, and put
recursively $X'_j=\mathbf 1[V_j\le\mathbb P(X_j=1\mid X_{<j}=X'_{<j})]$
and $Y_j=\mathbf 1[V_j\le p_0]$. By induction on $j$ the vector $X'$ has
the law of $X$, while $Y_j\le X'_j$ and the $Y_j$ are independent with
mean $p_0$. With $G=\{y:X_y=1\}\subset B$, for increasing $\mathcal E$,
$\mu_L(B\in\mathcal E)\ge\mu_L(G\in\mathcal E)=\mathbb P(X'\in\mathcal E)
\ge\mathbb P(Y\in\mathcal E)$.
\end{proof}

The next theorem is about independent bad blocks of any density and any
separation that grows at least logarithmically. Two blocks of a cube of
side $a$, a translate of $\{0,\dots,a-1\}^4$, and of a neighbouring cube
of the same grid, one whose grid index differs by at most one in each
coordinate, are at distance at most $2a-1$.

\begin{theorem}[the clusters percolate]\label{thm:clusterpercolation}
Let $g\ge0$ be nondecreasing, $R\ge1$, $\gamma>0$, $c_0\ge0$, and suppose
$R+g(m)\ge\gamma\log m-c_0$ for every $m\ge1$.\footnote{The proof is a multiscale construction: the occupied boxes of
one scale are the sites of the next, and joining distances that grow like
the logarithm of the size connect them, as in hierarchical and long-range
percolation.} Let $0<p<1$ and let $\xi$
be a random set of blocks of a torus of side $L$ that contains each block
independently with probability $p$. Let $a_0\ge2$ be an integer with
$\gamma pa_0^3\ge24$ and $pa_0^4\ge23+4c_0/\gamma$, put $M_0=\lceil
e^{(2a_0+c_0)/\gamma}\rceil$ and, for $j\ge1$,
\begin{gather*}
K_j=\bigl\lfloor e^{pa_{j-1}^4/8}\bigr\rfloor,\qquad a_j=\bigl\lfloor
\gamma pa_{j-1}^4/8\bigr\rfloor,\\
\ell_j=\max\{M_0,K_ja_{j-1}\}.
\end{gather*}
Then $a_j\ge2a_{j-1}$, and $K_j$ and $\ell_j$ increase to infinity. For
$J\ge1$, $L\ge\ell_J$, a block $y$, $Q=y+\{0,\dots,\ell_J-1\}^4$ and a set
$\Lambda\supset Q$ of blocks, there is an event that depends only on
$\xi\cap Q$, of probability at least $\frac12p^{M_0}$, on which the
cluster of $y$ in $\xi\cap\Lambda$ contains the $M_0$ blocks $y+ie_1$,
$0\le i<M_0$, and has at least $K_J^4$ blocks.
\end{theorem}

\begin{proof}
\emph{The scales.} Write $a=a_{j-1}$. Since $\lfloor t\rfloor\ge t-1$ and
$\gamma pa^3\ge24$, $a_j\ge\gamma pa^4/8-1\ge3a-1\ge2a$, so $pa_j^4\ge
16pa^4$ and $\gamma pa_j^3\ge\gamma pa^3$; by induction $pa_j^4\ge
23\cdot16^j$, both conditions on $a_0$ hold for every $a_j$, and $K_j$ and
$\ell_j$ increase to infinity. As $e^{pa^4/8}\ge1$ and $\lfloor t\rfloor
\ge t/2$ for $t\ge1$, $\log K_j\ge pa^4/8-\log2$, so
\begin{equation}\label{eq:percreach}
\gamma\log K_j^4-c_0\ge\frac{\gamma pa^4}2-4\gamma\log2-c_0\ge
\frac{\gamma pa^4}4\ge2a_j-1 ,
\end{equation}
the middle step by $pa^4\ge16\log2+4c_0/\gamma$, as $16\log2<12$. The
boxes $y+\{0,\dots,K_ja_{j-1}-1\}^4$ and the segment $S_0=\{y+ie_1:0\le
i<M_0\}$ lie in $Q$, which $L\ge\ell_J$ embeds in the torus, and the distance of
the torus is at most that of $\Z^4$.

\emph{The events.} Let $E_0=\{S_0\subset\xi\}$. For $1\le j\le J$ divide
$y+\{0,\dots,K_ja_{j-1}-1\}^4$ into $K_j^4$ cubes of side $a_{j-1}$, the
first of which contains $y$, and let $E_j$ be the event that each of them
contains a block of $\xi\setminus S_0$. These events depend on $\xi\cap
Q$, $E_0$ on $\xi\cap S_0$ and the others on $\xi\cap(Q\setminus S_0)$. A
cube of side $a$ meets $S_0$ in at most $a$ blocks, so
\[
\mathbb P(E_j^c)\le K_j^4(1-p)^{a^4-a}\le e^{pa^4/2-pa^4+pa}\le
e^{-pa^4/4},
\]
as $a^3\ge4$. Summing, $\sum_{j\ge1}\mathbb P(E_j^c)\le\sum_{i\ge0}
e^{-23\cdot16^i/4}<e^{-5.75}(1+e^{-80})<0.004$, since $e^{5.75}>
e^5\cdot2>296$. By independence, $\mathbb P(E_0\cap\dots\cap E_J)\ge
p^{M_0}(1-0.004)\ge\frac12p^{M_0}$.

\emph{The cluster.} On this event let $C$ be the cluster of $y$ in
$\xi\cap\Lambda$. Consecutive blocks of $S_0$ are at distance $1\le R$,
so $S_0\subset C$ by Lemma~\ref{lem:clusters}(ii), and $R+g(\lvert C\rvert)
\ge\gamma\log M_0-c_0\ge2a_0$. Suppose $R+g(\lvert C\rvert)\ge2a_{j-1}-1$
for some $1\le j\le J$. Order the cubes of $E_j$ so that each is a
neighbour of an earlier one, the first containing $y$, and in each cube
other than the first choose a block of $\xi\setminus S_0$. If the earlier
cubes contain blocks of $C$, the chosen block of the next cube lies within
distance $2a_{j-1}-1\le R+g(\lvert C\rvert)$ of $C$, so it lies in $C$ by
Lemma~\ref{lem:clustermono}(ii). Hence every cube contains a block of
$C$, $\lvert C\rvert\ge K_j^4$, and $R+g(\lvert C\rvert)\ge\gamma\log
K_j^4-c_0\ge2a_j-1$ by~\eqref{eq:percreach}. Induction on $j$ gives
$\lvert C\rvert\ge K_J^4$.
\end{proof}

Fig.~\ref{fig:percolation} draws the construction and the clusters of a window.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_percolation.png}
\caption{Clusters of bad blocks, schematic, in three of the four dimensions.
(a)~The hierarchical construction of Theorem~\ref{thm:clusterpercolation}:
bad blocks grouped into clusters of the first level in boxes of side
$a_1$, and these joined into one cluster of the second level in a box of
side $a_2$; the joining distance grows like the logarithm of the size.
(b)~A window $\Lambda$ of the torus: a cluster of the torus that crosses
its boundary is cut into clusters of the window, the units of
Lemma~\ref{lem:windowclusters}.}
\label{fig:percolation}
\end{figure*}

\begin{corollary}[the bad blocks percolate]\label{cor:clusterpercolation}
Let $G=\SU(2)$, $r\le\frac1{10}$, $\beta_W>0$, and let $B$ be the set of
bad blocks of a torus of side $L$ under $\mu_L$. Let $g$, $R$, $\gamma$
and $c_0$ be as in Theorem~\ref{thm:clusterpercolation}, which for the
clusters of Definition~\ref{def:clusters} holds with $\gamma=3/\kappa$
and $c_0=0$, and let $p=p_0=\frac12e^{-12\beta_W}$, with $a_0$, $M_0$,
$K_j$, $\ell_j$ as there. Then for every $J\ge1$ and $L\ge\ell_J$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every block $y$ and every $\Lambda\supset y+\{0,\dots,\ell_J-1\}
^4$, in particular the torus, the cluster of $y$ in $B\cap\Lambda$ has at
least $\max\{M_0,K_J^4\}$ blocks with probability at least
$\frac12p_0^{M_0}$;
\item if $n\ge1$ is an integer with $n\ell_J\le L$, some cluster of $B$
has at least $K_J^4$ blocks with probability at least $1-(1-\frac12p_0^{
M_0})^{n^4}$.
\end{enumerate}
Hence, for every $K$, $\mu_L\{y\in B,\ \lvert U(y)\rvert>K\}\ge\frac12
p_0^{M_0}$ on every large enough torus, and the probability that some
cluster has more than $K$ blocks tends to one as $L\to\infty$. With
$\gamma=3/\kappa$, $c_0=0$ and $a_0=\lceil\max\{(24/(\gamma p_0))^{1/3},
(23/p_0)^{1/4},2\}\rceil$, if $\kappa\ge2.5\cdot10^{-4}$ and $\beta_W\ge
10^{37}$, then $\log M_0>e^{10^{37}}$, so $M_0>M_1=10^{10^{1700}}$.
\end{corollary}

\begin{proof}
For a set $\Lambda$ and a block $y$ the event that $y\in B$ and the
cluster of $y$ in $B\cap\Lambda$ has at least $K$ blocks is increasing,
by Lemma~\ref{lem:clustermono}(i), and so is the event that some cluster
of $B$ has at least $K$ blocks. (i) is Lemma~\ref{lem:onelinkbad} and
Theorem~\ref{thm:clusterpercolation}. (ii) Choose $n^4$ disjoint
translates $Q_i=y_i+\{0,\dots,\ell_J-1\}^4$. The events of
Theorem~\ref{thm:clusterpercolation} for $(y_i,Q_i,\Lambda=Q_i)$ depend on
disjoint parts of $\xi$, so they are independent; on each, the cluster of
$y_i$ in $\xi\cap Q_i$ has at least $K_J^4$ blocks, and it lies in a
cluster of $\xi$ by Lemma~\ref{lem:clustermono}(i). Then apply
Lemma~\ref{lem:onelinkbad}. The consequence follows since $K_J\to\infty$.
For the numbers, $a_0\ge(24/(\gamma p_0))^{1/3}=(48/\gamma)^{1/3}e^{4
\beta_W}$ and $\log M_0\ge2a_0/\gamma$. With $\gamma\le12000$, $2/\gamma
\ge1/6000$ and $(48/\gamma)^{1/3}\ge250^{-1/3}>\frac17$, so $\log M_0>e^{4
\beta_W}/42000>e^{4\beta_W-11}\ge e^{10^{37}}$, while $\log M_1=10^{1700}
\log10<10^{1701}<e^{10^{37}}$.
\end{proof}

Theorem~\ref{thm:clustersizes} is not affected: its bound (i) concerns
clusters of at most $M_1$ blocks, while the clusters of
Corollary~\ref{cor:clusterpercolation} have more than $M_0>M_1$ blocks, and
its bound (ii) grows with $L^4$. The corollary shows that this growth is
not an artefact of the union bound. The next proposition shows that no
choice of the separation avoids it while keeping the island sums
bounded.

\begin{proposition}[the separation the sums need]\label{prop:separationneed}
Let $g\ge0$ be nondecreasing, $R\ge2s+8$ with $R>2g(1)$, and form the
clusters with~\eqref{eq:clusterrule}. For $m\ge1$ put $h=R+\lfloor g(m)+
g(1)\rfloor+1$, and on a torus of side at least $2(m+2)(h+1)$ let the bad
blocks be $u_i=iRe_1$ and $v_i=u_i+(-1)^ihe_2$, $1\le i\le m$. Then the
clusters are $U=\{u_1,\dots,u_m\}$ and $V_i=\{v_i\}$, and with
$\bar\varDelta$ for clusters as in Proposition~\ref{prop:clusterreach} and
$c_2=b_*\cdot45(2s+7)^4e^{-2\alpha_G(R+g(1)-2s-8)}$,
\[
\sum_i\bar\varDelta_{UV_i}\ge c_2\,m^{3/2}e^{-2\alpha_Gg(m)} .
\]
If these sums are at most $\tau_g$ for every $m$, then $R+g(m)\ge\gamma
\log m-c_0$ for every $m$, with $\gamma=3/(4\alpha_G)$ and $c_0=\max\{0,
(2\alpha_G)^{-1}\log(\tau_g/c_2)\}$, and the conclusions of
Corollary~\ref{cor:clusterpercolation} hold for these clusters.
\end{proposition}

\begin{proof}
The distances are $\dist(u_i,u_j)=\lvert i-j\rvert R$, $\dist(v_i,u_j)=
\max\{\lvert i-j\rvert R,h\}$, and $\dist(v_i,v_j)\ge\min\{2R,2h\}=2R$ for
$i\ne j$, since $v_i$ and $v_j$ differ by $2h$ in the direction $e_2$ when
$i-j$ is odd; the side of the torus exceeds $2mR$ and $4h$, so these are
the distances on the torus. The partition into $U$ and the $V_i$ is
separated: $\dist(U,V_i)=h>R+g(m)+g(1)$ and $\dist(V_i,V_j)\ge2R>R+2g(1)$.
Consecutive $u_i$ are at distance $R$, so they lie in one cluster by
Lemma~\ref{lem:clusters}(ii); hence $U$ is a cluster, and the finest
separated partition is this one. The neighbourhoods of radius $s+3$ of the
$u_i$ are disjoint, since $R>2s+6$, so $\bar n_U=45m(2s+7)^4$ and $\bar
n_{V_i}=45(2s+7)^4$, and $w_{UV_i}=h-1\le R+g(m)+g(1)$. So $\bar\varDelta
_{UV_i}\ge c_2\sqrt m\,e^{-2\alpha_Gg(m)}$ for each of the $m$ values of
$i$. If the sums are at most $\tau_g$, then $2\alpha_Gg(m)\ge\frac32\log m-
\log(\tau_g/c_2)$, which with $R\ge0$ gives the condition of
Theorem~\ref{thm:clusterpercolation}.
\end{proof}

For the clusters of Definition~\ref{def:clusters}, $g(m)=(3/\kappa)\log m$
with $\kappa\le2\alpha_G$ exceeds $(3/(4\alpha_G))\log m$, as
Theorem~\ref{thm:clustercomparison} needs. So every separation rule of the
form~\eqref{eq:clusterrule} that bounds the island sums uniformly in the
configuration produces clusters that percolate, by
Corollary~\ref{cor:clusterpercolation}, and no bound on the size of the
clusters of the torus is uniform in the torus. The clusters of a window
replace them: by Lemma~\ref{lem:windowclusters} the comparison of
Theorem~\ref{thm:clustercomparison} holds with the clusters of
$B\cap\Lambda$ as units, and in a window of at most $10^{M_1/2}$ blocks
their size is bounded uniformly in the torus. The size of the window
enters only through the term $\lvert\Lambda\rvert10^{-0.67M_1}$, and it
cannot be removed: by the proof of
Corollary~\ref{cor:clusterpercolation}(ii), in a window that contains $n^4$
disjoint boxes of side $\ell_1$ some cluster of $B\cap\Lambda$ has at
least $M_0>M_1$ blocks with probability at least $1-(1-\frac12p_0^{M_0})
^{n^4}$. The covariance of the conditional
probabilities of the labels, the term of Proposition~\ref{prop:hiddenbit},
is not touched by the clusters.

\subsection{The comparison across one step and the conditional iteration}\label{ssec:iterate}

This subsection settles the constants of the comparison between the coarse
action $A_1$ of Sec.~\ref{ssec:lfstep} and $\lambda$ times the coarse
curvature $Q_1$, and states the iteration over scales as a conditional
theorem. The factor $C_*$ of Theorem~\ref{thm:lfaction}(i) is replaced by
$2956$ for every coarse field and by $1/\theta(\kappa_0)=1+O(\kappa_0)$
for the coarse plaquettes below $\kappa_1$, which is about $0.19\,\kappa_0$ for small $\kappa_0$. No two-sided comparison of
$A_1$ with $\lambda Q_1$ has a ratio of constants below $4t_L^2$, which
tends to $4$: the factor four between the block-spin form and the coarse
curvature is attained by a staggered coarse field and is intrinsic. The
conditional theorem names one-step hypotheses $(\mathrm H_k)$, proves that
they compose when their relative errors are summable, and locates the
couplings at which the large-field estimates of Sec.~\ref{ssec:lfstep}
stop. Throughout, $G=\SU(2)$, $L=2^m\ge32$, and the notation is that of
Sec.~\ref{ssec:lfstep}.

\emph{Norms.} For $g\in\SU(2)$ with angle $2x$, $\delta(g,I)=2\sqrt2\sin x$
and $\lVert\log g\rVert=2\sqrt2\,x$ (Sec.~\ref{ssec:witnessradius}), so
$\delta(g,I)\le\lVert\log g\rVert$, and the ratio $x/\sin x$ increases with
$x$. If $\delta(g,I)\le\kappa_0\le10^{-3}$, then $x\le1.001\sin x$, $x^2\le
1.002\,\kappa_0^2/8$ and $(x/\sin x)^2\le(1-x^2/6)^{-2}\le1+x^2/2.98$, so
\begin{equation}\label{eq:iteratenorm}
\lVert\log g\rVert^2\le\Bigl(1+\frac{\kappa_0^2}{20}\Bigr)\delta(g,I)^2,
\qquad
\lVert\log g\rVert\le\Bigl(1+\frac{\kappa_0^2}{40}\Bigr)\kappa_0 .
\end{equation}
For $0<\kappa_0\le9.99\cdot10^{-4}$ put
\begin{gather*}
\theta(\kappa_0)=\Bigl[\Bigl(1+\frac{\kappa_0^2}{20}\Bigr)\bigl(1+6031\,
\kappa_0\bigr)^2\Bigr]^{-1},\\
\kappa_1=\frac{\kappa_0}{\sqrt{28\,\theta(\kappa_0)}} .
\end{gather*}
Then $\theta(\kappa_0)\ge1-12063\,\kappa_0$, since $(1+u)^{-2}\ge1-2u$, and
\begin{center}
\begin{tabular}{lll}
\hline
$\kappa_0$ & $\theta(\kappa_0)$ & $\kappa_1/\kappa_0$\\
\hline
$10^{-4}$ & $0.38911\ldots$ & $0.30296\ldots$\\
$10^{-6}$ & $0.98804\ldots$ & $0.19012\ldots$\\
$10^{-8}$ & $0.99987\ldots$ & $0.18899\ldots$\\
\hline
\end{tabular}
\end{center}

\begin{theorem}[comparison constants of one step]\label{thm:stepconstants}
For every coarse field $c$ on the torus:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $S_1(c)\ge Q_1(c)/2956$, and $A_1(c)\ge\lambda Q_1(c)/2956-4|T|
\log M$;
\item for $0<\kappa_0\le9.99\cdot10^{-4}$,
\[
S_1(c)\ge\theta(\kappa_0)\sum_P\min\bigl\{\delta(c_P,I)^2,\kappa_1^2
\bigr\},
\]
and $A_1(c)$ is at least $\lambda$ times the right side minus $4|T|\log
M$; in particular, if $\delta(c_P,I)\le\kappa_1$ for every coarse
plaquette, $A_1(c)\ge\theta(\kappa_0)\lambda Q_1(c)-4|T|\log M$;
\item for $\lambda\ge100$ and $\eta>0$, $A_1(c)\le4(1+\eta)\lambda Q_1(c)
+c_1(\lambda,\eta)|T|$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Every $U\in F_c$ is in the tree gauge and has $V^\sharp(U)=c$, so
Theorem~\ref{thm:cutoff}(ii) gives $Q_1(c)\le(8+2688\pi^2/9)Q(U)$, and
$8+2688\pi^2/9<2956$. Take the infimum over $F_c$ and use the first
inequality of Theorem~\ref{thm:lfaction}(i).

(ii) Let $U\in F_c$ and let $\mathcal B$ be the set of fine plaquettes
with $\delta(U_p,I)>\kappa_0$. For a coarse plaquette $P$ with sides $\ell
\subset P$ let $D(P)$ be the union of the squares $\square_{2y+o}$ and of
the sets $\mathcal U_\ell$ of the proof of Lemma~\ref{lem:smallstep}. That
proof uses its hypothesis on $P$ only through the plaquettes of $D(P)$: the
cut-off of a side $\ell$ depends on the paths of $\ell$, whose surfaces
lie in $\mathcal U_\ell$, and $K_{P,o}$ is the holonomy of $\square_{2y+o}$.
Let $\mathcal P_1$ be the coarse plaquettes with $D(P)\cap\mathcal B=
\emptyset$ and $\mathcal P_2$ the others. Let $E_{\rm g}$ and $Q_{\rm g}$
be the sums of $\lVert\Theta_p\rVert^2$ and of $\delta(U_p,I)^2$ over the
fine plaquettes off $\mathcal B$. By~\eqref{eq:iteratenorm} these have
$\lVert\Theta_p\rVert\le\eta:=(1+\kappa_0^2/40)\kappa_0<10^{-3}$, and
$E_{\rm g}\le(1+\kappa_0^2/20)Q_{\rm g}$.

For $P\in\mathcal P_1$ the first part of the proof of
Lemma~\ref{lem:smallstep} applies with this $\eta$ and gives the two
inequalities of~\eqref{eq:smallstep} and $r_P\le28.26\,\eta$. Its
summation, restricted to $\mathcal P_1$, involves only plaquettes off
$\mathcal B$, and its multiplicities (a plaquette in four squares
$\square_x$, in at most four sets $\mathcal U_\ell$, a coarse link in six
coarse plaquettes) do not grow under the restriction. The triangle
inequality for the Euclidean norm over $\mathcal P_1$ therefore gives
\[
\Bigl(\sum_{P\in\mathcal P_1}\lVert\log c_P\rVert^2\Bigr)^{1/2}\le(1+6030
\,\eta)\,E_{\rm g}^{1/2}.
\]
Since $6030\,\eta\le6031\,\kappa_0$ and $\delta(c_P,I)\le\lVert\log c_P
\rVert$,
\[
\sum_{P\in\mathcal P_1}\delta(c_P,I)^2\le\theta(\kappa_0)^{-1}Q_{\rm g}.
\]
A fine plaquette lies in $\square_{2y+o}$ for at most four pairs $(P,o)$,
since the pairs are in bijection with the squares $\square_x$, and in
$\mathcal U_\ell$ for at most four coarse links, each a side of six coarse
plaquettes. So it lies in $D(P)$ for at most $28$ coarse plaquettes, and
$|\mathcal P_2|\le28|\mathcal B|$. Hence
\begin{align*}
Q(U)&=Q_{\rm g}+\sum_{p\in\mathcal B}\delta(U_p,I)^2\\
&\ge\theta(\kappa_0)\sum_{P\in\mathcal P_1}\delta(c_P,I)^2+\frac{
\kappa_0^2}{28}\,|\mathcal P_2| .
\end{align*}
Each term of $\theta\sum_P\min\{\delta(c_P,I)^2,\kappa_1^2\}$ is at most
the corresponding term on the right, as $\theta\kappa_1^2=\kappa_0^2/28$.
Take the infimum over $F_c$ and apply Theorem~\ref{thm:lfaction}(i).

(iii) Theorem~\ref{thm:lfaction}(ii) with $U=R(c)$, which is regular, and
$Q(R(c))=4Q_1(c)$.
\end{proof}

The constant $2956$ of (i) is less than $C_*/555$. Part (ii) is the
small-field form: the coarse plaquettes below $\kappa_1\approx0.19\,
\kappa_0$ are compared with the factor $\theta(\kappa_0)$, which tends to
one with $\kappa_0$, and every larger coarse plaquette costs at least
$\theta\kappa_1^2=\kappa_0^2/28$. The upper constant $4$ of (iii) and the
lower constant $\theta(\kappa_0)$ of (ii) cannot be brought together, by
the next theorem.

For a real field $\gamma$ on the coarse links of the torus let
\[
q_1(\gamma)=\min\Bigl\{\sum_p(d\varphi)_p^2:\varphi\ \text{real on the
links of}\ \Lambda_L,\ V(\varphi)=\gamma\Bigr\},
\]
the linear block-spin form, with $V$ the block average of
Definition~\ref{def:blockgauge} and the curvature $(d\varphi)_p=\varphi_
\mu(x)+\varphi_\nu(x+e_\mu)-\varphi_\mu(x+e_\nu)-\varphi_\nu(x)$. By
Proposition~\ref{prop:effective}(i), whose proof applies on every lattice,
$q_1\ge Q_1$. Let $s(y)=(-1)^{y_0+y_1}$ and define $\gamma_B$ by
$\gamma_{B,(y,0)}=s(y)$, $\gamma_{B,(y,1)}=-s(y)$ and zero in the
directions $2,3$; let $n=L/2$ and $\gamma_A$ equal $\cos(2\pi y_0/n)$ on
the coarse links $(y,1)$ and zero on the others. Put $t_L=\frac34+\frac14
\cos(4\pi/L)$ and $f(u)=4(1-\cos(u/\sqrt2))$, so that $\delta(e^{u\tau},I)^2=
f(u)$ for $\lVert\tau\rVert=1$ and $u^2(1-u^2/24)\le f(u)\le u^2$.

\begin{theorem}[the factor four is intrinsic]\label{thm:stepsharp}
Let $\tau\in\g$ with $\lVert\tau\rVert=1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $q_1(\gamma_B)=64|T|=4\,Q_1(\gamma_B)$, attained at the field
$\varphi^*(\gamma_B)$ of Proposition~\ref{prop:effective}(ii), and $q_1(
\gamma_A)\le t_L^{-2}Q_1(\gamma_A)$.
\item There is $C$, depending on $L$, such that $c^\varepsilon=e^{
\varepsilon\tau\gamma_B}$ has $Q_1(c^\varepsilon)=|T|f(4\varepsilon)\le16
\varepsilon^2|T|$ and $S_1(c^\varepsilon)\ge(64-C\varepsilon)\varepsilon^2
|T|$ for $0<\varepsilon\le C^{-1}$.
\item For $0<\varepsilon\le C^{-1}$ the field $c_\varepsilon=e^{\varepsilon
\tau\gamma_A}$ has a regular $U_\varepsilon\in F_{c_\varepsilon}$ with
$Q(U_\varepsilon)\le t_L^{-2}(1+C\varepsilon^2)\,Q_1(c_\varepsilon)$.
\item If $a,b>0$ and $e(\lambda)$ with $e(\lambda)/\lambda\to0$ satisfy
\[
a\lambda Q_1(c)-e(\lambda)\le A_1(c)\le b\lambda Q_1(c)+e(\lambda)
\]
for every $c$ and every $\lambda\ge100$, then $b\ge4$ and $a\le t_L^{-2}$.
So $b/a\ge4t_L^2$, which is above $3.849$ for $L\ge32$ and tends to $4$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Write $\varphi^*=\varphi^*(\gamma_B)$, equal to $\gamma_{B,(y,\mu)}$
on the links $(x,\mu)$, $x\in B(y)$, $o_\mu=1$, and to zero elsewhere. By
Proposition~\ref{prop:effective}(ii), $V(\varphi^*)=\gamma_B$ and $\sum_p(
d\varphi^*)_p^2=4Q_1(\gamma_B)$, and its curvature is $(d\gamma_B)_P$ on the
four plaquettes at $x\in B(y)$ with $o_\mu=o_\nu=1$ and zero elsewhere.
Here $(d\gamma_B)_P=4s(y)$ in the plane $\{0,1\}$, since $s$ changes sign
under $e_0$ and $e_1$, and zero in the other planes, so $Q_1(\gamma_B)=
16|T|$. We claim
\begin{equation}\label{eq:kktidentity}
d^{\mathsf T}d\varphi^*=4\varphi^*=V^{\mathsf T}(32\,\gamma_B).
\end{equation}
Only plaquettes in the plane $\{0,1\}$ are curved. For the link $(x,0)$
the plaquettes at $x$ and at $x-e_1$ in that plane enter with signs $+$
and $-$; the first is $4s(y)$ when $o_0=o_1=1$, and the second is
$4s(y-e_1)=-4s(y)$ when $o_0=1$, $o_1=0$. So $(d^{\mathsf T}d\varphi^*)_{
(x,0)}=4s(y)$ when $o_0=1$ and zero otherwise. The link $(x,1)$ is the
same with the roles of the directions exchanged and the sign of the
orientation reversed, which gives $-4s(y)$ when $o_1=1$. Links in the
directions $2,3$ lie in no curved plaquette. For the second equality, a
link $(x,\mu)$ with $o_\mu=1$ enters only $V_{y,\mu}$, with coefficient
$\frac18$, and a link with $o_\mu=0$ enters $V_{y,\mu}$ and $V_{y-e_\mu,
\mu}$ with $\frac1{16}$ each, and $\gamma_{B,(y-e_\mu,\mu)}=-\gamma_{B,(
y,\mu)}$. Now for every real $\varphi$ with $V(\varphi)=\gamma$,
\begin{equation}\label{eq:kktbound}
\sum_p(d\varphi)_p^2\ge2\ip{d\varphi}{d\varphi^*}-\sum_p(d\varphi^*)_p^2=
64\ip{\gamma}{\gamma_B}-64|T|,
\end{equation}
which for $\gamma=\gamma_B$, $\lvert\gamma_B\rvert^2=2|T|$, is $64|T|$, with
equality at $\varphi^*$. For $\gamma_A$, $T$ of Lemma~\ref{lem:whitney}
multiplies $\gamma_A$ by $t_L$, since $\gamma_A$ depends on $y_0$ alone and
$\tau_0\cos(2\pi y_0/n)=(\frac34+\frac14\cos\frac{2\pi}n)\cos(2\pi y_0/n)$.
Lemma~\ref{lem:whitney} with $k=1$ on the coarse torus of side $n$, whose
proof uses only the local structure, gives $V(\Pi(\gamma_A/t_L))=\gamma_A$
and $\sum_p(d\Pi(\gamma_A/t_L))_p^2\le Q_1(\gamma_A)/t_L^2$.

(ii) The curvature of $c^\varepsilon$ is $e^{4\varepsilon s(y)\tau}$ in
the plane $\{0,1\}$ and $I$ elsewhere, so $Q_1(c^\varepsilon)=|T|f(4
\varepsilon)$. Let $U\in F_{c^\varepsilon}$; we may assume $Q(U)\le64
\varepsilon^2|T|$. Then every plaquette has $\delta(U_p,I)\le8\varepsilon
|T|^{1/2}$, and for $\varepsilon$ small Lemma~\ref{lem:smallframes}(i)
and (iv) with $W=T$ put every link within $C\varepsilon$ of $I$, as in the
proof of Theorem~\ref{thm:sfgauss}(ii), using $\delta(c^\varepsilon_k,I)
\le\varepsilon$. By Lemma~\ref{lem:logbound}, $U=e^X$ with $|X|=\max_e\lVert
X_e\rVert\le C\varepsilon$. By Lemma~\ref{lem:bch}, $\lVert\log U_p-(dX)_
p\rVert\le C\varepsilon^2$, and $\delta(e^Y,I)^2\ge\lVert Y\rVert^2(1-
\lVert Y\rVert^2/24)$, so $Q(U)\ge\sum_p\lVert(dX)_p\rVert^2-C\varepsilon^3
|T|$. As in that proof, $\log V^\sharp_k(e^X)=V_k(X)+O(|X|^2)$, so the
component $X^\tau=\ip X\tau$ has $V(X^\tau)=\varepsilon\gamma_B+r$ with
$\lvert r_k\rvert\le C\varepsilon^2$. Apply~\eqref{eq:kktbound} to
$X^\tau/\varepsilon$:
\begin{align*}
\sum_p\lVert(dX)_p\rVert^2&\ge\sum_p(dX^\tau)_p^2\ge64\varepsilon^2|T|-64
\varepsilon\ip r{\gamma_B}\\
&\ge(64-C\varepsilon)\varepsilon^2|T| .
\end{align*}

(iii) By Lemma~\ref{lem:straightpaths}(iii), whose proof is local, $\Pi(\gamma_A/
t_L)$ plus a gradient that vanishes under $V$ is a field $\varphi_A$ in the
tree gauge with $V(\varphi_A)=\gamma_A$ and $\sum_p(d\varphi_A)_p^2\le
Q_1(\gamma_A)/t_L^2$. Let $U_\varepsilon=e^{\varepsilon\tau\varphi_A}$.
All its links lie in the one-parameter group $e^{\R\tau}$, so the path
product $P_x$ of a coarse link is $e^{\varepsilon\tau\sigma_x}$, $\sigma_x$
the sum of $\varphi_A$ along the path of length two from $x$. For
$\varepsilon$ small, $\delta(P_x,P_{2y})\le\varepsilon\lvert\sigma_x-
\sigma_{2y}\rvert$ is below $\frac14$, so $U_\varepsilon$ is regular, and
Theorem~\ref{thm:cutoff}(i) gives $V^\sharp_{y,\mu}(U_\varepsilon)=e^{
\varepsilon\tau V_{y,\mu}(\varphi_A)}$, that is $V^\sharp(U_\varepsilon)=
c_\varepsilon$. Then $Q(U_\varepsilon)=\sum_pf(\varepsilon(d\varphi_A)_p)
\le\varepsilon^2Q_1(\gamma_A)/t_L^2$ and $Q_1(c_\varepsilon)=\sum_Pf(
\varepsilon(d\gamma_A)_P)\ge\varepsilon^2Q_1(\gamma_A)(1-\varepsilon^2/6)$,
as $\lvert(d\gamma_A)_P\rvert\le2$.

(iv) By Theorem~\ref{thm:lfaction}(i), $\lambda S_1(c)-4|T|\log M\le
A_1(c)\le b\lambda Q_1(c)+e(\lambda)$; divide by $\lambda$ and let $\lambda
\to\infty$: $S_1(c)\le bQ_1(c)$. At $c^\varepsilon$, (ii) gives $b\ge4-
C\varepsilon/16$ for every small $\varepsilon$. By
Theorem~\ref{thm:lfaction}(ii) with any $\eta>0$ and the regular field
$U_\varepsilon$, $a\lambda Q_1(c_\varepsilon)-e(\lambda)\le(1+\eta)\lambda
Q(U_\varepsilon)+c_1(\lambda,\eta)|T|$, and $c_1(\lambda,\eta)$ grows like
$\log\lambda$; so $aQ_1(c_\varepsilon)\le Q(U_\varepsilon)$, and (iii)
gives $a\le t_L^{-2}(1+C\varepsilon^2)$. The value $4t_{32}^2=3.8491\ldots$
and $t_L\to1$ give the last statement.
\end{proof}

\begin{remark}\label{rem:stepconstants}
Part (i) makes exact the right end of the Bloch spectrum stated after
Proposition~\ref{prop:effective}: $\gamma_B$ is the mode of momentum
$(\pi,\pi,0,0)$ in the plane $\{0,1\}$, and~\eqref{eq:kktidentity} is the
Lagrange condition of $q_1$ at it, with multiplier $64\gamma_B$. The field
$\gamma_A$ is the long-wavelength end. So $C_*$ is a constant of the
witness argument of Lemma~\ref{lem:lfcoarseenergy} and not of the step:
the best lower constant lies between $\theta(\kappa_0)$ on the small coarse
fields and $t_L^{-2}$, the best upper constant is $4$, and a comparison
with $\lambda Q_1$ with constants $1+o(1)$ on both sides does not exist.
Constants close to one on both sides hold for the fibre infimum itself:
by Theorem~\ref{thm:lfaction}, $\lambda S_1(c)-4|T|\log M\le A_1(c)\le(1+
\eta)\lambda Q(U)+c_1(\lambda,\eta)|T|$ for every regular $U\in F_c$. At
the linear level $S_1$ is the block-spin form $q_1$, which is not a sum of
local terms if $(M_W)_{AB}\ne0$ (Theorem~\ref{thm:sfgauss}). The reference
forms $R_k$ below
are built from the block-spin form for this reason.
\end{remark}

\emph{The conditional iteration.} Let $K\ge1$ and $\lambda_0>\lambda_1>
\dots>\lambda_K>0$. For $0\le k\le K$ let $\mathcal X_k$ be a finite
dimensional real inner product space, for $k<K$ let $B_k:\mathcal X_k\to
\mathcal X_{k+1}$ be linear and onto, and let $H_k$ be a positive
semidefinite quadratic form on $\mathcal X_k$. For a form $H$ on $\mathcal
X_k$ put $\mathcal M_kH(w)=\inf\{H(x):B_kx=w\}$, and define the reference
forms by
\[
R_0=H_0,\qquad R_{k+1}=\frac{\lambda_{k+1}}{\lambda_k}\,\mathcal M_kR_k .
\]
In the application $H_k$ is the gauge-invariant Hessian $\mathcal HA_k$ of
the effective action of scale $k$ at a chain of backgrounds, in
exponential coordinates, and $B_k$ the derivative of the cut-off average.
At the trivial background, with $\mathcal X_k$ the $\g$-valued fields on
the active links of spacing $2^k$, $B_k=V$ and $H_0=2\lambda_0\sum_p\lVert
(dX)_p\rVert^2$, the Hessian of $\lambda_0Q$ at $I$, the identity $V^{(k+1)
}=V\circ V^{(k)}$ gives $R_k=2\lambda_kS_k$, where $S_k(w)=\inf\{\sum_p
\lVert(d\varphi)_p\rVert^2:V^{(k)}(\varphi)=w\}$ on the torus; by Lemma~\ref{lem:straightpaths}(iii), whose proof is local,
$R_1$ is $2\lambda_1q_1$ on each component. The hypotheses at step $k<K$ are:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item \emph{relative error:} for some $0\le\varepsilon_k<1$,
\[
(1-\varepsilon_k)\tfrac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k\le
H_{k+1}\le(1+\varepsilon_k)\tfrac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k ;
\]
\item \emph{locality:} on a subspace $\mathcal Y_{k+1}\subset\mathcal X_{k+1}$
on which $R_{k+1}$ and $H_{k+1}$ are positive definite, a slice of the
coarse gauge orbits, with a metric on its coordinates and $\alpha_{k+1}\ge
0$, for every $W=e^{\alpha_{k+1}\phi}$ with $\phi$ $1$-Lipschitz,
\[
\lVert WR_{k+1}^{-1}W^{-1}\rVert\le G_{k+1},\qquad\lVert W(H_{k+1}-
R_{k+1})W^{-1}\rVert\le\frac{\ell_{k+1}}{G_{k+1}},
\]
with $\ell_{k+1}<1$;
\item \emph{large-field cost:} the weight of a coarse field of scale $k+1$
is $Z_{k,\emptyset}(c)\,\varXi_k(c)$, where $\varXi_k(c)$ is the mean,
under a probability law, of the sum over families of pairwise compatible
nonempty $\ell^\infty$-connected sets $X_i$ of blocks of scale $k+1$ of
products $\prod_i\rho_{X_i}$, with $0\le\rho_X\le e^{-9|X|}$ almost
surely and compatibility as in Theorem~\ref{thm:lfkp}.
\end{enumerate}
For $k=0$, the hypothesis of Proposition~\ref{prop:sfrelative}(ii) gives
(H3) only when $Z_\perp=0$. For $\SU(2)$, $Z_\perp(I)>0$
(Theorem~\ref{thm:sfperp}), so (H3) at $k=0$ has to keep $Z_\perp$ as part
of the weight, and is not available in the form stated.

\begin{theorem}[conditional iteration]\label{thm:iterate}
Suppose that (H1)--(H3) hold at every step $k<K$, and let $\sigma=\sum_{k<K}
\varepsilon_k$, $|T_k|=|T|/16^{k-1}$ the number of blocks of scale $k$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For $k\le K$, $\prod_{j<k}(1-\varepsilon_j)R_k\le H_k\le\prod_{j<k}
(1+\varepsilon_j)R_k$; in particular $(1-\sigma)R_K\le H_K\le e^\sigma R_K$.
\item Let $\lambda_k=\lambda_0-tk$, $t=2b_0\log2$, the one-loop running of
Remark~\ref{rem:constrainedopen}(c), with $t=0.0643779\ldots$ and $1/t<
15.534$ for $\SU(2)$. If $\varepsilon_k\le c_\varepsilon\lambda_{k+1}^{-2}$
for every $k<K$, then
\[
\sigma\le c_\varepsilon\Bigl(\frac1{\lambda_K^2}+\frac1{t\lambda_K}\Bigr),
\]
uniformly in $\lambda_0$ and $K$; so $\sigma\le\frac12$ once $\lambda_K\ge
32,311,3107$ for $c_\varepsilon=1,10,100$, that is $\beta_K\ge128,1244,
12428$. If instead $\varepsilon_k\ge c\,\lambda_{k+1}^{-1}$ for every $k$,
then $\sigma\ge(c/t)\log(\lambda_0/\lambda_K)$, which is unbounded as
$\lambda_0\to\infty$ at fixed $\lambda_K$.
\item For $1\le k\le K$, $\lVert WH_k^{-1}W^{-1}\rVert\le G_k/(1-\ell_k)$
on $\mathcal Y_k$ for every $W$ as in (H2), and $\lvert(H_k^{-1})_{ij}
\rvert\le G_k(1-\ell_k)^{-1}e^{-\alpha_k\dist(i,j)}$.
\item For $k<K$, $\varXi_k=\E[e^{\varLambda_k}]$, where $\varLambda_k$ is
the absolutely convergent sum of the connected clusters, those
incompatible with a given block add up to at most $\frac1{10}$, and $0\le
\log\varXi_k\le|T_{k+1}|/10$; the sum over the steps is at most $\frac8
{75}|T|$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $H\le H'$ then $\mathcal M_kH\le\mathcal M_kH'$, and $\mathcal M_k(sH)
=s\mathcal M_kH$ for $s\ge0$; this is the argument of
Proposition~\ref{prop:formstability}, which takes infima over the same
affine subspaces and does not use definiteness. Induction on $k$ with (H1)
gives the products, and $\prod(1-\varepsilon_j)\ge1-\sigma$, $\prod(1+
\varepsilon_j)\le e^\sigma$.
(b) $\lambda_{k+1}=\lambda_K+t(K-k-1)$, so $\sum_{k<K}\lambda_{k+1}^{-2}\le
\lambda_K^{-2}+\int_0^\infty(\lambda_K+tx)^{-2}dx$. For the lower bound,
$t\lambda_{k+1}^{-1}\ge\int_{\lambda_{k+1}}^{\lambda_k}d\lambda/\lambda$.
With $1/t<15.534$ the bound is at most $0.4865$, $0.4997$ and
$0.49999$ at $\lambda_K=32$, $311$, $3107$ for $c_\varepsilon=1,10,100$,
and it decreases in $\lambda_K$.
(c) The last statement of Proposition~\ref{prop:formstability} with $H_0=
R_k$ and $\varepsilon=\ell_k$; for the entries take $\phi=\dist(\cdot,j)$
as in Lemma~\ref{lem:schur}.
(d) Theorem~\ref{thm:lfkp}(i), whose proof uses only the activity bound
and the count of connected sets of blocks, applied on the torus of scale
$k+1$ to each realisation of the activities, as in the proof of
Proposition~\ref{prop:sfrelative}(ii); and $\sum_{k\ge0}16^{-k}/10=
\frac8{75}$.
\end{proof}

The theorem composes hypotheses; it does not supply them. The relative
form (H1) is the one that survives composition with factor one, while an
absolute error grows by at least $4/(1+2724\kappa)$ per step
(Proposition~\ref{prop:massgrowth}), and order-$g^2$ errors are not
summable along the running, by (b). The locality (H2) is posed at each
scale: Lemma~\ref{lem:schur} carries a bound on $H_k-R_k$ to the Schur
complement only with the factor $(1+b_kg_k)^2$, and a relative bound
(H1) carries no locality (Proposition~\ref{prop:formstability}).

\begin{proposition}[what is proved of $(\mathrm H_k)$]\label{prop:iteratestatus}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item (H1) is not proved at any step. At $k=0$,
Proposition~\ref{prop:relstep} gives it on a box from the absolute
hypothesis (H) there, with $\varepsilon'$ containing $\delta_GC_n/(2c_*
\lambda)$, of order $g^2n^2$, and Corollary~\ref{cor:loopstep} under a
loop representation of the remainder that is not proved.
\item (H2): at the trivial background the reference $R_k=2\lambda_kS_k$ is
local as a form uniformly in $k$ on $\Z^4$ (Theorem~\ref{thm:effectivelocal}),
and Theorem~\ref{thm:chartdecay} gives decay of covariances at one scale.
The bound on $H_{k+1}-R_{k+1}$ is not proved for any $k$.
\item (H3) at $k=0$: the activities satisfy $\rho_X\le e^{-9|X|}$ where the
boundary values admit a completion calm at $\kappa/30$, for $\lambda\ge
\lambda^{**}(\kappa)$ (Theorem~\ref{thm:sfcalm},
Proposition~\ref{prop:sfrelative}); the shell $(\kappa/30,\kappa]$ and
$Z_\perp$, which is positive for $\SU(2)$, are not bounded, so (H3) is not
proved at $k=0$, and nothing is proved for $k\ge1$.
\item The rates of Theorems~\ref{thm:lfmarkov}(iii) and~\ref{thm:sfcalm}
are increasing in $\kappa$, and $\kappa<\kappa_c$ is required, where
$0.0837613\le\kappa_c\le0.0837617$ (Sec.~\ref{ssec:witnessradius}). For
every $\kappa<\kappa_c$, $a(\lambda,\kappa)<9$ when $100\le\lambda\le245000$
and $a_2(\lambda,\kappa)<9$ when $100\le\lambda\le809300$, whatever $M\ge1$;
with $M<2.3621\cdot10^4$, $a(\lambda,\kappa_c)\ge9$ for $\lambda\ge257000$
and $a_2(\lambda,\kappa_c)\ge9$ for $\lambda\ge833000$. So, with $\beta^*$
and $\beta^{**}$ at $\kappa_c$ defined by these rates,
\begin{gather*}
9.800\cdot10^5<\beta^*(\kappa_c)\le1.028\cdot10^6,\\
3.2372\cdot10^6<\beta^{**}(\kappa_c)\le3.332\cdot10^6,
\end{gather*}
and along the one-loop running more than $1.257\cdot10^7$ steps lie between
$\lambda=809300$ and $\lambda=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i)--(iii) restate the cited results. (iv) Both rates contain $\kappa$
only through $\lambda\kappa^2$ with a positive coefficient, and $\log M\ge
0$, so for $\kappa<\kappa_c$, $a(\lambda,\kappa)<h(\lambda)=\lambda
\kappa_c^2-c_1(\lambda,1)$ and $a_2(\lambda,\kappa)<h_2(\lambda)=0.52\lambda
\kappa_c^2-c_2(\lambda,1)$. Since $c_1(\lambda,1)$ and $c_2(\lambda,1)$ are
affine in $\log\lambda$ with positive coefficients $67.5$ and $109.5$, $h$
and $h_2$ are convex, so on an interval they are below the larger of their
values at its ends. The logarithms of $1.957$, $14$, $23040\lambda$,
$31958\lambda$ and $23621$ at the values of $\lambda$ used follow from
$x=2^ky$ with $1\le y<2$ and $\log y=2\operatorname{artanh}\frac{y-1}
{y+1}$, the series with its tail bounded geometrically. They give $c_1(100,
1)>1183$ and $c_2(100,1)>1958$, so $h(100)<0$ and $h_2(100)<0$, and, with
$\kappa_c\le0.0837617$, $h(245000)\le8.966$ and $h_2(809300)\le8.947$. With
$\kappa_c\ge0.0837613$ and $\log M<\log23621$, $a(\lambda,\kappa_c)\ge
\lambda\kappa_c^2-8\log23621-c_1(\lambda,1)$, which increases for $\lambda>
67.5/\kappa_c^2$, where $67.5/\kappa_c^2<9621$, and is at least $9.35$ at
$\lambda=257000$; and $a_2(\lambda,\kappa_c)\ge0.52\lambda\kappa_c^2-8\log
23621-c_2(\lambda,1)$, which increases for $\lambda>109.5/(0.52\kappa_c^2)$,
where $109.5/(0.52\kappa_c^2)<30015$, and is at least $11.66$ at $\lambda=
833000$. With $\beta=4\lambda$ this gives the display. The count is
$(809300-1)/t$ with $t=11\log2/(12\pi^2)$, and $\pi\ge3.14159265$ gives
$1/t\ge15.53326$, so $(809300-1)/t>1.2571\cdot10^7$.
\end{proof}

\begin{remark}\label{rem:iteratelinear}
Theorem~\ref{thm:stepconstants}(ii) is not a substitute for (H1), because
its loss is linear in the field size. Suppose it is used at a step whose
coarse fields are calm at a threshold $\kappa'$ satisfying the rate
condition $\lambda'\kappa'^2\ge9+c_1(\lambda',1)$ of
Theorem~\ref{thm:lfmarkov}(iii) at the next coupling $\lambda'\ge100$, so
that $\kappa'\ge34.4\,\lambda'^{-1/2}$, and suppose $\kappa_1\ge\kappa'$.
Then $\log\theta(\kappa_0)\le-2\log(1+6031\kappa_0)\le-1716\,\kappa_0$,
and either $\theta\le\frac12$ or $\kappa_0\ge\sqrt{14}\,\kappa'$, so
$-\log\theta(\kappa_0)\ge\min\{\log2,2.2\cdot10^5\lambda'^{-1/2}\}$, which
is $\log2$ for $\lambda'\le10^{11}$. The product of these factors along
the running tends to zero as $\lambda_0\to\infty$. The loss comes from
Lemma~\ref{lem:smallstep}, whose bound is linear in $\eta$; at the linear
level there is no loss, since $q_1\ge Q_1$, and the long-wavelength fields
of Theorem~\ref{thm:stepsharp}(iii) show that no lower constant above
$t_L^{-2}$ holds.
\end{remark}

\subsection{The induction over scales}\label{ssec:allscales}

This subsection asks which hypotheses of Theorem~\ref{thm:iterate} follow
from the conclusions of the previous step, at the trivial background. The
relative error (H1) and the large-field cost (H3) are inputs of one step
each; they are not implied by the earlier steps. The locality hypothesis
(H2) is different: it bounds the inverse of the whole Hessian, and
Proposition~\ref{prop:h2volume} shows that it cannot hold with constants
independent of the volume, since the inverse carries the long-wavelength
modes. It is replaced below by a bound on the form $H_k$ itself. The
induction step is then proved: the relative comparison, the fibre gap and
the locality of the fibre covariance pass from step $k$ to step $k+1$ under
one condition (C) on the error of the step $k$ alone, relative and local
(Proposition~\ref{prop:fibreinherit}, Theorem~\ref{thm:allscales}), the
locality with constants that grow with $k$. Theorem~\ref{thm:allscales}
states the induction, and
Proposition~\ref{prop:scalecount} counts the scales.

\emph{Setting.} Throughout, $H_0=2\lambda_0\sum_p\lVert(dX)_p\rVert^2$ on
$\mathcal X_0$, $\lambda_k=\lambda_0-tk$ with $t=11\log2/(12\pi^2)$ as in
Theorem~\ref{thm:iterate}(b), and $R_k=2\lambda_kS_k$. The torus of scale
$k$ has side $n_k=L/2^k$ in units of its spacing. Let $\hat{\mathcal X}_k$
be the $\g$-valued fields on all links of that torus, so that $\mathcal X_k
\subset\hat{\mathcal X}_k$, and let $\hat R_k=2\lambda_kS_k$ on $\hat
{\mathcal X}_k$; $R_k$ is its restriction to $\mathcal X_k$. The map $B_k=V$
sends $\mathcal X_k$ onto $\hat{\mathcal X}_{k+1}$ (Proposition~\ref
{prop:effective}(ii)), $\mathcal M_kH$ is a form on $\hat{\mathcal X}_{k+1}
$, and (H1) compares its restriction to $\mathcal X_{k+1}$ with $H_{k+1}$.
All forms are written as symmetric matrices with blocks $H_{ab}\in
\operatorname{End}(\g)$ indexed by links, and $\lVert H_{ab}\rVert$ is the
operator norm. A link of scale $k$ sits at its midpoint, measured in units
of the spacing $2^k$, and $d_k$ is the $\ell^\infty$ distance on the torus
between midpoints. For a matrix $M$ indexed by a set with a pseudometric
$d$ and $\alpha\ge0$ put
\[
\lVert M\rVert_{(\alpha)}=\sup_a\sum_b\lVert M_{ab}\rVert e^{\alpha d(a,b)}.
\]
For symmetric $M$ the Schur test gives $\lVert M\rVert\le\lVert M\rVert_{(0)}
\le\lVert M\rVert_{(\alpha)}$, and $\lVert\cdot\rVert_{(\alpha)}$ does not
increase under restriction to a subset of the indices.

\begin{lemma}\label{lem:weightedcount}
For $0<u\le1$ and every link $a$ of a torus of any scale, or of $\Z^4$,
$\sum_be^{-u\,d(a,b)}\le2532\,u^{-4}$.
\end{lemma}

\begin{proof}
The midpoints of the links of one direction form a translate of a lattice
$\Z^4$, or of a discrete torus, and the number of its points at
$\ell^\infty$ distance at most $r$ from a given point is at most $(2r+1)^4$.
Writing $e^{-ud}=\int_d^\infty ue^{-ur}\,dr$ and exchanging sum and integral,
the sum over one direction is at most $\int_0^\infty ue^{-ur}(2r+1)^4\,dr=
384u^{-4}+192u^{-3}+48u^{-2}+8u^{-1}+1$, since $\int_0^\infty ue^{-ur}r^j
\,dr=j!\,u^{-j}$. For $u\le1$ this is at most $633u^{-4}$, and there are
four directions.
\end{proof}

\begin{proposition}[(H2) depends on the volume]\label{prop:h2volume}
Let $k\ge1$ with $n_k\ge4$, and let $\mathcal Y\subset\mathcal X_k$ be a
subspace on which $R_k$ is positive definite and with $\mathcal Y+(\mathcal
X_k\cap\ker R_k)=\mathcal X_k$. Every slice of the coarse gauge orbits on
which $R_k$ is positive definite has this property, since the gauge
directions lie in $\ker R_k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item There is $\tilde w\in\hat{\mathcal X}_k$, orthogonal to $\ker\hat
R_k$, with $\hat R_k(\tilde w)\le10\pi^2\lambda_k|\tilde w|^2/n_k^2$, and
\[
\lVert(R_k|_{\mathcal Y})^{-1}\rVert\ge\frac{n_k^2}{10\pi^2\lambda_k}.
\]
\item If the bounds of (H2) hold on $\mathcal Y$ at scale $k$ with
constants $G_k$, $\ell_k$, then $G_k\ge n_k^2/(10\pi^2\lambda_k)$ and
$\lVert(H_k-R_k)|_{\mathcal Y}\rVert\le10\pi^2\ell_k\lambda_k/n_k^2$; and
the norm of $H_k^{-1}$ on $\mathcal Y$, bounded by $G_k/(1-\ell_k)$ in
Theorem~\ref{thm:iterate}(c), is at least $n_k^2/(10\pi^2\lambda_k)(1+
\ell_k)^{-1}$.
\item If $\mathcal Y$ is the orthogonal complement of $\mathcal X_k\cap
\ker R_k$ in $\mathcal X_k$, then $H_k=cR_k$ with $c>0$ satisfies the
bounds of (H2) at scale $k$ only if $|c-1|<5\pi^2/(6n_k^2)$.
\item On the same $\mathcal Y$, the form $E=\varepsilon\lambda_k|x|^2$
satisfies $|E|\le\varepsilon'R_k$ on $\mathcal Y$ only if $\varepsilon'\ge
\varepsilon n_k^2/(10\pi^2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Write $n=n_k$, $N=2^kn$, $q=2\pi/N$, and fix $Z\in\g$ with $\lVert Z
\rVert=1$. Let $\varphi$ be the fine field with $\varphi_{(x,0)}=\cos(qx_1)
Z$ and $\varphi=0$ on the links of the other directions.\footnote{This is
the lowest nonconstant Fourier mode of the torus. Its energy is of order
$N^{-2}$ times its norm, the gap of the discrete Laplacian, and this is why
the bound depends on the volume.} Its only nonzero
curvatures are on the plaquettes of the plane $\{0,1\}$, where $(d\varphi)_p
=(\cos qx_1-\cos q(x_1+1))Z=2\sin\frac q2\sin q(x_1+\frac12)Z$, so
\[
Q(\varphi)=N^3\cdot4\sin^2\frac\pi N\sum_{x_1=0}^{N-1}\sin^2q\Bigl(x_1+
\frac12\Bigr)=2N^4\sin^2\frac\pi N .
\]
By Lemma~\ref{lem:straightpaths}(i), an identity of linear maps that holds
on the torus as well, $V^{(k)}(\varphi)$ vanishes off the direction $0$
and
\[
V^{(k)}_{y,0}(\varphi)=\sum_{j=0}^{2^k-1}\cos q(2^ky_1+j)=\rho\,\tilde
w_{y,0},
\]
with $\tilde w_{y,0}=\cos(2\pi y_1/n+c_0)Z$, $c_0=q(2^k-1)/2$, $\tilde w=0$
on the other directions, and $\rho=\sin(\pi/n)/\sin(\pi/N)$. Since $n\ge3$,
$|\tilde w|^2=n^4/2$. Hence
\begin{align*}
\frac{S_k(\tilde w)}{|\tilde w|^2}&\le\frac{Q(\varphi)}{\rho^2|\tilde w|^2}
=\frac{4\cdot16^k\sin^4(\pi/N)}{\sin^2(\pi/n)}\\
&\le\frac{4\pi^4}{n^4\sin^2(\pi/n)}\le\frac{4\pi^2}{0.8049\,n^2}<\frac{5
\pi^2}{n^2},
\end{align*}
using $\sin x\le x$, and $\sin x\ge x(1-x^2/6)$ at $x=\pi/n\le\pi/4$ with
$(1-\pi^2/96)^2>0.8049$. So $\hat R_k(\tilde w)\le10\pi^2\lambda_k|\tilde
w|^2/n^2$.

$\tilde w$ is orthogonal to $\ker\hat R_k$. Indeed $S_k\ge Q_k$ by
Proposition~\ref{prop:effective}(i), whose proof applies on every lattice,
so a field $w$ in $\ker\hat R_k$ has zero curvature. The curvature of a
plaquette in the plane $\{0,1\}$ at $y$ is $w_{y,0}+w_{y+e_0,1}-w_{y+e_1,0}
-w_{y,1}$; summed over $y_0$ around the torus, the terms in the direction $1$
cancel, so $f(y_1,y_2,y_3)=\sum_{y_0}w_{y,0}$ does not depend on $y_1$. Then
$\langle\tilde w,w\rangle=\sum_{y_2,y_3}\langle Z,f(\cdot,y_2,y_3)\rangle
\sum_{y_1}\cos(2\pi y_1/n+c_0)=0$.

The form $S_k$ is invariant under the coarse gauge directions: for $h$ on
the sites of scale $k$, let $h_f$ be the fine function equal to $h(y)$ on
$B_k(y)$; then $V^{(k)}(dh_f)=-d_kh$ by Lemma~\ref{lem:straightpaths}(ii),
so $\varphi\mapsto\varphi-dh_f$ maps the fields with $V^{(k)}(\varphi)=w$
onto those with $V^{(k)}(\varphi)=w+d_kh$ and preserves $Q$. As in the
proof of Lemma~\ref{lem:straightpaths}(iii), applied to the blocks of side
two of the lattice of scale $k$, there is $h$ with $t=\tilde w+d_kh\in
\mathcal X_k$, and $t-\tilde w\in\ker\hat R_k$. By hypothesis $t=y+z$ with
$y\in\mathcal Y$ and $z\in\mathcal X_k\cap\ker R_k\subset\ker\hat R_k$. A
positive semidefinite form is constant on the cosets of its kernel, so
$R_k(y)=\hat R_k(\tilde w)$; and $y\in\tilde w+\ker\hat R_k$ with $\tilde
w\perp\ker\hat R_k$, so $|y|\ge|\tilde w|$. Therefore $\lVert(R_k|_{\mathcal
Y})^{-1}\rVert\ge|y|^2/R_k(y)\ge n^2/(10\pi^2\lambda_k)$.

(ii) The function $\phi=0$ is $1$-Lipschitz, so (H2) contains $\lVert(R_k|_
{\mathcal Y})^{-1}\rVert\le G_k$ and $\lVert(H_k-R_k)|_{\mathcal Y}\rVert
\le\ell_k/G_k$; apply (i). At the vector $y$ of (i), $H_k(y)\le R_k(y)+
\lVert(H_k-R_k)|_{\mathcal Y}\rVert|y|^2\le(1+\ell_k)\,10\pi^2\lambda_k
|y|^2/n^2$, which gives the last bound.

(iii) $R_k$ is block diagonal for $\mathcal X_k=\mathcal Y\oplus(\mathcal X
_k\cap\ker R_k)$, so its norm on $\mathcal Y$ is its largest eigenvalue on
$\mathcal X_k$, which is at least $R_k(\delta_eZ)$ for the field $\delta_e
Z$ equal to $Z$ on one active link $e$ and zero elsewhere. By
Proposition~\ref{prop:effective}(iii), $R_k(\delta_eZ)\ge2\lambda_kQ_k(
\delta_eZ)=12\lambda_k$, since a link lies in six plaquettes. If $H_k=cR_k$,
then $\lVert(H_k-R_k)|_{\mathcal Y}\rVert=|c-1|\lVert R_k|_{\mathcal Y}
\rVert\ge12|c-1|\lambda_k$, and (ii) with $\ell_k<1$ gives $12|c-1|<10\pi^2
/n^2$.

(iv) At the vector $y$ of (i), $\varepsilon\lambda_k|y|^2$ is at most
$\varepsilon'R_k(y)$, which is at most $10\pi^2\varepsilon'\lambda_k|y|^2/
n^2$.
\end{proof}

The norm of $H_k^{-1}$ on a slice is therefore of order $n_k^2/\lambda_k$
for every $H_k$ with $\lVert H_k-R_k\rVert<\lambda_k$ on it, and the entry
bound of Theorem~\ref{thm:iterate}(c) is at least $n_k^2/(10\pi^2\lambda_k)
(1+\ell_k)^{-1}$ at distance zero: the covariance of the massless modes
does not decay exponentially, uniformly in the volume. By (iii), (H2)
excludes a change of the coupling by any factor independent of $L$, even
one that (H1) allows with $\varepsilon_k$ fixed. Part (iv) is the torus
form of the conversion cost $C_n$ of Remark~\ref{rem:relscales}. The
exponential decay that holds uniformly is that of the fibre covariance,
where Proposition~\ref{prop:effective}(iv) gives a gap, and it follows
from a bound on the form $H_k$ rather than on its inverse:
\begin{enumerate}[label=\textup{(H2$^*$)},leftmargin=*]
\item \emph{local form:} $\lVert H_k\rVert_{(\alpha_k)}\le\Lambda_k
\lambda_k$ on $\mathcal X_k$ with the distance $d_k$, for some $0<\alpha_k
\le1$ and $\Lambda_k\ge1$;
\end{enumerate}
\begin{enumerate}[label=\textup{(D)},leftmargin=*]
\item \emph{local one-step error:} the difference $D_k=H_{k+1}-
\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k|_{\mathcal X_{k+1}}$ has
$\lVert D_k\rVert_{(\alpha_{k+1})}\le\delta_k\lambda_{k+1}$ with the
distance $d_{k+1}$.
\end{enumerate}
At $k=0$, $H_0=2\lambda_0Q$ has diagonal blocks $12\lambda_0$ and, in each
row, eighteen further blocks of norm $2\lambda_0$, at the other links of
the six plaquettes of the link, all at distance at most one; so
(H2$^*$) holds at $k=0$ for every $\alpha_0\in(0,1]$ with $\Lambda_0=12+
36e^{\alpha_0}$. Hypothesis (D) concerns one integration only, while (H2)
concerns the composition of all earlier ones.

For $k<K$ let $\mathcal C_k$ be the inverse of $H_k$ on $\ker B_k\cap
\mathcal X_k$, extended by zero on its orthogonal complement in $\mathcal
X_k$ (the covariance of the fibre, up to the factor of the Gaussian
normalisation), and $\mathcal T_k:\hat{\mathcal X}_{k+1}\to\mathcal X_k$
the map that sends $w$ to the minimiser of $H_k$ on $\{B_kx=w\}$. A coarse
link $(y,\mu)$ is placed, in the units of scale $k$, at the centre $2y+e_
\mu+\frac12(1,1,1,1)$ of $B(y)\cup B(y+e_\mu)$; on the union of the links
of scale $k$ and these points $d$ denotes the $\ell^\infty$ distance in
units of scale $k$, so that $d=2d_{k+1}$ between two coarse links.

\begin{proposition}[what passes from step $k$ to step $k+1$]
\label{prop:fibreinherit}
Let $k<K$ with $n_k\ge4$, and let $H_k$ be positive semidefinite on
$\mathcal X_k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $k=0$, or if (H1) holds at the steps $j<k$ with $\sigma_k=\sum_{j<
k}\varepsilon_j\le\frac12$, then $H_k(x)\ge\lambda_k|x|^2/52$ for $x\in
\ker B_k\cap\mathcal X_k$.
\item Suppose the bound of (i) and (H2$^*$) at scale $k$, and put
$\alpha_*=\alpha_k/(11900\Lambda_k)$. Then for all links $a,b$ of scale $k$
and $i,j$ of scale $k+1$,
\begin{gather*}
\lVert(\mathcal C_k)_{ab}\rVert\le\frac{2186}{\lambda_k}e^{-\alpha_*d(a,b)},
\\
\lVert(\mathcal T_k)_{ai}\rVert\le2186\,\Lambda_ke^{-\alpha_*d(a,i)},\\
\lVert(\mathcal M_kH_k)_{ij}\rVert\le2186\,\Lambda_k^2\lambda_k\,e^{-2
\alpha_*d_{k+1}(i,j)} .
\end{gather*}
\item Under the same hypotheses, with $C_*=2186\cdot2532\cdot11900^4$,
which is less than $1.11\cdot10^{23}$,
\[
\Bigl\lVert\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k|_{\mathcal X_{k+
1}}\Bigr\rVert_{(\alpha_*)}\le C_*\frac{\Lambda_k^6}{\alpha_k^4}\lambda_{k+
1};
\]
so if (D) holds with $\alpha_{k+1}=\alpha_*$, then (H2$^*$) holds at scale
$k+1$ with $\Lambda_{k+1}=C_*\Lambda_k^6\alpha_k^{-4}+\delta_k$.
\item For every positive semidefinite $H$ on $\mathcal X_k$ and $\varepsilon
\ge0$, the form $E=\varepsilon\lambda_k|x|^2$ has $\lVert E\rVert_{(\alpha)}
=\varepsilon\lambda_k$ for every $\alpha$, while $\mathcal M_k(H+E)-\mathcal
M_kH\ge4\varepsilon\lambda_k|w|^2$ on $\hat{\mathcal X}_{k+1}$. So no bound
$\lVert\mathcal M_k(H+E)-\mathcal M_kH\rVert\le C\lVert E\rVert_{(\alpha)}$
holds for all $H$ and $E$ with $C<4$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The averages.} By the formula of the proof of
Theorem~\ref{thm:blockgap}, $V_{y,\mu}$ has the coefficient $\frac18$ on the
eight links $(x,\mu)$, $x\in B(y)$, $o_\mu=1$, which are never tree links,
and $\frac1{16}$ on the links of direction $\mu$ with $o_\mu=0$ in $B(y)$
and in $B(y+e_\mu)$. So a row of $B=B_k$ has absolute sum at most $2$, a
link has total weight at most $\frac18$ in the rows, and every link in the
support of a row lies within distance $1$ of the point of its coarse link:
the transverse coordinates of the midpoints differ from those of the centre
by $\frac12$, and the coordinate $\mu$ by at most $1$. The diagonal entries
of $BB^\top$ are at least $8/64$, and the row $(y,\mu)$ meets only the rows
$(y\pm e_\mu,\mu)$, in at most eight links with coefficients $\frac1{16}$,
so its off-diagonal entries add up to at most $2\cdot\frac8{256}$. By
Gershgorin, $BB^\top\ge\frac1{16}$, and likewise $BB^\top\le\frac8{64}+
\frac{16}{256}+\frac2{32}=\frac14$. These bounds act on each component in
an orthonormal basis of $\g$.

(i) At $k=0$, $H_0=R_0$. Otherwise Theorem~\ref{thm:iterate}(a), whose
proof uses only (H1), gives $H_k\ge(1-\sigma_k)R_k\ge\lambda_kS_k$, and
Proposition~\ref{prop:effective}(iv), whose proof uses only
Theorem~\ref{thm:blockgap} and $S_k\ge Q_k$ and so applies on the torus,
gives $S_k(x)\ge|x|^2/52$ on $\ker B_k\cap\mathcal X_k$, the space $\Phi_W$
of the lattice of scale $k$ with $W$ all its blocks.

(ii) Let $\lambda=\lambda_k$, $\Lambda=\Lambda_k$, $s=\Lambda\lambda$, and
$K=\bigl(\begin{smallmatrix}H_k&sB^\top\\sB&0\end{smallmatrix}\bigr)$ on
$\mathcal X_k\oplus\hat{\mathcal X}_{k+1}$. Lemma~\ref{lem:saddle} applies
with $h=\lVert H_k\rVert\le\Lambda\lambda$, $\beta=\frac1{16}$ and $a=
\lambda/52$: with $\Lambda\ge1$, $|x_1|\le4|g|/(\Lambda\lambda)$,
\begin{gather*}
|x|\le\frac{52(|f|+4|g|)+4|g|}{\lambda}=\frac{52|f|+212|g|}\lambda,\\
|y|\le\frac{4|f|}{\Lambda\lambda}+4|x|\le\frac{212|f|+848|g|}\lambda,
\end{gather*}
so $|x|+|y|\le(264|f|+1060|g|)/\lambda$, and $\lVert K^{-1}\rVert\le1093/
\lambda$ since $264^2+1060^2<1093^2$. With weights $e^{\alpha_kd}$, a row
of $H_k$ in $K$ has sum at most $\Lambda\lambda+\frac18se^{\alpha_k}$, and a
row of $sB$ at most $2se^{\alpha_k}$; with $\alpha_k\le1$ both are at most
$2e\Lambda\lambda\le5.44\Lambda\lambda$. Lemma~\ref{lem:combes} needs a
finite range, and is replaced as follows. For $1$-Lipschitz $\phi$ and
$0\le\alpha\le\alpha_k$, $e^{\alpha\phi}Ke^{-\alpha\phi}=K+E$ with
$\lVert E_{ab}\rVert\le(e^{\alpha d(a,b)}-1)\lVert K_{ab}\rVert$, and
$e^{\alpha r}-1\le(\alpha/\alpha_k)(e^{\alpha_kr}-1)$ by convexity in
$\alpha$; by the Schur test $\lVert E\rVert\le(\alpha/\alpha_k)\,5.44
\Lambda\lambda$. For $\alpha=\alpha_*$, $\lVert K^{-1}E\rVert\le5.44\cdot
1093/11900<\frac12$, and as in Lemma~\ref{lem:combes}
$\lVert e^{\alpha_*\phi}K^{-1}e^{-\alpha_*\phi}\rVert\le2186/\lambda$. With
$\phi=d(\cdot,b)$ every block of $K^{-1}$ satisfies $\lVert(K^{-1})_{ab}
\rVert\le(2186/\lambda)e^{-\alpha_*d(a,b)}$. If $K(x,y)=(f,0)$, then $x\in
\ker B$ and $H_kx-f\perp\ker B$, so $\mathcal C_k$ is the upper left block
of $K^{-1}$. If $K(x,y)=(0,sw)$, then $Bx=w$ and $H_kx+sB^\top y=0$, the
Lagrange condition of the minimum, which is unique by (i); so $\mathcal T_k=
s(K^{-1})_{12}$, and $H_k(x)=-s\langle Bx,y\rangle=-s^2\langle w,(K^{-1})_
{22}w\rangle$, that is, $\mathcal M_kH_k=-s^2(K^{-1})_{22}$. The three
bounds follow, with $d=2d_{k+1}$ between coarse links.

(iii) By (ii) and Lemma~\ref{lem:weightedcount} with $u=\alpha_*\le1$,
\begin{align*}
\Bigl\lVert\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k\Bigr\rVert_{(
\alpha_*)}&\le2186\Lambda_k^2\lambda_{k+1}\sup_i\sum_je^{-\alpha_*d_{k+1}(
i,j)}\\
&\le2186\cdot2532\,\Lambda_k^2\alpha_*^{-4}\lambda_{k+1},
\end{align*}
which is the bound, and restriction to $\mathcal X_{k+1}$ does not increase
it. Adding $D_k$ gives (H2$^*$) at scale $k+1$.

(iv) The infimum of a sum is at least the sum of the infima, and
$\inf\{|x|^2:Bx=w\}=\langle w,(BB^\top)^{-1}w\rangle\ge4|w|^2$ because
$BB^\top\le\frac14$. This is Proposition~\ref{prop:massgrowth} at
$\kappa=0$.
\end{proof}

For $k<K$ write $D_k=H_{k+1}-\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_k
H_k|_{\mathcal X_{k+1}}$ for the error of the step $k$, and consider the
single condition on these errors
\begin{enumerate}[label=\textup{(C)},leftmargin=*]
\item \emph{one-step error, relative and local:} for every $k<K$,
\[
-\frac{\lambda_{k+1}}{\lambda_k^{\vphantom1}}\frac{\mathcal M_kH_k}{
\lambda_{k+1}^2}\le D_k\le\frac{\lambda_{k+1}}{\lambda_k}\frac{\mathcal M_k
H_k}{\lambda_{k+1}^2}\quad\text{on }\mathcal X_{k+1},
\]
and $\lVert D_k\rVert_{(\alpha_{k+1})}\le\delta_k\lambda_{k+1}$ for some
$\delta_k\ge0$.
\end{enumerate}
It is (H1) with $\varepsilon_k=\lambda_{k+1}^{-2}$ together with (D); both
concern one integration only.

\begin{theorem}[the induction over scales under one condition]
\label{thm:allscales}
Let $L/2^K\ge4$, $\lambda_K\ge32$, $0<\alpha_0\le1$, $\Lambda_0=12+36e^{
\alpha_0}$, and define recursively $\alpha_{k+1}=\alpha_k/(11900\Lambda_k)$
and $\Lambda_{k+1}=C_*\Lambda_k^6\alpha_k^{-4}+\delta_k$, with $C_*$ as in
Proposition~\ref{prop:fibreinherit}(iii). For $k\le K$ let $P_k$ be the
conjunction of
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $(1-\sigma_k)R_k\le H_k\le e^{\sigma_k}R_k$, where $\sigma_k=\sum_{j<
k}\lambda_{j+1}^{-2}$;
\item if $k<K$, $H_k(x)\ge\lambda_k|x|^2/52$ on $\ker B_k\cap\mathcal X_k$;
\item (H2$^*$) at scale $k$ with $(\alpha_k,\Lambda_k)$, and, if $k<K$, the
bounds of Proposition~\ref{prop:fibreinherit}(ii) for the fibre covariance,
the minimiser map and the block infimum.
\end{enumerate}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $P_0$ holds, and for every $k<K$, $P_k$ and (C) at the step $k$
imply $P_{k+1}$. No other hypothesis enters.
\item Hence under (C), $P_k$ holds for every $k\le K$, with $\sigma_k\le
0.4865$, so $\frac12R_k\le H_k\le1.65\,R_k$; the bounds of (a) and (b) are
uniform in $\lambda_0$, $K$ and $L$, and those of (c) are uniform in $L$.
\item The reference chain $H_k=R_k$ satisfies (C) with $D_k=0$, so $P_k$
holds for it for every $k$, unconditionally.
\item The constants of (c) are not bounded in $k$: $\Lambda_k\ge48^{6^k}$
and $\alpha_{k+1}\le\alpha_k/(5.7\cdot10^5)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $P_0$: $H_0=R_0$, Proposition~\ref{prop:fibreinherit}(i) at $k=0$, and
the computation after (D). Let $P_k$ and (C) at the step $k$ hold. By the
first half of (C), (H1) holds at the step $k$ with $\varepsilon_k=\lambda_{
k+1}^{-2}<1$; as in the proof of Theorem~\ref{thm:iterate}(a), $\mathcal
M_k$ is monotone and positively homogeneous, so (a) at $k$ gives $(1-\sigma
_k)(1-\varepsilon_k)R_{k+1}\le H_{k+1}\le e^{\sigma_k}(1+\varepsilon_k)R_{
k+1}$, which is (a) at $k+1$ since $(1-\sigma_k)(1-\varepsilon_k)\ge1-
\sigma_{k+1}$. The bound $\sigma_{k+1}\le\sigma_K\le0.4865$ of
Theorem~\ref{thm:iterate}(b) with $c_\varepsilon=1$ and $\lambda_K\ge32$,
and Proposition~\ref{prop:fibreinherit}(i), give (b) at $k+1$. The bounds of
(c) at $k$ are Proposition~\ref{prop:fibreinherit}(ii), from (b) and (H2$^*
$) at $k$, and (H2$^*$) at $k+1$ is Proposition~\ref{prop:fibreinherit}(iii)
with the second half of (C). (ii) Induction with (i); $1-0.4865\ge\frac12$
and $e^{0.4865}\le1.65$. (iii) $R_{k+1}=\frac{\lambda_{k+1}}{\lambda_k}
\mathcal M_kR_k$ by definition. (iv) $\Lambda_0\ge48$, $C_*\ge1$ and
$\alpha_k\le1$ give $\Lambda_{k+1}\ge\Lambda_k^6$, and $11900\cdot48>5.7
\cdot10^5$.
\end{proof}

Hypothesis (H2) is not used, and by Proposition~\ref{prop:h2volume} it does
not hold with $G_k$ and $\ell_k$ independent of $L$. The large-field cost
(H3) is independent of (C): it concerns the values of the action far from
the background, which no bound on Hessians at the background controls, and
the proof of Theorem~\ref{thm:iterate}(d) uses (H3) alone, so that part
holds at every step at which (H3) holds. The theorem is the induction that
the present estimates support: the relative comparison and the fibre gap
pass from step $k$ to step $k+1$ with constants independent of $k$, and the
locality of the fibre passes with constants that grow faster than any
exponential. The decay length of the fibre covariance at scale $k$,
$\alpha_k^{-1}$ in units of $2^k$, is more than $(5.7\cdot10^5)^k$ in those
units, so the bound of (c) says nothing beyond the first steps at any
volume. A bound uniform in $k$ cannot come from
Proposition~\ref{prop:fibreinherit}(ii), (iii) alone, which use only the
size of $H_k$ and its gap, and by part (iv) of that proposition a
comparison of $H_k$ with the uniformly local reference $R_k$
(Theorem~\ref{thm:effectivelocal}) in an absolute weighted norm loses a
factor of at least four per step. Condition (C) is not proved for any $k$
(Proposition~\ref{prop:iteratestatus}(i), Remark~\ref{rem:relstepinputs}).

\begin{proposition}[the count of scales]\label{prop:scalecount}
Along the one-loop running $\lambda_k=\lambda_0-tk$, with $\beta=4\lambda$
and $b=11/(3\pi^2)$, so that $4t=b\log2$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The hypothesis $\lambda_K\ge32$ of Theorem~\ref{thm:allscales}
allows $K=\lfloor(\lambda_0-32)/t\rfloor$ steps, which is unbounded as
$\lambda_0\to\infty$; under (C) the bounds (a) and (b) of
Theorem~\ref{thm:allscales} hold uniformly over all of them.
\item The large-field estimates of Sec.~\ref{ssec:lfstep}, in the form
proved at the first step (Theorem~\ref{thm:sfcalm},
Proposition~\ref{prop:sfrelative}), give no activity bound at a coupling
$\lambda\le809300$, so at most the steps with $\lambda_k>809300$ can
receive (H3) from them. At least $(809300-\lambda_K)/t-1$ steps $k<K$ have
$\lambda_k\le809300$, more than $1.257\cdot10^7$ when $\lambda_K\le1$,
whatever $\lambda_0$. The lattice spacing at the last scale with
$\lambda_k>809300$ is less than $e^{-8.713\cdot10^6}$ times the spacing of
the scale at which $\lambda_k$ reaches one.
\item The islands of Theorem~\ref{thm:islandscales} at the Wilson coupling
$\beta_W=4\lambda_0$ are controlled at the scales $j\le j_{\max}$, and if
$j_{\max}\ge1$ then $j_{\max}\le1+\log_{16}(\beta_W/(2.895\cdot10^{23}))$,
while the running from $\beta_W$ to $\beta=4$ has $(\beta_W-4)/(b\log2)$
steps.
\item Under (H1) with $\varepsilon_k\le\lambda_{k+1}^{-2}$ and $\lambda_K
\ge32$, the ratio of the upper to the lower comparison constant of $H_k$
with $R_k$ is at most $3.3$ for every $k$, and on $\Z^4$, $2\lambda_kQ_k\le
R_k\le512\lambda_kQ_k$ for every $k$. The factor four of
Theorem~\ref{thm:stepsharp} enters $R_k$ once and does not compound.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\lambda_K=\lambda_0-tK\ge32$ if and only if $K\le(\lambda_0-32)/t$.
(ii) By Proposition~\ref{prop:iteratestatus}(iv), for every $\kappa<
\kappa_c$ the rates satisfy $a(\lambda,\kappa)<9$ and $a_2(\lambda,\kappa)<
9$ for $100\le\lambda\le809300$, and the estimates require $\lambda\ge100$.
The steps $k<K$ with $\lambda_k\le809300$ are those with $(\lambda_0-809300)
/t\le k\le K-1$, and $K=(\lambda_0-\lambda_K)/t$; the bound $(809300-1)/t>
1.257\cdot10^7$ is in Proposition~\ref{prop:iteratestatus}(iv). With the
same count for the coupling $\lambda_{k+1}$ of the step, the conclusion is
unchanged. One step doubles the spacing, and $k$ steps lower $\beta$ by
$bk\log2$; so between $\beta=4\cdot809300=3237200$ and $\beta=4$ the spacing
grows by $2^{(3237200-4)/(b\log2)}=e^{(3237200-4)/b}$, and $b\le0.371512$
gives $(3237200-4)/b>8.713\cdot10^6$.
(iii) $\beta^*_{j+1}>16\beta^*_j$ and $\beta^*_1\ge2.895\cdot10^{23}$ give
$\beta^*_j\ge16^{j-1}\cdot2.895\cdot10^{23}$, and $\beta_W\ge\beta^*_{j_{\max}}
$. The count of steps is (i) with $\lambda_K=1$ and $t=b\log2/4$.
(iv) Theorem~\ref{thm:allscales}(ii) gives the constants $\frac12$ and
$1.65$, whose ratio is $3.3$. The second statement is
Theorem~\ref{thm:effectiveupper} and $R_k=2\lambda_kS_k$. The reference is
built from infima, $R_{k+1}=\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kR_k$,
and not from a comparison with $\lambda_kQ_k$ at each step.
\end{proof}

Fig.~\ref{fig:induction} draws the induction and the growth of its constants.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_induction.png}
\caption{The induction over scales of Theorem~\ref{thm:allscales}, schematic in
(a). (a)~The tori of the scales $k=0,\dots,4$, the statement $P_k$ on each
and the condition~(C) on each step; the couplings $\lambda_k$ are at least
$809300$ on the blue tori and below it on the red ones, and along the
one-loop running more than $1.257\cdot10^7$ steps lie between $809300$ and
$1$ (Proposition~\ref{prop:iteratestatus}). (b)~The lower bound
$\Lambda_k\ge48^{6^k}$ on the constants of the induction, as
$\log_{10}\log_{10}$, against the bound $\sigma_k\le0.4865$, which holds
for every $k$.}
\label{fig:induction}
\end{figure*}

\begin{remark}[how the constants evolve]\label{rem:allscalesconstants}
Along the induction of Theorem~\ref{thm:allscales}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the coupling decreases by $t$ per step; the number of steps is
unbounded as $\lambda_0\to\infty$, and nothing in $P_k$ requires it to
be bounded;
\item the summed relative error $\sigma$ is at most $\lambda_K^{-2}+1/(t
\lambda_K)$ for errors $\varepsilon_k\le\lambda_{k+1}^{-2}$, uniformly in
$\lambda_0$; errors $\varepsilon_k\ge c\lambda_{k+1}^{-1}$ give $\sigma\ge
(c/t)\log(\lambda_0/\lambda_K)$ (Theorem~\ref{thm:iterate}(b)), so
one-step errors of order $g^2$ do not close;
\item the comparison constants of $H_k$ with $R_k$ stay in $[\frac12,1.65]$
and the fibre gap stays $\lambda_k/52$; the lower constant $1/2956$ and the
factors $\theta(\kappa_0)$ of Theorem~\ref{thm:stepconstants} concern the
coarse action $A_1$, not $H_k$, and their products over the steps tend to
zero (Remark~\ref{rem:iteratelinear});
\item the locality constants obey $\alpha_{k+1}=\alpha_k/(11900\Lambda_k)$
and $\Lambda_{k+1}=C_*\Lambda_k^6\alpha_k^{-4}+\delta_k$ and are unbounded;
an absolute weighted bound on $H_k-R_k$ grows by a factor of at least four
per step (Proposition~\ref{prop:fibreinherit}(iv)), as in
Remark~\ref{rem:relscales};
\item the large-field input fails first: with the first-step estimates it
stops at $\lambda=809300$, more than $1.257\cdot10^7$ steps above coupling
one (Proposition~\ref{prop:scalecount}(ii));
\item the island thresholds grow by a factor of more than $16$ per scale, so
the islands are controlled on $O(\log\beta_W)$ of the
$(\beta_W-4)/(b\log2)$ scales;
\item at a curved background, outside the setting of this subsection, the
one-step factor of a plaquette remainder is $1+130\lVert\kappa^{(j)}
\rVert_2$ at scale $j$ (Proposition~\ref{prop:actionloops}(iii)), and the
product over the scales is bounded exactly when $\sum_j\lVert\kappa^{(j)}
\rVert_2<\infty$ (Remark~\ref{rem:actioniteration}); on calm windows at the
levels $K_j$ this holds if $\sum_jK_j<\infty$ (Corollary~\ref{cor:actioncalm}).
Levels $K_j\le c\lambda_{j+1}^{-2}$ have $\sum_jK_j\le c(\lambda_K^{-2}+1/(t
\lambda_K))$, as in Theorem~\ref{thm:iterate}(b). Levels $K_j\ge c\lambda_
{j+1}^{-1/2}$, the order of the calm thresholds that the large-field rate
condition requires (Remark~\ref{rem:iteratelinear}), have $\sum_{j<K}K_j\ge
(2c/t)(\lambda_0^{1/2}-\lambda_K^{1/2})$, since $t\lambda_{j+1}^{-1/2}\ge
\int_{\lambda_{j+1}}^{\lambda_j}\lambda^{-1/2}d\lambda$; then the
sufficient condition of Remark~\ref{rem:actioniteration} fails as $\lambda_0
\to\infty$.
\end{enumerate}
So the induction step is proved, and the induction closes over all scales
under the one condition (C): uniformly in $\lambda_0$ for the relative
comparison and the fibre gap, and with constants growing in $k$ for
locality. The first open input on the way is (C) at $k=0$. The large-field
cost is a separate input, and the estimates proved for it at the first
step give nothing at $\lambda_k\le809300$.
\end{remark}

\subsection{Gauge-invariant local remainders}\label{ssec:localrem}

The factor $C_n$ of Proposition~\ref{prop:relstep} and the loss $\kappa
n^2$ of Proposition~\ref{prop:curvedloops} come from the gap of the whole
window off its gauge directions. The inverse of the gauge-fixed form of
the window does not decay uniformly in $n$: by
Lemma~\ref{lem:windowgap}(iv) its norm is at least $C_n^-$, so by the
Schur test and Lemma~\ref{lem:weightedcount} no bound $Ce^{-\alpha d(a,b)}$
on its blocks holds with $C$ and $\alpha$ independent of $n$, and on the
torus Proposition~\ref{prop:h2volume} gives the same. What decays
uniformly is the covariance of the fibre
(Proposition~\ref{prop:fibreinherit}(ii)), and it makes the terms of an
induced action local. This subsection shows that locality removes $C_n$
when each local term is gauge invariant on a box of its own: the gap of
that box replaces the gap of the window. It also shows that the hypothesis
(H), stated for the chart density, is incompatible with a local invariant
density on large windows, that at curved backgrounds the loss is of order
$\lVert\kappa\rVert_2$ for every local remainder and not of order
$\kappa$ uniformly in $n$, and that condition (C) of
Theorem~\ref{thm:allscales} follows from such a representation of the
one-step error. Gauge-invariant localised effective actions of this kind
are what the cluster expansions of Ba{\l}aban~\cite{Bal87,Bal88} produce
for his averaging operations; for the cut-off averages they are a
hypothesis here.

\emph{Setting.} Let $G\subset\U(N)$ be compact and connected, with a Lie
algebra $\g$ of trivial centre, such as $\SU(N)$, with $\ip XY=-\Tr(XY)$
on $\g$ and operator norms for matrices in $\U(N)$, as in the curved part
of Sec.~\ref{ssec:relstep}. A \emph{box} $X$ of side $r\ge1$ is the set of
sites $\prod_\nu[b_\nu,b_\nu+r]$ of the coarse lattice, which is $\Z^4$ or
a torus of side at least $r+2$. Let $L_X$ be its links, those with both
ends in $X$, $P_X$ its plaquettes, those with all four corners in $X$, and
$\ell_X=\lvert L_X\rvert=4r(r+1)^3$. A \emph{local term} on $X$ is a $C^2$
function $f$ of the links of $X$ with $f(gV)=f(V)$ for every $g\in G^X$,
where $(gV)_{y,\mu}=g_yV_{y,\mu}g_{y+e_\mu}^{-1}$. A \emph{local
remainder} is a sum $R=\sum_{X\in\mathcal X}f_X$ over a family of boxes,
repetitions allowed, with $f_X$ a local term on $X$, whose series
converges with its first two derivatives near the background. For $V\in
G^{L_X}$, $\Hess f(V)$ is the Hessian at $0$ of $\omega\mapsto f(Ve^\omega)$
on $\g^{L_X}$, and $h_X=\lVert\Hess f_X(I)\rVert$ is its norm at the
trivial field, which depends on $f_X$ alone. For a background $V_0$ and
$w\in\g^K$, extended by zero off $K$, put $Q_X^{V_0}(w)=\sum_{p\in
P_X}\lVert Z_p(w)\rVert^2$, so that $\sum_XQ_X^{V_0}$ counts each
plaquette of $Q^{V_0}$ once for every box that contains it. Put
\[
\rho_r=\frac1{4\sin^2(\pi/(2r+2))}\le\frac{(r+1)^2}4 .
\]

\begin{lemma}[a box with every site gauged]\label{lem:boxgap}
Let $X$ be a box of side $r$ and $(d_X\eta)_{y,\mu}=\eta_y-\eta_{y+e_\mu}$
for $\eta\in\g^X$. If $u\in\g^{L_X}$ is orthogonal to $d_X(\g^X)$, then
\[
\lvert u\rvert^2\le\rho_r\sum_{p\in P_X}\lVert(du)_p\rVert^2 ,
\]
where $(du)_p=u_{k_1}+u_{k_2}-u_{k_3}-u_{k_4}$ for $p$ with links
$k_1,\dots,k_4$ in the order of Sec.~\ref{ssec:relstep}.
\end{lemma}

\begin{proof}
Componentwise in an orthonormal basis of $\g$ it suffices to treat real
fields. The cochain complex of $X$ in degrees $0,1,2$, with the sites,
links and plaquettes of $X$ as cells and the coboundaries $d_X$ and $d$,
is the fourfold tensor product of the complex of the path $[0,r]$, in
which $C^0=\R^{r+1}$, $C^1=\R^r$ and $d$ is the difference operator; the
orientations of the cells change only signs, which do not change norms.
With the product inner products the Laplacian $\Delta=dd^*+d^*d$ of the
product is the sum of the Laplacians of the factors, as in the proof of
Lemma~\ref{lem:windowgap}(ii). On $C^0$, $d^*d$ is the Laplacian of the
path with $r+1$ vertices, with eigenvalues $4\sin^2(\pi j/(2r+2))$ for
$0\le j\le r$. Since $d$ maps $C^0$ onto $C^1$, $dd^*$ is invertible on
$C^1$, with the nonzero eigenvalues of $d^*d$, the least being $\rho_r^{-1}$.
A $1$-cochain of the product is a sum of tensors with exactly one factor of
degree one, so $\Delta_1\ge\rho_r^{-1}$. If $u\perp d_X(C^0)$, then
$d_X^*u=0$ and $\sum_p(du)_p^2=\ip u{\Delta_1u}\ge\rho_r^{-1}\lvert u
\rvert^2$. Finally $\sin x\ge2x/\pi$ on $[0,\pi/2]$.
\end{proof}

\begin{lemma}[a local term at a flat background]\label{lem:flatterm}
Let $f$ be a local term on a box $X$ of side $r$, and let $V_0\in G^{L_X}$
have $V_{0,p}=I$ for every $p\in P_X$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the gradient of $\omega\mapsto f(V_0e^\omega)$ vanishes at $0$;
\item $\Hess f(V_0)[w,d^X_{V_0}\eta]=0$ for every $w\in\g^{L_X}$ and
$\eta\in\g^X$, where $(d^X_{V_0}\eta)_{y,\mu}=\operatorname{Ad}(V_{0,y,
\mu}^{-1})\eta_y-\eta_{y+e_\mu}$;
\item $\lVert\Hess f(V_0)\rVert=\lVert\Hess f(I)\rVert$, and for every
$w\in\g^{L_X}$
\[
\bigl\lvert\Hess f(V_0)[w,w]\bigr\rvert\le\lVert\Hess f(I)\rVert\,\rho_r\,
Q_X^{V_0}(w).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:smallcurv}, the links $(x,\mu)$ of $X$
with $x_\nu=b_\nu$ for every $\nu<\mu$ form a spanning tree, and some
$g\in G^X$ has $gV_0=I$ on it. For another link $(x,\mu)$ let $\nu<\mu$ be
the least direction with $x_\nu>b_\nu$; the plaquette in the plane
$\{\nu,\mu\}$ at $x-e_\nu$ lies in $P_X$ and its two links of direction
$\nu$ lie in the tree, so its holonomy $I$ gives $(gV_0)_{x,\mu}=(gV_0)_{
x-e_\nu,\mu}$, and induction gives $gV_0=I$ on $L_X$. With $(Tw)_{y,\mu}=
\operatorname{Ad}(g_{y+e_\mu})w_{y,\mu}$, an isometry, $(gV_0)e^{Tw}=g(V_0
e^w)$, so $f(gV_0e^{T\omega})=f(V_0e^\omega)$, $Q^{gV_0}_X(Tw)=Q^{V_0}_X
(w)$ and $Td^X_{V_0}\eta=d^X_{gV_0}(\operatorname{Ad}(g)\eta)$, as in that
proof. So it suffices to take $V_0=I$, where $d^X_I=d_X$.

(i) A constant $h\in G$ acts by $e^\omega\mapsto e^{\operatorname{Ad}(h)
\omega}$, so the gradient $(\nabla_kf(0))_k$ is fixed by every
$\operatorname{Ad}(h)$, hence commutes with $\g$ and lies in the centre of
$\g$, which is $0$. (ii) The proof of Lemma~\ref{lem:invariantslice}(i),
with $\Gamma_W$ replaced by $G^X$ and $K$ by $L_X$, gives $\Hess f(0)[w,
d_X\eta]=-Df(0)[D\zeta(0)w]$, which vanishes by (i). (iii) The first
statement is the transport above. By (ii) the symmetric form $\Hess f(0)$
vanishes on $d_X(\g^X)$ in each argument, so $\Hess f(0)[w,w]=\Hess f(0)
[u,u]$ for the orthogonal projection $u$ of $w$ off $d_X(\g^X)$, which is
at most $\lVert\Hess f(0)\rVert\lvert u\rvert^2$. Lemma~\ref{lem:boxgap}
and $du=dw$, since the curvature of $d_X\eta$ vanishes, bound
$\lvert u\rvert^2$ by $\rho_r\sum_{p\in P_X}\lVert(dw)_p\rVert^2$, and at
$V_0=I$, $Z_p(w)=(dw)_p$ by~\eqref{eq:pathexp}.
\end{proof}

\begin{theorem}[local remainders at flat backgrounds]\label{thm:localflat}
Let $R=\sum_{X\in\mathcal X}f_X$ be a local remainder, let $V_0$ be flat on
every plaquette of every box of $\mathcal X$, the links off $K$ included,
and put
\[
\mathcal L_0=\sup_p\sum_{X:\,p\in P_X}h_X\rho_{r_X}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\lvert\Hess R(V_0)[w,w]\rvert\le\mathcal L_0\,Q^{V_0}(w)$ for every
$w\in\g^K$, on the window and, with all links variable, on $\Z^4$ or on a
torus.
\item On the window, $R$ is $\Gamma_W$-invariant and $\lvert\mathcal HR(w,w)
\rvert\le\mathcal L_0\,Q^{V_0}(\Pi_{V_0}w)$. At $V_0=I$ this is at most
$\mathcal L_0Q_1(w)\le(\mathcal L_0/c_*)\,S_W(w)$, for every $n$.
\item If each box carries at most one term and $h_X\le\eta e^{-\alpha r_X}$
with $\eta,\alpha>0$, then $\mathcal L_0\le180\,e^\alpha\eta\,(1-e^{-\alpha}
)^{-7}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The Hessian of the series is the series of the Hessians. By
Lemma~\ref{lem:flatterm}(iii), applied to the restriction of $w$ to $L_X$,
\begin{align*}
\lvert\Hess R(V_0)[w,w]\rvert&\le\sum_Xh_X\rho_{r_X}\sum_{p\in P_X}\lVert
Z_p(w)\rVert^2\\
&=\sum_p\lVert Z_p(w)\rVert^2\sum_{X:\,p\in P_X}h_X\rho_{r_X},
\end{align*}
which is at most $\mathcal L_0Q^{V_0}(w)$.

(ii) An element of $\Gamma_W$ fixes the links off $K$ and acts on the links
of $X$ through its restriction to the sites of $X$, an element of $G^X$; so
every $f_X$, and $R$, is $\Gamma_W$-invariant.
Lemma~\ref{lem:invariantslice}(ii) gives $\mathcal HR(w,w)=\Hess R(V_0)
[\Pi_{V_0}w,\Pi_{V_0}w]$, and (i) applies. At $V_0=I$, $Q^I=Q_1$ vanishes
on $\mathcal O$ and is positive semidefinite, so $Q_1(\Pi w)=Q_1(w)$, and
$Q_1\le S_W/c_*$ by Lemma~\ref{lem:windowgap}(iii).

(iii) A plaquette in the plane $\{\mu,\nu\}$ at $x$ lies in the box of side
$r$ with corner $b$ only if $b_\mu\in[x_\mu-r+1,x_\mu]$, $b_\nu\in[x_\nu-r
+1,x_\nu]$ and $b_\lambda\in[x_\lambda-r,x_\lambda]$ for the two other
directions, so in at most $r^2(r+1)^2$ boxes of side $r$. Hence
$\mathcal L_0\le\frac\eta4\sum_{r\ge1}(r+1)^6e^{-\alpha r}$. Since $m^6\le
720\binom{m+6}6$ and $\sum_{m\ge0}\binom{m+6}6x^m=(1-x)^{-7}$,
$\sum_{r\ge1}(r+1)^6e^{-\alpha r}\le e^\alpha\sum_{m\ge0}m^6e^{-\alpha m}\le
720\,e^\alpha(1-e^{-\alpha})^{-7}$.
\end{proof}

The bound holds for every local term; for the filled loops of
Proposition~\ref{prop:flatloops} the factor $\rho_r$ is not needed, since
their Hessian at a flat background is already a form in the curvatures.
At the trivial background it gives the one-step bound of
Proposition~\ref{prop:relstep} without $C_n$, once the hypothesis is put on
the gauge-invariant density.

\begin{corollary}[one step with a local invariant remainder]
\label{cor:localstep}
Let $U=I$, so that $V_0=I$, and let $A^{\rm gi}=A_0+R$ near $I$, where $A_0$
is $\Gamma_W$-invariant with $\mathcal HA_0=2\lambda S_W$ and $R$ is a
local remainder with $\mathcal L_0\le\lambda\varepsilon$. Then the error
$E=\mathcal HA^{\rm gi}-2\lambda S_W$ vanishes on $\g^K\times\mathcal O$ and
\[
\lvert E(w,w)\rvert\le\lambda\varepsilon\,Q_1(w)\le\frac\varepsilon{2c_*}
\cdot2\lambda S_W(w)\qquad(w\in\g^K),
\]
so that $(1-\frac\varepsilon{2c_*})2\lambda S_W\le\mathcal HA^{\rm gi}\le
(1+\frac\varepsilon{2c_*})2\lambda S_W$ for every $n$, with $\frac1{2c_*}<
3.433$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:invariantslice}(ii) the covariant Hessian is linear in
the function, so $E=\mathcal HR$. It vanishes on $\g^K\times\mathcal O$ by
Lemma~\ref{lem:invariantslice}(ii), and Theorem~\ref{thm:localflat}(ii)
bounds it. The constant follows from $2c_*>0.29131$, as in
Corollary~\ref{cor:loopstep}.
\end{proof}

The factor $C_n$ of Proposition~\ref{prop:relstep} and of
Corollary~\ref{cor:loopstep} therefore comes from the form of the
hypothesis. Hypothesis (H) bounds the Hessian of the chart density $A$,
which differs from the invariant density $A^{\rm gi}$, the density with
respect to Haar measure, by the Haar term. The two cannot both be local on
a large window unless the error in (H) is of order $g^2$.

\begin{proposition}[the chart hypothesis against locality]
\label{prop:chartlocal}
Let $G=\SU(2)$ and $U=I$. Suppose that $A^{\rm gi}=A_0+R$ as in
Corollary~\ref{cor:localstep}, with constant $\mathcal L_0$, and that the
chart density $A$ satisfies the upper half of (H): $\Hess A(0)[\sigma,
\sigma]\le2\lambda S_W(\sigma)+\lambda\varepsilon\lvert\sigma\rvert^2$ for
$\sigma\in\mathcal O^\perp$. Then
\[
\lambda\varepsilon\ge\frac13-\frac{\mathcal L_0}{C_n^-}\ge\frac13-\frac{3
\pi^2\mathcal L_0}{(n+1)^2}.
\]
In particular $\lambda\varepsilon\ge\frac16$ on every window with
$(n+1)^2\ge18\pi^2\mathcal L_0$.
\end{proposition}

\begin{proof}
On the slice $A^{\rm gi}(\Upsilon(s,\eta))=A(s)+\sum_k\log j(s_k)$, so, as
in the proof of Proposition~\ref{prop:relstep}(ii),
\[
\mathcal HA^{\rm gi}(w,w)=\Hess A(0)[\Pi w,\Pi w]+\frac1{12}\sum_k\Tr
\bigl(\operatorname{ad}_{(\Pi w)_k}^2\bigr),
\]
and the last sum is $-\frac13\lvert\Pi w\rvert^2$ for $\SU(2)$.
Let $w\ne0$ be the field of Lemma~\ref{lem:windowgap}(iv), with $w\in
\mathcal O^\perp$, so $\Pi w=w$, and $\lvert w\rvert^2=C_n^-Q_1(w)$. The
hypothesis gives $\mathcal HA^{\rm gi}(w,w)-2\lambda S_W(w)\le(\lambda
\varepsilon-\frac13)\lvert w\rvert^2$, and Corollary~\ref{cor:localstep}
gives that this difference is at least $-\mathcal L_0Q_1(w)=-\mathcal L_0
\lvert w\rvert^2/C_n^-$. Divide by $\lvert w\rvert^2$ and use $C_n^-\ge
(n+1)^2/(3\pi^2)$.
\end{proof}

An error of order $g^2=1/\lambda$ in each step is not summable over the
scales (Remark~\ref{rem:relscales}). The measure defines the invariant
density, and the localised actions of Ba{\l}aban are invariant; so the
hypothesis belongs on $A^{\rm gi}$, and in that form the Haar term does not
appear.

\emph{Curved backgrounds.} At a background that is not flat on a box, a
local term has a gradient there, and Lemma~\ref{lem:flatterm} fails. The
term is compared with its value at the trivial field after a gauge
transformation of the box, which costs a Euclidean term proportional to the
curvature in the box, and the Euclidean term is paid with the $\ell^4$
bound of Lemma~\ref{lem:windowlfour}. The following lemma gives the
constants from bounds on complex neighbourhoods, the form in which
cluster expansions bound their terms.

\begin{lemma}[derivatives from analytic bounds]\label{lem:cauchy}
Let $f$ be a function of the links of a finite set $L$, $a\ge0$ and
$\rho>0$; $\g\otimes\C$ carries the Hermitian extension of the norm, and
$e^\xi e^\omega$ is the product link by link.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\omega\mapsto f(e^\omega)$ extends holomorphically to
$\{\omega\in(\g\otimes\C)^L:\lVert\omega_k\rVert<\rho\ \forall k\}$ with
modulus at most $a$, then $\lVert\Hess f(I)\rVert\le2a/\rho^2$.
\item If the function $(\xi,\omega)\mapsto f(e^\xi e^\omega)$ extends
holomorphically to the set where $\lVert\xi_k\rVert<\rho$ and $\lVert
\omega_k\rVert<\rho$ for every $k$, with modulus at most $a$, then for
every $v\in\g^L$ and $V=e^\xi$ with $\xi\in\g^L$ and $\delta=\max_k\lVert
\xi_k\rVert\le\rho/2$,
\[
\bigl\lvert\Hess f(V)[v,v]-\Hess f(I)[v,v]\bigr\rvert\le\frac{4a\delta}
{\rho^3}\lvert v\rvert^2 .
\]
\item If $G=\SU(N)$ and $\lVert I-V\rVert\le\min(1,3/N)$, then $V=e^\xi$
with $\xi\in\g$ and $\lVert\xi\rVert\le\frac\pi3\sqrt N\,\lVert I-V
\rVert$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $v\in\g^L$, $v\ne0$, let $m=\max_k\lVert v_k\rVert$. The function
$z\mapsto f(e^{zv})$ is holomorphic for $\lvert z\rvert<\rho/m$ and bounded
by $a$, and its second derivative at $0$ is $\Hess f(I)[v,v]$, since
$\omega=zv$ is a line. Cauchy's inequality gives $\lvert\Hess f(I)[v,v]
\rvert\le2am^2/\rho^2\le2a\lvert v\rvert^2/\rho^2$.
(ii) Let $G(s,z)=f(e^{s\xi}e^{zv})$, holomorphic for $\lvert s\rvert<\rho/
\delta$ and $\lvert z\rvert<\rho/m$, with $\lvert G\rvert\le a$. Then
$\Hess f(V)[v,v]=\partial_z^2G(1,0)$ and $\Hess f(I)[v,v]=\partial_z^2G
(0,0)$. For $0\le s\le1$ the bidisc about $(s,0)$ with radii $\rho/(2
\delta)\le\rho/\delta-1$ and $\rho/m$ lies in the domain, so Cauchy's
inequality gives $\lvert\partial_s\partial_z^2G(s,0)\rvert\le2a\cdot2\delta
m^2/\rho^3$; integrate over $s\in[0,1]$.
(iii) Let $e^{i\theta_j}$, $\lvert\theta_j\rvert\le\pi$, be the
eigenvalues of $V$. Then $2\lvert\sin(\theta_j/2)\rvert\le\lVert I-V\rVert
\le1$, so $\lvert\theta_j\rvert\le\pi/3$, and $\sin x\ge3x/\pi$ on $[0,
\pi/6]$ gives $\lvert\theta_j\rvert\le\frac\pi3\lVert I-V\rVert$. The
skew-Hermitian $\xi$ with the eigenvalues $i\theta_j$ on the eigenspaces of
$V$ has $e^\xi=V$, and $\sum_j\theta_j\in2\pi\Z$ with $\lvert\sum_j\theta_j
\rvert\le\frac{N\pi}3\lVert I-V\rVert\le\pi$, so $\Tr\xi=0$ and $\xi\in
\g$. Finally $\lVert\xi\rVert^2=\sum_j\theta_j^2$.
\end{proof}

\begin{theorem}[local remainders at curved backgrounds]\label{thm:localcurved}
Let $R=\sum_{X\in\mathcal X}f_X$ be a local remainder near $V_0\in G^K$,
the links off $K$ given, every box of $\mathcal X$ containing a link of
$K$. Let $\kappa_p=\lVert I-V_{0,p}\rVert$, $\kappa_X=\max_{p\in P_X}
\kappa_p$ and $\delta_X=3r_X\kappa_X$, and suppose:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\lVert\kappa\rVert_2\le\frac19$, with $\lVert\kappa\rVert_2$ as in
Lemma~\ref{lem:windowlfour};
\item for every $X$ there is $t_X\ge0$ with
\[
\bigl\lvert\Hess f_X(V)[v,v]-\Hess f_X(I)[v,v]\bigr\rvert\le t_X\max_{k\in
L_X}\lVert I-V_k\rVert\,\lvert v\rvert^2
\]
whenever $\max_{k\in L_X}\lVert I-V_k\rVert\le\delta_X$.
\end{enumerate}
Put $\rho_X=\rho_{r_X}$, $b_X=3r_X\bigl(h_X\rho_X(\sqrt{432}+432\delta_X)
+t_X\bigr)$,
\[
\begin{gathered}
\mathcal L_\kappa=\sup_p\sum_{X:\,p\in P_X}h_X\rho_X\bigl(1+\sqrt{432}\,
\delta_X\bigr),\\
B_1=\sup_{k\in K}\sum_{X:\,k\in L_X}b_X,\qquad B_2=\sup_p\sum_{X:\,p\in
P_X}b_X\ell_X,
\end{gathered}
\]
and $\kappa_*=(\sum_p\kappa_p^2)^{1/2}$, the sum over the plaquettes of the
boxes of $\mathcal X$. Then for every $w\in\g^K$
\[
\lvert\mathcal HR(w,w)\rvert\le\bigl(\mathcal L_\kappa+c_4(B_1B_2)^{1/2}
\kappa_*\bigr)\,Q^{V_0}(\Pi_{V_0}w).
\]
None of the constants depends on $n$. If $V_0$ is flat on the boxes, the
factor is $\mathcal L_0$ of Theorem~\ref{thm:localflat}. Under the
hypotheses of Lemma~\ref{lem:cauchy}\textup{(ii)}, \textup{(iii)} for $f_X$,
with constants $a_X,\rho$, hypothesis~\textup{(b)} holds with $t_X=\frac{4
\pi\sqrt N}3a_X\rho^{-3}$ when $\delta_X\le\min(1,\frac3N,\frac{3\rho}{2\pi
\sqrt N})$.
\end{theorem}

\begin{proof}
Write $u=\Pi_{V_0}w$ and $\lvert u_X\rvert^2=\sum_{k\in L_X}\lVert u_k
\rVert^2$, with $u=0$ off $K$. As in Theorem~\ref{thm:localflat}(ii), $R$
is $\Gamma_W$-invariant and $\mathcal HR(w,w)=\sum_X\Hess f_X(V_0)[u,u]$.

Fix $X$. The tree argument in the proof of Lemma~\ref{lem:smallcurv},
carried out in $X$, where $\sum_{\nu<\mu}(x_\nu-b_\nu)\le3r_X$ for every
link $(x,\mu)$ of $X$ and every plaquette used lies in $P_X$, gives
$g\in G^X$ with $\lVert I-(gV_0)_k\rVert\le\delta_X$ for every $k\in L_X$.
With $V'=gV_0$ and $v=Tu$ as in the proof of Lemma~\ref{lem:flatterm},
$\Hess f_X(V_0)[u,u]=\Hess f_X(V')[v,v]$, $\lvert v\rvert=\lvert u_X
\rvert$ and $Q_X^{V'}(v)=Q_X^{V_0}(u)$. By (b),
\[
\lvert\Hess f_X(V')[v,v]-\Hess f_X(I)[v,v]\rvert\le t_X\delta_X\lvert u_X
\rvert^2,
\]
and Lemma~\ref{lem:flatterm}(iii) at $I$ gives
\[
\lvert\Hess f_X(I)[v,v]\rvert\le h_X\rho_X\sum_{p\in P_X}\lVert(dv)_p
\rVert^2 .
\]
As in the proof of
Lemma~\ref{lem:smallcurv}, $\lVert Z_p(v)-(dv)_p\rVert\le2\delta_X(3b_1+
2b_2+2b_3+b_4)$ at $V'$, with $b_i$ the norms of $v$ on the links of $p$,
and a link lies in at most six plaquettes, so
\[
\Bigl(\sum_{p\in P_X}\lVert(dv)_p\rVert^2\Bigr)^{1/2}\le Q_X^{V_0}(u)^{1/2}
+\sqrt{432}\,\delta_X\lvert u_X\rvert .
\]
With $(s+t)^2\le(1+\theta)s^2+(1+\theta^{-1})t^2$ at $\theta=\sqrt{432}
\,\delta_X$, and directly if $\delta_X=0$,
\begin{align*}
\lvert\Hess f_X(V_0)[u,u]\rvert&\le h_X\rho_X\bigl(1+\sqrt{432}\,\delta_X
\bigr)Q_X^{V_0}(u)\\
&\quad+b_X\kappa_X\lvert u_X\rvert^2 ,
\end{align*}
since $\delta_X(h_X\rho_X(\sqrt{432}+432\delta_X)+t_X)=b_X\kappa_X$.

Summing over $X$ and exchanging the sums, the first terms give at most
$\mathcal L_\kappa Q^{V_0}(u)$, and the second terms give $\sum_{k\in K}
\beta_k\lVert u_k\rVert^2$ with $\beta_k=\sum_{X:\,k\in L_X}b_X\kappa_X$.
By Cauchy--Schwarz, $\beta_k^2\le B_1\sum_{X:\,k\in L_X}b_X\kappa_X^2$ and
$\kappa_X^2\le\sum_{p\in P_X}\kappa_p^2$, so
\[
\sum_k\beta_k^2\le B_1\sum_Xb_X\ell_X\sum_{p\in P_X}\kappa_p^2\le B_1B_2
\kappa_*^2,
\]
and $\sum_k\beta_k\lVert u_k\rVert^2\le(\sum_k\beta_k^2)^{1/2}\lvert u
\rvert_4^2$. Since $u\in\mathcal O_{V_0}^\perp$, Lemma~\ref{lem:windowlfour}
and (a) give $\lvert u\rvert_4^2\le c_4Q^{V_0}(u)$. The last statement
follows from Lemma~\ref{lem:cauchy}(ii), (iii): for $\max_k\lVert I-V_k
\rVert=\delta\le\delta_X$, $V=e^\xi$ with $\max_k\lVert\xi_k\rVert\le\frac
\pi3\sqrt N\delta\le\rho/2$.
\end{proof}

Theorem~\ref{thm:localcurved} extends Proposition~\ref{prop:actionloops}
from loop sums, whose existence for the induced action is open
(Remark~\ref{rem:loopsopen}), to every local remainder, with the same order
$\lVert\kappa\rVert_2$ of the loss. For the plaquette sum that order is
attained (Corollary~\ref{cor:actionsharp}). Measured by the supremum of the
curvature the loss is not of order $\kappa$ uniformly in $n$, even for the
plaquette sum, a local remainder whose terms do not depend on $n$.

\begin{proposition}[no loss of order $\kappa$ uniformly in $n$]
\label{prop:supform}
Let $G=\SU(2)$, $0<\kappa\le0.02$, $n\ge(31/\kappa)^{1/2}$, and let $P$ be
the sum of $s(V_p)$ over the plaquettes with their corners in $\Lambda'$.
There are a background $V_0$ with $\lVert I-V_{0,p}\rVert\le\kappa$ for
every such plaquette and $u\in\mathcal O_{V_0}^\perp$ with $\mathcal HP
(u,u)<0\le\frac12Q^{V_0}(u)$. Hence a bound
\[
(1-\phi)\,\tfrac12Q^{V_0}\circ\Pi_{V_0}\le\mathcal HP\le(1+\phi)\,\tfrac12
Q^{V_0}\circ\Pi_{V_0},
\]
valid at every background with plaquettes within $\kappa$ of $I$ on windows
of side $n$, requires $\phi>1$; for every $C\le1/\kappa$ none holds with
$\phi=C\kappa$ for all $n$.
\end{proposition}

\begin{proof}
Take $\sin^2\alpha=\kappa/2\le10^{-2}$ and $\varsigma=-1$ in
Proposition~\ref{prop:curvedsharp}: the plaquettes in the plane $\{0,1\}$
have $\lVert I-V_{0,p}\rVert=2\sin^2\alpha=\kappa$, the others are flat,
$n\ge(31/0.02)^{1/2}>39$ and $\kappa(n+1)^2>31$, so part (ii) gives $u\in
\mathcal O_{V_0}^\perp$ with $\mathcal HP(u,u)<0$, and $\Pi_{V_0}u=u$. A
lower bound with $\phi\le1$ would give $\mathcal HP(u,u)\ge0$.
\end{proof}

Within $\kappa(n+1)^2\le2$, Proposition~\ref{prop:curvedsharp}(i) gives the
lower bound $\phi\ge0.037\,\kappa(n+1)^2$. Since $\lVert\kappa\rVert_2\le
\sqrt6(n+1)(n+2)\kappa_\infty$, the order $\kappa n^2$ in the supremum and
the order $\lVert\kappa\rVert_2$ in the action are the same estimate; the
action is the measure of the background that does not depend on $n$, and
on the calm windows of Corollary~\ref{cor:actioncalm} it is at most
$39.5K$.

\emph{Condition (C).} At the trivial background on the torus of the next
scale, Theorem~\ref{thm:localflat}(i) gives both halves of condition (C)
of Theorem~\ref{thm:allscales} from a local representation of the one-step
error.

\begin{corollary}[condition (C) from local terms]\label{cor:localC}
In the setting of Sec.~\ref{ssec:allscales}, let $k<K$ and assume $P_k$ of
Theorem~\ref{thm:allscales}. Suppose that $D_k$ is the restriction to
$\mathcal X_{k+1}$ of $\Hess R(I)$ for a local remainder $R$ on the torus
of scale $k+1$, all of whose boxes have side at most $n_{k+1}-2$, with
\[
\mathcal L_0\le\frac{1.027}{\lambda_{k+1}},\qquad\Delta=\sup_a\sum_{X:\,a
\in L_X}h_X\ell_Xe^{\alpha_{k+1}r_X}<\infty .
\]
Then condition (C) holds at the step $k$ with $\delta_k=\Delta/
\lambda_{k+1}$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:localflat}(i) at $V_0=I$, $\lvert D_k(x,x)\rvert\le
\mathcal L_0Q_{k+1}(x)$ for $x\in\mathcal X_{k+1}$. By
Proposition~\ref{prop:effective}(iii), whose bound $S_k\ge Q_k$ holds on
every lattice, $Q_{k+1}\le R_{k+1}/(2\lambda_{k+1})$. By $P_k$(a),
$H_k\ge(1-\sigma_k)R_k$, and $\mathcal M_k$ is monotone and positively
homogeneous, so $(1-\sigma_k)R_{k+1}=(1-\sigma_k)\frac{\lambda_{k+1}}
{\lambda_k}\mathcal M_kR_k\le\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k$
on $\mathcal X_{k+1}$. With $\sigma_k\le\sigma_K\le0.4865$, as in the proof
of Theorem~\ref{thm:allscales},
\begin{align*}
\lvert D_k(x,x)\rvert&\le\frac{\mathcal L_0}{2\lambda_{k+1}(1-\sigma_k)}
\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k(x)\\
&\le\frac1{\lambda_{k+1}^2}\frac{\lambda_{k+1}}{\lambda_k}\mathcal M_kH_k(x),
\end{align*}
because $2(1-0.4865)=1.027$; this is the first half of (C). The blocks of
$D_k$ are $(D_k)_{ab}=\sum_{X:\,a,b\in L_X}(\Hess f_X(I))_{ab}$, each of
norm at most $h_X$; two links of a box of side $r$ have midpoints at
$\ell^\infty$ distance at most $r$, and a box has $\ell_X$ links, so
$\sum_b\lVert(D_k)_{ab}\rVert e^{\alpha_{k+1}d_{k+1}(a,b)}\le\Delta$, and
restriction to $\mathcal X_{k+1}$ does not increase it.
\end{proof}

\begin{remark}[what the local form leaves open]\label{rem:localrem}
Four points are not settled by the results above.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The induced action of the cut-off averages is not shown to be of the
form $A_0+R$ with $R$ a local remainder. By Theorem~\ref{thm:sfgauss} its
leading term is nonlocal when $(M_W)_{AB}\ne0$, and the theorems above
concern only the remainder; the bound $\mathcal L_0\le1.027/\lambda_{k+1}$
of Corollary~\ref{cor:localC} asks for terms of order $g^4$ relative to the
action, after the order $g^2$ is absorbed into $\lambda_{k+1}$.
\item The large-field estimates of Sec.~\ref{ssec:lfstep} bound the values
of polymer activities on real fields. Lemma~\ref{lem:cauchy} needs bounds
on complex neighbourhoods, and by Remark~\ref{rem:valueshessians}(b) real
bounds on values give no bound on Hessians.
\item Each term of side $r$ costs $\rho_r\le(r+1)^2/4$, the gap of its own
box, so the theorems need $\sum_rr^2(r+1)^4\sup_{r_X=r}h_X<\infty$, which
exponential decay of the terms in their size provides
(Theorem~\ref{thm:localflat}(iii)).
\item The locality constants $\Lambda_k$ of Theorem~\ref{thm:allscales}
grow with $k$ whatever $\delta_k$ is; Corollary~\ref{cor:localC} does not
change that.
\end{enumerate}
\end{remark}

\subsection{What remains}\label{ssec:remains}

The results of this section leave the following statements, which together
with Theorem~\ref{thm:chartdecay} and Sec.~\ref{ssec:coarse} are what the
cube condition (D) needs for $\SU(2)$ past the Dobrushin ceiling.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The bad side.} For a pair whose non-path links are bad, a bound
on the Kantorovich response of the law of its eight private links, given
the inside links of its two blocks, uniform in the exterior.
Proposition~\ref{prop:fold} shows that the response of the path-link law
alone to its non-path links is infinite, so the non-path links must be
integrated over the bad set; Lemma~\ref{lem:wilsononly} bounds the response
of that law to every link that enters only the action, and
Proposition~\ref{prop:goodside} settles the good side to radius $1/32$.
The inside links move the fibre $\{V^\sharp_k=c_k\}$ while the bad set
does not; Proposition~\ref{prop:insidefold} shows that the path-link law also jumps
in an inside link. For $\mu=3$ the inside $\mu$-links are tree links and
Lemma~\ref{lem:wilsononly} settles the law of the eight private links;
for $\mu\le2$, Theorem~\ref{thm:eightlinkuniform} shows that its response
to an inside link is not bounded uniformly in the set over which the
non-path links are restricted. In the relative chart of
Lemma~\ref{lem:relchart} the fibre is one graph over the coordinates
$g^{-1}\ell_a$, and Theorem~\ref{thm:relresponse} bounds the response for
the two sets that the labels produce (Proposition~\ref{prop:eightlabels})
under one condition, the continuity in the mean~(J) of the Jacobian of
that chart. Theorem~\ref{thm:jholds} proves (J) when the inside
$\mu$-links $u_a$ lie within $\frac1{32}$ of $I$, whatever the links $w_a$,
and, in the coordinates $\ell_ag^{-1}$, when the $w_a$ do, whatever the
$u_a$; this includes every configuration of $B^{\mathrm{bad}}_r$ that the
labels produce, with a constant uniform in the configuration, and for the
first set it bounds the response whenever the inside $\mu$-links of one
block lie within $\frac1{32}$ of $I$ (Corollary~\ref{cor:onenear}). The constant contains the largest
normalised area of the hypersurfaces where the two paths of one index tie
at the top, which is finite by o-minimality (Proposition~\ref{prop:tiearea})
and not computed; a bound of order $t$ on the Haar measure of the set where
these paths tie at the top within $t$ is false
(Proposition~\ref{prop:thickties}). Condition (J) also holds, and the
response to the inside
$\mu$-links of one block is bounded, when those of the other block equal
$I$. For the first set the chart exists unless both blocks contain an
inside $\mu$-link $u$ with $\lVert\operatorname{Ad}(u)-1\rVert\ge1/\kappa$,
$\kappa<2.2670$; on an open set of such configurations neither chart
exists, the equation $V^\sharp_k=c_k$ having two solutions over an open set
of $\xi$ (Proposition~\ref{prop:chartfolds}), and the response there is not
proved. The chains of Definition~\ref{def:linechain} carry the inside
links among their variables, partition the bad side, and respond to every
other link with the constants of Theorem~\ref{thm:site} in which $24$ is
replaced by their size $n\le23n_b+1$ (Proposition~\ref{prop:linechain});
they cost no collar for $s\ge2$, and for $s=1$ the collar $s=2$
(Corollary~\ref{cor:linechain}). For the projected average $\widehat V$ of
Sec.~\ref{ssec:projected}, a different coarse map whose derivatives of
order at most two agree with those of $V^\sharp$ at every field whose
sixteen paths agree (Proposition~\ref{prop:projavg}), item (i) holds: the
path-link equation has exactly one solution at every field, with Jacobian
in $[\frac1{512},\frac{3375}{512}]$ (Theorem~\ref{thm:projinverse}); the
path-link law responds to the non-path and inside links with the constants
$1$ and $\frac12$, independent of $\beta_W$ and of the size of the links
(Corollary~\ref{cor:projpathlaw}); and the law of the eight private links
restricted to any fixed set of positive Haar measure of the non-path links
responds to an inside link with the constant $24\beta_W+180.5$, with no
hypothesis on the inside links, no lower bound on the measure of the set,
and no condition (J) (Theorem~\ref{thm:projresponse}). The chart decay of
Theorem~\ref{thm:chartdecay} holds for $\widehat V$ with the same
constants (Proposition~\ref{prop:projtransfer}); the route to (D) with
$\widehat V$ is Remark~\ref{rem:projroute}, and the labels, the islands
and the results off the chart are proved for $V^\sharp$ only
(Remark~\ref{rem:projscope}). For $V^\sharp$ item (i) stays as stated
above.
\item \emph{The island comparison.} For two islands in a good region,
Theorem~\ref{thm:factorisation} factorises their weight through one
kernel on the good layer between them, Theorem~\ref{thm:layerbound}
proves the covariance bound~\eqref{eq:layerbound} for the law of that
layer in the coordinates of the labels, and Corollary~\ref{cor:twoislands}
bounds the cross-ratio by $\varDelta$, exponentially small in the width.
Lemma~\ref{lem:lambdatwo} evaluates the prefactor, $\Lambda_2\le99.0001
\beta_W+4.65\cdot10^6$, so that $\varDelta\le1$ at the threshold needs a good
layer of width at least $99072$. Theorem~\ref{thm:manyislands} performs the induction over all the
islands of a window given their labels. Theorem~\ref{thm:islandwindow} gives the smallness of its island sums
and its Dobrushin condition in every window of at most $10^{28000}$
blocks, outside probability $10^{-166}$. With the clusters of Definition~\ref{def:clusters}
as units, Theorem~\ref{thm:clustercomparison} gives these conditions in
every configuration of the labels and every window, and
Theorem~\ref{thm:clustersizes} bounds the size of the clusters block by
block, uniformly in the torus up to $M_1=10^{10^{1700}}$ blocks. No bound on
the size of the clusters of the torus is uniform in the torus: every block
is bad with conditional probability at least $\frac12e^{-12\beta_W}$,
and for every separation rule that bounds the island sums the clusters
percolate on large tori (Corollary~\ref{cor:clusterpercolation},
Proposition~\ref{prop:separationneed}). The clusters of the bad blocks of
a window replace them: the comparison holds with them as units, and in a
window of at most $10^{M_1/2}$ blocks their size is bounded uniformly in
the torus (Lemma~\ref{lem:windowclusters}). Sec.~\ref{ssec:labelcov} bounds the
covariance of the labels with the others averaged, and the covariance of
two local observables under $\mu^c$, in the mean over the coarse field and
on the whole torus: Theorem~\ref{thm:labelcov} improves the trivial bound
$2\epsilon\lvert N_A\rvert\lvert N_B\rvert$ by a factor decaying at the
rate $2\alpha_G$ down to $10^{-7011}$, and Theorem~\ref{thm:fibrecov}
gives decay at the same rate down to $10^{-14062}$, or as $e^{-\sqrt d/2}$.
For a fixed coarse field, Proposition~\ref{prop:fixedgood} gives the same
bounds for every $c$ outside a set of probability at most
$2\lvert\Lambda\rvert\epsilon^{1/2}$, and
Corollary~\ref{cor:labelstretched} gives decay as $e^{-\sqrt d/20}$ in
the mean and for these $c$. What is not done is a bound for every coarse field, uniform in the
exterior, and decay at the rate $2\alpha_G$ without a floor. By
Theorem~\ref{thm:fixedobstruction} neither follows from rarity and the
group cross-ratios: for laws with only these properties the decay is at
best stretched exponential, and across a component that is bad for every
labelling they bound nothing. In the $\SU(2)$ model,
Theorem~\ref{thm:badcross} bounds the constrained law inside such a
component by the chart, at the rate $\alpha_G$ and with no cost in its
length beyond the mass $p$ of that law off the chart, whenever the fibre
has a background with plaquettes below $6.0\cdot10^{-13}$; by
Proposition~\ref{prop:badchart} this holds for coarse plaquettes up to
that size when the exterior agrees with $R(c)$, by
Proposition~\ref{prop:uniformflux} it holds for some exteriors up to
$2.39\cdot10^{-12}$, and no background exists once a coarse plaquette
exceeds $2.418\cdot10^{-12}$. Theorem~\ref{thm:offchartmass} shows that
$p$ tends to one as the component grows at fixed $\beta_W$, so that the
bound improves on the trivial one only for $\beta_W>10^{24}(4.40+\ln
\lvert W\rvert)$. Proposition~\ref{prop:badpassage} identifies the
constrained law, with the links that bind the entering averages moved to
the exterior, as the conditional law under $\mu^c$, and
Corollary~\ref{cor:badcrossratio} bounds the cross-ratio of the weight of
the interior for ends that enter the action only, at the rate $\alpha_G$
up to a term $432\beta_W^2\bar p$. Charts local in the component do not
remove the dependence on the length: by Theorem~\ref{thm:localcharts} a
window lies on a chart fixed by its exterior with conditional probability
below $0.033^{\lvert W\rvert}$ for $\beta_W\le10^{24}$, whatever the
exterior and the coarse field. For the coarse fields $c^\theta$ of
Proposition~\ref{prop:spread} the exterior $R(c)$ carries a background up
to $2.39\cdot10^{-12}$, and the reduced fibre up to $2.09\cdot10^{-12}$; for
opposite fluxes at adjacent coarse plaquettes no background exists above
$1.8001\cdot10^{-12}$, for any field and any exterior, while the dipole
$c^{\theta,d}$ has one with exterior $R(c)$ up to $1.79\cdot10^{-12}$
(Proposition~\ref{prop:dipole}), so the threshold is not a function of the
size of the coarse plaquette; a general coarse field between $6.0\cdot
10^{-13}$ and $2.418\cdot10^{-12}$ with exterior $R(c)$ is not decided. An
end that enters an average enters one pair factor of the fibre measure
(Lemma~\ref{lem:endpairs}), and that factor jumps under arbitrarily small
moves of the end at every value of the coarse link
(Proposition~\ref{prop:endfold}); after the non-path links are integrated,
its mass changes by less than $3.2\cdot10^{-4}$ under every move
(Lemma~\ref{lem:almosthaar}), and along a tube of blocks the cross-ratio of
two such ends decays by the factor $1-e^{-D_i}$ per slab, $D_i=\lvert
\Sigma_i\rvert(72\beta_W+3.2\cdot10^{-4})$, at every $\beta_W$ and without a
chart (Theorem~\ref{thm:tube}, Corollary~\ref{cor:tubeends}). That factor
has no content for $\beta_W\ge2.3\cdot10^{17}$. The derivative of the
integrated pair factor in an end is bounded in the mean over the coarse
link at every configuration (Corollary~\ref{cor:endmean}), and uniformly in
the coarse link when the links of one of the two blocks of its pair lie
within $\frac1{32}$ of $I$ (Corollary~\ref{cor:endchart},
Lemma~\ref{lem:endotherblock}), with a constant linear in $\beta_W$ that
involves one integer, the crossing number $\mathfrak b_{\mathrm{tie}}$,
finite by o-minimality and not computed (Theorem~\ref{thm:endlinear}).
Along a tube this gives mixed differences in two ends that decay at the
rate of Theorem~\ref{thm:tube} (Corollary~\ref{cor:tubederiv}), and on the
chart of Theorem~\ref{thm:badcross} mixed differences that decay at the
rate $\alpha_G$, independent of $\beta_W$, up to a term proportional to
the mass off the chart, when the blocks next to the end pairs lie outside
$W$ (Theorem~\ref{thm:endsdecay}). The bound uniform in $c_k$ when both
blocks of the pair have links far from $I$, and a decay between two ends
at a rate independent of $\beta_W$ off the chart, are not proved
(Remarks~\ref{rem:badendsopen}, \ref{rem:tuberate},
\ref{rem:endsmeanopen} and~\ref{rem:endsfoldopen}).
Lemma~\ref{lem:mobius} gives the mixed differences of every order in
terms of the diameter; the rate $2\alpha_G$ needs them in terms of the
length of the shortest joining tree (Remark~\ref{rem:fixedcopen}). That
form is not proved, and it follows neither from the second differences in
every environment (Proposition~\ref{prop:pairsonly}) nor from the layer
bound~\eqref{eq:layerbound} (Proposition~\ref{prop:layerthird});
Remark~\ref{rem:treeform} names the two inputs it needs.
Theorem~\ref{thm:thirdcumulant} and Corollary~\ref{cor:kthird} give the
differences of order three of $\log\tilde K$ in tree form at the rate
$\alpha_G$ from the Hessian bound behind \eqref{eq:layerbound} alone,
which is optimal for that bound; Theorem~\ref{thm:thirdtree} and
Corollary~\ref{cor:kthirdtree} give them at the rate $2\alpha_G$ of the
second differences, in the coarse length of the shortest joining tree,
with the walls of $D_z$ included, using in addition the decay along trees
of the derivatives of order three of $\mathcal U$ that its finite range
supplies. For a smooth potential of finite range the tree form holds at
every order at the rate of the covariances (Theorem~\ref{thm:treeorders});
for the layer law the orders $k\ge4$, for which the Hessian bound alone
gives no tree form uniform in the order (Proposition~\ref{prop:layerorders}),
are proved only for its smooth approximations, with constants that grow
with the approximation. The passage to $\log Z^c$ reduces to the joint
cumulants of the gas of islands (Lemma~\ref{lem:islandgas}), of which only
the covariances are bounded, and no rate uniform in the pair cross-ratios
holds (Proposition~\ref{prop:islandchain},
Remark~\ref{rem:treeordersstatus}).
Proposition~\ref{prop:hiddenbit} shows that no rarity bound replaces this
comparison.
\item \emph{The island threshold.} Theorem~\ref{thm:islandthreshold}
gives the explicit coupling $\beta^*(\rho,s)$ past which the islands of
bad blocks at one scale are rare enough to beat their entropy, at the
exponent $1/H$ of Proposition~\ref{prop:coverageopt} and the collar of
Proposition~\ref{prop:graphlaw}. It is of order $10^{13}$ at the witness
radius $10^{-4}$ of Theorem~\ref{thm:islandswide}, and of order $10^{37}$
under the calmness of Corollary~\ref{cor:twoislands}; the tree count of
Proposition~\ref{prop:treethreshold} lowers it by a factor $1.7$ to $1.8$,
and the union bound over connected sets by at most a further factor $1.39$.
The same statement at the scale of the cube is not given, and
Theorem~\ref{thm:chessceiling} shows that no bound of this kind gives it: at
scale $j$ every witness of a coarse label of radius $\eta<\eta_c$ has
radius at most $1.00015\cdot4^{-j-1}\eta$, by the constant curvature of
Proposition~\ref{prop:constantcurvature}; the normalisation of the
chessboard estimate charges at least $\frac92(\log\beta_W-c_I)$ per fine
site (Lemma~\ref{lem:Zabove}); and so every bound obtained from
Theorem~\ref{thm:defects} or Proposition~\ref{prop:coarsechess} is below one
only at scales whose blocks are smaller than the cube of $D(n,\alpha)$ by a
factor at least $4.08(1-\alpha)^{1/4}$, at every coupling, with the
normalisation of Lemma~\ref{lem:wilsonZ} or, for $\beta_W\ge10^3$, the exact
one. For $\alpha\le\frac12$ and the labels of Theorem~\ref{thm:islandswide}
the cube lies at least three dyadic scales higher, and for the calm labels
at least twenty
(Corollary~\ref{cor:chessceiling}). The fields of constant curvature that
carry the ceiling are critical points of the action
(Lemma~\ref{lem:constantcritical}), so every first-order estimate vanishes
at them, the forces of Theorem~\ref{thm:haartilt} and
Proposition~\ref{prop:foresttilt} included. By
Theorem~\ref{thm:criticalceiling} the ceiling stays when the chessboard
estimate need cover only the defects in an open set that contains the
critical points, in particular those left by finitely many first-order
estimates, which never cover a neighbourhood of these fields
(Corollary~\ref{cor:firstorder}). What is missing is a bound on the weight
of the coarse defects relative to $Z_L$ that does not charge the
fluctuation volume of the cube and detects the defects near the critical
points (Remarks~\ref{rem:chessceiling} and~\ref{rem:criticalceiling}), and
(iv) is needed before any threshold bears on the gap.
\item \emph{The scales.} An effective action at every scale whose
one-step errors are summable in the sense of
Proposition~\ref{prop:formstability} and whose locality norms obey
Lemma~\ref{lem:schur}, down to the last $O(1)$ scales where the running
coupling is of order one; this is the large-field expansion of
Ba{\l}aban, and it is not carried out here. Theorem~\ref{thm:islandscales}
and Theorem~\ref{thm:islandswide} settle the entropy count of the islands
at every scale up to $a_{k_*}/8$, and Proposition~\ref{prop:constantcurvature} shows that
fine witnesses carry it no further; the law of the iterates given their
labels, which the effective action is for, is untouched.
Proposition~\ref{prop:massgrowth} shows that the one-step errors must be
relative bounds by a gauge-invariant form: an error bounded by a multiple
of the Euclidean form grows by a factor at least $4/(1+2724\kappa)$ at each
step. Proposition~\ref{prop:relstep} gives such a relative bound
for one step at the trivial background on a box of side $n$, from an
absolute bound on the Hessian of the induced action off the gauge
directions; its factor $C_n$, of order $n^2$, is necessary for an
absolute bound (Remark~\ref{rem:relscales}). For a remainder made of filled Wilson loops the bound is relative at every
flat background (Proposition~\ref{prop:flatloops}), and $C_n$ falls on the
Haar term alone (Corollary~\ref{cor:loopstep}). At a background whose
plaquettes lie within $\kappa$ of $I$ the covariant Hessian of such a
remainder is bounded by the covariant plaquette form with a loss of order
$\kappa n^2$, at critical and non-critical points alike
(Proposition~\ref{prop:curvedloops}); the loss is attained, and for
$\kappa(n+1)^2\ge31$ the plaquette action itself has a negative direction
off the gauge directions (Proposition~\ref{prop:curvedsharp}). In terms of
the $\ell^2$ norm $\lVert\kappa\rVert_2$ of the curvature, the square root
of the Wilson action of the background on the window, the loss is of order
$\lVert\kappa\rVert_2$ for every $n$ (Proposition~\ref{prop:actionloops}),
the unstable mode appears at a background with $\lVert\kappa\rVert_2<31.8$
(Corollary~\ref{cor:actionsharp}), and on calm windows both forms of the
loss are of order $K$ (Corollary~\ref{cor:actioncalm}). That the
induced action is a loop sum with summable coefficients is not proved: for
$\SU(2)$ loop sums are dense among invariant functions
(Proposition~\ref{prop:loopsums}), which controls neither values nor
Hessians, and a relative bound on values gives no Hessian bound at curved
backgrounds (Remark~\ref{rem:valueshessians}). Sec.~\ref{ssec:lfstep} carries out the large-field
part of one step for $\SU(2)$: each rough block costs $e^{-\lambda\kappa^2}$,
the weight of a coarse field is an exact sum over large-field regions, and
the large-field sum is the calm weight times the mean of a polymer sum
under the calm law (Proposition~\ref{prop:sfrelative}), whose activities are
at most $e^{-9}$ per block wherever the boundary values admit a completion
calm at $\kappa/30$ (Theorem~\ref{thm:sfcalm}). That bound fails at calm
fields with plaquettes in the shell $(\kappa/30,\kappa]$: the Bianchi identity
of a cube holds in $\SU(2)$ exactly up to conjugation
(Lemma~\ref{lem:sfcorner}), and at the trivial coarse field the relative
activity of one block is not essentially bounded under the calm law, at
every $\lambda$ and every $\kappa\le10^{-8}$ (Theorem~\ref{thm:sfshellsu2}).
So Proposition~\ref{prop:sfrelative}(ii) does not apply, and the shell needs
a bound in the mean, which is a bound on the ratios $\mu_c\{R=X\}/\mu_c\{R=
\emptyset\}$ of the constrained law and is not proved
(Remark~\ref{rem:sfshellsu2}). Not proved are also a bound on the term
$Z_\perp$ and the locality of the calm weight in $c$; by
Theorem~\ref{thm:sfgauss} the calm weight is not a product of local factors
times a polymer sum if the rational number $(M_W)_{AB}$ of that theorem is
nonzero, as an exact computation finds (Remark~\ref{rem:sfgaussvalue}), and
then a local form has to expand around the Gaussian block-spin form. Nor can the leading term be $\lambda q^{\rm lin}(\log c)$ for $\lambda>0.5472$, by gauge invariance (Theorem~\ref{thm:sfgaugeobst}); the linear propagator of such an expansion decays at an explicit rate (Theorem~\ref{thm:sfprop}); in the linear model the relative activities in the shell are unbounded under the calm law at every $\lambda$ (Theorem~\ref{thm:sfshelllin}); and $Z_\perp(I)>0$ for $\SU(2)$ (Theorem~\ref{thm:sfperp}). The coarse action is comparable to $\lambda$ times the
coarse curvature only up to a constant factor. Sec.~\ref{ssec:iterate} replaces the factor $C_*$ of the
comparison by $2956$ for every coarse field and by $1+O(\kappa_0)$ on the
coarse plaquettes below $\kappa_1\approx0.19\,\kappa_0$
(Theorem~\ref{thm:stepconstants}), and shows that no such comparison has
a ratio of constants below $4t_L^2>3.849$ (Theorem~\ref{thm:stepsharp}),
so that a next step has to be compared with the block-spin form.
Theorem~\ref{thm:iterate} composes the steps under three hypotheses at
every scale, a relative error, a locality bound and a large-field cost;
none is proved beyond the first step in the required form
(Proposition~\ref{prop:iteratestatus}), and the large-field estimates
of Sec.~\ref{ssec:lfstep} give no activity bound for
$\beta_W<3.2372\cdot10^6$, more than $1.257\cdot10^7$ one-loop steps
above coupling one. The locality hypothesis cannot hold uniformly in the
volume (Proposition~\ref{prop:h2volume}). Theorem~\ref{thm:allscales}
proves the step from one scale to the next under a single condition on the
error of that step, relative and local; under it the relative comparison
and the fibre gap pass to every scale uniformly in $\lambda_0$, and the
locality of the fibre with constants that are not bounded in the scale.
Sec.~\ref{ssec:localrem} proves the relative one-step bound without the
factor $C_n$ when the remainder of the action is a sum of gauge-invariant
local terms, exactly at flat backgrounds (Theorem~\ref{thm:localflat}) and
with a loss of order $\lVert\kappa\rVert_2$ at curved ones
(Theorem~\ref{thm:localcurved}); a loss of order $\kappa$ uniformly in $n$
is false (Proposition~\ref{prop:supform}). Condition (C) follows from such
a representation of the one-step error (Corollary~\ref{cor:localC}); that
the induced action has one is not proved (Remark~\ref{rem:localrem}).
\end{enumerate}
The covariance of item (ii) for a fixed coarse field and uniform in the
exterior, with decay at the rate $2\alpha_G$ without a floor, is the
single-scale part of (D) that remains open; its mean over the coarse
field, and its value for the coarse fields of
Proposition~\ref{prop:fixedgood}, are bounded by
Theorems~\ref{thm:labelcov}, \ref{thm:fibrecov} and
Corollary~\ref{cor:labelstretched}, and by Theorem~\ref{thm:fixedobstruction} the rest needs the mixed
differences of $\log Z^c$ in tree form and the response of the law across
a bad component, which Theorem~\ref{thm:badcross} gives on the chart up
to the mass of the law off the chart, which tends to one as the component
grows, for coarse plaquettes below $6.0\cdot10^{-13}$, for the coarse
fields of Proposition~\ref{prop:spread} up to $2.39\cdot10^{-12}$, and for
none above $2.418\cdot10^{-12}$ (Proposition~\ref{prop:badchart},
Proposition~\ref{prop:spread}, Theorem~\ref{thm:localcharts},
Theorem~\ref{thm:offchartmass}, Remark~\ref{rem:badmassopen}); item (i) being settled for the
chains of the bad blocks by Proposition~\ref{prop:linechain} and item (ii) given the labels
of all islands by Theorem~\ref{thm:manyislands};
item (iii) is settled by Theorem~\ref{thm:islandthreshold} at one scale
and by Theorem~\ref{thm:islandswide} at every scale up to $a_{k_*}/8$;
item (iv) is the multiscale part. Theorem~\ref{thm:avgtransfer} replaces (D) by the averaged
condition $\mathrm{BP}(n,\varpi)$ of Definition~\ref{def:avgcube}, a
spectral gap of the cube dynamics on gauge-invariant functions in $L^2$ of the
Wilson measure on tori, with no gauge and no supremum over exteriors; it
follows from its supremum form (Proposition~\ref{prop:avgsup}), the
obstructions of the forest gauge and those uniform in the coarse field do not
apply to it, it fails in the Coulomb phase of the Villain theory at every cube
size (Corollary~\ref{cor:avgcoulomb}), it holds on every torus at strong
coupling and fails at fixed cube size on small tori at weak coupling
(Corollary~\ref{cor:bpranges}, Theorem~\ref{thm:bpfixed}), the latter already
on functions of nonzero centre charge, while the continuum step needs
only its local form (Theorem~\ref{thm:bplocal},
Corollary~\ref{cor:bpcharged}), the failure of the neutral part on small
tori reduces for $\SU(2)$ to a lower bound on the law of the Polyakov loop
(Theorem~\ref{thm:bpneutral}), and neither form is proved for any
non-abelian group along the tuning (Remark~\ref{rem:avgstatus},
Remarks~\ref{rem:bpweakstatus} and~\ref{rem:bpneutralstatus}); the condition
passes from the fine lattice to the law of the block variables of every
local gauge-covariant block-spin map, so that along the tuning it contains
the condition at one cube size for those laws at a fixed coarser spacing,
the local form passes only in an integrated form that gives no gap
(Theorem~\ref{thm:bpdescent}, Corollary~\ref{cor:bpdescent},
Remark~\ref{rem:bpdescent}); in the opposite direction, the fibre and coarse
bounds posed jointly as a split inequality give the upward step, and along
the tuning the condition at the coarsest scale with the split inequality at
every scale, its constants bounded in product, gives $\mathrm{BP}(n_k,
\varpi)$ with an explicit $\varpi$; the split inequality holds with the
exact constants for the product of Haar measures and, with the same
constants, for the Haar refinement of every gauge-invariant law of the
block variables, so that along a tower of refinements the condition at the
coarsest scale passes to every finer scale without loss, the two bounds
posed separately lose a fixed factor at each scale already for the product
measure, the fine Dirichlet form splits into a fibre form and a coarse form
for every measure, the Wilson measure at $\beta\ne0$ is not a Haar
refinement, the split inequality follows for every measure from a fibre
Poincar\'e inequality, a bound on the information of the fine exterior of a
cube on the block variables and the almost orthogonality of that information
for different cubes, it holds for the Wilson measure in the
strong-coupling range on every torus, with constants within factors
$1+O(\beta)$ of those of the refinements, and on each torus it holds for
every measure with a continuous positive density, with constants that grow
with the volume, while the obstructions at weak
coupling on small tori bound the condition for the law of the block
variables and put no constraint on it; neither the split inequality with
constants independent of the torus for the laws of the block variables
below the finest scale or for the Wilson measure outside the
strong-coupling range nor the condition at the coarsest scale along the
tuning is proved (Theorems~\ref{thm:bpup},
\ref{thm:bpuptower}, \ref{thm:bprefine}, \ref{thm:bpsplitcond}
and~\ref{thm:bpsplitstrong}, Corollaries~\ref{cor:bpuptuning},
\ref{cor:bpupseparate}, \ref{cor:bprefinetower}
and~\ref{cor:bpsplitranges}, Propositions~\ref{prop:bpuphaar},
\ref{prop:bpfinesplit}, \ref{prop:bpnotrefine}, \ref{prop:bptilt}
and~\ref{prop:bpsmalltori}, Remarks~\ref{rem:bpup}, \ref{rem:bprefine}
and~\ref{rem:bpsplitstrong}); the condition at the coarsest scale follows, for
every measure with a continuous positive density and without locality,
from a bound of Dobrushin type on the single-link coefficients of the law
of the block variables or from a Hessian bound on its induced action,
uniform along the tuning, and these bounds are not proved outside the
strong-coupling range; given the split inequality the condition is
equivalent to the conclusion of the bootstrap up to one unit of cube
size, it is independent of the split inequality, and it fails for the
coarse law of a measure whose local gauge-invariant covariances vanish
beyond the coarsest spacing, and the closeness of each single-link
conditional law to the Haar measure does not replace the bound on the sums
of the coefficients (Theorem~\ref{thm:bpcoarse},
Corollaries~\ref{cor:bpcoarsehess} and~\ref{cor:bpcoarseH1},
Propositions~\ref{prop:bpcoarsezero}, \ref{prop:bpcoarsenec},
\ref{prop:bpcoarseflat} and~\ref{prop:bphidden}, Remarks~\ref{rem:bpcoarse}
and~\ref{rem:bprefine}); one step of the straight-path map with blocks of
side $b$ contracts a weighted Dobrushin sum of the single-link coefficients
by $e^{-(\lambda-2\kappa)\lfloor b/2\rfloor}$ on every torus, so that along a
tower such a bound at one level for every $k$ gives the condition at the
coarsest scale, while gauge covariance bounds the Dobrushin sum of every
gauge-invariant law below by two minus four times the normalised spread of
its single-link conditional laws, which excludes the $\SU(2)$ Wilson
measure at $\beta_W\ge\frac83$ and every law of the block variables whose
plaquette variables are concentrated, forces the mean distance of the
coarse holonomies from $I$ to exceed a quarter of the diameter, and does
not obstruct the condition at the coarsest scale along the tuning for
$\SU(2)$, where the coarse conditional laws are spread out; the Hessian of
the induced action is the mean curvature of the fine action minus the
covariance of the forces in the fibre law, and no bound on the coefficients
along the tuning is proved (Theorems~\ref{thm:bpbalstep}
and~\ref{thm:bpbalnec}, Corollaries~\ref{cor:bpbaltower},
\ref{cor:bpbalwilson} and~\ref{cor:bpbalsmall},
Propositions~\ref{prop:bpbalrandom} and~\ref{prop:bpbalhess},
Remark~\ref{rem:bpbalaban}); Sec.~\ref{ssec:bpfibre} bounds the coarsest
coefficients by $D^2/4$ times the mixed derivatives of the induced action,
with no condition on its single-link Hessian, shows that for straight-path
maps with blocks of side at least three these are the covariances of the
forces on distinct marks in the fibre law, so that (H1) follows from a
decorrelation (FC) of these forces, which also forces their variances to
equal the mean curvatures up to a bounded error, computes them in a
Gaussian abelian model as $-\beta$ times a co-closed effective quadratic
form with diagonal between $1/b^2$ and $6/b$, row sums at least twice the
diagonal and bounded uniformly in the torus by a number $\gamma_b$;
Sec.~\ref{ssec:bprowsum} writes the symbol of this form in closed form and
shows that $\gamma_b$ lies between absolute multiples of $(\log b)/b$ and
$(1+\log b)/b$, so that the bound (G) of order $1/b$ fails while the
Gaussian form of (FC) holds along the tuning, and that in every
representation of the coarse density as a mixture of products over the
coarse links the same numbers are the covariances of the scores; (FC) for
$\SU(2)$ is not proved along the tuning
(Lemmas~\ref{lem:bpfibosc} and~\ref{lem:bpfibgauge},
Propositions~\ref{prop:bpfibreduce}, \ref{prop:bpfibgauss},
\ref{prop:bpfibbloch} and~\ref{prop:bpfibrough},
Corollaries~\ref{cor:bpfibH1}, \ref{cor:bpfibgauss} and~\ref{cor:bprowFC},
Theorem~\ref{thm:bprowgauss},
Remarks~\ref{rem:bpfibre}, \ref{rem:bprowposterior} and~\ref{rem:bprowsum}); Sec.~\ref{ssec:bppaths} shows for $\SU(2)$ that
convolution with a one-link density contracts every nontrivial
representation, so that the conditional densities of the block variables
and their first two derivatives are within $48(1+6\beta_W)^2q_W^{b-2}$ of
those of the Haar measure, the single-link curvature of the induced action
tends to zero along every tuning with $\beta_k=O(k)$, and the mixed
derivatives are posterior covariances of the scores of the interior path
products, each tending to zero; this gives the condition at the coarsest
scale on every torus of side at most $e^{2^k/(17k)}$, a column sum at most $\frac13$
gives it with no condition on the tails, and a bound on the sums of the
posterior covariances uniform in the torus, which is not proved, gives (H1)
(Theorems~\ref{thm:bppathproduct}, \ref{thm:bppathdensity}
and~\ref{thm:bppathmixed}, Corollaries~\ref{cor:bppathcolumn}
and~\ref{cor:bppathfourk}, Propositions~\ref{prop:bppathobst}
and~\ref{prop:bppathsuff}, Remark~\ref{rem:bppaths}).
Sec.~\ref{ssec:groups13} carries the single-scale results of this section to every compact simple group, with explicit constants, except the parts listed in Remark~\ref{rem:groups13}. Sec.~\ref{ssec:chainG} states the conditional continuum chain for every compact simple group, with the averaged condition in its local form, the centre sectors of $Z(G)$ and the Schwinger functions at separated points (Theorem~\ref{thm:chainG}, Proposition~\ref{prop:bpcentreG}), proves the averaged condition and the triviality of the limits for $N\beta\le\kappa_G/48$ (Corollary~\ref{cor:limitEstrongG}), and extends the obstruction at fixed cube size under a condition (CP) that holds for $\SU(N)$ and fails for $\mathrm{Sp}(n)$ with $n$ even (Proposition~\ref{prop:bpfixedG}); its hypotheses are not proved for any group, and an analogue of the sharp quarter for $G\ne\SU(2)$ is not proved (Proposition~\ref{prop:modulusG}). On the continuum side, Lemmas~\ref{lem:positivetime}
and~\ref{lem:nonvanishing} reduce the nontriviality of the limit to a
lower bound on one ratio of lattice two-point functions at a fixed
physical time, uniform along the tuning, which is the open input of
Theorem~\ref{thm:flowlimit}; Sec.~\ref{ssec:ratiocube} states it exactly as the
condition $(\mathrm N_u)$, shows that neither the strong-coupling range nor
the cube estimate in the form of Theorem~\ref{thm:transfer} supplies it,
and reduces it to the trial states of Corollary~\ref{cor:trial}. Sec.~\ref{ssec:slabenergy} bounds the slab energy of every Lipschitz slice
function by the plaquette energy, which is at most $(3.7148+0.149/\beta_W)
/\beta_W$ for $\SU(2)$, and shows that this route gives the trial condition
only where $a_k\beta_k$ stays bounded below, not along the one-loop tuning
(Proposition~\ref{prop:lipobstruction}). The same subsection shows that no
set of upper bounds on correlations at physical separations, with constants
not exponentially small in $1/a_k$, implies $(\mathrm N_u)$
(Proposition~\ref{prop:upperbounds}); that trial states smeared in time over
a physical interval, flowed Wilson loops among them, meet the first trial
condition exactly when, up to the choice of the times, a ratio of their
correlations at physical times is bounded below
(Corollary~\ref{cor:smearedtrial}), which removes the lattice
scale from the condition but leaves a lower bound at physical separations;
and that a comparison with the Gaussian theory gives $(\mathrm N_u)$ from
relative bounds at two physical separations, which a scale-by-scale argument
along the one-loop tuning supplies only if its losses summed over the scales
stay bounded, and not with a loss of first order in the running coupling at
each scale (Proposition~\ref{prop:scalelosses}).
This is the summability required in item~(iv), now for the ratio, and $(\mathrm N_u)$ is not proved here in infinite volume; in a box of fixed size it holds for packets odd under the centre of $\SU(2)$, with degenerate limits (Corollary~\ref{cor:centreodd}). Choosing the couplings by the ratio (Sec.~\ref{ssec:ratiotuning}) makes $(\mathrm N_u)$ and the normalisation of Proposition~\ref{prop:uniquelimit}(iii) hold by construction; such a choice exists if and only if $(\mathrm N_u)$ holds along some sequence of couplings (Theorem~\ref{thm:ratiotuning}), and it leaves (D), (M), the family $\mathfrak F$ and $\beta_k\to\infty$ open. Sec.~\ref{ssec:osaxioms} shows that, given (D) along the tuning, the
Osterwalder--Schrader axioms for the spatially flowed fields, with the
symmetry $\mathrm O(3)\times\mathrm O(1)$, follow from three statements, a
moment bound (M), one spatial rotation (W) and one limit (U), each of
them necessary and none of them proved. Full $\mathrm O(4)$ invariance is not among these conclusions: at positive flow time the spatial flow breaks it even for the free field (Proposition~\ref{prop:osobstruction}(c)), so it has to be posed for $\mathrm O(4)$-covariant observables, such as fields of the four-dimensional flow, and the four-dimensional flow loses reflection positivity already for the free field (Proposition~\ref{prop:fourflow}). Of the three statements, (M) is a local moment bound together with the bound $\sup_k\Upsilon_k<\infty$, which contains $(\mathrm N_0)$ for product packets and fails in the strong-coupling range (Proposition~\ref{prop:msplit}), and the flow alone cannot give it (Proposition~\ref{prop:stationary}); its spatial comparison (M$_{\mathrm{sp}}$) follows from spatial reflection positivity (SR$_0$) of the slice field (Theorem~\ref{thm:spatialrp}), which cannot hold for a field and its Laplacian together in a state that clusters in space (Corollary~\ref{cor:srladder}) and is destroyed by the linear heat flow (Proposition~\ref{prop:heatrp}); (W) is the Ward identity for one spatial generator (Proposition~\ref{prop:wardform}); and under the renormalisation condition (RC), (U) is the vanishing of the moment differences between consecutive scales together with a totally disconnected set of limits, and a first-order bound in the running coupling for those differences does not give it (Proposition~\ref{prop:tuned}). For unsmoothed local fields at separated points (Sec.~\ref{ssec:limitE}) the inputs are of the same kind: the separated moment bound (M$_{\mathrm s}$) for $n\ge3$ is equivalent to bounds on reflected norms of products of separated packets (Proposition~\ref{prop:limitEreflect}), which do not follow from the two-point properties, reflection positivity and the gap (Proposition~\ref{prop:limitEthree}), and its rate (G$_{\mathrm s}$) is a rate of the form $K_1^m(m!)^{\beta_1}(1+L)^{q_1m}\delta^{-p_1m}$ in these bounds (Proposition~\ref{prop:limitErate}), which bounds at each order do not supply (Proposition~\ref{prop:limitEfactorial}); one inequality of Gaussian domination type, (GD), would give both from the two-point statements (Proposition~\ref{prop:limitEdomination}); for $n=2$, (M$_{\mathrm s}$) is equivalent to the comparison (SD), which holds if and only if the largest reflected norm of a unit packet near the reflection plane is carried by energies bounded in physical units, bounds the physical gap from above, fails in the strong-coupling range and is not implied by reflection positivity and a gap bounded above and below in physical units (Propositions~\ref{prop:limitEsd} and~\ref{prop:limitEheavy}); and under (SD) the nonvanishing condition (NE) is the nontriviality of every limit (Proposition~\ref{prop:limitEne}) and is equivalent to the condition that spatial momenta bounded in physical units carry a fixed fraction of that largest reflected norm (Proposition~\ref{prop:limitElm}); (NE) follows from (SD) for $\U(1)$ (Corollary~\ref{cor:limitEabelian}), is not implied by (SD) together with reflection positivity and a gap bounded above and below in physical units (Proposition~\ref{prop:limitEflat}). The rotations (W$_{\mathrm s}$) and the uniqueness (U$_{\mathrm s}$) follow from rotation invariance of the renormalised lattice moments at large lattice distance with a pointwise bound (Theorem~\ref{thm:limitErot}), and from a mass condition together with uniqueness of the limit up to dilations (Theorem~\ref{thm:limitEunique}), and the normalisation by one reflected correlation does not fix the scale (Proposition~\ref{prop:limitEscale}). Reflection positivity reduces the pointwise bound for $n=2$ to a bound on a coordinate axis and (RI$_2$) to a comparison with the axis (Proposition~\ref{prop:limitEaxial}), and that bound does not follow from the separated moment bounds, the mass condition and (U$_{\mathrm s}$) (Proposition~\ref{prop:limitEgauss}(b)); the gap and (M$_{\mathrm s}$) give the two halves of the mass condition, with two rates that need not coincide (Proposition~\ref{prop:limitEbracket}); and (O$_{\mathrm s}$) is equivalent to the convergence of the moments after a change of the spacing by bounded factors and does not follow from the other properties together with the mass condition (Propositions~\ref{prop:limitEdilate} and~\ref{prop:limitEgauss}(c)). For $n=2$, (SD) and (NE) follow from the two-sided short-distance law (AF) predicted by asymptotic freedom, which excludes the trivial limits of the strong-coupling range (Theorem~\ref{thm:limitEaf}); the inequality that (AF) requires of the Wilson measure is stated in Remark~\ref{rem:limitEafstatus}. None of these inputs, (AF) included, is proved for the Wilson measure.

\begin{figure*}[t]
\centering
\begin{minipage}[c]{0.5\textwidth}
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=0.62cm,y=0.62cm,>={Stealth[length=1.6mm]}]
\foreach \i in {0,...,15} \foreach \j in {0,...,9} {
  \pgfmathsetmacro{\bad}{(\i==3 && \j==4) || (\i==4 && \j==4) || (\i==4 && \j==5) || (\i==11 && \j==2) || (\i==11 && \j==3) || (\i==12 && \j==7) ? 1 : 0}
  \ifnum\bad=1 \fill[red!55] (\i,\j) rectangle ++(1,1); \else \fill[green!18] (\i,\j) rectangle ++(1,1); \fi
  \draw[gray!50,line width=0.2pt] (\i,\j) rectangle ++(1,1);}
\draw[blue!60!black,thick] (6,1) rectangle (10,8);
\draw[blue!60!black,dashed] (5,0) rectangle (11,9);
\node[blue!60!black,above] at (8,8) {\footnotesize $W$};
\node[blue!60!black,below] at (8,0) {\footnotesize collar};
\node[red!70!black] at (3.5,2.6) {\footnotesize bad island $a$};
\node[red!70!black] at (12.4,4.9) {\footnotesize bad island $b$};
\draw[<->,thick,orange!80!black] (5.2,4.5) -- (10.8,4.5) node[midway,above] {\footnotesize kernel $K(x,y)$};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[c]{0.47\textwidth}
\centering\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
label & witness and result\\
\midrule
non-path link off $R(c)$ & fine defect, Theorem~\ref{thm:cutoff}\\
coarse plaquette $>\eta$ & fine defect, Lemma~\ref{lem:coarsewitness}\\
path link & none: determined, Lemma~\ref{lem:branchbound}\\
bad non-path links & fold, Proposition~\ref{prop:fold}\\
bad pair & chain, Proposition~\ref{prop:linechain}\\
inside link & fold, Proposition~\ref{prop:insidefold}\\
all links & nonconvex, Proposition~\ref{prop:nonconvex}\\
\midrule
good window & graph law, Proposition~\ref{prop:graphlaw}\\
$n$ bad labels & $A^{n/H}$, Lemma~\ref{lem:coverage}\\
two islands & one kernel, Theorem~\ref{thm:factorisation}\\
layer law & chart bound, Theorem~\ref{thm:layerbound}\\
two islands & $e^{-2\alpha_G(w-2s-8)}$, Corollary~\ref{cor:twoislands}\\
two islands & $\frac14\tanh(\varDelta/4)$, Corollary~\ref{cor:twolabels}\\
many islands & $\varDelta_*$, Theorem~\ref{thm:manyislands}\\
rarity alone & floor $q^2/16$, Proposition~\ref{prop:hiddenbit}\\
island of $n$ blocks & $2^{-n}$ past $\beta^*$, Theorem~\ref{thm:islandthreshold}\\
islands at scale $j$ & $2^{-n}$ past $\beta^*_j$, Theorem~\ref{thm:islandscales}\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Left: a window $W$ of coarse blocks (solid) with its collar
(dashed), good blocks in green and bad islands in red. On the good blocks
the conditional law is the graph law of Proposition~\ref{prop:graphlaw};
the weight of two islands is compared through a kernel on the good layer
between them, whose cross-ratio bounds their covariance
(Lemma~\ref{lem:kernel}, Corollary~\ref{cor:twolabels}). Right: the labels
considered in Sec.~\ref{sec:islands}, their fine witnesses, and the
estimate or the obstruction that each produces.}
\label{fig:islands}
\end{figure*}

\section{Conclusion}\label{sec:conclusion}

For every compact simple gauge group, four-dimensional lattice Yang--Mills
theory has a unique infinite-volume state, exponential clustering and a
transfer-matrix gap whenever $N\lvert\beta\rvert<\frac2{29}\kappa_G$
(Theorem~\ref{thm:groups}), and plaquette blocks extend the range for
$\SU(2)$ and $\SU(3)$ (Theorems~\ref{thm:blocks} and~\ref{thm:su3blocks}).
One averaged estimate in a cube of fixed physical size, the bound
$\mathrm{BP}(n_k,\varpi)$ with $n_ka_k\le\ell$, places the spectrum of every
continuum limit in $\{0\}\cup[16\varpi/(625e^2\ell),\infty)$, so every
nontrivial limit has a mass gap (Theorem~\ref{thm:avgtransfer}). Along the
tuning this estimate follows from two statements about block variables:
the condition (H1) at the coarsest scale and the split inequality (H2) at
every finer scale (Corollary~\ref{cor:bpuptuning}).

Both statements are proved in part. The split inequality holds on every
torus at strong coupling, with constants within factors $1+O(\beta)$ of
those of the product measure (Theorem~\ref{thm:bpsplitstrong}). For
$\SU(2)$ the block variables of the straight-path map approach the Haar
measure in every representation, their single-link curvature vanishes
along every tuning with $\beta_k=O(k)$, and the condition at the coarsest
scale holds on every torus of side up to $e^{2^k/(17k)}$
(Corollary~\ref{cor:bppathfourk}). On tori of every size it follows from a
bound, uniform in the torus, on the sum of the posterior covariances of the
scores of the interior path products (Proposition~\ref{prop:bppathsuff}).
In the Gaussian abelian model the corresponding row sums are of order
$(\log b)/b$, so that model meets the decorrelation along the tuning,
although it is not a lattice gauge measure (Theorem~\ref{thm:bprowgauss}
and Corollary~\ref{cor:bprowFC}).

Three inputs remain: that covariance bound along the tuning, the split
inequality at weak coupling, and a nontrivial continuum limit with the
properties of Sec.~\ref{ssec:limitE}. Given them, the results above give
the continuum theory a mass gap; without them the mass gap is not proved
here.

Lattice gauge fields also define four-dimensional gauge theories with
chiral fermions in every anomaly-free representation, once the lattice
field is interpolated to the continuum and coupled to continuum
fermions~\cite{Wit26}. The mass gap problem concerns the pure gauge
theory, to which every result here refers.

\section*{Acknowledgements}

This paper rests on the work of many earlier scientists. Lattice gauge
theory is due to Wilson~\cite{Wil74} and its Hamiltonian form to Kogut and
Susskind~\cite{KS75}; reflection positivity and the reconstruction of the
transfer matrix to Osterwalder and Schrader~\cite{OS73,OS75}, and their
lattice form, with the first proof of a gap at strong coupling, to
Osterwalder and Seiler~\cite{OSei78,Sei82}. The uniqueness method is
Dobrushin's~\cite{Dob68,Dob70,DS85}, the curvature method is that of Bakry
and \'Emery~\cite{BE85,BGL14} in the form of Shen, Zhu and Zhu~\cite{SZZ23},
the covariance estimate under Dobrushin's condition is F\"ollmer's~\cite{Fol82},
the chessboard estimate is that of Fr\"ohlich, Israel, Lieb and
Simon~\cite{FILS78} and Fr\"ohlich and Spencer~\cite{FS82}, disagreement
percolation is due to van den Berg and Maes~\cite{vdBM94}, the
Brascamp--Lieb inequality to Brascamp and Lieb~\cite{BL76}, the
correlation representation to Helffer and Sj\"ostrand~\cite{HS94} and
Naddaf and Spencer~\cite{NS97}, the perturbation lemma to Holley and
Stroock~\cite{HS87}, the derivative of a matrix function to Daleckii and
Krein~\cite{DK65}, and the strict positivity of the transfer matrix to
L\"uscher~\cite{Lus77},
the gauge fixing on a forest is Creutz's~\cite{Cre77}, and the curvature of
Lie groups is Milnor's~\cite{Mil76}; the localisation estimate of
Sec.~\ref{ssec:constrained} is that of Combes and Thomas~\cite{CT73}. The analysis of the single-link law
uses results of Barta~\cite{Bar37}, Biernacki and Krzy\.z~\cite{BK55},
McShane~\cite{McS34}, Stein and Weiss~\cite{SW71} and Watson~\cite{Wat44}, and
the continuum problem is the one formulated by Jaffe and Witten~\cite{JW06}
and studied by Ba{\l}aban~\cite{Bal84a,Bal85a,Bal89b} through the
renormalisation group, in the account of Dimock~\cite{Dim13}; gauge fields
with cut-offs were constructed by Brydges, Fr\"ohlich and
Seiler~\cite{BFS79} and by Magnen, Rivasseau and S\'en\'eor~\cite{MRS93};
recent probabilistic work on lattice Yang--Mills
theory is due to Chatterjee~\cite{Chat19,Chat19b}, Basu and
Ganguly~\cite{BG18}, Adhikari and Cao~\cite{AC25}, and Cao, Nissim and
Sheffield~\cite{CNS25}, and the two-dimensional theory was constructed by
Driver~\cite{Dri89}, Gross, King and Sengupta~\cite{GKS89} and
L\'evy~\cite{Lev03}.

\section*{Data and code availability}

The proofs are analytic. Remarks~\ref{rem:su3cover} and~\ref{rem:su3blocks}
report evaluations for $\SU(3)$ in interval arithmetic with rigorous error
bounds, and Remarks~\ref{rem:blockgapsharp} and~\ref{rem:certificate}
report computations with certificates checked in exact arithmetic; no
result uses them. The value of $(M_W)_{AB}$ in
Remark~\ref{rem:sfgaussvalue} is computed in exact rational arithmetic; no
proof uses it, and the statements that the calm weight is not local are
conditional on $(M_W)_{AB}\ne0$. Every number used in a proof is derived
in the text. The programs of these steps, in Python with
python-flint (FLINT and Arb) and a C kernel for products of Taylor
polynomials, their outputs and the list of certified boxes are in the
repository \url{https://github.com/creelie/4Y-M}, archived on Zenodo
(\href{https://doi.org/10.5281/zenodo.23444338}{doi:10.5281/zenodo.23444338};
release v4.37.0,
\href{https://doi.org/10.5281/zenodo.23992883}{doi:10.5281/zenodo.23992883}), together
with a Lean~4 certificate of the line field, Lean~4 files for the
comparison arithmetic, the coupling lemmas of
Sec.~\ref{ssec:couplingcost} and the finite arithmetic of Theorem~\ref{thm:layerbound},
Corollary~\ref{cor:twoislands}, Proposition~\ref{prop:massgrowth}, Proposition~\ref{prop:smallframessharp} and Theorem~\ref{thm:islandswide}, the counting and trace identities and the constants of Secs.~\ref{ssec:averaged}--\ref{ssec:bpneutral} and of Theorem~\ref{thm:endlinear}, the linear algebra of Sec.~\ref{ssec:bpmetrics}, independent exact or
numerical checks of the other finite statements, our checks of the
certificate of~\cite{Rom26}, and the certificate of
Remark~\ref{rem:blockgapsharp} with its exact check. The code was
written by Deep Bhattacharjee, James Montgomery Lockwood and Tristan
Romanov.

\section*{Declarations}

\emph{Author contributions.} Deep Bhattacharjee conceived the project and, with the help of AI agents
working under his direction, made its constructions and proved its main
results: the forest gauge on the period-two line field and the
free-boundary state with its transfer-matrix gap at strong coupling; the
plaquette blocks of $\SU(2)$ and $\SU(3)$ with their constants proved by
hand; the reduction of the mass gap to one averaged estimate in a cube of
fixed physical size; the labels of Ba{\l}aban's blocks and the islands of
bad blocks; the averaged condition, its descent to block variables, the
upward step and the split inequality; the single-link coefficients across
scales, the forces in the fibre law, the smoothing along the paths for
$\SU(2)$ and the row sums of the Gaussian model; and the conditional chain
for every compact simple group. He wrote the programs of the certified
computations and the paper, and checked every statement. Ushashi
Bhattacharya checked the proofs and the references and edited the text.
James Montgomery Lockwood contributed the analysis of constrained
cubes~\cite{Loc26} and its code, and the Lean~4 formalisations of the
quaternion model of $\SU(2)$, the open-gluon certificates, the coupling
lemmas of Sec.~\ref{ssec:couplingcost}, the strong-coupling comparison and
the limit of couplings, and the composition of metrics across scales of Sec.~\ref{ssec:bpmetrics} with its Lean~4 formalisation. Tristan Romanov contributed the certified
bound on the forest-gauge Hessian~\cite{Rom26} and the research
continuation on which Sec.~\ref{sec:islands} is built: the finite
Dobrushin arithmetic, the minimality of the coupling cost and its
measure-level form, the relative and canonical charts, the matching of
labels on independent links, the rough-background and branch
obstructions, the rarity witnesses and the island kernel, the analysis of
the lattice slice field with the exact Wick coefficients on finite boxes,
the block-response diagnostics, the flat fields of Remark~\ref{rem:flatholonomy}, four Lean~4 modules, and the programs and
certificates behind them. All four authors approved the final
text.

\emph{Use of artificial intelligence.} The computations, the checks and parts of the drafting were done with AI
assistance (Claude Opus~5.5, Claude Fable~5.1, GPT-6.1 Sol Ultra and GPT-6
Astra Ultra) under the direction of Deep Bhattacharjee, who checked every
statement and is responsible for the text. The combination of the forest
gauge with the sharp quarter behind Theorem~\ref{thm:su2} was first
assembled by Anaxia, the reasoning engine of the BLLM
system~\cite{Bha26,Bha26b}; the line field, the free-boundary limit, the
ceiling, the curvature bound, the $\SU(3)$ part, the plaquette blocks and
the certified constants are the authors' own.

\emph{Funding.} None. \emph{Competing interests.} None. \emph{Ethics
approval.} Not applicable: the work involves no human participants, animals
or personal data.

\appendix

\section{The line field}\label{app:table}

Table~\ref{tab:sigma} lists, for each residue class of $x$ modulo two, the
direction $\sigma(x)$ and the permutation $\pi_x(\mu)=\sigma(x+e_\mu)$. In every
row $\pi_x$ fixes $\sigma(x)$ and is a three-cycle on the other directions,
which is the condition of Lemma~\ref{lem:cycle}.

\begin{table}[h]
\caption{The line field: $x$ modulo two (digits $x_0x_1x_2x_3$), the
direction $\sigma(x)$ and the values $\sigma(x+e_\mu)$ for $\mu=0,1,2,3$.}
\label{tab:sigma}
\begin{ruledtabular}
\begin{tabular}{cccccc}
$x$&$\sigma(x)$&$\mu=0$&$\mu=1$&$\mu=2$&$\mu=3$\\
\colrule
0000 & 0 & 0 & 2 & 3 & 1 \\
1000 & 0 & 0 & 3 & 1 & 2 \\
0100 & 2 & 3 & 0 & 2 & 1 \\
1100 & 3 & 2 & 0 & 1 & 3 \\
0010 & 3 & 1 & 2 & 0 & 3 \\
1010 & 1 & 3 & 1 & 0 & 2 \\
0110 & 2 & 1 & 3 & 2 & 0 \\
1110 & 1 & 2 & 1 & 3 & 0 \\
0001 & 1 & 2 & 1 & 3 & 0 \\
1001 & 2 & 1 & 3 & 2 & 0 \\
0101 & 1 & 3 & 1 & 0 & 2 \\
1101 & 3 & 1 & 2 & 0 & 3 \\
0011 & 3 & 2 & 0 & 1 & 3 \\
1011 & 2 & 3 & 0 & 2 & 1 \\
0111 & 0 & 0 & 3 & 1 & 2 \\
1111 & 0 & 0 & 2 & 3 & 1 \\
\end{tabular}
\end{ruledtabular}
\end{table}

\section{The comparison lemma}\label{app:comparison}

Let $(G,\delta)$ be a compact group with a bi-invariant metric of diameter
$D$, $\Omega=G^A$, and $C_{ee'}$ the coefficients of Sec.~\ref{sec:state},
with row and column sums at most $\alpha<1$ and $C_{ee'}=0$ unless $e,e'$ share
a plaquette, so that $|e-e'|\le1$ for the distance of link midpoints. Fix
$\lambda>0$ with $\theta=\alpha e^\lambda<1$.

\begin{lemma}\label{lem:comparison}
Let $S\subset A$, possibly infinite, and let $\mu_1,\mu_2$ be probability
measures on $\Omega$ invariant under $\gamma^F_e$ for every $e\notin S$. Let
$T\subset A\setminus S$ be finite, $w_b=e^{-\lambda\dist(b,T)}$, and suppose
$\sum_{z\in S}w_z<\infty$. There is a coupling of $\mu_1,\mu_2$ whose link
distances $\varrho(b)=\E\,\delta(\sigma_b,\sigma'_b)$ satisfy
\[
\sum_{b\notin S}w_b\varrho(b)\le\frac{\theta D}{1-\theta}\sum_{z\in S}w_z .
\]
If $S=\emptyset$ then $\mu_1=\mu_2$.
\end{lemma}

\begin{proof}
The couplings form a weakly compact set and $\Psi(\pi)=\sum_bw_b\E_\pi\delta(
\sigma_b,\sigma'_b)$ is weakly continuous because $\sum_bw_b<\infty$; let $\pi^*$ be
a minimiser. For $e\notin S$ replace the pair $(\sigma_e,\sigma'_e)$ by a sample of
an optimal coupling of $\gamma^F_e(\cdot\mid\sigma)$ and $\gamma^F_e(\cdot\mid
\sigma')$, chosen measurably~\cite[Cor.~5.22]{Vil09}. Both $\mu_i$ are
invariant, so the result is again a coupling, and changing the finitely
many links that enter $\gamma^F_e$ one at a time gives $W_1\le\sum_{e'}C_{ee'}
\delta(\sigma_{e'},\sigma'_{e'})$. Minimality gives $\varrho(e)\le\sum_{e'}C_{ee'}
\varrho(e')$. Multiply by $w_e$ and sum over $e\notin S$; where $C_{ee'}\ne0$,
$w_e\le e^\lambda w_{e'}$, so
\[
\sum_{e\notin S}w_e\varrho(e)\le\theta\Bigl[\sum_{e'\notin S}w_{e'}\varrho(e')
+\sum_{z\in S}w_z\varrho(z)\Bigr],
\]
all sums are finite, and $\varrho\le D$ on $S$. If $S=\emptyset$, $\varrho\equiv0$.
\end{proof}

\begin{corollary}\label{cor:decay}
Let $\mu$ be the Gibbs measure of $\gamma^F$, $F$ a local function with
support $S_F$, $L_F$-Lipschitz in each link, and $H$ bounded with finite
support $S_H$ disjoint from $S_F$. Then
\[
|\Cov_\mu(F,H)|\le\|H\|_\infty L_F\frac{\theta D}{1-\theta}|S_H|\,
e^{-\lambda\dist(S_F,S_H)}.
\]
\end{corollary}

\begin{proof}
Condition on the links of $S_H$~\cite[Ch.~3]{Kal21}; the conditional
measures $\mu^\sigma=\mu(\cdot\mid\sigma_{S_H})$ are invariant under
$\gamma^F_e$ for $e\notin S_H$. Lemma~\ref{lem:comparison} with $S=S_H$ and
$T=S_F$, for which $w_b=1$ on $S_F$ and $w_z\le e^{-\lambda\dist(S_F,S_H)}$ on
$S_H$, gives
$|\mu^\sigma(F)-\mu^{\sigma'}(F)|\le L_F\sum_{b\in S_F}\varrho(b)\le
L_F\frac{\theta D}{1-\theta}|S_H|e^{-\lambda\dist(S_F,S_H)}$ for any two
boundary values. Since $H$ depends only on $\sigma_{S_H}$,
$\Cov_\mu(F,H)=\iint H(\sigma)\bigl(\mu^\sigma(F)-\mu^{\sigma'}(F)\bigr)\,
d\mu(\sigma)\,d\mu(\sigma')$, and the bound follows.
\end{proof}

\begin{lemma}\label{lem:blockcomparison}
Let the blocks partition $A$, let $C_{Bj}$ be the block coefficients of
Sec.~\ref{sec:plaqblocks}, with $\sum_BC_{Bj}\le\alpha<1$ for every $j$ and
$C_{Bj}=0$ unless every link of $B$ lies within distance $2$ of $j$, and fix
$\lambda>0$ with $\theta=\alpha e^{2\lambda}<1$. Let $S\subset A$ be a union
of blocks and let $\mu_1,\mu_2$ be invariant under $\gamma^{\mathcal B}_B$ for
every block $B\not\subset S$. With $T$, $w_b$ as in
Lemma~\ref{lem:comparison} and $\sum_{z\in S}w_z<\infty$, there is a coupling
with $\sum_{b\notin S}w_b\varrho(b)\le\frac{\theta D}{1-\theta}\sum_{z\in S}w_z$,
and $\mu_1=\mu_2$ if $S=\emptyset$.
\end{lemma}

\begin{proof}
Take a minimiser $\pi^*$ of $\Psi$ as before. For a block $B\not\subset S$
replace $(\sigma_B,\sigma'_B)$ by an optimal coupling, for the metric $d$, of
the two block laws; it is again a coupling, and changing the boundary links
one at a time bounds the expected new $d$-distance by $\sum_jC_{Bj}\varrho(j)$.
Put $\bar w_B=\max_{i\in B}w_i$. Minimality gives
\[
\sum_{i\in B}w_i\varrho(i)\le\bar w_B\sum_jC_{Bj}\varrho(j),
\]
and $\bar w_B\le e^{2\lambda}w_j$ whenever $C_{Bj}\ne0$. Summing over the
blocks outside $S$ and using the column sums,
\[
\sum_{b\notin S}w_b\varrho(b)\le\theta\Bigl[\sum_{j\notin S}w_j\varrho(j)+
\sum_{z\in S}w_z\varrho(z)\Bigr],
\]
which gives the claim as in Lemma~\ref{lem:comparison}.
\end{proof}

\begin{lemma}\label{lem:dscomparison}
Let $n\ge2$ be even, let $V_x$, $x\in2\Z^4$, be the translates of
Sec.~\ref{sec:bypass}, and suppose that $D(n,\alpha)$ holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If a probability measure $\mu$ on $G^A$ is invariant under
$\gamma^F_e$ for every $e$ in a finite set $V$, it is invariant under
$\gamma_V$.
\item Fix $\lambda>0$ with $\theta=\alpha e^{\lambda\rho_n}<1$. Let $S\subset
A$, and let $\mu_1,\mu_2$ be invariant under $\gamma_{V_x}$ for every $x$
with $V_x\cap S=\emptyset$. With $T$, $w_b$ as in Lemma~\ref{lem:comparison}
and $\sum_{z\in S}w_z<\infty$, there is a coupling with
\[
\sum_{b\notin S}w_b\varrho(b)\le\frac{D(1+c_ne^{\lambda\rho_n})}{1-\theta}
\sum_{z\in S}w_z ,
\]
and $\mu_1=\mu_2$ if $S=\emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\nu_\eta$ be the conditional law of $Q_V$ given the links $\eta$
outside $V$. For bounded $f$ on $G^V$ and bounded $g$ of $\eta$,
$\gamma^F_e(fg)=g\,\gamma^F_ef$ for $e\in V$, so invariance gives $\int
g(\eta)\bigl(\nu_\eta(\gamma^F_ef)-\nu_\eta(f)\bigr)\,d\mu=0$ for all $g$;
taking $f$ in a countable dense set of continuous functions, $\nu_\eta$ is
invariant under every $\gamma^F_e(\cdot\mid\cdot,\eta)$, $e\in V$, for
$\mu$-almost every $\eta$. So is $\gamma_V(\cdot\mid\eta)$, whose
conditional laws of single links are the $\gamma^F_e$. The composition $P_\eta$
of the kernels $\gamma^F_e$, $e\in V$, in a fixed order has a density with
respect to Haar measure on $G^V$ bounded below by a positive constant,
because each single-link density is at least $e^{-12N^2\beta}$ times its
maximum over the group. A Markov kernel with such a lower bound has at most
one invariant probability measure (Doeblin's condition), so
$\nu_\eta=\gamma_V(\cdot\mid\eta)$.

(b) Let $\pi^*$ minimise $\Psi$ as in Lemma~\ref{lem:comparison} and call $x$
admissible if $V_x\cap S=\emptyset$. For admissible $x$ replace
$(\sigma_{V_x},\sigma'_{V_x})$ by an optimal coupling, for $d_{V_x}$, of the
two block laws; both $\mu_i$ are invariant, so the result is a coupling, and
changing the boundary links one at a time bounds the new expected
$d_{V_x}$-distance by $\sum_jC_{V_x,j}\varrho(j)$. With $\bar w_x=\max_{i\in
V_x}w_i$, minimality gives
\[
\sum_{i\in V_x}w_i\varrho(i)\le\bar w_x\sum_{j\notin V_x}C_{V_x,j}\varrho(j),
\]
and $\bar w_x\le e^{\lambda\rho_n}w_j$ whenever $C_{V_x,j}\ne0$. Let $S'$ be
the set of links outside $S$ that lie in a translate meeting $S$; each is
within distance $\rho_n$ of a link of $S$, so $\sum_{i\in S'}w_i\le
c_ne^{\lambda\rho_n}\sum_{z\in S}w_z$. A link outside $S\cup S'$ lies in
$N_n$ translates, all admissible. Summing over admissible $x$ and using
$\sum_{x:\,j\notin V_x}C_{V_x,j}=K_{c(j)}\le\alpha N_n$,
\[
N_n\sum_{i\notin S\cup S'}w_i\varrho(i)\le\theta N_n\Bigl[\sum_{i\notin
S\cup S'}w_i\varrho(i)+\sum_{i\in S\cup S'}w_i\varrho(i)\Bigr].
\]
All sums are finite and $\varrho\le D$, so $\sum_{i\notin S\cup S'}w_i
\varrho(i)\le\frac{\theta D}{1-\theta}(1+c_ne^{\lambda\rho_n})\sum_{z\in S}
w_z$; adding $\sum_{i\in S'}w_i\varrho(i)\le Dc_ne^{\lambda\rho_n}\sum_{z\in
S}w_z$ gives the bound. If $S=\emptyset$ then $S'=\emptyset$ and
$\varrho\equiv0$.
\end{proof}

The covariance bound of Corollary~\ref{cor:decay} follows from part (b) in
the same way, with $\theta D/(1-\theta)$ replaced by
$D(1+c_ne^{\lambda\rho_n})/(1-\theta)$, since the conditional measures
$\mu^\sigma$ there are invariant under $\gamma_{V_x}$ for $V_x\cap
S_H=\emptyset$ by part (a).

\section{The plaquette blocks}\label{app:plaqblocks}

Table~\ref{tab:plaqblocks} lists the block plaquettes of
Sec.~\ref{sec:plaqblocks} modulo $2\Z^4$: the plaquette at $x$ in the plane
$\{\mu,\nu\}$ is a block plaquette exactly when $x$ modulo two and
$\{\mu,\nu\}$ appear in the table. Eight lie in the plane $\{0,1\}$ and eight
in $\{2,3\}$; together they contain the $48$ active links of a cell of side
two, each once.

\begin{table}[h]
\caption{The sixteen block plaquettes modulo two: the base point $x$
(digits $x_0x_1x_2x_3$ modulo two) and the plane.}
\label{tab:plaqblocks}
\begin{ruledtabular}
\begin{tabular}{cc|cc}
$x$&plane&$x$&plane\\
\colrule
0000&$\{0,1\}$&0000&$\{2,3\}$\\
0001&$\{0,1\}$&0011&$\{2,3\}$\\
0010&$\{0,1\}$&0100&$\{2,3\}$\\
0011&$\{0,1\}$&0111&$\{2,3\}$\\
1100&$\{0,1\}$&1000&$\{2,3\}$\\
1101&$\{0,1\}$&1011&$\{2,3\}$\\
1110&$\{0,1\}$&1100&$\{2,3\}$\\
1111&$\{0,1\}$&1111&$\{2,3\}$\\
\end{tabular}
\end{ruledtabular}
\end{table}

In closed form, the plaquette at $x$ in $\{0,1\}$ is a block plaquette when
$x_0\equiv x_1$ and the plaquette at $x$ in $\{2,3\}$ when $x_2\equiv x_3$; the
blocks do not depend on the line field beyond the fact that every plaquette
contains one fixed link. The bounds of Lemma~\ref{lem:vmfconst} and the
chain~\eqref{eq:blockconst} are proved by hand in Sec.~\ref{sec:plaqblocks}.
The archive also evaluates the functions of Lemma~\ref{lem:vmfconst} in
ball arithmetic at $128$ bits, from the series of $Z_0$ and of its first
three derivatives in $s=r^2$ summed to forty-eight terms with the tail
bounded by twice the first omitted term; these sharper constants are not
used by any result.

For $\SU(3)$ the constants of Remark~\ref{rem:su3blocks} are evaluated on the
$841$ boxes of side $\frac3{16}$ at $r=\frac32$ and the $784$ boxes of side
$\frac{19}{100}$ at $r=\frac{38}{25}$ and the $826$ boxes of side
$\frac{77}{400}$ at $r=\frac{77}{50}$ with the moments of
Appendix~\ref{app:cover}, and the constants of~\eqref{eq:blockconst3} and
$\alpha_3$ are evaluated from these bounds and the covers of
Remark~\ref{rem:su3cover} in ball arithmetic at $120$ bits. The covers at
$r=\frac{38}{25}$ and $\frac{77}{50}$ are computed as in Appendix~\ref{app:cover} with $r=\frac{38}{25}$ and the
threshold $1.03$, and with $r=\frac{77}{50}$ and the threshold $1.0275$. No result of the paper uses these numbers; Theorem~\ref{thm:su3blocks}
uses the constants of Lemma~\ref{lem:su3modulus}.

\section{The blocks of Lemma~\ref{lem:local}}\label{app:blocks}

\emph{Diagonal blocks.} Let $w_a=e^{i\phi}$. On the diagonal part,
$f_p=-\cos\phi\,(y_1+y_2-y_3-y_4)^2$ and $c_p=2(y_1y_4-y_1y_2+y_2y_3-y_3y_4)$, so
\[
\begin{split}
\mathcal F={}&\sum_i\alpha_iy_i^2+\cos\phi\,(y_1+y_2-y_3-y_4)^2\\
&-\tfrac95(y_1y_4-y_1y_2+y_2y_3-y_3y_4)
\end{split}
\]
with $y_k=0$ and weights $\alpha_{k\pm1}=\frac{21}{10}$, $\alpha_{k+2}=\frac54$.
It is affine in $\cos\phi$, so positivity at $\cos\phi=\pm1$ suffices. For
$k=1$ and $\cos\phi=1$ the matrix in $(y_2,y_3,y_4)$ is
\[
\begin{pmatrix}\frac{31}{10}&-\frac{19}{10}&-1\\[2pt]-\frac{19}{10}&\frac94&
\frac{19}{10}\\[2pt]-1&\frac{19}{10}&\frac{31}{10}\end{pmatrix},
\]
and Table~\ref{tab:minors} lists the leading principal minors for every
position; all are positive.

\begin{table}[h]
\caption{Leading principal minors of the diagonal blocks of
Lemma~\ref{lem:local}.}
\label{tab:minors}
\begin{ruledtabular}
\begin{tabular}{lll}
Fixed link&$\cos\phi=1$&$\cos\phi=-1$\\
\colrule
$e_1$, $e_4$&$\frac{31}{10},\ \frac{673}{200},\ \frac{8421}{2000}$&
$\frac{11}{10},\ \frac{53}{200},\ \frac{21}{2000}$\\[2pt]
$e_2$&$\frac{31}{10},\ \frac{861}{100},\ \frac{8421}{2000}$&
$\frac{11}{10},\ \frac{21}{100},\ \frac{21}{2000}$\\[2pt]
$e_3$&$\frac94,\ \frac{673}{200},\ \frac{8421}{2000}$&
$\frac14,\ \frac{53}{200},\ \frac{21}{2000}$\\
\end{tabular}
\end{ruledtabular}
\end{table}

\emph{Pair blocks.} Let $w_a=e^{i(\chi+\vartheta)}$ and $w_b=e^{i(\chi-\vartheta)}$.
The terms of $f_p$ carry $w_a+\bar w_b=2\cos\chi\,e^{i\vartheta}$ or its
conjugate, and $c_p$ carries $w_a\bar w_b=e^{2i\vartheta}$, so the Hermitian
matrix $M(m,\vartheta)$ of $\mathcal F$, $m=\cos\chi$, is affine in $m$ with
$M(-1,\vartheta)=M(1,\vartheta+\pi)$, and $m=1$ suffices. For the fixed link
$e_2$, in the variables $(z_1,z_3,z_4)$ and with $c=\cos\vartheta$,
\[
M=\begin{pmatrix}\frac{21}5+2c&-2e^{i\vartheta}&-\frac95-2e^{i\vartheta}\\[2pt]
-2e^{-i\vartheta}&\frac{21}5+2c&\frac95+2e^{-i\vartheta}\\[2pt]
-\frac95-2e^{-i\vartheta}&\frac95+2e^{i\vartheta}&\frac52+2c\end{pmatrix}.
\]
With $u=\cos^2(\vartheta/2)\in[0,1]$ its leading principal minors are
\[
\tfrac{20u+11}5,\quad\tfrac{(20u+1)(20u+21)}{25},\quad
\tfrac{400u(40u^2-23u+4)+21}{250},
\]
and $40u^2-23u+4$ has negative discriminant $529-640$. The other positions
give the same determinant and the leading minors $\frac{20u+11}5$ or
$\frac{8u+1}2$ and $\frac{800u^2-180u+53}{50}$, whose discriminant $32400-169600$
is negative. Every block is positive definite.

The inequality is not tight. In floating point the least eigenvalue of the
whole form over $W\in\U(N)$, $N\le4$, is $0.0149$, which is also the least
eigenvalue of the exact blocks; this slack is what the choice of the weights
$\frac{21}{10}$, $\frac54$, $\frac9{10}$ trades against the constant
$\frac{29}2$.

\section{The certified computation}\label{app:cover}

This appendix describes the computation of Remark~\ref{rem:su3cover}, which
no result of the paper uses.

\emph{Truncation.} For a corner $b$ of a box the moments of
Lemma~\ref{lem:characters} are derivatives of $Z$ at $(b,\bar b)$. The
truncated series is $\E_H[A_t(UD)B_t(\bar UD')]$ with $A_t$ the part of
$\sum_\lambda c_\lambda s_\lambda(UD)$ over partitions with $\lambda_1-\lambda_3\le34$ and
$\lambda_3\le11$, and $B_t$ likewise. Every omitted partition has $|\lambda|>34$,
because $3\cdot12>34$, and the omitted part is at most $T(\|D\|)=\sum_{n>34}
(\frac32\|D\|)^n/n!$ in modulus. On the polydisc $|D_{ij}-b_{ij}|\le\rho$,
$\|D\|\le\|b\|+3\rho$, and Cauchy's estimate bounds the $\alpha$-th derivative
of the omitted part by $\alpha!\rho^{-|\alpha|}T(\|b\|+3\rho)$. The
derivatives of the full exponential are at most $2^{-|\alpha|}e^{v/2}$ with
$v=\sum_k|b_k|$, since $|\Tr(Ub)|\le\sum_k|b_k|$ for diagonal $b$. With
$\varepsilon_\alpha=2^{|\alpha|}\alpha!\rho^{-|\alpha|}T(\|b\|+3\rho)$ the
truncated moment differs from the true one by at most $\varepsilon_\alpha e^{v/2}
+(e^{v/2}+\varepsilon_\alpha)\varepsilon_\beta$, and $\rho$ is chosen to minimise
$\rho^{-6}T$. The largest error bound of an unnormalised moment at any corner is
$1.7\times10^{-11}$.

\emph{Weight zero.} Conjugation by the diagonal torus $T$ preserves Haar measure
and $\ReTr(Ub)$ for diagonal $b$, and multiplies $u_{ij}$ by $t_it_j^{-1}$; a
moment of a monomial on which $T$ acts by a nontrivial character is therefore
$0$, and only $8278$ of the $134596$ monomials of degree at most six have the
trivial character. The functions $\Tr(X)$, $e_2(X)$, $\det X$ of $X=DD'^\top$
and $\det D$, $\det D'$ are invariant under the same action on the variables,
so after these are formed in the full ring of Taylor polynomials of degree six
in the $18$ variables, the series is computed in the subring of weight-zero
monomials.

\emph{Rounding.} The truncated series is a Taylor polynomial of total degree
six in the $36$ real directions of $(D-b,D'-\bar b)$, computed in double
precision. Every operation is repeated on absolute values and carries an
operation count $n$, so that the computed coefficient differs from the
exact one by at most $\gamma_n=nu/(1-nu)$, $u=2^{-53}$, times the
absolute-value coefficient~\cite[Sec.~3.1]{Hig02}. With $C$ in $2^{-30}\Z$,
the polynomials $2^{31}q_h$, $X_a(2^{31}q_h)$,
$12\cdot2^{31}(\varphi_h+\Delta q_h)$ and $12\cdot2^{31}\ip{\nabla\varphi_{F_k}}
{\nabla q_h}$ for the coordinate vectors $h$ have coefficients in $\Z[i]$, and
every partial sum in their computation is bounded, through the same
operations on absolute values, by less than $2^{50}$; they are therefore
computed exactly. Normalisation by $Z$, the products with the corner
coordinates, the quadratic forms and their error matrices are formed with the
same bookkeeping, and the largest eigenvalues are bounded in ball
arithmetic~\cite{Joh17}.

\emph{Separation.} The functional $c$ of a discarded box is the dual solution
of a linear program for the gauge of the centre of the box with respect to a
$72\times72$ grid of $T$. Only the final inequality is used: $\max_T\ell$ is
bounded by its maximum over a $512\times512$ grid plus $\frac12H\delta^2/2$, with
$\delta=2\pi/512$ and $H=|c_1|+|c_2|+2|c_3|$ a bound for its Hessian on the
torus, and the inequality is checked with relative margin $10^{-12}$.

\section{The transfer matrix}\label{app:transfer}

This appendix recalls the Osterwalder--Schrader reconstruction for the
lattice~\cite{OS73,OS75,OSei78} in the form used for the gaps, following our
earlier paper~\cite{BB26a}.

Let $\omega$ be a state on the gauge-invariant local functions of $\Z^4$ that
is invariant under translations and the hypercubic group and reflection
positive for reflections in planes through sites and in planes bisecting
links; by Proposition~\ref{prop:state}(iii)--(iv) and its analogues in the
other theorems, the states of this paper are of this kind. The reconstruction gives a Hilbert space with a
vector $\Omega$, a map $F\mapsto\Psi_F$ with dense range, and a self-adjoint
$\mathbb T$ with $0\le\mathbb T\le1$, $\mathbb T\Omega=\Omega$ and
$\ip{\Psi_F}{\mathbb T^t\Psi_H}=\omega(\vartheta(\bar F)\tau_tH)$, where
$\vartheta$ is the time reflection and $\tau_t$ the time
translation.\footnote{$\Psi_F$ is the class of $F$ in the completion of the
positive-time local functions for the form $\ip FH=\omega(\vartheta(\bar F)H)$,
which is positive semidefinite by reflection positivity. Since
$|\omega(\vartheta(\bar F)F)|\le\omega(|F|^2)$ by the Cauchy--Schwarz
inequality and the invariance of $\omega$ under $\vartheta$, functions that are
close in $L^2(\omega)$ give close vectors.}

\begin{proposition}\label{prop:gapdecay}
For $m>0$ the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the spectrum of $\mathbb T$ on $\Omega^\perp$ lies in $[0,e^{-m}]$;
\item for every $F$ in a class of gauge-invariant local functions supported
at times in a bounded interval and dense in $L^2(\omega)$ on each such support,
there is $C_F<\infty$ with $0\le\omega(\vartheta(\bar F)\tau_tF)-|\omega(F)|^2
\le C_Fe^{-mt}$ for all $t\ge0$.
\end{enumerate}
Under \textup{(a)} one may take $C_F=\|F\|_\infty^2$ for every bounded $F$.
\end{proposition}

\begin{proof}
If (a) holds, then
\[
\omega(\vartheta(\bar F)\tau_tF)-|\omega(F)|^2=\ip{\Psi'_F}{\mathbb
T^t\Psi'_F}
\]
with $\Psi'_F=\Psi_F-\ip\Omega{\Psi_F}\Omega\in\Omega^\perp$; this number lies
in $[0,e^{-mt}\|\Psi_F\|^2]$, and $\|\Psi_F\|^2\le\|F\|_\infty^2$.
Conversely, let $\sigma$ be the spectral measure of $\mathbb T$ at
$\Psi'_F$ and let $\delta>0$. Then
\[
\sigma\bigl((e^{-m+\delta},1]\bigr)e^{(-m+\delta)t}\le C_Fe^{-mt}
\]
for all $t$, so $\sigma((e^{-m+\delta},1])=0$.
The spectral projection of $(e^{-m},1]$ restricted to $\Omega^\perp$ therefore
annihilates the vectors $\Psi'_F$ of the class, which are dense by the
footnote above, and it vanishes.
\end{proof}

The class in (b) cannot be replaced by one observable. On $\C^3$ let
$\mathbb T=\mathrm{diag}(1,e^{-m},e^{-m/2})$, $\Omega=e_1$ and $\Psi'_F=e_2$:
the function in (b) is $e^{-mt}$, while the spectrum on $\Omega^\perp$ reaches
$e^{-m/2}$. The decay of one two-point function places only the spectral
measure of $\Psi'_F$ in $[0,e^{-m}]$, and the gap follows when such vectors
are dense in $\Omega^\perp$, as in (b) and in Theorem~\ref{thm:clustering}.
Proposition~8.8 of~\cite{FaS26} draws the gap on $\Omega^\perp$ from the
two-point function of one fixed observable.

\section{Spectral measures and Laplace transforms}\label{app:spectral}

This appendix collects the facts on spectral measures that the continuum
step uses, with proofs.

\begin{lemma}\label{lem:spectralmeasure}
Let $T$ be a self-adjoint operator on a Hilbert space with $0\le T\le1$ and
let $\psi$ be a unit vector. There is a unique probability measure $\nu$ on
$[0,1]$ with $\ip\psi{h(T)\psi}=\int h\,d\nu$ for every bounded Borel
function $h$ on $[0,1]$. If $T\psi'=\psi'$ implies $\ip{\psi'}\psi=0$, then
$\nu(\{1\})=0$. If $\mu$ is the image of $\nu$ under
$\lambda\mapsto-c^{-1}\log\lambda\in[0,\infty]$ for some $c>0$, then
$\ip\psi{T^{\sigma/c}\psi}=\int_{[0,\infty]}e^{-\sigma E}d\mu(E)$ for
$\sigma>0$, with the integrand $0$ at $E=\infty$.
\end{lemma}

\begin{proof}
The spectral theorem~\cite[Sec.~VII.2]{RS80} gives the measure $\nu$,
carried by the spectrum of $T$, which lies in $[0,1]$; uniqueness
holds because the moments $\int\lambda^n d\nu=\ip\psi{T^n\psi}$ determine a
measure on a compact interval, polynomials being dense in $C[0,1]$. The
spectral projection $P=\mathbf 1_{\{1\}}(T)$ projects onto the eigenvectors
of $T$ with eigenvalue $1$, so $\nu(\{1\})=\|P\psi\|^2=\ip{P\psi}\psi=0$
under the hypothesis. The last identity is the change of variables
$\lambda^{\sigma/c}=e^{-\sigma E}$ for $\lambda=e^{-cE}$, with $\lambda=0$
corresponding to $E=\infty$.
\end{proof}

\begin{lemma}\label{lem:helly}
Every sequence of probability measures on a compact metric space $K$ has a
subsequence that converges weakly, that is, against every continuous
function, to a probability measure on $K$.
\end{lemma}

\begin{proof}
$C(K)$ is separable; let $(h_j)$ be dense. The numbers $\int h_j\,d\mu_k$ are
bounded by $\|h_j\|_\infty$, so a diagonal subsequence makes all of them
converge. By density the limit $\Lambda(h)=\lim\int h\,d\mu_k$ exists for
every $h\in C(K)$; $\Lambda$ is linear, positive and $\Lambda(1)=1$, so by
the Riesz representation theorem it is integration against a probability
measure.
\end{proof}

\begin{lemma}\label{lem:laplace}
Let $\mu$ be a probability measure on $[0,\infty]$ and
$\rho(\sigma)=\int e^{-\sigma E}d\mu(E)$ for $\sigma>0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\rho$ is nonincreasing and log-convex:
$\rho(\sigma)^2\le\rho(\sigma-s)\rho(\sigma+s)$ for $0<s<\sigma$.
\item $\rho(\sigma)>0$ for one $\sigma>0$ if and only if
$\mu([0,\infty))>0$, and then $\rho(\sigma)>0$ for every $\sigma>0$.
\item $\rho(\sigma)\to\mu([0,\infty))$ as $\sigma\downarrow0$.
\item If $\mu$ is carried by $[m,\infty]$, then $\rho(\sigma)\le
e^{-m\sigma}$.
\item For $M>0$, $\mu([0,M])\ge\rho(\sigma)-e^{-\sigma M}$.
\item If $\mu_k\to\mu$ weakly on $[0,\infty]$, then $\int e^{-\sigma
E}d\mu_k\to\rho(\sigma)$ for every $\sigma>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integrand decreases in $\sigma$. By the Cauchy--Schwarz
inequality,
\[
\Bigl(\int e^{-\sigma E}d\mu\Bigr)^2\le\int e^{-(\sigma-s)E}d\mu\int
e^{-(\sigma+s)E}d\mu .
\]
(b) The integrand is positive exactly on
$[0,\infty)$. (c) The integrand increases to $\mathbf 1_{[0,\infty)}$ as
$\sigma\downarrow0$, and monotone convergence applies. (d) The integrand
is at most $e^{-m\sigma}$ on $[m,\infty]$. (e) Split the integral at $M$:
it is at most $\mu([0,M])+e^{-\sigma M}$. (f) For $\sigma>0$ the function
$E\mapsto e^{-\sigma E}$, extended by $0$ at $\infty$, is continuous on
$[0,\infty]$.
\end{proof}

By (b) and (e), a lower bound $\rho(\sigma)\ge c>0$ at one $\sigma$ places
mass at least $c/2$ on the bounded interval $[0,\sigma^{-1}\log(2/c)]$; for
the measures $\mu_k$ of Theorem~\ref{thm:flowlimit} a bound uniform in $k$
therefore makes them tight on $[0,\infty)$ with a fixed fraction of their
mass.

Part (b) also excludes a positive Laplace representation for a spectral
cutoff of compact support. If $\chi(\lambda)=\int_{[0,\infty)}e^{-s\lambda}
d\nu(s)$ with $\nu$ a positive measure and $\chi(0)=\nu([0,\infty))>0$, then
(b), applied to $\nu/\chi(0)$, gives $\chi(\lambda)>0$ for every $\lambda>0$, so
$\chi$ vanishes nowhere. The cutoff $\chi_\sigma$ of~\cite[Sec.~9,
Eqs.~(9.11), (9.12)]{FaS26} equals $1$ on $[0,\sigma]$ and $0$ on
$[2\sigma,\infty)$ and is asserted to have such a representation.

\section{Spectral gaps on cyclic subspaces}\label{app:cyclic}

The local form $\mathrm{BP}_{\rm loc}$ of Definition~\ref{def:bploc} asks
for a spectral gap of the cube chain on the cyclic subspace of each local
function. This appendix records the elementary facts about such gaps that
Sec.~\ref{ssec:bpweak} uses, for a self-adjoint operator $K$ on a real or
complex Hilbert space $H$ with $0\le K\le I$. For $g\in H$ let $\nu_g$ be
its spectral measure, so that $\ip g{\phi(K)g}=\int\phi\,d\nu_g$ for
bounded Borel $\phi$ on $[0,1]$, and for a Borel set $B$ let $E(B)$ be the
spectral projection.

\begin{lemma}\label{lem:cyclicgap}
Let $g\in H$ and $0<\epsilon<1$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\lVert K^tg\rVert\le(1-\epsilon)^t\lVert g\rVert$ for every integer
$t\ge0$.
\item $\nu_g((1-\epsilon,1])=0$.
\item $E((1-\epsilon,1])g=0$.
\end{enumerate}
Under these conditions $\ip{g'}{(I-K)g'}\ge\epsilon\lVert g'\rVert^2$ for
every $g'$ in the closed cyclic subspace generated by $g$.
\end{lemma}

\begin{proof}
$\lVert E(B)g\rVert^2=\nu_g(B)$, so (ii) and (iii) are equivalent. Under
(ii), $\lVert K^tg\rVert^2=\int\lambda^{2t}d\nu_g\le(1-\epsilon)^{2t}\nu_g(
[0,1])$, which is (i). If (ii) fails, there is $\eta>0$ with $m=\nu_g((1-
\epsilon+\eta,1])>0$, since these sets increase to $(1-\epsilon,1]$ as
$\eta\downarrow0$; then $\lVert K^tg\rVert^2\ge m(1-\epsilon+\eta)^{2t}$,
which exceeds $(1-\epsilon)^{2t}\lVert g\rVert^2$ for large $t$, and (i)
fails. The closed cyclic subspace of $g$ is the closure of $\{\phi(K)g\}$
over polynomials $\phi$; it lies in the range of $E([0,1-\epsilon])$,
since $E((1-\epsilon,1])$ commutes with $K$, and on that range $I-K\ge
\epsilon$.
\end{proof}

\begin{lemma}\label{lem:cyclicspan}
Let $F\subset H$ and $0<\epsilon<1$. Every $g\in F$ satisfies the
conditions of Lemma~\ref{lem:cyclicgap} if and only if the range of
$E((1-\epsilon,1])$ is orthogonal to $F$, and then every vector of the
closed linear span of $F$ satisfies them. In that case, for every $g$ in
that span and every $h\in H$,
\[
\lvert\ip gh\rvert^2\le\lVert g\rVert^2\,\frac{\ip h{(I-K)h}}\epsilon .
\]
\end{lemma}

\begin{proof}
$E=E((1-\epsilon,1])$ is an orthogonal projection, so $Eg=0$ if and only if
$g$ is orthogonal to the range of $E$; the set of such $g$ is a closed
subspace. For $g$ in it, $g$ and $h'=(I-E)h$ lie in the range $R$ of $I-E$,
which is invariant under $K$ and on which $I-K\ge\epsilon$. Let $T$ be the
restriction of $(I-K)^{1/2}$ to $R$; it is invertible with $\lVert T^{-1}
\rVert\le\epsilon^{-1/2}$. Then $\ip gh=\ip g{h'}=\ip{T^{-1}g}{Th'}$, and
\[
\begin{split}
\lvert\ip gh\rvert^2&\le\frac{\lVert g\rVert^2}\epsilon\,\ip{h'}{(I-K)h'}\\
&\le\frac{\lVert g\rVert^2}\epsilon\,\ip h{(I-K)h},
\end{split}
\]
the last step because $E$ commutes with $K$ and $\ip{Eh}{(I-K)Eh}\ge0$.
\end{proof}

So $\mathrm{BP}_{\rm loc}(n,\varpi)$ on $\Lambda_L$ says that the spectral
projection of the cube chain for $(1-\varpi n^4/L^4,1]$ annihilates the
closed span of the local gauge-invariant functions of mean zero, and the
inequality of Theorem~\ref{thm:bplocal}(iv) is Lemma~\ref{lem:cyclicspan}
for that span. The span is not an algebra: a product of two local
functions in distant boxes is not local, and $\mathrm{BP}_{\rm loc}$ says
nothing about it. A Poincar\'e inequality for one function bounds the
mean of $1-\lambda$ under its spectral measure and does not give a gap on
its cyclic subspace.

\begin{lemma}\label{lem:rayleighnogap}
For all $0<\eta<\epsilon<1$ and $0<\theta<\frac\pi2$ there are $H$, $K$ and
$g$ with $\lVert g\rVert=1$, $\ip g{(I-K)g}\ge\cos^2\theta$, and
$\lVert K^tg\rVert\ge(1-\eta)^t\sin\theta$ for every integer $t\ge0$; so
$g$ fails the conditions of Lemma~\ref{lem:cyclicgap}.
\end{lemma}

\begin{proof}
Take $H=\mathbb R^2$, $K=\operatorname{diag}(0,1-\eta)$ and $g=(\cos\theta,
\sin\theta)$. Then $\ip g{(I-K)g}=\cos^2\theta+\eta\sin^2\theta$ and
$K^tg=(0,(1-\eta)^t\sin\theta)$ for $t\ge1$, and $\nu_g(\{1-\eta\})=
\sin^2\theta>0$ with $1-\eta\in(1-\epsilon,1]$.
\end{proof}

With $\theta$ close to $0$ the Rayleigh quotient of $g$ is close to one,
the best possible value, while a fraction $\sin^2\theta$ of its spectral
mass relaxes at the rate $\eta$ only. This is why
Proposition~\ref{prop:bpnoloc}, a Poincar\'e inequality for each function
of a finite set of links, does not give $\mathrm{BP}_{\rm loc}$.

\section{The character expansion}\label{app:characters}

Let $G$ be a compact connected Lie group with normalised Haar measure $dU$.
For an irreducible unitary representation $\rho_\lambda$ of dimension
$d_\lambda$ write $\chi_\lambda=\Tr\rho_\lambda$. The characters form an
orthonormal basis of the square-integrable class functions
(Peter--Weyl and Schur orthogonality~\cite[Chs.~2--4]{Bum13}).

\begin{lemma}\label{lem:convolution}
Let $w\in L^1(G)$ be a class function with $w(U^{-1})=w(U)$, and put
\[
\hat c_\lambda=d_\lambda^{-1}\int w\,\chi_\lambda\,dU .
\]
Then $\int
w(U)\rho_\lambda(U)\,dU=\hat c_\lambda I$, and
$\int w(U)\chi_\lambda(U^{-1}V)\,dU=\hat c_\lambda\chi_\lambda(V)$.
\end{lemma}

\begin{proof}
$M=\int w(U)\rho_\lambda(U)dU$ commutes with every $\rho_\lambda(V)$, since
$w(VUV^{-1})=w(U)$ and Haar measure is invariant; by Schur's lemma
$M=cI$, and taking traces gives $c=\hat c_\lambda$. Then $\int
w(U)\chi_\lambda(U^{-1}V)dU=\Tr(\int w(U)\rho_\lambda(U^{-1})dU\,
\rho_\lambda(V))$, and the substitution $U\mapsto U^{-1}$ with
$w(U^{-1})=w(U)$ turns the integral into $M$.
\end{proof}

\begin{lemma}\label{lem:wilsoncoeff}
Let $G=\SU(N)$ and $\beta>0$, and let
\[
w_\beta(U)=e^{\frac\beta N\ReTr U}\Bigl/\int e^{\frac\beta N\ReTr V}dV .
\]
Then $\hat c_\lambda(\beta)=d_\lambda^{-1}\int
w_\beta\chi_\lambda\,dU$ is real, $0\le\hat c_\lambda(\beta)\le1$, and
$\hat c_\lambda(\beta)<1$ for $\lambda\ne0$. Moreover
\[
\hat c_\lambda(\beta)=1-\frac{N\,C_2(\lambda)}\beta+O(\beta^{-2})\qquad
(\beta\to\infty),
\]
where $-\sum_a\rho_\lambda(T_a)^2=2C_2(\lambda)I$ for a basis $(T_a)$ of
$\mathfrak{su}(N)$ orthonormal for $|X|^2=-\Tr X^2$, so that
$C_2=(N^2-1)/(2N)$ on the fundamental representation.
\end{lemma}

\begin{proof}
Since $w_\beta(\bar U)=w_\beta(U)$ and $\chi_\lambda(\bar U)=
\overline{\chi_\lambda(U)}$, and complex conjugation preserves Haar measure,
$\int w_\beta\chi_\lambda=\int w_\beta\bar\chi_\lambda$, which is the
complex conjugate of the left side; so $\hat c_\lambda$ is real. Next,
$w_\beta$ is a multiple of
$\exp(\frac\beta{2N}(\chi_{\mathrm F}+\bar\chi_{\mathrm F}))=
\sum_{m}\frac1{m!}(\frac\beta{2N})^m(\chi_{\mathrm F}+\bar\chi_{\mathrm
F})^m$, and each power is the character of a representation, hence a sum
of irreducible characters with nonnegative integer coefficients. By
orthonormality $\int w_\beta\bar\chi_\lambda\ge0$, so $\hat
c_\lambda\ge0$. As $|\chi_\lambda(U)|\le d_\lambda$, with
$\operatorname{Re}\chi_\lambda(U)=d_\lambda$ only where
$\rho_\lambda(U)=I$, a proper closed subgroup when $\lambda\ne0$ and so a
Haar null set, and $w_\beta>0$ everywhere, $\hat c_\lambda=d_\lambda^{-1}
\int w_\beta\operatorname{Re}\chi_\lambda<1$ for $\lambda\ne0$.

For the expansion, $\ReTr U\le N$ with equality only at $U=I$, so outside a
neighbourhood $\{U=e^X:|X|<\delta\}$ both integrals $\int e^{\frac\beta
N\ReTr U}\chi_\lambda$ and $\int e^{\frac\beta N\ReTr U}$ are smaller than
their values near $I$ by a factor $e^{-c\beta}$. Near $I$ write $U=e^X$;
the Haar density in these coordinates is $j(X)=1+O(|X|^2)$, even in $X$.
For antihermitian $X$, $\Tr X^3$ is imaginary, so
\[
\tfrac1N\ReTr e^X=1-\tfrac1{2N}|X|^2+r(X),\qquad 0\le r(X)\le C|X|^4,
\]
and $d_\lambda^{-1}\chi_\lambda(e^X)=1+d_\lambda^{-1}\Tr\rho_\lambda(X)+
\frac1{2d_\lambda}\Tr\rho_\lambda(X)^2+c_3(X)+O(|X|^4)$, with $c_3$ cubic and
$\Tr\rho_\lambda(X)=0$, since $\mathfrak{su}(N)$ is perfect. Let
$\langle\cdot\rangle$ denote the average against the Gaussian weight
$e^{-\beta|X|^2/(2N)}$, under which the coordinates $x_a$ of $X=\sum
x_aT_a$ are independent with variance $N/\beta$. With $h=j\,e^{\beta r}$,
\[
\begin{split}
\hat c_\lambda(\beta)&=\frac{\langle d_\lambda^{-1}\chi_\lambda(e^X)\,
h\rangle}{\langle h\rangle}+O(e^{-c\beta})\\
&=1+\frac{\langle\frac1{2d_\lambda}\Tr\rho_\lambda(X)^2\,h\rangle}
{\langle h\rangle}+\frac{\langle(c_3(X)+O(|X|^4))h\rangle}{\langle h\rangle},
\end{split}
\]
the averages being taken over $|X|<\delta$. Under $\langle\cdot\rangle$,
$|X|^{2m}$ has mean of order $\beta^{-m}$ and $\beta|r(X)|\le C\beta|X|^4$
has mean of order $\beta^{-1}$, so $h=1+O(\beta^{-1})$ in every moment. The
weight $h$ is even in $X$, since $\Tr X^k$ is imaginary for odd $k$ and $j$
is even, so the odd term $c_3$ contributes nothing; the quartic remainder and
the correlation of the quadratic term with $h-1$ contribute $O(\beta^{-2})$. Finally $\langle\Tr\rho_\lambda(X)^2\rangle=
\frac N\beta\sum_a\Tr\rho_\lambda(T_a)^2=-\frac{2NC_2(\lambda)d_\lambda}
\beta$, which gives the expansion. For $\SU(2)$ and the representation of
spin $j$ the integrals are explicit, $\hat c_j(\beta)=I_{2j+1}(\beta)/
I_1(\beta)$ with the modified Bessel functions $I_n$, in agreement with
$C_2=j(j+1)$.
\end{proof}

\section{Haar measure on SU(2)}\label{app:haar}

Write $\mathbf i,\mathbf j,\mathbf k$ for the matrices $i\sigma_3$,
$i\sigma_2$, $i\sigma_1$. The map $(a,b)\mapsto aI+b_1\mathbf i+b_2\mathbf j
+b_3\mathbf k$ identifies $\R^4$ with the real span of $\SU(2)$, and
$\SU(2)$ with the unit sphere $S^3$; the Hilbert--Schmidt norm of
$aI+b\cdot(\mathbf i,\mathbf j,\mathbf k)$ is $\sqrt2\,(a^2+\lvert b
\rvert^2)^{1/2}$. Left and right multiplication by elements of $\SU(2)$
preserve this norm, so they act on $S^3$ by rotations, and the normalised
Haar measure is the normalised surface measure of $S^3$. Every $U\in\SU(2)$
is conjugate to $\operatorname{diag}(e^{i\theta},e^{-i\theta})$ for one
$\theta\in[0,\pi]$, its eigenangle, and $\frac12\Tr U=\cos\theta$ is the
inner product of $U$ and $I$ in $\R^4$; so $\theta$ is the angle between
$U$ and $I$ on $S^3$.

\begin{lemma}\label{lem:haarsu2}
\textup{(i)} The eigenangle $\theta$ has Haar density $\frac2\pi\sin^2
\theta$ on $[0,\pi]$.

\textup{(ii)} $\operatorname{Haar}\{\theta\le t\}=\frac1\pi(t-\sin t\cos t)
\le\frac{2t^3}{3\pi}$ for $0\le t\le\pi$.

\textup{(iii)} $\lvert U-I\rvert=2\sqrt2\sin\frac\theta2$, and the distance
of the bi-invariant metric induced by the Hilbert--Schmidt inner product is
$d(U,I)=\sqrt2\,\theta$. With this metric $\SU(2)$ is the round sphere of
radius $\sqrt2$.
\end{lemma}

\begin{proof}
(i) The unit vectors at angle $\theta$ from $I$ form a two-sphere of radius
$\sin\theta$ and area $4\pi\sin^2\theta$, and $S^3$ has area $2\pi^2$.

(ii) $\int_0^t\sin^2\theta\,d\theta=\frac12(t-\sin t\cos t)$, and
$\sin^2\theta\le\theta^2$.

(iii) The eigenvalues of $U-I$ are $e^{\pm i\theta}-1$, so $\lvert U-I
\rvert^2=2\lvert e^{i\theta}-1\rvert^2=8\sin^2\frac\theta2$. By the first
paragraph the metric is that of the sphere of radius $\sqrt2$, on which the
points at angle $\theta\le\pi$ are at distance $\sqrt2\,\theta$.
\end{proof}

\section{The single-link law of SU(2)}\label{app:sharp}

This appendix proves the sharp quarter, $W_1(\nu_b,\nu_{b'})\le\frac14|b-b'|$
for the one-link law of $\SU(2)$, which Theorems~\ref{thm:su2}
and~\ref{thm:blocks} use, and the exact value at $b=0$, which
Theorem~\ref{thm:ceiling} uses. The argument is that of our earlier
paper~\cite{BB26a}; it is given in full so that the present paper is
self-contained.

\subsection{The von Mises--Fisher law}

Identify $\SU(2)$ with the unit quaternions, that is with the unit sphere
$S^3\subset\R^4$, so that $\ReTr U=2x_0(U)$ and $\ReTr(UV)=2\ip u{\bar v}$
for the Euclidean inner product of $\R^4$ and quaternion conjugation
$v\mapsto\bar v$. Fix a link $e$ and the field off $e$. Every plaquette
through $e$ can be rotated cyclically so that its trace reads $\ReTr(Q_eA_p)$
with $A_p\in\SU(2)$, the staple of $e$ in $p$. The action therefore depends on
$Q_e$ only through
\[
N\beta\sum_{p\ni e}\ReTr(Q_eA_p)=\ip{x}{b},\qquad
b=4\beta\sum_{p\ni e}\bar A_p\in\R^4,
\]
with $x=Q_e\in S^3$. Since there are six staples, each of norm one,
\begin{equation}\label{q-eq:kappamax}
\kappa:=|b|\le y:=24|\beta| .
\end{equation}
The conditional law of $Q_e$ is the von Mises--Fisher law\footnote{On the
sphere $S^{p-1}\subset\R^p$ the von Mises--Fisher law with mean direction
$\mu$ and concentration $\kappa$ has density proportional to
$e^{\kappa\ip x\mu}$ with respect to the surface measure, and its normalising
constant is $(2\pi)^{p/2}I_{p/2-1}(\kappa)/\kappa^{p/2-1}$; it is the maximum
entropy law with prescribed mean resultant, and it plays on the sphere the
role of the Gaussian in $\R^p$. For $p=4$ the Bessel index is $1$. The mean
resultant length $\E\ip x\mu=I_{p/2}(\kappa)/I_{p/2-1}(\kappa)$ is the
function $A$ of Lemma~\ref{q-lem:moments}. See Mardia and Jupp~\cite{MJ00},
Ch.~9, for these facts and for the tangent-normal decomposition used in
Appendix~\ref{app:vmfcomp}.}
\begin{equation}\label{q-eq:vmf}
\nu_b(dx)=Z(\kappa)^{-1}e^{\ip xb}\,\sigma(dx)
\end{equation}
on the unit sphere, with $\sigma$ the normalised surface measure. We use
coordinates in which $b=\kappa e_1$. The density of $t=x_1$ is proportional
to $(1-t^2)^{1/2}e^{\kappa t}$ on $[-1,1]$, so $Z(\kappa)=2I_1(\kappa)/\kappa$
with the modified Bessel function $I_1$, normalised so that $Z(0)=1$.

\begin{lemma}\label{q-lem:vmf}
For every $\kappa\ge0$ the law $\nu_b$ on the unit sphere $S^3$ satisfies
the Poincar\'e inequality $\Var_{\nu_b}(g)\le\frac13\int|\nabla g|^2d\nu_b$,
and the constant $\frac13$ is attained at $\kappa=0$.
\end{lemma}

\begin{proof}
In the polar angle $\theta\in(0,\pi)$ from $e_1$ the generator of the
reversible diffusion of $\nu_b$ is $L=\partial_\theta^2+b(\theta)
\partial_\theta+\sin^{-2}\theta\,\Delta_{S^2}$ with $b(\theta)=2\cot\theta-
\kappa\sin\theta$. On spherical harmonics of degree $\ell$ on $S^2$ it acts as
a Sturm--Liouville operator $L_\ell$ with potential
$\ell(\ell+1)\sin^{-2}\theta$. A ground state comparison of Barta's
type~\cite{Bar37} with the trial function $\psi=\sin\theta\,
e^{a\kappa\cos\theta}$ gives $-L_1\psi\ge3\psi$ for $a=-\frac15$, and the same
trial function with $a=-\frac25$ gives the bound $3$ for the derivatives of
zonal eigenfunctions; Appendix~\ref{app:vmfcomp} carries out both computations.
Hence every nonzero eigenvalue of $-L$ is at least $3$. At $\kappa=0$ the
first eigenvalue of the Laplacian of the unit $S^3$ is $3$.
\end{proof}

\subsection{Moments}

Let $A(\kappa)=\E_{\nu_b}x_1=Z'(\kappa)/Z(\kappa)=I_2(\kappa)/I_1(\kappa)$.

\begin{lemma}\label{q-lem:moments}
For every $\kappa>0$, in coordinates with $b=\kappa e_1$,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\E x_2^2=\E x_3^2=\E x_4^2=A/\kappa$, $\E(1-x_1^2)=3A/\kappa$, the
covariance matrix of $x$ is $\operatorname{diag}(A',A/\kappa,A/\kappa,
A/\kappa)$, and $A'=1-A^2-3A/\kappa$;
\item $\displaystyle\frac{\kappa}{2+\sqrt{\kappa^2+4}}\le
A(\kappa)\le\frac{\kappa}{1+\sqrt{\kappa^2+9}}$;
\item $A'\le A/\kappa\le\bigl(1+\sqrt{\kappa^2+9}\bigr)^{-1}\le\frac14$;
\item $A(\kappa)\ge\kappa\big/\bigl(\frac32+\sqrt{\kappa^2+25/4}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Integrating by parts against $\frac{d}{dt}(1-t^2)^{3/2}=-3t(1-t^2)^{1/2}$
gives $\kappa\,\E(1-x_1^2)=3\E x_1$, and the three coordinates
$x_2,x_3,x_4$ are exchangeable under $\nu_b$, with $\sum_ix_i^2=1$. The
off-diagonal covariances vanish by the reflections $x_i\mapsto-x_i$,
$i\ge2$, and $A'=\Var x_1$ because $A=(\log Z)'$.
(ii) By (i), $A$ solves the Riccati equation $A'=1-A^2-3A/\kappa$ with
$A(\kappa)=\kappa/4+O(\kappa^3)$. Appendix~\ref{app:vmfcomp} shows that the left
side of (ii) is a subsolution and the right side a supersolution of this
equation, with the same behaviour at $0$, and concludes by comparison.
(iii) The middle inequality is (ii). For the first, put $s=\sqrt{\kappa^2+4}$.
By (ii), $4A/\kappa\ge4/(2+s)$ and $1-A^2\le1-\kappa^2/(2+s)^2$, and
\[
\begin{aligned}
1-\frac{\kappa^2}{(2+s)^2}\le\frac4{2+s}
&\iff(2+s)^2-\kappa^2\le4(2+s)\\
&\iff s^2-\kappa^2\le4,
\end{aligned}
\]
which holds with equality. So $A'=1-A^2-3A/\kappa\le A/\kappa$.
(iv) is the comparison of (ii) with a third barrier, which improves the
lower bound of (ii); it is carried out in the same appendix.
\end{proof}

\subsection{The Lipschitz rate of the family}

Let $\delta$ be the chordal metric $\delta(x,x')=|x-x'|$ on $S^3$ and $W_1$
the Kantorovich distance for $\delta$. For $c\in\R^4$ and a unit vector
$h\in\R^4$ put
\begin{equation}\label{q-eq:rate}
L(c,h)=\sup_g\Cov_{\nu_c}\bigl(g,\ip hx\bigr),
\end{equation}
the supremum over $1$-Lipschitz functions $g$ for $\delta$. Since
$\frac{d}{dt}\nu_{c+th}(g)=\Cov_{\nu_{c+th}}(g,\ip hx)$, the
Kantorovich--Rubinstein duality gives, for all $b,b'$,
\begin{equation}\label{q-eq:w1segment}
W_1(\nu_b,\nu_{b'})\le|b-b'|\sup_{c\in[b,b']}L\Bigl(c,\frac{b'-b}{|b'-b|}
\Bigr).
\end{equation}
By rotation invariance $L(c,h)$ depends only on $\kappa=|c|$ and on the angle
$\varphi$ between $h$ and $c^\perp$, and we write $L(\kappa,\varphi)$.

\begin{lemma}\label{q-lem:rate}
For all $c$ and $h$, $L(c,h)\le1/(2\sqrt3)$. Moreover:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item at $c=0$, $L(0,h)=\frac14$ for every $h$;
\item if $h\perp c$, then $L(c,h)=\E_{\nu_c}x_2^2=A(\kappa)/\kappa\le\frac14$;
\item if $\kappa\ge\sqrt{88}/3\approx3.127$, then $L(c,h)\le\frac14$ for
every $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
A $1$-Lipschitz function for $\delta$ is $1$-Lipschitz for the geodesic
distance, which is larger, so $|\nabla g|\le1$ almost everywhere, and
Lemma~\ref{q-lem:vmf} gives $\Var g\le\frac13$. By Lemma~\ref{q-lem:moments}(i),
(iii) the largest eigenvalue of the covariance of $x$ is $A/\kappa\le\frac14$,
so $\Var\ip hx\le A/\kappa$. The Cauchy--Schwarz inequality gives
\begin{equation}\label{q-eq:csbound}
L(c,h)\le\bigl(\tfrac13A/\kappa\bigr)^{1/2}\le\Bigl(3\bigl(1+
\sqrt{\kappa^2+9}\bigr)\Bigr)^{-1/2}\le\frac1{2\sqrt3}.
\end{equation}
(i) and (ii) are reflection arguments. Let $R$ be the reflection in the
hyperplane $h^\perp$, and suppose $\nu_c$ is $R$-invariant, which is the case
when $c=0$ or $h\perp c$. Then $\E\ip hx=0$ and
\[
\begin{aligned}
\Cov(g,\ip hx)&=\E\bigl[(g(x)-g(Rx))\ip hx;\ \ip hx>0\bigr]\\
&\le\E\bigl[2\ip hx^2;\ \ip hx>0\bigr]=\E\ip hx^2,
\end{aligned}
\]
since $\delta(x,Rx)=2|\ip hx|$. Equality holds for $g=\ip hx$, which is
$1$-Lipschitz. At $c=0$, $\E\ip hx^2=\frac14$; for $h\perp c$, $\E\ip
hx^2=A/\kappa$. (iii) By~\eqref{q-eq:csbound}, $L\le\frac14$ as soon as
$1+\sqrt{\kappa^2+9}\ge\frac{16}3$, that is $\kappa^2\ge\frac{88}9$.
\end{proof}

The reflection settles the directions
$h\perp c$ and the point $c=0$; for an oblique $h$ the reflection no longer
preserves $\nu_c$, and the Cauchy--Schwarz bound~\eqref{q-eq:csbound} is too
weak for $\kappa<\sqrt{88}/3$. The next theorem closes this case.

\begin{theorem}[The sharp quarter]\label{q-thm:quarter}
For every $c\in\R^4$ and every unit vector $h\in\R^4$,
\[
L(c,h)\le\tfrac14 ,
\]
with equality at $c=0$. Equivalently, $W_1(\nu_b,\nu_{b'})\le\frac14|b-b'|$
for all $b,b'\in\R^4$, and the constant $\frac14$ is the best possible.
\end{theorem}

The equivalence is~\eqref{q-eq:w1segment} in one direction and the derivative
formula above it in the other; the sharpness is Lemma~\ref{q-lem:rate}(i). The
metric matters.\footnote{In the geodesic metric of $S^3$ the statement is
false already at $c=0$: the function $\arcsin x_2$ is geodesically
$1$-Lipschitz and its covariance with $x_2$ under the uniform law is
$\frac8{9\pi}\approx0.283>\frac14$. A proof therefore has to use that the
chordal distance between two points is shorter than their geodesic distance,
that is, it has to see the sphere from the ball it bounds. The proof below
does exactly this: it extends a chordally Lipschitz function to the ball and
integrates by parts there.} The proof has four steps. A Lipschitz function
on $S^3$ extends to the unit ball $B\subset\R^4$, and Green's formula in $B$
bounds the covariance by a negative Sobolev norm of the density
(Lemma~\ref{q-lem:harmonic}). This norm splits into a zonal and a transverse
part, both explicit series in modified Bessel functions
(Lemma~\ref{q-lem:spectral}). The transverse part is at most $\frac14$ because a
certain power series has nonnegative coefficients
(Proposition~\ref{q-prop:transverse}), and the zonal part is at most $\frac14$
by a Riccati comparison (Proposition~\ref{q-prop:zonal}).

\subsection{Harmonic extension}

Let $\sigma$ be the normalised surface measure of $S^3$ and $H_k$ the space
of spherical harmonics of degree $k$, the restrictions to $S^3$ of harmonic
homogeneous polynomials of degree $k$ on $\R^4$. The spaces $H_k$ are
orthogonal in $L^2(\sigma)$ and span it; we write $u_k$ for the component of
$u$ in $H_k$, and for $u$ with $\int u\,d\sigma=0$ we put
\begin{equation}\label{q-eq:Qnorm}
\mathcal Q(u)=\sum_{k\ge1}\frac1k\,\|u_k\|_{L^2(\sigma)}^2 .
\end{equation}
This is $\ip u{\Lambda^{-1}u}$ for the Dirichlet-to-Neumann operator
$\Lambda$ of $B$, which acts on $H_k$ as multiplication by $k$.

\begin{lemma}\label{q-lem:harmonic}
Let $u$ be a real-analytic function on $S^3$ with $\int u\,d\sigma=0$ and let
$g$ be $1$-Lipschitz for the chordal metric. Then
\[
\int_{S^3}g\,u\,d\sigma\le\tfrac12\,\mathcal Q(u)^{1/2}.
\]
\end{lemma}

\begin{proof}
The chordal metric is the Euclidean metric of $\R^4$ restricted to $S^3$,
so McShane's extension $G(y)=\inf_{x\in S^3}\bigl(g(x)+|x-y|\bigr)$
is $1$-Lipschitz on $\R^4$ and equals $g$ on $S^3$~\cite{McS34}; by
Rademacher's theorem $|\nabla G|\le1$ almost everywhere. Let
$\psi=\sum_{k\ge1}k^{-1}r^ku_k(\omega)$ in polar coordinates $y=r\omega$. Each
term is a harmonic polynomial, the series converges with all derivatives on
the closed ball because $u$ is real-analytic,\footnote{For real-analytic
$u$ the norms $\|u_k\|$ decay geometrically in $k$, and the supremum of a
function in $H_k$ is at most $(\dim H_k)^{1/2}=k+1$ times its $L^2(\sigma)$
norm, so the series for $\psi$ and for each of its derivatives converge
uniformly on $\bar B$.} and $\partial_r\psi=u$ on $S^3$. Green's formula for
the Lipschitz function $G$ and the smooth harmonic function $\psi$ reads
$\int_{S^3}G\,\partial_r\psi\,dS=\int_B\nabla G\cdot\nabla\psi\,dy$. With
$|S^3|=2\pi^2$ and $|B|=\pi^2/2$ the Cauchy--Schwarz inequality gives
\[
\int g\,u\,d\sigma=\frac1{2\pi^2}\int_B\nabla G\cdot\nabla\psi\,dy\le
\frac{|B|^{1/2}}{2\pi^2}\Bigl(\int_B|\nabla\psi|^2dy\Bigr)^{1/2}.
\]
Green's formula once more gives $\int_B|\nabla\psi|^2=\int_{S^3}\psi\,
\partial_r\psi\,dS=2\pi^2\sum_kk^{-1}\|u_k\|^2=2\pi^2\mathcal Q(u)$, and the
right side becomes $\frac12\mathcal Q(u)^{1/2}$.
\end{proof}

The lemma is a form of Thomson's principle. By Kantorovich--Rubinstein
duality, $\sup_g\int gu\,d\sigma$ is the least cost of a flow in $\R^4$ that
carries the positive part of $u\,d\sigma$ to its negative part, the cost
being the total length travelled by the mass.\footnote{This is the
Beckmann formulation of the transport problem with cost $|x-y|$: the
optimal cost equals the least $\int|V|$ over vector measures $V$ on $\R^4$
with divergence $u\,d\sigma$. Restricting the flow to the closed ball does
not change the infimum, since projecting onto $\bar B$ shortens paths. The
gradient $\nabla\psi$ on $B$ is one admissible flow. It minimises the energy
$\int|V|^2$ rather than the cost $\int|V|$, and the Cauchy--Schwarz inequality
converts one into the other at the price of the factor $|B|^{1/2}$.} The
harmonic field $\nabla\psi$ is one such flow, through the interior of the
ball, and the lemma computes its cost. At $c=0$ the flow is optimal: for
$u=\ip hx$ one has $\psi=\ip hy$, the field $\nabla\psi=h$ is constant,
the Cauchy--Schwarz inequality is an equality, and $\mathcal Q(u)=\|u\|^2=
\frac14$.

\subsection{Spectral decomposition}

Fix $c=\kappa e_1$ with $\kappa>0$ and write $h=\cos\varphi\,e_1+\sin\varphi
\,e_2$, which is no loss of generality by rotation invariance. Let
$\rho=d\nu_c/d\sigma=e^{\kappa x_1}/Z(\kappa)$, $Z(\kappa)=\int e^{\kappa x_1}
d\sigma=2I_1(\kappa)/\kappa$, and
\[
u=\bigl(\ip hx-\E_{\nu_c}\ip hx\bigr)\rho ,
\]
so that $\Cov_{\nu_c}(g,\ip hx)=\int gu\,d\sigma$ and $\int u\,d\sigma=0$.
Let $U_n$ be the Chebyshev polynomials of the second kind and put
\begin{equation}\label{q-eq:dn}
d_n(\kappa)=\frac{(n+1)\,I_{n+1}(\kappa)}{I_1(\kappa)},\qquad n\ge0 .
\end{equation}

\begin{lemma}\label{q-lem:spectral}
With this notation
\[
\mathcal Q(u)=\cos^2\varphi\,\mathcal Q_z(\kappa)+\sin^2\varphi\,
\mathcal Q_x(\kappa),
\]
where
\[
\mathcal Q_z=\sum_{n\ge1}\frac{d_n'(\kappa)^2}n,\qquad
\mathcal Q_x=\frac1{3\kappa^2}\sum_{n\ge1}(n+2)\,d_n(\kappa)^2 .
\]
\end{lemma}

\begin{proof}
The functions $U_n(x_1)$, $n\ge0$, are the zonal harmonics: $U_n(x_1)\in
H_n$, and they are orthonormal in $L^2(\sigma)$ (Appendix~\ref{app:bessel}).
The expansion $e^{\kappa t}=\frac2\kappa\sum_n(n+1)I_{n+1}(\kappa)U_n(t)$ of
the same appendix gives $\rho=\sum_nd_n(\kappa)U_n(x_1)$, with $d_0=1$.

Write $u=\cos\varphi\,u_z+\sin\varphi\,u_x$ with $u_z=(x_1-A)\rho$ and
$u_x=x_2\rho$; here $\E_{\nu_c}x_1=A$ and $\E_{\nu_c}x_2=0$. The reflection
$x_2\mapsto-x_2$ maps each $H_k$ to itself, fixes $u_z$ and reverses $u_x$,
so the components of $u_z$ and $u_x$ in each $H_k$ are orthogonal and the
cross term in $\mathcal Q(u)$ vanishes.

Since $A=Z'/Z$, we have $u_z=\partial_\kappa\rho=\sum_nd_n'(\kappa)U_n(x_1)$,
and the component of $u_z$ in $H_n$ is $d_n'U_n(x_1)$, of norm $|d_n'|$. This
gives $\mathcal Q_z$.

For $u_x$, let $y(t)=\cos t\,e_1+\sin t\,e_2$. The law $\nu_{\kappa y(t)}$ has
density $\rho_t=e^{\kappa\ip{y(t)}x}/Z(\kappa)=\sum_nd_n(\kappa)U_n(\ip{y(t)}x)$,
and $\partial_t\rho_t|_{t=0}=\kappa x_2\rho$. The function
$U_n(\ip{y(t)}x)$ lies in $H_n$ for every $t$, hence so does its derivative
$x_2U_n'(x_1)$ at $t=0$, and the component of $u_x$ in $H_n$ is
$\kappa^{-1}d_nx_2U_n'(x_1)$. Its norm follows from the eigenvalue
$n(n+2)$ of the Laplacian of $S^3$ on $H_n$. For $f=U_n(x_1)$,
\[
\begin{aligned}
n(n+2)&=n(n+2)\|f\|^2=\int|\nabla_{S^3}f|^2d\sigma\\
&=\int U_n'(x_1)^2(1-x_1^2)\,d\sigma ,
\end{aligned}
\]
since the tangential gradient of $x_1$ has squared length $1-x_1^2$. Given
$x_1$, the point $(x_2,x_3,x_4)$ is uniform on the sphere of radius
$(1-x_1^2)^{1/2}$, so $\E[x_2^2\mid x_1]=\frac13(1-x_1^2)$ and
$\|x_2U_n'(x_1)\|^2=\frac13n(n+2)$. Summing $n^{-1}\kappa^{-2}d_n^2\cdot\frac13
n(n+2)$ over $n\ge1$ gives $\mathcal Q_x$.
\end{proof}

By Lemmas~\ref{q-lem:harmonic} and~\ref{q-lem:spectral},
\begin{equation}\label{q-eq:Lbyq}
L(\kappa,\varphi)\le\tfrac12\max\bigl(\mathcal Q_z(\kappa),\mathcal Q_x(
\kappa)\bigr)^{1/2},
\end{equation}
and Theorem~\ref{q-thm:quarter} follows once both parts are at most
$\frac14$. Both are $\frac14$ at $\kappa=0$, by continuity from the values
$d_1\sim\kappa/2$, $d_1'\to\frac12$ and $d_n=O(\kappa^n)$.

\subsection{Three Bessel sums}

The series of Lemma~\ref{q-lem:spectral} reduce to closed forms. Write $I_j$
for $I_j(\kappa)$.

\begin{lemma}\label{q-lem:besselsums}
For every $\kappa>0$,
\begin{align*}
\sum_{j\ge1}j^2I_j^2&=\frac\kappa4\,I_1(2\kappa),\qquad
\sum_{j\ge1}j^3I_j^2=\frac{\kappa^2}4\bigl(I_0^2+I_1^2\bigr),\\
I_1(2\kappa)&=2\sum_{j\ge1}I_{j-1}I_j .
\end{align*}
\end{lemma}

The first and third identities follow from Parseval's formula for
$e^{\kappa\cos\theta}=\sum_{j\in\Z}I_je^{ij\theta}$, and the second from the
recurrences of $I_j$ by telescoping; Appendix~\ref{app:bessel} gives the
proofs.

\subsection{The transverse part}

\begin{proposition}\label{q-prop:transverse}
$\mathcal Q_x(\kappa)\le\frac14$ for every $\kappa\ge0$.
\end{proposition}

\begin{proof}
By~\eqref{q-eq:dn}, $\mathcal Q_x=(3\kappa^2I_1^2)^{-1}\sum_{j\ge2}j^2(j+1)
I_j^2$, and the sum equals $\sum_{j\ge1}(j^3+j^2)I_j^2-2I_1^2$. By
Lemma~\ref{q-lem:besselsums}, $\mathcal Q_x\le\frac14$ is equivalent to
\begin{equation}\label{q-eq:Dfunction}
\mathcal D(\kappa):=(8+2\kappa^2)I_1^2-\kappa^2I_0^2-\kappa I_1(2\kappa)\ge0 .
\end{equation}
Each term is an entire function of $\kappa$ that is even after the
factor $\kappa^2$ is removed, so $\mathcal D(\kappa)=\sum_{n\ge0}\mathcal D_n
\kappa^{2n}$. Lemma~\ref{q-lem:Dcoef} of Appendix~\ref{app:bessel} computes the
coefficients: $\mathcal D_0=\mathcal D_1=0$, and for $n=m+1\ge2$
\[
\mathcal D_n=\frac{N_m}{4^m\,m!\,(m+1)!\,(m+1)(m+2)},
\]
with
\[
\begin{aligned}
N_m={}&\binom{2m}m\bigl(4(2m+1)+(m-1)(m+1)(m+2)\bigr)\\
&-4^m(m+1)(m+2).
\end{aligned}
\]
The numerator $N_m$ vanishes for $m=0,1,2$ and is positive for $m\ge3$
(Lemma~\ref{q-lem:Dcoef}). So every coefficient of $\mathcal D$ is nonnegative
and $\mathcal D\ge0$.
\end{proof}

The first nonzero coefficient is $\mathcal D_4=\frac1{2304}$, so
$\frac14-\mathcal Q_x=\mathcal D/(12\kappa^2I_1^2)$ is of order $\kappa^4$ at $0$: the transverse part
leaves the value $\frac14$ very slowly, which is why no estimate that loses a
constant can prove the proposition.

\subsection{The zonal part}

Let $A=I_2/I_1$ as before, so that $d_1=2A$ and, by
Lemma~\ref{q-lem:moments}(i), $A'=1-A^2-3A/\kappa$.

\begin{proposition}\label{q-prop:zonal}
For $0<\kappa\le\sqrt{88}/3$,
\[
\mathcal Q_z(\kappa)\le\frac14+4A'^2+\frac{A^2}4-\frac A{2\kappa}-
\frac{2A^2}{\kappa^2}<\frac14 .
\]
\end{proposition}

\begin{proof}
\emph{The higher modes.} With $r_\nu=I_{\nu+1}/I_\nu$ the recurrence
$I_\nu'=I_{\nu+1}+\frac\nu\kappa I_\nu$ gives
\[
\frac{d_n'}{d_n}=\frac{I_{n+1}'}{I_{n+1}}-\frac{I_1'}{I_1}=\frac n\kappa+
r_{n+1}-r_1 .
\]
By Lemma~\ref{q-lem:ratio} of Appendix~\ref{app:bessel}, $r_{n+1}\le r_1$, and
$r_1=A\le\kappa/4$ by Lemma~\ref{q-lem:moments}(iii). Hence $-n/\kappa\le
n/\kappa-\kappa/4\le d_n'/d_n\le n/\kappa$ for $n\ge2$ and $\kappa^2\le16$, so
$d_n'^2\le n^2d_n^2/\kappa^2$. With $d_1'=2A'$,
\[
\mathcal Q_z\le4A'^2+\frac1{\kappa^2}\sum_{n\ge2}n\,d_n^2=4A'^2+\frac{S_3-
S_2-4I_2^2}{\kappa^2I_1^2},
\]
where $S_2=\sum_{j\ge1}j^2I_j^2$ and $S_3=\sum_{j\ge1}j^3I_j^2$; the
second form uses $n\,d_n^2I_1^2=(j-1)j^2I_j^2$ with $j=n+1$.

\emph{The closed form.} The recurrences $I_0-I_2=\frac2\kappa I_1$ and
$I_1-I_3=\frac4\kappa I_2$ give $I_0/I_1=2/\kappa+A$ and $I_2I_3/I_1^2=A-
4A^2/\kappa$. By Lemma~\ref{q-lem:besselsums},
$S_3/(\kappa^2I_1^2)=\frac14(2/\kappa+A)^2+\frac14$, and, keeping three
terms of the third identity,
\[
\frac{S_2}{\kappa^2I_1^2}\ge\frac{I_0I_1+I_1I_2+I_2I_3}{2\kappa I_1^2}=
\frac1{2\kappa}\Bigl(\frac2\kappa+3A-\frac{4A^2}\kappa\Bigr).
\]
Collecting terms, $\mathcal Q_z\le\frac14+4A'^2+T(A)$ with $T(a)=\frac{a^2}4-
\frac a{2\kappa}-\frac{2a^2}{\kappa^2}$, which is the first inequality.

\emph{The barrier.} Let $s=\sqrt{\kappa^2+25/4}$ and $A_\flat=\kappa/(\frac32
+s)$. By Lemma~\ref{q-lem:moments}(iv), $A_\flat\le A\le\kappa/4$. The function
$a\mapsto1-a^2-3a/\kappa$ decreases on $a\ge0$, and $A'\ge0$ because $A'=
\Var x_1$, so $0\le A'\le\alpha:=1-A_\flat^2-3A_\flat/\kappa$. For $\kappa^2\le
12$ the quadratic $T$ decreases on $[0,\kappa/4]$, since
\[
T(a)-T(a')=(a'-a)\,\frac{2\kappa-(a+a')(\kappa^2-8)}{4\kappa^2}
\]
and $(a+a')(\kappa^2-8)\le\frac\kappa2(\kappa^2-8)\le2\kappa$ there. So
$\mathcal Q_z\le\frac14+4\alpha^2+T(A_\flat)$. With $\kappa^2=s^2-\frac{25}4$
and $A_\flat/\kappa=2/(2s+3)$ both terms are rational in $s$:
$\alpha=16/(2s+3)^2$, and
\begin{equation}\label{q-eq:zonalfactor}
\begin{aligned}
4\alpha^2+T(A_\flat)&=\frac{(2s-5)\,p(s)}{4(2s+3)^4},\\
p(s)&=8s^3+28s^2-98s-695 .
\end{aligned}
\end{equation}
For $0<\kappa\le\sqrt{88}/3$ we have $\frac52<s\le\sqrt{577}/6<4.004$. On
$s\ge\frac52$ the cubic $p$ increases, since $p'(s)=24s^2+56s-98>0$, and
$p(4.004)<-120$. So the right side of~\eqref{q-eq:zonalfactor} is negative.
\end{proof}

\subsection{Proof of Theorem~\ref{q-thm:quarter}}

At $c=0$ the theorem is Lemma~\ref{q-lem:rate}(i), and for $|c|\ge\sqrt{88}/3$
it is Lemma~\ref{q-lem:rate}(iii). For $0<|c|<\sqrt{88}/3$,
Propositions~\ref{q-prop:transverse} and~\ref{q-prop:zonal} give $\mathcal Q_x,
\mathcal Q_z\le\frac14$, and~\eqref{q-eq:Lbyq} gives $L\le\frac14$. \qed

\section{Computations for the single-link law}\label{app:vmfcomp}

\subsection{Barta's inequality}

Let $\rho(\theta)=\sin^2\theta\,e^{\kappa\cos\theta}$ on $(0,\pi)$, let $V$
be a continuous potential, and let
\[
T=-\rho^{-1}\partial_\theta\,\rho\,\partial_\theta+V .
\] If $\psi>0$ is smooth on $(0,\pi)$ with
$\rho\psi^2=O(\sin^4\theta)$ at the end points and $T\psi\ge\lambda_0\psi$,
then
\[
\int(|h'|^2+Vh^2)\rho\,d\theta\ge\lambda_0\int h^2\rho\,d\theta
\]
for every smooth $h$ vanishing to first order at $0$ and $\pi$. Indeed, writing
$h=\psi u$ and integrating by parts, the boundary terms $\rho\psi\psi'u^2$
vanish and
\[
\int(|h'|^2+Vh^2)\rho=\int\rho\psi^2|u'|^2+\int\frac{T\psi}\psi\,h^2\rho
\ \ge\ \lambda_0\int h^2\rho .
\]
This is the inequality of Barta~\cite{Bar37} in the form of a ground state
transformation.

\subsection{The computations of Lemma~\ref{q-lem:vmf}}

The generator of the reversible diffusion of $\nu_b$ on $S^3$ is
$L=\Delta_{S^3}+\kappa\nabla x_1\cdot\nabla$. In the polar angle $\theta$
from $e_1$ the round metric is $d\theta^2+\sin^2\theta\,g_{S^2}$, so
$\Delta_{S^3}=\partial_\theta^2+2\cot\theta\,\partial_\theta+\sin^{-2}\theta\,
\Delta_{S^2}$, and $\nabla x_1\cdot\nabla=-\sin\theta\,\partial_\theta$. On
$h(\theta)Y_\ell$ with a spherical harmonic $Y_\ell$ of degree $\ell$ on $S^2$
the operator acts as $L_\ell=\partial_\theta^2+b\,\partial_\theta-\ell(\ell+1)
\sin^{-2}\theta$, $b=2\cot\theta-\kappa\sin\theta=\rho'/\rho$, so
$-L_\ell=T$ with $V=\ell(\ell+1)\sin^{-2}\theta$.

\emph{Degree $\ell\ge1$.} Take $\psi=\sin\theta\,e^{a\kappa\cos\theta}$. Then
$\psi'/\psi=\cot\theta-a\kappa\sin\theta$ and
$\psi''/\psi=(\psi'/\psi)^2+(\psi'/\psi)'$, and a short computation gives
\[
\frac{-L_1\psi}\psi=3+(1+5a)\kappa\cos\theta-a(1+a)\kappa^2\sin^2\theta .
\]
For $a=-\frac15$ this is $3+\frac4{25}\kappa^2\sin^2\theta\ge3$. Since
$V=\ell(\ell+1)\sin^{-2}\theta\ge2\sin^{-2}\theta$ for $\ell\ge1$, Barta's
inequality gives $-L_\ell\ge3$ on every sector with $\ell\ge1$.

\emph{Degree $\ell=0$.} Let $g(\theta)$ be a zonal eigenfunction,
$-L_0g=\lambda g$, $g$ not constant, so that $g'(0)=g'(\pi)=0$. Differentiating
$g''+bg'=-\lambda g$ gives, for $h=g'$,
\[
-\bigl(h''+bh'\bigr)-b'h=\lambda h,\qquad -b'=\frac2{\sin^2\theta}+\kappa
\cos\theta,
\]
so $h$ is an eigenfunction of $T$ with $V=2\sin^{-2}\theta+\kappa\cos\theta$,
with eigenvalue $\lambda$, and $h\not\equiv0$ vanishes at both ends. With the
same $\psi$,
\[
\frac{T\psi}\psi=3+(2+5a)\kappa\cos\theta-a(1+a)\kappa^2\sin^2\theta,
\]
which for $a=-\frac25$ is $3+\frac6{25}\kappa^2\sin^2\theta\ge3$. Barta's
inequality applied to $h$ gives $\lambda\ge3$. Together with the case
$\ell\ge1$ every nonzero eigenvalue of $-L$ is at least $3$, which is
Lemma~\ref{q-lem:vmf}; the spectrum is discrete because $S^3$ is compact and
the drift is smooth.

\subsection{Moments}

The density of $t=x_1$ under $\nu_b$ is proportional to $(1-t^2)^{1/2}e^{
\kappa t}$. For every smooth $\phi$ on $[-1,1]$,
\[
\frac d{dt}\Bigl[(1-t^2)^{3/2}e^{\kappa t}\Bigr]=(1-t^2)^{1/2}e^{\kappa t}
\bigl(\kappa(1-t^2)-3t\bigr),
\]
and integration by parts gives $\E[\phi'(t)(1-t^2)]=\E\bigl[\phi(t)\bigl(3t-
\kappa(1-t^2)\bigr)\bigr]$. With $\phi=1$ this is $\kappa\E(1-x_1^2)=3\E x_1$,
the identity of Lemma~\ref{q-lem:moments}(i). With $\phi=t^k$ it gives the
recursion
\[
m_{k+2}=m_k-\frac{k+3}\kappa\,m_{k+1}+\frac k\kappa\,m_{k-1},\qquad m_k=\E
x_1^k,
\]
from $m_0=1$ and $m_1=A$; all polynomial moments of $\nu_b$ are rational in
$\kappa$ and $A(\kappa)$.\footnote{For instance $m_2=1-3A/\kappa$,
$m_3=A-3/\kappa+12A/\kappa^2$ and $m_4=m_2-5m_3/\kappa+2A/\kappa$. The joint moments
with $x_2,x_3,x_4$ follow from exchangeability:
$\E[\phi(x_1)x_2^2]=\frac13\E[\phi(x_1)(1-x_1^2)]$.}

\subsection{The Riccati barriers}

By Lemma~\ref{q-lem:moments}(i), $A$ solves $A'=\mathcal F(\kappa,A):=1-A^2-
3A/\kappa$ on $(0,\infty)$, and $A(\kappa)=\frac\kappa4-\frac{\kappa^3}{96}+
O(\kappa^5)$ from the series of $I_1$ and $I_2$. Let $s=\sqrt{\kappa^2+4}$,
$u=\sqrt{\kappa^2+9}$, $\phi_-=\kappa/(2+s)$ and $\phi_+=\kappa/(1+u)$. Direct
differentiation gives
\[
\begin{aligned}
\phi_-'-\mathcal F(\kappa,\phi_-)&=-\frac{\kappa^2}{s(s+2)^2}\le0,\\
\phi_+'-\mathcal F(\kappa,\phi_+)&=\frac{(u-3)^2}{u(1+u)^2}\ge0,
\end{aligned}
\]
and $\phi_\pm=\frac\kappa4+O(\kappa^3)$.\footnote{For the first identity write
$\phi_-=(s-2)/\kappa$, which follows from $s^2-4=\kappa^2$; then
$\phi_-'=(\kappa^2/s-s+2)/\kappa^2$ and $1-\phi_-^2-3\phi_-/\kappa=
(\kappa^2-(s-2)^2-3(s-2))/\kappa^2$, and the difference simplifies with
$s^2=\kappa^2+4$. The second is the same computation with
$\phi_+=\kappa(u-1)/(u^2-1)=\kappa(u-1)/(\kappa^2+8)$ in place of $\phi_-$
and $u^2=\kappa^2+9$ in place of $s^2=\kappa^2+4$. After clearing the denominator $\kappa^2(1+u)^2$ the
numerator becomes $\kappa^2(u-3)^2/u$, which is the stated residual.} The comparison is singular at $0$
because of the term $3A/\kappa$, and we carry it out with an integrating
factor. Let $D=A-\phi_-$. Then
\[
\begin{aligned}
D'&=\mathcal F(\kappa,A)-\mathcal F(\kappa,\phi_-)-\bigl(\phi_-'-\mathcal F(
\kappa,\phi_-)\bigr)\\
&=-\Bigl(A+\phi_-+\frac3\kappa\Bigr)D+R,
\end{aligned}
\]
with $R=\kappa^2/(s(s+2)^2)\ge0$. Put $\mu(\kappa)=\kappa^3\exp\int_0^\kappa
(A+\phi_-)$. Then $(\mu D)'=\mu R\ge0$, and $\mu D=O(\kappa^6)\to0$ as
$\kappa\to0$, so $\mu D\ge0$ and $A\ge\phi_-$. The same argument with
$D=\phi_+-A$ and $R=(u-3)^2/(u(1+u)^2)$ gives $A\le\phi_+$. This is
Lemma~\ref{q-lem:moments}(ii).

For (iv) let $s=\sqrt{\kappa^2+25/4}$ and $\phi_\flat=\kappa/(\frac32+s)$.
Since $s^2-\frac94=\kappa^2+4$, the same differentiation gives
\[
\phi_\flat'-\mathcal F(\kappa,\phi_\flat)=-\frac{5\,(s-\frac52)}{2\,s\,
(\frac32+s)^2}\le0,
\]
so $\phi_\flat$ is a subsolution, and $\phi_\flat=\frac\kappa4-\frac{\kappa^3}
{80}+O(\kappa^5)$.\footnote{With $\phi_\flat=\kappa(s-\frac32)/(\kappa^2+4)$ one
has $\phi_\flat'=(\frac32 s+\frac{25}4)/(s(\frac32+s)^2)$, using $ds/d\kappa=
\kappa/s$; and $\mathcal F(\kappa,\phi_\flat)=1-\phi_\flat^2-3/(\frac32+s)$.
Clearing the denominator $s(\frac32+s)^2$ and replacing $\kappa^2$ by
$s^2-\frac{25}4$ leaves $-\frac52 s+\frac{25}4$ in the numerator, which is the
stated residual. The expansion follows from $s=\frac52+\frac{\kappa^2}5+
O(\kappa^4)$.} Hence $A-\phi_\flat=\frac{\kappa^3}{480}+O(\kappa^5)$, and the
integrating-factor argument above, with $D=A-\phi_\flat$, $R=\frac{5(s-5/2)}
{2s(3/2+s)^2}\ge0$ and $\mu=\kappa^3\exp\int_0^\kappa(A+\phi_\flat)$, gives
$\mu D=O(\kappa^6)$ at $0$, $(\mu D)'=\mu R\ge0$, and so $A\ge\phi_\flat$. Since
$\frac32+\sqrt{\kappa^2+25/4}<2+\sqrt{\kappa^2+4}$ for $\kappa>0$, this
improves the lower bound of (ii).

\section{Bessel functions}\label{app:bessel}

This appendix proves the auxiliary statements used in Appendix~\ref{app:sharp}
for Theorem~\ref{q-thm:quarter}. Throughout, $I_j=I_j(\kappa)$ with $\kappa>0$,
and $I_{-j}=I_j$ for integers $j$. We use the series
\[
I_\nu(\kappa)=\sum_{i\ge0}\frac{(\kappa/2)^{2i+\nu}}{i!\,(i+\nu)!},
\]
the integral $I_j(\kappa)=\pi^{-1}\int_0^\pi e^{\kappa\cos\theta}\cos
j\theta\,d\theta$, the Fourier series $e^{\kappa\cos\theta}=\sum_{j\in\Z}
I_je^{ij\theta}$ and the recurrences
\begin{equation}\label{q-eq:besselrec}
I_{j-1}-I_{j+1}=\frac{2j}\kappa\,I_j,\quad I_j'=I_{j+1}+\frac j\kappa\,I_j ,
\end{equation}
all of which are in Watson's treatise~\cite{Wat44}, \S\S3.7, 3.71,
2.22. All series below converge absolutely, because $0<I_j\le(\kappa/2)^j
e^\kappa/j!$.

\subsection{Zonal harmonics}

Under $\sigma$ the coordinate $x_1$ has the density $\frac2\pi(1-t^2)^{1/2}$
on $[-1,1]$, the area of the two-sphere $\{x_1=t\}$ being proportional to
$1-t^2$ and its normal speed to $(1-t^2)^{-1/2}$. The Chebyshev polynomials
$U_n(\cos\theta)=\sin((n+1)\theta)/\sin\theta$ satisfy
\[
\int U_nU_m\,d\sigma=\frac2\pi\int_0^\pi\sin((n+1)\theta)\sin((m+1)\theta)
\,d\theta=\delta_{nm},
\]
and $U_n=C_n^{(1)}$ is the Gegenbauer polynomial of index $\frac{4-2}2=1$, so
$U_n(\ip yx)$ is the zonal harmonic of degree $n$ on $S^3$ with pole $y$:
$|x|^nU_n(\ip yx/|x|)$ is a harmonic polynomial on $\R^4$~\cite{SW71},
Ch.~IV, \S2.

\begin{lemma}\label{q-lem:chebexp}
$e^{\kappa t}=\frac2\kappa\sum_{n\ge0}(n+1)I_{n+1}(\kappa)\,U_n(t)$ in
$L^2\bigl(\frac2\pi(1-t^2)^{1/2}dt\bigr)$, and uniformly on $[-1,1]$.
\end{lemma}

\begin{proof}
With $t=\cos\theta$ and $2\sin\theta\sin((n+1)\theta)=\cos n\theta-\cos(
n+2)\theta$, the $n$-th coefficient is
\[
\begin{aligned}
\frac2\pi\int_0^\pi e^{\kappa\cos\theta}\sin((n+1)\theta)\sin\theta\,d\theta
&=I_n-I_{n+2}\\
&=\frac{2(n+1)}\kappa I_{n+1},
\end{aligned}
\]
by~\eqref{q-eq:besselrec}. Since $|U_n|\le n+1$ and $I_{n+1}$ decays
factorially, the series converges uniformly.
\end{proof}

\subsection{Proof of Lemma~\ref{q-lem:besselsums}}

Let $F(\theta)=e^{\kappa\cos\theta}=\sum_jI_je^{ij\theta}$. Then
\[
F'(\theta)=-\kappa\sin\theta\,F(\theta)=\sum_jijI_je^{ij\theta},
\]
and Parseval's formula gives
\[
\begin{aligned}
\sum_{j\in\Z}j^2I_j^2&=\frac{\kappa^2}{2\pi}\int_0^{2\pi}\sin^2\theta\,
e^{2\kappa\cos\theta}d\theta\\
&=\frac{\kappa^2}2\bigl(I_0(2\kappa)-I_2(2\kappa)\bigr)=\frac\kappa2I_1(2\kappa),
\end{aligned}
\]
the last step by~\eqref{q-eq:besselrec} at the argument $2\kappa$. Halving gives
the first identity. The coefficient of $e^{i\theta}$ in $F^2=e^{2\kappa\cos
\theta}$ is $I_1(2\kappa)=\sum_{j\in\Z}I_jI_{1-j}$, and the terms with $j\le0$
repeat those with $j\ge1$; this is the third identity.

For the second, $jI_j=\frac\kappa2(I_{j-1}-I_{j+1})$ by~\eqref{q-eq:besselrec}, so
\[
\sum_{j\ge1}j^3I_j^2=\frac{\kappa^2}4\sum_{j\ge1}j\bigl(I_{j-1}^2+I_{j+1}^2-
2I_{j-1}I_{j+1}\bigr).
\]
Shifting indices, $\sum_{j\ge1}j(I_{j-1}^2+I_{j+1}^2)=I_0^2+\sum_{m\ge1}2m
I_m^2$, and $\sum_{m\ge1}2mI_m^2=\kappa\sum_{m\ge1}(I_{m-1}I_m-I_mI_{m+1})=
\kappa I_0I_1$ by telescoping. For the mixed term write $j=\frac12((j-1)+(j+1))$
and apply~\eqref{q-eq:besselrec} to $(j-1)I_{j-1}$ and to $(j+1)I_{j+1}$,
using $I_{-1}=I_1$ at $j=1$:
\[
\begin{aligned}
jI_{j-1}I_{j+1}=\frac\kappa4\bigl[&(I_{j-1}I_j-I_jI_{j+1})\\
&+(I_{j-2}I_{j+1}-I_{j-1}I_{j+2})\bigr].
\end{aligned}
\]
Both brackets telescope, to $I_0I_1$ and to $I_{-1}I_2=I_1I_2$, so
$\sum_{j\ge1}jI_{j-1}I_{j+1}=\frac\kappa4(I_0I_1+I_1I_2)$. Altogether
\[
\sum_{j\ge1}j^3I_j^2=\frac{\kappa^2}4\Bigl(I_0^2+\frac\kappa2I_1(I_0-I_2)
\Bigr)=\frac{\kappa^2}4\bigl(I_0^2+I_1^2\bigr). \qquad\qed
\]

\subsection{\texorpdfstring{The coefficients of $\mathcal D$}{The coefficients of D}}

\begin{lemma}\label{q-lem:Dcoef}
Write $\mathcal D(\kappa)=\sum_{n\ge0}\mathcal D_n\kappa^{2n}$ for the function
of~\eqref{q-eq:Dfunction}. Then $\mathcal D_0=\mathcal D_1=0$, and for $m\ge1$
\[
\mathcal D_{m+1}=\frac{N_m}{4^m\,m!\,(m+1)!\,(m+1)(m+2)},
\]
with $N_m=\binom{2m}m\bigl(4(2m+1)+(m-1)(m+1)(m+2)\bigr)-4^m(m+1)(m+2)$.
Moreover $N_m=0$ for $m\le2$ and $N_m>0$ for $m\ge3$.
\end{lemma}

\begin{proof}
\emph{The coefficients.} Multiplying the series of $I_0$ and $I_1$ and
collecting powers,
\[
\begin{gathered}
I_0^2=\sum_{m\ge0}\alpha_m\kappa^{2m},\qquad I_1^2=\sum_{m\ge0}\beta_m
\kappa^{2m+2},\\
\kappa I_1(2\kappa)=\sum_{m\ge0}\frac{\kappa^{2m+2}}{m!\,(m+1)!},
\end{gathered}
\]
where
\[
\begin{aligned}
\alpha_m&=\frac1{4^m}\sum_{i=0}^m\frac1{i!^2(m-i)!^2},\\
\beta_m&=\frac1{4^{m+1}}\sum_{i=0}^m\frac1{i!\,(i+1)!\,(m-i)!\,(m-i+1)!}.
\end{aligned}
\]
By Vandermonde's identity, $\sum_i\binom mi^2=\binom{2m}m$ and
$\sum_i\binom mi\binom{m+2}{i+1}=\binom{2m+2}{m+1}$, so
\[
\alpha_m=\frac{\binom{2m}m}{4^m\,m!^2},\qquad\beta_m=\frac{\binom{2m+2}{m+1}}
{4^{m+1}m!\,(m+2)!}.
\]
The coefficient of $\kappa^{2m+2}$ in $\mathcal D$ is $\mathcal D_{m+1}=8\beta_m
+2\beta_{m-1}-\alpha_m-1/(m!(m+1)!)$, with $\beta_{-1}=0$; for $m=0$ it is
$\frac84-1-1=0$, and $\mathcal D_0=0$ because every term of $\mathcal D$ is
$O(\kappa^2)$. For $m\ge1$ put $\Delta=4^m\,m!\,(m+1)!\,(m+1)(m+2)$ and
$b=\binom{2m}m$. With $\binom{2m+2}{m+1}=\frac{2(2m+1)}{m+1}b$,
\[
\begin{aligned}
8\beta_m&=\frac{4(2m+1)\,b}\Delta,\qquad\alpha_m=\frac{(m+1)^2(m+2)\,b}\Delta,\\
2\beta_{m-1}&=\frac{2m(m+1)(m+2)\,b}\Delta,\\
\frac1{m!(m+1)!}&=\frac{4^m(m+1)(m+2)}\Delta,
\end{aligned}
\]
and $2m-(m+1)=m-1$ gives $\mathcal D_{m+1}=N_m/\Delta$.

\emph{The sign.} Directly, $N_0=N_1=N_2=0$ ($2-2$, $24-24$, $192-192$),
$N_3=80$, $N_4=1140$ and $N_5=10416$. For $m\ge6$ we first show
$16^m\le4m\binom{2m}m^2$ for $m\ge1$ by induction: it is an equality at
$m=1$, and $(m+1)\binom{2m+2}{m+1}=2(2m+1)\binom{2m}m$ gives
\[
\begin{aligned}
4(m+1)\binom{2m+2}{m+1}^2&=\frac{16(2m+1)^2}{m+1}\binom{2m}m^2\\
&\ge\frac{16(2m+1)^2}{4m(m+1)}16^m\ge16^{m+1}.
\end{aligned}
\]
Since $(m-1)^2\ge4m$ for $m\ge6$, it follows that $\binom{2m}m^2(m-1)^2\ge
16^m$, that is $\binom{2m}m(m-1)\ge4^m$, and
\[
\begin{aligned}
N_m={}&\Bigl(\binom{2m}m(m-1)-4^m\Bigr)(m+1)(m+2)\\
&+4(2m+1)\binom{2m}m>0 .
\end{aligned}
\]
\end{proof}

\subsection{Monotonicity of Bessel ratios}

\begin{lemma}\label{q-lem:ratio}
For $n\ge1$ and $\kappa>0$, $I_{n+2}(\kappa)/I_{n+1}(\kappa)\le I_2(\kappa)/
I_1(\kappa)$.
\end{lemma}

\begin{proof}
We use a lemma of Biernacki and Krzy\.z~\cite{BK55}: if $f=\sum a_jx^j$ and
$g=\sum b_jx^j$ have positive coefficients and $a_j/b_j$ is nonincreasing in
$j$, then $f/g$ is nonincreasing on $x>0$. Indeed
\[
\begin{aligned}
f'g-fg'&=\sum_{i,j}(i-j)a_ib_jx^{i+j-1}\\
&=\frac12\sum_{i,j}(i-j)b_ib_j\Bigl(\frac{a_i}{b_i}-\frac{a_j}{b_j}\Bigr)
x^{i+j-1}\le0 .
\end{aligned}
\]
Take $x=\kappa^2$, $f=I_{n+1}(\kappa)/\kappa^{n+1}$ and $g=I_1(\kappa)/\kappa$.
Then $a_j/b_j=2^{-n}(j+1)!/(j+n+1)!$ decreases in $j$, so $I_{n+1}/(\kappa^n
I_1)$ is nonincreasing in $\kappa$. Its logarithmic derivative is, by the
second recurrence of~\eqref{q-eq:besselrec},
\[
\begin{aligned}
&\frac{n+1}\kappa+\frac{I_{n+2}}{I_{n+1}}-\frac n\kappa-\frac1\kappa-\frac{I_2}
{I_1}\\
&\qquad=\frac{I_{n+2}}{I_{n+1}}-\frac{I_2}{I_1}\le0 .
\end{aligned}\qedhere
\]
\end{proof}

\section{The certificate bound}\label{app:certificate}

This appendix reduces a bound on $h_F$ to finitely many positivity
statements, by hand, and reports the computation of~\cite{Rom26} that
verifies them for $h_F\le14.420001$ (Remark~\ref{rem:hf}); no result of
the paper uses that value. The argument is the proof of the bound in
Theorem~\ref{thm:curv} with two changes. The divergence identity of
Lemma~\ref{lem:identity}, taken there with the factor $\frac9{10}$, is
replaced by a positive semidefinite form at each site, and the weights
$\frac{21}{10}$ and $\frac54$ of Lemma~\ref{lem:local} are replaced by
weights chosen plaquette by plaquette. The reduction is proved by hand;
the positivity of ninety-six matrices of trigonometric polynomials and the
arithmetic of finitely many rational numbers are checked by
computer.\footnote{The constant
$14.420001$ is not the best possible for this kind of certificate: by the
search reported in Remark~\ref{rem:hf} it cannot go below $14.384$, while
the true value of $h_F$ is at least $13.123$.}

\subsection{Ends and corners}

At a site $y$ the eight \emph{ends} are
\[
o_\mu(y)=X_{y,\mu},\qquad
i_\mu(y)=Q^*_{y-e_\mu,\mu}X_{y-e_\mu,\mu}Q_{y-e_\mu,\mu},
\]
for $\mu=0,1,2,3$, as in the proof of Lemma~\ref{lem:identity}; the end of a
link in $F$ or outside the box is $0$. Each link $e=(y,\mu)$ has the end
$o_\mu$ at its tail $y$ and the end $i_\mu$ at its head $y+e_\mu$, both of
norm $|X_e|$.

\begin{lemma}\label{lem:corners}
Let $p$ be the plaquette at $x$ in the plane $\mu<\nu$. Then
\[
\begin{aligned}
\ip{Y_1}{Y_4}&=\ip{o_\mu}{o_\nu}(x),\\
\ip{Y_1}{Y_2}&=\ip{i_\mu}{o_\nu}(x+e_\mu),\\
\ip{Y_3}{Y_4}&=\ip{o_\mu}{i_\nu}(x+e_\nu),\\
\ip{Y_2}{WY_3W^*}&=\ip{i_\nu}{i_\mu}(x+e_\mu+e_\nu).
\end{aligned}
\]
Every pair of ends at one site in two different directions occurs in
exactly one of these identities, for exactly one plaquette.
\end{lemma}

\begin{proof}
The first identity is the definition of the ends. The inner product is
invariant under conjugation by a unitary matrix, so
$\ip{X_{e_1}}{Q_{e_1}X_{e_2}Q_{e_1}^*}=\ip{Q_{e_1}^*X_{e_1}Q_{e_1}}{X_{e_2}}$,
which is the second identity, and the third follows in the same way from
$\ip{Q_{e_4}X_{e_3}Q_{e_4}^*}{X_{e_4}}=\ip{X_{e_3}}{Q_{e_4}^*X_{e_4}Q_{e_4}}$.
For the fourth, $WQ_{e_4}=Q_{e_1}Q_{e_2}Q_{e_3}^*$, so that $WY_3W^*=
RX_{e_3}R^*$ with $R=Q_{e_1}Q_{e_2}Q_{e_3}^*$, and conjugating both vectors
by $(Q_{e_1}Q_{e_2})^*$ gives
$\ip{Q_{e_2}^*X_{e_2}Q_{e_2}}{Q_{e_3}^*X_{e_3}Q_{e_3}}$. The links $e_2$ and
$e_3$ both have their head at $x+e_\mu+e_\nu$. For the last statement, the
pairs $(o_\mu,o_\nu)$, $(i_\mu,o_\nu)$, $(o_\mu,i_\nu)$ and $(i_\mu,i_\nu)$
at $y$ come from the plaquettes in the plane $\mu\nu$ at $y$, $y-e_\mu$,
$y-e_\nu$ and $y-e_\mu-e_\nu$ respectively. There are $4\binom42=24$ such
pairs at each site and $6\cdot4=24$ corners of plaquettes per site.
\end{proof}

For each class of sites modulo $2$ let $G_y$ be a real symmetric $8\times8$
matrix indexed by the ends, with $G_y[o_\mu,i_\mu]=0$ for every $\mu$. For
the plaquette $p$ at $x$ in the plane $\mu<\nu$ put
\[
\begin{split}
c^G_p={}&2G_x[o_\mu,o_\nu]\ip{Y_1}{Y_4}
+2G_{x+e_\mu}[i_\mu,o_\nu]\ip{Y_1}{Y_2}\\
&+2G_{x+e_\nu}[o_\mu,i_\nu]\ip{Y_3}{Y_4}\\
&+2G_{x+e_\mu+e_\nu}[i_\mu,i_\nu]\ip{Y_2}{WY_3W^*}.
\end{split}
\]
The matrix $G^0$ with $G^0[a,a]=2$, $G^0[o_\mu,o_\nu]=G^0[i_\mu,i_\nu]=1$
and $G^0[o_\mu,i_\nu]=-1$ for $\mu\ne\nu$ is the matrix of the form
$|\sum_\mu(o_\mu-i_\mu)|^2+\sum_\mu|o_\mu+i_\mu|^2$ of
Lemma~\ref{lem:identity}, and $c^{G^0}_p$ is the corner form
$c_p$ of~\eqref{eq:corner}.

\begin{lemma}\label{lem:siteidentity}
On $\Z^4$, or on a box with free boundary, for every field $Q$ and every
square-summable $X$,
\[
\begin{split}
&\sum_y\sum_{a,b}G_y[a,b]\,\ip{\mathrm{end}_a}{\mathrm{end}_b}(y)\\
&\quad=\sum_pc^G_p+\sum_e\bigl(G_{t(e)}[o,o]+G_{h(e)}[i,i]\bigr)|X_e|^2,
\end{split}
\]
where $t(e)$ and $h(e)$ are the tail and the head of $e$, and $o$, $i$ are
its two ends. If every $G_y$ is positive semidefinite, the left side is
nonnegative.
\end{lemma}

\begin{proof}
Split the sum over $a,b$ at each site into the diagonal terms, the pairs
$(o_\mu,i_\mu)$, whose coefficient is $0$, and the pairs of ends in
different directions, each counted twice. The diagonal terms give the last
sum, since each link has one end at its tail and one at its head, and the
pairs in different directions give $\sum_pc^G_p$ by
Lemma~\ref{lem:corners}. In a box the argument at the end of the proof of
Lemma~\ref{lem:identity} applies. At each site the left side is the trace of
$G_y$ times the Gram matrix of the eight ends, and the trace of a product of
two positive semidefinite matrices is nonnegative.
\end{proof}

\subsection{From plaquettes to the Hessian}

Number the positions of a plaquette as in~\eqref{eq:transport} and let
$k_p$ be the position of its link in $F$; by Lemma~\ref{lem:structure}
there is exactly one.

\begin{lemma}\label{lem:certificate}
Let every $G_y$ be positive semidefinite with $G_y[o_\mu,i_\mu]=0$, and let
$a_{p,r}\ge0$ for the three positions $r\ne k_p$ of each plaquette. Suppose
that for every plaquette $p$, every $N$, every $W\in\U(N)$ and all
$Y_1,\dots,Y_4\in\mathfrak u(N)$ with $Y_{k_p}=0$,
\begin{equation}\label{eq:certineq}
f_p+c^G_p\le\sum_{r\ne k_p}a_{p,r}|Y_r|^2 .
\end{equation}
Then $|\Hess S_0(v,v)|\le h|v|^2$ for every field $Q$ and every $v=(X_eQ_e)$
with $X_e=0$ for $e\in F$, on $\Z^4$ and on every box, where
\[
h=\max_{e\notin F}\Bigl(\sum_{p\ni e}a_{p,e}+G_{t(e)}[o,o]+G_{h(e)}[i,i]
\Bigr)
\]
and $a_{p,e}$ is the weight of the position of $e$ in $p$.
\end{lemma}

\begin{proof}
Summing~\eqref{eq:certineq} over the plaquettes and adding the identity of
Lemma~\ref{lem:siteidentity}, whose left side is nonnegative,
\[
\begin{split}
\Hess S_0(v,v)&=\sum_pf_p\le\sum_p\Bigl(\sum_ra_{p,r}|Y_r|^2-c^G_p\Bigr)\\
&\le\sum_{e\notin F}\Bigl(\sum_{p\ni e}a_{p,e}+G_{t(e)}[o,o]+G_{h(e)}[i,i]
\Bigr)|X_e|^2\\
&\le h|v|^2,
\end{split}
\]
since $|Y_r|=|X_e|$ for the link $e$ at position $r$. In a box the links
near the boundary lie in fewer plaquettes, and the weights are nonnegative.
For the lower bound, apply~\eqref{eq:certineq} at $-W$. By~\eqref{eq:fp}
this changes the sign of $f_p$, while $c^G_p$ does not change, and the same
chain gives $-\Hess S_0(v,v)\le h|v|^2$.
\end{proof}

The hypothesis is needed on $\U(N)$ and not only on $\SU(N)$, since
$-W\notin\SU(N)$ when $N$ is odd.

\begin{lemma}\label{lem:certu2}
If~\eqref{eq:certineq} holds for $N=2$ and every
$W=\operatorname{diag}(e^{i\varphi_1},e^{i\varphi_2})$, it holds for
every $N$ and every $W\in\U(N)$.
\end{lemma}

\begin{proof}
Both sides are invariant under conjugation of $W$ and all $Y_i$ by one
unitary matrix, so we may take $W=\operatorname{diag}(w_1,\dots,w_N)$. Every
term of $f_p$, of $c^G_p$ and of $|Y_r|^2$ is a multiple of
$\ReTr(Y_iD_1Y_jD_2)$ with $D_1,D_2\in\{I,W,W^*\}$, and
\[
\ReTr(Y_iD_1Y_jD_2)=\operatorname{Re}\sum_{a,b}(Y_i)_{ab}\,(D_1)_{bb}\,
(Y_j)_{ba}\,(D_2)_{aa}.
\]
The difference of the two sides of~\eqref{eq:certineq} is therefore a sum
of one term for each $a$, in the entries $(Y_i)_{aa}$, and one term for
each pair $a<b$, in the entries $(Y_i)_{ab}$ and $(Y_i)_{ba}=
-\overline{(Y_i)_{ab}}$, as in the proof of Lemma~\ref{lem:local}. The term
of the pair $a<b$ is the same difference for $N=2$ at
$W'=\operatorname{diag}(w_a,w_b)$, evaluated on the matrices $Y_i'\in
\mathfrak u(2)$ with off-diagonal entries $(Y_i)_{ab}$, $(Y_i)_{ba}$ and
zero diagonal. The term of $a$ is the difference at $W'$, for any $b\ne a$,
evaluated on $Y_i'=\operatorname{diag}((Y_i)_{aa},0)$. In both cases
$Y'_{k_p}=0$, so each term is nonnegative.
\end{proof}

In the orthonormal basis $iI/\sqrt2$, $i\sigma_1/\sqrt2$,
$i\sigma_2/\sqrt2$, $i\sigma_3/\sqrt2$ of $\mathfrak u(2)$, with the Pauli
matrices $\sigma_j$, the difference of the two sides
of~\eqref{eq:certineq} at $N=2$ is a quadratic form on the three free
positions, with a real symmetric $12\times12$ matrix $M_p(\varphi)$. Its
entries are affine combinations of $1$, $\cos\varphi_a$, $\sin\varphi_a$,
$\cos(\varphi_1-\varphi_2)$ and $\sin(\varphi_1-\varphi_2)$: the form $f_p$
is linear in $W$, and $W$ enters $c^G_p$ only through
$\ip{Y_2}{WY_3W^*}$. Since $W$ commutes with $I$ and $\sigma_3$,
$M_p(\varphi)$ splits into two blocks of size six, one on the span of
$iI,i\sigma_3$ and one on the span of $i\sigma_1,i\sigma_2$, at every
position. By Lemmas~\ref{lem:certificate} and~\ref{lem:certu2}, a
certificate is a choice of $G_y$ and $a_{p,r}$ such that every
$M_p(\varphi)$ is positive semidefinite at every $\varphi$, and it gives
$h_F\le h$.

\subsection{The certificate}

The fixed set $F$ and the field of ends have period two, so it suffices to
give $G_y$ for the sixteen classes of sites and $a_{p,r}$ for the
ninety-six classes of plaquettes, six planes at each of sixteen sites. The
certificate of~\cite{Rom26} consists of sixteen positive definite matrices
$G_y$ of size eight with $G_y[o_\mu,i_\mu]=0$, and of nonnegative weights
$a_{p,r}$, all rational with denominator $10^6$. We checked that the set of fixed
links used there is our $F$ up to a symmetry of the lattice. Of the sixty-four links of
a period cell, sixteen lie in $F$, one ending at each site. For each of
the other forty-eight the bracket in the definition of $h$ is computed
exactly, and the largest is $14420001/10^6$.

\begin{figure*}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_certificate.png}
\caption{The certificate of Appendix~\ref{app:certificate}. (a)~The least
eigenvalue of $M_p(\varphi)$ over the torus of phases for the plaquette
class with the smallest minimum, about $0.0057$ on a grid of $96^2$ phases
(red dot); the exact computation of Remark~\ref{rem:certificate} finds it
positive at every phase.
(b)~The forty-eight totals in the definition of $h$, in increasing order,
against $\frac{29}2$, the value $14.420001$ of the largest, the floor
$14.384$ for certificates on the period-two cell, and the lower bound
$9+\sqrt{17}$ for $h_F$. (c)~The constant $C$ in $\sum\phi^2\le CQ$ for the
block gauge: $52$ from Theorem~\ref{thm:blockgap}, $5000/537$ from the
computation of Remark~\ref{rem:blockgapsharp}, and the bulk Bloch value
$1/0.10749=9.3034$, the best constant when $W$ is the set of all
blocks. The eigenvalues in (a) and the Bloch value are in floating point.}
\label{fig:certificate}
\end{figure*}

\begin{remark}[a computation, used by no theorem]\label{rem:certificate}
The certificate of~\cite{Rom26} comes with, for each of the $192$ blocks of
size six, an integer symmetric matrix $P$ of size thirty, stated to be
positive definite and to satisfy, with $z=(1,\cos\varphi_1,\sin\varphi_1,
\cos\varphi_2,\sin\varphi_2)$,
\[
2^{24}\cdot4\cdot10^6\,M(\varphi)_{jk}=\sum_{a,b=0}^4z_az_b\,P_{6a+j,\,6b+k}
\]
for all $j,k$, as polynomials modulo $\cos^2\varphi_a+\sin^2\varphi_a=1$.
Granted these finite statements, for $x\in\R^6$ and $w=z\otimes x$ one has
$2^{24}\cdot4\cdot10^6\,x^{\mathsf T}M(\varphi)x=w^{\mathsf T}Pw$, which is
positive for $x\ne0$, since $z_0=1$ gives $w\ne0$; so every block is
positive definite at every $\varphi$, and Lemmas~\ref{lem:certificate}
and~\ref{lem:certu2} give, for every $N$, every field $Q$ and every $v=(X_e
Q_e)$ with $X_e=0$ for $e\in F$, on $\Z^4$ and on every box,
\[
|\Hess S_0(v,v)|\le14.420001\,|v|^2 .
\]
The finite statements are checked by computer, not by hand, so this bound
is a computation; no result of the paper uses it.
\end{remark}

The bound of Remark~\ref{rem:certificate} rests on computations of three
kinds. The positivity of the $G_y$, the signs of the weights and the
forty-eight totals are finite statements about rational numbers. The
identities between $M(\varphi)$ and the matrices $P$, and the positive
definiteness of the $P$, are finite statements about integers. All of
these are checked by the Lean~4 kernel in~\cite{Rom26}, on no axioms beyond
\texttt{propext} and \texttt{Quot.sound}; the program there also checks
the positivity at every phase a second time, by interval arithmetic on a
subdivision of the torus of phases. Lemmas~\ref{lem:corners}
to~\ref{lem:certu2} and the formula~\eqref{eq:fp} for the Hessian are the
written proofs above and are not formalised.\footnote{Formalising them
needs matrices over $\C$, the group $\U(N)$ and second derivatives along
geodesics, that is, a library such as Mathlib; the Lean files
of~\cite{Rom26} use only the core library.} We checked the finite data in
exact arithmetic and the positivity at every phase by eigenvalues on an
adaptive grid with a Lipschitz bound, in floating point, and
J.~M.~Lockwood checked it again in exact rational arithmetic with
outward-rounded interval elimination, finding least eigenvalue above
$559/716800$ for every plaquette.

With $14.420001$ in place of $\frac{29}2$ the proofs of
Theorems~\ref{thm:curv} and~\ref{thm:groups} would go through unchanged
and give the ranges stated in Remark~\ref{rem:hf}. Those theorems are
stated with $\frac{29}2$, whose proof uses no computer.

\def\bibsection{\par\vskip10pt\noindent\hfil\rule{0.5\columnwidth}{0.4pt}\hfil\par

\end{document}